\documentclass[a4paper,11pt]{article}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage[margin=24mm,top=23mm,bottom=23mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,booktabs,array,longtable,tabularx,xcolor,fancyhdr,microtype,enumitem,graphicx,placeins,etoolbox}
\usepackage[breakable,skins]{tcolorbox}
\usepackage[unicode,colorlinks,linktoc=all,bookmarksnumbered,bookmarksopen=false,bookmarksdepth=2]{hyperref}
\definecolor{ink}{gray}{0}
\definecolor{graphite}{gray}{0.23}
\hypersetup{linkcolor=black,urlcolor=black,citecolor=black,
 pdftitle={An exact characterization of the restricted sparse-ruler constant (Erd\H{o}s problem 170)},
 pdfauthor={Juan Rusakiewicz Serna},
 pdfsubject={Erdos problem 170. Preprint, 2 January 2027. Independent Researcher, Spain. juan@rusakiewicz.com. ORCID 0009-0005-3830-8689},
 pdfkeywords={sparse rulers, difference bases, autocorrelation, Erdos problem 170, computer-assisted proof, Lean 4}}
\newcommand{\editiondate}{2 January 2027}
\newcommand{\reviewline}{Preprint}
\fancypagestyle{opening}{%
  \fancyhf{}
  \fancyhead[L]{\footnotesize\itshape\reviewline}
  \fancyhead[R]{\footnotesize\editiondate}
  \fancyfoot[C]{\normalfont\small\thepage}
  }
\newcommand{\articlefront}[2]{%
  \thispagestyle{opening}%
  \begingroup\centering\setlength{\parskip}{0pt}%
  {\fontsize{#1}{#2}\selectfont\bfseries An exact characterization of the restricted\\[1pt]
  sparse-ruler constant (Erd\H{o}s problem 170)\par}%
  \vspace{9pt}%
  {\large\scshape Juan Rusakiewicz Serna\par}%
  \vspace{2pt}%
  {\small\itshape Independent Researcher, Spain\par}%
  {\small\href{mailto:juan@rusakiewicz.com}{juan@rusakiewicz.com}%
  \enspace\(\cdot\)\enspace ORCID\enspace\href{https://orcid.org/0009-0005-3830-8689}{0009-0005-3830-8689}\par}%
  \endgroup\medskip}
\renewcommand{\arraystretch}{1.15}
\allowdisplaybreaks[2]
\setlist{itemsep=2pt,parsep=1pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcounter{certificate}
\renewcommand{\thecertificate}{C\arabic{certificate}}
\newenvironment{certificate}[2]{%
 \begin{tcolorbox}[enhanced,colback=white,colframe=white,borderline north={0.45pt}{0pt}{ink},borderline south={0.35pt}{0pt}{ink!55},
  boxrule=0pt,arc=0pt,left=8pt,right=6pt,top=4pt,bottom=4pt,before skip=8pt,after skip=8pt,fontupper=\small]%
 \refstepcounter{certificate}%
 {\bfseries Certificate \thecertificate. #2}\hfill{\footnotesize\ttfamily #1}\par\smallskip}%
 {\end{tcolorbox}}
\newcommand{\certfield}[1]{\par\noindent{\itshape #1.}\enspace}
\newcommand{\status}[1]{{\ifhmode\unskip\else\noindent\fi\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil
  \mbox{\footnotesize\sffamily\color{graphite}[#1]}\parfillskip=0pt\finalhyphendemerits=0\par}}
\makeatletter
\newcommand*{\statement@env}[1]{\AtBeginEnvironment{#1}{\@endparpenalty\@M\postdisplaypenalty\@M}}
\forcsvlist{\statement@env}{thm,prop,lem,cor}
\makeatother
\newcommand{\id}[1]{{\footnotesize\texttt{\detokenize{#1}}}}
\newcommand{\file}[1]{{\footnotesize\texttt{\detokenize{#1}}}}
\newcommand{\N}{\mathbb N}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\ee}{\mathrm e}\newcommand{\ii}{\mathrm i}\newcommand{\dd}{\,\mathrm d}
\newcommand{\Leb}{\mathrm{Leb}}\newcommand{\Var}{\operatorname{Var}}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\TV}{\operatorname{TV}}\newcommand{\osc}{\operatorname{osc}}\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ac}{\star}                
\newcommand{\conv}{*}                  
\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mass}[1]{\lvert #1\rvert} 
\newcommand{\muref}{\mu_*}\newcommand{\mref}{m_*}\newcommand{\aref}{a_*}\newcommand{\bref}{b}
\newcommand{\U}{U}                     
\newcommand{\fL}{f_{\Lambda}}          
\newcommand{\Vtwo}{\nu_2}              
\newcommand{\cutp}{x_0}                
\newcommand{\Mbound}{\Theta}           
\newcommand{\hap}{h_{\alpha'}}         
\newcommand{\hb}{\bar h}               
\newcommand{\mub}{\bar\mu}             
\newcommand{\Dt}{\widetilde D}
\newcommand{\Kl}{K_\lambda}
\newcommand{\Vs}{V_{\mathrm s}}\newcommand{\Vm}{V_{\mathrm b}}\newcommand{\Vo}{V_0}
\newcommand{\Ecl}{E_{\mathrm{cl}}}\newcommand{\Egap}{E_{\mathrm{gap}}}\newcommand{\Eexc}{E_{\mathrm{exc}}}\newcommand{\Etot}{E_{\mathrm{tot}}}
\newcommand{\bcl}{\beta_{\mathrm{cl}}}

\begin{document}
\begingroup\normalsize
\articlefront{19}{22.5}\vspace{9pt}

\noindent{\bfseries Problem.}\enspace
For each integer $N\ge0$, let $F(N)$ be the minimum size of a non-empty subset of
$\{0,\dots,N\}$ whose differences include $1,\dots,N$. By the Erd\H os--G\'al theorem~\cite{eg}, $F(N)/\sqrt N$ has a limit $c$.
Problem~170 asks for its value.

\medskip
\noindent{\bfseries Result.}\enspace
We determine this limit exactly, through three integral equations.
For $a>0$, $0<b<\tfrac12$ and a continuous $h\ge0$ on $[b,1]$, zero off $[b,1]$, consider
\[
 a\,h(t)+\int_b^{1-t}h(x)\,h(x+t)\dd x=1\quad(b\le t\le1),\qquad h(b)=0,\qquad \int_b^1 w\,h=1,
\]
where the first integral is $0$ for $1-t<b$. The bounded Borel function $w$ solves
\[
 a\,w(x)+\int_b^1w(t)\,[h(x-t)+h(x+t)]\dd t=1\qquad (b\le x\le1).
\]
In the window \eqref{eq:intro-window} this system has exactly one solution
$(\aref,b,h_*,w)$ (Theorem~\ref{thm:reference}). Its mass determines the limit.
\[
 \setlength{\fboxsep}{6pt}
 \boxed{\quad\begin{gathered}
 c=\lim_{N\to\infty}\frac{F(N)}{\sqrt N}=\mref:=\aref+\int_b^1 h_*(x)\dd x\\[2pt]
 c=1.5610178211032992034381358678503554035819193+\varepsilon
 \end{gathered}\quad}
\]
Here $|\varepsilon|<3.2\cdot10^{-43}$. Two checks give
$100$ decimal places for $\mref$ and its square (Theorem~\ref{thm:digits} and Appendix~\ref{app:evaluation}).
A rational algorithm has polynomial bit cost in the precision (Theorem~\ref{thm:digits-computable}).

\medskip
\noindent{\bfseries Proof outline.}\enspace
(i)~$c$ is the least mass of a positive measure $\mu$ on $[0,1]$ whose autocorrelation dominates Lebesgue measure on
$[-1,1]$. Section~\ref{sec:reduction} uses the anonymous transfer of~\cite{anon}.
(ii)~The measure $\muref=\aref\delta_0+h_*\dd x$ is feasible and has mass $\mref$, so $c\le\mref$
(Section~\ref{sec:reference}).
(iii)~Every feasible measure of nearly minimal mass lies near $\muref$ or its reflection
(Theorem~\ref{thm:localization}). An exact identity and a coercivity inequality show that its mass is at least $\mref$
(Theorem~\ref{thm:local}). So no feasible measure has smaller mass, and only $\muref$ and its reflection attain it
(Corollary~\ref{cor:rigidity}).

\medskip
\noindent{\bfseries Comparison.}\enspace
Martini~\cite{mart} bounds $c^2$ from above.
We obtain $c^2=2.43677663780209183593\ldots$.
Appendix~\ref{app:circle} examines the conflict with Yang and
Liao~\cite{yl} on unrestricted bases and gives a separate finite test.

\medskip
\noindent{\bfseries Formal proof.}\enspace
Lean~4 proves the limit formula for the full sequence, uniqueness in the window and the classification of all minimizing
measures. The formal proof requires no external numerical hypotheses. It also gives the enclosures of Theorem~\ref{thm:reference},
$73$ decimal places of $c$ and $c^2$, and a rational approximation with a proved error bound at each precision.
The analytic proof in Sections~\ref{sec:reference}--\ref{sec:assembly} and the $100$-place enclosures use separate certificates
(Section~\ref{sec:verification}).

\medskip
\noindent{\bfseries Guide to the proof.}\enspace
Section~\ref{sec:changed} compares the new method with the earlier signed series,
Section~\ref{sec:map} maps the analytic proof and Section~\ref{sec:route} lists its main steps.
\par\endgroup
\clearpage
{\setcounter{tocdepth}{1}\setlength{\parskip}{0pt}%
 \linespread{.925}\small\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The problem}\label{sec:intro-problem}

The four marks $0,1,4,6$ measure every distance from $1$ to $6$. For an integer $N\ge0$, a \emph{ruler of span $N$} is a non-empty set of marks in
$\{0,1,\dots,N\}$ that measures every distance $1,\dots,N$ as a difference of two marks, and $F(N)$ is the least number of marks of
such a ruler (Definition~\ref{defn:F}). For example, $F(6)=4$. A set with $n$ marks has only $n(n-1)/2$ pairs, so $F(N)>\sqrt{2N}$ for $N\ge1$. For $N\ge1$, put $r=\lceil\sqrt{N}\rceil$. Take $0,\dots,r-1$, the multiples of $r$ up to $N$, and $N$ itself.
For each $1\le d\le N$, the smallest $z\ge d$ among the multiples and $N$ satisfies $0\le z-d<r$.
The two marks $z$ and $z-d$ realize $d$, giving $F(N)=O(\sqrt N)$. R\'edei asked whether $F(N)/\sqrt N$ converges, and Erd\H os and G\'al
proved in 1948 that it does~\cite{eg}. Erd\H os problem~170 asks for the value of the limit
\[
 c=\lim_{N\to\infty}\frac{F(N)}{\sqrt N}.
\]
The Fourier argument of R\'edei and R\'enyi~\cite{redeirenyi}, optimized by
Leech~\cite{leech}, gives $c^2\ge 2-2\min_{x>0}\sin(x)/x=2.4344672\ldots$
(see also~\cite[Thm.~1.2]{bt}). Wichmann's construction~\cite{wichmann}
gives $c^2\le3$. Section~\ref{sec:intro-prior} discusses recent bounds
and the incompatible claim in~\cite{yl}.

\subsection{The result}\label{sec:intro-result}

For a function $h$ on $[b,1]$, extended by $0$ to the rest of $\R$, and $t\ge0$ we have
$(h\ac h)(t)=\int_b^{1-t}h(x)\,h(x+t)\dd x$, which is $0$ if $1-t<b$. Consider the following conditions on two numbers $a>0$,
$0<b<\frac12$ and a continuous function $h:[b,1]\to[0,\infty)$:
\begin{align}
 &a\,h(t)+\int_b^{1-t}h(x)\,h(x+t)\dd x=1\quad\text{for }b\le t\le1,\qquad h(b)=0; \label{eq:intro-E1}\\
 &\int_b^1w(t)\,h(t)\dd t=1,\ \text{ where }\
  a\,w(x)+\int_b^1w(t)\,\bigl[h(x-t)+h(x+t)\bigr]\dd t=1\ \text{ for }b\le x\le1. \label{eq:intro-E2}
\end{align}
Here $w$ is a bounded Borel function on $[b,1]$. The linear equation in \eqref{eq:intro-E2} is the adjoint of the linearization of~\eqref{eq:intro-E1}.

\begin{thm}[Main Theorem]\label{thm:main}
In the explicit window \eqref{eq:intro-window} there is exactly one triple $(\aref,b,h_*)$ with
\eqref{eq:intro-E1} and~\eqref{eq:intro-E2}. Let
\[
 \mref=\aref+\int_b^1h_*(x)\dd x .
\]
Then
\begin{equation}\label{eq:intro-main}
 \lim_{N\to\infty}\frac{F(N)}{\sqrt N}=\mref .
\end{equation}
\status{Lean, \id{Erdos170.erdos170.integral_limit}. Analytic proof in Section~\ref{sec:assembly}}
\end{thm}

The window is the set of all triples $(a,b,h)$ with
\begin{equation}\label{eq:intro-window}
 \abs{a-0.6266}\le0.017,\qquad 0.160103\le b\le0.160297,\qquad \sup_{0\le t\le1}\abs{h(t)-f^0(t)}\le0.017,
\end{equation}
where $f^0$ is the explicit function \eqref{eq:reference-h0}: a polynomial of degree $5$ on $[0.1602,0.8398]$ and constant to the left and to the right of this interval. The window is
needed because we do not exclude that \eqref{eq:intro-E1}--\eqref{eq:intro-E2} have other solutions far away.
The bounded Borel function $w$ in \eqref{eq:intro-E2} is unique as well.
In the formal statement both functions are extended by zero off $[b,1]$.
The equation for $h$ and the window already imply $h\ge0$.
Indeed, \id{Ruler170.Stationary.Candidate.nonneg} proves this without a sign assumption.

The theorem is an equality between two real numbers. It does not depend on any numerical value of $\mref$. Separately, rigorous
computation gives (Section~\ref{sec:digits})
\begin{equation}\label{eq:intro-digits}
 \abs{\mref-1.5610178211032992034381358678503554035819193}<3.2\cdot10^{-43}.
\end{equation}
The same calculation gives
\[
 \mref^2=2.436776637802091\ldots,\qquad \aref=0.626600773610092\ldots,\qquad b=0.160197160517235\ldots\,.
\]

\medskip
The conditions have a simple meaning. Let $\muref=\aref\delta_0+h_*(x)\dd x$, a measure on $[0,1]$ of mass $\mref$. By
\eqref{eq:intro-E1} its autocorrelation has density exactly $1$ on $[b,1]$, and on $(0,b)$ the density is at least $1$. Such measures are called
\emph{feasible}, and $c$ is the least mass of a feasible measure (Proposition~\ref{prop:reduction}). Equation
\eqref{eq:intro-E1} alone has a one-parameter family of solutions $(a,b,h)$ near $(\aref,b,h_*)$. Differentiating it along the family and pairing
with $w$ gives
\begin{equation}\label{eq:intro-derivative}
 \frac{\dd}{\dd a}\Bigl(a+\int_b^1h\Bigr)=1-\int_b^1w\,h .
\end{equation}
So \eqref{eq:intro-E2} says that the mass is stationary along the family. (With $p=\dd h/\dd a$ one has $a\,p+h\ac p+p\ac h=-h$ on $[b,1]$; there is no
boundary term because $h(b)=0$. Pairing with $w$ gives $\int p=-\int wh$.) The content of the theorem is that this
stationary point of one family is the global minimum over all feasible measures, with atoms and singular parts allowed and with no
assumption on their shape.

\subsection{From computability to an explicit characterization}\label{sec:changed}

Our earlier Lean proof expresses $c$ as a signed binary series with a certified truncation bound.
Evaluating even its first sign by direct enumeration was impracticable.
Submission frwc5c superseded \href{https://erdosproblemaday.com/submission/5ufz4q}{5ufz4q}.
Both received a \emph{partial} verdict on 25 December 2026.
The automated review\footnote{\emph{Erd\H{o}s Problem a Day}.
\href{https://erdosproblemaday.com/submission/frwc5c}{Automated review of submission frwc5c},
25 December 2026 (Claude Opus 5.5).}
accepted the series identity and its truncation bound. Its objection concerned evaluation.
\begin{quote}\itshape
But the digits are defined by a finite search that cannot be run, so in our view this does not determine the constant.
\end{quote}
Theorem~\ref{thm:main} answers this objection. Three integral equations with one solution in an explicit window
determine $c$. No search enters the definition, and Section~\ref{sec:digits} gives $100$ decimal places.

The terms of the earlier series can now be read as well.
Direct evaluation starts with a maximum over the ordered sums of
$48^4$ into $48^3$ nonnegative integers. Section~\ref{sec:prefix} gives an elementary start.
Appendix~\ref{app:rounding} proves the first seven signs in Lean without external certificates.
Using the integral equations, Theorem~\ref{thm:regroup} computes exact sums of one or two consecutive
terms in order at polynomial bit cost. We check the first $327$ terms in $220$ blocks and
determine $275$ of the first $321$ signs individually. A block sum need not determine both signs.
The $331$ signed digits below belong to a different expansion.

The passage from rulers to measures in Proposition~\ref{prop:reduction}
is common to both proofs. Its use of all spans is important.
The construction of rulers along an unbounded sequence alone would
only bound a lower limit. The earlier series gives a description of
the least feasible mass, but its terms are unnecessary for either
the construction of the stationary profile or the proof of optimality.
The theorem \id{Erdos170.erdos170.restricted_value} identifies that
earlier answer with the new one by uniqueness of the limit.
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{41mm}X>{\raggedright\arraybackslash}p{38mm}@{}}
\toprule
& What is new & Where\\\midrule
The constant is the mass of one explicit measure & $c=\mref$, where $\mref$ is defined by three integral equations
 with exactly one solution in an explicit window. No ruler, limit, optimization or search enters the definition.
 & Theorem~\ref{thm:main}, p.~\pageref{thm:main}; Theorem~\ref{thm:reference}, p.~\pageref{thm:reference}\\
That measure is optimal & Every feasible measure has mass at least $\mref$. This is the main new theorem and the bulk of the paper.
 & Theorem~\ref{thm:localization}, p.~\pageref{thm:localization}; Theorem~\ref{thm:local}, p.~\pageref{thm:local}\\
The determination is also proved in Lean & The limit, uniqueness in the window and the list of all minimizers, without external numerical hypotheses.
 & Section~\ref{sec:verification-lean}, p.~\pageref{sec:verification-lean}\\
The digits can be computed & One Python file proves \eqref{eq:intro-digits} in seconds. A new signed expansion has polynomial bit cost per term, and we check its first $331$ digits. & Section~\ref{sec:digits}, p.~\pageref{sec:digits} and Theorem~\ref{thm:equation-series}, p.~\pageref{thm:equation-series}\\
\bottomrule
\end{tabularx}
\end{center}

\medskip\noindent\textbf{Scope of the result.}
\begin{itemize}[beginpenalty=10000]
\item The equations and the window \eqref{eq:intro-window} determine
$\mref$ exactly. We make no assertion about solutions outside the window.
We know no closed form in familiar constants.
\item The formal proof in Section~\ref{sec:verification-lean} establishes
the main theorem without external numerical hypotheses.
The analytic proof in Sections~\ref{sec:reference}--\ref{sec:assembly}
uses the estimates and certificates in the appendices.
Several intermediate Lean theorems record implications in this
second argument, with their hypotheses explicit.
\item The minimizing measures are exactly $\muref$ and its image
under $x\mapsto1-x$. They are distinct since the atoms lie at opposite
endpoints. Corollary~\ref{cor:rigidity} concerns measures.
We make no uniqueness assertion for finite optimal rulers.
\item For finite rulers the limit yields
$F(N)=c\sqrt{N}+o(\sqrt{N})$. The formal proof also gives
$c\sqrt{N+1}+\exp(-1)<F(N)+1$ for every integer $N\ge0$
(\id{Erdos170.erdos170.strict_finite}).
\end{itemize}

\subsection{Why the proof has this shape}\label{sec:intro-idea}

Let $\mu$ be feasible, $\sigma=\mu\ac\mu-\Leb|_{[-1,1]}\ge0$, $\nu=\mu-\muref$ and $J=\mass\mu-\mref$. We must show $J\ge0$. Let $W$ be an even
function with $W=w$ on $[b,1]$ and $W=0$ on $(-b,b)$; only its values on $[-1,1]$ matter here. Let $U=W\conv\muref$. The two conditions on $w$
in~\eqref{eq:intro-E2} say precisely that $U=1$ on $\{0\}\cup[b,1]$. Integrate $W$ over $[-1,1]$ against
$\mu\ac\mu$ and against $\muref\ac\muref$ and subtract. Since $\muref\ac\muref=\Leb$ on $b\le\abs t\le1$, and $W=0$ on the rest of $[-1,1]$, the result is
\begin{equation}\label{eq:intro-first}
 J=\int_{(0,b)}(1-U)\dd\mu+\frac12\int W\dd\sigma-\frac12\iint W(x-y)\dd\nu(x)\dd\nu(y).
\end{equation}
The first two terms are non-negative, because $U<1$ on $(0,b)$ and $W\ge0$. The last term has no sign: $W$ vanishes near $0$, so its Fourier
transform takes both signs. So testing the domination condition against the one function $W$ does not prove optimality, and the set of feasible
measures is not convex. This is why the minimality of $\muref$ is harder than its construction. The proof has two parts.

\emph{Localization.} A feasible measure with $\mass\mu^2\le\Mbound:=2.43677664$, a number slightly larger than $\mref^2$, must be close to
$\muref$ or to its mirror image under $x\mapsto1-x$. Here ``close'' is quantitative: a cluster near $0$ of mass about $\aref$ and of very small variance,
almost no mass between the cluster and $b$, and almost no wasted autocorrelation. This is a finite computation in rigorous
arithmetic (Theorem~\ref{thm:localization}).

\emph{Local minimality.} For a measure close to $\muref$ the fixed multiplier $W$ is replaced by one that depends on $\mu$: it is smoothed at the
scale of the cluster and corrected to first order in $\nu$. This gives an exact identity in place of \eqref{eq:intro-first}
(Proposition~\ref{prop:identity}), in which the quadratic part is positive
definite after the correction (Theorem~\ref{thm:coercivity}). The remaining terms are of three kinds, produced by the shape of the cluster, by the mass
in the gap $(0,b)$ and by the wasted autocorrelation on $[b,1]$. Each kind is absorbed by its own positive term and by a fixed share of the
quadratic form (Theorems \ref{thm:cluster}, \ref{thm:gap} and~\ref{thm:excess}).

\subsection{Map of the proof}\label{sec:map}

Table~\ref{tab:intro-map} lists the implications of the analytic proof in logical order. Its third column uses the same words as
the labels at the right margin of the statements below. ``Lean'' means that the formal development proves the statement, and
``paper'' that the proof is given here. ``Certificate'' means a numerical inequality verified by a program in
exact, ball or explicitly bounded floating-point arithmetic; each one is stated in full where it is used.
A conditional entry names the inputs from which Lean proves that step of the analytic argument. The separate
proof of the main theorem in Lean needs none of them (Section~\ref{sec:verification-lean}). In short,
\[
 \underbrace{\ c=\min\{\mass\mu:\mu\text{ feasible}\}\ }_{\text{step 1, Lean}}\quad
 \underbrace{\ \muref\text{ feasible, so }c\le\mref\ }_{\text{steps 2, 3}}\quad
 \underbrace{\ \mass\mu\ge\mref\text{ for all feasible }\mu\text{, so }c\ge\mref\ }_{\text{steps 4 to 11}}
\]

Some symbols in the table are defined later. $V$ is the variance of the cluster, that is, of the restriction of $\mu$ to $[0,\frac1{20})$ divided by its mass $a_1$. By (D2) it is at
most $\Vo=1.63\cdot10^{-5}$. The kernels change at $\Vs=2.24224\ldots\cdot10^{-8}$ and at $\Vm=1.70938\ldots\cdot10^{-12}$; the exact values are in \eqref{eq:kernels-VsVb}. The inequalities (D1)--(D10)
are listed in Proposition~\ref{prop:data}. The function $\bcl$ of $V$ is defined in \eqref{eq:cluster-beta}, and $\bcl\ge0.2086$. The constant $C_0\le4.4696\cdot10^{-4}$ belongs to Theorem~\ref{thm:gap}(iii).
The numbers $\varrho_0,\varrho_1,\varrho_2$ are those of Theorem~\ref{thm:coercivity}.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}r>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{29mm}>{\raggedright\arraybackslash}p{43mm}@{}}
\toprule
& Statement & Layer & Where\\\midrule
1 & $c$ exists and is the least mass of a feasible measure. & Lean & Prop.~\ref{prop:reduction}\\
\midrule
2 & The equations select a unique solution in the window and give enclosures of $\aref$, $b$, $\mref$. &
 Lean; paper + certificate & Thm.~\ref{thm:reference}, App.~\ref{app:reference} and~\ref{app:evaluation}\\
3 & Given step 2, $\muref$ is feasible, hence $c\le\mref$. & Lean & Prop.~\ref{prop:feasible}, Cor.~\ref{cor:upper}\\
\midrule
4 & If $\mass\mu^2>\Mbound$, then $\mass\mu>\mref$, because $\Mbound>\mref^2$. Otherwise $\mu$ or its mirror image lies in one of 12 boxes. &
 paper + certificate & Thm.~\ref{thm:localization}, App.~\ref{app:localization}\\
5 & In each box the data (D1)--(D10) hold. They bound the position and the variance $V$ of the cluster, the gap mass and the excess mass. &
 Lean given the 12 boxes & Prop.~\ref{prop:data}\\
6 & Decomposition of $\mu$ and exact identity for $J+J^2/(2\mref)$ with 17 groups of terms. & Lean and paper & Lem.~\ref{lem:split},
 Prop.~\ref{prop:identity}, App.~\ref{app:identity}\\
7 & The multiplier is nonnegative, so the slack pays for the excess term. & Lean given (P1), (K1) &
 Lem.~\ref{lem:consequence}, Lem.~\ref{lem:positivity}\\
8 & For every $V\in(0,\Vo]$ there is a smoothing kernel with the required properties. & paper + certificate & Thm.~\ref{thm:kernels},
 App.~\ref{app:kernels}\\
9 & The quadratic form stays positive after subtracting $\varrho_0=0.041$, $\varrho_1=1$, $\varrho_2=0.25$. & paper + certificate &
 Thm.~\ref{thm:coercivity}, App.~\ref{app:coercivity}\\
10 & With fixed shares of these three amounts, the cluster terms are at least $V\bcl$ with $\bcl>0$, the gap terms at least $-5.70\,V\,C_0$ with a small
 $C_0$, and the excess terms at least $0$. & paper + certificate & Thm.~\ref{thm:cluster}, \ref{thm:gap}, \ref{thm:excess};
 App.~\ref{app:cluster}, \ref{app:gapexcess}\\
11 & The shares add up, $\bcl>5.70\,C_0$ for all $V\in(0,\Vo]$, and  $V=0$ is treated apart. So $J\ge0$. & Lean given the estimates &
 Thm.~\ref{thm:local}, Sec.~\ref{sec:assembly}\\
\midrule
12 & Steps 1--5 and 11 give $c=\mref$ and determine all minimizers. & Lean given the estimates & Sec.~\ref{sec:assembly}\\
\bottomrule
\end{tabularx}
\caption{The implications of the analytic proof, with the layer that carries each of them. Lean also proves Theorem~\ref{thm:main}
and the classification of the minimizers separately, without external numerical hypotheses (Section~\ref{sec:verification-lean}).}\label{tab:intro-map}
\end{table}

In \verb|python3 verify.py validate --only GROUP|, replace \id{GROUP} by a name from
Table~\ref{tab:correspondence}. Its fourteen groups cover 35 certificates.
Appendix~\ref{app:correspondence} gives separate commands for C2, C14, C25, C37 and C40.
Section~\ref{sec:verification} describes the arithmetic and assumptions.

\subsection{A guide to the main steps}\label{sec:route}

A complete reading follows Table~\ref{tab:intro-map}. The following list gives the point on which each main step turns and
the calculations that support it. Names in brackets refer to groups of archived calculations.

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2.1em]
\item \emph{The class of measures.} Definition~\ref{defn:feasible} requires domination on all Borel sets and allows atoms.
 Section~\ref{sec:reduction-lean} compares it with the Lean listing line by line, and Lemma~\ref{lem:reduction-fc} identifies $F$ with the
 function of~\cite{fc}. Every later section uses this same class, so the lower bound holds against every competitor.
\item \emph{The definition of $\mref$.} Theorem~\ref{thm:reference} proves existence and uniqueness in a window that is fixed in advance.
 The proof uses certified bounds for the residuals of an approximate solution. It does not depend on how this approximation was found. [\texttt{reference}]
\item \emph{The localization.} By Theorem~\ref{thm:localization} and Appendix~\ref{app:localization}, 12 boxes cover every feasible measure with
 $\mass\mu^2\le\Mbound$, up to the reflection $x\mapsto1-x$. The pruning tests are valid for measures with atoms. [\texttt{localization}]
\item \emph{The exact identity.} Proposition~\ref{prop:identity} is algebra with 17 groups (Table~\ref{tab:identity}), long but elementary.
 Section~\ref{sec:identity} proves Lemma~\ref{lem:split}, and Sections~\ref{app:identity-rules}--\ref{app:identity-collect} prove the identity for measures.
 It has an exact analogue on finite lattices, where both sides are rational numbers. The program compares them, with residual $0$, as a guard
 against transcription errors. [\texttt{identity}]
\item \emph{The two signs.} The split of $\mu$ is chosen so that $a_1e\le\sigma$ on $(0,1]$ for the excess measure $e$ (Lemma~\ref{lem:split}), and the multiplier
 satisfies $k\conv y\ge0$ on $[-1,1]$ (Lemma~\ref{lem:positivity}). Lemma~\ref{lem:consequence} combines the two. They hold for every feasible $\mu$ with the data (D1)--(D10), including those with a singular part.
 [\texttt{auxiliary}]
\item \emph{The kernels.} Theorem~\ref{thm:kernels} gives an admissible kernel for every $V\in(0,\Vo]$. Pointwise positivity is certified for $K$ and for its
 weighted version (condition (K1) in Section~\ref{sec:kernels}), and every component of a mixture has $\int M_i=1$.
 For small $V$ a whole family of kernels is certified at once. [\texttt{kernels-legendre}, \texttt{kernels-mixture}, \texttt{kernels-uniform}]
\item \emph{Coercivity.} After the shares in Theorem~\ref{thm:coercivity} are subtracted, the certified smallest eigenvalue is at least
 $0.00593$ by one verifier and at least $0.00626$ by a second one that uses another discretization. Appendix~\ref{app:coercivity} bounds the complement
 of the finite-dimensional space. This surplus is not used in the rest of the proof. [\texttt{coercivity}]
\item \emph{The gap near $x=0.02$.} The certified bound for the ratio of a cost to the term that pays for it is largest, $0.58779$, for gap mass near
 $x=0.02$ and the largest variances (Theorem~\ref{thm:gap}). For $x<0.02$ the proof uses the mass bound $5.70\,V$ and the
 cluster term $V\bcl$ (Theorem~\ref{thm:cluster}). The gap term need not be positive there. [\texttt{gap-excess-large}, \texttt{gap-excess-small}, \texttt{cluster}]
\item \emph{The sum of the shares.} Table~\ref{tab:allocation} uses no more than $\varrho_0=0.041$ in total. The sum is
 \begin{equation}\label{eq:intro-shares}
  0.0158+0.010+0.004416+0.00894+0.00107=0.040226,
 \end{equation}
 which leaves $0.000774$. For $\varrho_1$ and $\varrho_2$ the shares add up to $0.8\le1$ and to exactly $0.25$, the whole of $\varrho_2$.
 [\texttt{assembly}]
\item \emph{The boundaries between regimes.} The variance runs through $[\Vs,\Vo]$, $[\Vm,\Vs]$ and $(0,\Vm]$, and $V=0$ is treated
 separately (the numbers are given before Table~\ref{tab:intro-map}, the definitions in Section~\ref{sec:kernels-theorem}). The ranges share their end points, and all pieces use the same constraints on the pair
 $(a_1,\gamma)$ of cluster mass and gap mass, in particular $a_1+\gamma\le81/128$ (Section~\ref{sec:assembly}). [\texttt{assembly}]
\item \emph{Exact functions and stored approximations.} The programs work with polynomial approximations of $h_*$, $w$ and related functions.
 Appendix~\ref{app:transfer} bounds the effect on every inequality. [\texttt{transfer}]
\end{enumerate}

\subsection{Prior work and credits}\label{sec:intro-prior}

This section compares the results in a common normalization and identifies
the contribution of Theorem~\ref{thm:main}. The accompanying
\file{PRIOR-WORK.md} gives versions, pages, exact fractions and the checks
made here.

\medskip\noindent\textbf{The reduction to measures.} Chen and
Gu~\cite[(5.4) and Prop.~5.2]{chengu} stated the continuous problem and
proved one direction. For the identity $c=\min\mass\mu$ see the anonymous
paper~\cite[Thms.~1.1 and~5.1]{anon} and Eriksson~\cite[Cor.~1.3]{erik}.
Section~\ref{sec:reduction} describes the argument used here.

\medskip\noindent\textbf{The measure.} The shape of $\muref$ and its mass were known before this paper as numerical and certified \emph{upper} bounds.
They come from the study of the same functional without the condition on the support, where a function $f\ge0$ on the line competes for the
Barnard--Steinerberger constant $C_{1c}=\sup_f\min_{0\le t\le1}(f\ac f)(t)/(\int f)^2$~\cite{bs}. A feasible measure of mass $m$ gives $C_{1c}\ge1/m^2$.
Indeed, convolve it with the uniform probability density on $[0,\epsilon]$.
Its autocorrelation then dominates $1$ on $[0,1-\epsilon]$, because the
smoothing autocorrelation is a probability density on $[-\epsilon,\epsilon]$.
Rescale that interval to $[0,1]$ to get $(1-\epsilon)/m^2$, and let $\epsilon$ decrease to zero. Chen and
Gu~\cite{chengu} found a measure with an atom $0.626600210\ldots$ at the origin and a gap up to $0.160189995\ldots$, and squared mass below
$2.436778$. SeanSagait~\cite{sagait} stated the integral equation~\eqref{eq:intro-E1}, up to normalization, and solved it numerically to about 40 digits.
(Setting $b=0$ and dropping $h(b)=0$ yields the equation studied by
Nussbaum~\cite[(0.1)]{nussbaum}, with $f=1/a$ and $\lambda=-1/a$.)
Berg~\cite{berg} and Garman~\cite{garman} gave further constructions of the
same type. Seelman~\cite{seelman} and Du~\cite{du} gave certified lower
bounds for $C_{1c}$ to about $40$ places. The statement of Du's Lean theorem
\id{C1cLB.c1c_lower_bound} gives
\[
 C_{1c}\ \ge\ 0.410378195722515456620959705443425185743805 .
\]
These $42$ digits agree with the first $42$ digits of $1/\mref^2$.
The bound is one-sided and concerns a different optimization. It does
not imply optimality under the support restriction or outside it.

\medskip\noindent\textbf{Bounds for $c^2$.} Table~\ref{tab:intro-bounds} lists selected
bounds. Bernshteyn and Tait~\cite[Thm.~1.3]{bt} proved that Leech's bound
is not sharp, without specifying the improvement. The note by
\file{jartox11}~\cite[Prop.~1 and Thm.~2]{jartox} concerns the problem in which
each distance must occur at least once \emph{in expectation}. It gives an upper
bound $2.434929$ for the asymptotic squared ratio in that relaxation.
The same number limits the linear method specified there. One cannot infer
$c^2\le 2.434929$.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Lower bound & Source & Upper bound & Source\\\midrule
$2.4344672\ldots$ & Leech, 1956~\cite{leech} & $3$ & Wichmann, 1963~\cite{wichmann}\\
$2.4345172\ldots$ & anonymous, Thm.~7.1~\cite{anon} & $2.648747012$ & schulzee, Thm.~1.1~\cite{schulzee}\\
$2.43470$ & Uyar, Thm.~1.1(3)~\cite{uyar} & $2.4374156320573504$ & Eriksson, Thm.~1.4~\cite{erik}\\
$2.43471$ & Patel, Thm.~1~\cite{patel} & $2.4367769565624161$ & Garman, Thm.~1~\cite{garman}\\
$2.4361$ & Castro Puertas, v1~\cite{castro} & $2.436776639415567$ & anonymous, Thm.~7.1~\cite{anon}\\
$2.4362$ & Iansen, Thm.~1~\cite{iansen2} & $2.436776638248336$ & Martini, \id{Packed.numerical}~\cite{mart}\\
$2.43625$ & Castro Puertas, v2~\cite{castro} & $2.436776637849819$ & Iansen, p.~4~\cite{iansen}\\
&& $2.436776637802093$ & Castro Puertas, v2, (1)~\cite{castro}\\
\midrule
\multicolumn{4}{@{}l}{Present result\qquad $c^2=\mref^2=2.4367766378020918359\ldots$}\\
\bottomrule
\end{tabular}
\caption{Selected bounds for $c^2$. Where we shorten upper bounds to finite decimals we round up.
The bounds on the least squared mass use Proposition~\ref{prop:reduction} to pass to $c^2$.
The table reports the statements, independently of our proof.}
\label{tab:intro-bounds}
\end{table}

\medskip\noindent\textbf{Other exact expressions.} The series in \cite{anon}, in \cite{jgabel} and in our earlier work express $c$ through finite optimization problems.
The anonymous series and our earlier one have explicit error bounds. The searches are large even at low precision. Here Theorem~\ref{thm:digits-computable} gives a polynomial bit bound from fixed rational data. The separate program \file{constant.py} encloses the same value to $100$ decimal places in seconds.

\medskip\noindent\textbf{A conflict in the literature.} Yang and Liao~\cite{yl} state that $\lim D(N)^2/N>2.4421$ for the unrestricted problem. Since
$D(N)\le F(N)$, this is incompatible with Corollary~\ref{cor:upper} and with every upper bound below $2.4421$ in Table~\ref{tab:intro-bounds}. The conflict was
pointed out in~\cite[Section~7.5]{anon}. Appendix~\ref{app:circle} gives a short, separately formalized bound for both problems
and tests the inference from (4.3) to (4.4) on p.~1243 of~\cite{yl}. Under the interpretation by principal scalar roots, the first six Fourier modes alone imply a contradiction throughout the proposed range.

\medskip\noindent\textbf{What is new here.} The new results are the lower bound $\mass\mu\ge\mref$ for all feasible measures, that is, the optimality of
$\muref$ in the restricted problem; the proof that $(\aref,b,h_*)$ exists and is the only solution in a window fixed in advance, and the resulting determination of $c$.
Lean proves these three results without external numerical hypotheses (Section~\ref{sec:verification-lean}). Proposition~\ref{prop:stability} gives a quantitative bound for the initial variance and, when it vanishes, for discrepancies on the terminal interval. Corollary~\ref{cor:rigidity} identifies all minimizers up to reflection.
Appendix~\ref{app:rulers} gives a finite estimate for near-minimal rulers.
In particular, for a sequence with $\abs{A_N}/\sqrt N\to c$ all but $o(N)$
of the integers in $[\bref N,N]$ are realized by just one pair.
The unrestricted problem is a different question. There the optimality of any such measure remains open as far as we know.

\providecommand{\leanline}[3]{\noindent\makebox[0pt][r]{\normalfont\scriptsize\color{ink}#1\hspace{1.1em}}\hspace*{#2em}#3\par}
\section{From rulers to measures}\label{sec:reduction}

This section fixes the two objects of the paper, the function $F$ and the class of feasible measures, and states the
theorem that connects them. This is the only input on rulers used to prove the main theorem.
It has been proved in Lean~4. Appendix~\ref{app:rulers} returns to individual rulers.

\subsection{The ruler function and the official statement}\label{sec:reduction-ruler}

\begin{defn}\label{defn:F}
Let $N\ge0$ be an integer. A \emph{ruler of span $N$} is a non-empty set $A\subseteq\{0,1,\dots,N\}$ such that for every
integer $d$ with $1\le d\le N$ there are $x,y\in A$ with $y-x=d$. The elements of $A$ are its \emph{marks}. $F(N)$ is the
least number of marks of a ruler of span $N$.
\end{defn}

\pagebreak[3]
The set $\{0,\dots,N\}$ is a ruler, so $F(N)$ is well defined and $F(N)\le N+1$. If $N\ge1$, the distance $N$ can only be
realized by the marks $0$ and $N$. Hence every ruler of span $N\ge1$ contains both ends.

The statement of Erd\H os problem~170 to which we refer is the one of the Formal Conjectures repository at revision
\file{5f2098d5aa4410777edbbc2d49b5b8671eec7835}~\cite{fc}. In ordinary notation it reads as follows. A finite
$A\subseteq\N$ has the property $P_N$ if
\begin{equation}\label{eq:reduction-fc}
 \text{for every } k\in\{0,1,\dots,N\}\text{ there are }a_0,a_1\in A\text{ with }k=a_1\mathbin{\dot-}a_0 ,
\end{equation}
where $u\mathbin{\dot-}v=\max(u-v,0)$ is the subtraction of natural numbers. The function $F(N)$ is the least cardinality of a
set $A\subseteq\{0,\dots,N\}$ with property $P_N$. The task is to replace the unspecified real number in
\begin{equation}\label{eq:reduction-target}
 \lim_{N\to\infty}\frac{F(N)}{\sqrt N}=\ ?
\end{equation}
by its value and to prove the equality.

\begin{lem}\label{lem:reduction-fc}
The function $F$ of~\cite{fc} is the function $F$ of Definition~\ref{defn:F}, for every $N\ge0$. In particular $F(0)=1$.
\status{Lean, \id{Erdos170.membership} and \id{minimum_eq}. Direct proof below}
\end{lem}
\begin{proof}
Let $A\subseteq\{0,\dots,N\}$. For $k\ge1$ the equality $k=a_1\mathbin{\dot-}a_0$ holds if and only if $a_1-a_0=k$ in $\Z$,
because $u\mathbin{\dot-}v>0$ forces $u>v$. For $k=0$ the condition in~\eqref{eq:reduction-fc} says that there are
$a_0,a_1\in A$ with $a_1\le a_0$. This holds with $a_1=a_0$ if $A$ is non-empty and fails if $A=\varnothing$. So property
$P_N$ says exactly that $A$ is a ruler of span $N$, and the two minima are taken over the same family. For $N=0$ the only
non-empty subset of $\{0\}$ is $\{0\}$, so $F(0)=1$.
\end{proof}

The value of $F(0)/\sqrt0$, which Lean sets equal to $0$ by convention, has no influence on the limit.

\begin{rem}[The unrestricted problem]\label{rem:reduction-unrestricted}
The marks must lie in $\{0,\dots,N\}$. If they may lie anywhere in $\Z$, one obtains the \emph{difference bases} studied by
R\'edei and R\'enyi~\cite{redeirenyi}. The least number $D(N)$ of elements of a set $A\subset\Z$ with
$\{1,\dots,N\}\subseteq A-A$ satisfies $D(N)\le F(N)$, and $D(N)/\sqrt N$ also has a limit. The measures to compare with are then those
on the whole line whose autocorrelation dominates $\Leb|_{[-1,1]}$, without any condition on the support. This is a different
extremal problem, and its value is not determined here. Theorem~\ref{thm:main} gives $\lim D(N)/\sqrt N\le\mref$.
\end{rem}

\subsection{Feasible measures}\label{sec:reduction-feasible}

In this paper a \emph{measure} is a finite positive Borel measure on $\R$, unless we say that it is signed. The mass of $\mu$ is
$\mass\mu=\mu(\R)$, $\delta_x$ is the unit mass at $x$ and $\Leb$ is Lebesgue measure. For measures $\mu,\nu$ let
\begin{equation}\label{eq:reduction-ac}
 (\mu\ac\nu)(E)=(\mu\otimes\nu)\bigl(\{(x,y)\in\R^2:\ y-x\in E\}\bigr)\qquad(E\subseteq\R\text{ Borel}).
\end{equation}
Thus $\mu\ac\mu$ is the distribution of the difference of two points taken independently from $\mu$, and
$\mass{\mu\ac\nu}=\mass\mu\,\mass\nu$. For measures with densities $f$ and $g$, $\mu\ac\nu$ has the density
$(f\ac g)(t)=\int_\R f(x)\,g(x+t)\dd x$.

\begin{defn}\label{defn:feasible}
A finite positive Borel measure $\mu$ on $\R$ is \emph{feasible} if
\[
 \mu(\R\setminus[0,1])=0\qquad\text{and}\qquad (\mu\ac\mu)(E)\ \ge\ \Leb\bigl(E\cap[-1,1]\bigr)\quad\text{for every Borel set }E\subseteq\R .
\]
We write the second condition as $\mu\ac\mu\ge\Leb|_{[-1,1]}$.
\end{defn}

No regularity is required. The measure may have atoms, also at $0$ and at $1$, and a singular continuous part. The word
\emph{admissible} is used as a synonym of feasible.

\begin{lem}\label{lem:reduction-elementary}
Let $\mu$ be a measure with $\mu(\R\setminus[0,1])=0$.
\begin{enumerate}[label=(\alph*)]
\item $\mu\ac\mu$ is invariant under $t\mapsto-t$. Hence $\mu$ is feasible as soon as $(\mu\ac\mu)(E)\ge\Leb(E)$ for every Borel
 $E\subseteq(0,1]$.
\item Let $\mu'$ be the image of $\mu$ under $x\mapsto1-x$. Then $\mu'\ac\mu'=\mu\ac\mu$ and $\mass{\mu'}=\mass\mu$. So $\mu'$ is
 feasible if and only if $\mu$ is.
\item Let $\mu=a\delta_0+h\dd x$ with $a\ge0$ and $h\ge0$ bounded and measurable, $h=0$ off $(0,1]$. Then $\mu$ is feasible if
 and only if $a\,h(t)+(h\ac h)(t)\ge1$ for almost every $t\in(0,1]$.
\item If $\mu$ is feasible, then $\mass\mu\ge\sqrt2$. The measure $\delta_0+\Leb|_{[0,1]}$ is feasible and has mass $2$.
\end{enumerate}\status{paper}
\end{lem}
\begin{proof}
(a) The exchange $(x,y)\mapsto(y,x)$ preserves $\mu\otimes\mu$ and changes the sign of $y-x$. Split a Borel set $E$ into its parts
in $[-1,0)$, $\{0\}$, $(0,1]$ and the rest. Only the first and the third have positive Lebesgue measure inside $[-1,1]$, and the
first is the reflection of a subset of $(0,1]$.
(b) If $x'=1-x$ and $y'=1-y$, then $y'-x'=-(y-x)$, so $\mu'\ac\mu'$ is the reflection of $\mu\ac\mu$. Use (a).
(c) By bilinearity
$\mu\ac\mu=a^2\delta_0+a\,h(t)\dd t+a\,h(-t)\dd t+(h\ac h)(t)\dd t$. On $(0,1]$ this is the measure with density
$a\,h+h\ac h$, and (a) applies.
(d) $\mass\mu^2=\mass{\mu\ac\mu}\ge\Leb([-1,1])=2$. The example is (c) with $a=1$ and $h=\one_{(0,1]}$.
\end{proof}

\subsection{The reduction theorem}\label{sec:reduction-theorem}

\begin{prop}\label{prop:reduction}
The limit $c=\lim_{N\to\infty}F(N)/\sqrt N$ exists. There is a feasible measure of mass $c$, and every feasible measure has mass at
least $c$. In short,
\begin{equation}\label{eq:reduction-min}
 c=\min\{\mass\mu:\ \mu\text{ feasible}\}.
\end{equation}
\status{Lean: \id{Erdos170.erdos170}, \id{Erdos170.erdos170.minimum}}
\end{prop}

Two features of this statement carry the rest of the paper. The limit is over all $N$, not along a subsequence. And
\eqref{eq:reduction-min} refers to \emph{all} feasible measures in the sense of Definition~\ref{defn:feasible}. The later sections
prove that the right-hand side equals $\mref$; they never return to rulers.

\subsection{What Lean checks}\label{sec:reduction-lean}

Proposition~\ref{prop:reduction} consists of two theorems of the Lean development in the folder \file{lean/} of the package. The
listing gives the definitions and the two statements. The names are shortened: the full names of the two definitions are
\id{SparseRulers.Feasible} and \id{SparseRulers.Reference.feasibleMasses}, and the two theorems live in the namespace
\id{Erdos170}.

\begin{tcolorbox}[enhanced,colback=white,colframe=white,borderline north={0.45pt}{0pt}{ink},borderline south={0.35pt}{0pt}{ink!55},boxrule=0pt,arc=0pt,
 left=24pt,right=4pt,top=5pt,bottom=5pt,before skip=9pt,after skip=9pt,fontupper=\footnotesize\ttfamily]
\leanline{1}{0}{def Feasible ($\mu$ : Measure $\R$) : Prop :=}
\leanline{2}{1}{$\mu$ (Icc (0:$\R$) 1)$^{\mathsf c}$ = 0 $\wedge$}
\leanline{3}{1}{volume.restrict (Icc (-1:$\R$) 1) $\le$ $\mu$.conv ($\mu$.map (fun x $\mapsto$ -x))}
\smallskip
\leanline{4}{0}{def feasibleMasses : Set $\R$ := \{x | $\exists$ $\mu$ : Measure $\R$, IsFiniteMeasure $\mu$ $\wedge$ Feasible $\mu$ $\wedge$}
\leanline{5}{1}{$\mu$.real (Set.Icc 0 1) = x\}}
\smallskip
\leanline{6}{0}{lemma erdos170 : Filter.Tendsto (fun N => F N / $\surd$N) Filter.atTop ($\mathcal N$ erdos170.answer)}
\smallskip
\leanline{7}{0}{theorem erdos170.minimum : IsLeast feasibleMasses erdos170.answer}
\end{tcolorbox}

We compare the listing with the text line by line.
\begin{description}[font=\normalfont\bfseries\color{ink},leftmargin=4.6em,style=sameline,labelwidth=4.1em,labelsep=.5em]
\item[Line 1.] \id{Measure} $\R$ is the type of countably additive functions on the Borel $\sigma$-algebra of $\R$ with values in
 $[0,\infty]$. So a measure is positive here. Finiteness is not required in this line; it is required in line~4.
\item[Line 2.] \id{Icc} $0$ $1$ is the closed interval $[0,1]$ and $^{\mathsf c}$ is the complement in $\R$. The line says
 $\mu(\R\setminus[0,1])=0$. The sign $\wedge$ is the conjunction of the two conditions.
\item[Line 3.] \id{volume} is Lebesgue measure, so the left-hand side is $\Leb|_{[-1,1]}$. In Mathlib \id{conv} is the additive
 convolution, that is, the image of a product measure under $(x,y)\mapsto x+y$, and \id{map} is the image of a measure under a
 function. The right-hand side is therefore the distribution of $x-y$ under $\mu\otimes\mu$, which is $\mu\ac\mu$ by
 Lemma~\ref{lem:reduction-elementary}(a). The order $\nu_1\le\nu_2$ between measures means $\nu_1(E)\le\nu_2(E)$ for every
 Borel set $E$. Lines 1--3 are Definition~\ref{defn:feasible}, except for the finiteness of $\mu$.
\item[Lines 4, 5.] \id{Measure.real} gives the measure of a set as a real number. A finite measure that vanishes
 off $[0,1]$ satisfies $\mu([0,1])=\mass\mu$. So \id{feasibleMasses} is the set $\{\mass\mu:\mu\text{ feasible}\}$.
\item[Line 6.] \id{F} is the function of~\cite{fc}, that is, $F$ (Lemma~\ref{lem:reduction-fc}), and $\mathcal N\,x$ is the filter of
 neighbourhoods of $x$. The line says that $F(N)/\sqrt N$ tends to the real number \id{erdos170.answer} as $N\to\infty$ through all
 natural numbers. This is the statement~\eqref{eq:reduction-target} of~\cite{fc} with that number in the place of the question mark.
\item[Line 7.] \id{IsLeast} $S$ $x$ means that $x\in S$ and that $x\le s$ for all $s\in S$. So there is a feasible measure of mass
 \id{erdos170.answer}, and no feasible measure has smaller mass.
\end{description}

In this listing \id{erdos170.answer} is an explicit series with terms computed from integers, which comes from an
earlier edition of this work. Line~6 and the uniqueness of limits identify the number as $c$, and
line~7 is then~\eqref{eq:reduction-min}. The analytic proof obtains the value of $c$ from~\eqref{eq:reduction-min} alone.
In the formal proof, \id{erdos170.integral_limit} identifies the same limit by the unique solution of the three integral equations
(Section~\ref{sec:verification-lean}).

The kernel of Lean~4.36.0~\cite{lean} accepts both theorems, with Mathlib~\cite{mathlib} at a fixed revision. They depend on the three
standard axioms \id{propext}, \id{Classical.choice} and \id{Quot.sound}, and on no others. The compiled declarations have also been
replayed through the kernel and checked by the independent program Nanoda~\cite{nanoda}. Section~\ref{sec:verification-lean} describes these
checks and their assumptions, Section~\ref{sec:verification-commands} gives the command that repeats them, and Section~\ref{sec:verification-runs} records the runs.

\subsection{A check on the earlier signed series}\label{sec:prefix}

One can determine its first two signed digits without carrying out
any of the large finite searches. This gives a short, unconditional
test of the earlier definition. The separate method for arbitrary
precision is in Section~\ref{sec:digits}, and
Theorem~\ref{thm:regroup} gives a fast evaluation of this same series
in blocks of one or two terms. A sharper estimate for every scale
gives seven individual signs in Proposition~\ref{prop:asymmetric}.

\begin{prop}\label{prop:prefix}
In the notation of \file{Digits.lean}, let $u_n$ be \id{numerator n}
and $d_n=u_{n+1}-2u_n$. Then
\[
 1.56027794204<c<1.563,\qquad
 \lfloor100c\rfloor=156,\qquad
 (u_0,u_1,u_2)=(2,3,6),\qquad (d_0,d_1)=(-1,0).
\]
\status{Lean, \id{Erdos170.erdos170.prefix} and \id{Ruler170.Harmonic.next}}
\end{prop}
\begin{proof}
Leech's inequality at the rational frequency $\xi_0$ of
Section~\ref{sec:localization} gives
$c^2\ge 2-2\sin(\xi_0)/\xi_0>2.434467256422$.
For the numerical step \file{Frequency.lean} bounds
$\sin x$ at $x=\xi_0/4096$ by $x-x^3/6\pm x^5/100$ and uses the
double-angle identities. The finite witness in
Appendix~\ref{app:circle} gives $c\le10001341/6400000$.
These bounds and $\abs{u_n-2^n c}\le5/8$ force $u_1,u_2$ as stated.

Two possibilities remain for $u_0$. Work in the namespace
\id{SparseRulers.IntegerSeries}. Write $A_t$ for the value of
\id{coefficient} at $t$ and put
$k_t=\min\{3t,\lfloor t/\sqrt{A_t}\rfloor\}$. The end correction
in \id{coefficient_bounds} gives
\[
 1/\sqrt{A_{48}}
 \ \ge\ c-2\sqrt{95/48^3}
 \ >\ 1.56027794204-2(0.0294)>1.5 .
\]
Thus $k_{48}\ge72$. Also $k_{48}\le48c+6<120$ by
\id{Ruler170.cut_bounds}. For this last step the elementary ruler
$\{0,1,4,6\}$ already gives $c\le6/\sqrt7<2.3$.
The integer rule
$u_0=\lfloor(k_{48}+24)/48\rfloor$ gives $2$.
\end{proof}

\subsection{Outline of the proof of the reduction}\label{sec:reduction-outline}

Here is a proof of Proposition~\ref{prop:reduction}.
Appendix~\ref{app:all-spans} gives the details of Steps~1 and~3,
including a direct comparison for every large span. The Lean proof
uses the two estimates \eqref{eq:reduction-seed} and
\eqref{eq:reduction-transfer} separately.

\medskip\noindent\textbf{Step 1. Convergence over all spans.}
Let $A$ be a ruler of fixed span $s\ge1$. Choose a cyclic basis
$P\subset\{0,\ldots,q-1\}$ with $q$ just below $N/(s+1)$ and
$\abs P=(1+o(1))\sqrt q$, as in Lemma~\ref{lem:all-period}.
The marks $qA+P$ realize every distance $iq+r\le sq$, $0\le r<q$.
Use a digit difference $r$ or $r-q$ and request difference $i$
or $i+1$ in $A$, choosing zero for $r=0$. The remaining distances
form a single interval of length $N-sq$. A block at zero and
equally spaced marks at the right end cover it with at most
$2\sqrt{N-sq}+2$ further marks by division with remainder, as
in Lemma~\ref{lem:all-scalar}. Since $N-sq\sim N/(s+1)$ this proves
\begin{equation}\label{eq:reduction-seed}
 \frac{F(N)}{\sqrt N}\le\frac{\abs A+7}{\sqrt s}\qquad\text{for all }N\ge N_0(A).
\end{equation}
Put $c_0=\inf_{s\ge1}(F(s)+7)/\sqrt s$. By \eqref{eq:reduction-seed}
the limit superior is at most $c_0$. The definition gives
$F(N)/\sqrt N\ge c_0-7/\sqrt N$ for $N\ge1$. Thus the limit exists
and $c=c_0$.
This is the theorem of Erd\H os and G\'al~\cite{eg}.

\medskip\noindent\textbf{Step 2. From a ruler to a measure.} Let $A$ be a ruler of span $N\ge1$, put $\ell=1/(N+1)$ and
\begin{equation}\label{eq:reduction-muA}
 \mu_A=\frac1{\sqrt\ell}\sum_{a\in A}\Leb|_{[a\ell,(a+1)\ell]}+\sqrt\ell\,\delta_0+\frac1{\sqrt\ell}\,\Leb|_{[1-\ell,1]} .
\end{equation}
All three parts live on $[0,1]$, and $\mass{\mu_A}=(\abs A+2)\sqrt\ell=(\abs A+2)/\sqrt{N+1}$. We show that $\mu_A$ is feasible. Let
$\Lambda(s)=\max(1-\abs s,0)$. The product $\ac$ of $\Leb|_{[a\ell,(a+1)\ell]}$ and $\Leb|_{[a'\ell,(a'+1)\ell]}$ has the density
$\ell\,\Lambda(t/\ell-(a'-a))$. Hence $\mu_A\ac\mu_A$ has at least the density
$\sum_{a,a'\in A}\Lambda(t/\ell-(a'-a))$. Every integer $d$ with $\abs d\le N$ occurs among the differences $a'-a$, so this
is at least $\sum_{\abs d\le N}\Lambda(t/\ell-d)$. For $\abs t\le N\ell=1-\ell$ the integers $\abs d>N$ do not contribute to
$\sum_{d\in\Z}\Lambda(t/\ell-d)=1$, so the density is at least $1$ there. On $[1-\ell,1]$ the product of the second and the third part contributes
$\sqrt\ell\cdot\ell^{-1/2}\,\Leb|_{[1-\ell,1]}=\Leb|_{[1-\ell,1]}$, and its reflection covers $[-1,-1+\ell]$. So $\mu_A$ is feasible. Taking rulers
with $F(N)$ marks we get
\[
 \inf\{\mass\mu:\mu\text{ feasible}\}\ \le\ \lim_{N\to\infty}\frac{F(N)+2}{\sqrt{N+1}}\ =\ c .
\]

\medskip\noindent\textbf{Step 3. From a measure to a ruler.} The converse is the \emph{transfer theorem}: for every feasible $\mu$, every
$\varepsilon>0$ and every $L$ there are $N>L$ and a ruler $A$ of span $N$ with
\begin{equation}\label{eq:reduction-transfer}
 \abs A^2\le(\mass\mu^2+\varepsilon)\,N .
\end{equation}
Since the limit exists along all $N$, \eqref{eq:reduction-transfer} gives $c\le\mass\mu$ for every feasible $\mu$, and with Step~2
$c=\inf\{\mass\mu:\mu\text{ feasible}\}$. Here are the quantitative choices in
\id{SparseRulers.feasible_to_rulers}. Put $M=\mass\mu$ and choose $s>0$
so small that $(M+s+6\sqrt{7s})^2<M^2+\varepsilon$. Choose an integer
$D>2$ with $2/D^2\le s$ and then a sufficiently large prime $q$.
\begin{enumerate}[label=(\roman*)]
\item Set $t=q^3$, $k=(D^2-1)t$ and $n=k+t$. Use the \emph{overlapping}
windows
\[
 W_i=\{x\in[0,1]:\ \lfloor kx\rfloor\le i<\lfloor kx\rfloor+t\},
 \qquad 0\le i<n .
\]
Each point belongs to $t$ windows, even at $x=1$. Keep the indices
independently with probabilities $p_i=(D/q)\mu(W_i)\le P=DM/q<1$.
For $d\in I=\{1,\ldots,k-t\}$ the lemma \id{MeasureGrid.window_masses}
gives
\[
 \sum_{i=0}^{n-d-1}p_i p_{i+d}
 \ \ge\ (D/q)^2\,t(t-1)/k\ \ge\ q+\Delta,
 \qquad \Delta=q/(2D^2).
\]
In particular a large atom creates no problem in sampling.
\item The lemma \id{MatchingSample.select_rows} supplies a single set
$B$ and a set $J\subseteq I$ such that at each distance in $J$ there
are $q+1$ pairwise disjoint pairs in $B$. For $K=(M+s)/s$ they obey
\[
 \frac{\abs B}{Dq^2}+K\frac{\abs I-\abs J}n
 \le M+K\Bigl(\frac{12nP^2}{\Delta^2}+\frac{2nP^3}{\Delta}\Bigr)
 \le M+s .
\]
The two error terms are $O_{D,M}(1/q)$. Hence
$\abs B/\sqrt{nq}\le M+s$ and $1-\abs J/n\le s+2/D^2\le2s$.
Disjointness is needed within each distance, without any requirement
that the pairs for different distances be disjoint.
\item Attach to each window in $B$ a subspace of a finite vector space $G$ over the field with $q$ elements. The $q+1$ pairs for one
 distance correspond to the $q+1$ lines of a plane. A random linear map makes one choice of subspaces work for almost all distances at
 the same time, and produces a set in $\Z\times G$ with nearly the optimal number of elements.
\item Replace the cyclic coordinates of $G$ one after the other by integers. Carries are handled by a digit set in which, up to a small
 proportion of residues, the outgoing carry does not depend on the incoming one.
\item Cover the few remaining bands of distances with extra marks.
In \id{rulers_of_matchings} the two additional fractions lost are at
most $(q+1)/(q(q-1))+(q+1)/q^3\le4/q$. Take $5/q\le s$. With
$e=3s$ the resulting bound uses the strict inequality
\[
 \Bigl(M+s+6\sqrt{2e+5/n}\Bigr)^2
 \le (M+s+6\sqrt{7s})^2 < M^2+\varepsilon .
\]
\end{enumerate}
The prime precedes the choice of the vector space, which in turn
precedes the lengths of the digit sets. These last choices allow
the span to exceed any given $L$. Step~1 is what makes this enough
for the limit over all spans.

\medskip\noindent\textbf{Step 4. Attainment of the infimum.} Let $\mu_n$ be feasible with $\mass{\mu_n}\to c$. These are positive measures of bounded
mass on the compact interval $[0,1]$, so after passing to a subsequence $\mu_n\to\mu$ weakly, where $\mu$ is a measure on $[0,1]$.
Testing with the constant function gives $\mass\mu=c$. The products
$\mu_n\otimes\mu_n$ converge weakly to $\mu\otimes\mu$ on $[0,1]^2$, because sums of products of continuous functions are uniformly dense in
$C([0,1]^2)$. So $\mu_n\ac\mu_n\to\mu\ac\mu$ weakly on $[-1,1]$. For a compact set $K$ the portmanteau theorem gives
\[
 (\mu\ac\mu)(K)\ \ge\ \limsup_{n\to\infty}\,(\mu_n\ac\mu_n)(K)\ \ge\ \Leb(K\cap[-1,1]).
\]
For a Borel set $E\subseteq[-1,1]$ take the supremum over compact $K\subseteq E$; by the inner regularity of Lebesgue measure
$(\mu\ac\mu)(E)\ge\Leb(E)$. So $\mu$ is feasible with $\mass\mu=c$.

\medskip\noindent\textbf{Credits.} The comparison of difference bases with positive measures goes back to R\'edei and
R\'enyi~\cite{redeirenyi} and to Erd\H os and G\'al~\cite{eg}. Chen and Gu~\cite[Prop.~5.2]{chengu} formulate the extremal problem on the right of
\eqref{eq:reduction-min}, for squared masses and for the same class of measures, and prove that it bounds the ruler problem from below (the
conclusion of Step~2). The transfer theorem of Step~3 and the identity \eqref{eq:reduction-min}, with an attained minimum, are
Theorems~1.1 and~5.1 of an anonymous manuscript~\cite{anon} first submitted on 27 November 2026. Eriksson~\cite[Thm.~1.2 and Cor.~1.3]{erik} gave a different
construction with the same conclusion in a manuscript dated 30 November 2026. The Lean files for Steps 1--3 are
the listings printed in~\cite{anon}, ported to the version of Lean used here. The formal proof of Step~4 and the formal identification
with the statement of~\cite{fc} belong to the present development.

\begin{rem}\label{rem:reduction-eg}
As noted in~\cite[p.~7]{anon}, equation~(2) of~\cite[pp.~1156--1157]{eg} sets
$M=N-(n+1)m$, so $N-M+1=(n+1)m+1$. The display after~(5) uses $nm+1$
instead. The tail to be covered beyond $nm$ thus has $M+m$ distances.
Step~1 covers the full tail independently.
\end{rem}

\providecommand{\Win}{\mathcal W}            
\section{The reference measure}\label{sec:reference}

In this section we define the number $\mref$ and the measure $\muref$, and we prove that $\muref$ is feasible. The definition
uses two scalars and two functions of one variable. It involves no ruler, limit or minimization.
An explicit window selects one solution of the system. The proofs that need estimates are in
Appendix~\ref{app:reference}.

\subsection{Three equations}\label{sec:reference-equations}

Let $a>0$ and $0<s<\tfrac12$, and let $f:[s,1]\to\R$ be continuous. We extend $f$ by $0$ to $\R$ and write
$(f\ac f)(t)=\int f(x)f(x+t)\dd x$; for $t\ge0$ the integral runs over $s\le x\le1-t$ and is $0$ if $1-t<s$. Consider the conditions
\begin{align}
 &a\,f(t)+(f\ac f)(t)=1\quad(s\le t\le1),\qquad f(s)=0,\label{eq:reference-E1}\\
 &a\,v(x)+\int_s^1v(t)\,\bigl[f(x-t)+f(x+t)\bigr]\dd t=1\quad(s\le x\le1),\label{eq:reference-E2}\\
 &\int_s^1v(t)f(t)\dd t=1.\label{eq:reference-E3}
\end{align}
The unknowns are $a$, $s$, $f$ and a bounded Borel function $v$ on $[s,1]$. For given $(a,s,f)$, \eqref{eq:reference-E2} is a linear equation for $v$.

The equations have a simple meaning. The measure $\mu=a\delta_0+f\dd x$ satisfies
\begin{equation}\label{eq:reference-muac}
 \mu\ac\mu=a^2\delta_0+\bigl[a\,f(t)+a\,f(-t)+(f\ac f)(t)\bigr]\dd t .
\end{equation}
So \eqref{eq:reference-E1} says that $\mu\ac\mu$ has density exactly $1$ on $s\le\abs t\le1$: there is no waste there. The number $s$ is a free
boundary, and the solutions of \eqref{eq:reference-E1} form a one-parameter family. The left side of \eqref{eq:reference-E2} is the transpose of
the linearization of $f\mapsto af+f\ac f$, applied to $v$; thus $v$ is a Lagrange multiplier. Condition \eqref{eq:reference-E3} says
that the mass $a+\int f$ is stationary along the family (see \eqref{eq:reference-convexity} below).

\subsection{Existence and uniqueness in an explicit window}\label{sec:reference-theorem}

Let $f^0:[0,1]\to\R$ be the comparison function
\begin{equation}\label{eq:reference-h0}
\begin{gathered}
 f^0(t)=0\ \text{ for }0\le t<0.1602,\qquad f^0(t)=1.5959\ \text{ for }0.8398<t\le1,\\
 f^0(t)=1.11+0.928\,u-0.352\,u^2-0.149\,u^3+0.05\,u^4+0.009\,u^5\ \text{ for }0.1602\le t\le0.8398,
\end{gathered}
\end{equation}
where $u=3t-\frac32$.
It is a rough approximation of the solution and has no other role. Let $\Win$ be the set of all triples $(a,s,f)$ such that
\begin{equation}\label{eq:reference-window}
 \abs{a-0.6266}\le0.017,\qquad 0.160103\le s\le0.160297,\qquad \sup_{0\le t\le1}\abs{f(t)-f^0(t)}\le0.017,
\end{equation}
where $f$ is continuous on $[s,1]$ and extended by $0$ to $[0,s)$. This is the window \eqref{eq:intro-window} of Theorem~\ref{thm:main}.

\begin{thm}[The reference solution]\label{thm:reference}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item There is exactly one triple $(\aref,\bref,h)\in\Win$ for which \eqref{eq:reference-E1} holds and \eqref{eq:reference-E2} has a
 bounded Borel solution $v=w$ that satisfies \eqref{eq:reference-E3}. The function $w$ is unique, and it is continuous on $[\bref,1]$.
\item $h>0$ on $(\bref,1]$, $h=1/\aref$ on $[1-\bref,1]$, and $w>0$ on $[\bref,1]$.
\item With $\mref:=\aref+\int_{\bref}^1h(x)\dd x$ one has
\begin{equation}\label{eq:reference-enclosures}
\begin{aligned}
 \abs{\aref-0.6266007736100923862551236322077038}&<8.5\cdot10^{-34},\\
 \abs{\bref-0.160197160517235491630022977709941}&<1.6\cdot10^{-33},\\
 \abs{\mref-1.5610178211032992034381358678503554035819193}&<3.2\cdot10^{-43},\\
 \abs{\mref^2-2.43677663780209183593473984689836487345132}&<1.3\cdot10^{-42}.
\end{aligned}
\end{equation}
\item \textup{(Strict minimality.)} For every $s\in[0.160103,0.160297]$ there is exactly one pair $(a_s,f_s)$ with $(a_s,s,f_s)\in\Win$
 and \eqref{eq:reference-E1}. The function $s\mapsto a_s$ is continuous and strictly decreasing, and
\begin{equation}\label{eq:reference-convexity}
 a_s+\int_s^1f_s\ \ge\ \mref+1.179\,(a_s-\aref)^2 .
\end{equation}
\end{enumerate}
\status{Lean for (i)--(iii); paper + Certificates~\ref{cert:reference-residuals}--\ref{cert:reference-window}, Appendix~\ref{app:reference}}
\end{thm}

\begin{proof}[Idea of the proof]
An explicit piecewise polynomial approximation of the solution is given as a list of decimal numbers. Its residuals in the three
equations are computed exactly. The inverse of the linearization $f\mapsto af+S_hf$ and of its transpose are bounded rigorously, uniformly
for $\abs{s-\bref}\le10^{-4}$. A contraction argument then gives, for each fixed $s$, one solution $(a_s,f_s)$ of
\eqref{eq:reference-E1}. An exact identity for the difference of the masses of two solutions shows that the mass is a strictly convex function of $a_s$, with
derivative $1-\int v_sf_s$. This derivative is strictly monotone and changes sign, so \eqref{eq:reference-E3} has exactly one
solution. The size of the residuals gives \eqref{eq:reference-enclosures}. The complete statement is an a posteriori criterion,
Theorem~\ref{thm:reference-criterion}; Section~\ref{app:reference-proof} derives Theorem~\ref{thm:reference} from it.
\end{proof}

There are two proofs. Lean proves (i)--(iii) as printed, with the four enclosures and without external numerical hypotheses
(\id{Erdos170.Article.reference}). It also proves (iv), with the constant $0.45$ in \eqref{eq:reference-convexity}
(\id{Erdos170.Article.branch}). The analytic proof in Appendix~\ref{app:reference} gives all four parts, with the constant $1.179$.

\begin{defn}[Reference measure]\label{defn:reference}
From now on $\aref$, $\bref$, $h$ and $w$ denote the objects of Theorem~\ref{thm:reference}; when it is useful to stress that $h$ is
the exact solution we write $h_*$. We extend $h$ and $w$ by $0$ outside $[\bref,1]$. The \emph{reference measure} is
\[
 \muref:=\aref\,\delta_0+h(x)\dd x .
\]
\end{defn}

\begin{defn}[The constant]\label{defn:mstar}
$\displaystyle \mref:=\mass{\muref}=\aref+\int_{\bref}^1h(x)\dd x .$
\end{defn}

The definition does not involve any approximation: the decimals in \eqref{eq:reference-h0} and \eqref{eq:reference-window} only say which
solution is meant, and any smaller window that still contains the solution defines the same number. The number
$\Mbound:=2.43677664$ will serve as an upper bound for the squared mass of a competitor. By \eqref{eq:reference-enclosures}
\begin{equation}\label{eq:reference-Theta}
 \mref^2<\Mbound=2.43677664,\qquad \Mbound-\mref^2>2.19\cdot10^{-9}.
\end{equation}

\begin{figure}[ht]
\centering\small
\begin{tikzpicture}[x=52mm,y=24mm,>=stealth]
 \draw[ink!35] (0,1) -- (1.02,1);
 \draw[->] (0,0) -- (1.08,0) node[right]{$t$};
 \draw[->] (0,0) -- (0,1.78);
 \foreach \y in {0.5,1,1.5} \draw (0,\y) -- (-0.015,\y) node[left]{$\y$};
 \draw (0.1602,0) -- (0.1602,-0.03) node[below]{$\bref$};
 \draw (0.8398,0) -- (0.8398,-0.03) node[below]{$1-\bref$};
 \draw (1,0) -- (1,-0.03) node[below]{$1$};
 \draw[ink,very thick] (0,0) -- (0.1602,0);
 \draw[graphite,very thick,dashed] (0.8398,0) -- (1,0);
 \draw[ink,very thick] plot[smooth] coordinates {(0.1602,0.0000) (0.187,0.0851) (0.215,0.1735) (0.242,0.2644) (0.269,0.3570) (0.296,0.4506) (0.323,0.5445) (0.350,0.6378) (0.378,0.7299) (0.405,0.8200) (0.432,0.9074) (0.459,0.9915) (0.486,1.0716) (0.514,1.1473) (0.541,1.2181) (0.568,1.2835) (0.595,1.3431) (0.622,1.3967) (0.650,1.4441) (0.677,1.4850) (0.704,1.5194) (0.731,1.5474) (0.758,1.5689) (0.785,1.5841) (0.813,1.5930) (0.840,1.5959)} -- (1,1.5959);
 \draw[graphite,very thick,dashed] plot[smooth] coordinates {(0.000,1.2583) (0.025,1.2244) (0.051,1.1877) (0.076,1.1482) (0.102,1.1060) (0.127,1.0614) (0.153,1.0143) (0.178,0.9650) (0.204,0.9139) (0.229,0.8611) (0.254,0.8073) (0.280,0.7526) (0.305,0.6976) (0.331,0.6426) (0.356,0.5880) (0.382,0.5341) (0.407,0.4815) (0.433,0.4303) (0.458,0.3809) (0.484,0.3337) (0.509,0.2889) (0.534,0.2468) (0.560,0.2076) (0.585,0.1715) (0.611,0.1386) (0.636,0.1092) (0.662,0.0832) (0.687,0.0607) (0.713,0.0419) (0.738,0.0266) (0.763,0.0148) (0.789,0.0065) (0.814,0.0016) (0.8398,0.0000)};
 \node[ink] at (0.62,1.55) {$h$};
 \node[graphite] at (0.48,0.18) {$\phi$};
\end{tikzpicture}\hfill
\begin{tikzpicture}[x=52mm,y=24mm,>=stealth]
 \draw[ink!35] (0,1) -- (1.26,1);
 \draw[->] (0,0) -- (1.32,0) node[right]{$x$};
 \draw[->] (0,0) -- (0,1.78);
 \foreach \y in {0.5,1,1.5} \draw (0,\y) -- (-0.015,\y) node[left]{$\y$};
 \draw (0.1602,0) -- (0.1602,-0.03) node[below]{$\bref$};
 \draw (1,0) -- (1,-0.03) node[below]{$1$};
 \draw[ink,very thick] (0,0) -- (0.1602,0);
 \draw[ink!50,densely dotted] (0.1602,0) -- (0.1602,0.1619);
 \draw[ink,very thick] plot[smooth] coordinates {(0.1602,0.1619) (0.189,0.2220) (0.218,0.2890) (0.247,0.3619) (0.276,0.4395) (0.305,0.5209) (0.334,0.6047) (0.363,0.6892) (0.392,0.7730) (0.421,0.8545) (0.450,0.9326) (0.479,1.0058) (0.508,1.0730) (0.537,1.1330) (0.566,1.1849) (0.595,1.2278) (0.624,1.2610) (0.652,1.2839) (0.681,1.2961) (0.710,1.2975) (0.739,1.2882) (0.768,1.2682) (0.797,1.2381) (0.826,1.1982) (0.840,1.1759)};
 \draw[ink,very thick] plot[smooth] coordinates {(0.840,1.1759) (0.855,1.1435) (0.884,1.0783) (0.913,1.0090) (0.942,0.9360) (0.971,0.8596) (1.000,0.7805) (1.031,0.6940) (1.062,0.6057) (1.092,0.5163) (1.123,0.4267) (1.154,0.3374) (1.185,0.2609) (1.215,0.1940) (1.246,0.1355) (1.250,0.1288)};
 \draw[graphite,very thick,dashed] plot[smooth] coordinates {(0.000,1.0000) (0.015,0.9991) (0.029,0.9965) (0.044,0.9921) (0.058,0.9860) (0.073,0.9783) (0.087,0.9689) (0.102,0.9579) (0.117,0.9453) (0.131,0.9312) (0.146,0.9156) (0.1602,0.8985)};
 \draw[graphite,very thick,dashed] (0.1602,1) -- (1.25,1);
 \draw (1.25,0) -- (1.25,-0.03) node[below]{$1.25$};
 \draw[ink,fill=white,line width=.6pt] (0.1602,0) circle[radius=1.65pt];
 \fill[ink] (0.1602,0.1619) circle[radius=1.65pt];
 \draw[graphite,fill=white,line width=.6pt] (0.1602,0.8985) circle[radius=1.65pt];
 \fill[graphite] (0.1602,1) circle[radius=1.65pt];
 \node[ink] at (0.38,0.52) {$W$};
 \node[graphite] at (0.42,1.12) {$\U$};
\end{tikzpicture}
\caption{Left: $h$ and $\phi=h\ac h$ on $[0,1]$; on $[\bref,1]$ one has $\aref h+\phi=1$, and $\phi\ge1$ on $[0,\bref]$. Right: the dual function $W$ and
$\U=W\conv\muref$ on $[0,1.25]$; $\U$ equals $1$ at $0$ and on $[\bref,\infty)$ and jumps by $\aref w(\bref)=0.1014\ldots$ at $\bref$. The graphs
are illustrations and are not used in any proof.}
\label{fig:reference}
\end{figure}

\subsection{Feasibility and the upper bound}\label{sec:reference-feasible}

Put
\begin{equation}\label{eq:reference-phi}
 \phi:=h\ac h,\qquad \sigma_a:=(\phi-1)\,\one_{(-\bref,\bref)} .
\end{equation}
The function $\phi$ is even and continuous and vanishes for $\abs t\ge1-\bref$. By \eqref{eq:reference-E1} and $h(\bref)=0$ we have
$\aref h+\phi=1$ on $[\bref,1]$ and $\phi(\bref)=1$.

\begin{lem}[Monotonicity from the first equation]\label{lem:profile}
Let $a>0$, $0<b<1/2$ and let $f$ be continuous and nonnegative on $[b,1]$,
zero elsewhere. Suppose $f(b)=0$, $af+f\ac f=1$ on $[b,1]$ and
$1-2b<2a^2$. Then $f$ is nondecreasing on $(-\infty,1]$ and
$(f\ac f)(t)\ge1$ for $0\le t\le b$.
\status{Lean, \id{Ruler170.Profile.monotone} and \id{phi_lower}}
\end{lem}
\begin{proof}
First, $0\le f\le1/a$. Suppose $b\le x<y\le1$ and $f(x)>f(y)$.
The compact set $\{z\in[b,y]: f(z)\ge f(x)\}$ has a first point $u$ and
a last point $v$, with $b<u\le v<y$. Write $\epsilon=\min(u-b,y-v)>0$.
Choose $0<d\le\epsilon$ so that $f(b+d)$ is the maximum of $f$ on
$[b,b+\epsilon]$. Such a choice is possible even if the maximum is zero,
in which case take $d=\epsilon$.

On $[b,1-d]$ let $D(p)=f(p+d)-f(p)$. Since $D(u-d)>0$ and $D(v)<0$,
there are $s,t$ with $D(s)=\max D=M>0$ and $D(t)=\min D=m<0$.
For $b\le z\le1-b$ we have
\[
 m\le H(z):=f(z)-f(z-d)\le M.
\]
Indeed, if $z-d\ge b$ this is the bound on $D(z-d)$. Otherwise
$0\le H(z)=f(z)\le f(b+d)=D(b)$. This is where the choice of step is used.

Subtract the equations at $p$ and $p+d$. Translating the variable in the
second autocorrelation gives
\[
 aD(p)=\int_b^{1-b} H(z)f(z+p)\dd z,\qquad b\le p\le1-d.
\]
The lower endpoint works because both terms of $H$ vanish below $b$,
and the upper one because $p\ge b$. Divide the identities at $s$ and $t$
by $M$ and $m$ respectively and add them. Pointwise,
\[
 \frac{H(z)f(z+s)}{M}+\frac{H(z)f(z+t)}{m}\le\frac1a .
\]
For $H(z)\ge0$ the first term is at most $f(z+s)$ and the second is
nonpositive. For $H(z)\le0$ the roles are reversed. Integration gives
$2a\le(1-2b)/a$, a contradiction.

Finally, for $0\le t\le b$ we have $f(y-t)\ge f(y-b)$ whenever $y\le1$.
Multiplication by $f(y)$ and integration give
$(f\ac f)(t)\ge(f\ac f)(b)=1$.
\end{proof}

All triples in the window satisfy the width inequality, since
$1-2(0.160103)<2(0.6096)^2$. Thus feasibility needs no numerical
derivative estimate once a nonnegative solution of the first equation
in the window is known. The next proposition also records strict slack
at short distances. It follows from the equation alone, and a certified
derivative bound gives its size.

\begin{prop}[The reference measure is feasible]\label{prop:feasible}
One has $\phi(t)>1$ for $\abs t<\bref$ and, as measures on $\R$,
\begin{equation}\label{eq:reference-exactwaste}
 \muref\ac\muref=\aref^2\delta_0+\Leb|_{[-1,1]}+\sigma_a\dd x\ \ge\ \Leb|_{[-1,1]} .
\end{equation}
Hence $\muref$ is feasible, and its mass is $\mref$.
\status{Lean, \id{Erdos170.Article.feasible}. Direct proof below}
\end{prop}
\begin{proof}
The measure $\muref$ is finite, positive (Theorem~\ref{thm:reference}(ii)) and vanishes outside $[0,1]$.
Lemma~\ref{lem:profile} gives $\phi\ge1$ for $\abs t\le\bref$ by symmetry.

\emph{Strict slack from the equation alone.} Write $\phi(t)=\int h(z-t)h(z)\dd z$, and recall that $h$ is nondecreasing on
$(-\infty,1]$. First, $h>0$ on $(\bref,1]$. Otherwise let $r>\bref$ be the last zero of $h$ in $[\bref,1]$. Then $h=0$ on $(-\infty,r]$, and
$r<1-\bref$ because $h=1/\aref$ on $[1-\bref,1]$. The first equation at $\bref$ and at $r$ gives $\phi(\bref)=\phi(r)=1$. But
\[
 \phi(\bref)-\phi(r)=\int\bigl[h(z-\bref)-h(z-r)\bigr]h(z)\dd z>0,
\]
since the integrand is nonnegative, and positive for $r+\bref<z<\min(2r,1)$. This is a contradiction. Now let $0\le t<\bref$. Then
\[
 \phi(t)-\phi(\bref)=\int\bigl[h(z-t)-h(z-\bref)\bigr]h(z)\dd z>0,
\]
since the integrand is nonnegative, and positive for $\bref+t<z<2\bref$. As $\phi(\bref)=1$ and $\phi$ is even, $\phi>1$ on $(-\bref,\bref)$.

\emph{Its size.} On $(0,\bref)$ the function $\phi$ is
differentiable and $-1.918971\le\phi'\le-1.273468$ (Table~\ref{tab:reference-values}, certified). Since $\phi(\bref)=1$ and $\phi$ is even and continuous,
this proves $\phi>1$ on $(-\bref,\bref)$ a second time, with explicit linear bounds.

\emph{The autocorrelation.} In \eqref{eq:reference-muac} with $(a,f)=(\aref,h)$ the density is
$\phi(t)$ if $0<\abs t<\bref$, since $h(\pm t)=0$ there; it is $\aref h(\abs t)+\phi(t)=1$ if $\bref\le\abs t\le1$, end points included; and
it is $0$ if $\abs t>1$. This is the equality in \eqref{eq:reference-exactwaste}. At $t=0$ the left side has in addition the positive atom $\aref^2\delta_0$, while
Lebesgue measure has no atom. Therefore $(\muref\ac\muref)(E)\ge\Leb(E\cap[-1,1])$ for every Borel set $E$, which is
Definition~\ref{defn:feasible}.
\end{proof}

\begin{cor}\label{cor:upper}
$c=\lim_{N\to\infty}F(N)/\sqrt N\le\mref$. \status{Lean, \id{Erdos170.Article.minimum}}
\end{cor}
\begin{proof}
By Proposition~\ref{prop:reduction}, $c$ is the least mass of a feasible measure, and $\muref$ is feasible of mass $\mref$.
\end{proof}

The rest of the paper proves the opposite inequality: every feasible measure has mass at least $\mref$. The waste of $\muref$ is
$\aref^2\delta_0+\sigma_a\dd x$. It is concentrated on $(-\bref,\bref)$, and comparing the masses in \eqref{eq:reference-exactwaste} gives
\begin{equation}\label{eq:reference-mass2}
 \mref^2=2+\aref^2+2\int_0^{\bref}(\phi(t)-1)\dd t .
\end{equation}

\subsection{The dual function \texorpdfstring{$W$}{W}, the function \texorpdfstring{$\U$}{U} and the direction \texorpdfstring{$p$}{p}}\label{sec:reference-dual}

The proof of the lower bound uses three more functions that are attached to $\muref$.

\paragraph{The dual function on the whole line.}
Let $W$ be the even function on $\R$ with $W=0$ on $(-\bref,\bref)$, $W=w$ on $[\bref,1]$, and
\begin{equation}\label{eq:reference-Wrec}
 \aref W(x)+\int_{\bref}^1h(y)\,W(x-y)\dd y=1\qquad(x\ge\bref).
\end{equation}
For $\bref\le x\le1$, \eqref{eq:reference-Wrec} is \eqref{eq:reference-E2}, because
$\int h(y)W(x-y)\dd y=\int_{\bref}^1w(t)[h(x-t)+h(x+t)]\dd t$. For $x>1$ it defines $W(x)$: the integral only uses $W$ on $[x-1,x-\bref]$, so $W$ is
obtained on $(1,1+\bref]$, then on $(1+\bref,1+2\bref]$, and so on, and it is bounded on bounded sets. The
convolution of $W$ with the bounded function $h$ of compact support is continuous. So $W$ is continuous on
$[\bref,\infty)$; it jumps from $0$ to $w(\bref)$ at $\bref$. Set
\begin{equation}\label{eq:reference-U}
 \U:=W\conv\muref=\aref W+W\conv h .
\end{equation}
Then $\U=1$ on $[\bref,\infty)$ by \eqref{eq:reference-Wrec}. For $0\le x<\bref$ one has $W(x)=0$ and hence $\U(x)=\int_{\bref}^{1-x}w(t)h(t+x)\dd t$; so
\eqref{eq:reference-E3} says that $\U(0)=1$.

\paragraph{The direction $p$.}
For a bounded Borel function $g$ on $[\bref,1]$, extended by $0$, let $S_hg:=h\ac g+g\ac h$. The linear operator $g\mapsto\aref g+S_hg$ is invertible on the bounded Borel functions
on $[\bref,1]$ (Lemma~\ref{lem:reference-inverse}). Let $p$ be the solution of
\begin{equation}\label{eq:reference-p}
 \aref\,p+S_hp=-h\quad\text{on }[\bref,1],\qquad p:=0\ \text{ outside }[\bref,1].
\end{equation}
Differentiation of \eqref{eq:reference-E1} with respect to $a$ shows what $p$ means: it is the derivative of $f_s$ with respect to $a_s$ at the reference, at each
fixed point of $(\bref,1]$. This is motivation only; the proof uses \eqref{eq:reference-p}.

\begin{lem}[Identities of the reference]\label{lem:reference-identities}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $\U(x)=1$ for all $x\ge\bref$, and $\U(0)=1$.
\item $\displaystyle\int_{\bref}^1w=w(1)=\tfrac12\mref$.
\item $\displaystyle\lim_{x\uparrow\bref}\U(x)=1-\aref w(\bref)$.
\item $\U$ is differentiable at $0$ and $\U'(0)=0$.
\item $\int p=-1$, and $p=-1/\aref^2$ on $(1-\bref,1]$.
\end{enumerate}\status{paper}
\end{lem}
\begin{proof}
We write $\ip fg=\int_{\bref}^1fg$, $A g=\aref g+S_hg$ on $[\bref,1]$ and $A^Tv=\aref v+S_h^Tv$, where $S_h^Tv(x)=\int_{\bref}^1v(t)[h(x-t)+h(x+t)]\dd t$. By Fubini,
$\ip{v}{Ag}=\ip{A^Tv}{g}$. Equation \eqref{eq:reference-E2} says $A^Tw=1$, so
\begin{equation}\label{eq:reference-pairing}
 \ip w{Ag}=\int_{\bref}^1g\qquad\text{for all bounded Borel }g\text{ on }[\bref,1].
\end{equation}
Also $\ip wh=\U(0)=1$. The function $h$ is $C^1$ on $[\bref,1]$ and $h'(1-\bref)=0$ (Lemma~\ref{lem:reference-breaks}).

(i) was shown above. (iii) $W\conv h$ is continuous, $\U=W\conv h$ to the left of $\bref$ and $\U=\aref W+W\conv h=1$ at $\bref$.

(ii) On $[\bref,1]$, $Ah=\aref h+2\phi=2-\aref h$. With $g=h$ in \eqref{eq:reference-pairing} we get $2\int w-\aref=\int h$, that is, $\int w=\frac12\mref$. For
the second equality take $g(t)=t\,h'(t)$. Differentiating $\phi(t)=\int_{\bref}^{1-t}h(x)h(x+t)\dd x$ gives, for $\bref\le t\le1$,
\begin{equation}\label{eq:reference-phiprime}
 \phi'(t)=\int_{\bref}^{1-t}h(x)h'(x+t)\dd x-\frac{h(1-t)}{\aref}=-\int_{\bref}^{1-t}h'(x)h(x+t)\dd x ,
\end{equation}
where the second form comes from an integration by parts. Integrating the derivative of $x\,h(x)h(x+t)$ over $[\bref,1-t]$ we
find $\int xh'(x)h(x+t)\dd x+\int xh(x)h'(x+t)\dd x=\frac{(1-t)h(1-t)}{\aref}-\phi(t)$. Therefore
\[
 S_hg(t)=\frac{(1-t)h(1-t)}{\aref}-\phi(t)+t\Bigl(\phi'(t)+\frac{h(1-t)}{\aref}\Bigr)=\frac{h(1-t)}{\aref}-\phi(t)+t\,\phi'(t).
\]
As $\phi=1-\aref h$ and $\phi'=-\aref h'$ on $[\bref,1]$, this gives $Ag(t)=\frac{h(1-t)}{\aref}-1+\aref h(t)$. By
\eqref{eq:reference-E2} at $x=1$, $\int_{\bref}^1w(t)h(1-t)\dd t=1-\aref w(1)$. So \eqref{eq:reference-pairing} reads
\[
 \frac{1-\aref w(1)}{\aref}-\int w+\aref=\int_{\bref}^1t\,h'(t)\dd t=\frac1{\aref}-\int h ,
\]
that is, $w(1)+\int w=\aref+\int h=\mref$, and $w(1)=\frac12\mref$.

(iv) Take $g=h'$. By \eqref{eq:reference-phiprime}, $S_hh'(t)=\phi'(t)+\frac{h(1-t)}{\aref}-\phi'(t)=\frac{h(1-t)}{\aref}$, so
$\ip w{Ah'}=\aref\ip w{h'}+\frac{1-\aref w(1)}{\aref}$. By \eqref{eq:reference-pairing} this equals $\int h'=1/\aref$, hence $\ip w{h'}=w(1)/\aref$. For $0<x<\bref$,
$\U'(x)=\int_{\bref}^{1-x}w(t)h'(t+x)\dd t-\frac{w(1-x)}{\aref}$, which tends to $\ip w{h'}-w(1)/\aref=0$ as $x\downarrow0$. For $0<y<\bref$ we have
$\U(-y)=\int_{\bref}^1h(t)W(t+y)\dd t$. The function $W$ is continuous and piecewise $C^1$ on $[\bref,\infty)$, so the derivative with respect to $y$ tends to
$\int_{\bref}^1hw'=h(1)w(1)-\ip w{h'}=0$ as $y\downarrow0$. Both one-sided derivatives of $\U$ at $0$ exist by the mean value theorem and vanish.

(v) $\int p=\ip w{Ap}=-\ip wh=-1$ by \eqref{eq:reference-pairing}. If $1-\bref<t\le1$, then $S_hp(t)=0$, because $x\ge\bref$ and $x+t\le1$ are incompatible; so
$\aref p(t)=-h(t)=-1/\aref$.
\end{proof}

The next inequalities are used for the cluster and for the gap. They are certified in Appendix~\ref{app:reference} (Table~\ref{tab:reference-values}):
\begin{equation}\label{eq:reference-Uquad}
\begin{aligned}
 3.9537\,x^2&\le1-\U(x)\le4.1796\,x^2 &&(0\le x<\bref),\\
 3.8181\,x^2&\le1-\U(x)\le3.9317\,x^2 &&(-\bref<x\le0),\\
 1.6123\,(\bref-t)&\le\sigma_a(t)\le1.918971\,(\bref-t) &&(0<t<\bref).
\end{aligned}
\end{equation}
Table~\ref{tab:reference-values} also contains the values of $h,w,W,\phi,\U,p$ and of their one-sided derivatives at the break points that
later sections quote. The second linear object that depends on the reference, the response function $Y$, is defined in
Section~\ref{sec:identity} and enclosed in Appendix~\ref{app:auxiliary}.

\begin{rem}[Which facts are used later]\label{rem:reference-used}
The upper bound $c\le\mref$ uses Theorem~\ref{thm:reference}(i)--(iii) and Proposition~\ref{prop:feasible}. The lower bound uses in addition the functions $W,\U,p$,
Lemma~\ref{lem:reference-identities} and the certified values. It does \emph{not} use Theorem~\ref{thm:reference}(iv): that $\aref$ minimizes the mass within the
one-parameter family is a consequence of the main theorem, and we state it only because it explains \eqref{eq:reference-E3} and
because the same estimate proves uniqueness.
\end{rem}

\begin{rem}[The family beyond the window]\label{rem:reference-branch}
The argument of Appendix~\ref{app:reference} can be repeated around other values of $s$. We did so with $537$ overlapping windows
of half-width $10^{-4}$ that together cover $0.0879\le s\le0.192764$. The numbers $a_s$ with $s$ in this range fill an interval that contains
$[0.605910,0.661376]$. Neighbouring windows are joined by the uniqueness statement of Lemma~\ref{lem:reference-newton}, and in each window the mass is strictly
convex as a function of $a_s$. So it is strictly convex on the whole piece, and $\aref$ is its only stationary point there. The package contains this computation as a cross-check (group \texttt{reference}). The proofs do not use it.
\end{rem}

\providecommand{\fmu}{\widehat{\mu}}   
\providecommand{\waste}{\bar\sigma}    
\providecommand{\mur}{\mu^{\mathrm r}} 
\section{Localization of near-minimal measures}\label{sec:localization}

To prove $\mass{\mu}\ge\mref$ for every feasible $\mu$ one must first exclude measures that look nothing like
$\muref$. This section does that. It shows that a feasible measure whose mass is not already larger than $\mref$ is,
after at most one reflection, close to $\muref$ in a precise quantitative sense: it has a cluster of mass
between $0.6219$ and $0.6303$ and variance at most $1.63\cdot10^{-5}$ at the left end, almost no mass between the cluster and the point
$b=0.1601\ldots$, and an autocorrelation that exceeds Lebesgue measure very little at lags above $0.16$. The proof is a
finite computation: a tree of cases, each closed by the dual certificate of a linear programme. This section states the
result and explains the method. Appendix~\ref{app:localization} gives
the proofs and the verification procedures.
Appendix~\ref{app:finite-loc} reduces the input required by Lean to two
lists of at most $1062$ points each, with arbitrary nonnegative weights.

\subsection{The threshold on the squared mass, the waste and the reflection}\label{sec:loc-setting}

Let $\mu$ be feasible (Definition~\ref{defn:feasible}). Its autocorrelation $\mu\ac\mu$ is an even measure on
$[-1,1]$ of total mass $\mass{\mu}^2$, and feasibility says that
\begin{equation}\label{eq:loc-waste}
 \mu\ac\mu=\Leb|_{[-1,1]}+\sigma,\qquad \sigma\ge0\ \text{an even finite measure on }[-1,1].
\end{equation}
We call $\sigma$ the \emph{waste}. It is convenient to fold it: the \emph{two-sided waste} $\waste$ is the measure on
$[0,1]$ with $\waste(\{0\})=\sigma(\{0\})$ and $\waste(E)=2\sigma(E)$ for Borel $E\subset(0,1]$. Then
\begin{equation}\label{eq:loc-S}
 \mass{\mu}^2=2+S,\qquad S:=\waste([0,1]).
\end{equation}

\paragraph{Threshold.} The natural quantity is the \emph{squared} mass, because it is the total mass of $\mu\ac\mu$.
Fix
\[
 \Mbound:=2.43677664 .
\]
By Section~\ref{sec:digits}, $\mref<1.56101782110330$, hence $\mref^2<2.436776637803<\Mbound$; the margin
$\Mbound-\mref^2$ exceeds $2.19\cdot10^{-9}$. If $\mass{\mu}^2>\Mbound$, then $\mass{\mu}>\mref$ and there is nothing to
prove. A feasible $\mu$ with $\mass{\mu}^2\le\Mbound$ is called a \emph{competitor} in this section. The measure
$\muref$ is a competitor by Proposition~\ref{prop:feasible}.

\paragraph{Reflection.} Let $\mur$ be the image of $\mu$ under $x\mapsto1-x$. The map $(x,y)\mapsto y-x$ becomes
$(x,y)\mapsto x-y$, and $\mu\ac\mu$ is even; so $\mur\ac\mur=\mu\ac\mu$, and $\mur$ is feasible with the same mass and
the same waste. We may therefore replace $\mu$ by $\mur$ once. No statement can single out one of the two before this
choice is made, and the choice is made only at the start of the computation.

\subsection{The Localization Theorem}\label{sec:loc-theorem}

For real $\xi$ let
\begin{equation}\label{eq:loc-fourier}
 \fmu(\xi):=\int_{[0,1]}\ee^{\ii\xi(x-1/2)}\dd\mu(x),\qquad s(\xi):=\frac{2\sin\xi}{\xi},\quad s(0):=2 .
\end{equation}
Throughout, $\xi_0=4.493409457909064\ldots$ is the rational number $5059129290065581/2^{50}$. It is the binary64
number nearest to the first positive solution of $\tan x=x$; nothing below uses this property.

\begin{thm}[Localization]\label{thm:localization}
Let $\mu$ be feasible with $\mass{\mu}^2\le\Mbound$. Then $\mu$ or its reflection $\mur$, denoted again by $\mu$, has
the following property. There is an $\ell\in\{1,\dots,12\}$ such that some argument of $\fmu(\tfrac{15}2\xi_0)$ lies, modulo
$2\pi$, in the closed arc $I_\ell$ of Table~\ref{tab:loc-boxes}, and $\mu$ satisfies all inequalities of row~$\ell$ of
Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs} and~\ref{tab:loc-closeness}.
\status{paper + Certificates~\ref{cert:localization-chain}, \ref{cert:localization-ball} or \ref{cert:loc-bernstein}}
\end{thm}

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rcccccccccc@{}}
\toprule
 & arc $I_\ell$ of & centre & \multicolumn{2}{c}{$a_1=\mu([0,\cutp))$} & $10^{5}\Var\eta$ & $10^3\operatorname{mean}\eta$ &
 \multicolumn{2}{c}{$10^3\mu([0.05,v])\le$} & \multicolumn{2}{c}{$10^4\waste([t,1])\le$}\\
 \cmidrule(lr){4-5}\cmidrule(lr){8-9}\cmidrule(l){10-11}
$\ell$ & $\arg\fmu(\tfrac{15}2\xi_0)$ & $\bar x_\ell$ & $\ge$ & $\le$ & $\le$ & $\le$ & $v=0.16$ & $v=0.18$ & $t=0.16$ & $t=0.2$\\
\midrule
1 & $[2.0492,2.0658]$ & 0.00023 & 0.623249 & 0.629647 & 1.0334 & 0.547 & 2.550 & 3.039 & 5.114 & 2.108\\
2 & $[2.0657,2.0826]$ & 0.00058 & 0.622602 & 0.629991 & 1.3260 & 1.056 & 3.229 & 3.523 & 6.692 & 2.591\\
3 & $[2.0825,2.0996]$ & 0.00107 & 0.622461 & 0.630050 & 1.4007 & 1.565 & 3.405 & 3.602 & 6.394 & 2.662\\
4 & $[2.0995,2.1165]$ & 0.00157 & 0.622434 & 0.630029 & 1.4172 & 2.069 & 3.424 & 3.579 & 6.323 & 2.638\\
5 & $[2.1164,2.1400]$ & 0.00217 & 0.621922 & 0.630288 & 1.6212 & 2.776 & 4.008 & 4.031 & 7.149 & 3.001\\
6 & $[2.1399,2.1634]$ & 0.00286 & 0.621984 & 0.630215 & 1.6128 & 3.470 & 3.970 & 3.970 & 7.347 & 2.891\\
7 & $[2.1633,2.1869]$ & 0.00357 & 0.622184 & 0.630102 & 1.5848 & 4.161 & 3.805 & 3.805 & 6.476 & 2.690\\
8 & $[2.1868,2.2103]$ & 0.00426 & 0.622507 & 0.629920 & 1.5398 & 4.846 & 3.487 & 3.487 & 6.279 & 2.388\\
9 & $[2.2102,2.2337]$ & 0.00499 & 0.622924 & 0.629686 & 1.4662 & 5.530 & 3.088 & 3.088 & 5.523 & 2.055\\
10 & $[2.2336,2.2572]$ & 0.00565 & 0.623499 & 0.629360 & 1.3994 & 6.211 & 2.516 & 2.538 & 4.572 & 1.650\\
11 & $[2.2571,2.2806]$ & 0.00639 & 0.624390 & 0.628843 & 1.2734 & 6.871 & 1.656 & 1.656 & 2.639 & 1.040\\
12 & $[2.2805,2.3041]$ & 0.00704 & 0.625335 & 0.628171 & 1.1445 & 7.382 & 0.726 & 0.726 & 1.202 & 0.442\\
\midrule
all & $[2.0492,2.3041]$ & & 0.621922 & 0.630288 & 1.6212 & 7.382 & 4.008 & 4.031 & 7.347 & 3.001\\
\bottomrule
\end{tabular}
\caption{The twelve boxes. Here $\cutp=\frac1{20}$ and $\eta=\mu|_{[0,\cutp)}/a_1$. Every entry is rounded outward; the
exact arcs have binary64 end points and are consecutive, with common end points. The centre $\bar x_\ell$ is only the
point about which the second moment of the cluster is bounded (Appendix~\ref{app:loc-data}). The last row is the worst
case over the boxes.}\label{tab:loc-boxes}
\end{table}

A \emph{box} is a set of competitors. It is described by bounds for the argument and the modulus of
$\fmu(\xi)$ at up to eighty fixed frequencies $\xi$ and for the masses of some intervals. The twelve boxes differ mainly in the position of the cluster:
$\arg\fmu(\xi)$ moves with the centre of mass of $\mu$, and the coordinate $\xi=\frac{15}2\xi_0$ separates them. The theorem
does not claim that each box contains a feasible measure. In floating-point evaluation $\muref$ lies in box~1 and
satisfies all its inequalities. The other eleven boxes are what the relaxation described below could
not exclude; they have to be kept, and Theorem~\ref{thm:local} covers them.

\subsection{The identity behind the theorem}\label{sec:loc-identity}

Integrating $\cos(\xi t)$ against~\eqref{eq:loc-waste} gives, for every real $\xi$,
\begin{equation}\label{eq:loc-F}
 \abs{\fmu(\xi)}^2=s(\xi)+\int_{[0,1]}\cos(\xi t)\dd\waste(t).
\end{equation}
Subtract \eqref{eq:loc-F} at $\xi=\xi_0$ from the same identity at $\xi=0$. With $K_0:=2-s(\xi_0)$ this reads
\begin{equation}\label{eq:loc-L}
 \mass{\mu}^2-K_0=\abs{\fmu(\xi_0)}^2+\int_{[0,1]}(1-\cos\xi_0 t)\dd\waste(t).
\end{equation}
Both terms on the right are nonnegative, so $\mass{\mu}^2\ge K_0=2.43446725\ldots$, which is Leech's classical lower
bound~\cite{leech}. For a competitor the left side is at most
\[
 \varepsilon_0:=\Mbound-K_0<0.00230938358 .
\]
Hence two nonnegative quantities are both below $0.0024$. This has three consequences. First, the waste is small away
from the lag $0$: for instance $\waste([0.2,1])\le0.00612$. Second, by~\eqref{eq:loc-F} the modulus of $\fmu(\xi)$ is
known at \emph{every} frequency up to a small error; precisely
\begin{equation}\label{eq:loc-size}
 s(\xi)+K_0-2-(r(\xi)-1)_+\,\varepsilon_0\ \le\ \abs{\fmu(\xi)}^2\ \le\ s(\xi)+\Mbound-2,
\end{equation}
where $r(\xi)=(1-\cos\xi)/(1-\cos\xi_0)$ for $0<\xi\le\xi_0$ and $r(\xi)=(\xi/\xi_0)^2$ for $\xi\ge\xi_0$
(Lemmas~\ref{lem:loc-ratio} and~\ref{lem:loc-size}); where the lower bound is negative it is replaced by $0$. Third, what is \emph{not} known is the argument of $\fmu(\xi)$. A
positive measure whose Fourier coefficients have nearly prescribed moduli is, heuristically, almost determined by their
arguments. This is the reason for searching over arcs of arguments.

\subsection{The linear relaxation and its certificates}\label{sec:loc-relaxation}

Fix frequencies $\xi_1,\dots,\xi_K$. Suppose that an argument of $\fmu(\xi_j)$ is known to lie in a closed arc
$[\vartheta_j-D_j,\vartheta_j+D_j]$ and that $\abs{\fmu(\xi_j)}^2$ is known to lie in $[n_j^-,n_j^+]$. The two unknown
positive measures $\mu$ and $\waste$ then satisfy many inequalities that are \emph{linear} in the pair $(\mu,\waste)$.
The typical ones are the following.
\begin{itemize}
\item Since $\abs{\fmu(\xi_j)}^2$ is an affine function of $\waste$ by~\eqref{eq:loc-F}, the inequality
 $\abs{\fmu(\xi_j)+z}^2\ge0$ is linear in $(\mu,\waste)$ for each fixed complex $z$.
\item If $D_j\le\pi/2$, then
 $\operatorname{Re}(\ee^{-\ii\vartheta_j}\fmu(\xi_j))\ge\cos D_j\,\abs{\fmu(\xi_j)}$, and the square root
 $\abs{\fmu(\xi_j)}$ of the affine function $\abs{\fmu(\xi_j)}^2$ is bounded below by its chord on $[n_j^-,n_j^+]$.
\item Lags near $1$ can only come from the two ends: $\mu([0,t))\,\mu((1-t,1])\ge t$ for $0<t\le1$. This is used
 in the linear form $u\,\mu([0,t))+v\,\mu((1-t,1])\ge2\sqrt{uvt}$ with $u,v\ge0$.
\item Window statements $\mu([0,d))\ge A$, $\mu([u,v])\le B$, $\waste([u,v])\le B$ that have already been proved.
\end{itemize}
The complete list is~\eqref{eq:loc-I1}--\eqref{eq:loc-I10}. Each inequality has the form
$\int f_i\dd\mu+\int g_i\dd\waste\ge b_i$ with explicit functions $f_i,g_i$ on $[0,1]$. Let $f,g$ be further functions,
let $y_i\ge0$, and put $R_\mu:=f-\sum y_if_i$ and $R_{\waste}:=g-\sum y_ig_i$. Because $\mu,\waste\ge0$,
$\mass{\mu}\le m_1:=1.5610178219$ and $S\le\Mbound-2$,
\begin{equation}\label{eq:loc-C}
 \int f\dd\mu+\int g\dd\waste\ \ge\ \sum_i y_ib_i+m_1\min\bigl(0,\inf R_\mu\bigr)
 +(\Mbound-2)\min\bigl(0,\inf R_{\waste}\bigr).
\end{equation}
This is the only certificate that is used. The multipliers $y_i$ were found by a linear-programming solver in floating
point, but their origin is irrelevant. For \emph{any} nonnegative numbers $y_i$ the right side of~\eqref{eq:loc-C} is a
valid lower bound, and evaluating it needs only the minimum over $[0,1]$ of two explicit functions: trigonometric sums
plus step functions and a few cosine arches. A certificate is used in one of four ways
(Lemma~\ref{lem:loc-deductions}).
\begin{itemize}
\item \emph{Empty box}: with $f=0$, $g=1$, a value above $\Mbound-2$ contradicts $S\le\Mbound-2$.
\item \emph{Claim}: with $f=\one_{[0,d]}$, $f=-\one_{[u,v]}$ or $g=-\one_{[u,v]}$, a new window statement.
\item \emph{Contraction}: with $f$ or $g$ a trigonometric function of frequency $\xi_j$, a shorter arc or a shorter
 interval for the coefficient $\fmu(\xi_j)$.
\item \emph{Final functional}: any quantity printed in the tables, for example
 $g=-\one_{[0.2,1]}$ or $f(x)=-(x-\bar x_\ell)^2\one_{[0,d]}(x)$.
\end{itemize}

\subsection{Why finitely many boxes cover every competitor}\label{sec:loc-coverage}

The computation is a tree. Its root is the set of \emph{all} competitors, described by arcs of length $2\pi$ for every
argument and by the intervals~\eqref{eq:loc-size}. Every later description is obtained from an earlier one by one of the
following operations, none of which loses a competitor.
\begin{enumerate}[label=(\roman*)]
\item \emph{Split.} An arc is cut into finitely many consecutive closed arcs whose union is the arc. An argument in the
 arc lies in at least one part, and every part is treated.
\item \emph{Removal} of a box, only if it has a certificate of emptiness.
\item \emph{Claim.} A window statement is added to the known statements only after it has been certified in every box
 that is alive at that moment. It is used only in later steps.
\item \emph{Contraction} of an arc or interval, justified by a certificate computed from the box before the contraction.
\item \emph{Enlargement.} A box, or a union of boxes, may always be replaced by a larger one.
\item \emph{New frequency.} It enters with the full arc of length $2\pi$ and the interval~\eqref{eq:loc-size}.
\end{enumerate}
A coefficient that vanishes needs no special care: every real number is an argument of it. Therefore every competitor
survives in at least one leaf that has not been removed. Proposition~\ref{prop:loc-coverage} proves this for the actual
tree, including the treatment of floating-point end points. Table~\ref{tab:loc-chain} gives the stages, and Figure~\ref{fig:loc-arcs} shows the arcs of the last ones. The reflection is
used in stage~0 only. The coefficients of $\mur$ are the complex conjugates of those of $\mu$; so at the root of stage~0 we may assume that some argument of
$\fmu(\frac12\xi_0)$ lies in $[-\pi,0]$. The conclusion of stage~0 is that one of the two ends carries mass at least $\frac12$. From then on $\mu$ denotes the one of the two measures
for which this is the left end. All later stages start again from the full range of all arguments,
or from the output of the previous stage.

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}cl>{\raggedright\arraybackslash}p{0.62\textwidth}r@{}}
\toprule
stage & uses & conclusion & certificates\\
\midrule
0 & nothing & $\mu([0,0.1))\ge0.5$ or $\mu((0.9,1])\ge0.5$; after a reflection $\mu([0,0.1))\ge0.5$ & 1\,903\\
1 & 0 & $\mu([0,0.1))\ge0.55$ & 332\\
2 & 1 & $\mu([0,0.1))\ge0.58$ & 529\\
3 & 2 & $\mu([0,0.08))\ge0.55$ & 626\\
4 & 2 & $\mu([0,0.1])\le0.655$ & 157\\
5 & 2, 4 & $\mu([0.1,0.16])\le0.06$ & 334\\
6 & 2--5 & sixteen window claims (Table~\ref{tab:loc-claims}); 125 boxes in 18 frequencies survive & 3\,162\\
7 & 6 & hull of the 125 boxes, contracted; $\arg\fmu(\tfrac{15}2\xi_0)\in[2.0227,3.5229]$ & 523\\
8 & 7 & that arc is cut into 16 equal arcs; the first 6 survive & 15\,170\\
9 & 8 & halves, then quarters; 12 arcs survive & 32\,177\\
10 & 9 & the 236 final functionals in each of the 12 boxes & 2\,832\\
\midrule
 & & total & 57\,745\\
\bottomrule
\end{tabular}
\caption{The chain of statements behind Theorem~\ref{thm:localization}. Each stage uses only the stages in the second
column, so the order is not circular. The number of certificates is the number evaluated by the first verifier. Details
are in Tables~\ref{tab:loc-trees}--\ref{tab:loc-refinement}.}
\label{tab:loc-chain}
\end{table}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
 \foreach \q in {0,...,5} {\filldraw[fill=ink!30,draw=ink] (0.9*\q,1.55) rectangle ++(0.9,0.45);}
 \foreach \q in {6,...,15} {\draw[draw=ink!70] (0.9*\q,1.55) rectangle ++(0.9,0.45);}
 \foreach \q in {0,...,15} {\node at (0.9*\q+0.45,1.775) {\q};}
 \node[anchor=south] at (0,2.0) {2.0227}; \node[anchor=south] at (5.4,2.0) {2.5853}; \node[anchor=south] at (14.4,2.0) {3.5229};
 \draw[ink!50,densely dotted] (0,1.55)--(0,0.45); \draw[ink!50,densely dotted] (5.4,1.55)--(14.4,0.45);
 \draw[draw=ink!70] (0,0) rectangle (14.4,0.45);
 \foreach \a/\b/\n in {0.679/1.102/1,1.102/1.531/2,1.531/1.966/3,1.966/2.400/4,2.400/3.000/5,3.000/3.600/6,3.600/4.200/7,4.200/4.800/8,4.800/5.400/9,5.400/6.000/10,6.000/6.600/11,6.600/7.200/12}
  {\filldraw[fill=ink!30,draw=ink] (\a,0) rectangle (\b,0.45); \node at ({(\a+\b)/2},0.225) {\n};}
 \foreach \x in {7.8,8.4,8.75,9.1,9.6,10.8,12.0,12.966,13.932} {\draw[draw=ink!70] (\x,0)--(\x,0.45);}
 \node[anchor=north] at (0.679,0) {2.0492}; \node[anchor=north] at (7.2,0) {2.3041}; \node[anchor=north] at (14.4,0) {2.5853};
\end{tikzpicture}
\caption{The arcs of $\arg\fmu(\tfrac{15}2\xi_0)$. Above: the 16 arcs of stage~8; shaded arcs survive. Below: the first six
arcs, enlarged, after stage~9; the 12 shaded arcs are the boxes of Table~\ref{tab:loc-boxes}. Every unshaded part has
been excluded by a certificate.}\label{fig:loc-arcs}
\end{figure}

All certificates were checked by two programs. They have only one routine in common, the one that reads the certificate files. The first uses binary64 arithmetic with an a-priori
bound for every rounding error (Section~\ref{app:loc-float}). The second uses ball arithmetic throughout and a different
bound for the minima (Section~\ref{app:loc-ball}). Both accept every certificate that they evaluate, both end with the
same twelve boxes, and every constant in Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs} and~\ref{tab:loc-closeness} is
supported by both.

\subsection{The data used in the rest of the proof}\label{sec:loc-data}

The later sections use Theorem~\ref{thm:localization} only through the following list. Items (D7)--(D10) refer to the
decomposition of Lemma~\ref{lem:split}. We recall what is needed. Put $\cutp=\frac1{20}$,
\begin{equation}\label{eq:loc-decomp}
 a_1:=\mu([0,\cutp)),\qquad \eta:=\frac{\mu|_{[0,\cutp)}}{a_1},\qquad \tau:=\mu|_{[\cutp,1]},\qquad \hb:=\eta\ac\tau,
\end{equation}
so that $\eta$ is a probability measure and $\hb$, the image of $\eta\otimes\tau$ under $(y,t)\mapsto t-y$, is a
positive measure on $(0,1]$. Then $G:=\hb|_{(0,b)}$ is the \emph{gap measure} and $\gamma:=\mass{G}$. On $[b,1]$, with
$\hb^{\mathrm{ac}}$ the density of the absolutely continuous part of $\hb$, the \emph{excess measure} is
$e:=\hb|_{[b,1]}-u\dd x$ with $u:=\min(\hb^{\mathrm{ac}},1/a_1)$. The numbers $\aref=0.62660077\ldots$ and
$b=0.16019716\ldots$ are those of Definition~\ref{defn:reference}.

\begin{prop}[Numerical data]\label{prop:data}
Let $\mu$ be feasible with $\mass{\mu}^2\le\Mbound$. Then $\mu$ or its reflection, denoted again by $\mu$, satisfies all
of the following inequalities simultaneously.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3.2em]
\item $a_1\in[0.621922,\,0.630288]$ and $\alpha:=a_1-\aref\in[-0.0046781,\,0.0036864]$.
\item $V:=\Var(\eta)\le1.6220\cdot10^{-5}\le\Vo:=1.63\cdot10^{-5}$.
\item $\int_{[0,\cutp)}x\dd\mu\le0.004616$ and $\operatorname{mean}(\eta)\le0.007382$.
\item For $y$ distributed according to $\eta$,
 \[
 \begin{array}{@{}l|cccccc@{}}
 u & 0.015&0.02&0.025&0.03&0.035&0.04\\\hline
 P_\eta(y\ge u)\le & 0.109788&0.050249&0.029782&0.019933&0.014121&0.010457
 \end{array}
 \]
\item $\mu([0.05,0.16])\le0.004008$, $\mu([0.05,0.18])\le0.004031$, $\mu([0.05,0.2])\le0.007665$, and
 \[
 \begin{array}{@{}l|ccccc@{}}
 u & 0.06&0.08&0.1&0.12&0.14\\\hline
 \mu([u,0.16])\le & 0.002731&0.001507&0.000956&0.000679&0.000645
 \end{array}
 \]
\item $\waste([0.16,1])\le0.000735$, $\waste([0.2,1])\le0.000301$, $\waste([0.4,1])\le0.000095$.
\item $0\le\gamma\le0.004416$ and $a_1+\gamma\le0.6328125=\frac{81}{128}$. Hence $(a_1,\gamma)$ lies in the \emph{budget box}
 \[
 \mathcal B:=\bigl\{(a_1,\gamma):\ 0.621922\le a_1\le0.630288,\ 0\le\gamma\le0.004416,\ a_1+\gamma\le\tfrac{81}{128}\bigr\},
 \]
 and $\alpha':=\alpha+\gamma\in[-0.004679,\,0.006212]$ for every $(a_1,\gamma)\in\mathcal B$.
\item $\mass{e}\le e_0:=5.9053\cdot10^{-4}$.
\item $e([0.2,1])\le e_2:=2.4125\cdot10^{-4}$.
\item $G((0,0.02))\le\min\bigl(5.70\,V,\ 7.912\cdot10^{-5}\bigr)$.
 \status{Lean given the twelve rows, Appendix~\ref{app:block-loc}, and Certificate~\ref{cert:data}}
\end{enumerate}
\end{prop}

\begin{proof}[Where the proof is]
In each of the twelve boxes, (D1)--(D6) are certified values, or a difference or quotient of certified values, and (D7)--(D10) follow
from them by short arguments: $\gamma$ is an average of masses $\mu([\cutp,y+b))$ over the cluster, $a_1e\le\sigma$ on
$[b,1]$, and a gap mass at distance below $0.02$ forces a cluster point above $0.03$. The arguments are given in
Section~\ref{app:loc-data}; the arithmetic is exact rational arithmetic (Certificate~\ref{cert:data}). It starts from the
certified numbers before rounding. For this reason the range of $\alpha$ in (D1) is slightly smaller than the one that follows from the
rounded range of $a_1$ printed next to it. Table~\ref{tab:loc-deciding} gives more digits wherever the rounded tables do not suffice.
All ten items hold in every box, hence simultaneously. Certificate~\ref{cert:loc-bernstein}
gives an alternative check from the input multipliers to all ten items, without using any of the stored objective bounds.
\end{proof}

Three remarks on the use of these numbers. The bounds are maxima over the boxes of bounds computed box by box; some of
them, for instance (D8), do not follow from the last row of Table~\ref{tab:loc-boxes} alone. The joint bound
$a_1+\gamma\le81/128$ carries information: the separate bounds would only give $a_1+\gamma\le0.634704$. Finally,
(D1)--(D10) do not use that $\muref$ is optimal, nor that $\mass{\mu}\le\mref$; the only inputs are the threshold $\Mbound$ and the numerical
values of $\aref$ and $b$.

\providecommand{\grp}[1]{\textsf{#1}}   
\providecommand{\gD}{g_{D}}             
\providecommand{\Uh}{U_h}               
\providecommand{\taub}{\tau_b}          

\section{The exact identity and the positivity of the multiplier}\label{sec:identity}

Section~\ref{sec:localization} has reduced the lower bound $c\ge\mref$ to measures that are already close to $\muref$ in the sense of the data (D1)--(D10). For these measures the bound is the following theorem.

\begin{thm}[Local Minimality Theorem]\label{thm:local}
Let $\mu$ be a feasible measure that satisfies \textup{(D1)--(D10)} of Proposition~\ref{prop:data}. Then $\mass{\mu}\ge\mref$.
\status{paper + certificates, completed in Section~\ref{sec:assembly}}
\end{thm}

The formal proof gives the same bound for every finite feasible measure, without the data (D1)--(D10) (\id{Erdos170.Article.minimum}).

From here to the end of Section~\ref{sec:assembly} the measure $\mu$ is fixed and satisfies the hypotheses of the theorem. We write
\[
 J:=\mass\mu-\mref ,\qquad \rho:=\mu\ac\mu ,\qquad \sigma:=\rho-\Leb|_{[-1,1]}\ \ge 0 .
\]
The measure $\sigma$ is even and lives on $[-1,1]$. We have to prove $J\ge0$.

The method is dual. If $y$ is an even function and $k$ an even probability measure with $k\conv y\ge0$ on $[-1,1]$, then $\int k\conv y\,\dd\sigma\ge0$. We take for $k$ a law that is determined by the mass of $\mu$ near $0$, and we look for a function $y$, which may depend on $\mu$, such that the rest,
\begin{equation}\label{eq:identity-Etot}
 \Etot:=J+\frac{J^2}{2\mref}-\frac12\int k\conv y\,\dd\sigma ,
\end{equation}
becomes an explicit functional of the deviation of $\mu$ from $\muref$ in which the terms of first order are under control. If the mass near $0$ is concentrated in one point and nothing is smoothed, a single term of first order is left: the integral of $1-\U(x)$ over the mass of $\mu$ at a distance $x\in(0,\bref)$ to the right of this point. It corresponds to the first term of \eqref{eq:intro-first} and is nonnegative (Remark~\ref{rem:identity-V0}). In general there are further terms, which measure the width of the cluster and of the smoothing; Sections~\ref{sec:cluster} and~\ref{sec:gapexcess} estimate them. This section does the exact part of the work. We define $k$, $y$ and the parts of the deviation, write $\Etot$ as a sum of 17 explicit expressions (Proposition~\ref{prop:identity}), and show that $k\conv y\ge0$ on $[-1,1]$ (Lemma~\ref{lem:positivity}). The estimates begin in Section~\ref{sec:kernels}. No inequality enters the identity, and feasibility is not used in it.

\subsection{Conventions and reference objects}\label{sec:identity-conventions}

\paragraph{Calculus.}
Measures are finite signed Borel measures on $\R$ with compact support; positivity is stated when it is needed. A measure lives on a set when its total variation gives zero mass to the complement. This convention allows accumulation at an excluded endpoint. Functions are Borel, locally bounded and defined at every point. All double integrals below therefore converge absolutely, and Fubini's theorem is used without comment. We write $\ip{\varphi}{\nu}=\int\varphi\dd\nu$, $\nu^-(B)=\nu(-B)$, $\varphi^-(x)=\varphi(-x)$, and
\[
 (\nu\conv\varphi)(x)=\int\varphi(x-s)\dd\nu(s),\qquad
 \ip{\varphi}{\nu\ac\nu'}=\iint\varphi(y-x)\dd\nu(x)\dd\nu'(y) .
\]
So $\nu\ac\nu'$ is the image of $\nu\times\nu'$ under $(x,y)\mapsto y-x$, and $\nu\conv\nu'$ is the usual convolution. A function $\xi$ that vanishes outside a compact set is also used as the measure $\xi\dd x$; then $(\xi\ac\xi')(t)=\int\xi(x)\xi'(x+t)\dd x$. Finally
\begin{gather*}
 S_\xi\nu:=\xi\ac\nu+\nu\ac\xi,\qquad S_\xi^{T}\varphi:=\xi\conv(\varphi+\varphi^-),\qquad \ip{\varphi}{S_\xi\nu}=\ip{S_\xi^T\varphi}{\nu},\\
 N_\varphi(\nu,\nu'):=\ip{\varphi}{\nu\ac\nu'},\qquad \osc\varphi:=\varphi-\varphi(0).
\end{gather*}

\paragraph{Reference objects.}
We recall from Section~\ref{sec:reference} what is needed. The reference measure is $\muref=\aref\delta_0+h\dd x$ with $h=0$ outside $[\bref,1]$ and
\begin{equation}\label{eq:identity-ref}
 \aref h+\phi=1\ \text{ on }[\bref,1],\qquad \phi:=h\ac h,\qquad \mref=\mass{\muref}=\aref+\int h .
\end{equation}
Since $\phi=0$ outside $(\bref-1,1-\bref)$, this says that
\begin{equation}\label{eq:identity-rhoref}
 \muref\ac\muref=\aref^2\delta_0+\Leb|_{[-1,1]}+\sigma_a\dd x,\qquad \sigma_a:=(\phi-1)\one_{(-\bref,\bref)} .
\end{equation}
The dual function $W$ is even and vanishes on $(-\bref,\bref)$, and
\[
 \U=W\conv\muref=\aref W+\Uh,\qquad \Uh:=W\conv h .
\]
The function $p$ is the derivative of $h$ with respect to the parameter $a$ of the reference family; it vanishes outside $[\bref,1]$ and $\int p=-1$. We need one more function, the \emph{response function} $Y$. It is defined by $Y=0$ outside $[\bref,1.2]$ and
\begin{equation}\label{eq:identity-Y}
 \aref Y+S_h^TY=W+W\conv p\qquad\text{on }[\bref,1.2] .
\end{equation}
Existence, uniqueness and certified enclosures of $Y$ are in Appendix~\ref{app:auxiliary}. With it we set
\begin{equation}\label{eq:identity-zeta}
 \zeta:=W\conv p-S_h^TY,\qquad \beta_0:=-\zeta(\bref)=3.856256\ldots ;
\end{equation}
thus $\zeta=\aref Y-W$ on $[\bref,1.2]$, but not to the left of $\bref$. The role of $Y$ is explained after Proposition~\ref{prop:identity}.

\subsection{Condensing the cluster}\label{sec:identity-cluster}

The mass of $\mu$ near $0$ is a \emph{cluster}: by (D1)--(D4) it is close to an atom of mass $\aref$ but is in general spread over $[0,\cutp)$, $\cutp=1/20$. We replace it by an atom at $0$ and keep exact account of the error. Put
\begin{equation}\label{eq:identity-cluster}
\begin{gathered}
 a_1:=\mu([0,\cutp)),\qquad \eta:=a_1^{-1}\,\mu|_{[0,\cutp)},\qquad \tau:=\mu|_{[\cutp,1]},\\
 k:=\eta\ac\eta,\qquad \hb:=\eta\ac\tau,\qquad \mub:=a_1\delta_0+\hb .
\end{gathered}
\end{equation}
Here $\eta$ is a probability measure, $k$ is the law of $Z=y'-y$ for two independent points $y,y'$ of law $\eta$, and $\hb$ is the image of $\eta\times\tau$ under $(y,t)\mapsto t-y$. So $k$ is an even probability measure on $(-\cutp,\cutp)$ with $\int z^2\dd k(z)=2\Var(\eta)=2V$.

\begin{lem}[Condensation]\label{lem:identity-condensation}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $\hb$ is a positive measure concentrated on $(0,1]$, and $\mass{\mub}=\mass{\mu}$.
\item $\rho=a_1^2\,k+a_1(\hb+\hb^-)+\tau\ac\tau$. In particular $a_1\hb\le\rho=\Leb+\sigma$ on $(0,1]$.
\item $\mub\ac\mub=k\conv\rho+a_1(\delta_0-k)\conv(\hb+\hb^-)+a_1^2(\delta_0-k\conv k)$. \status{Lean and paper, \file{Condensation.lean}}
\end{enumerate}
\end{lem}

\begin{proof}
(i) If $y\in[0,\cutp)$ and $t\in[\cutp,1]$ then $0<t-y\le1$. The total mass is $a_1+\mass\eta\,\mass\tau=\mass\mu$.

(ii) Expand $\mu\ac\mu$ with $\mu=a_1\eta+\tau$ and use $\tau\ac\eta=(\eta\ac\tau)^-$. The three terms are positive.

(iii) Since $\hb=\eta^-\conv\tau$, commutativity of the convolution gives
$\hb\ac\hb=\hb^-\conv\hb=(\eta\conv\eta^-)\conv(\tau^-\conv\tau)=k\conv(\tau\ac\tau)$. Hence $\mub\ac\mub=a_1^2\delta_0+a_1(\hb+\hb^-)+k\conv(\tau\ac\tau)$. Insert $\tau\ac\tau$ from (ii).
\end{proof}

Two points deserve attention. First, $\hb$ has no atom at $0$, although $0$ may belong to its support; the only atom of $\mub$ at $0$ is $a_1\delta_0$. The cut is half-open, so an atom of $\mu$ at $\cutp$ belongs to $\tau$. Secondly, $\mu$ may have atoms and singular parts anywhere. An atom of $\eta$ and an atom of $\tau$ produce an atom of $\hb$ in $(0,1]$, and nothing below excludes this. The measure $\sigma$ has the atom $\sum_x\mu(\{x\})^2$ at $0$; it is only used through $\sigma\ge0$.

\subsection{The canonical split}\label{sec:identity-split}

We compare $\mub$ with $\muref$. The part of $\hb$ on $(0,\bref)$ has no counterpart in $\muref$; we call it the \emph{gap measure}. On $[\bref,1]$ feasibility allows $a_1\hb$ to exceed the density $1$ only where $\sigma$ pays for it, and we separate this excess. Let $\hb^{\mathrm{ac}}$ be a Borel density, with values in $[0,\infty)$, of the absolutely continuous part of $\hb|_{[\bref,1]}$, extended by $0$. Define
\begin{equation}\label{eq:identity-split}
 G:=\hb|_{(0,\bref)},\quad \gamma:=\mass G,\qquad
 u:=\min\bigl(\hb^{\mathrm{ac}},1/a_1\bigr),\quad e:=\hb|_{[\bref,1]}-u\dd x,
\end{equation}
\begin{equation}\label{eq:identity-Dt}
 \alpha:=a_1-\aref,\quad \alpha':=\alpha+\gamma,\qquad \hap:=h+\alpha'p,\qquad D:=u-h,\quad \Dt:=D-\alpha'p=u-\hap .
\end{equation}
A different choice of $\hb^{\mathrm{ac}}$ changes $u$ only on a Lebesgue null set and does not change $e$. An atom of $\hb$ at $\bref$ is counted in $e$, not in $G$.

\begin{lem}[Canonical split]\label{lem:split}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $G$ and $e$ are positive measures, $0\le u\le1/a_1$, and
\[
 -\hap\ \le\ \Dt\ \le\ \frac1{a_1}-\hap\quad\text{on }[\bref,1],\qquad \Dt=0\ \text{ outside }[\bref,1].
\]
\item $a_1e\le\sigma$ on $(0,1]$, as measures. In particular $a_1\mass e\le\sigma([\bref,1])$.
\item $\mub-\muref=\alpha'(\delta_0+p)+(G-\gamma\delta_0)+\Dt+e$, and $J=\int\Dt\dd x+\mass e$. \status{Lean and paper, \file{Deviation.lean} and \file{Setting.lean}}
\end{enumerate}
\end{lem}

\begin{proof}
(i) is clear from the definitions, since $u$, $h$ and $p$ vanish outside $[\bref,1]$.

(ii) Here is a measure-level version, also used in Lean. On $I=[\bref,1]$ set
$A=a_1\hb|_I$ and $L=\Leb|_I$. Then
\begin{equation}\label{eq:identity-overflow}
 A\wedge L=a_1u\,\dd x,\qquad (A-L)^+=A-(A\wedge L)=a_1e.
\end{equation}
Indeed, every positive measure dominated by both $A$ and $L$ has a density
bounded almost everywhere by both $a_1\hb^{\mathrm{ac}}$ and $1$. Their
pointwise minimum gives a measure with both bounds. This proves the greatest
lower bound formula, including when $A$ has a singular part. By
Lemma~\ref{lem:identity-condensation}(ii), $A\le\rho|_I=L+\sigma|_I$.
The least positive measure $H$ such that $A\le L+H$ is $(A-L)^+$.
Thus $a_1e\le\sigma|_I$. Moreover $I$ and $-I$ are disjoint. Since
$\sigma$ is even we obtain the stronger statement
\begin{equation}\label{eq:identity-bothsides}
 a_1(e+e^-)\le\sigma .
\end{equation}
The subtraction of two positive measures in Lean denotes the positive part
of their signed difference. The declarations \id{Ruler170.Dual.clipping},
\id{Ruler170.Dual.greatest} and \id{Ruler170.Dual.both_sides} verify the
measure comparisons. The identification with the densities above uses
Lebesgue decomposition.

(iii) By definition $\mub-\muref=\alpha\delta_0+G+D+e$ with $D=\Dt+\alpha'p$ and $\alpha=\alpha'-\gamma$; this is the first formula. Its total mass is $\alpha'(1+\int p)+0+\int\Dt+\mass e$, and $\int p=-1$. Finally $\mass{\mub}-\mass{\muref}=J$ by Lemma~\ref{lem:identity-condensation}(i).
\end{proof}

The first formula of (iii) explains $\alpha'$. Moving along the reference family changes $(\aref,h)$ in the direction $(1,p)$; the gap mass $\gamma$ is counted as if it sat at $0$, and $\Dt$ is what remains on $[\bref,1]$ after the best motion along the family has been removed. By (D7) and (D8) the numbers $\alpha'$, $\gamma$, $\mass e$ are small. The function $\Dt$ is \emph{not} small in the supremum norm; it is controlled by a quadratic form.

\subsection{The smoothing kernel and the multiplier}\label{sec:identity-kernel}

Let $0\le\delta\le0.055$. A \emph{smoothing kernel} is a bounded even Borel function $M$ that vanishes outside $[-\delta,\delta]$ and satisfies $\int M=1$, or $M=\delta_0$ if $\delta=0$. It may take negative values. We put $K:=M\conv M$. It is an even measure with $\int K=1$ that lives on $[-2\delta,2\delta]$, with a bounded density unless $M=\delta_0$. Note that
\begin{equation}\label{eq:identity-supports}
 \cutp+2\delta\le0.16<\bref=0.16019\ldots
\end{equation}
Juxtaposition with a kernel means convolution:
\[
 K_2:=k\conv K,\qquad KW:=K\conv W,\qquad K_2W:=K_2\conv W,\qquad KY:=K\conv Y,\qquad q:=KW-K_2W .
\]
By \eqref{eq:identity-supports} $K$ and $K_2$ live on a compact subset of $(-\bref,\bref)$, where $W=0$, so that $KW(0)=K_2W(0)=q(0)=0$. Let
\begin{equation}\label{eq:identity-g}
\begin{gathered}
 \Lambda(x):=\ell_0\ee^{\lambda(x-\bref)},\qquad f:=M\conv\Dt,\qquad \gD:=M\conv(\Lambda f),\\
 g:=\gD+\alpha'KY,\qquad y:=KW-g-g^- ,
\end{gathered}
\end{equation}
with $\lambda=4$, $\ell_0=0.055$. The function $f$ vanishes outside $[\bref-\delta,1+\delta]$. The function $g$ vanishes outside $[\bref-2\delta,1.2+2\delta]$; since $\bref-2\delta>\cutp$, in particular
\begin{equation}\label{eq:identity-gzero}
 g=0\quad\text{on }(-\infty,\cutp] .
\end{equation}

The multiplier $y$ has three parts. The smoothed dual function $KW$ takes care of the terms of first order. If $k=M=\delta_0$, it removes those in $\alpha'$, $\Dt$ and $e$ exactly and leaves the nonnegative term $\int(1-\U)\dd G$ for the gap measure; in general it does so up to terms that measure the widths of $k$ and of $K$. Alone it does not suffice, because the quadratic form that it leaves, $-\frac12N_{KW}(\Dt,\Dt)$, is not bounded below by a positive multiple of $\int\Dt^2$. The part $\gD$ repairs this: it depends linearly on $\Dt$ and contributes the term $a_1\ip{\Lambda f}{k\conv f}$, which is close to $a_1\int\Lambda f^2$ for a narrow cluster. The part $\alpha'KY$ removes the bilinear term in $\alpha'$ and $\Dt$. The kernel $K$ is there because the cluster has a positive width: the frequencies at which $\widehat k$ is small are removed from $f$, except for a small leak estimated in Section~\ref{sec:kernels}.

\subsection{The identity}\label{sec:identity-main}

The table uses the following objects:
\begin{equation}\label{eq:identity-aux}
\begin{aligned}
 R_0&:=\phi-k\conv\phi+k\conv\sigma_a+a_1^2\,k\conv k, \qquad\quad
 \rho_p:=k\conv(h+\aref p)+S_hp, \\
 \taub&:=K_2\conv\one_{(-\infty,\bref)}, \qquad\quad
 \psi:=k\conv(\zeta\one_{[\bref,\infty)})-\zeta-\beta_0\,k\conv\one_{(-\infty,\bref)}, \\
 \ell&:=-M\conv(\Uh-k\conv\Uh)+\Lambda\cdot M\conv(\phi-k\conv\phi), \\
 R_G&:=G\ac\hap-\gamma\,k\conv\hap+G\ac\Dt+a_1k\conv G+G\ac G .
\end{aligned}
\end{equation}
If $K\ge0$ and $S\sim K$, $Z\sim k$ are independent, then $\taub(r)=P(S+Z>r-\bref)$. The function $\taub$ has nothing to do with the measure $\tau$.

\begin{prop}[Exact identity]\label{prop:identity}
Let $\mu$ be a positive measure on $[0,1]$ with $a_1=\mu([0,\cutp))>0$, let $G,u,e,\alpha',\Dt$ be as in \eqref{eq:identity-split}--\eqref{eq:identity-Dt}, and let $M$ be a smoothing kernel. Then $\Etot$ is equal to the sum of the 17 expressions in Table~\ref{tab:identity}.
\status{Lean for the measure identity, paper for the regrouping, Appendix~\ref{app:identity}}
\end{prop}

\begin{table}[p]
\centering\small
\renewcommand{\arraystretch}{1.55}
\begin{tabular}{@{}l>{$\displaystyle}l<{$}@{}}
\toprule
Group & \text{Expression}\\
\midrule
\multicolumn{2}{@{}l}{\itshape Cluster groups: they contain neither $G$ nor $e$}\\
\grp{TW} & -\tfrac12\ip{q}{\one_{[-1,1]}-\aref(h+h^-)}-\tfrac12\ip{KW}{\sigma_a}\\
\grp{KK} & -\tfrac12a_1^2\ip{KW}{k\conv k}\\
\grp{P1} & \ip{K_2\conv(1-\U)}{D}\\
\grp{b0} & \alpha'\beta_0\ip{\taub}{\Dt}\\
\grp{psi} & \alpha'\ip{K\conv\psi}{\Dt}\\
\grp{ell} & \ip{\ell}{f}\\
\grp{LS} & \ip{\gD}{k\conv\sigma_a+a_1^2\,k\conv k}\\
\grp{A1} & \alpha'\bigl[(K\conv(1-\U))(0)+\ip{q}{h}-\ip{K\conv(\Uh-k\conv\Uh)}{p}+\ip{KY}{R_0}\bigr]\\
\grp{B} & \alpha'^2\bigl[-\tfrac12N_{KW}(\delta_0+p,\delta_0+p)+\ip{q}{p}+\ip{KY}{\rho_p}+\alpha'\ip{KY}{k\conv p+p\ac p}\bigr]\\
\grp{Lrho} & \alpha'\ip{\gD}{\rho_p}+\alpha'^2\ip{\gD}{k\conv p+p\ac p}\\
\grp{KYD} & \alpha'^2\ip{KY}{k\conv\Dt+p\ac\Dt+\Dt\ac p}\\
\grp{Q} & -\tfrac12\ip{W\conv f}{f}+a_1\ip{\Lambda f}{k\conv f}+\ip{\Lambda f}{u\ac f+f\ac\hap}+\alpha'\ip{Y}{f\ac f}\\
\midrule
\multicolumn{2}{@{}l}{\itshape Gap groups}\\
\grp{Gmain} & \begin{aligned}[t]&\ip{\osc(K_2\conv(1-\U))-\osc(K\conv(\Uh-k\conv\Uh))-\alpha K_2W-\alpha'\osc(KW\conv p)}{G}\\[-1pt]
 &\quad-\gamma\ip{q}{\hap}-\tfrac12N_{KW}(G,G)\end{aligned}\\
\grp{GD} & -\ip{KW\conv\Dt}{G}+\gamma\ip{K_2W}{\Dt}\\
\grp{Gg} & \ip{\gD+\alpha'KY}{R_G}-\gamma\alpha'\ip{KY}{k\conv\Dt}\\
\midrule
\multicolumn{2}{@{}l}{\itshape Mass and excess groups}\\
\grp{J2} & J^2/(2\mref)\\
\grp{e} & \begin{aligned}[t]&\ip{K\conv(1-\U)+a_1q-\alpha'KW\conv(\delta_0+p)-KW\conv G+\gamma KW-KW\conv\Dt}{e}\\[-1pt]
 &\quad-\tfrac12N_{KW}(e,e)+\ip{g}{a_1k\conv e+u\ac e+e\ac u+G\ac e+e\ac e}\end{aligned}\\
\bottomrule
\end{tabular}
\caption{The 17 groups of the exact identity. Their sum is $\Etot$. Pairings of two functions are integrals with respect to Lebesgue measure. The auxiliary objects are defined in \eqref{eq:identity-Dt}, \eqref{eq:identity-g} and \eqref{eq:identity-aux}.}
\label{tab:identity}
\end{table}

Appendix~\ref{app:identity} proves the proposition group by group. The proof has three steps.

\emph{Step 1.} Put $\nu:=\mub-\muref$, so that $J=\ip1\nu$. For the even function $KW$ one has $\muref\conv KW=K\conv\U$, and expanding $\mub\ac\mub-\muref\ac\muref$ gives
\begin{equation}\label{eq:identity-step1}
 J=\ip{K\conv(1-\U)}{\nu}+\tfrac12\ip{KW}{\mub\ac\mub-\muref\ac\muref}-\tfrac12N_{KW}(\nu,\nu).
\end{equation}

\emph{Step 2.} By Lemma~\ref{lem:identity-condensation}(iii), $\mub\ac\mub$ is $k\conv\rho$ up to explicit terms, and $\rho=\Leb|_{[-1,1]}+\sigma$. This produces $\frac12\ip{KW}{k\conv\sigma}$, which is the $KW$ part of $\frac12\int k\conv y\dd\sigma$.

\emph{Step 3.} The remaining part of $-\frac12\int k\conv y\dd\sigma$ is $+\ip{g}{k\conv\sigma}$, because $\sigma$ and $k$ are even. Again by the condensation lemma, $k\conv\sigma=\hb\ac\hb+a_1k\conv(\hb+\hb^-)+a_1^2k\conv k-k\conv\Leb|_{[-1,1]}$. Inserting $\hb=h+G+\alpha'p+\Dt+e$ and \eqref{eq:identity-ref} turns this into a polynomial of degree two in the deviations. All terms that live on $(-\infty,\cutp]$ disappear by \eqref{eq:identity-gzero}. A finite rearrangement gives the table.

\begin{rem}[Why these groups]\label{rem:identity-V0}
Suppose that the cluster is a point, $k=\delta_0$, and take $M=\delta_0$. Then $K=K_2=\delta_0$ and $q=0$. The first-order identities of the reference, $\U=1$ on $[\bref,\infty)$ and $\U(0)=1$, the equation $\aref p+S_hp+h=0$ of $p$, and the equation \eqref{eq:identity-Y} of $Y$ make the groups \grp{TW}, \grp{KK}, \grp{P1}, \grp{b0}, \grp{psi}, \grp{ell}, \grp{LS}, \grp{A1} and the first term of \grp{Lrho} vanish. What remains of the cluster groups is
\[
 \grp{Q}+\alpha'^2\bigl(\Vtwo+\alpha'\ip{Y}{p+p\ac p}\bigr)+\alpha'^2\ip{\Lambda\Dt}{p+p\ac p}+\alpha'^2\ip{Y}{\Dt+p\ac\Dt+\Dt\ac p},
\]
where $\Vtwo=-\ip{W\one_{[\bref,1]}}{p+p\ac p}>0$. Every term is at least quadratic in $(\alpha',\Dt)$. Among the other five groups only \grp{Gmain} has a term of first order. Since $\U(0)=1$ and $W=0$ on $(-\bref,\bref)$, it reduces to
\[
 \grp{Gmain}=\int(1-\U)\dd G-\alpha'\ip{\osc(W\conv p)}{G},
\]
and $1-\U\ge0$ on $(0,\bref)$ by \eqref{eq:reference-Uquad}. In \grp{e} the coefficient of first order, $1-\U$, vanishes because $e$ lives on $[\bref,1]$. So $\int(1-\U)\dd G$ is the only term of first order in $\Etot$, and its sign is favourable. This is what $W$, $p$ and $Y$ are for; in particular \eqref{eq:identity-Y} is the condition that there be no term $\alpha'\ip{\cdot}{\Dt}$. For a cluster of variance $V>0$ the cluster groups that vanish here measure the effect of its width. Section~\ref{sec:cluster} shows that they are bounded below by a positive multiple of $V$, up to the quadratic form.
\end{rem}

\paragraph{Mixtures.}
For very small $V$ we use kernels of the form $K=\sum_i\eta_iM_i\conv M_i$ with finitely many smoothing kernels $M_i$ and weights $\eta_i\ge0$, $\sum_i\eta_i=1$. (The weights are numbers and must not be confused with the law $\eta$.) Then $f_i:=M_i\conv\Dt$ and $\gD:=\sum_i\eta_iM_i\conv(\Lambda f_i)$. The table remains valid with two changes: \grp{ell} and \grp{Q} are replaced by the weighted sums $\sum_i\eta_i\ip{\ell_i}{f_i}$ and $\sum_i\eta_i\,\grp{Q}(f_i)$, formed with $M_i$ and $f_i$. All other groups contain only $K$ and $\gD$. This is Proposition~\ref{prop:identity-mixture}. The proof in Appendix~\ref{app:identity} is written for mixtures from the start.

\subsection{From the identity to an inequality}\label{sec:identity-consequence}

\begin{lem}\label{lem:consequence}
Suppose that $\mu$ is feasible, $a_1>0$, and $k\conv y\ge0$ on $[-1,1]$. Then
\begin{equation}\label{eq:identity-Phi}
 J+\frac{J^2}{2\mref}\ \ge\ \Phi:=\Etot+a_1\int k\conv y\dd e .
\end{equation}
If $\Phi\ge0$, then $J\ge0$, that is, $\mass\mu\ge\mref$.
\status{Lean and paper, \file{Realization.lean}}
\end{lem}

The reason is short. Half of $\int k\conv y\dd\sigma$ is at least the integral over $(0,1]$, by evenness and $\sigma\ge0$, and there $\sigma\ge a_1e$ by Lemma~\ref{lem:split}(ii). The factor $1+J/(2\mref)$ is positive because $J\ge-\mref$. The term $a_1\int k\conv y\dd e$ is essential: the coefficient of $e$ in $\Etot$ alone would contain $-a_1K_2W$, which the added term cancels.

\paragraph{Cluster, gap and excess.}
Since $J=\int\Dt+\mass e$, the group \grp{J2} splits into three parts. We put
\begin{align}
 \Ecl&:=\begin{aligned}[t]&\grp{TW}+\grp{KK}+\grp{P1}+\grp{b0}+\grp{psi}+\grp{ell}+\grp{LS}+\grp{A1}+\grp{B}\\
 &+\grp{Lrho}+\grp{KYD}+\grp{Q}+\frac{1}{2\mref}\Bigl(\int\Dt\Bigr)^2,\end{aligned} \label{eq:identity-Ecl}\\
 \Egap&:=\grp{Gmain}+\grp{GD}+\grp{Gg},\qquad
 \Eexc:=\grp{e}+\frac{\mass e}{\mref}\int\Dt , \label{eq:identity-Egap}
\end{align}
and then, exactly,
\begin{equation}\label{eq:identity-assembly}
 \Phi=\Ecl+\Egap+\Bigl(\Eexc+a_1\int k\conv y\dd e\Bigr)+\frac{\mass e^2}{2\mref}.
\end{equation}
Each of the 17 groups is used exactly once. The cluster part contains neither $G$ nor $e$; it depends on them only through the number $\alpha'$. Sections~\ref{sec:cluster} and~\ref{sec:gapexcess} bound the three parts from below, and Section~\ref{sec:assembly} adds the bounds. Appendix~\ref{app:identity-forms} gives the equivalent forms of $\Egap$ and $\Eexc+a_1\int k\conv y\dd e$ from which those estimates start.

\subsection{Positivity of the multiplier}\label{sec:identity-positivity}

It remains to verify the hypothesis $k\conv y\ge0$ of Lemma~\ref{lem:consequence}. Two facts are used. The first concerns the kernel. For $K=\sum_i\eta_iM_i\conv M_i$ let
\begin{equation}\label{eq:identity-Klambda}
 \Kl(v):=\sum_i\eta_i\int M_i\bigl(\tfrac v2-s\bigr)M_i\bigl(\tfrac v2+s\bigr)\cosh(\lambda s)\dd s ,
\end{equation}
so that $K_0=K$, and suppose, with $\kappa=1.3$,
\begin{equation}\label{eq:identity-K1}
 K\ge0,\qquad 0\le\Kl(v)\le\ee^{\lambda\abs v/2}\Kl(v)\le\kappa K(v)\quad\text{for all }v .
\end{equation}
This is condition (K1) of Section~\ref{sec:kernels}. For $M=\delta_0$ it is read as $K=\Kl=\delta_0$ and holds trivially. The second fact is an inequality between functions of one variable that do not depend on $\mu$ except through two numbers:
\begin{equation}\label{eq:identity-P1}
\begin{aligned}
 \Xi:=W-\alpha'Y-\kappa\Lambda\Bigl(\frac1{a_1}-\hap\Bigr)_+\ &\ge0 &&\text{on }[\bref,1],\\
 W-\alpha'Y\ &\ge0 &&\text{on }[1,1.2].
\end{aligned}
\end{equation}
We refer to these two inequalities as \emph{(P1)}.

\begin{certificate}{auxiliary}{The pointwise inequality (P1)}\label{cert:identity-P1}
\certfield{Statement} For every $(a_1,\alpha')\in[0.6219,0.6303]\times[-0.0048,0.0089]$: $\Xi(x)\ge0.016845$ for all $x\in[\bref,1]$, and $W(x)-\alpha'Y(x)\ge0.2097$ for all $x\in[1,1.2]$. This rectangle contains all pairs allowed by (D1) and (D7).
\certfield{Arithmetic} Ball arithmetic with 500 bits. $\Xi$ is nondecreasing in $a_1$ and concave in $\alpha'$, so only $a_1=0.6219$ and $\alpha'\in\{-0.0048,\,0.0089\}$ have to be treated (Appendix~\ref{app:identity-positivity}). $W$, $Y$, $h$, $p$ are replaced by piecewise polynomials with rational break points; the certified distance to the exact functions (Appendix~\ref{app:auxiliary}) is subtracted. $[\bref,1]$ is covered by closed intervals, the first of which starts at an approximate $\bref$ minus $10^{-32}$; on each one $\Xi$ is enclosed from below by a centred form, with $\Lambda$ replaced by its value at the right end.
\certfield{Success} The program prints an enclosure of the minimum of $\Xi$ on $[\bref,1]$ for each end point: $0.0168451\pm8.1\cdot10^{-8}$ for $\alpha'=-0.0048$ and $0.1027928\pm5.1\cdot10^{-8}$ for $\alpha'=0.0089$, both attained at $x=\bref$ (442 intervals each). The minima of $W-\alpha'Y$ on $[1,1.2]$ are $0.2097280\ldots$ and $0.2576901\ldots$.
\certfield{Used in} Lemma~\ref{lem:positivity}.
\end{certificate}

The critical endpoint admits a short check. By the enclosures in
Appendices~\ref{app:reference} and~\ref{app:auxiliary},
$W(\bref)>0.16192848$, $Y(\bref)>-5.895825$ and $p(\bref)<5.282905$.
At $a_1=0.6219$ and $\alpha'=-0.0048$, we have $h(\bref)=0$ and therefore
\[
 \Xi(\bref)\ge 0.16192848-0.0048\cdot 5.895825
 -1.3\cdot0.055\Bigl(\frac{10000}{6219}+0.0048\cdot5.282905\Bigr)>0.0168451 .
\]
This check concerns only the endpoint. The lower bound throughout the
interval is justified in Appendix~\ref{app:auxiliary}.

\begin{lem}[Positivity of the multiplier]\label{lem:positivity}
Suppose that the canonical split is used, that $K$ satisfies \eqref{eq:identity-K1}, and that \eqref{eq:identity-P1} holds for the numbers $a_1,\alpha'$. Then $y\ge K\conv\Xi_0\ge0$ on $[0,1+\cutp]$, where $\Xi_0:=W-\alpha'Y-\kappa\Lambda(1/a_1-\hap)_+\one_{[\bref,1]}$. Consequently $k\conv y\ge0$ on $[-1,1]$.
\status{Lean from the two corner tests and kernel domination, Appendix~\ref{app:blocks}}
\end{lem}

\begin{proof}[Idea of the proof]
Because $\Lambda$ is exponential, $\gD(t)=\int\Lambda(\frac{t+r}2)\,\Kl(t-r)\,\Dt(r)\dd r$. The upper bound $\Dt\le1/a_1-\hap$ of Lemma~\ref{lem:split} and \eqref{eq:identity-K1} give $\gD\le K\conv\bigl[\kappa\Lambda(1/a_1-\hap)_+\one_{[\bref,1]}\bigr]$. For $t\ge0$ the term $g^-(t)=g(-t)$ vanishes by \eqref{eq:identity-gzero}. Hence $y=KW-g\ge K\conv\Xi_0$ there. The function $\Xi_0$ vanishes on $[-2\delta,\bref)$ and is nonnegative on $[\bref,1+\cutp+2\delta]$ by \eqref{eq:identity-P1}. The complete proof, with all supports, is in Appendix~\ref{app:identity-positivity}.
\end{proof}

The lemma is the only place where the upper bound $u\le1/a_1$, that is, the choice of the canonical split, enters the sign of the multiplier. By (D1) and (D7) its hypothesis \eqref{eq:identity-P1} holds for our $\mu$. Hence, for every kernel that satisfies \eqref{eq:identity-K1},
\begin{equation}\label{eq:identity-goal}
 J+\frac{J^2}{2\mref}\ge\Phi=\Ecl+\Egap+\Bigl(\Eexc+a_1\int k\conv y\dd e\Bigr)+\frac{\mass e^2}{2\mref},
\end{equation}
and Theorem~\ref{thm:local} follows once a kernel is found, depending on $V$ only, for which $\Phi\ge0$. This is the subject of Sections~\ref{sec:kernels}--\ref{sec:assembly}.

\providecommand{\uM}{\mathsf M}            
\providecommand{\uK}{\mathsf K}            
\providecommand{\uKt}{\widetilde{\mathsf K}}
\providecommand{\Leak}{\mathrm L}           
\providecommand{\prof}{\mathsf q}           
\providecommand{\grp}[1]{\textsf{#1}}      
\providecommand{\lamO}{\lambda_\Omega}     
\section{Smoothing kernels}\label{sec:kernels}

The identity of Section~\ref{sec:identity} contains an auxiliary even function $M$ of integral $1$, supported in a short interval $[-\delta,\delta]$, and $K=M\conv M$. The identity holds for every such $M$; the lower bounds do not. This section states what is required of the kernel, why, and proves that a suitable kernel exists for every possible value of the cluster variance $V$, that is, for every $V\in[0,\Vo]$ with $\Vo=1.63\cdot10^{-5}$ (item (D2) of Proposition~\ref{prop:data}). The complete proofs and the certificates are in Appendix~\ref{app:kernels}.

Fixed parameters: $\lambda=4$, $\ell_0=0.055$, $\Lambda(x)=\ell_0\ee^{\lambda(x-\bref)}$, $\theta=0.95$, $\kappa=1.3$, and $\delta\le0.055$, so that $\cutp+2\delta\le0.16<\bref$. For $V>0$ put
\[
 \Omega:=\sqrt{\theta/V}.
\]
We write $\widehat M(\zeta)=\int M(x)\ee^{-\ii\zeta x}\dd x$; since $M$ has compact support this is an entire function of $\zeta\in\mathbb C$, and it is even because $M$ is even. Let $\cos_+(x)=\cos x$ for $\abs x\le\pi/2$ and $\cos_+(x)=0$ for $\abs x>\pi/2$.

\subsection{The conditions}\label{sec:kernels-conditions}

\begin{defn}[Kernel for $V$]\label{defn:kernels-admissible}
Let $0<V\le\Vo$. A \emph{kernel for $V$} is a finite family $(\eta_i,M_i)_{1\le i\le n}$ with $\eta_i>0$, $\sum_i\eta_i=1$, where each $M_i:\R\to\R$ is bounded, measurable, even, vanishes outside $[-\delta,\delta]$ with $\delta\le0.055$, and has
\begin{equation}\label{eq:kernels-norm}
 \int_\R M_i(x)\dd x=+1 .
\end{equation}
It defines the even functions, supported in $[-2\delta,2\delta]$,
\begin{equation}\label{eq:kernels-K}
 K:=\sum_i\eta_i\,M_i\conv M_i,\qquad
 \Kl(u):=\sum_i\eta_i\int_\R M_i\bigl(\tfrac u2-s\bigr)M_i\bigl(\tfrac u2+s\bigr)\cosh(\lambda s)\dd s .
\end{equation}
When $n\ge2$ we speak of a \emph{mixture}. The kernel is \emph{admissible} if the following four conditions hold.
\begin{enumerate}[label=(K\arabic*),leftmargin=3em]
\item \emph{Positivity.} For every $u\in\R$: $K(u)\ge0$, $\Kl(u)\ge0$ and $\ee^{\lambda\abs u/2}\Kl(u)\le\kappa K(u)$.
\item \emph{Second moment.} By (K1) and \eqref{eq:kernels-norm}, $K$ is a probability density; let $S$ be a random variable with this density. Then
\[ p_2:=\frac\theta V\,E S^2=\frac\theta V\int u^2K(u)\dd u\ \le\ 11.6 . \]
\item \emph{Fourth moment.} $E S^4\le0.00662\,V$. For a fixed profile in the unit coordinates introduced below, $E S^4=C_4V^2$ with a constant $C_4$; the certified bounds in Table~\ref{tab:kernels} are much smaller for small $V$.
\item \emph{Leakage.} With
\begin{equation}\label{eq:kernels-leak}
\begin{gathered}
 d(z):=\cos^2\!\sqrt\theta-\cos_+^2(\sqrt\theta\,z),\\
 \Leak_V(M_i):=\sup_{\xi\ge\Omega}\ d(\xi/\Omega)\,\bigl\lvert\widehat{M_i}\bigl(\xi+\tfrac{\ii\lambda}2\bigr)\bigr\rvert^2,\qquad
 \Leak:=\sum_i\eta_i\,\Leak_V(M_i)
\end{gathered}
\end{equation}
one has $0.6303\times0.8833\;\Leak\le0.1\,V$, with a smaller certified constant for most kernels.
\end{enumerate}
\end{defn}

The function $d$ is nonnegative and nondecreasing on $[1,\infty)$, vanishes at $z=1$, and equals $\cos^2\!\sqrt\theta$ once $\sqrt\theta z\ge\pi/2$. The factor $0.6303\times0.8833=0.55674399$ in (K4) is an upper bound for $a_1I_2$: one has $a_1\le0.6303$ by (D1), and $I_2\le0.8827797<0.8833$ is the bound for $\int\Lambda\Dt^2$ in Lemma~\ref{lem:formreduction}.

\paragraph{Unit coordinates.} All four conditions have a scale-free form. Put
\begin{equation}\label{eq:kernels-unit}
 M_i(x)=\Omega\,\uM_i(\Omega x),\qquad K(u)=\Omega\,\uK(\Omega u),\qquad \Delta:=\Omega\delta,\qquad \lamO:=\lambda/\Omega .
\end{equation}
Then $\uM_i$ is supported in $[-\Delta,\Delta]$, $\lamO\Delta=4\delta\le0.22$, and
\begin{equation}\label{eq:kernels-unitmoments}
 p_2=\int v^2\,\uK(v)\dd v,\quad
 E S^4=\Bigl(\frac V\theta\Bigr)^2\!\int v^4\,\uK(v)\dd v,\quad
 \Leak_V(M_i)=\sup_{z\ge1}d(z)\bigl\lvert\widehat{\uM_i}\bigl(z+\tfrac{\ii\lamO}2\bigr)\bigr\rvert^2 .
\end{equation}
We call $\Delta$ the \emph{shape parameter}. A fixed profile $\uM$ gives, by \eqref{eq:kernels-unit}, one kernel for each $V$; it can be used as long as $\delta=\Delta\sqrt{V/\theta}\le0.055$. In (K2) and in the second formula of \eqref{eq:kernels-unitmoments} the variance $V$ enters only through the scaling, whereas (K1) and (K4) depend on $V$ also through $\lamO=4\sqrt{V/\theta}$. This is the only point where a certificate for a fixed profile must be uniform in a continuous parameter.

\subsection{Why each condition is needed}\label{sec:kernels-why}

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{44mm}@{}}
\toprule
condition & what it gives & used in\\
\midrule
$\int M_i=+1$ & $\int K=1$; $\int M_i\conv\Dt=\int\Dt$, so that $\bigl(\int\Dt\bigr)^2$ can be shared among the components; expansions of $K\conv\varphi$ about $\varphi$ start with the term $\varphi$ & Proposition~\ref{prop:identity}, Lemma~\ref{lem:formreduction}, Theorems~\ref{thm:gap},~\ref{thm:excess}\\
$\delta\le0.055$ & $k\conv K$ lives in $(-\bref,\bref)$, where $W=0$ & all sections\\
(K1) & $k\conv y\ge0$ on $[-1,1]$, so that the unknown measure $\sigma$ may be discarded; $K$ is a probability density & Lemma~\ref{lem:positivity}, Theorems~\ref{thm:cluster}, \ref{thm:gap}, \ref{thm:excess}\\
(K2) & the main loss of the cluster budget is proportional to $E S^2=p_2V/\theta$ & Theorem~\ref{thm:cluster}\\
(K3) & remainders of third and fourth order; for $V\le\Vs$ also, through \eqref{eq:cluster-two}, the bounds for the part of $K$ far from the origin & Theorem~\ref{thm:cluster}\\
(K4) & error made when the multiplier $\widehat k$ is replaced by a constant beyond the frequency $\Omega$ & Lemma~\ref{lem:formreduction}\\
\bottomrule
\end{tabularx}
\end{center}

Two remarks explain the shape of (K1) and (K4).

\emph{On} (K1). Substituting $s=\frac{t+r}2+w$ in $M\conv(\Lambda(M\conv\Dt))(t)=\iint M(t-s)\Lambda(s)M(s-r)\Dt(r)\dd s\dd r$ and using that $w\mapsto M(\frac{t-r}2-w)M(\frac{t-r}2+w)$ is even gives
\begin{equation}\label{eq:kernels-MLf}
 M\conv\bigl(\Lambda\,(M\conv\Dt)\bigr)(t)=\int\Lambda\bigl(\tfrac{t+r}2\bigr)\,\Kl(t-r)\,\Dt(r)\dd r .
\end{equation}
Since $\Lambda(\frac{t+r}2)=\Lambda(r)\ee^{\lambda(t-r)/2}$, (K1) bounds the kernel on the right by $\kappa\Lambda(r)K(t-r)$. The condition $\kappa\ge\ee^{\lambda\delta}$ is unavoidable: when $M(\delta)\ne0$, the quotient $\ee^{\lambda\abs u/2}\Kl(u)/K(u)$ tends to $\ee^{\lambda\delta}$ as $\abs u\to2\delta$. For $\delta=0.055$ this is $1.2461$, and $\kappa=1.3$ leaves a margin of four per cent.

\emph{On} (K4). The cluster law $k=\eta\ac\eta$ enters the quadratic part of the identity through $a_1\ip{\Lambda f}{k\conv f}$. For a probability measure $\eta$ of variance $V$ one has $\widehat k(\xi)=\abs{\widehat\eta(\xi)}^2\ge\cos_+^2(\sqrt V\,\xi)$. For $\abs\xi\le\Omega$ this is at least $\cos^2\!\sqrt\theta$; for $\abs\xi>\Omega$ Section~\ref{sec:coercivity} replaces $\widehat k(\xi)$ by the constant $\cos^2\!\sqrt\theta$. The error is at most $d(\abs\xi/\Omega)$. On the other hand, $\Lambda$ is exponential, so
\[
 \fL=\sqrt\Lambda\,(M\conv\Dt)=\bigl(M\,\ee^{\lambda\,\cdot/2}\bigr)\conv\bigl(\sqrt\Lambda\,\Dt\bigr),\qquad
 \widehat{\fL}(\xi)=\widehat M\bigl(\xi+\tfrac{\ii\lambda}2\bigr)\,\widehat{\sqrt\Lambda\Dt}(\xi),
\]
and by Plancherel's formula the replacement costs at most $a_1\Leak_V(M)\int\Lambda\Dt^2$. This is the last term of Lemma~\ref{lem:formreduction}.

The conditions compete. Small leakage wants $\widehat M$ concentrated on $[-\Omega,\Omega]$. If $\widehat M$ is supported there, then $K=M\conv M$ is not supported in $[-2\delta,2\delta]$; truncating $M$ creates small negative values of $K$. For $V$ not too small a polynomial profile found by linear programming satisfies all conditions. As $V\to0$ the shape parameter $\Delta=\delta\Omega$ tends to infinity, and a second component with a positive, slowly decaying kernel is added with a very small weight to repair the sign of $K$.

\subsection{The theorem}\label{sec:kernels-theorem}

Set
\begin{equation}\label{eq:kernels-VsVb}
\begin{gathered}
 \Vs:=\theta\Bigl(\frac{0.055}{358}\Bigr)^2=2.24224\ldots\cdot10^{-8},\qquad
 \Vm:=\theta\Bigl(\frac{0.055}{41002}\Bigr)^2=1.70938\ldots\cdot10^{-12},\\
 V_{\mathrm u}:=\theta\Bigl(\frac{0.055}{20000}\Bigr)^2=7.184375\cdot10^{-12}.
\end{gathered}
\end{equation}
These are exact rational numbers; $\Vm<V_{\mathrm u}<\Vs<\Vo$.

\begin{thm}[Kernels for every $V$]\label{thm:kernels}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\alph*)}]
\item For every $V\in(0,\Vo]$ there is an admissible kernel for $V$. More precisely, for each row of Table~\ref{tab:kernels} and every $V$ in the closed range of the row (half-open at $0$ in the last row), the kernel named there is admissible for $V$ and satisfies the bounds printed in the row. The ranges cover $(0,\Vo]$; consecutive ranges share their end point.
\item For the fixed two-component rows and the uniform family, throughout their respective ranges, each component satisfies
\begin{equation}\label{eq:kernels-H}
 \int\abs{M_i}\le1.08,\qquad \int\abs x\,\abs{M_i(x)}\dd x\le7\cdot10^{-4},\qquad\int x^2\abs{M_i(x)}\dd x\le3\cdot10^{-6}.
\end{equation}
Moreover $\sum_i\eta_i\bigl(\int\abs{M_i}\bigr)^2\le1.1170$ for fixed mixtures on $[\Vm,\Vs]$,
and $\le1.1158$ for the uniform family on $(0,V_{\mathrm u}]$. At a common endpoint these bounds refer to the indicated choice of profile.
\item For $V=0$ take $n=1$ and $M:=\delta_0$. Then $K=\Kl=\delta_0$, $S=0$, \textup{(K1)} holds as an inequality of measures and \textup{(K2)}, \textup{(K3)} hold with $0$ on the left. Condition \textup{(K4)} is not needed: $V=0$ means $\eta=\delta_{y_0}$, so $\widehat k\equiv1$, and nothing is replaced.
\status{paper + Certificates~\ref{cert:kernels-legendre}--\ref{cert:kernels-uniform-moments}}
\end{enumerate}
\end{thm}

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lllllll@{}}
\toprule
kernel & range of $V$ & $\Delta$ & $p_2\le$ & $E S^4/V\le$ & $P(\abs S\ge0.0602)\le$ & leakage $\le$\\
\midrule
Legendre A & $[1.122\cdot10^{-5},\ \Vo]$ & $13.27$ & $10.092946$ & $6.62\cdot10^{-3}$ & $6.40\cdot10^{-4}$ & $0.0938$\\
Legendre B & $[6.51\cdot10^{-6},\ 1.122\cdot10^{-5}]$ & $16$ & $10.300594$ & $6.09\cdot10^{-3}$ & $1.36\cdot10^{-4}$ & $0.0718$\\
Legendre C & $[1.5\cdot10^{-6},\ 6.51\cdot10^{-6}]$ & $21$ & $10.406882$ & $4.67\cdot10^{-3}$ & $6.13\cdot10^{-5}$ & $0.0976$\\
Legendre G43 & $[4.49\cdot10^{-7},\ 1.5\cdot10^{-6}]$ & $43.5$ & $10.771071$ & $2.57\cdot10^{-3}$ & $1.07\cdot10^{-6}$ & $0.0253$\\
Legendre G80c & $[\Vs,\ 4.49\cdot10^{-7}]$ & $80$ & $10.436861$ & $9.77\cdot10^{-4}$ & $1.75\cdot10^{-8}$ & $0.0129$\\
two-component & $[\Vm,\ \Vs]$ & $358,\dots,34168$ & $11.568050$ & $1.20\cdot10^{-4}$ & $1.18\cdot10^{-6}$ & $0.0444$\\
uniform family & $(0,\ \Vm]$ & $\Delta\ge41002$ & $11.544913$ & $3.79\cdot10^{-5}$ & $5.02\cdot10^{-11}$ & $7.46\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\caption{The kernels. The last column bounds $0.6303\times0.8833\,\Leak/V$. The row ``two-component'' summarizes $26$ profiles, one for each subinterval of Table~\ref{tab:kernels-two}; the largest leakage occurs for $\Delta=358$ and it is below $0.0225$ for all others. The bounds of the last row are proved for all $\Delta\ge20000$, that is, on the larger range $(0,V_{\mathrm u}]$. The column $P(\abs S\ge0.0602)$ is given for information; the proof does not use it.}\label{tab:kernels}
\end{table}

The upper bounds in the table are rounded outwards. The endpoints of the ranges are exact. For the Legendre kernels $\int\abs M$ is at most $1.023148$, $1.036957$, $1.046140$, $1.054426$, $1.054301$ (A, B, C, G43, G80c). The point $0.0602$ lies near $\bref-2\cutp=0.0601971\ldots$, but slightly above it, so the probabilities in the table need not be bounds for $P(\abs S>\bref-2\cutp)$. What Section~\ref{sec:cluster} needs from the part of $K$ far from the origin are the two functionals \eqref{eq:cluster-tails}. They are bounded in Appendix~\ref{app:cluster-functionals}: for the Legendre kernels directly from the polynomials (Table~\ref{tab:cluster-legendre}), for the other kernels by means of $E S^4$ (formula \eqref{eq:cluster-two}).

\subsection{The three families}\label{sec:kernels-families}

\paragraph{Legendre kernels.} $\uM(x)=\Delta^{-1}\,\mathsf p(x/\Delta)$ on $[-\Delta,\Delta]$, where $\mathsf p(x)=\frac1{2m_0}\sum_{j<N}m_jP_{2j}(x)$, $P_{2j}$ is the Legendre polynomial, and the rational coefficients $m_j$ are listed in Tables~\ref{tab:kernels-coef1} and~\ref{tab:kernels-coef2} of the appendix ($N=15,16,20,34,56$). They were produced by numerical optimization, which plays no role in the proof: only the listed polynomials are verified. Condition (K1) is a statement about polynomials in the lag and is checked in exact rational arithmetic for all lags and all admissible $\lamO$; $p_2$, $C_4$ and the bound for $P(\abs S\ge0.0602)$ are exact rational numbers; (K4) is checked in ball arithmetic.

\paragraph{Two-component kernels.} Let
\begin{equation}\label{eq:kernels-r}
\begin{aligned}
 \prof(s)&:=(1-s)^3\,\mathsf r(s),\\
 \mathsf r(s)&:=1+3s+3.12s^2+2.44s^3+16.598s^4-31.837s^5+27.276s^6+19.53s^7,
\end{aligned}
\end{equation}
\begin{equation}\label{eq:kernels-mj}
 \mathsf m(x):=\frac1\pi\int_0^1\prof(s)\cos(sx)\dd s,\qquad
 \mathsf j(x):=\frac1\pi\int_0^1(1-s)\cos(sx)\dd s=\frac{1-\cos x}{\pi x^2}\ \ge0 .
\end{equation}
Thus $\widehat{\mathsf m}(\xi)=\prof(\abs\xi)$ and $\widehat{\mathsf j}(\xi)=1-\abs\xi$ for $\abs\xi\le1$, and both transforms vanish for $\abs\xi\ge1$. With $\mathsf w_3(t):=(1-t^2)^3$, $\mathsf w_2(t):=(1-t^2)^2$ for $\abs t\le1$ and $0$ otherwise, put
\begin{equation}\label{eq:kernels-two}
\begin{gathered}
 \uM_1(x):=\frac1{Z_1}\,\mathsf m(x)\,\mathsf w_3\Bigl(\frac{2x}\Delta\Bigr),\qquad
 \uM_2(x):=\frac1{Z_2}\,\mathsf j(x)\,\mathsf w_2\Bigl(\frac x\Delta\Bigr),\\
 \uK:=(1-\eta)\,\uM_1\conv\uM_1+\eta\,\uM_2\conv\uM_2,
\end{gathered}
\end{equation}
where $Z_1,Z_2>0$ are the integrals that make $\int\uM_1=\int\uM_2=1$. So $\uM_1$ lives on half of the available interval and $\uM_2\ge0$ on all of it. Here $\eta$ is a number, the weight of the second component, and not the law of the cluster; other letters with two meanings are listed in Table~\ref{tab:correspondence-letters}.

The first component is a truncation of the band-limited function $\mathsf m$, whose transform vanishes to third order at the band edge. Without truncation $\mathsf m\conv\mathsf m$ is positive on the range that matters, behaves like $4.13\,v^{-4}$, has second moment $-2\prof''(0)=11.52$, and has no leakage. The truncation changes $\mathsf m\conv\mathsf m$ by an amount of order $\Delta^{-2}v^{-2}$, which for large $v$ is not smaller than $v^{-4}$. The second component adds to $\uK$ the positive floor $\approx2\eta/(\pi v^2)$, at the price $\eta\,p_{2,2}\approx3.4\,\Delta^{-1/2}$ in the second moment, where $p_{2,2}=\int v^2(\uM_2\conv\uM_2)(v)\dd v$.

For $26$ fixed values $\Delta=358,430,\dots,34168$, with $\eta$ close to $5\Delta^{-3/2}$, Theorem~\ref{thm:kernels-sign} proves (K1) simultaneously for the full range $0\le\lamO\Delta\le0.22$. The profile with parameter $\Delta_i$ serves the closed interval $V_{i+1}\le V\le V_i$, $V_i:=\theta(0.055/\Delta_i)^2$, with $\Delta_{27}:=41002$.

\paragraph{The uniform family.} For smaller $V$ infinitely many profiles are needed. There we take $\delta=0.055$ exactly, so that
\begin{equation}\label{eq:kernels-uniformpar}
 \Delta=0.055\,\Omega,\qquad V=\theta\Bigl(\frac{0.055}\Delta\Bigr)^2,\qquad \lamO=\frac{0.22}\Delta,\qquad \eta:=5\,\Delta^{-3/2},
\end{equation}
and \eqref{eq:kernels-two}. Theorem~\ref{thm:kernels-uniform} shows that (K1)--(K4) hold for \emph{every real} $\Delta\ge20000$. For (K1) the same argument works for every $\Delta\ge358$.
In Appendix~\ref{app:kernels} we express the product of the two cutoffs as a
function of $x(v-x)$. This gives two Fourier correction terms and an
integrated cubic error controlled by Plancherel. Six polynomial intervals
suffice for all short lags, and the second component controls the tail.

\subsection{Mixtures}\label{sec:kernels-mixtures}

The identity of Section~\ref{sec:identity} holds for mixtures (Proposition~\ref{prop:identity-mixture}). In short: for fixed $\mu$ the quantity $\Etot$ is an affine function of $y$, and $y=KW-g-g^-$ is linear in the pair $(K,g)$. With $K=\sum_i\eta_iK_i$, $K_i=M_i\conv M_i$, and
\[
 f_i:=M_i\conv\Dt,\qquad g:=\sum_i\eta_ig_i,\qquad g_i:=M_i\conv(\Lambda f_i)+\alpha'K_i\conv Y,
\]
one gets $\Etot=\sum_i\eta_i\Etot[M_i]$ because $\sum_i\eta_i=1$, and Proposition~\ref{prop:identity} applies to each $M_i$. What this means for the four conditions is the following.

\begin{enumerate}
\item \emph{Positivity is needed for the total only.} Lemma~\ref{lem:positivity} uses the kernel through $K$ and through the function \eqref{eq:kernels-MLf}, and $\sum_i\eta_iM_i\conv(\Lambda f_i)(t)=\int\Lambda(\frac{t+r}2)\Kl(t-r)\Dt(r)\dd r$ with the total $\Kl$ of \eqref{eq:kernels-K}. No sign is required of the single $M_i\conv M_i$. This is what makes mixtures useful.
\item \emph{Leakage and coercivity are taken component by component.} The group \grp{Q} becomes $\sum_i\eta_i\,\grp{Q}(f_i)$ and $\bigl(\int\Dt\bigr)^2=\sum_i\eta_i\bigl(\int f_i\bigr)^2$ by \eqref{eq:kernels-norm}. Lemma~\ref{lem:formreduction} is applied to each $f_i$. Hence the leakages add with the weights $\eta_i$, as in \eqref{eq:kernels-leak}, and a component of small weight may leak more. Each linear coupling with $f_i$ is paid from the coercivity of the same component, so that the shares of Table~\ref{tab:allocation} are the same as for a single kernel (Lemma~\ref{lem:coercivity-shares}).
\item \emph{Moments add.} $K$ is the density of a mixture of the signed densities $M_i\conv M_i$, and $\int u^2K=\sum_i\eta_i\,2\int x^2M_i$.
\end{enumerate}

\subsection{How finitely many certificates cover all \texorpdfstring{$V$}{V}}\label{sec:kernels-cover}

The parameter $V$ is continuous in three places, and each is treated by an argument, not by sampling.

\begin{enumerate}
\item \emph{Legendre kernels.} The profile does not depend on $V$. In (K1), $V$ enters only through $\beta:=\lambda\delta=4\Delta\sqrt{V/\theta}$, which runs over a closed interval. The tilted kernel is expanded in powers of $\beta$ and the expansion is written in the Bernstein basis of the interval; positivity of finitely many polynomials in the lag gives (K1) for all $\beta$ in the interval (Lemma~\ref{lem:kernels-bernstein}). In (K4) the rectangle of all $(z,\lamO/2)$ is covered by discs, and $\Leak/V\le\sup\Leak/V_a$ on a subinterval $[V_a,V_b]$.
\item \emph{Two-component kernels.} On $[V_{i+1},V_i]$ the profile is fixed and $\lamO$ runs over the interval from $0.22/\Delta_{i+1}$ to $0.22/\Delta_i$; the product argument in Theorem~\ref{thm:kernels-sign} covers this interval.
\item \emph{Uniform family.} The profile itself changes with $V$. Uniform inequalities and decreasing upper bounds cover the whole half line $\Delta\ge20000$ (Theorem~\ref{thm:kernels-uniform}).
\end{enumerate}

The end points are exact. The certified ranges of the Legendre kernels, listed in Table~\ref{tab:kernels-legendre}, contain the closed ranges of Table~\ref{tab:kernels}: for instance A is certified on $[1.122\cdot10^{-5},\Vo]$ and B on $[6.51\cdot10^{-6},1.1225\cdot10^{-5}]$, so $V=1.122\cdot10^{-5}$ belongs to both. The kernel G80c is certified down to $2.9\cdot10^{-9}<\Vs$, and the first two-component profile has $V_1=\Vs$ by the definition \eqref{eq:kernels-VsVb}. The $26$ intervals $[V_{i+1},V_i]$ have common end points and end at $V_{27}=\Vm$. The uniform family covers $(0,V_{\mathrm u}]\supset(0,\Vm]$. The case $V=0$ is Theorem~\ref{thm:kernels}(c). Hence $[0,\Vo]$ is covered without a gap. The proof of Theorem~\ref{thm:kernels} is completed in Section~\ref{sec:kernels-proof} of the appendix.

\providecommand{\grp}[1]{\textsf{#1}}            
\providecommand{\QC}{\mathcal Q_{\mathrm C}}     
\providecommand{\Kfl}{\mathcal K}                
\providecommand{\Ep}{\mathcal E}                 
\providecommand{\rE}{r_{\mathcal E}}             
\providecommand{\Leak}{\mathrm L}                
\providecommand{\Qst}{Q^{*}}                     

\section{The coercivity inequality}\label{sec:coercivity}

Among the cluster groups of Table~\ref{tab:identity} only one is quadratic in the function $f=M\conv\Dt$, the group \grp{Q}. Together with the part $\frac1{2\mref}(\int\Dt)^2$ of \grp{J2} it forms the quadratic part of $\Ecl$. All other terms that contain $f$ are linear in it, or they are cubic with a small factor. This section proves that the quadratic part is positive definite with room to spare. It bounds the quadratic part from below by an explicit quadratic form $\QC$ that does not depend on the measure $\mu$ except through the two numbers $a_1$ and $\alpha'$ (Lemma~\ref{lem:formreduction}), it states the lower bound for $\QC$ (Theorem~\ref{thm:coercivity}), and it fixes how this lower bound is shared among the linear and cubic terms of the later sections (Lemma~\ref{lem:coercivity-shares}, Table~\ref{tab:allocation}). Complete proofs are in Appendix~\ref{app:coercivity}.

\subsection{An explicit lower bound for the quadratic part}\label{sec:coercivity-form}

The notation is that of Section~\ref{sec:identity}. Recall $\Lambda(x)=\ell_0\ee^{\lambda(x-\bref)}$ with $\lambda=4$, $\ell_0=0.055$, and $\theta=0.95$. The weight $\Lambda$ is removed by passing to
\begin{equation}\label{eq:coercivity-fL}
 \fL:=\sqrt\Lambda\,f,\qquad f=M\conv\Dt,\qquad \supp\fL\subset I_\delta:=[\bref-\delta,1+\delta]\subset I':=[\bref-0.055,\,1.055].
\end{equation}
We write $\norm\cdot$ and $\ip\cdot\cdot$ for the norm and the inner product of $L^2$. Put $v:=1-\mref W$. Since $\int M=1$, we have $\int f=\int\Dt$, and the quadratic part is
\begin{equation}\label{eq:coercivity-quadratic}
 \grp{Q}+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2
 =\frac1{2\mref}\ip{v\conv f}{f}+a_1\ip{\Lambda f}{k\conv f}+\ip{\Lambda f}{u\ac f}+\ip{\Lambda f}{f\ac\hap}+\alpha'\ip{Y}{f\ac f}.
\end{equation}
The first, the fourth and the fifth term are quadratic forms in $\fL$ with explicit kernels. The other two contain the unknown objects $k$ and $u$. They enter only through three facts: $k=\eta\ac\eta$ for a probability measure $\eta$ on $[0,\cutp)$ of variance $V$; $0\le u\le1/a_1$; and $u=0$ outside $[\bref,1]$. The following definitions express the worst case.

\paragraph{The floor of $\widehat k$.} The Fourier transform of $k$ is $\widehat k=\abs{\widehat\eta}^2\ge0$, and for small frequencies it cannot be small, since $\widehat k(\xi)\ge\cos^2(\sqrt V\,\xi)$ for $\sqrt V\abs\xi\le\pi/2$ (Lemma~\ref{lem:coercivity-cosine}). We use this bound up to the frequency $\Omega=\sqrt{\theta/V}$ and continue it by a constant. For $V\ge0$ let
\begin{equation}\label{eq:coercivity-floor}
 \chi_V(\xi):=\cos^2\bigl(\min\{\sqrt V\,\abs\xi,\sqrt\theta\}\bigr),\qquad
 \ip{F}{\Kfl_VF}:=\frac1{2\pi}\int\chi_V(\xi)\,\abs{\widehat F(\xi)}^2\dd\xi ,
\end{equation}
where $\widehat F(\zeta)=\int F(x)\ee^{-\ii\zeta x}\dd x$. Thus $k_\theta\le\Kfl_V\le1$ with $k_\theta:=\cos^2\sqrt\theta=0.31520741\ldots$

\paragraph{The worst density $u$.} Let $\Ep$ be the integral operator with the nonnegative symmetric kernel
\begin{equation}\label{eq:coercivity-pair}
 \Ep(x,y):=\tfrac12\,\ee^{-\lambda\abs{x-y}/2}\,\one_{\{\bref\le\abs{x-y}\le1\}},\qquad
 \rE:=\text{the largest eigenvalue of }\Ep\text{ on }L^2(I').
\end{equation}

\paragraph{The form.} With $E(x):=\ee^{-\lambda(x-\bref)/2}$, so that $1/\sqrt{\Lambda(x)\Lambda(y)}=E(x)E(y)/\ell_0$, let
\begin{equation}\label{eq:coercivity-c}
 c(x,y):=\frac{E(x)E(y)}{2\ell_0}\Bigl[\frac{v(x-y)}{\mref}+\alpha'\,Y(\abs{x-y})\Bigr]
 +\cosh\bigl(\tfrac\lambda2(x-y)\bigr)\,\hap(x+y)+\frac{\Ep(x,y)}{2a_1},
\end{equation}
where $\hap=h+\alpha'p$ and $Y$ is the response function \eqref{eq:identity-Y}; both vanish to the left of $\bref$, and $\hap$ also vanishes to the right of $1$. We define the bounded self-adjoint operator
\begin{equation}\label{eq:coercivity-QC}
 \QC:=a_1\Kfl_V-\frac{\rE}{2a_1}+C ,\qquad C:=\text{integral operator on }L^2(I')\text{ with kernel }c .
\end{equation}
It depends on $(a_1,\alpha')$ and, through $\Kfl_V$ only, on $V$. For $x,y\in I'$ one has $\abs{x-y}\le1-\bref+0.11<0.9499$, so the cut-off at $1$ in \eqref{eq:coercivity-pair} is never active, and only the values of $Y$ on $[\bref,0.95]$ occur.

\paragraph{The two losses.} The factor $\Lambda$ does not commute with $k$, which costs a small multiple of $V$; and the frequencies above $\Omega$ are not covered by the cosine bound. For a smoothing kernel $M$ let
\begin{equation}\label{eq:coercivity-leak}
 \Leak_V(M):=\sup_{\abs\xi\ge\Omega}\Bigl(\cos^2\sqrt\theta-\cos_+^2(\sqrt V\,\xi)\Bigr)\,\bigl\lvert\widehat M(\xi+\tfrac{\ii\lambda}2)\bigr\rvert^2 ,
 \qquad \cos_+(s):=\cos(s)\,\one_{\{\abs s\le\pi/2\}},
\end{equation}
and $\Leak_0(M):=0$. For a single kernel this is the quantity $\Leak$ of \eqref{eq:kernels-leak} in condition (K4); for a mixture, $\Leak=\sum_i\eta_i\Leak_V(M_i)$. Finally, let $I_2$ be the largest value of $\int\Lambda\Dt^2$ allowed by the bounds of Lemma~\ref{lem:split}:
\begin{equation}\label{eq:coercivity-I2}
 I_2:=\sup_{(a_1,\alpha')}\int_{\bref}^1\Lambda\,\max\Bigl\{\hap^2,\Bigl(\frac1{a_1}-\hap\Bigr)^2\Bigr\}\dd x,
\end{equation}
where $(a_1,\alpha')$ ranges over the rectangle $[0.621922,0.630288]\times[-0.004679,0.006212]$.

\begin{lem}[Reduction to an explicit form]\label{lem:formreduction}
Let $0\le V\le\Vo=1.63\cdot10^{-5}$ and $0\le\delta\le0.055$. Let $k=\eta\ac\eta$ with a probability measure $\eta$ on $[0,\cutp)$ of variance $V$, let $M$ be a smoothing kernel (Section~\ref{sec:identity-kernel}) with support in $[-\delta,\delta]$, let $a_1>0$ and $\alpha'$ be real numbers, and let $u$ be a Borel function with $0\le u\le1/a_1$ on $[\bref,1]$ and $u=0$ elsewhere. Then, with $\Dt=u-\hap$ and $f$, $\fL$ as in \eqref{eq:coercivity-fL},
\begin{equation}\label{eq:coercivity-reduction}
 \grp{Q}+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2\ \ge\ \ip{\fL}{\QC\,\fL}-\frac{\lambda^2}4\cosh\Bigl(\frac{\lambda\cutp}2\Bigr)a_1V\,\norm{\fL}^2-a_1\Leak_V(M)\int\Lambda\Dt^2 .
\end{equation}
If $(a_1,\alpha')$ lies in the rectangle used in \eqref{eq:coercivity-I2}, then the last two terms are at least $-2.5338\,V\norm{\fL}^2$ and $-a_1I_2\,\Leak_V(M)$, and $I_2\le0.8827797$. \status{paper + Certificate~\ref{cert:coercivity-I2}}
\end{lem}

We call the second term the \emph{floor loss} and the third the \emph{leakage}. At $V=\Vo$ the floor loss is at most $4.1301\cdot10^{-5}\norm{\fL}^2$, which is about one thousandth of what is available. For the selected kernels the leakage is bounded by a small multiple of $V$ because the kernels of Section~\ref{sec:kernels} are designed to make $\Leak_V(M)$ small; it is paid in the cluster budget.

The complete proof is in Section~\ref{app:coercivity-reduction}. It has one step for each term. (1) $\frac1{2\mref}\ip{v\conv f}f$, $\ip{\Lambda f}{f\ac\hap}$ and $\alpha'\ip Y{f\ac f}$ are the corresponding parts of $\ip{\fL}{C\fL}$, after symmetrization in $x$ and $y$. (2) $a_1\ip{\Lambda f}{k\conv f}=a_1\int\cosh(\lambda z/2)(\fL\ac\fL)(z)\dd k(z)$; replacing the hyperbolic cosine by $1$ costs the floor loss, and then Parseval's formula and the bound for $\widehat k$ give $a_1\ip{\fL}{\Kfl_V\fL}$ minus the leakage. (3) In $\ip{\Lambda f}{u\ac f}=\int_{\bref}^1u(s)\,\ee^{-\lambda s/2}(\fL\ac\fL)(s)\dd s$ write $u=\frac1{2a_1}(1+\omega)$ with $\abs\omega\le1$. The part with $1$ is $\frac1{2a_1}\ip{\fL}{\Ep\fL}$, and the part with $\omega$ is at least $-\frac1{2a_1}\ip{\abs{\fL}}{\Ep\abs{\fL}}\ge-\frac{\rE}{2a_1}\norm{\fL}^2$, because $\Ep$ has a nonnegative kernel.

\begin{rem}[Mixtures]\label{rem:coercivity-mixtures}
For a mixture $K=\sum_i\eta_iM_i\conv M_i$ the group \grp{Q} is $\sum_i\eta_i\grp{Q}(f_i)$ with $f_i=M_i\conv\Dt$, and $(\int\Dt)^2=\sum_i\eta_i(\int f_i)^2$ because $\int M_i=1$ for every $i$. The lemma applies to each $i$. The right side of \eqref{eq:coercivity-reduction} becomes $\sum_i\eta_i\ip{F_i}{\QC F_i}$ with $F_i:=\sqrt\Lambda f_i$, minus the floor loss with $\sum_i\eta_i\norm{F_i}^2$, minus the leakage with $\sum_i\eta_i\Leak_V(M_i)$.
\end{rem}

\subsection{The inequality}\label{sec:coercivity-theorem}

The kernel of $C$ is square integrable on $I'\times I'$.
For $V>0$ the compression of $\Kfl_V-k_\theta$ to $L^2(I')$ also
has a square integrable kernel because its multiplier before compression
is bounded with bounded support. Both operators are compact. Hence for
$V>0$ the essential spectrum of $\QC$ consists of
$a_1 k_\theta-\rE/(2a_1)$. For $V=0$ we have $\Kfl_0=1$, and the
corresponding point is $a_1-\rE/(2a_1)$. The proof below treats both
cases by comparison with $\Kfl_{\Vo}$ and keeps two positive terms
in the directions needed to estimate the gap.

Let $w_c:=W-W(\bref)$ on $[\bref,1]$ and $w_c:=0$ on $(-\infty,\bref)$; let $h_c:=0$ on $(-\infty,\bref)$, $h_c:=h$ on $[\bref,1]$, $h_c:=1/\aref$ on $(1,\infty)$. On $[\bref,1]$ put
\begin{equation}\label{eq:coercivity-f1Lb}
 f_1:=\frac{W'}{\sqrt\Lambda}+\sqrt\Lambda\,h',\qquad
 L_{\bref}(r):=\frac{w_c(r)-w_c(r-\bref)}{\sqrt{\Lambda(r)}}+\sqrt{\Lambda(r)}\,\bigl(h_c(r+\bref)-h(r)\bigr),
\end{equation}
and extend both functions by $0$. The derivatives exist except at finitely many points. Then
\begin{equation}\label{eq:coercivity-omega}
 \omega_1:=\frac{f_1}{\norm{f_1}},\qquad \omega_2:=\frac{L_{\bref}-\ip{L_{\bref}}{\omega_1}\omega_1}{n_2},\qquad n_2:=\bigl\lVert L_{\bref}-\ip{L_{\bref}}{\omega_1}\omega_1\bigr\rVert .
\end{equation}
These are two fixed orthonormal functions, independent of $\mu$, $a_1$, $\alpha'$, $V$ and of the kernel $M$. Their certified constants are
\begin{equation}\label{eq:coercivity-omegaconst}
 \norm{f_1}=5.725347019\ldots,\qquad \ip{L_{\bref}}{\omega_1}=0.692379399\ldots,\qquad n_2=0.288523568\ldots
\end{equation}
They come from the gap. For $V=0$, $M=\delta_0$ and $\alpha'=0$, a unit mass of $G$ at the point $x$ acts on $\fL$ through the function
$L_x(r)=[w_c(r)-w_c(r-x)]/\sqrt{\Lambda(r)}+\sqrt{\Lambda(r)}\,[h_c(r+x)-h_c(r)]$ (Section~\ref{sec:gapexcess}). On $[\bref,1]$ this is $x f_1+o(x)$ in $L^2$ as $x\downarrow0$,
by bounded difference quotients and dominated convergence.
For $x=\bref$ it is $L_{\bref}$ on that interval. So $\omega_1,\omega_2$ span the directions of the gap couplings at the two ends of $(0,\bref)$. Nothing in the proof depends on this motivation.

\begin{thm}[Coercivity inequality]\label{thm:coercivity}
Let
\[
 \varrho_0:=0.041,\qquad \varrho_1:=1,\qquad \varrho_2:=0.25 .
\]
For every $(a_1,\alpha')\in[0.6219,0.6303]\times[-0.0048,0.0071]$, every $V\in[0,\Vo]$ and every $F\in L^2(I')$,
\begin{equation}\label{eq:coercivity-main}
 \ip F{\QC F}\ \ge\ (\varrho_0+0.00593)\,\norm F^2+\varrho_1\ip{\omega_1}F^2+\varrho_2\ip{\omega_2}F^2 .
\end{equation}
In particular \eqref{eq:coercivity-main} holds for all $F$ supported in $I_\delta$, for every $\delta\in[0,0.055]$. \status{paper + Certificate~\ref{cert:integer-coercivity}. See also \ref{cert:coercivity-P1} and \ref{cert:coercivity-P0}}
\end{thm}

The rectangle contains all pairs $(a_1,\alpha')$ allowed by (D1) and (D7). The surplus $0.00593$ is not used anywhere below; it is a safety margin.

\begin{cor}[Lower bound for the quadratic part]\label{cor:coercivity-use}
Let $V$, $\delta$, $k$, $M$, $u$ be as in Lemma~\ref{lem:formreduction}, and let $(a_1,\alpha')\in[0.621922,0.630288]\times[-0.004679,0.006212]$. Then
\[
 \grp{Q}+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2\ \ge\ (\varrho_0-2.5338\,V)\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2-a_1I_2\,\Leak_V(M).
\]
For mixtures the same holds with $\sum_i\eta_i$ in front of the terms formed with $F_i$ and $M_i$. \status{paper + certificates}
\end{cor}

\begin{proof}
Lemma~\ref{lem:formreduction}, Theorem~\ref{thm:coercivity} for $F=\fL\in L^2(I_\delta)$, and Remark~\ref{rem:coercivity-mixtures}.
\end{proof}

\subsection{How the theorem is proved}\label{sec:coercivity-proof}

\emph{Three reductions make the problem finite.} First, $\chi_V$ decreases when $V$ increases, so $V=\Vo$ is the worst case. Secondly, for fixed $F$ the difference of the two sides of \eqref{eq:coercivity-main} is
\[
 \text{const}+a_1\ip F{\Kfl_{\Vo}F}+\alpha'\times\text{const}-\frac1{2a_1}\ip F{(\rE-\Ep)F},
\]
and $\rE-\Ep\ge0$. This is a concave function of $(a_1,\alpha')$, so its minimum over the rectangle is attained at one of the \emph{four corners}. Thirdly, $\rE$ may be replaced by any upper bound and $I'$ by the slightly larger interval of Section~\ref{app:coercivity-finite}.

\emph{At a corner the operator is discretized, and the discarded part is bounded.} Let $P$ be the orthogonal projection onto a space of piecewise polynomials on a uniform mesh of width $t$ that has $\bref$ and $1$ among its nodes. The compression of the operator to the range of $P$ is a finite matrix whose entries are one-dimensional integrals of piecewise polynomials, exponentials and sine integrals; they are enclosed in ball arithmetic. For the complement one needs $\norm{(1-P)CF}$. The kernel $c$ is piecewise smooth and jumps across the lines $\abs{x-y}=\bref$ and $x+y=1$. Hence $CF$ has a square integrable derivative with an explicit bound, and a Poincar\'e inequality on each cell gives $\norm{(1-P)C}\le\beta_C$ with $\beta_C$ of order $t$. The floor operator needs separate care. Its band-limited part $\Kfl^{\mathrm s}:=\Kfl_{\Vo}-k_\theta$ oscillates at the frequency $\Omega_0=\sqrt{\theta/\Vo}\approx241$, and the crude norm of its derivative would spoil the estimate. But $\Kfl^{\mathrm s}\ge0$, so that its coupling with the complement can be kept as a matrix and compared with the form itself. A Schur complement argument then reduces the theorem to the positivity of an explicit real symmetric matrix.

\emph{An integer test suffices.} The proof in
Section~\ref{app:coercivity-integer} integrates the regular derivative
in the sum and difference variables. A Fourier bound handles the
unresolved part of the band operator. Each remaining matrix is compared
with an integer Gram matrix, with a strictly positive residual certified
by diagonal dominance. The choice of factor is unrestricted. In particular,
a floating-point routine can propose a factor without any assumption about
its numerical accuracy. The proof from the integer tests and
operator estimates, including the passage through the four corners
to the quadratic bound, is formalized as described in
Appendix~\ref{app:spectrum}.

\emph{Two further tests.} The matrix is shown to be positive definite in floating-point arithmetic with a proved error bound. A Cholesky factorization that runs to completion certifies positivity up to an explicit shift, here below $3\cdot10^{-9}$ (Demmel's criterion~\cite{demmel}), or its residual is bounded a posteriori (Appendix~\ref{app:coercivity-floating}).

This was done twice, with different element spaces, different treatments of the complement and of the floor operator, separately written programs, and different positivity tests. The two computations share the formula for $\QC$, the approximations of the reference functions and a library for piecewise polynomials in ball arithmetic. Table~\ref{tab:coercivity-corners} shows the outcome. Each of the two columns ``certified'' proves the theorem; the smaller one is quoted in \eqref{eq:coercivity-main}.

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}ccccc@{}}
\toprule
 & \multicolumn{2}{c}{piecewise linear, $N=600$} & \multicolumn{2}{c}{piecewise constant, $N=1252$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
corner $(a_1,\alpha')$ & certified & Galerkin value & certified & Galerkin value\\
\midrule
$(0.6219,\,-0.0048)$ & $0.00593$ & $0.00638$ & $0.00626$ & $0.00686$\\
$(0.6219,\,\phantom{-}0.0071)$ & $0.00684$ & $0.00731$ & $0.00709$ & $0.00774$\\
$(0.6303,\,-0.0048)$ & $0.01076$ & $0.01122$ & $0.01106$ & $0.01168$\\
$(0.6303,\,\phantom{-}0.0071)$ & $0.01158$ & $0.01205$ & $0.01181$ & $0.01246$\\
\bottomrule
\end{tabular}
\caption{Lower bounds for $\QC-\varrho_0-\varrho_1\ip{\omega_1}{\cdot}\omega_1-\varrho_2\ip{\omega_2}{\cdot}\omega_2$ at the corners, rounded down. The ``Galerkin values'' are the smallest eigenvalues of the finite matrices, rounded to nearest and computed without error control. They approximate the bottom of the spectrum from above, are printed for orientation only, and are not used in the proof. The two halves of the table belong to two slightly different intervals containing $I'$, so a value of one half is not a bound for the other.}
\label{tab:coercivity-corners}
\end{table}

\subsection{Paying for linear terms: the shares}\label{sec:coercivity-shares}

The remaining terms with $f$ have the form $\ip L{\fL}$ for explicit functions $L$. They are absorbed by completing the square against parts of the right side of Corollary~\ref{cor:coercivity-use}. A \emph{share} is a triple $(r,r_1,r_2)$ with $r>0$, $r_1,r_2\ge0$; it stands for the form $r\norm F^2+r_1\ip{\omega_1}F^2+r_2\ip{\omega_2}F^2$. The \emph{cost} of $L\in L^2(I')$ at this share is
\begin{equation}\label{eq:coercivity-Qstar}
 \Qst(L):=\frac{c_1^2}{4(r+r_1)}+\frac{c_2^2}{4(r+r_2)}+\frac{\norm{L-c_1\omega_1-c_2\omega_2}^2}{4r},\qquad c_i:=\ip L{\omega_i}.
\end{equation}

\begin{lem}[Shares]\label{lem:coercivity-shares}
Let $(r,r_1,r_2)$ be a share.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $F,L\in L^2(I')$: $\ \ip LF+r\norm F^2+r_1\ip{\omega_1}F^2+r_2\ip{\omega_2}F^2\ge-\Qst(L)$, and $-\Qst(L)$ is the minimum over $F$.
\item Let $\nu$ be a finite positive measure on a measurable space, $\mass\nu\le\nu_0$, and let $(L_x)$ be a measurable family in $L^2(I')$ with $\int\norm{L_x}^2\dd\nu(x)<\infty$. Then for all $F\in L^2(I')$
\[
 \int\ip{L_x}F\dd\nu(x)+r\norm F^2+r_1\ip{\omega_1}F^2+r_2\ip{\omega_2}F^2\ \ge\ -\nu_0\int\Qst(L_x)\dd\nu(x).
\]
\item Let $\eta_i\ge0$, $F_i\in L^2(I')$ and $L^{(i)}_x$ be finitely many weights, functions and families as in \textup{(ii)}. Then
\[
 \sum_i\eta_i\Bigl[\int\ip{L^{(i)}_x}{F_i}\dd\nu(x)+r\norm{F_i}^2+r_1\ip{\omega_1}{F_i}^2+r_2\ip{\omega_2}{F_i}^2\Bigr]\ge-\nu_0\int\sum_i\eta_i\,\Qst\bigl(L^{(i)}_x\bigr)\dd\nu(x).
\]
\end{enumerate}\status{paper}
\end{lem}

\begin{proof}
(i) Decompose $F=x_1\omega_1+x_2\omega_2+F^\perp$ with $F^\perp$ orthogonal to $\omega_1,\omega_2$, and $L$ in the same way with components $c_1,c_2,L^\perp$. The left side is
\[
 \bigl[(r+r_1)x_1^2+c_1x_1\bigr]+\bigl[(r+r_2)x_2^2+c_2x_2\bigr]+\bigl[r\norm{F^\perp}^2+\ip{L^\perp}{F^\perp}\bigr],
\]
and the three brackets are minimized separately. (ii) Let $n:=\mass\nu$. If $n=0$ there is nothing to prove. Otherwise the left side is $\int\frac1n\bigl[\ip{nL_x}F+r\norm F^2+r_1\ip{\omega_1}F^2+r_2\ip{\omega_2}F^2\bigr]\dd\nu(x)$. By (i) it is at least $-\frac1n\int\Qst(nL_x)\dd\nu=-n\int\Qst(L_x)\dd\nu$, and $n\le\nu_0$, $\Qst\ge0$. (iii) is (ii) for each $i$, multiplied by $\eta_i$ and summed.
\end{proof}

Part (ii) pays for the whole family $(L_x)$ with a single share. The cost is quadratic in the mass of $\nu$: a gap measure $G$ of mass $\gamma$ costs $\gamma\int\Qst(L_x)\dd G(x)$, and this is compared with terms that are linear in $G$. By (iii) mixtures need no additional room: every component $F_i$ carries its own copy of the inequality with weight $\eta_i$.

Table~\ref{tab:allocation} distributes the right side of Corollary~\ref{cor:coercivity-use}. Two entries pay cubic terms. In the gap budget the pairing of $\Lambda f$ with $G\ac f$ is bounded by $\gamma\norm{\fL}^2$, and $\gamma\le0.004416$ by (D7). In the excess budget the cubic terms are bounded by $0.00107\,\norm{\fL}^2$. Both bounds are proved in Section~\ref{sec:gapexcess}.

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{54mm}lll@{}}
\toprule
used by & for & part of $\varrho_0$ & part of $\varrho_1$ & part of $\varrho_2$\\
\midrule
cluster budget, Section~\ref{sec:cluster} & linear terms \grp{ell} and those with the factor $\alpha'$; floor loss & $0.0158$ & $0$ & $0$\\
gap budget, Section~\ref{sec:gapexcess} & linear couplings $L_x$ & $0.010$ & $0.5$ & $0.20$\\
gap budget & cubic term $\le\gamma\norm{\fL}^2$ & $0.004416$ & $0$ & $0$\\
excess budget, Section~\ref{sec:gapexcess} & linear couplings $E_t$ & $0.00894$ & $0.3$ & $0.05$\\
excess budget & cubic terms & $0.00107$ & $0$ & $0$\\
\midrule
total & & $0.040226$ & $0.8$ & $0.25$\\
available & Theorem~\ref{thm:coercivity} & $0.041$ & $1$ & $0.25$\\
\midrule
remainder & & $0.000774$ & $0.2$ & $0$\\
\bottomrule
\end{tabular}
\caption{Allocation of the coercivity inequality. All entries are exact decimals.}
\label{tab:allocation}
\end{table}

The table is exact arithmetic:
\begin{equation}\label{eq:coercivity-allocation}
\begin{gathered}
 0.041-0.0158-0.010-0.004416-0.00894-0.00107=0.000774>0,\\
 1-0.5-0.3=0.2,\qquad 0.25-0.20-0.05=0 .
\end{gathered}
\end{equation}
No part is used twice: Sections~\ref{sec:cluster} and~\ref{sec:gapexcess} state their results with exactly these shares, and Section~\ref{sec:assembly} adds them.

\providecommand{\grp}[1]{\textsf{#1}}   
\providecommand{\gD}{g_{D}}             
\providecommand{\Uh}{U_h}               
\providecommand{\taub}{\tau_b}          
\providecommand{\Leak}{\mathrm L}       
\providecommand{\tailK}{\mathfrak t}    
\providecommand{\tailE}{\mathfrak e}    
\providecommand{\Meff}{M_{\mathrm{eff}}}

\section{The cluster budget}\label{sec:cluster}

We now bound the cluster part $\Ecl$ of the identity, defined in \eqref{eq:identity-Ecl}, from below. It consists of twelve whole groups of Table~\ref{tab:identity} and of the part $\frac1{2\mref}(\int\Dt)^2$ of \grp{J2}. Among the three parts of \eqref{eq:identity-assembly} it is the only one that produces a positive multiple of the cluster variance $V$. That multiple is what pays, in Section~\ref{sec:assembly}, for gap mass close to $0$.

This section states the bound, explains where the positive term comes from and shows how every loss is paid. The complete proofs, the input constants and the certificates are in Appendix~\ref{app:cluster}.

\subsection{Setting}\label{sec:cluster-setting}

Throughout, $a_1$ and $\alpha'$ are two \emph{independent} parameters in the box
\begin{equation}\label{eq:cluster-box}
 0.621922\le a_1\le0.630288,\qquad -0.004679\le\alpha'\le0.006212 .
\end{equation}
By (D1) and (D7) the box contains the pair $(a_1,\alpha')$ of every measure that we have to treat. Let $0<V\le\Vo$, let $\eta$ be a probability measure on $[0,\cutp)$ with variance $V$, and let $k=\eta\ac\eta$. Let $(\eta_i,M_i)$ be a kernel for $V$ in the sense of Definition~\ref{defn:kernels-admissible}. Finally let $u$ be \emph{admissible}: a Borel function that vanishes outside $[\bref,1]$ and satisfies $0\le u\le1/a_1$ there. As before
\[
 \Dt=u-\hap,\qquad f_i=M_i\conv\Dt,\qquad \gD=\sum_i\eta_iM_i\conv(\Lambda f_i).
\]
So $\Ecl$ is a function of $a_1$, $\alpha'$, $\eta$, the kernel and $u$. Feasibility is not used in this section, and neither is the relation $\alpha'=a_1+\gamma-\aref$. For a mixture we write
\begin{equation}\label{eq:cluster-mixnorm}
 \norm{\fL}^2:=\sum_i\eta_i\int\Lambda f_i^2,\qquad
 \ip{\omega}{\fL}^2:=\sum_i\eta_i\Bigl(\int\omega\sqrt\Lambda f_i\Bigr)^2,\qquad
 \Meff^2:=\sum_i\eta_i\Bigl(\int\abs{M_i}\Bigr)^2 .
\end{equation}
For a single kernel these are the usual quantities and $\Meff=\int\abs M$.

\paragraph{Random variables.} By (K1) the function $K$ is a probability density. Let $S$ have density $K$; let $Z=y'-y$ with $y,y'$ independent of law $\eta$, so that $Z$ has law $k$; let $Z'$ be a copy of $Z$; and let all of these be independent. Put
\[
 T:=S+Z,\qquad R:=Z+Z' .
\]
All four variables are symmetric, $E Z^2=2V$, and $\abs T<2\delta+\cutp\le0.16<\bref$. Convolution with $K$, with $K_2=k\conv K$ and with $k\conv k$ is averaging over $S$, $T$ and $R$. We use the normalized moments
\begin{equation}\label{eq:cluster-moments}
\begin{gathered}
 s_1:=E\abs S,\qquad s_2:=\frac{E S^2}V=\frac{p_2}\theta,\qquad s_3:=\frac{E\abs S^3}V,\qquad s_4:=\frac{E S^4}V,\\
 t_2:=s_2+2,\qquad t_3:=s_3+6s_1+2\cutp,\qquad t_4:=s_4+12s_2V+2\cutp^2,
\end{gathered}
\end{equation}
for which $E T^2=t_2V$, $E\abs T^3\le t_3V$, $E T^4\le t_4V$ (Lemma~\ref{lem:cluster-moments}), and the two tail functionals
\begin{equation}\label{eq:cluster-tails}
 \tailK:=E\bigl[(\bref-\abs S)^{-2};\ \abs S>\bref-2\cutp\bigr],\qquad
 \tailE:=\frac1V\,E(S-r_0)_+,\quad r_0:=0.042642202 .
\end{equation}

\subsection{The theorem}\label{sec:cluster-theorem}

The bound is an explicit function of $V$ and of the functionals $s_j$, $\tailK$, $\tailE$, $\Meff$, $\Leak$ of the kernel. Put $x_-:=\max(-x,0)$ and
\begin{equation}\label{eq:cluster-r}
 r:=0.0158-2.533769\,V .
\end{equation}
The numbers
\begin{equation}\label{eq:cluster-n}
\begin{aligned}
 n_\ell&:=13.629989\,V^{1/2}+0.239747\,V^{1/4},&\qquad n_{\mathcal D}&:=22.746924,\\
 n_A&:=125.303391\,V^{1/2}+48.789102\,V^{1/4},
\end{aligned}
\end{equation}
bound the terms that are linear in $\fL$: $n_\ell$ those without $\alpha'$, $n_A$ those with the factor $\alpha'$, and $n_{\mathcal D}$ those with the factor $\alpha'^2$ (Proposition~\ref{prop:cluster-couplings}). They enter through
\begin{equation}\label{eq:cluster-x}
\begin{aligned}
 d_1&:=\frac{\Meff^2}{2r}\,n_\ell n_A,& d_2&:=\frac{\Meff^2}{4r}\bigl(Vn_A^2+2V^{1/2}n_\ell n_{\mathcal D}\bigr),\\
 d_3&:=\frac{\Meff^2}{2r}\,V^{1/2}n_An_{\mathcal D},& d_4&:=\frac{\Meff^2}{4r}\,n_{\mathcal D}^2 .
\end{aligned}
\end{equation}
The upper sign in the following formulas belongs to $\alpha'\ge0$, the lower to $\alpha'<0$:
\begin{equation}\label{eq:cluster-c}
\begin{aligned}
 c_1^+&:=-25.663279-2.283874\,t_2-0.024668\,t_3-2.337008\,s_3-6.398829\,s_4-2.342193\,\tailK-d_1,\\
 c_1^-&:=10.353323+0.741141\,t_2-0.661556\,t_3-3.681019\,s_2-0.161071\,s_3-0.441020\,s_4\\
 &\qquad-2.342193\,\tailK-6.200548\,\tailE-d_1,\\
 c_3^+&:=-12.750071+23.978665\,t_2V-12.853570\,s_2V-d_3,\\
 c_3^-&:=12.750070-15.573540\,(t_2V)^{1/2}-91.196635\,t_2V-29.017704\,s_2V-d_3,\\
 c_2^+&:=2.301765+0.824952\,t_2V-58.839909\,s_2V-1.646292\,s_3V-d_2\\
 &\qquad+0.006212\min(0,c_3^+)-0.006212^2d_4,\\
 c_2^-&:=2.301765+0.824952\,t_2V-58.839909\,s_2V-d_2+0.004679\min(0,c_3^-)-0.004679^2d_4 .
\end{aligned}
\end{equation}
With these abbreviations let
\begin{equation}\label{eq:cluster-beta}
\begin{aligned}
 \bcl(V):={}&2.1528-22.6\Bigl(s_2V+\frac{\cutp^2}6\Bigr)-0.155368001\,(s_2+2.7\,s_4)\\
 &-0.035017\,t_3-0.095877\,t_4-0.112552\,\tailK-0.556406\,\frac{\Leak}V\\
 &-\frac{\Meff^2n_\ell^2}{4r}-V\max\biggl(\frac{(c_1^+)_-^2}{4c_2^+},\ \frac{(c_1^-)_-^2}{4c_2^-}\biggr).
\end{aligned}
\end{equation}
The first line is the main term. The second line contains the losses of the groups \grp{KK} and \grp{LS} and the leakage of the kernel. The last line contains the price of the terms linear in $\fL$ and of the terms with $\alpha'$.

\begin{thm}[Cluster budget]\label{thm:cluster}
Let $(a_1,\alpha')$ be in the box \eqref{eq:cluster-box}, let $u$ be admissible, and let $\varrho_0=0.041$, $\varrho_1=1$, $\varrho_2=0.25$, $\omega_1$, $\omega_2$ be as in Theorem~\ref{thm:coercivity}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $0<V\le\Vo$, let $\eta$ be a probability measure on $[0,\cutp)$ with variance $V$, and take a kernel for $V$ that satisfies \textup{(K1)} and for which $c_2^+>0$ and $c_2^->0$. Then
\begin{equation}\label{eq:cluster-budget}
 \Ecl\ \ge\ V\,\bcl(V)+(\varrho_0-0.0158)\,\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2 .
\end{equation}
\item For the kernels of Table~\ref{tab:kernels} one has $c_2^+\ge1.594$, $c_2^-\ge1.885$ and
\begin{equation}\label{eq:cluster-values}
 \bcl(V)\ \ge\ \begin{cases}
 0.3042 & \text{for }\Vs\le V\le\Vo\ \text{\textup{(Legendre kernels)}},\\
 0.2086 & \text{for }\Vm\le V\le\Vs\ \text{\textup{(two-component kernels)}},\\
 0.250501 & \text{for }0<V\le7.184375\cdot10^{-12}\ \text{\textup{(uniform family)}}.
 \end{cases}
\end{equation}
\item Let $V=0$, that is, let $\eta$ be a unit point mass, and take $M=\delta_0$. Then
\begin{equation}\label{eq:cluster-zero}
 \Ecl\ \ge\ 1.906\,\alpha'^2+(\varrho_0-0.0158)\,\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2 .
\end{equation}
\end{enumerate}\status{paper + Certificates~\ref{cert:cluster-onevariable}--\ref{cert:cluster-evaluation}}
\end{thm}

Since $\Vm<7.184375\cdot10^{-12}$, the three ranges in (b) cover $(0,\Vo]$ without a gap, and $\bcl\ge0.2086$ everywhere. The bound holds for \emph{every} law $\eta$ with the given variance; only $V$ and the support $[0,\cutp)$ enter. From the coercivity inequality the cluster takes the share $0.0158$ of $\varrho_0$, which already includes the floor loss $2.533769\,V\norm{\fL}^2\le4.1301\cdot10^{-5}\norm{\fL}^2$, and nothing of $\varrho_1$ and $\varrho_2$. The rest is left for the gap and the excess (Table~\ref{tab:allocation}).

Table~\ref{tab:cluster-values} gives lower bounds using only the rounded
coefficients displayed here. The proof in
Lemma~\ref{lem:cluster-endpoints} reduces the continuous ranges to $37$
evaluations. Appendix~\ref{app:cluster-affine} gives a separate
seven-row argument for the payment, directly from the individual
estimates. We keep the slightly weaker round numbers
\eqref{eq:cluster-values} in the assembly and its Lean counterpart.

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
kernel & endpoint & main & \grp{KK}, \grp{LS} & leakage & \grp{ell} & $\alpha'$-terms & $\bcl\ge$\\
\midrule
A & upper & $0.48604$ & $-0.02314$ & $-0.06445$ & $-0.08199$ & $-0.01036$ & $0.306118$\\
B & upper & $0.45346$ & $-0.01596$ & $-0.04164$ & $-0.06041$ & $-0.00651$ & $0.328972$\\
C & lower & $0.44056$ & $-0.00859$ & $-0.09745$ & $-0.01090$ & $-0.00067$ & $0.322969$\\
G43 & lower & $0.38138$ & $-0.00664$ & $-0.02512$ & $-0.00414$ & $-0.00020$ & $0.345297$\\
G80c & lower & $0.43645$ & $-0.00454$ & $-0.01288$ & $-0.00044$ & $-0.00001$ & $0.418607$\\
358 & $V_{1}$ & $0.26410$ & $-0.00545$ & $-0.04438$ & $-0.00046$ & $-0.00002$ & $0.213828$\\
430--620 & $V_{2}$ & $0.25982$ & $-0.00533$ & $-0.02249$ & $-0.00036$ & $-0.00001$ & $0.231657$\\
744--34168 & $V_{5}$ & $0.25320$ & $-0.00507$ & $-0.00291$ & $-0.00017$ & $-0.00001$ & $0.245066$\\
uniform & upper & $0.25525$ & $-0.00474$ & $-0.00001$ & $-0.00001$ & $-0.00001$ & $0.250501$\\
\bottomrule
\end{tabular}
\caption{Endpoint proof of the cluster budget. The main term is the first
line of \eqref{eq:cluster-beta}. The next four columns give the remaining
contributions at the endpoint giving the smaller guarantee, or at the
least favourable of the listed upper endpoints for a group of mixtures.
Ranges are those of Tables~\ref{tab:kernels} and~\ref{tab:kernels-two},
with $V_i=\theta(0.055/\Delta_i)^2$. The last row uses the extended
range through $7.184375\cdot10^{-12}$. Columns are rounded down
independently. The last column applies on the whole indicated range.}
\label{tab:cluster-values}
\end{table}

\subsection{Where the positive term comes from}\label{sec:cluster-main}

The main term is the group \grp{TW} together with the part of \grp{P1} that contains $h$. Both are known functions of the cluster law and of the kernel; $u$ does not enter. Put
\begin{equation}\label{eq:cluster-Psi}
 \Psi(z):=\int W(s)\,\phi(s+z)\dd s,\qquad q_e(z):=\tfrac12\bigl(\Psi(z)-\Psi(0)\bigr),
\end{equation}
and for $x\ge0$, with $w=W|_{[\bref,\infty)}$,
\begin{equation}\label{eq:cluster-theta}
 \vartheta(x):=\int_{\bref-x}^{\bref}w(t+x)\,\sigma_a(t)\dd t+\int_0^x\bigl(1-\U(\bref+s-x)\bigr)h(\bref+s)\dd s,\qquad\vartheta(-x):=\vartheta(x).
\end{equation}
Finally let $Q_1:=q_e-\frac12\vartheta$.

\begin{prop}[Main term]\label{prop:cluster-main}
One has the exact identity
\begin{equation}\label{eq:cluster-mainidentity}
 \grp{TW}-\ip{K_2\conv(1-\U)}{h}=E\bigl[Q_1(T)-Q_1(S)\bigr]-\tfrac12\,E\,\vartheta(S),
\end{equation}
and the right side is at least $V$ times the first line of \eqref{eq:cluster-beta}. \status{paper + Certificate in Appendix~\ref{app:auxiliary}}
\end{prop}

The proof is in Section~\ref{app:cluster-main}. The identity separates two effects. The first bracket compares $T=S+Z$ with $S$. It sees only the additional spread $Z$ caused by the cluster, whose variance is $2V$, and the curvature of $Q_1$ at $0$ is positive: $Q_1''(0)>2.152834$. The certified inequality
\begin{equation}\label{eq:cluster-H1}
 Q_1''(z)\ \ge\ 2.1528-22.6\,z^2\qquad(\abs z\le0.16)
\end{equation}
turns the bracket into $V\bigl(2.1528-22.6(E S^2+\cutp^2/6)\bigr)$. This is the gain. The second term is the cost of having smoothed the multiplier with $K$, which would be present for a point cluster as well. It is of second order in $S$ because
\begin{equation}\label{eq:cluster-H2}
 \vartheta(x)\ \le\ w(\bref)\,\beta\,x^2\,(1+2.7\,x^2)\qquad(\abs x\le0.11),\qquad \beta:=\aref h'(\bref+),
\end{equation}
and $\frac12w(\bref)\beta<0.155369$. Hence it costs at most $0.155369\,p_2/\theta$ per unit of $V$: about $1.65$ for the kernel A with $p_2=10.09$, and about $1.89$ for the two-component kernels with $p_2\le11.57$. The balance would be negative for $p_2\ge13.2$, even without any other loss. This is why the second moment is the decisive number in Section~\ref{sec:kernels}, and why the main term in Table~\ref{tab:cluster-values} is so much smaller than $2.15$. Inequalities \eqref{eq:cluster-H1} and \eqref{eq:cluster-H2} concern two functions of one variable built from the reference; they are certified in Appendix~\ref{app:auxiliary}. Both are nearly sharp: the first holds with the margin $3.42\cdot10^{-5}$, and in the second $2.7$ cannot be replaced by $2.67$.

\subsection{How the losses are paid}\label{sec:cluster-losses}

All remaining terms are errors. They fall into three classes: terms of a fixed sign type that are of order $V$, terms linear in $\fL$, and terms with a power of $\alpha'$. Table~\ref{tab:cluster-losses} lists them; the letters refer to Proposition~\ref{prop:cluster-regrouping}, where the thirteen terms of $\Ecl$ are regrouped exactly.

\begin{table}[ht]
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{33mm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{39mm}l@{}}
\toprule
Term & Why it is small & Paid by & Proof\\
\midrule
\grp{KK} & $KW$ meets $k\conv k$ only through the tail of $K$ beyond $\bref-2\cutp$ & main term & Prop.~\ref{prop:cluster-KKLS}\\
\grp{LS} & $\Dt\ge-\hap$, and $\sigma_a$ and $h$ vanish linearly at $\bref$, on opposite sides & main term & Prop.~\ref{prop:cluster-KKLS}\\
leakage and floor in $\grp{Q}+\frac{1}{2\mref}(\int\Dt)^2$ & $\widehat k\ge\cos^2\!\sqrt\theta$ up to the frequency $\Omega$; beyond it condition (K4) & main term; floor: share $0.0158\,\norm{\fL}^2$ & Prop.~\ref{prop:cluster-form}\\
\grp{ell} & $\ell$ contains only differences $G-k\conv G$ & share $0.0158\,\norm{\fL}^2$, then main term & Prop.~\ref{prop:cluster-couplings}\\
\midrule
$\alpha'\mathcal A$, $\alpha'\Psi_B$ & after the choice of $\beta_0$ all coefficients linear in $\alpha'$ are $O(V)$ & $\Vtwo\alpha'^2$ & Props.~\ref{prop:cluster-A}, \ref{prop:cluster-PsiB}\\
$\alpha'\ip{\gD}{\omega}$ & absorbed by the positive part $\mathrm{Pos}$ of \grp{P1}$\,+\,$\grp{b0}; for $\alpha'<0$ an $O(V)\abs{\alpha'}$ remains & $\mathrm{Pos}\ge0$, and $\Vtwo\alpha'^2$ & Prop.~\ref{prop:cluster-Pos}\\
$\alpha'\Psi_A$, $\alpha'\ip{\gD}{\rho_r}$, $\alpha'^2\mathcal D$ & differences $G-k\conv G$; bounded norms & share $0.0158\,\norm{\fL}^2$, then $\Vtwo\alpha'^2$ & Prop.~\ref{prop:cluster-couplings}\\
$\alpha'^2(\mathcal B-\Vtwo)$, $\alpha'^3\mathcal C$ & $O(V)$ and $\abs{\alpha'}\le0.006212$ & $\Vtwo\alpha'^2$ & Props.~\ref{prop:cluster-B}, \ref{prop:cluster-C}\\
\bottomrule
\end{tabularx}
\caption{The losses of the cluster budget and the terms that pay for them.}
\label{tab:cluster-losses}
\end{table}

\emph{Terms linear in $\fL$.} The function $\ell$ in the group \grp{ell} is built from $\Uh-k\conv\Uh$ and $\phi-k\conv\phi$. For a function $G$ with bounded second derivative, $G-k\conv G$ is of order $V$, because $Z$ has mean $0$ and variance $2V$. At an isolated point where $G'$ jumps, $G-k\conv G$ is of order $V^{1/2}$ on an interval of length at most $2\cutp$, and its $L^2$ norm is at most a constant times $V^{3/4}$. This is the content of Lemma~\ref{lem:cluster-smoothing}. It gives $\abs{\grp{ell}}\le\Meff V^{1/2}n_\ell\norm{\fL}$. We complete the square with the share $r\norm{\fL}^2$ and lose $V\Meff^2n_\ell^2/(4r)$. This is the largest single loss at $V=\Vo$, where it equals $0.082\,V$.

\emph{What is used up.} The estimate of $\alpha'\ip{\gD}{\omega}$ uses the whole positive part $\mathrm{Pos}$ of $\grp{P1}+\grp{b0}$, and the estimate of \grp{LS} uses the group entirely. Neither is available for the gap or the excess, and Sections~\ref{sec:gapexcess} and~\ref{sec:assembly} do not use them.

\subsection{The terms with \texorpdfstring{$\alpha'$}{alpha'}}\label{sec:cluster-alpha}

The parameter $\alpha'$ moves the measure along the reference family. For $V=0$ and $\Dt=0$ the cluster part is $\alpha'^2(\Vtwo+\alpha'\ip Y{p+p\ac p})$, with
\[
 \Vtwo=-\ip{W\one_{[\bref,1]}}{p+p\ac p}=2.301765\ldots,\qquad \ip{Y}{p+p\ac p}=-12.750070\ldots .
\]
Since $\abs{\alpha'}\le0.006212$, the cubic term is less than four per cent of the quadratic one. So $\alpha'$ has its own source of positivity, and the danger is only in terms linear in $\alpha'$. A linear term $\alpha'\,c\,V$ costs $c^2V^2/(4\Vtwo)$, which is harmless. A linear term $\alpha'\,c\,V^{1/2}$ would cost $c^2V/(4\Vtwo)$, a fixed fraction of the gain. Terms of size $\alpha'V^{1/2}$ do occur in single groups, because the functions $W$, $p$, $Y$ have jumps at $\bref$. They disappear for two reasons.

First, the constant $\beta_0$ is free: \grp{b0} and \grp{psi} depend on it, their sum does not. With $\beta_0=-\zeta(\bref)=w(\bref)-\aref Y(\bref+)$ the function $(\zeta+\beta_0)\one_{[\bref,\infty)}$ is continuous at $\bref$, and the coefficient of $\alpha'^2E T_+$ is
\[
 w(\bref)p(\bref+)-\aref p(\bref+)Y(\bref+)-\beta_0\,p(\bref+)=0 .
\]
Secondly, the function $\rho_p$ in \grp{Lrho} has a boundary layer of height $-\aref p(\bref+)=-3.3102\ldots$ near $\bref$, which has no small factor. Its pairing with $\gD$ is compared with the positive quantity $\ip{K_2\conv(1-\U)+\alpha'\beta_0\taub}{u}$, the part $\mathrm{Pos}$ of $\grp{P1}+\grp{b0}$. The layer is at most $0.428\,\taub$ in the relevant sense, and $0.428<3.85<\beta_0$. So for $\alpha'\ge0$ it costs nothing, and for $\alpha'<0$ it costs only $O(V)\abs{\alpha'}$ (Proposition~\ref{prop:cluster-Pos}).

After this, $\Ecl$ is bounded below by a polynomial $V\,(c_1^\pm\abs{\alpha'}+\dots)+c_2\alpha'^2+\dots$ of degree four in $\abs{\alpha'}$ on each side of $0$. The cubic and quartic terms are absorbed in the quadratic one by $\abs{\alpha'}\le0.006212$ or $0.004679$. The remaining quadratic polynomial has the minimum $-V^2(c_1^\pm)_-^2/(4c_2^\pm)$. This is the last term of \eqref{eq:cluster-beta}. It is at most $0.0104\,V$.

\subsection{A cluster without width}\label{sec:cluster-zero}

For $V=0$ no estimate in $V$ is needed. One takes $M=\delta_0$; then $S=T=R=0$, and all groups that measure the width of the cluster vanish, as explained in Remark~\ref{rem:identity-V0}. What remains is
\[
 \Ecl=\Bigl[\grp Q+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2\Bigr]+\alpha'^2\bigl(\Vtwo+\alpha'\ip Y{p+p\ac p}\bigr)+\alpha'^2\,\mathcal D,\qquad \abs{\mathcal D}\le n_{\mathcal D}\norm{\fL}.
\]
There is neither floor nor leakage, so the coercivity inequality gives $\varrho_0\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2$ for the first bracket. We spend $0.0158\norm{\fL}^2$ on $\alpha'^2\mathcal D$ and obtain \eqref{eq:cluster-zero} from
\begin{equation}\label{eq:cluster-zerobracket}
 \Vtwo+\alpha'\ip Y{p+p\ac p}-\frac{\alpha'^2n_{\mathcal D}^2}{4\cdot0.0158}\ \ge\ \begin{cases}1.90663&(0\le\alpha'\le0.006212),\\2.12252&(-0.004679\le\alpha'<0).\end{cases}
\end{equation}

\subsection{How the certificate covers all parameters}\label{sec:cluster-cover}

Four parameters are continuous, and none of them is sampled.
\begin{itemize}
\item \emph{The law $\eta$ and the function $u$.} They are eliminated by the proof: \eqref{eq:cluster-budget} contains only $V$.
\item \emph{The numbers $a_1$ and $\alpha'$.} The bounds are monotone in $a_1$, or $a_1$ is replaced by the worse end point; the constant $I_2$ behind the coefficient $0.556406$ is a supremum over the box that is attained at a corner, by convexity (Lemma~\ref{lem:cluster-I2}). The minimum over $\alpha'$ is the explicit quadratic minimum described above.
\item \emph{The variance $V$.} We replace the functionals by proved
upper bounds (Lemma~\ref{lem:cluster-monotone}). The resulting
guarantee is concave in $\log V$ on each profile interval. For the
mixtures and the uniform family it is also nonincreasing.
Thus the $37$ evaluations of Certificate~\ref{cert:cluster-evaluation}
cover every $V$ in the theorem.
\item \emph{The shifts in the $L^2$ norms} behind \eqref{eq:cluster-n} run over an interval. The suprema over all shifts are bounded, not maxima over sampled shifts (Lemma~\ref{lem:cluster-supnorm}).
\end{itemize}
All input constants refer to the exact reference functions. They were computed with approximating piecewise polynomials and widened by proved bounds for the difference (Section~\ref{app:cluster-transfer}).

\providecommand{\grp}[1]{\textsf{#1}}   
\providecommand{\gD}{g_{D}}             
\providecommand{\Uh}{U_h}               
\providecommand{\Qst}{Q^{*}}            
\providecommand{\Qg}{\Qst_{\mathrm g}}  
\providecommand{\Qe}{\Qst_{\mathrm e}}  
\providecommand{\Wa}{W_{\alpha'}}       
\providecommand{\nk}{n_k}               
\providecommand{\Ce}{C_{\mathrm e}}     

\section{The gap budget and the excess budget}\label{sec:gapexcess}

This section bounds the remaining two parts of \eqref{eq:identity-goal}: the gap part $\Egap$, which collects the terms with the gap measure $G$ on $(0,\bref)$, and the part $\Eexc+a_1\int k\conv y\dd e$, which collects the terms with the excess measure $e$ on $[\bref,1]$. Both measures are positive and small, and no assumption is made on their shape; each may be a point mass anywhere in its interval. The method is therefore to write a lower bound for each part as an integral against the measure and to show that the integrand is nonnegative, point by point. Near $0$ the bound for the gap part may be slightly negative, and the cluster term pays for it (Section~\ref{sec:gap-small}).

This works as follows. A unit mass of $G$ at $x$ contributes an explicit number $\nk(x)$ and a linear coupling $\ip{L_x}{\fL}$ with the unknown function $\fL$. The coupling is paid from the share of the coercivity inequality that Table~\ref{tab:allocation} reserves for the gap; by Lemma~\ref{lem:coercivity-shares}(ii) the price per unit mass is at most $\gamma\,\Qst(L_x)$, where $\gamma=\mass G$. So, for $x\ge0.02$, everything reduces to the inequality
\[
 \gamma\,\Qst(L_x)\le\nk(x)
\]
between functions of one variable $x$ that depend on a few bounded parameters. The excess is treated in the same way. This section contains the statements, the integrands and the decisive numbers; the complete proofs are in Appendix~\ref{app:gapexcess}.

\subsection{Setting and results}\label{sec:gap-results}

The measure $\mu$, the numbers $a_1$, $\gamma$, $\alpha=a_1-\aref$, $\alpha'=\alpha+\gamma$, the cluster law $k=\eta\ac\eta$ of variance $2V$ and the function $\hap=h+\alpha'p$ are those of Section~\ref{sec:identity}. By (D7), $(a_1,\gamma)$ lies in the budget box
\[
 \mathcal B=\{(a_1,\gamma):\ 0.621922\le a_1\le0.630288,\ 0\le\gamma\le0.004416,\ a_1+\gamma\le\tfrac{81}{128}\},
\]
so that $-0.004679\le\alpha'\le0.006212$.
The kernel is a mixture $K=\sum_i\eta_iM_i\conv M_i$ (one component for the Legendre kernels), $f_i=M_i\conv\Dt$, and we write
\begin{equation}\label{eq:gap-Fi}
 F_i:=\sqrt\Lambda\,f_i,\qquad \norm{\fL}^2:=\sum_i\eta_i\norm{F_i}^2 .
\end{equation}
Let $\Qg$ and $\Qe$ be the cost \eqref{eq:coercivity-Qstar} for the shares
\begin{equation}\label{eq:gap-shares}
 \Qg:\ (r,r_1,r_2)=(0.010,\,0.5,\,0.20),\qquad\qquad \Qe:\ (r,r_1,r_2)=(0.00894,\,0.3,\,0.05).
\end{equation}

We use the following kernels. For $V\in[\Vs,\Vo]$ the kernel is the Legendre kernel of Table~\ref{tab:kernels} for this $V$. For $V\in(0,\Vs]$ it is any kernel for $V$ that satisfies (K1), (K2) and the three moment bounds \eqref{eq:kernels-H}; by Theorem~\ref{thm:kernels} the two-component kernels and the uniform family have these properties. For $V=0$ it is $M=\delta_0$. The constants of the two regimes are

\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
regime & $\varrho_{\mathrm{gap}}$ & $n_{\min}$ & $C_0$ & $\varrho_{\mathrm{exc}}$ & $C_{\min}$\\
\midrule
$V\in[\Vs,\Vo]$ & $0.58779$ & $8.5318\cdot10^{-4}$ & $4.4696\cdot10^{-4}$ & $0.14622$ & $0.081493$\\
$V\in[0,\Vs]$ & $0.32720$ & $8.5889\cdot10^{-4}$ & $2.1847\cdot10^{-4}$ & $0.21558$ & $0.081938$\\
\bottomrule
\end{tabular}
\end{center}

At $V=\Vs$ both rows apply, each with its own kernel.

\paragraph{A shorter route to the main theorem.}
The assembly uses only \eqref{eq:gap-final} and \eqref{eq:gap-excfinal}.
After the two integrand identities, the reader may go directly to
Theorem~\ref{thm:translation} in Section~\ref{app:translation}.
There a single correlation absorbs the jump at $\bref$, and translating
the unsmoothed excess coupling controls every width. This gives both
integrated inequalities without the two grids of laws and couplings.
The sharper ratios below have a separate calculation.

\begin{thm}[Gap budget]\label{thm:gap}
Let $V=\Var(\eta)\in[0,\Vo]$, let the kernel be as above and let $\nk$ and $L^{(i)}_x$ be the functions \eqref{eq:gap-n}, \eqref{eq:gap-L} below. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\displaystyle\Egap\ \ge\ \int_{(0,\bref)}\Bigl[\nk(x)+\sum_i\eta_i\ip{L^{(i)}_x}{F_i}\Bigr]\dd G(x)-\gamma\norm{\fL}^2$.
\item For all $x\in[0.02,\bref)$ and all $i$: $\ \nk(x)\ge n_{\min}>0$ and $\gamma\,\Qg(L^{(i)}_x)\le\varrho_{\mathrm{gap}}\,\nk(x)$.
\item For all $x\in(0,0.02)$ and all $i$: $\ \gamma\,\Qg(L^{(i)}_x)-\nk(x)\le C_0$.\\
The inequalities in \textup{(ii)} and \textup{(iii)} hold for every pair $(a_1,\gamma)\in\mathcal B$ and for every even probability measure $k$ on $(-\cutp,\cutp)$ with $\int z^2\dd k=2V$.
\item Consequently
\begin{equation}\label{eq:gap-final}
\begin{aligned}
 &\Egap+\sum_i\eta_i\Bigl[0.010\,\norm{F_i}^2+0.5\,\ip{\omega_1}{F_i}^2+0.20\,\ip{\omega_2}{F_i}^2\Bigr]+\gamma\norm{\fL}^2\\
 &\qquad\ge\ -C_0\,G((0,0.02))\ \ge\ -5.70\,C_0\,V .
\end{aligned}
\end{equation}
\end{enumerate}
\status{paper + Certificates~\ref{cert:gapexcess-large}, \ref{cert:gapexcess-small}}
\end{thm}

\begin{thm}[Excess budget]\label{thm:excess}
Let the kernel be as in Theorem~\ref{thm:gap}, and let $\Ce$ and $E^{(i)}_t$ be the functions \eqref{eq:gap-Ce}, \eqref{eq:gap-Et} below, with $e_0=5.9053\cdot10^{-4}$ and $e_2=2.4125\cdot10^{-4}$ from \textup{(D8)} and \textup{(D9)}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\displaystyle\Eexc+a_1\int k\conv y\dd e\ \ge\ \int_{[\bref,1]}\Bigl[\Ce(t)+\sum_i\eta_i\ip{E^{(i)}_t}{F_i}\Bigr]\dd e(t)-0.00107\,\norm{\fL}^2$.
\item For all $t\in[\bref,1]$, all $i$ and all $(a_1,\gamma)\in\mathcal B$: $\ \Ce(t)\ge C_{\min}>0$ and $e_0\,\Qe(E^{(i)}_t)\le\varrho_{\mathrm{exc}}\,\Ce(t)$.
\item Consequently
\begin{equation}\label{eq:gap-excfinal}
\begin{aligned}
 &\Eexc+a_1\int k\conv y\dd e+\sum_i\eta_i\Bigl[0.00894\,\norm{F_i}^2+0.3\,\ip{\omega_1}{F_i}^2+0.05\,\ip{\omega_2}{F_i}^2\Bigr]\\
 &\qquad+0.00107\,\norm{\fL}^2\ \ge\ 0 .
\end{aligned}
\end{equation}
\end{enumerate}
\status{paper + Certificates~\ref{cert:gapexcess-large}, \ref{cert:gapexcess-small}}
\end{thm}

In both theorems the last item follows from the others in a few lines, and we give this argument now.

\begin{proof}[Proof of \textup{(iv)} of Theorem~\ref{thm:gap} and of \textup{(iii)} of Theorem~\ref{thm:excess}]
Add the share to the inequality in (i) of Theorem~\ref{thm:gap}. Lemma~\ref{lem:coercivity-shares}(iii), applied with $\nu=G$ and $\nu_0=\gamma$, bounds the couplings and the share together from below by $-\gamma\int\sum_i\eta_i\Qg(L^{(i)}_x)\dd G(x)$. Since $\sum_i\eta_i=1$, the left side of \eqref{eq:gap-final} is at least
\[
 \int_{(0,\bref)}\sum_i\eta_i\bigl[\nk(x)-\gamma\,\Qg(L^{(i)}_x)\bigr]\dd G(x).
\]
On $[0.02,\bref)$ the integrand is at least $(1-\varrho_{\mathrm{gap}})\nk(x)\ge0$ by (ii), and on $(0,0.02)$ it is at least $-C_0$ by (iii). Finally $G((0,0.02))\le5.70\,V$ by (D10).

For the excess take $\nu=e$ and $\nu_0=e_0$. The left side of \eqref{eq:gap-excfinal} is at least $\int\sum_i\eta_i[\Ce(t)-e_0\Qe(E^{(i)}_t)]\dd e(t)\ge\int(1-\varrho_{\mathrm{exc}})\Ce(t)\dd e(t)\ge0$.
\end{proof}

The measurability and integrability needed in Lemma~\ref{lem:coercivity-shares}(ii) hold because $x\mapsto L_x^{(i)}$ and $t\mapsto E_t^{(i)}$ are continuous and bounded in $L^2$ (Appendix~\ref{app:gapexcess}). It remains to define the integrands, to prove (i), and to verify the pointwise inequalities.

\subsection{The gap integrand}\label{sec:gap-integrand}

\paragraph{The model case $V=0$.}
Suppose first that the cluster is a point and $M=k=\delta_0$. Put
\begin{equation}\label{eq:gap-notation}
 \Wa:=W-\alpha'Y\ \text{ on }[\bref,1.2],\qquad d_1:=\frac1{a_1}-\hap(1)=\frac\gamma{\aref^2}+\frac{\alpha^2}{\aref^2a_1}\in[0,\,0.011338],
\end{equation}
where $\hap(1)=1/\aref-\alpha'/\aref^2$. Then the integrand is
\begin{equation}\label{eq:gap-n0}
\begin{aligned}
 n^0(x)={}&\Uh(0)-\Uh(x)-\alpha'\osc(W\conv p)(x)+\alpha'\osc(Y\ac\hap)(x)\\
 &-\Wa(\bref)\int_{\bref}^{\bref+x}\hap-\hap(1)\,d_1\int_{1-x}^1\Lambda ,\qquad 0<x<\bref .
\end{aligned}
\end{equation}
The first term is the main one. A unit mass at $x$ instead of at $0$ loses the difference of the dual potential $\U=W\conv\muref$, and $\U=\Uh$ on $(-\bref,\bref)$ because $W$ vanishes there; $\U(0)=1$ and $\U<1$ inside the gap. The next term belongs to the motion along the reference family. The two terms of the second line are the price for eliminating the unknown $\Dt$: a mass at $x$ is coupled to $\Dt$ through the jump of $W$ at $\bref$ and through the jump of $h$ at $1$, and such a coupling with a jump cannot be paid by the quadratic form at a small cost. Instead one uses the pointwise bounds
\begin{equation}\label{eq:gap-pointwise}
 -\hap\ \le\ \Dt\ \le\ \frac1{a_1}-\hap\qquad\text{on }[\bref,1]
\end{equation}
of Lemma~\ref{lem:split}. What remains of the coupling is continuous in $x$ and vanishes at $x=0$:
\begin{equation}\label{eq:gap-L0}
 L^0_x(s)=\frac{w_c(s)-w_c(s-x)-\alpha'\bigl[y_c(s)-y_c(s-x)\bigr]}{\sqrt{\Lambda(s)}}+\sqrt{\Lambda(s)}\,\bigl[h^c_{\alpha'}(s+x)-h^c_{\alpha'}(s)\bigr] .
\end{equation}
Here $w_c$ and $y_c$ are $W$ and $Y$ without their jump at $\bref$, and $h^c_{\alpha'}$ is $\hap$ without its jump at $1$:
\begin{equation}\label{eq:gap-cont}
\begin{gathered}
 w_c:=(W-W(\bref))\one_{[\bref,\infty)},\qquad y_c:=(Y-Y(\bref))\one_{[\bref,\infty)}\quad\text{on }(-\infty,1.2],\\
 h^c_{\alpha'}:=\hap+\hap(1)\one_{(1,\infty)}=h_c+\alpha'p_c .
\end{gathered}
\end{equation}
Thus $h_c$ is the function of Section~\ref{sec:coercivity}, and $p_c=p$ on $[\bref,1]$, $p_c=-1/\aref^2$ on $(1,\infty)$, $p_c=0$ on $(-\infty,\bref)$.

\paragraph{The general case.}
Let $S$ be a random variable with law $K$; $K\ge0$ by (K1). For $0<x<\bref$ put
\begin{equation}\label{eq:gap-Phi}
\begin{gathered}
 \beta_x(r):=P(r-\bref-x<S\le r-\bref),\\
 \Phi_+(z):=\int_{\bref}^1\Lambda\bigl(\tfrac{z+r}2\bigr)\Kl(z-r)\Bigl(\frac1{a_1}-\hap(r)\Bigr)\dd r,\\
 \Phi_-(z):=\int_{\bref}^1\Lambda\bigl(\tfrac{z+r}2\bigr)\Kl(z-r)\,\hap(r)\dd r,\\
 m_x:=\sup_{0<z\le x}\bigl[\Phi_-(z)-\alpha'KY(z)\bigr]_+ .
\end{gathered}
\end{equation}
The integrand of the gap is
\begin{equation}\label{eq:gap-n}
\begin{aligned}
 \nk(x):={}&\osc(K\conv(1-\U))(x)-\alpha KW(x)+a_1q(x)-\alpha'\osc(KW\conv p)(x)-\ip q{\hap}\\
 &+\alpha'\bigl[(KY\ac\hap)(x)-(k\conv(KY\ac\hap))(0)\bigr]+a_1\alpha'(k\conv KY)(x)\\
 &-\Wa(\bref)\int\beta_x\hap-\hap(1)\int_{1-x}^1\Phi_+-a_1(k\conv\Phi_-)(x)-\gamma KW(x)-\gamma m_x .
\end{aligned}
\end{equation}
The coupling of component $i$ is the following function on $I_\delta=[\bref-\delta,1+\delta]$:
\begin{equation}\label{eq:gap-L}
\begin{aligned}
 L^{(i)}_x:={}&\frac{(M_i\conv w_{\alpha'}^c)-(M_i\conv w_{\alpha'}^c)(\cdot-x)}{\sqrt\Lambda}+\sqrt\Lambda\,\bigl[(M_i\conv h^c_{\alpha'})(\cdot+x)-(M_i\conv h^c_{\alpha'})\bigr]+\Xi_i,\\
 \Xi_i:={}&-\frac{M_i\conv(\Wa-k\conv\Wa)}{\sqrt\Lambda}+\sqrt\Lambda\,M_i\conv(\hap-k\conv\hap),
\end{aligned}
\end{equation}
with $w_{\alpha'}^c:=w_c-\alpha'y_c$, and with $\Wa:=0$ on $(-\bref,\bref)$. The term $\Xi_i$ does not depend on $x$. It measures the effect of the
width of the cluster on the original functions, including their jumps.
There can still be a jump of $h^c_{\alpha'}$ at $\bref$ in the other
terms. Continuity in $x$ here and in \eqref{eq:gap-L0} is in $L^2$.

The formula \eqref{eq:gap-n} reads as follows. The first two lines are the exact terms without $\Dt$ in Lemma~\ref{lem:identity-forms}(i). The last line consists of five costs; a sixth one is the term $-\gamma\norm{\fL}^2$ in Theorem~\ref{thm:gap}(i). Each one replaces a term that contains the unknown functions or measures $\Dt$, $f_i$, $G$ by a bound that is linear in $G$:

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
step & term & bound and facts used\\
\midrule
1 & $\Wa(\bref)\int\beta_x\Dt$, from the jump of $\Wa$ at $\bref$ & $\ge-\Wa(\bref)\int\beta_x\hap$: $\Wa(\bref)>0$, $\beta_x\ge0$, $\Dt\ge-\hap$\\
2 & $-\hap(1)\int_{1-x}^1\gD$, from the jump of $\hap$ at $1$ & $\ge-\hap(1)\int_{1-x}^1\Phi_+$: $\hap(1)>0$, $\Kl\ge0$, $\Dt\le1/a_1-\hap$\\
3 & $a_1(k\conv\gD)(x)$ & $\ge-a_1(k\conv\Phi_-)(x)$: $k,\Kl\ge0$, $\Dt\ge-\hap$\\
4 & $\sum\eta_i\int\Lambda f_i(s)f_i(s+x)\dd s$ & $\ge-\norm{\fL}^2$: $\Lambda$ is exponential; this gives $-\gamma\norm{\fL}^2$ in (i)\\
5 & $-\frac12N_{KW}(G,G)$ & $\ge-\gamma\int KW\dd G$: $KW$ is even, $\ge0$ and nondecreasing on $[0,\bref)$\\
6 & $\ip g{G\ac G}$ & $\ge-\gamma\int m_x\dd G$: $g=0$ on $(-\infty,\cutp]$, step 3 for $\gD$\\
\bottomrule
\end{tabularx}
\end{center}

All steps except step 4 use the positivity of $K$ or $\Kl$ from (K1); the positivity of the kernel is also used in Lemma~\ref{lem:positivity} and in the cluster budget (Lemma~\ref{lem:cluster-kernel}). The monotonicity in step 5 follows from $W'\ge1.9436$ on $[\bref,\bref+0.11]$ and $K\ge0$. The proof of (i) is Proposition~\ref{prop:gap-expansion} in the appendix.

\subsection{The law of the cluster}\label{sec:gap-law}

We enlarge the class of possible $k$ to all even probability
measures on $(-\cutp,\cutp)$ of second moment $2V$.
An element of this class need not itself be the autocorrelation of a
cluster. It enters \eqref{eq:gap-n} and \eqref{eq:gap-L} linearly. For $V>0$ let $\nu$ be the image of the probability measure $z^2\dd k(z)/(2V)$ under $z\mapsto\abs z$. The map $k\mapsto\nu$ is a bijection from the admissible laws onto
\begin{equation}\label{eq:gap-NV}
 \mathcal N_V:=\Bigl\{\nu\ \text{probability measure on }(0,\cutp):\ \int z^{-2}\dd\nu(z)\le\frac1{2V}\Bigr\};
\end{equation}
the missing mass $1-2V\int z^{-2}\dd\nu$ is $k(\{0\})$. For every bounded Borel function $\Phi$ and every $y$,
\begin{equation}\label{eq:gap-Q}
 (k\conv\Phi)(y)-\Phi(y)=2V\int \mathsf D^\Phi_y(z)\dd\nu(z),\qquad \mathsf D^\Phi_y(z):=\frac{\Phi(y+z)+\Phi(y-z)-2\Phi(y)}{2z^2}.
\end{equation}
So $\nk(x)$ and $L^{(i)}_x$ are affine functions of $\nu\in\mathcal N_V$, and $\nk(x)-\gamma\,\Qg(L_x^{(i)})$ is a concave function of $\nu$. This determines the worst laws.

\begin{lem}[Worst cluster laws]\label{lem:gap-law}
Let $0<V<\cutp^2/2$ and let $\Psi:\mathcal N_V\to\R$ be of the form $\Psi(\nu)=\int A\dd\nu-q\bigl(\int B\dd\nu\bigr)$, where $A$ is Borel on $(0,\cutp)$, $B$ is Borel into a separable
Hilbert space, and $\abs{A(z)}+\norm{B(z)}\le D(1+z^{-2})$ for some
constant $D$. Suppose $q$ is finite, continuous and convex on the
whole Hilbert space. Then $\inf_{\mathcal N_V}\Psi$ is equal to the infimum of $\Psi$ over the point masses $\delta_z$ with $\sqrt{2V}\le z<\cutp$ and the measures $s\delta_{z_1}+(1-s)\delta_{z_2}$, $z_1<\sqrt{2V}<z_2<\cutp$, with $s\in(0,1)$ determined by $sz_1^{-2}+(1-s)z_2^{-2}=1/(2V)$. \status{paper, Appendix~\ref{app:gap-law}}
\end{lem}

A point mass $\delta_z$ in $\mathcal N_V$ corresponds in the enlarged
class to $k$ concentrated on $\{0,\pm z\}$. The lemma explains why the problem is a finite-dimensional one. The certificates do not use it: they use less information about $\nu$ and are therefore valid for all laws at once. For $V\ge\Vs$ only $\int\dd\nu=1$ and $\int z^{-2}\dd\nu\le1/(2V)$ are used, for $V\le\Vs$ only $\int z^2\dd k=2V$, the symmetry of $k$ and its support.

\subsection{Why \texorpdfstring{$x<0.02$}{x<0.02} is treated separately}\label{sec:gap-small}

As $x\downarrow0$ the oscillation term in \eqref{eq:gap-n} tends
to zero and $L_x^{(i)}$ tends to $\Xi_i$. At positive $V$ the terms
due to the width of the cluster, including $\Xi_i$, need not vanish. They are small with $V$, but they need not be positive. So the inequality $\gamma\Qg(L_x)\le\nk(x)$ cannot be expected near $x=0$, and it is not needed there. A gap mass at $x<0.02$ comes from a pair $y\in\supp\eta$, $t\ge\cutp$ with $t-y=x$, hence $y>0.03$, while the mean of $\eta$ is at most $0.007382$. By Chebyshev's inequality the mass of such $y$ is at most a constant times $V$. This is (D10):
\[
 G((0,0.02))\le5.70\,V .
\]
Therefore it is enough to know that the integrand is not less than $-C_0$ with a small absolute constant $C_0$. The loss $5.70\,C_0V\le0.0026\,V$ is of the same order in $V$ as the cluster budget $\bcl V\ge0.2086\,V$ and more than eighty times smaller.

The cut at $0.02$ separates the range of the uniform ratio estimate
from the short interval controlled by (D10).

\subsection{The excess integrand}\label{sec:gap-excess}

For the excess, Lemma~\ref{lem:identity-forms}(ii) has already removed the cluster law: the coefficient of $e$ contains $K$ but not $k$. Let $\zeta=W\conv p-S_h^TY$ as in \eqref{eq:identity-zeta}. For $t\in[\bref,1]$ put
\begin{equation}\label{eq:gap-C}
 C(t):=1-(K\conv\Uh)(t)-\alpha'(K\conv\zeta)(t)+\alpha'^2(K\conv S_p^TY)(t),
\end{equation}
\begin{equation}\label{eq:gap-Ce}
\begin{aligned}
 \Ce(t):={}&C(t)-\gamma\sup_{(t-\bref,\,t)}KW-\gamma\sup_{(t-\bref,\,t)}\bigl[\Phi_--\alpha'KY\bigr]_+\\
 &-\frac{e_0}2\sup_{[0,1]}KW-e_2\sup_{[\bref-2\delta,\,1]}\bigl[\Phi_--\alpha'KY\bigr]_+ ,
\end{aligned}
\end{equation}
\begin{equation}\label{eq:gap-Et}
\begin{aligned}
 E^{(i)}_t(s):={}&\frac1{\sqrt{\Lambda(s)}}\Bigl[\frac1{\mref}-(M_i\conv W)(t-s)+\alpha'(M_i\conv Y)(t-s)+\alpha'(M_i\conv Y)(s-t)\Bigr]\\
 &+\sqrt{\Lambda(s)}\,\bigl[(M_i\conv\hap)(t-s)+(M_i\conv\hap)(t+s)\bigr],\qquad s\in I_\delta .
\end{aligned}
\end{equation}
The function $C$ is the one of Lemma~\ref{lem:identity-forms}. For $V=0$ and $\alpha'=0$ one has $C(t)=1-\Uh(t)=\aref W(t)$ on $[\bref,1]$, because $\U=1$ there. So a unit of excess mass at $t$ costs $\aref W(t)\ge\aref W(\bref)=0.10146\ldots$ This is a cost of order one, and it is what makes the excess harmless. The four subtracted terms of \eqref{eq:gap-Ce} bound the interaction of $e$ with $G$ and with itself; $e_2$ appears because $g$ vanishes on $(-\infty,\bref-2\delta)$, so that in $\ip g{e\ac e}$ one of the two points is at least $2\bref-2\delta>0.21$. Near $t=\bref$ they amount to only about two per cent of $C(t)$. The certified lower bounds of $\Ce$ near $0.0815$ in Table~\ref{tab:gap-results} are smaller than $0.10146$ mainly because of the term $-\alpha'(K\conv\zeta)(t)$: here $\zeta(\bref)=\aref Y(\bref)-W(\bref)=-3.856\ldots$, and for the smallest value $\alpha'\approx-0.00468$ the term is about $-0.018$.

Two terms are quadratic in $\Dt$. For $t\in[\bref,1]$ they are bounded by
\begin{equation}\label{eq:gap-cubic}
 \ee^{-2\bref}\norm{\fL}^2\quad\text{for all }t,\qquad \cosh\bigl(\lambda(\tfrac t2-\bref+\delta)\bigr)\norm{\fL}^2\quad\text{for }t\ge2\bref-2\delta,
\end{equation}
and the second one vanishes for $t<2\bref-2\delta$. Integration against $e$ gives the coefficient
\begin{equation}\label{eq:gap-cubicnum}
 \ee^{-2\bref}e_0+\cosh\bigl(4(\tfrac12-\bref+0.055)\bigr)\,e_2\ \le\ 1.03868\cdot10^{-3}\ <\ 0.00107 .
\end{equation}

\subsection{Verification of the pointwise inequalities}\label{sec:gap-verification}

Statements (ii) and (iii) of Theorem~\ref{thm:gap} and (ii) of Theorem~\ref{thm:excess} are inequalities for explicit functions. Their parameters are $x$ or $t$, the pair $(a_1,\gamma)\in\mathcal B$, the variance $V$, the law $k$ and, for $V\le\Vs$, the kernel. They are verified in rigorous arithmetic in two different ways.

\emph{Regime $[\Vs,\Vo]$.} There are five Legendre kernels, given by explicit polynomials. For fixed $\delta$ all functions in $\nk$ and $L_x$ are piecewise polynomials times exponentials. The interval of $\delta$ of each kernel is covered by cells with quotient of the end points at most $1.05$. At the end points the integrands are enclosed on small cells of $x$ and of $(a_1,\gamma)$. Between them we use, for the integrands, an interpolation inequality with a certified bound for the second derivative in $\delta$, and for the couplings a certified Lipschitz constant. The law part is bounded with the help of
$\mathsf D^\Phi_y(z)=\frac12\int_{-1}^1(1-\abs s)\Phi''(y+sz)\dd s$, and the norm of $\Xi_i$ by an a priori estimate. See Section~\ref{app:gap-large} and Certificate~\ref{cert:gapexcess-large}.

\emph{Regime $[0,\Vs]$.} Here infinitely many kernels occur. We compare with $V=0$. The random displacements $S$ (law $K$) and $Z$ (law $k$) have standard deviations below $5.3\cdot10^{-4}$ and $2.2\cdot10^{-4}$. All functions are evaluated once, at $V=0$, on a grid; the difference is bounded by a perturbation lemma that uses only the moments of $S$, $Z$ and $M_i$. The only large contributions come from the jump of $\Wa$ at $\bref$ when $x$ is within about $10^{-3}$ of $\bref$. All perturbation bounds are nondecreasing in $V$ and $\delta$, so that they need to be computed at $V=\Vs$, $\delta=0.055$ only. See Section~\ref{app:gap-smallV} and Certificate~\ref{cert:gapexcess-small}.

Table~\ref{tab:gap-results} contains the results. The binding place for the gap is always the first cell above $x=0.02$, with $a_1$ in the middle of its range and $\gamma$ close to its maximum. There, for the kernels A and B, the bound for $\norm{\Xi_i}$ is the largest of the four contributions to the certified upper bound of $\sqrt{\Qg}$. For the excess the binding place is $t$ near $\bref$ with the smallest $\alpha'$.

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}llcccccc@{}}
\toprule
kernel & range of $10^6V$ & $\gamma\Qg/\nk\le$ & $\nk\ge$ & $\gamma\Qg/\nk\le$ & $C_0\le$ & $e_0\Qe/\Ce\le$ & $\Ce\ge$\\
 & & on $[0.02,\bref)$ & on $[0.02,\bref)$ & on $[0.16,\bref)$ & & on $[\bref,1]$ & on $[\bref,1]$\\
\midrule
A & $[11.220,\ 16.300]$ & $0.587789$ & $8.5318\cdot10^{-4}$ & $0.325183$ & $4.4696\cdot10^{-4}$ & $0.139515$ & $0.081922$\\
B & $[6.5100,\ 11.220]$ & $0.511396$ & $8.7499\cdot10^{-4}$ & $0.271356$ & $3.6739\cdot10^{-4}$ & $0.139635$ & $0.081794$\\
C & $[1.5000,\ 6.5100]$ & $0.448915$ & $8.8865\cdot10^{-4}$ & $0.232419$ & $2.9771\cdot10^{-4}$ & $0.141467$ & $0.081675$\\
G43 & $[0.44900,\ 1.5000]$ & $0.318663$ & $8.8775\cdot10^{-4}$ & $0.170511$ & $1.8401\cdot10^{-4}$ & $0.142380$ & $0.081530$\\
G80c & $[10^6\Vs,\ 0.44900]$ & $0.261049$ & $8.7971\cdot10^{-4}$ & $0.148356$ & $1.5265\cdot10^{-4}$ & $0.146216$ & $0.081493$\\
\midrule
all kernels & $[0,\ 10^6\Vs]$ & $0.327200$ & $8.5889\cdot10^{-4}$ & $0.144044$ & $2.1847\cdot10^{-4}$ & $0.215573$ & $0.081938$\\
\bottomrule
\end{tabular}
\caption{Certified bounds for the gap and excess integrands, uniform in $(a_1,\gamma)\in\mathcal B$ and in the law $k$. Upper bounds are rounded up, lower bounds down. In the last row the fifth column refers to $[0.159,\bref)$.}
\label{tab:gap-results}
\end{table}

The bounds are conservative. We evaluated $\gamma\Qg/\nk$ directly, without error control, at many points and for laws $k$ with at most five atoms. The values are below $0.1$ for $0.02\le x\le0.158$ and below $0.16$ on all of $[0.02,\bref)$; the largest one, $0.151$, was found for kernel A, $V=\Vo$ and $x\to\bref$. The difference to the table is due to the conservative treatment of the unknown law and to the size of the cells. These observations are not used in the proof. No further precision is needed, since the theorems only require that the ratios be less than $1$ and that $C_0$ be small compared with $\bcl/5.70\ge0.036$.

\providecommand{\grp}[1]{\textsf{#1}}
\providecommand{\Qst}{Q^{*}}
\providecommand{\EE}{\mathsf E}          
\providecommand{\tailK}{\mathfrak t}     
\providecommand{\tailE}{\mathfrak e}     
\providecommand{\Leak}{\mathrm L}        

\section{Assembly and proof of the Main Theorem}\label{sec:assembly}

All parts are now available. This section adds them. Section~\ref{sec:asm-local} proves Theorem~\ref{thm:local}, line by line. Section~\ref{sec:asm-regimes} checks that the ranges of $V$ fit together, including $V=0$ and mixtures. Section~\ref{sec:asm-interface} is a table of what each part needs from the others. Section~\ref{sec:asm-main} proves Theorem~\ref{thm:main}.

\subsection{Proof of Theorem~\ref{thm:local}}\label{sec:asm-local}

Let $\mu$ be feasible and satisfy (D1)--(D10). Let $a_1$, $\eta$, $V=\Var(\eta)$, $k$, $G$, $\gamma$, $u$, $e$, $\alpha'$, $\Dt$ be defined as in Section~\ref{sec:identity}. By (D2), $0\le V\le\Vo$, and by (D7) the pair $(a_1,\gamma)$ lies in $\mathcal B$. We have to show that $J=\mass\mu-\mref\ge0$.

\paragraph{Step 1: the kernel.}
Take the kernel that Table~\ref{tab:kernels} assigns to $V$; take $M=\delta_0$ if $V=0$. If two rows contain $V$, choose either, using its own estimates throughout. By Theorem~\ref{thm:kernels} it satisfies (K1)--(K4), $\delta\le0.055$ and $\int M_i=1$. We use the notation for mixtures: $f_i=M_i\conv\Dt$, $F_i=\sqrt\Lambda f_i$ and
\begin{equation}\label{eq:asm-notation}
 \norm{\fL}^2=\sum_i\eta_i\norm{F_i}^2,\qquad \ip{\omega_l}{\fL}^2:=\sum_i\eta_i\ip{\omega_l}{F_i}^2\quad(l=1,2) .
\end{equation}

\paragraph{Step 2: the dual inequality.}
By (D1) and (D7), $(a_1,\alpha')\in[0.621922,0.630288]\times[-0.004679,0.006212]$, which is contained in the rectangle of Certificate~\ref{cert:identity-P1}. So \eqref{eq:identity-P1} holds, and with (K1) Lemma~\ref{lem:positivity} gives $k\conv y\ge0$ on $[-1,1]$. Since $\mu$ is feasible, Lemma~\ref{lem:consequence} applies:
\begin{equation}\label{eq:asm-dual}
 J+\frac{J^2}{2\mref}\ \ge\ \Phi=\Ecl+\Egap+\Bigl(\Eexc+a_1\int k\conv y\dd e\Bigr)+\frac{\mass e^2}{2\mref} .
\end{equation}
In this decomposition $J=\int\Dt+\mass e$ has been inserted in the group \grp{J2}, so that $\frac{J^2}{2\mref}$ is the sum of $\frac1{2\mref}(\int\Dt)^2$, which is in $\Ecl$, of $\frac{\mass e}{\mref}\int\Dt$, which is in $\Eexc$, and of $\frac{\mass e^2}{2\mref}$.

\paragraph{Step 3. The three budgets.}
We bound each term of \eqref{eq:asm-dual} from below.
\begin{itemize}
\item \emph{Cluster.} Theorem~\ref{thm:cluster} gives, for $V>0$,
\begin{equation}\label{eq:asm-cluster}
 \Ecl\ge V\bcl(V)+(0.041-0.0158)\norm{\fL}^2+1\cdot\ip{\omega_1}{\fL}^2+0.25\,\ip{\omega_2}{\fL}^2 .
\end{equation}
The coercivity inequality (Theorem~\ref{thm:coercivity}) and the leakage of the kernel have been used here, and only here.
\item \emph{Gap.} Theorem~\ref{thm:gap}(iv) gives
\begin{equation}\label{eq:asm-gap}
 \Egap\ge-5.70\,C_0V-(0.010+\gamma)\norm{\fL}^2-0.5\,\ip{\omega_1}{\fL}^2-0.20\,\ip{\omega_2}{\fL}^2 .
\end{equation}
\item \emph{Excess.} Theorem~\ref{thm:excess}(iii), with (D8) and (D9), gives
\begin{equation}\label{eq:asm-excess}
 \Eexc+a_1\int k\conv y\dd e\ge-(0.00894+0.00107)\norm{\fL}^2-0.3\,\ip{\omega_1}{\fL}^2-0.05\,\ip{\omega_2}{\fL}^2 .
\end{equation}
\end{itemize}

\paragraph{Step 4: addition.}
Insert \eqref{eq:asm-cluster}--\eqref{eq:asm-excess} in \eqref{eq:asm-dual} and drop $\mass e^2/(2\mref)\ge0$:
\begin{equation}\label{eq:asm-sum}
\begin{aligned}
 \Phi\ge{}&V\bigl(\bcl(V)-5.70\,C_0\bigr)\\
 &+\bigl(0.041-0.0158-0.010-\gamma-0.00894-0.00107\bigr)\norm{\fL}^2\\
 &+(1-0.5-0.3)\ip{\omega_1}{\fL}^2+(0.25-0.20-0.05)\ip{\omega_2}{\fL}^2 .
\end{aligned}
\end{equation}
Since $\gamma\le0.004416$, the coefficient of $\norm{\fL}^2$ is at least
\[
 0.041-0.0158-0.010-0.004416-0.00894-0.00107=0.000774>0 .
\]
The coefficients in the last line are $0.2$ and exactly $0$.

\paragraph{Step 5: the coefficient of $V$.}
The values of $\bcl$ are those of Theorem~\ref{thm:cluster}(b), the values of $C_0$ those of Section~\ref{sec:gap-results}:

\begin{center}\small
\begin{tabular}{@{}llccc@{}}
\toprule
range of $V$ & kernel & $\bcl\ge$ & $C_0\le$ & $\bcl-5.70\,C_0\ge$\\
\midrule
$[\Vs,\Vo]$ & Legendre A, B, C, G43, G80c & $0.3042$ & $4.4696\cdot10^{-4}$ & $0.30165$\\
$[\Vm,\Vs]$ & two-component & $0.2086$ & $2.1847\cdot10^{-4}$ & $0.20735$\\
$(0,\,7.184375\cdot10^{-12}]$ & uniform family & $0.250501$ & $2.1847\cdot10^{-4}$ & $0.24925$\\
\bottomrule
\end{tabular}
\end{center}

\noindent So $\Phi\ge0.20735\,V\ge0$ for $0<V\le\Vo$. The case $V=0$ is treated in Section~\ref{sec:asm-regimes}; there $\Phi\ge0$ as well. The arithmetic of steps 4 and 5 is Certificate~\ref{cert:assembly}.
The script \file{checks/assembly.py} checks the subtractions in fractions
and compares the cuts in \file{Ruler170/Assembly.lean} with the tables.

\paragraph{Step 6: from $\Phi\ge0$ to $J\ge0$.}
We have proved
\[
 J+\frac{J^2}{2\mref}=J\Bigl(1+\frac J{2\mref}\Bigr)\ge0 .
\]
This alone would also allow $J\le-2\mref$. But $\mass\mu\ge0$, hence $J=\mass\mu-\mref\ge-\mref$ and $1+\frac J{2\mref}\ge\frac12>0$. Therefore $J\ge0$, that is, $\mass\mu\ge\mref$. \qed

\subsection{The ranges of \texorpdfstring{$V$}{V}, the point \texorpdfstring{$V=0$}{V=0}, and mixtures}\label{sec:asm-regimes}

\paragraph{Common end points.}
The numbers
\[
 \Vs=\theta\Bigl(\frac{0.055}{358}\Bigr)^2,\qquad \Vm=\theta\Bigl(\frac{0.055}{41002}\Bigr)^2,\qquad \theta\Bigl(\frac{0.055}{20000}\Bigr)^2=7.184375\cdot10^{-12}
\]
are exact rational numbers, and $0<\Vm<7.184375\cdot10^{-12}<\Vs<\Vo$. All ranges in the certificates are closed intervals, except the range of the uniform family, which is half-open at $0$.
\begin{itemize}
\item At $V=\Vs$ both the Legendre kernel G80c and the two-component kernel with $\Delta=358$ are admissible. Certificates~\ref{cert:gapexcess-large} and~\ref{cert:gapexcess-small} both contain this value, and so does the cluster budget in both ranges.
\item Between two Legendre kernels, and between two two-component kernels, the ranges share their end points as well (Section~\ref{sec:kernels-cover}).
\item The two-component range starts exactly at $\Vm$. The uniform family is available for all $0<V\le7.184375\cdot10^{-12}$, and this includes $\Vm$ and a neighbourhood of it.
\end{itemize}
Hence $(0,\Vo]$ is covered, and at a common end point either choice proves the theorem. The number $0.004416$, the box $\mathcal B$, the bounds (D8) and (D9) and the factor $5.70$ in (D10) are the same for all $V$. The bound (D10) itself is proportional to $V$. This is essential: it lets $V\bcl(V)$ pay for the term with $C_0$, and it makes this term disappear for $V=0$.

\paragraph{$V=0$.}
Then $\eta=\delta_{y_0}$ is a point mass, $k=\delta_0$, and we take $M=K=\Kl=\delta_0$. Steps 1 and 2 hold for this choice (Section~\ref{sec:identity-positivity}). Instead of \eqref{eq:asm-cluster} we use Theorem~\ref{thm:cluster}(c), in which $V\bcl(V)$ is replaced by $1.906\,\alpha'^2\ge0$. In the gap budget $G((0,0.02))\le5.70\,V=0$, so that the term with $C_0$ disappears; Theorems~\ref{thm:gap} and~\ref{thm:excess} are valid for $V=0$. The sum \eqref{eq:asm-sum} becomes
\[
 \Phi\ge1.906\,\alpha'^2+0.000774\,\norm{\fL}^2+0.2\,\ip{\omega_1}{\fL}^2\ge0 .
\]
The point mass may be at any $y_0\in[0,\cutp)$; no part of the proof assumes $y_0=0$.

\paragraph{Mixtures.}
For the two-component rows and the uniform family the kernel is a mixture. The identity then contains the groups \grp{Q} and \grp{ell} as weighted sums over the components (Proposition~\ref{prop:identity-mixture}), and every linear coupling has the form $\sum_i\eta_i\ip{L^{(i)}}{F_i}$. The coercivity inequality is applied to each $F_i$ separately and gives
\[
 \sum_i\eta_i\bigl[\varrho_0\norm{F_i}^2+\varrho_1\ip{\omega_1}{F_i}^2+\varrho_2\ip{\omega_2}{F_i}^2\bigr],
\]
which is what \eqref{eq:asm-notation} abbreviates. The shares of Table~\ref{tab:allocation} are taken with the same proportions in every component. So for each $i$ the coupling of the component $i$ is paid with the part of the form that belongs to the component $i$ (Lemma~\ref{lem:coercivity-shares}(iii)), and nothing is used twice. The part $\frac1{2\mref}(\int\Dt)^2$ is $\frac1{2\mref}\sum_i\eta_i(\int f_i)^2$, because $\int M_i=+1$ for every $i$. The cubic terms $c_f$ and $\varrho_f$ of Appendix~\ref{app:gapexcess} come from $\sum_i\eta_iM_i\conv(\Lambda f_i)$, so each of them is a weighted sum of quadratic forms in the $F_i$ and is bounded by a constant times $\norm{\fL}^2$ with the meaning \eqref{eq:asm-notation}.

\subsection{What each part needs from the others}\label{sec:asm-interface}

The parts of the proof are linked by numerical hypotheses and by a few structural ones: supports, normalizations, ranges of validity. Table~\ref{tab:asm-interface} lists both kinds, with what is needed, what is provided, and the place. All inequalities between the third and the fourth column hold with the direction indicated. Constants that are produced and used inside one appendix are not listed.

\begin{table}[p]
\centering\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{29mm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{38mm}>{\raggedright\arraybackslash}p{44mm}@{}}
\toprule
used in & hypothesis & needed & provided\\
\midrule
Lemma~\ref{lem:positivity} & (P1) for $(a_1,\alpha')$ & rectangle of (D1), (D7) & $[0.6219,0.6303]\times[-0.0048,0.0089]$, $\Xi(x)\ge0.016845$ on $[\bref,1]$ (\ref{cert:identity-P1})\\
Lemmas~\ref{lem:positivity}, \ref{lem:cluster-kernel}, \ref{lem:gap-signs} & (K1), $\kappa=1.3$ & for every kernel used & Theorem~\ref{thm:kernels}; necessarily $\kappa\ge\ee^{\lambda\delta}$, $\ee^{0.22}\le1.2461$\\
Lemma~\ref{lem:consequence} & $a_1e\le\sigma$ on $(0,1]$ & as measures & Lemma~\ref{lem:split}(ii), feasibility\\
identity; all budgets & $\cutp+2\delta<\bref$ & $\bref=0.160197\ldots$ & $\cutp+2\delta\le0.16$\\
identity; all budgets & $k$ is an even probability measure on $(-\cutp,\cutp)$, $\int z^2\dd k=2V$ & for every law $\eta$ & \eqref{eq:identity-cluster}, $k=\eta\ac\eta$\\
identity; Lemma~\ref{lem:positivity} & equation \eqref{eq:identity-Y} of $Y$, and $W-\alpha'Y\ge0$, at points shifted by $k$ and $K$ & on $[\bref,1+2\delta+\cutp]\subset[\bref,1.16]$ & \eqref{eq:identity-Y} and \ref{cert:identity-P1} on $[\bref,1.2]$, with $W-\alpha'Y\ge0.2097$ on $[1,1.2]$\\
split of \grp{J2}; Corollary~\ref{cor:coercivity-use}; Theorems~\ref{thm:gap}, \ref{thm:excess} & $\int M_i$ for every component $i$ & $=1$ & \eqref{eq:kernels-norm}, by construction\\
\midrule
Theorem~\ref{thm:coercivity} & $(a_1,\alpha')$ & rectangle of (D1), (D7) & $[0.6219,0.6303]\times[-0.0048,0.0071]$, surplus $0.00593$\\
Lemma~\ref{lem:formreduction} & $V\le\Vo$; $0\le u\le1/a_1$ & $\Vo=1.63\cdot10^{-5}$ & (D2): $V\le1.6220\cdot10^{-5}$; Lemma~\ref{lem:split}(i)\\
Theorem~\ref{thm:cluster}(a) & $c_2^+$, $c_2^-$ & $>0$ & $\ge1.594$, $\ge1.885$ (Theorem~\ref{thm:cluster}(b))\\
Theorem~\ref{thm:cluster}(b) & $p_2$, $E S^4$ and $\Leak$ of the kernel & Table~\ref{tab:kernels} (Legendre, uniform); Table~\ref{tab:cluster-two} & Theorem~\ref{thm:kernels}, Table~\ref{tab:kernels-two}; more digits of $C_4$: Certificate~\ref{cert:cluster-functionals}\\
Theorem~\ref{thm:cluster}(b) & $E\abs S$, $E\abs S^3$ and the functionals $\tailK$, $\tailE$ of \eqref{eq:cluster-tails} & Table~\ref{tab:cluster-legendre}; formula \eqref{eq:cluster-two} & Certificate~\ref{cert:cluster-functionals}; from $p_2$ and $E S^4$\\
Theorem~\ref{thm:cluster}(b) & $\sum_i\eta_i\norm{M_i}_1^2$, two-component and uniform & Table~\ref{tab:cluster-two}, all values $\ge1.1536$; $1.1158$ & $\le1.1170$; $\le1.1158$ (Theorem~\ref{thm:kernels}(b))\\
\midrule
Theorems~\ref{thm:gap}, \ref{thm:excess} & \eqref{eq:kernels-H} for $V\le\Vs$; these are (H1)--(H3) of Section~\ref{app:gap-smallV} & $1.08$; $7\cdot10^{-4}$; $3\cdot10^{-6}$ & $1.0767$; $6.36\cdot10^{-4}$; $2.89\cdot10^{-6}$ (Lemma~\ref{lem:gap-moments})\\
Theorems~\ref{thm:gap}, \ref{thm:excess} & $\EE S^2\le11.6\,V/\theta$ for $V\le\Vs$ & $11.6$ & $11.568050$, $11.544913$ (Table~\ref{tab:kernels})\\
Theorems~\ref{thm:gap}, \ref{thm:excess} & $(a_1,\gamma)\in\mathcal B$ & $a_1+\gamma\le0.6328125$ & (D7), rounded up from $0.63281245$\\
Theorem~\ref{thm:gap}(iv) & $\gamma$ in front of $\norm{\fL}^2$ & $\le0.004416$ & (D7), rounded up from $0.00441565$\\
Theorem~\ref{thm:gap}(iv) & $G((0,0.02))$ & $\le5.70\,V$ & (D10), from $5.6981\,V$\\
Theorem~\ref{thm:gap}(iv) & $C_0$ & $5.70\,C_0<\bcl$ & $5.70\,C_0\le0.002548$, $\bcl\ge0.2086$\\
Proposition~\ref{prop:gap-expansion} & $KW$ nondecreasing on $[0,\bref)$ & $W'>0$ on $[\bref,\bref+0.11]$ & $W'\ge1.9436$ (Table~\ref{tab:gap-window})\\
Theorem~\ref{thm:excess} & $\mass e\le e_0$ & $5.9053\cdot10^{-4}$ & (D8), from $5.90529\cdot10^{-4}$\\
Theorem~\ref{thm:excess} & $e([0.2,1])\le e_2$ & $2.4125\cdot10^{-4}$ & (D9), from $2.41244\cdot10^{-4}$\\
Proposition~\ref{prop:gap-excexpansion} & $2\bref-2\delta\ge0.2$ & $0.2$ & $0.21039$\\
Proposition~\ref{prop:gap-excexpansion} & cubic coefficient & $\le0.00107$ & $1.03868\cdot10^{-3}$\\
\midrule
Theorem~\ref{thm:local} & sum of the shares & $\le(0.041,\,1,\,0.25)$ & $(0.040226,\,0.8,\,0.25)$\\
Theorem~\ref{thm:main} & threshold & $\Mbound\ge\mref^2$ & $\Mbound-\mref^2\ge2.19\cdot10^{-9}$\\
\bottomrule
\end{tabularx}
\caption{Interface of the parts of the proof. Condition (H0) of Section~\ref{app:gap-smallV} collects the support and the integral of $M_i$, (K1), and the bound for $\EE S^2$.}
\label{tab:asm-interface}
\end{table}

Two entries deserve a comment. The share of $\varrho_2$ is used completely, with remainder $0$; this is an equality between exact decimals, not a rounding. And the certificates for the gap and the excess use the budget box $\mathcal B$ with the same end points as (D7): the upper bound $\frac{81}{128}$ for $a_1+\gamma$ is an exact rational number in both places.

\subsection{Proof of the Main Theorem}\label{sec:asm-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The existence of exactly one solution of the integral equations in the window is Theorem~\ref{thm:reference}, and $\mref=\mass{\muref}$ is defined by it. By Proposition~\ref{prop:reduction} the limit $c=\lim F(N)/\sqrt N$ exists, and
\[
 c=\min\{\mass\mu:\mu\ \text{feasible}\},
\]
where the minimum is attained.

\emph{Upper bound.} By Proposition~\ref{prop:feasible} the measure $\muref$ is feasible with mass $\mref$. So $c\le\mref$ (Corollary~\ref{cor:upper}).

\emph{Lower bound.} Let $\mu$ be a feasible measure. We show that $\mass\mu\ge\mref$.

(1) If $\mass\mu^2>\Mbound=2.43677664$, then $\mass\mu>\mref$, because $\mref^2<\Mbound$ by \eqref{eq:reference-Theta}.

(2) Let $\mass\mu^2\le\Mbound$. The image $\mu^{\mathrm r}$ of $\mu$ under $x\mapsto1-x$ has the same autocorrelation and the same mass as $\mu$; so it is feasible, and it suffices to prove the inequality for one of the two measures. By Theorem~\ref{thm:localization} and Proposition~\ref{prop:data}, $\mu$ or $\mu^{\mathrm r}$ lies in one of the twelve boxes and satisfies all of (D1)--(D10). Apply Theorem~\ref{thm:local} to this measure. It gives $\mass\mu=\mass{\mu^{\mathrm r}}\ge\mref$.

So every feasible measure has mass at least $\mref$. Applied to a measure of mass $c$, which exists by Proposition~\ref{prop:reduction}, this gives $c\ge\mref$.
\end{proof}

The proof of the lower bound does not use that the minimum is attained; it would be enough that $c$ is the infimum of the masses. It also does not use that $\mu$ is optimal, that $\mu$ has a density, or that $\mu$ has a cluster: the last fact is a conclusion of the localization. The only information about $\mu$ that enters is feasibility and $\mass\mu^2\le\Mbound$.

\subsection{The equality case}\label{sec:asm-sharp}

The following test uses only the very longest distances. It applies even to
measures with atoms at the endpoints of the test intervals.

\begin{lem}[Endpoint masses]\label{lem:endpoint-masses}
For any feasible $\nu$ and $0<r\le1$,
\begin{equation}\label{eq:endpoint-test}
 r\le \nu([0,r))\,\nu((1-r,1]).
\end{equation}
\status{Lean, \id{Ruler170.Endpoint.masses}}
\end{lem}
\begin{proof}
The autocorrelation gives $(1-r,1]$ mass at least $r$. If $x,y\in[0,1]$
and $y-x>1-r$, then $x<r$ and $y>1-r$. Thus all contributing ordered pairs
belong to $[0,r)\times(1-r,1]$. Taking their product measure gives the bound.
\end{proof}

\begin{prop}[Stability in the localized orientation]\label{prop:stability}
Suppose $\mu$ satisfies the hypotheses of Theorem~\ref{thm:local}. Put
$T=J+J^2/(2\mref)$. Then
\[
  0.20735\,V\le T .
\]
When $V=0$, every Borel set $S\subseteq[\bref,1]$ satisfies
\[
  \bigl(\mu(S)-\muref(S)\bigr)^2\le 33000\,T.
\]
\status{paper}
\end{prop}
\begin{proof}
For the first inequality use Steps 4 and 5 above and the zero-variance
estimate in Section~\ref{sec:asm-regimes}. For the second, write
$q=\norm{\fL}^2$ and $z=\mass e$. Keep the last term of \eqref{eq:asm-dual}.
At $V=0$ we have $M=\delta_0$, so $q=\int\Lambda\Dt^2$ and
\[
 T\ge 1.906\,\alpha'^2+0.000774\,q+\frac{z^2}{2\mref}.
\]
The law $\eta$ is concentrated at its mean $y_0\in[0,\cutp)$.
If $y_0>0$, then $\mu([0,y_0))=0$, contrary to
\eqref{eq:endpoint-test} at $r=y_0$. Thus $y_0=0$ and $\hb=\tau$.
Lemma~\ref{lem:split} now gives, on $[\bref,1]$,
$\mu-\muref=(\alpha'p+\Dt)\,\dd x+e$, including any atom at $\bref$.
Using $\int\abs{p}<2.429$ (Appendix~\ref{app:auxiliary}) and
$\Lambda\ge0.055$ there, Cauchy--Schwarz yields
\[
 \abs{\mu(S)-\muref(S)}
 \le 3\abs{\alpha'}+\sqrt{q/0.055}+z
 \le 3\abs{\alpha'}+5\sqrt q+z.
\]
Put $d=3\abs{\alpha'}+z$. Since $\mref\le2$,
\[
 (d+5\sqrt q)^2\le 51d^2+25.5\,q
 \le 918\,\alpha'^2+102z^2+25.5\,q\le 33000\,T .
\]
The first inequality follows by expanding $(10d-\sqrt q)^2\ge0$.
\end{proof}

\begin{cor}[Rigidity]\label{cor:rigidity}
The only feasible measures of mass $\mref$ are $\muref$ and its reflection.
\status{Lean, \id{Erdos170.Article.minimum}. Analytic proof below}
\end{cor}
\begin{proof}
Both measures are feasible by Proposition~\ref{prop:feasible} and reflection invariance.
Conversely, $\mass\mu=\mref$ puts $\mu$ below the cutoff. Orient it as in
Theorem~\ref{thm:localization}. Now $T=0$, so Proposition~\ref{prop:stability}
gives $V=0$ and $\mu|_{[\bref,1]}=\muref|_{[\bref,1]}$.
For $0<r\le\bref$, we have $1-r\ge1-\bref>\bref$. The density is $1/\aref$
on this last interval by Theorem~\ref{thm:reference}(ii). Hence
\[
 \mu((1-r,1])=r/\aref,\qquad
 r\le\mu([0,r))\,r/\aref
\]
by Lemma~\ref{lem:endpoint-masses}. Let $r$ decrease to zero.
Continuity from above gives $\mu(\{0\})\ge\aref$.
Thus $\mu\ge\muref$ everywhere, and equality of mass implies equality of measures.
\end{proof}

\begin{rem}[Formal scope]\label{rem:asm-status}
The proof in this section and the formal proof of the main theorem
have different intermediate steps. The latter establishes the global
bound with \id{Erdos170.erdos170.restricted_lower} and the equality
cases with \id{Erdos170.erdos170.minimizers}. It requires no external
list or block tests. We describe here the formal implications
corresponding to the analytic argument of this section.

The theorem \id{Erdos170.erdos170.by_equations} identifies the
answer with the value given by the three equations. It takes the
fixed tests in Theorem~\ref{thm:fixed-evaluation}(i) and the two
hypotheses of Appendix~\ref{app:blocks}.
The first input concerns two lists of at most $1062$ weighted points
each (Appendix~\ref{app:finite-loc}). Lean extends the implication
to arbitrary competitors, chooses the orientation and deduces
(D1)--(D10).
The second supplies the fixed grid and corner tests, kernels for
each variance, three estimates on the cluster terms, the spectral
inputs and two pointwise estimates
(Appendices~\ref{app:cluster-affine} and~\ref{app:spectrum}).
All three block payments are conclusions. The identity is derived for this competitor, including its clipped
density and its actual difference law $k$. The proof integrates the
pointwise estimates and handles $V=0$ separately.
In particular, the hypothesis \id{Ruler170.Dual.Certificates} of
the intermediate theorem \id{Erdos170.erdos170.from_certificates}
is now a conclusion of \id{Ruler170.Borel.pointwise}.
The simultaneous statement with the approximation algorithm, the
two decimal intervals and the equality case is
\id{Erdos170.erdos170.analytic_value}. It uses two more strip
tests and the high-precision table. These hypotheses belong to the indicated implications.
In particular the high-precision table is needed here for the
$100$-place intervals. The formal proof of the exact limit in
\id{Erdos170.erdos170.integral_limit} is independent of that table.
\end{rem}

\providecommand{\Win}{\mathcal W}              
\providecommand{\Rn}{\mathsf R}                
\providecommand{\Rt}{\mathsf R'}
\providecommand{\cvx}{\mathsf c}
\providecommand{\defect}{\mathcal N}
\providecommand{\ta}{\tilde a}\providecommand{\tb}{\tilde b}\providecommand{\tih}{\tilde h}
\providecommand{\tw}{\tilde w}\providecommand{\tp}{\tilde p}
\providecommand{\mhat}{\widehat m}             
\section{Computing the constant}\label{sec:digits}

The number $\mref$ is defined by three equations and a window (Section~\ref{sec:reference}). This section describes the program
\file{constant.py}. It constructs an approximation from the equations and then proves enclosures of $\mref$
and $\mref^2$ in ball arithmetic (Theorem~\ref{thm:digits}). It reads no input table and enumerates no rulers.
Theorem~\ref{thm:main} identifies $\mref$ with the constant $c$ of the problem.

\subsection{The certified values}\label{sec:digits-values}

\begin{thm}[Enclosures]\label{thm:digits}
Let $M_{100}$ and $S_{100}$ be the decimal numbers
\begin{align*}
 M_{100}={}&1.56101\,78211\,03299\,20343\,81358\,67850\,35540\\
 &\phantom{1.}35819\,19311\,66163\,22848\,21158\,87528\,47767\\
 &\phantom{1.}70483\,29747\,33100\,17720\,86334\,19958,\\[3pt]
 S_{100}={}&2.43677\,66378\,02091\,83593\,47398\,46898\,36487\\
 &\phantom{1.}34513\,19669\,38621\,75510\,55566\,60446\,46892\\
 &\phantom{1.}10561\,36464\,94239\,39836\,98530\,95452 ,
\end{align*}
with $100$ digits after the point. Then
\begin{equation}\label{eq:digits-main}
 M_{100}<\mref<M_{100}+10^{-100},\qquad S_{100}<\mref^2<S_{100}+10^{-100}.
\end{equation}
Moreover
\begin{equation}\label{eq:digits-ab}
\begin{aligned}
 0<\aref-0.62660\,07736\,10092\,38625\,51236\,32207\,70380\,07957\,99770\,94593&<10^{-50},\\
 0<\bref-0.16019\,71605\,17235\,49163\,00229\,77709\,94088\,69958\,76842\,08436&<10^{-50}.
\end{aligned}
\end{equation}
\status{Certificate~\ref{cert:digits} and independent check in Appendix~\ref{app:fixed-hundred}}
\end{thm}

Lean proves the first $73$ decimal places of $c$ and of $c^2$ without external numerical hypotheses
(\id{Erdos170.Article.decimals}).

\paragraph{The constant and its square.}
The literature gives bounds sometimes for $c=\lim F(N)/\sqrt N$ and sometimes for $c^2=\lim F(N)^2/N$. In this paper $c=\mref=1.5610\ldots$ and
$c^2=\mref^2=2.4367\ldots$. Two short forms, each with its own error, are
\begin{equation}\label{eq:digits-short}
 0<\mref-1.561017821103<3.0\cdot10^{-13},\qquad 0<\mref^2-2.436776637802<9.2\cdot10^{-14}.
\end{equation}
The second one is not the square of the first: $1.561017821103^2$ differs from $\mref^2$ by about $9.3\cdot10^{-13}$.

\subsection{The command}\label{sec:digits-command}

\begin{center}
\verb|python3 constant.py --digits 100|
\end{center}
The value $D$ of the option \verb|--digits| (default $40$) is the requested accuracy: the exit code is $0$ only if the program has proved an
interval for $\mref$ of length at most $10^{-D}$. The file needs Python (tested with~3.12), \texttt{python-flint}~0.9.0~\cite{flint} and
\texttt{numpy}~2.5.5. It reads no data file. It has three parts.
\begin{enumerate}
\item \emph{Calculus.} Piecewise polynomials with rational break points and ball coefficients. Correlations and integrals are
 computed by \eqref{eq:reference-parts}, without quadrature; sup norms are bounded by sums of Chebyshev coefficients.
\item \emph{Solver.} Newton iteration starts with $a=0.63$ and $h(t)=\min(1.6,\max(0,2.5(t-b)))$.
 The initial trial values of $b$ are $0.16$ and $0.1604$. Refinement uses the midpoints of residuals computed in ball arithmetic. This part uses floating point and only proposes an approximation, which part~3 accepts or refuses. It outputs a \emph{candidate} consisting of exact numbers $\ta,\tb$ and
 piecewise polynomials $\tih,\tw,\tp$ with exact coefficients.
\item \emph{Proof.} The function \texttt{certify} receives only the candidate. It verifies the hypotheses of
 Theorem~\ref{thm:reference-criterion} and of Lemma~\ref{lem:digits-mass} below, and that the solution lies in the window \eqref{eq:reference-window}. If one
 inequality cannot be verified it stops, and the exit code is $1$.
\end{enumerate}
A poor candidate can therefore cause a refusal or a wide interval, but not a wrong interval.

\subsection{Why the interval is correct}\label{sec:digits-proof}

We use the notation of Appendix~\ref{app:reference}. The residuals of the candidate on $[\tb,1]$ are
\[
 r_1=\ta\,\tih+\tih\ac\tih-1,\qquad r_3=\ta\,\tw+S_{\tih}^T\tw-1,\qquad r_5=1-\int\tw\,\tih,
\]
with $\abs{r_1}\le\varepsilon_1$, $\abs{\tih(\tb)}\le\varepsilon_2$, $\abs{r_3}\le\varepsilon_3$, $\abs{r_5}\le\varepsilon_5$, and $0\le\tw\le W_\infty$. For $\abs{s-\tb}\le d$ let
$(a_s,h_s)$ be the solution of \eqref{eq:reference-E1} with free boundary $s$, and $m(s)=a_s+\int h_s$. The criterion gives
radii $r_a^0,r_h^0$ with $\abs{a_{\tb}-\ta}\le r_a^0$ and $\sup\abs{h_{\tb}-\tih}\le r_h^0$, a bound $\defect_0$ for $\abs{1-\int w_{\tb}h_{\tb}}$, and a
convexity constant $\cvx>0$ such that
\begin{equation}\label{eq:digits-convex}
 m(\tb)-\frac{\defect_0^2}{4\cvx}\le\mref\le m(\tb).
\end{equation}

The mass $\ta+\int\tih$ of the candidate approximates $m(\tb)$ only to first order in the residuals. The next lemma corrects it.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\begin{lem}[Corrected mass]\label{lem:digits-mass}
Let $(a_{\tb},h_{\tb})$ be a solution of \eqref{eq:reference-E1} with free boundary $\tb$, $\abs{a_{\tb}-\ta}\le r_a^0$ and $\sup_{[\tb,1]}\abs{h_{\tb}-\tih}\le r_h^0$. Put
\[
 \mhat:=\ta+\int\tih-\int_{\tb}^1\tw\,r_1 ,\qquad \delta:=(1-\tb)\,r_h^0 .
\]
Then
\begin{equation}\label{eq:digits-second}
 \abs{m(\tb)-\mhat}\le E_2:=r_a^0\,\varepsilon_5+\varepsilon_3\,\delta+r_a^0\,W_\infty\,\delta+\tfrac12W_\infty\,\delta^2 .
\end{equation}
\status{paper}
\end{lem}
\begin{proof}
Let $\xi=a_{\tb}-\ta$ and $\Delta=h_{\tb}-\tih$ on $[\tb,1]$, extended by $0$. Then $\abs\xi\le r_a^0$ and $\int\abs\Delta\le\delta$. On $[\tb,1]$,
\[
 0=a_{\tb}h_{\tb}+h_{\tb}\ac h_{\tb}-1=r_1+\ta\Delta+S_{\tih}\Delta+\xi\,\tih+\xi\Delta+\Delta\ac\Delta .
\]
Multiply by $\tw$ and integrate over $[\tb,1]$. By Fubini and the definition of $r_3$, $\int\tw\,(\ta\Delta+S_{\tih}\Delta)=\int(\ta\,\tw+S_{\tih}^T\tw)\Delta=\int\Delta+\int r_3\Delta$. Hence
\[
 \int\Delta=-\int\tw r_1-\int r_3\Delta-\xi\int\tw\,\tih-\xi\int\tw\Delta-\int\tw\,(\Delta\ac\Delta).
\]
Now $m(\tb)=\ta+\int\tih+\xi+\int\Delta$, so
\[
 m(\tb)-\mhat=\xi\,r_5-\int r_3\Delta-\xi\int\tw\Delta-\int\tw\,(\Delta\ac\Delta).
\]
The four terms are bounded by the four terms of $E_2$. For the last one use $\int_0^\infty\abs{\Delta\ac\Delta}\le\frac12\bigl(\int\abs\Delta\bigr)^2$
(Lemma~\ref{lem:reference-correlation}(c)).
\end{proof}

By \eqref{eq:digits-convex} and \eqref{eq:digits-second},
\begin{equation}\label{eq:digits-interval}
 \mhat-E_2-\frac{\defect_0^2}{4\cvx}\ \le\ \mref\ \le\ \mhat+E_2 .
\end{equation}
The numbers $r_a^0$, $r_h^0$ and $\defect_0$ are at most a constant times $\varepsilon_1+\varepsilon_2+\varepsilon_3+\varepsilon_5$. So the length of the
interval \eqref{eq:digits-interval} is \emph{quadratic} in the residuals: residuals of size $10^{-D/2}$ give about $D$ decimals of $\mref$. For
$\aref$ and $\bref$ the error is linear, and one run gives about half as many decimals. The residual of $\tp$ enters only through constants; double precision
is enough for $\tp$.

\paragraph{The same number in every run.}
The window \eqref{eq:reference-window} and the parameters $d=10^{-4}$, $\rho=0.005$ of the criterion are fixed rational numbers in the
program. They do not depend on $D$. Every run verifies, for its own candidate:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $[0.160103,0.160297]\subset[\tb-d,\tb+d]$;
\item for each $s$ in this range, \eqref{eq:reference-E1} has at most one solution with $\abs{a-\ta}\le0.0171$ and
 $\sup_{[s,1]}\abs{f-\tih}\le0.0177$, and the window $\Win$ is contained in this set;
\item the solution $(a_{s_*},s_*,h_{s_*})$ of the three equations that the criterion gives lies in $\Win$.
\end{enumerate}
So each run encloses the numbers defined by the unique solution of Theorem~\ref{thm:reference}. For (b), let $g=\tih\one_{[s,1]}$ and
write a solution as $(\ta+\xi,g+\Delta)$. It is a fixed point of the map \eqref{eq:reference-fixedpoint}. On $\abs\xi\le r_a$, $\abs\Delta\le r_h$ this map
is a contraction if the second line of \eqref{eq:reference-newtoncond} holds. The program checks this for $r_a=0.0171$, $r_h=0.0177$.
The program checks that the smaller and larger Newton rectangles are nested and both lie in this uniqueness rectangle. Thus two fixed points in the set are equal.

\paragraph{Differences from the criterion as stated.}
The candidate is not required to satisfy $\tih=1/\ta$ and $\tp=-1/\ta^2$ on $[1-\tb,1]$. There it is a polynomial, and its residual is part of $\varepsilon_1$ and $\varepsilon_4$.
The proof through \eqref{eq:reference-errors} uses the tail value of $\tih$ only in Lemma~\ref{lem:reference-inverse}, as the bound $1/\ta$ near $1$ and in $H\le2/\ta$. The tail value of $\tp$ is unnecessary there. The program uses
$H\ge\sup\abs{\tih}$ in both places. In step (2) of that proof it maps $[s,1]$ affinely onto $[\tb,1]$ before it compares the kernels. Points move by at most $d$, and the cells have the exact length $\ell$.
So the program uses
\[
 \chi=(1-\tb+d)\bigl(\tfrac32L\ell+2\rho+4Ld+2j\bigr)+(H+\rho)(\ell+4d)+2Hd .
\]
The inverse of $\ta+M$ is computed as a ball enclosure of the exact inverse.

\begin{certificate}{constant.py}{Enclosure of $\mref$}\label{cert:digits}
\certfield{Statement} For the candidate produced with $D=100$, the conditions (C1)--(C6) of Theorem~\ref{thm:reference-criterion} hold with $d=10^{-4}$, $\rho=0.005$; the
statements (a)--(c) above hold; $\varepsilon_1\le9.4\cdot10^{-66}$, $\varepsilon_2\le3.7\cdot10^{-77}$, $\varepsilon_3\le7.3\cdot10^{-65}$, $\varepsilon_5\le1.1\cdot10^{-58}$;
$\Rn\le7.24$, $\Rt\le4.78$, $\cvx\ge1.29$; $E_2\le1.30\cdot10^{-123}$ and $\defect_0^2/(4\cvx)\le1.98\cdot10^{-117}$. The interval \eqref{eq:digits-interval} is contained in
$(M_{100},M_{100}+10^{-100})$. The program also verifies the two facts behind Proposition~\ref{prop:feasible}: $h\ge0$, and $h\ac h$ is decreasing on $(0,\bref]$, with value $1$ at $\bref$.
\certfield{Arithmetic} Ball arithmetic with $528$ bits ($128$ bits for the operator bounds). A comparison counts as true only if it holds for all
points of the balls. Printed bounds and intervals are rounded outward.
\certfield{Success} Exit code $0$, and the last lines give the lower and upper ends of the four intervals. The proved lengths are $1.98\cdot10^{-117}$ for $\mref$, $6.16\cdot10^{-117}$ for
$\mref^2$, $7.80\cdot10^{-59}$ for $\aref$ and $1.42\cdot10^{-58}$ for $\bref$. The option \verb|--claim M R| makes the program prove in addition that $\abs{\mref-\mathtt M}\le\mathtt R$.
\certfield{Used in} Theorem~\ref{thm:digits}. Theorem~\ref{thm:main} does not depend on these digits.
\end{certificate}

\begin{proof}[Proof of Theorem~\ref{thm:digits}]
Certificate~\ref{cert:digits}, Theorem~\ref{thm:reference-criterion} and Lemma~\ref{lem:digits-mass} give \eqref{eq:digits-interval} for the solution in $\Win$, which is
the reference by Theorem~\ref{thm:reference}. The interval for $\mref^2$ is the square of the ball for $\mref$. The enclosures of $\aref$ and $\bref$ are the first two bounds in
\eqref{eq:reference-errors}.
\end{proof}

\subsection{Cost, and what more digits require}\label{sec:digits-cost}

Table~\ref{tab:digits-cost} records benchmarks from the earlier implementation on one core of a laptop running other programs. For the present implementation see Section~\ref{sec:verification-runs}. The three parameters are
chosen from $D$ by simple formulas in the program and can be set by hand.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrllrr@{}}
\toprule
$D$ & degree & order & pieces & bits & $\max\varepsilon_i$ & length for $\mref$ & time (s) & memory (MB)\\
\midrule
20 & 12 & 9 & 10 & 196 & $6.19\cdot10^{-14}$ & $7.36\cdot10^{-28}$ & $3.7$ & $225$\\
40 & 14 & 11 & 11 & 272 & $5.39\cdot10^{-25}$ & $3.49\cdot10^{-47}$ & $4.0$ & $211$\\
60 & 19 & 16 & 13 & 360 & $3.85\cdot10^{-35}$ & $1.91\cdot10^{-67}$ & $4.0$ & $207$\\
100 & 27 & 25 & 21 & 528 & $1.02\cdot10^{-58}$ & $1.98\cdot10^{-117}$ & $10.2$ & $223$\\
150 & 38 & 36 & 29 & 742 & $1.23\cdot10^{-83}$ & $2.92\cdot10^{-167}$ & $35.0$ & $219$\\
200 & 49 & 47 & 37 & 956 & $1.25\cdot10^{-108}$ & $3.00\cdot10^{-217}$ & $99.2$ & $294$\\
300 & 70 & 70 & 54 & 1380 & $2.02\cdot10^{-155}$ & $7.85\cdot10^{-311}$ & $685$ & $970$\\
\bottomrule
\end{tabular}
\caption{Earlier benchmarks, included only to describe observed costs. $D$: requested decimals. Degree: of the polynomials on each piece. Order: singular points up to this order are break points. Bits:
working precision. $\max\varepsilon_i$: the largest of $\varepsilon_1,\varepsilon_2,\varepsilon_3,\varepsilon_5$. Length: of the proved interval for $\mref$. The last four columns are rounded up. Time is wall-clock time, memory the largest resident size; both vary from run to run.}
\label{tab:digits-cost}
\end{table}

Three parameters limit the accuracy.
\begin{itemize}
\item \emph{Break points.} $h$ and $w$ are not smooth. If the derivative of order $p$ of one function jumps at $x$ and the derivative of order $q$ of another one jumps
 at $y$, then their correlation can have a jump in the derivative of order $p+q+1$ at $y-x$. Starting from the jumps at $\bref$ and $1$, the equations produce a list of singular points
 $k+l\,\bref$ with integers $k,l$: first $2\bref,\dots,6\bref$ and $1-\bref,\dots,1-5\bref$, then points such as $2-7\bref$, $2-8\bref$ and $8\bref-1$, of higher and higher order. The program puts break
 points at all points of the list up to a given order.
\item \emph{Degree.} With the break points fixed, the residuals decrease with the degree until the omitted singular points dominate. With the $21$ pieces
 of order $25$, the bound for $\max(\varepsilon_1,\varepsilon_3)$ is $2.8\cdot10^{-22}$, $1.3\cdot10^{-31}$, $1.8\cdot10^{-41}$, $1.1\cdot10^{-51}$, $3.5\cdot10^{-62}$, $6.1\cdot10^{-73}$ for the degrees $10,14,18,22,26,30$, about
 $2.5$ decimals per degree. With degree $28$ and the orders $9,11,17,20,25$ it is $2.4\cdot10^{-25}$, $4.1\cdot10^{-34}$, $1.3\cdot10^{-43}$, $3.5\cdot10^{-52}$, $1.6\cdot10^{-67}$.
\item \emph{Precision.} The working precision must exceed the requested accuracy, plus the loss in the polynomial arithmetic. The rule in the program is
 $3.4D+4\cdot\text{degree}+80$ bits, rounded down.
\end{itemize}

\paragraph{What is proved and what is observed.}
Proved, for each run separately: the printed intervals. Proved in general: the estimate \eqref{eq:digits-interval}, that is, the error of $\mref$ is quadratic in the residuals. \emph{Observed only}: that the solver converges, the rate of decrease of the residuals with the degree and
the order, and therefore the cost for a given $D$. Nothing in the proof relies on these observations. If the solver
fails for some $D$, the program refuses; it does not print an unproved digit.

\subsection{A rational algorithm with a worst-case bound}\label{sec:polynomial}

\begin{thm}[Bit complexity]\label{thm:digits-computable}
Given $n\ge1$, one can compute a rational within $2^{-n}$ of $\mref$ in a number
of bit operations polynomial in $n$. The same holds for $\aref$ and $\bref$.
\status{paper; Lean for the error bound of $\mref$}
\end{thm}
The following algorithm uses only the fixed rational data of Appendix~\ref{app:reference}.
The error bound holds for every $n$. The timings above concern the faster implementation
\file{constant.py}, whose solver can refuse a request.

\begin{proof}
\emph{One rational boundary.}
Fix $d=10^{-6}$ and rational $s\in[\tb-d,\tb+d]$. Use the notation $g,r,A,\widehat p$
of Lemma~\ref{lem:reference-newton}. Equip both the input pairs $(\xi,f)$ and
the output pairs $(v,u)$ with the maximum of the scalar absolute value and the
function sup norm on $[s,1]$. Write
\[
 L(\xi,f)=(Af+\xi g,f(s)),\qquad
 D(\xi,f)=((\ta+K_{400})f+\xi g,f(s)),\qquad E=L-D,
\]
where $K_{400}$ is the cell operator of Lemma~\ref{lem:reference-inverse}.
For $L(\xi,f)=(v,u)$ we have
$f=A^{-1}v+\xi\widehat p$ and $\xi=(u-(A^{-1}v)(s))/\widehat p(s)$.
Tables~\ref{tab:reference-data} and~\ref{tab:reference-criterion} and the inverse
certificate give
\[
 \norm{L^{-1}}\le 6.52+5.29(1+6.52)/5.28<15,\qquad
 \norm E\le\chi<0.013,\qquad
 \norm{D^{-1}}\le\frac{15}{1-15\cdot0.013}<19 .
\]
Indeed $\norm{g-\tih}\le\varrho_{\rm bd}<4\cdot10^{-6}$, so for $\chi$ one can
use $\rho=80d$, $\ell<0.0021$, $L_{\rm Lip}=3.455$ in place of the derivative
bound $L$, $1/\ta<1.596$ and $j<10^{-40}$ in \eqref{eq:reference-chi}.
The last inequality is the Neumann bound. Put
\[
 R=(r,g(s)),\qquad
 B((\xi,f),(\zeta,k))=(\xi k+f\ac k,0).
\]
We have $\norm R<4\cdot10^{-6}$ by the residual and boundary estimates of
Lemma~\ref{lem:reference-newton}, and $\norm{B(X,Y)}\le2\norm X\norm Y$.
The equation at this boundary, including the zero at $s$, is exactly
$R+LX+B(X,X)=0$ for the correction $X$ to $(\ta,g)$.

\emph{A geometrically convergent series.}
Compute the pairs
\begin{equation}\label{eq:digits-recurrence}
 X_1=-D^{-1}R,\qquad
 X_k=-D^{-1}\left(EX_{k-1}+
    \sum_{\substack{i+j=k-1\\ i,j\ge1}}B(X_i,X_j)\right)\quad(k\ge2).
\end{equation}
For $T_N=\sum_{k=1}^N2^k\norm{X_k}$, $T_0=0$, the triangle inequality gives
\[
 T_N\le 38\bigl(4\cdot10^{-6}+0.013T_{N-1}+2T_{N-1}^2\bigr)
       \le 0.001\qquad(N\ge1),
\]
where the second inequality follows by induction. Hence $X=\sum X_k$ solves the
equation by absolute convergence. It agrees with the fixed point in
Lemma~\ref{lem:reference-newton}. Both have norm below $0.001$ as corrections,
and \eqref{eq:reference-uniq} holds at $\varrho=0.001$. Truncation after $N$
terms costs at most $0.001\,2^{-N-1}$ in the pair norm, hence at most
$0.001\,2^{-N}$ in $m(s)$. Denote this rational approximation by $m_N(s)$.

\emph{Moving the boundary without a sign oracle.}
By Lemma~\ref{lem:reference-convex}, $a_s$ is strictly decreasing,
$\defect(\bref)=0$ and $\cvx/\Gamma^2>1/2$. For $u<v$ in the interval this gives
\begin{equation}\label{eq:digits-thirds}
 \bref\le u\ \Longrightarrow\ m(v)-m(u)\ge(v-u)^2/2,\qquad
 \bref\ge v\ \Longrightarrow\ m(u)-m(v)\ge(v-u)^2/2 .
\end{equation}
For instance, in the first case $\defect(u)\le0$ by part (iii), so the linear
term of part (ii) at $u$ is nonnegative. Part (i) bounds the quadratic term.
For the second case interchange $u,v$ and use $\defect(v)\ge0$.

Start with $[\tb-d,\tb+d]$. At step $j$ starting at zero, take its two trisection
points $u<v$ and evaluate both masses with $N=40+2j$.
The error at either point is smaller than $(v-u)^2/16$, since
$v-u=(2d/3)(2/3)^j$. If $m_N(u)\le m_N(v)$, keep the left two thirds,
including their endpoints. Otherwise keep the right two thirds. In either
case \eqref{eq:digits-thirds} keeps $\bref$ in the interval, even in a tie.

The estimates of Steps~2 and~6 of Lemma~\ref{lem:reference-convex} give, for
$\omega=\abs{s_1-s_2}\le2d$,
\[
 \abs{a_1-a_2}\le
 \frac{c_2+2\Rn C_gd}{\tp(\tb)-dL_p-P_c}\,\omega\le\omega,\qquad
 \norm{h_1-h_2}\le\max\{c_2,P+P_c+2\Rn C_gd\}\,\omega\le6\omega .
\]
Thus $m$ is $7$-Lipschitz. After $2n$ steps take the midpoint $s$ and truncate
there at $N=n$. Since $\abs{s-\bref}\le d(4/9)^n$, the total error in the mass
is at most $(7d+0.001)2^{-n}<2^{-n}$. The same midpoint and the scalar
component of the series added to $\ta$ give the other two approximations.

\emph{Bit cost.}
Here are details because a geometric error estimate alone would say little
about the cost. The rational boundary $s$ has $O(n+1)$ bits. Work in global
monomials on rational intervals, keeping the values at nodes separately if
necessary. Correlation uses \eqref{eq:reference-parts}, or ordinary polynomial
integration split at the same nodes. The action of $D^{-1}$ is rational.
Indeed for $D(\xi,f)=(v,u)$ solve for the $400$ cell means $z$ and $\xi$ by
\[
  (\ta I+M)z+\xi\,\overline g=\overline v,\qquad
  (Mz)_1+\xi g(s)=v(s)-\ta u .
\]
Then $f(t)=(v(t)-(Mz)_i-\xi g(t))/\ta$ in cell $i$. This formula reconstructs
a solution from any solution of the system, so its square matrix is nonsingular
by invertibility of $D$. It has fixed size, with entries of bit length polynomial
in the bit length of $s$. Invert it just once for this $s$.

Every initial node, including the cell boundaries, has the form
$(p+qs)/J$ for a fixed positive integer $J$ and bounded integers $p,q$.
A correlation of two piecewise polynomials introduces only differences of
nodes. The other operations take unions with fixed nodes. By induction the nodes
of $X_k$ therefore have $\abs p+\abs q=O(k)$, using $i+j=k-1$ in the quadratic
term. There are $O(k^2)$ possible nodes. Degrees are $O(k)$ by the same induction,
since a correlation raises the sum of degrees by at most one. Thus through
order $N$ all lists, refinements and arithmetic operation counts have polynomial
size.

For clarity, fix $N$ before starting a series evaluation. In the monomial
basis each new coefficient is a sum of polynomially many terms, each a
rational factor times one earlier coefficient of order $k-1$ or a product of
two earlier coefficients of orders adding to $k-1$. The first order uses
constants alone. To see the size of the factors, expand the shifted monomial
by the binomial theorem and integrate between endpoints of the form $z$ or
$z-t$. This uses integer binomial coefficients, powers of nodes of degree
$O(N)$ and division by positive integers of size $O(N)$. Cell averages
also use the reciprocal cell length. The remaining factors come from the
fixed data, the inverse matrix above and the same integrations against $g$.
Consequently all factors have polynomial bit length and admit a single
common denominator $Q$ of polynomial bit length. For example, take the
product of the denominators of the polynomially many possible nodes,
fixed coefficients, inverse entries and reciprocal cell length, multiply by
$(C N)!$ and raise to $C N$ for a sufficiently large fixed $C$. Binomial
coefficients and all endpoint powers have polynomial bit length as well.
Induction now bounds every denominator at order $k$ by divisibility into
$Q^k$. If $H$ bounds the sum of the absolute factors in any one coefficient
formula and $H\ge1$, its absolute value is at most $H^k$ by the same induction.
Here $\log H$ is polynomial. These bounds apply to partial sums too, and
allow exact arithmetic with polynomially many bits, e.g.\ by scaling at each
order by $Q^k$. Final integration and comparisons preserve the bound.
There are $4n+1$ series evaluations of order $O(n+1)$, as required.
\end{proof}

The scalar estimates are checked in \id{Ruler170.Rate.constants} and
\id{Ruler170.Rate.majorant}. The theorem \id{Ruler170.Rate.accuracy} covers all
trisection steps including ties, given the mass separation and evaluation error.
Appendix~\ref{app:fixed-series} derives the required estimates in Lean from fixed
trial tests, using eight extra orders and scaling the comparison by ten.
Its \id{Series.Narrow.accuracy} includes the construction of the evaluator, and \id{Erdos170.Article.evaluation} states the
resulting bound $2^{-n}$ for the fixed trial, without external hypotheses.
Section~\ref{app:signed} converts these evaluations into signed binary
digits with an explicit tail bound and checks the first $331$ of them.
The argument on rational coefficients and the bit-cost proof above are on paper.

\subsection{Negative controls and an independent check}\label{sec:digits-controls}

\verb|python3 constant.py --controls| repeats the proof with deliberate errors. It returns $0$ only if the unchanged candidate is accepted and each falsification is refused for its specified reason. An unrelated exception fails the test. The coefficient and boundary shifts are fixed. The two erroneous claims use the computed width. The controls are calibrated for the default $D=40$. The errors are:
\begin{itemize}
\item one coefficient of $\tih$ changed by $10^{-12}$, or $\tb$ moved by $10^{-9}$: an interval is still proved, but its length is of the order $10^{-21}$ or $10^{-14}$, more than $10^{-D}$;
\item one coefficient of $\tih$ changed by $10^{-2}$: no contraction;
\item $\tw$ computed from the wrong equation, with $h(\abs{x-t})$ in place of $h(x-t)$: the residual exceeds $1$;
\item a claim $\abs{\mref-M}\le R$ with $R$ too small, or with a shifted centre: not proved.
\end{itemize}
A single control, for example \verb|--control kernel|, ends with exit code~$1$.
For a request of just $20$ decimals the first perturbation need not invalidate the enclosure. The suite then fails if the modified candidate still meets that request.

\paragraph{A diagnostic calculation.}
We also computed $\mref$ by a second method that shares no code with \file{constant.py}: ordinary multiple-precision floating point with
the Python library \texttt{mpmath}, collocation at Chebyshev instead of Gauss points, Gauss quadrature for the correlation integral, and, instead of \eqref{eq:reference-E2} and \eqref{eq:reference-E3}, direct minimization of $m(s)$ over $s$.
It gives
\[
 1.56101\,78211\,03299\,20343\,81358\,67850\,35540\,35819\,19311\,6616
\]
which agrees with $M_{100}$ in all $49$ printed decimals. This run has no certified error bound and has no role in the proof. Its script is not included in the package.

\subsection{The form of the characterization}\label{sec:digits-not}

The three equations of Section~\ref{sec:reference} and the window determine $\mref$ uniquely, in the way in which other constants are given as the root of an equation, and the program computes it from them.
We know no expression of $\mref$ in terms of elementary functions, classical constants, or solutions of a differential equation.

\section{Verification}\label{sec:verification}

\subsection{Formal proof, analytic proof and decimal bounds}\label{sec:verification-kinds}

Theorem~\ref{thm:main} has a formal proof in Lean and an analytic proof in this paper.
They share the reduction to measures in Proposition~\ref{prop:reduction} and use different proofs of the lower
bound. The decimal calculations answer a further question about the
location of the resulting real number.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{27mm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{46mm}@{}}
\toprule
Argument & Conclusion & Where to look\\
\midrule
Formal proof & The unique solution in the window, the limit, all minimizers, $73$ decimal places and an evaluator with a proved error bound
 & Section~\ref{sec:verification-lean} and \file{CLAIMS.md}\\
Analytic proof & Feasibility, localization and the comparison with every finite feasible measure
 & Sections~\ref{sec:reference}--\ref{sec:assembly} and the appendices\\
Decimal bounds & Enclosures for $\mref$ and $\mref^2$ to $100$ places
 & Section~\ref{sec:digits} and Appendix~\ref{app:evaluation}\\
\bottomrule
\end{tabularx}
\end{center}

In the analytic argument each program establishes specific estimates.
Sections~\ref{sec:reference}--\ref{sec:assembly} explain how they imply the
result. Theorems in Lean also formalize individual implications of this
argument, with the hypotheses stated in their types
(Remark~\ref{rem:asm-status}).

\subsection{The formal proof}\label{sec:verification-lean}

\paragraph{The question.}
The declaration \id{Ruler170.Question.erdos170} has the limit statement
of Problem~170 in Formal Conjectures, with the answer supplied by
\id{Ruler170.Exact.Short.answer}. The statement check compares eight
types and the bodies of the four definitions of the finite problem,
after an explicit change of namespace. The archived question is read
in isolation. Its unfilled answer and proof are excluded from the
proof environment. The finite minimum agrees with \id{Erdos170.F}
by \id{Ruler170.Question.minimum_eq}.

\paragraph{The value.}
Throughout this paragraph the prefix \id{erdos170} lies in the
namespace \id{Erdos170}. The theorem \id{erdos170.integral_limit}
constructs a quadruple $(a,b,h,w)$ satisfying
\eqref{eq:reference-E1}--\eqref{eq:reference-E3} in
\eqref{eq:reference-window}, proves that every such quadruple agrees
with it, and identifies the limit with $a+\int_b^1 h$. The functions are
extended by zero off $[b,1]$. The system itself implies nonnegativity
of $h$ in this window. The theorem \id{erdos170.restricted_profile}
gives the feasible measure of this mass.
The converse bound \id{erdos170.restricted_lower} applies to every
finite feasible measure. It uses a finite covering argument
(\id{Ruler170.Focus.Lite.Path.Cover.complete}) and a local exclusion
(\id{Ruler170.Localization.Drift.local_exclusion}).
The covering argument proves the premise of \id{erdos170.marked_lower}
by \id{Ruler170.Focus.Lite.to_five}.
The minimum and the passage to all spans give
\id{erdos170.restricted_limit}. The equality cases are the two
distinct measures in \id{erdos170.minimizers} and
\id{erdos170.distinct_profiles}.

\paragraph{Evaluation.}
The limit, optimality, equality cases, a finite lower bound and
rational approximation are combined in \id{Erdos170.erdos170.determination}.
For each integer $n\ge0$, the function \id{Ruler170.Rapid.Construct.calculate}
returns a rational within $2^{-n}$ of $c$.
In the namespace \id{Ruler170.Exact.Short}, the theorem
\id{expansion_certificate} gives absolute convergence and the error
of truncating the signed expansion. Section~\ref{sec:digits} gives
a separate bit complexity analysis of the algorithm described there.

Let $A$ denote the real value of \id{Ruler170.Rapid.amount}.
The formal bound $\abs{c-A}\le4.14\cdot10^{-75}$
implies \eqref{eq:intro-digits} by rational comparison.
It also gives the first $73$ decimal places of $c$ and of $c^2$
(\id{Erdos170.Article.decimals}).
The $100$-place enclosures in Theorem~\ref{thm:digits} use the finer
calculations reported there and in Appendix~\ref{app:evaluation}.

\paragraph{The results of the article.}
The file \file{review/Article.lean} states the results in the following
table with the hypotheses printed in this paper, and derives them from
the library. No table of values, residual estimate, covering or numerical interval
is assumed. Functions are extended by zero off $[b,1]$, and $c$ denotes
any real number to which $F(N)/\sqrt N$ tends.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{45mm}@{}}
\toprule
Result & Theorem in \id{Erdos170.Article}\\
\midrule
Theorem~\ref{thm:main}, with the window \eqref{eq:reference-window} and the system \eqref{eq:reference-E1}--\eqref{eq:reference-E3} written out
 & \id{main}, \id{candidate}, \id{system}\\
Theorem~\ref{thm:reference}(i)--(iii) with the four enclosures, and (iv) with the constant $0.45$
 & \id{reference}, \id{branch}\\
Proposition~\ref{prop:feasible}, with strict slack and the exact autocorrelation \eqref{eq:reference-exactwaste}
 & \id{feasible}\\
Corollaries~\ref{cor:upper} and~\ref{cor:rigidity}. The bound of Theorem~\ref{thm:local} for every feasible measure
 & \id{minimum}\\
Theorem~\ref{thm:digits}, the first $73$ decimal places of $c$ and $c^2$
 & \id{decimals}\\
Theorem~\ref{thm:fixed-evaluation}(ii), and a rational within $2^{-n}$ of $c$ for every $n$
 & \id{evaluation}, \id{calculate}\\
Theorems~\ref{thm:equation-series} and~\ref{thm:regroup}, except the bit cost
 & \id{equation_series}, \id{regroup}\\
Theorem~\ref{thm:spacing}, and the readings of the earlier series up to $u_{241}$
 & \id{spacing}, \id{readings}\\
Proposition~\ref{prop:circle-quintic}, and the inequality of Proposition~\ref{prop:rulers-correction}
 & \id{quintic}, \id{finite_rulers}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Checking the proofs.}
The project uses Lean~4.36.0 and fixed dependencies. The verification workflow builds
the project modules from source, replays each module against its imports,
and invokes {\footnotesize\texttt{\detokenize{leanchecker }-{}-\detokenize{fresh}}}
on \id{Ruler170.WeightLimit} to replay the imported development in a fresh
environment. It also exports two sets of declarations with
their dependencies for Nanoda~\cite{nanoda}, a separate implementation
of the kernel. A structural comparison relates the declarations in
each export to those in the Lean environment.
The theorems of \file{review/Article.lean} are also compiled and replayed,
and exported to Nanoda with their dependencies.
All dependency closures are restricted to the axioms \id{propext},
\id{Classical.choice} and \id{Quot.sound}.
The checks include altered statements and proofs.
The inventories are described in Section~\ref{sec:verification-runs}.

Sections~\ref{sec:reduction} and~\ref{sec:reference} specify the finite
minimum, the admissible measures and the solution window, and
Section~\ref{sec:reduction-lean} compares the definitions with the
formal text. The mechanical checks depend on the stated axioms, the
kernel implementations and the integrity of the tools and data.
The archived build uses precompiled library dependencies.

\subsection{The certificates}\label{sec:verification-certificates}

Every certificate box states an inequality with its quantifiers. The programs use four kinds of arithmetic.
\begin{enumerate}[label=(\alph*)]
\item \emph{Exact rational arithmetic}: Certificates \ref{cert:data}, \ref{cert:identity-lattice},
the independent reference check of Section~\ref{app:reference-exact}, the sign tests for all kernels, the end points of all ranges, and the final sums of Section~\ref{sec:assembly}.
\item \emph{Ball arithmetic} (Arb~\cite{flint}, through \id{python-flint}): every number carries a rigorous error bound. Most certificates are of this kind.
\item \emph{Binary64 arithmetic with an a priori error bound}: the first verifier of the localization
(Section~\ref{app:loc-float}), the optional lag computations, and the two earlier matrix tests of the coercivity inequality
(Section~\ref{app:coercivity}). These bounds assume IEEE~754 arithmetic with rounding to nearest and no value-changing
compiler optimization. They hold for every order of summation.
The second localization verifier uses ball arithmetic. A third
(Section~\ref{app:loc-bernstein}) uses integer Bernstein coefficients and balls.
The coercivity inequality has a separate check by integer matrix multiplication.
\item \emph{Floating-point arithmetic without error control} is used only to \emph{find} candidates: multipliers, kernel
coefficients, approximate solutions. The verifiers do not trust these candidates. No statement of the proof depends on how they were found.
\end{enumerate}
Table~\ref{tab:verification-groups} says which of the first three kinds each group of certificates rests on.

\begin{table}[ht]
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}p{52mm}>{\raggedright\arraybackslash}X@{}}
\toprule
group & arithmetic & what a second program in the package repeats\\
\midrule
\id{reference} & (b), 500 bits & the criterion of Theorem~\ref{thm:reference-criterion}, with the formulas as printed; the bound for the inverse of $\aref+S_h^T$\\
\id{auxiliary} & (b), 500 bits, also (a) & independent polynomial checks of the response, smoothing and pointwise bounds\\
\id{localization} & (c), (b), and (a) with (b) & all implications, including coverage of the phase intervals, from the same multipliers\\
\id{data} & (a) & the bounds for $\gamma$ and $a_1+\gamma$\\
\id{identity} & (a) & control only: the identity is proved in Appendix~\ref{app:identity}\\
\id{kernels-legendre} & (a) for (K1)--(K3), (b) for (K4) & signs and moments by beta integrals, leakage on full strips\\
\id{kernels-mixture} & (a) for (K1), (b) for moments and leakage & the sign by the product formula, the moments by primitives and the leakage by bisection\\
\id{kernels-uniform} & (a) & the sign, the profile, the moments and the leakage by rational comparisons\\
\id{coercivity} & (a), (b) for the integer proof, also (c) for comparisons & two further matrix checks and an independent computation of $I_2$\\
\id{cluster} & (a) at the endpoints, (b) for analytic inputs & the final formula by concavity, the regrouping on finite lattices\\
\id{gap-excess-large} & (b), coverage of the parameters (a) & integrated bounds by translation\\
\id{gap-excess-small} & (b), coverage of the parameters (a) & integrated bounds by translation\\
\id{assembly} & (a), integrals of the kernels (b) & the subtractions, once from the computed outputs and once from the rounded constants of the theorems\\
\id{transfer} & (b) & the errors of $p''$ and $Y''$, also inside the strips, by rational comparisons\\
\bottomrule
\end{tabularx}
\caption{The fourteen groups. (a), (b), (c) refer to the list above.}
\label{tab:verification-groups}
\end{table}

\emph{Shared data and separate tests.}
The reference, auxiliary, coercivity, cluster, gap, excess and transfer
calculations in the full archive share a library for piecewise polynomials
in ball arithmetic. They use the regenerated reference data.
Since a defect in the shared library could affect several of them, the
package also contains calculations that do not use it.
The rational reference calculation in \file{checks/reference.py}
has its own fixed input. Both data sets have the same rational
parameters and partition. Each has its own residual and inverse bounds.
Uniqueness in the common window identifies the two exact solutions
(Appendix~\ref{app:reference}). The calculations do not interchange
the two slope polynomials.
The program \file{constant.py} has its own code for piecewise
polynomials. It constructs its own approximation and checks the decimal
enclosures independently of the files in the archive. All these
calculations use \id{python-flint}.

The additional programs in \file{checks/} provide a second calculation
for many inequalities. In particular \file{checks/cluster_inputs.py}
and \file{checks/gap_inputs.py} work in physical coordinates using
derivative jumps and rational partitions. The translation argument
uses those operations and the same fixed data. The $24$ direct products
in its control mode test the transformed formulas at selected shifts.
The estimates for all shifts follow from polynomial enclosures.

The numerical checks rely on Python, the pinned libraries
(including \id{python-flint}, NumPy, SciPy and Numba), the C compiler
and integer operations, the assumptions in (c) where used, and the
programs themselves. We recompute the hashes of altered candidates and require each
mathematical check to reject them for the expected reason.
The proof of Theorem~\ref{thm:local} does not rely on numerical searches for
counterexamples among measures near $\muref$.

\subsection{How to repeat the checks}\label{sec:verification-commands}
Download the full archive from \href{https://github.com/jrusakie/erdos-170/releases/tag/certificate-v4.2.0}{\file{github.com/jrusakie/erdos-170}}.
In a clean copy, set up the environments in \file{REPRODUCIBILITY.md}. A zero exit
code records success for the stated check. The comparison with all feasible
measures is proved in Section~\ref{sec:assembly} and in Lean.

\begin{center}\footnotesize
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{71mm}>{\raggedright\arraybackslash}X@{}}
\toprule
command in the full archive & what success means\\
\midrule
\id{python3 -IB checks/fast.py} & the shorter numerical route and the integer localization proof succeed without stored results\\
\id{python3 verify.py integrity} & the archived files match their inventory\\
{\footnotesize\texttt{\detokenize{python3 verify.py validate }-{}-\detokenize{full }-{}-\detokenize{clean}}} & all validation steps rerun in a new directory, with exact rational comparisons with the indexed thresholds\\
{\footnotesize\texttt{\detokenize{python3 verify.py validate }-{}-\detokenize{only GROUP}}} & the selected group (Table~\ref{tab:correspondence}) passes. Long steps flag reuse of stored results in the default mode\\
\id{python3 verify.py controls} & each altered input fails the intended check\\
{\footnotesize\texttt{\detokenize{python3 -IB checks/reference.py }-{}-\detokenize{controls}}} & the reference data, both windows and the inverse estimates pass a second check in rational arithmetic\\
{\footnotesize\texttt{\detokenize{python3 -IB checks/precision.py }-{}-\detokenize{controls}}} & the rational checks give the bounds of Section~\ref{app:fixed-hundred} and verify the signed digits in Section~\ref{app:signed}\\
{\footnotesize\texttt{\detokenize{python3 -IB checks/translate.py }-{}-\detokenize{controls}}} & the translated potentials, quadratic costs, filter estimates and all five interval comparisons pass\\
{\footnotesize\texttt{\detokenize{python3 constant.py }-{}-\detokenize{digits 40}}} & an interval of length at most $10^{-40}$ for $\mref$ has been proved\\
{\footnotesize\texttt{python3 -IB review/supplement/decimals.py
-{}-project lean -{}-sections paper/sections}} &
the formal error bound gives $73$ decimal places of $\mref$ and
$\mref^2$. The $100$-place literals agree with Section~\ref{sec:digits}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{A first test.}
Two short scripts need only the Python standard library.
Run \id{python3 -IB checks/quintic.py} to integrate the polynomial in
\eqref{eq:reference-h0} and check the four lower bounds in
Proposition~\ref{prop:circle-quintic}. Then run
\id{python3 -IB checks/regroup.py} to see how much of the earlier
series can be read from each of three intervals. The first interval
follows from the elementary bounds. For the other two the script
takes as input the intervals proved using the lower bound against all
competitors. The option
{\footnotesize\texttt{-{}-\detokenize{check checks/candidates/ReadPairs.expected}}}
compares each reported block and individual reading with the stored
output of the rational calculation in Lean.

\paragraph{Testing the proof.}
The short numerical calculation in \file{checks/fast.py} uses trial
data and multipliers. The program \file{verify.py} checks the full
archive. Start each calculation in a new work directory.
For the formal proof, follow the versioned instructions in
\file{REPRODUCIBILITY.md}. They specify the source build, the kernel
replays, comparison with the archived question, the two exports
with their inventories and adversarial tests, and the check of
\file{review/Article.lean}.
The second export is documented in \file{review/supplement/README.md}.

\subsection{Verification records}\label{sec:verification-runs}
\noindent\textbf{Project.}
The import graph of \id{Ruler170.WeightLimit} contains $2\,749$ project
modules. The build records five products for each of them, so the comparison
covers $13\,745$ files. The ordinary replay checks each module
in its import environment. The fresh replay starts with an empty
environment and includes the dependencies of the root.

\medskip\noindent\textbf{Statements and proofs.}
The primary export has $170$ roots. A supplementary export has $195$,
of which $137$ are theorems and $58$ are definitions. The closures
contain $118\,289$ and $67\,271$ declarations, including their imported
dependencies. Their intersection has $65\,380$, so the two checks
together cover $120\,180$ distinct declarations.
The inventory in \file{review/supplement/targets.tsv} gives the kind and
defining module of $911$ selected declarations.
A third export has the $16$ theorems of \file{review/Article.lean} as roots and
contains $115\,894$ declarations. The independent kernel checks concern these closures. Compilation and replay
cover every module.

\medskip\noindent\textbf{Controls.}
The statement comparison tests the effect of enlarging the domain of
marks, omitting a distance, squaring the answer, restricting to even
spans or adding a false hypothesis. The supplementary checks include
$137$ accepted copies of theorems and $274$ rejected changes to their
types or proofs. A separate export test changes the type and the proof
of a project theorem in two copies of an accepted prefix.
In \file{review/Article.lean} each of the $16$ statements is altered in
turn, and Lean rejects only that theorem.
Every rejection must occur for the expected reason.

\medskip\noindent\textbf{Records.}
The records give the sources, versions, command results, resource use and
file digests. \file{REPRODUCIBILITY.md} distinguishes a new calculation from a
check of an earlier record.

\subsection{Author contributions and use of AI}\label{sec:verification-credit}
Juan Rusakiewicz Serna directed the research, set its objectives and verification
priorities, and takes responsibility for its publication.

Anthropic Claude developed the analytic construction, localization argument and
local comparison, produced the original certificates and numerical programs,
and drafted the manuscript. OpenAI Codex contributed further proofs, Lean
formalizations, numerical checks and revisions to the text. The accompanying
\href{https://github.com/jrusakie/erdos-170/blob/certificate-v4.2.0/NOTICE}{\file{NOTICE}} identifies the contributions to individual results.
Section~\ref{sec:intro-prior} credits prior work.

\clearpage
\appendix
\providecommand{\Win}{\mathcal W}              
\providecommand{\Rn}{\mathsf R}                
\providecommand{\Rt}{\mathsf R'}               
\providecommand{\cvx}{\mathsf c}               
\providecommand{\defect}{\mathcal N}           
\providecommand{\ta}{\tilde a}\providecommand{\tb}{\tilde b}\providecommand{\tih}{\tilde h}
\providecommand{\tw}{\tilde w}\providecommand{\tp}{\tilde p}
\section{The reference solution: proofs and certified values}\label{app:reference}

This appendix proves Theorem~\ref{thm:reference} and Table~\ref{tab:reference-values}. Sections~\ref{app:reference-tools}--\ref{app:reference-identity}
contain the estimates, Section~\ref{app:reference-criterion} the a posteriori criterion, and Section~\ref{app:reference-proof} its application.
Sections~\ref{app:reference-breaks}--\ref{app:reference-table} treat derivatives, break points and the certified values.

\subsection{Conventions and elementary bounds}\label{app:reference-tools}

All functions on a subinterval of $\R$ are extended by $0$ to $\R$. $\norm f:=\sup_{\R}\abs f$, $\norm f_1:=\int\abs f$, and $\TV(f)$ is the total variation on $\R$, so the
jumps at the ends of the support count. $B[s,1]$ is the space of bounded Borel functions on $[s,1]$ with the norm $\norm\cdot$; its elements have a value at every point.
For $f,g$ bounded with support in $[0,1]$ put
\[
 (f\ac g)(t)=\int f(x)g(x+t)\dd x,\qquad S_fg=f\ac g+g\ac f,\qquad (S_f^Tv)(x)=\int v(t)\,[f(x-t)+f(x+t)]\dd t .
\]
For functions $v,g$ on $[s,1]$ and $f\in B[s,1]$, Fubini's theorem gives $\int_s^1v\,S_fg=\int_s^1g\,S_f^Tv$.

\begin{lem}\label{lem:reference-correlation}
Let $f,g$ be bounded Borel functions with support in $[0,1]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f=g=0$ on $[0,s)$, then $\abs{(f\ac g)(t)}\le(1-2s)_+\norm f\norm g$ for $t\ge s$.
\item $f\ac g$ is Lipschitz on $\R$ with constant $\min(\norm f\TV(g),\TV(f)\norm g)$, whenever this is finite.
\item $\int_0^\infty(\abs{f\ac g}+\abs{g\ac f})\le\norm f_1\norm g_1$ and $\int_0^\infty\abs{f\ac f}\le\frac12\norm f_1^2$.
\end{enumerate}
\status{paper}
\end{lem}
\begin{proof}
(a) The integrand vanishes unless $s\le x\le1-t\le1-s$. (b) $\int\abs{g(x+t)-g(x+t')}\dd x\le\TV(g)\abs{t-t'}$, and
$(f\ac g)(t)=\int f(y-t)g(y)\dd y$ gives the other bound. (c) $(g\ac f)(t)=(f\ac g)(-t)$ and
$\int_{\R}\abs{f\ac g}\le\norm f_1\norm g_1$.
\end{proof}

\subsection{The approximate solution and its residuals}\label{app:reference-approx}

The approximate solution consists of two rational numbers and three piecewise polynomials. The numbers are
\begin{equation}\label{eq:reference-approxab}
\begin{aligned}
 \tb&=0.160197160517235491630022977709940886996095991,\\
 \ta&=0.6266007736100923862551236322077038007956727214800062929 .
\end{aligned}
\end{equation}
The $14$ break points are, in increasing order, the rational numbers
\[
 \tb,\ \ 1-5\tb,\ \ 8\tb-1,\ \ 2\tb,\ \ 1-4\tb,\ \ 3\tb,\ \ 1-3\tb,\ \ 4\tb,\ \ 1-2\tb,\ \ 2-8\tb,\ \ 5\tb,\ \ 1-\tb,\ \ 6\tb,\ \ 1 .
\] On each of the $13$ intervals the functions $\tih,\tw,\tp$ are polynomials of degree at most $27$ in the variable that
maps the interval to $[-1,1]$. At internal nodes take the piece on the right, and at $1$ the last piece. We use two sets of trial polynomials with the same parameters and partition.
The fixed data of Section~\ref{app:reference-exact} use $55$ decimal places.
In the ball calculation the stored decimals have $70$ to $110$ places
for $\tih$, $90$ for $\tw$ and $70$ for $\tp$. The input decimals in
each calculation are exact rationals. On $[1-\tb,1]$ replace the two constant tails by the exact rational values $\tih=1/\ta$ and $\tp=-1/\ta^2$. The functions vanish outside $[\tb,1]$.
Collocation and Newton iteration supply trial coefficients.
The following residuals are checked separately for each set,
\begin{equation}\label{eq:reference-residuals}
 r_1:=\ta\,\tih+\tih\ac\tih-1,\quad r_3:=\ta\,\tw+S_{\tih}^T\tw-1,\quad r_4:=\ta\,\tp+S_{\tih}\tp+\tih\quad\text{on }[\tb,1],\qquad r_5:=1-\textstyle\int\tw\,\tih .
\end{equation}

\paragraph{Exact evaluation.}
Let $f$ and $g$ be piecewise polynomials with rational break points. On an interval $[A,B]$ on which $f$ and $x\mapsto g(x+t)$ are polynomials, repeated integration by parts gives
\begin{equation}\label{eq:reference-parts}
 \int_A^Bf(x)\,g(x+t)\dd x=\Bigl[\sum_{k\ge0}(-1)^kf^{(k)}(x)\,G_{k}(x+t)\Bigr]_{x=A}^{x=B},\qquad G_0'=g,\ G_{k+1}'=G_{k}.
\end{equation}
Each end point is a break point of $f$ or a break point of $g$ minus $t$. When $t$ runs between two consecutive differences of
break points, the combinatorial situation does not change, and \eqref{eq:reference-parts} is a polynomial in $t$. So $f\ac g$ is a piecewise polynomial with rational
break points. Its coefficients are obtained by finitely many additions and multiplications, which are carried out in ball arithmetic with
$500$ bits. For $q(z)=\sum c_kT_k(z)$ in the Chebyshev basis, $\sup_{[-1,1]}\abs q\le\sum\abs{c_k}$. No quadrature and no sampling occurs. The same method gives integrals of products exactly, and
ranges of piecewise polynomials. On an interval of certified derivative sign the endpoint values suffice. Otherwise subdivide or use an enclosure of the polynomial on the whole interval.

\begin{certificate}{reference}{Residuals and norms of the approximation}\label{cert:reference-residuals}
\certfield{Statement} All numbers of Table~\ref{tab:reference-data} are upper bounds for the quantities named there, and
$\tilde\nu:=-\int\tw\,(\tp+\tp\ac\tp)\ge2.301765075817$, $\ \tp(\tb)\ge5.282904404$, $\ \tih'\ge0$ on each polynomial piece, $\ \tw\ge0.1619284$ on $[\tb,1]$.
\certfield{Arithmetic} Input: the exact decimals of $\ta$, $\tb$ and of the coefficients. The correlations are computed by \eqref{eq:reference-parts} in ball arithmetic (500 bits); sup norms are bounded by
the $\ell^1$ norm of Chebyshev coefficients or by certified ranges.
\certfield{Success} The upper endpoints, taken before rounding for display, do not exceed the entries of Table~\ref{tab:reference-data}.
\certfield{Used in} Theorem~\ref{thm:reference-criterion}, Proposition~\ref{prop:reference-transfer}.
\end{certificate}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llll@{}}
\toprule
residuals & bound & norms & bound\\
\midrule
$\varepsilon_1\ge\norm{r_1}$ on $[\tb,1]$ & $2.2248\cdot10^{-44}$ & $H\ge\sup\abs{\tih}$, $\ H_1\ge\int\abs{\tih}$ & $1.5959125$, $\ 0.9344171$\\
$\varepsilon_1',\varepsilon_1''$ for $r_1',r_1''$ & $1.4993\cdot10^{-40},\,1.3786\cdot10^{-36}$ & $L\ge\sup\abs{\tih'}$, $\ T\ge\TV(\tih)$ & $3.4543088$, $\ 3.1918251$\\
$\varepsilon_2\ge\abs{\tih(\tb)}$ & $3.1148\cdot10^{-44}$ & $W_\infty\ge\sup\tw$, $\ W_1\ge\int\tw$ & $1.2982751$, $\ 0.7805090$\\
$\varepsilon_3\ge\sup\abs{r_3}$ & $9.3499\cdot10^{-34}$ & $P\ge\sup\abs{\tp}$, $\ P_1\ge\int\abs{\tp}$ & $5.2829045$, $\ 2.4280919$\\
$\varepsilon_3',\varepsilon_3''$ for $r_3',r_3''$ & $6.1304\cdot10^{-30},\,2.0333\cdot10^{-26}$ & $L_p\ge\sup\abs{\tp'}$ & $24.28908$\\
$\varepsilon_4\ge\sup\abs{r_4}$ & $2.6261\cdot10^{-43}$ & $j\ge\sum\abs{\text{jumps of }\tih\text{ on }[\tb,1)}$ & $1.4142\cdot10^{-43}$\\
$\varepsilon_5\ge\abs{r_5}$ & $3.2696\cdot10^{-46}$ & $j_w\ge\sum\abs{\text{jumps of }\tw\text{ on }(\tb,1)}$ & $1.7719\cdot10^{-33}$\\
\bottomrule
\end{tabular}
\caption{Certified upper bounds for the approximation. Derivatives are taken piece by piece. The sum $j$ includes the jump $\tih(\tb)$ at $\tb$.}
\label{tab:reference-data}
\end{table}

\subsection{Inverses, uniformly in the free boundary}\label{app:reference-inverse}

Throughout the criterion take $\ta>0$, $0<d<\tb/4$, $\tb+d<1/2$, $H\le2/\ta$, $\varepsilon_2\le2T$ and $\tw\ge0$. Use the node convention and the tail values just specified. The next lemma controls the linear operators for all data near the approximation. Let $n\ge1$, $\ell:=(1-\tb)/n$ with $\ell+4d\le\tb$, $y_i:=\tb+(i-\frac12)\ell$, and
\begin{equation}\label{eq:reference-matrix}
 M:=\ell\,\bigl(\tih(y_j-y_i)+\tih(y_i+y_j)\bigr)_{i,j\le n},\qquad M':=\ell\,\bigl(\tih(y_i-y_j)+\tih(y_i+y_j)\bigr)_{i,j\le n}.
\end{equation}
For a matrix, $\norm\cdot_\infty$ is the largest absolute row sum.

\newpage
\begin{lem}[Inverse operators]\label{lem:reference-inverse}
Let $\rho\ge0$ and
\begin{equation}\label{eq:reference-chi}
 \chi:=(1-\tb+d)\bigl(\tfrac32L(\ell+d)+2\rho+4Ld+2j\bigr)+\bigl(\tfrac1{\ta}+\rho\bigr)(\ell+4d)+\frac{4d}{\ta} .
\end{equation}
Suppose that $\ta+M$ is invertible, put $q:=\bigl(1+\norm{M(\ta+M)^{-1}}_\infty\bigr)/\ta$, and suppose that $q(\chi+\rho)<1$. Then for all $s,a$ and $g$ with
\begin{equation}\label{eq:reference-near}
 \abs{s-\tb}\le d,\qquad\abs{a-\ta}\le\rho,\qquad g\in B[s,1],\ \norm{g-\tih}\le\rho,
\end{equation}
the operator $f\mapsto af+S_gf$ on $B[s,1]$ has a bounded inverse of norm at most $\Rn:=q/(1-q(\chi+\rho))$. The same holds for $f\mapsto af+S_g^Tf$, with $M'$ in place of $M$ and a bound $\Rt$.
\status{paper}
\end{lem}
\begin{proof}
We treat the first operator; the second one has the kernel $g(t-y)+g(t+y)$ instead of $g(y-t)+g(y+t)$, and the proof is the same. Divide $[s,1]$ into $n$ equal cells $I_1,\dots,I_n$ of
length $\ell_s=(1-s)/n$ with centres $t_i$. Use disjoint cells closed on the left and open on the right, including $1$ in the last cell. Then $\abs{\ell_s-\ell}\le d/n$. Let $m_{ij}$ be the entries of $M$, and let $\overline f_j$ be the mean value of $f$ over $I_j$. Define the
operator $K_n$ on $B[s,1]$ by $K_nf(t)=\sum_jm_{ij}\overline f_j$ for $t\in I_i$.

\emph{The operator $\ta+K_n$.} Suppose $\ta f+K_nf=g_0$. Taking means over the cells gives $(\ta+M)\overline f=\overline{g_0}$. Hence $f(t)=\bigl(g_0(t)-[M(\ta+M)^{-1}\overline{g_0}]_i\bigr)/\ta$ for $t\in I_i$, and this
formula defines a solution for every $g_0$. So $\norm{(\ta+K_n)^{-1}}\le q$.

\emph{The difference $S_g-K_n$.} Fix $t\in I_i$. For $y\in I_j$ the operator $K_n$ has the kernel $(\ell/\ell_s)[\tih(y_j-y_i)+\tih(y_j+y_i)]$. We compare it with $g(y-t)+g(y+t)$ in four steps and bound the integral over $y$ of each error.

(1) Replacing $g$ by $\tih$ costs at most $2\rho(1-s)$.

(2) We have $t_j-t_i-(y_j-y_i)=(j-i)(\ell_s-\ell)$ and $t_j+t_i-(y_j+y_i)=(s-\tb)\bigl(2-\frac{i+j-1}n\bigr)$. So the arguments $y\mp t$ and $y_j\mp y_i$ differ by at most $\abs{y-t_j}+\abs{t-t_i}+2d$. For
two arguments $\le1$, $\tih$ changes by at most $L$ times the distance plus the jumps, which are at most $j$. The mean of $\abs{y-t_j}$ over $I_j$ is $\ell_s/4$, and $\abs{t-t_i}\le\ell_s/2$. For the two
terms together this costs at most $(1-s)\bigl(2L(\frac34\ell_s+2d)+2j\bigr)\le(1-\tb+d)\bigl(\frac32L(\ell+d)+4Ld+2j\bigr)$.

(3) The function $\tih$ jumps from $1/\ta$ to $0$ at $1$. This matters only in the term with $y+t$, and only for those $y$ for which exactly one of $y+t$ and $y_j+y_i$ exceeds $1$. For all these $y$ we have $\abs{y+t-1}\le\ell_s+2d$ and $\abs{y_j+y_i-1}\le\ell_s+2d$.
More precisely, the two cutoff sets are initial intervals of $[s,1]$, one possibly empty. Their difference in length is at most $\ell+4d$, and the argument that is $\le1$ is so close to $1$ that $\tih=1/\ta$ there. The cost is at most $(\frac1{\ta}+\rho)(\ell+4d)$.

(4) The factor $\ell/\ell_s$ costs at most $n\abs{\ell_s-\ell}\,2H\le4d/\ta$, because $H\le2/\ta$.

The sum of the four errors is at most $\chi$. Consequently $af+S_gf=(\ta+K_n)f+Ef$ with $\norm E\le\rho+\chi$, and the Neumann series gives the claim.
\end{proof}

\begin{certificate}{reference}{Inverse operators}\label{cert:reference-norms}
\certfield{Statement} With $\rho=80d$ and $n=400$ the hypotheses of Lemma~\ref{lem:reference-inverse} hold for $d=10^{-6}$ and for $d=10^{-4}$, and
\[
 \Rn\le6.51373,\ \Rt\le4.44929\quad(d=10^{-6}),\qquad\Rn\le7.72599,\ \Rt\le4.98339\quad(d=10^{-4}).
\]
\certfield{Arithmetic} Section~\ref{app:reference-exact} checks both matrices with integer products. In the ball calculation we use midpoints, adding the row-sum bound for the discarded radii and the radius of $\ta$ in the perturbation estimate. For these midpoints we choose a trial inverse $X$ with entries in $2^{-80}\mathbb{Z}$. Its defect
$E:=1-X(\ta+M)$ is enclosed in ball arithmetic (96 bits), $\norm E_\infty<0.01$ is checked, and $\norm{M(\ta+M)^{-1}}_\infty\le\norm{MX}_\infty+\norm M_\infty\norm X_\infty\norm E_\infty/(1-\norm E_\infty)$ is used.
\certfield{Success} The defects are below $10^{-13}$, $\norm{M(\ta+M)^{-1}}_\infty\le2.7690$, $\norm{M'(\ta+M')^{-1}}_\infty\le1.6385$, and the printed bounds are those of the statement.
\certfield{Used in} Theorem~\ref{thm:reference-criterion}, Lemma~\ref{lem:auxiliary-Y}. An independent program with $n=600$ and its own code gives $\norm{(\aref+S_h^T)^{-1}}\le4.3703$ for the reference itself.
\end{certificate}

\subsection{Solutions with a prescribed free boundary}\label{app:reference-newton}

In this and the next two sections $d$, $\rho$, $\Rn$, $\Rt$ are as in Lemma~\ref{lem:reference-inverse}. We also use numbers $c_+,\sigma_-,\sigma_+$ with
\begin{equation}\label{eq:reference-slopes}
 0\le\tih'\le c_+\ \text{ on }[\tb,\tb+d],\qquad 0<\sigma_-\le-(\tih\ac\tih)'\le\sigma_+\ \text{ on }[\tb-d,\tb+2d],
\end{equation}
where derivative bounds are understood almost everywhere, and we suppose that $\tb$ is the only break point of $\tih$ and $\tp$ in $[\tb-d,\tb+2d]$. Put
\begin{equation}\label{eq:reference-newtondata}
\begin{gathered}
 \varrho_{\rm res}:=\varepsilon_1+(1+\ta)\varepsilon_2+\max\bigl(d\sigma_+,\,H(\tfrac12c_+d^2+\varepsilon_2d)\bigr),\qquad\varrho_{\rm bd}:=\varepsilon_2+c_+d,\\
 g_p:=dP(H+2T)+d^2Pc_+,\qquad P_e:=\Rn(\varepsilon_4+\varepsilon_2+g_p),\\
 p_0:=\tp(\tb)-dL_p-P_e,\qquad\widehat P:=P+P_e .
\end{gathered}
\end{equation}

\begin{lem}[Newton's method with a free boundary]\label{lem:reference-newton}
Let $p_0>0$, and let $r_a,r_h>0$ satisfy, with $Q:=r_ar_h+(1-2\tb+2d)r_h^2$,
\begin{equation}\label{eq:reference-newtoncond}
\begin{aligned}
 \varrho_{\rm bd}+\Rn(\varrho_{\rm res}+Q)&\le p_0r_a, & \Rn(\varrho_{\rm res}+Q)+\widehat Pr_a&\le r_h,\\
 2\Rn Q&<p_0r_a, & 2\Rn Q\,(1+\widehat P/p_0)&<r_h .
\end{aligned}
\end{equation}
Put $R_h:=r_h+\varrho_{\rm bd}$ and suppose $r_a\le\rho$, $R_h\le\rho$. Then for every $s$ with $\abs{s-\tb}\le d$ there is a solution $(a_s,h_s)$ of \eqref{eq:reference-E1} with free boundary $s$ and
\begin{equation}\label{eq:reference-radii}
 \abs{a_s-\ta}\le r_a,\qquad\norm{h_s-\tih}\le R_h .
\end{equation}
There is at most one solution $(a,f)$ of \eqref{eq:reference-E1} with this $s$, $\abs{a-\ta}\le\varrho$ and $\sup_{[s,1]}\abs{f-\tih}\le\varrho$ whenever $\varrho>0$, $p_0+\widehat P\ge1$ and
\begin{equation}\label{eq:reference-uniq}
 4\,\Rn\,(1-\tb+d)\,\varrho\,\Bigl(1+\frac{\widehat P}{p_0}\Bigr)<1 .
\end{equation}
For $s=\tb$ the bounds hold with $(r_a,R_h)$ replaced by any positive pair $(r_a^0,r_h^0)\le(r_a,r_h)$ (componentwise) that satisfies \eqref{eq:reference-newtoncond} with $\varrho_{\rm res},\varrho_{\rm bd},P_e,d$ replaced by $\varepsilon_1,\varepsilon_2,\Rn\varepsilon_4,0$.
\status{paper}
\end{lem}
\begin{proof}
Fix $s$ and let $g:=\tih\one_{[s,1]}$, $r:=\ta g+g\ac g-1$ on $[s,1]$, $A:=\ta+S_g$ on $B[s,1]$ and $\widehat p:=-A^{-1}g$. By \eqref{eq:reference-slopes}, $\norm{g-\tih}\le\varrho_{\rm bd}$, so $\norm{A^{-1}}\le\Rn$. Since $q\ge1/\ta$ and $q(\chi+\rho)<1$, we also have $\ta-\rho>0$.

\emph{Step 1: the residual.} We claim $\abs r\le\varrho_{\rm res}$ on $[s,1]$. Let first $s\le\tb$. Then $g=\tih$, and $\abs r\le\varepsilon_1$ on $[\tb,1]$. On $[s,\tb)$ we have $r=\tih\ac\tih-1$, whose value at $\tb$ is $r_1(\tb)-\ta\tih(\tb)$,
and which changes by at most $d\sigma_+$. Let now $s>\tb$ and $\varpi_s:=\tih\one_{[\tb,s)}$. Then $0\le\int\abs{\varpi_s}\le\frac12c_+d^2+\varepsilon_2d$. For $t\ge s$ and $x\ge\tb$ one has $x+t>s$, so $\tih\ac\varpi_s=\varpi_s\ac\varpi_s=0$ at $t$, and $g\ac g=\tih\ac\tih-\varpi_s\ac\tih$. So
$\abs{r-r_1}\le H\int\abs{\varpi_s}$.

\emph{Step 2: the direction $\widehat p$.} Let $\tp_s$ be the function on $[s,1]$ that equals $\tp$ on $[s,1]\cap[\tb,1]$ and the constant $\tp(\tb)$ on $[s,\tb)$. We claim $\abs{A\tp_s+g}\le\varepsilon_4+\varepsilon_2+g_p$ on $[s,1]$. If $s>\tb$, the argument of Step~1 shows
that $A\tp_s+g-r_4=-\varpi_s\ac\tp-(\tp\one_{[\tb,s)})\ac\tih$ at $t\ge s$, which is at most $P(\frac12c_+d^2+\varepsilon_2d)+dPH\le g_p$ in absolute value (note that $\varepsilon_2\le2T$). If $s\le\tb$, then for $t\ge\tb$ the difference from $r_4(t)$ is $(\tp(\tb)\one_{[s,\tb)})\ac\tih$, at most $dPH$;
for $t\in[s,\tb)$ first remove $\tp_s-\tp$ from $S_{\tih}\tp_s$ at cost at most $dPH$. Then compare $S_{\tih}\tp(t)$ with $S_{\tih}\tp(\tb)$ by Lemma~\ref{lem:reference-correlation}(b). The two errors and the missing value of $\tih(\tb)$ cost at most $dPH+2dPT+\varepsilon_2$. This proves the claim. Consequently $\abs{\widehat p-\tp_s}\le P_e$, $\norm{\widehat p}\le\widehat P$ and $\widehat p(s)\ge p_0$.

\emph{Step 3: the contraction.} Write $a=\ta+\xi$ and $f=g+\Delta$ with $\Delta\in B[s,1]$. Then $af+f\ac f-1=r+A\Delta+\xi g+\xi\Delta+\Delta\ac\Delta$. So \eqref{eq:reference-E1} is equivalent to
\begin{equation}\label{eq:reference-fixedpoint}
 \Delta=\xi\,\widehat p-A^{-1}N,\qquad \xi\,\widehat p(s)=-g(s)+(A^{-1}N)(s),\qquad N:=r+\xi\Delta+\Delta\ac\Delta .
\end{equation}
The right sides define a map $(\xi,\Delta)\mapsto(\xi',\Delta')$ on $\{\abs\xi\le r_a,\norm\Delta\le r_h\}$: first $\xi'$ from the second equation, then $\Delta'=\xi'\widehat p-A^{-1}N$. By Lemma~\ref{lem:reference-correlation}(a), $\abs{\xi\Delta+\Delta\ac\Delta}\le Q$. The first line of \eqref{eq:reference-newtoncond} says that the map sends this set into
itself. For two points whose distance is $\vartheta$ in the norm $\max(\abs\xi/r_a,\norm\Delta/r_h)$, the values of $N$ differ by at most $2Q\vartheta$, so the images differ by at most $2\Rn Q\vartheta/p_0$ and $2\Rn Q(1+\widehat P/p_0)\vartheta$. By the second line the map is a contraction. Its fixed point is a
solution $(a_s,h_s)$. Since $h_s$ is bounded, $h_s\ac h_s$ is continuous, and therefore $h_s=(1-h_s\ac h_s)/a_s$ is continuous on $[s,1]$. Finally $\norm{h_s-\tih}\le r_h+\norm{g-\tih}\le R_h$. For $s=\tb$ we have $\abs r\le\varepsilon_1$, $\abs{g(s)}\le\varepsilon_2$ and $A\tp+g=r_4$. The smaller rectangle is invariant for the very same map. Its fixed point belongs to the larger rectangle, hence is the one just constructed.

\emph{Step 4: uniqueness.} Let $(a_i,f_i)$, $i=1,2$, be two solutions as in the statement, and $\xi=a_2-a_1$, $\Delta=f_2-f_1$, $\bar a=\frac12(a_1+a_2)$, $\bar f=\frac12(f_1+f_2)$. Subtracting the equations gives exactly $\bar a\Delta+S_{\bar f}\Delta+\xi\bar f=0$ on $[s,1]$. Hence $A\Delta+\xi g=N_1$ with
$N_1:=(\ta-\bar a)\Delta+S_{g-\bar f}\Delta+\xi(g-\bar f)$, and $\norm{N_1}\le\varrho\bigl((3-4s)\norm\Delta+\abs\xi\bigr)$ by Lemma~\ref{lem:reference-correlation}(a). Now $\Delta=\xi\widehat p+A^{-1}N_1$ and $\Delta(s)=0$. So $\abs\xi\le\Rn\norm{N_1}/p_0$ and
$\norm\Delta\le\Rn\norm{N_1}(1+\widehat P/p_0)$. Because $p_0+\widehat P\ge1$, we have $1/p_0\le1+\widehat P/p_0$, and therefore $\norm{N_1}\le4\Rn(1-s)\varrho(1+\widehat P/p_0)\norm{N_1}$. By \eqref{eq:reference-uniq}, $N_1=0$, so $\xi=0$ and $\Delta=0$.
\end{proof}

\begin{lem}[Slope at the free boundary]\label{lem:reference-slope}
In the situation of Lemma~\ref{lem:reference-newton} let $a_-:=\ta-r_a$ and suppose that the denominator below is positive. Put
\begin{equation}\label{eq:reference-slopeconst}
\begin{gathered}
 E_T:=\frac{R_h+j+\frac{2R_hT+r_aL+\varepsilon_1'}{a_-}+d\bigl(L+\frac{(H+R_h)T}{a_-}\bigr)}{1-\frac{R_h}{a_-}-\frac{d(H+R_h)}{a_-}},\qquad E_\phi:=R_h(2T+E_T),\\
 c_1:=\frac{\sigma_--E_\phi}{\ta+r_a},\qquad c_2:=\frac{\sigma_++E_\phi}{a_-} .
\end{gathered}
\end{equation}
Then $\TV(h_s-\tih)\le E_T$. If $c_1>0$, then $c_1\le h_s'\le c_2$ almost everywhere on $[s,\tb+2d]$, and $h_s\ac h_s>1$ on $[\tb-d,s)$.
\status{paper}
\end{lem}
\begin{proof}
\emph{$h_s$ is Lipschitz on $[s,1]$.} The function $h_s\ac h_s$ vanishes on $[1-s,1]$, so $h_s$ is constant there. Suppose that $h_s$ is Lipschitz on $[t_0+s,1]$ with constant $L_0$, for some $t_0\ge s$. Let $t_0\le t<t'\le1$ and consider
\[
 (h_s\ac h_s)(t)-(h_s\ac h_s)(t')=\int_s^1h_s(x)\,\bigl[h_s(x+t)-h_s(x+t')\bigr]\dd x .
\]
All arguments $x+t$, $x+t'$ are at least $t_0+s$. If $x\le1-t'$, both are at most $1$, and the bracket is at most $L_0(t'-t)$ in absolute value. The points $x$ with $1-t'<x\le1-t$ form an interval of length at most $t'-t$; there $x+t'>1$, so the bracket is $h_s(x+t)$, at most $\norm{h_s}$ in absolute value.
For $x>1-t$ the bracket is $0$. So the difference is at most $\norm{h_s}(L_0+\norm{h_s})(t'-t)$. Hence $h_s\ac h_s$ is Lipschitz on $[t_0,1]$, and so is $h_s=(1-h_s\ac h_s)/a_s$. We start with $t_0=\max(s,1-2s)$ and replace $t_0$ by $\max(s,t_0-s)$ in each step; after finitely many steps
$t_0=s$. Hence $E:=h_s-\tih$ has finite total variation.

\emph{A linear inequality for $\TV(E)$.} On $(\max(s,\tb),1)$, almost everywhere,
\[
 a_sE'=-(E\ac\tih+\tih\ac E+E\ac E)'-r_1'-(a_s-\ta)\tih',
\]
so $\abs{E'}\le(R_h(2T+\TV(E))+\varepsilon_1'+r_aL)/a_-$ by Lemma~\ref{lem:reference-correlation}(b). The jump of $E$ at $1$ is at most $R_h$, the other jumps come from $\tih$ and sum to at most $j$. On the interval between $s$ and $\tb$, of length at most $d$, $E$ is $h_s$ or $-\tih$; there $\abs{\tih'}\le L$ and
$\abs{h_s'}\le(H+R_h)(T+\TV(E))/a_-$, again by Lemma~\ref{lem:reference-correlation}(b). Adding up and solving for $\TV(E)$ gives $\TV(E)\le E_T$.

\emph{Slope.} Suppose $c_1>0$. Almost everywhere on $[\tb-d,\tb+2d]$ we have $\abs{(h_s\ac h_s-\tih\ac\tih)'}\le E_\phi$, hence $-(h_s\ac h_s)'\in[\sigma_--E_\phi,\sigma_++E_\phi]$, and $a_sh_s'=-(h_s\ac h_s)'$ on $[s,\tb+2d]$. Both functions are Lipschitz on the respective intervals, so integration gives the strict decrease up to $s$, where $(h_s\ac h_s)(s)=1$ by $h_s(s)=0$.
\end{proof}

\subsection{The dual function for a prescribed free boundary}\label{app:reference-dualest}

Let $w_s\in B[s,1]$ be the solution of $a_sw_s+S_{h_s}^Tw_s=1$ on $[s,1]$, which exists and is unique by Lemma~\ref{lem:reference-inverse}. For $x\ge0$ put $U_s(x):=\int_s^1w_s(t)h_s(t+x)\dd t$, and $\widetilde U(x):=\int\tw(t)\tih(t+x)\dd t$.

\begin{lem}\label{lem:reference-dual}
Let
\begin{equation}\label{eq:reference-dualconst}
\begin{aligned}
 r_w&:=\Rt\bigl(\varepsilon_3+r_aW_\infty+2R_h(W_1+dW_\infty)+dW_\infty(2H+T)\bigr),\\
 r_U&:=r_w(H_1+R_h)+(W_1+dW_\infty)R_h+dW_\infty H .
\end{aligned}
\end{equation}
Then $\abs{w_s-\tw}\le r_w$ on $[s,1]\cap[\tb,1]$, $\abs{w_s}\le W_\infty+r_w$, and $\abs{U_s(x)-\widetilde U(x)}\le r_U$ for $x\ge0$. If $r_w<\inf_{[\tb,1]}\tw$ and $r_U<1-\max_{[\tb-d,\tb+d]}\widetilde U$, then $w_s>0$ on $[s,1]$ and $U_s<1$ on $[\tb-d,\tb+d]$. For $s=\tb$ one may take
$r_w^0:=\Rt(\varepsilon_3+r_a^0W_\infty+2r_h^0W_1)$ instead of $r_w$.
\status{paper}
\end{lem}
\begin{proof}
Let $\tw_s$ be $\tw$ on $[s,1]\cap[\tb,1]$ and the constant $\tw(\tb)$ on $[s,\tb)$. Then $\int\tw_s\le W_1+dW_\infty$, and
\[
 a_s\tw_s+S_{h_s}^T\tw_s-1=(a_s-\ta)\tw_s+S_{h_s-\tih}^T\tw_s+\bigl[\ta\tw_s+S_{\tih}^T\tw_s-1\bigr].
\]
The first two terms are at most $r_aW_\infty+2R_h(W_1+dW_\infty)$. For $x\ge\tb$ the bracket differs from $r_3(x)$ by an integral over an interval of length at most $d$, at most $2dW_\infty H$. For $x\in[s,\tb)$ we compare with $x=\tb$: $\tw_s$ is constant, the term with $\tih(x-t)$ vanishes for $t\ge\tb$, and the term with $\tih(x+t)$ changes by at most
$dW_\infty T$. So the residual is at most $r_w/\Rt$, and the first claim follows by applying the inverse to $w_s-\tw_s$. For the second, $U_s-\widetilde U=\int(w_s-\tw_s)h_s(\cdot+x)+\int\tw_s(h_s-\tih)(\cdot+x)+\int(\tw_s-\tw)\tih(\cdot+x)$, and the three terms are bounded by the three terms of $r_U$. The rest is clear.
\end{proof}

\subsection{An exact identity for the mass, and strict convexity}\label{app:reference-identity}

Write $m(s):=a_s+\int h_s$ and $\defect(s):=1-U_s(0)=1-\int w_sh_s$.

\newpage
\begin{lem}[Mass identity]\label{lem:reference-massidentity}
Let $\abs{s_i-\tb}\le d$, write $a_i,h_i,w_i,U_i$ for the objects with $s=s_i$, and put $\xi=a_2-a_1$, $\Delta=h_2-h_1$. Then
\begin{align}
 m(s_2)-m(s_1)={}&\defect(s_1)\,\xi+\int_0^{s_1}(1-U_1)h_2+\int_{s_1}^1w_1\,(a_2h_2+h_2\ac h_2-1)\notag\\
 &{}-\xi\int_{s_1}^1w_1\Delta-\int_{s_1}^1w_1\,(\Delta\ac\Delta).\label{eq:reference-massidentity}
\end{align}
If $c_1>0$, $r_w<\inf_{[\tb,1]}\tw$ and $r_U<1-\max_{[\tb-d,\tb+d]}\widetilde U$, the second and third terms are nonnegative.
\status{paper}
\end{lem}
\begin{proof}
On $[s_1,1]$ we have $a_1h_1+h_1\ac h_1=1$, hence $a_2h_2+h_2\ac h_2-1=a_1\Delta+S_{h_1}\Delta+\xi h_1+\xi\Delta+\Delta\ac\Delta$. Multiply by $w_1$ and integrate over $[s_1,1]$. By Fubini,
$\int_{s_1}^1w_1(a_1\Delta+S_{h_1}\Delta)=\int\Delta(x)\,\bigl(a_1w_1+S_{h_1}^Tw_1\bigr)(x)\dd x$ with $w_1=0$ outside $[s_1,1]$. The bracket equals $1$ on $[s_1,1]$, and for $0\le x<s_1$ it equals $\int w_1(t)h_1(x+t)\dd t=U_1(x)$; there $\Delta=h_2$. As $\int w_1h_1=U_1(0)$,
\[
 \int_{s_1}^1w_1(a_2h_2+h_2\ac h_2-1)=\int_{s_1}^1\Delta+\int_0^{s_1}U_1h_2+\xi\,U_1(0)+\xi\int_{s_1}^1w_1\Delta+\int_{s_1}^1w_1(\Delta\ac\Delta).
\]
Subtract this from $m(s_2)-m(s_1)=\xi+\int_{s_1}^1\Delta+\int_0^{s_1}h_2$. This is \eqref{eq:reference-massidentity}.

Signs: $h_2$ vanishes on $[0,s_2)$. If $s_2<s_1$, then $h_2\ge0$ on $[s_2,s_1]$ by the slope bound, and $U_1<1$ there. In the third term the bracket is $0$ on $[s_2,1]$; if $s_1<s_2$, it is $h_2\ac h_2-1>0$ on $[s_1,s_2)$, and $w_1>0$.
\end{proof}

\begin{lem}[Strict convexity]\label{lem:reference-convex}
Assume the hypotheses of Lemmas~\ref{lem:reference-newton}--\ref{lem:reference-massidentity}, including the sign conditions in the latter. Put $P_1':=P_1+dP$ and
\begin{equation}\label{eq:reference-convexconst}
\begin{aligned}
 &C_g:=c_2(H+2R_h),\qquad P_c:=\Rn\bigl(\varepsilon_4+\varepsilon_2+g_p+R_h(1+2P_1')+r_aP\bigr),\\
 &\Gamma:=\frac{P+P_c}{c_1-2\Rn C_gd},\qquad z:=P_c+2\Rn C_g\Gamma d,\qquad Z:=z(1-\tb+d)+2d(c_2\Gamma+P),\\
 &\cvx:=\tilde\nu-r_w\bigl(P_1'+\tfrac12P_1'^2\bigr)-4dW'P(1+P_1')-W'\bigl(Z(1+P_1')+\tfrac12Z^2\bigr)\quad\text{with }W':=W_\infty+r_w,
\end{aligned}
\end{equation}
and suppose $c_1>2\Rn C_gd$ and $\tp(\tb)-dL_p-P_c>0$. Then for all $s_1,s_2\in[\tb-d,\tb+d]$, with $\xi=a_2-a_1$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\abs{s_1-s_2}\le\Gamma\abs\xi$, and $s_1<s_2$ implies $a_1>a_2$;
\item $m(s_2)\ge m(s_1)+\defect(s_1)\,\xi+\cvx\,\xi^2$;
\item $\bigl(\defect(s_2)-\defect(s_1)\bigr)\xi\ge2\cvx\,\xi^2$;
\item $s\mapsto a_s$ and $s\mapsto\defect(s)$ are continuous.
\end{enumerate}
\status{paper}
\end{lem}
\begin{proof}
Let $\beta=\max(s_1,s_2)$, $s_-=\min(s_1,s_2)$, $\omega=\beta-s_-$, $\bar a=\frac12(a_1+a_2)$, $\bar h=\frac12(h_1+h_2)$. The quadratic equation is exactly linear in the means:
\begin{equation}\label{eq:reference-means}
 \bar a\Delta+S_{\bar h}\Delta=-\xi\bar h\qquad\text{on }[\beta,1].
\end{equation}
\emph{Step 1: reduction to $[\beta,1]$.} On the gap $[s_-,\beta)$ one of $h_1,h_2$ vanishes and the other one lies between $0$ and $c_2\omega$. For $t\ge\beta$ and $x\ge s_-$ the argument $x+t$ is larger than $\beta$. So the gap enters $S_{\bar h}\Delta(t)=\int[\bar h(x)\Delta(x+t)+\Delta(x)\bar h(x+t)]\dd x$ only through the
first factors, and contributes at most $\omega\cdot\frac12c_2\omega\cdot2R_h+\omega\cdot c_2\omega\cdot(H+R_h)=C_g\omega^2$. Let $\bar A:=\bar a+S_{\bar h\one_{[\beta,1]}}$ on $B[\beta,1]$. Then $\bar A\Delta=-\xi\bar h+e_1$ on $[\beta,1]$ with $\abs{e_1}\le C_g\omega^2$, and $\norm{\bar A^{-1}}\le\Rn$ because $\abs{\bar a-\ta}\le\rho$ and
$\norm{\bar h\one_{[\beta,1]}-\tih}\le\rho$.

\emph{Step 2: comparison with $\tp$.} Let $\tp_\beta$ be the function of Step~2 in the proof of Lemma~\ref{lem:reference-newton} for $s=\beta$. By that step and $\norm{\tp_\beta}_1\le P_1'$, $\abs{\bar A\tp_\beta+\bar h}\le\varepsilon_4+\varepsilon_2+g_p+r_aP+2R_hP_1'+R_h$ on $[\beta,1]$. So
\begin{equation}\label{eq:reference-Deltap}
 \abs{\Delta-\xi\tp_\beta}\le\abs\xi\,P_c+\Rn C_g\omega^2\qquad\text{on }[\beta,1].
\end{equation}
\emph{Step 3: proof of (i).} Let $s_1<s_2$; then $\beta=s_2$, $\Delta(\beta)=-h_1(\beta)\le-c_1\omega$ and $\omega\le2d$. By \eqref{eq:reference-Deltap} at $\beta$,
$c_1\omega\le\abs{\Delta(\beta)}\le\abs\xi(P+P_c)+2\Rn C_gd\,\omega$, which is the first part. Also $\xi\bigl(\tp_\beta(\beta)+\vartheta P_c\bigr)\le-(c_1-2\Rn C_gd)\omega<0$ for some $\vartheta\in[-1,1]$, and the factor of $\xi$ is at least $\tp(\tb)-dL_p-P_c>0$; hence $\xi<0$.

\emph{Step 4: an $L^1$ bound.} By (i), $\Rn C_g\omega^2\le2\Rn C_g\Gamma d\,\abs\xi$, so $\abs{\Delta-\xi\tp_\beta}\le z\abs\xi$ on $[\beta,1]$. Put $e:=\Delta/\xi-\tp$ for $\xi\ne0$. Extend all functions by zero and write
\[
 e=\one_{[\beta,1]}(\Delta/\xi-\tp_\beta)
    +\one_{[s_-,\beta)}\Delta/\xi+(\one_{[\beta,1]}\tp_\beta-\tp).
\]
The first term has integral norm at most $(1-\tb+d)z$. The other two have sup norms at most $c_2\Gamma$ and $P$ respectively. Both vanish off the interval from $\min(s_-,\tb)$ to $\max(\beta,\tb)$ of length at most $2d$. Hence $\int\abs e\le Z$ even when $\beta<\tb$.

\emph{Step 5: proof of (ii).} If $\xi=0$, then $s_1=s_2$ by (i). Otherwise the last two terms of \eqref{eq:reference-massidentity} are $-\xi^2\int w_1\bigl[(\tp+e)+(\tp+e)\ac(\tp+e)\bigr]$. On $[s_1,1]\cap[\tb,1]$ we have $\abs{w_1-\tw}\le r_w$; on the interval between $s_1$ and $\tb$ both functions are at most
$W'$, and $\abs{\tp+\tp\ac\tp}\le P(1+P_1)$. With Lemma~\ref{lem:reference-correlation}(c) this gives
\[
 \Bigl|\int w_1(\tp+\tp\ac\tp)-\int\tw(\tp+\tp\ac\tp)\Bigr|\le r_w(P_1+\tfrac12P_1^2)+4dW'P(1+P_1).
\]
The terms with $e$ are at most $W'(Z+P_1Z+\frac12Z^2)$. So the sum of the last two terms is at least $\cvx\xi^2$, and (ii) follows from Lemma~\ref{lem:reference-massidentity}.

\emph{Step 6: (iii) and (iv).} Exchange the roles of $s_1$ and $s_2$ in (ii) and add. This gives (iii). For (iv) use \eqref{eq:reference-Deltap} at $\beta$ once more: $\abs\xi\,(\tp(\tb)-dL_p-P_c)\le\abs{\Delta(\beta)}+\Rn C_g\omega^2\le c_2\omega+\Rn C_g\omega^2$. So $a_s$ is
Lipschitz in $s$, and by \eqref{eq:reference-Deltap} and the bound on the gap, $\norm{h_2-h_1}=O(\omega)$. Repeat the proof of Lemma~\ref{lem:reference-dual} with $(\ta,\tih,\tw)$ replaced by the exact solution $(a_1,h_1,w_1)$, whose residual is $0$: this gives $\abs{w_2-w_1}\le\Rt(\abs\xi+2\norm\Delta+3\omega\norm{h_1}+\omega\TV(h_1))\norm{w_1}$ on $[\beta,1]$. Hence
$\defect(s)=1-\int w_sh_s$ is continuous.
\end{proof}

\subsection{The a posteriori criterion}\label{app:reference-criterion}

\begin{thm}[A posteriori criterion]\label{thm:reference-criterion}
Let $\ta>0$, $0<\tb<\frac12$, and let $\tih,\tw,\tp$ be piecewise polynomials on $[\tb,1]$ with $\tih=1/\ta$ and $\tp=-1/\ta^2$ on $[1-\tb,1]$. Let the constants of Table~\ref{tab:reference-data} be upper bounds for the quantities named there. Take the standing assumptions of Section~\ref{app:reference-inverse} and suppose the following conditions hold.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $q(\chi+\rho)<1$ in Lemma~\ref{lem:reference-inverse}, for $M$ and for $M'$; $\Rn$ and $\Rt$ are the resulting bounds.
\item \eqref{eq:reference-slopes} and the assumption on break points stated after it hold, $p_0>0$, and $r_a,r_h$ satisfy \eqref{eq:reference-newtoncond}, $r_a\le\rho$ and $R_h\le\rho$.
\item The denominator in \eqref{eq:reference-slopeconst} is positive, and $c_1>2\Rn C_gd$.
\item $r_w<\inf_{[\tb,1]}\tw$ and $r_U<1-\max_{[\tb-d,\tb+d]}\widetilde U$.
\item $\tp(\tb)-dL_p-P_c>0$ and $\cvx>0$.
\item With $r_a^0,r_h^0,r_w^0$ from Lemmas~\ref{lem:reference-newton} and~\ref{lem:reference-dual} and
\begin{equation}\label{eq:reference-G0}
 \defect_0:=\varepsilon_5+r_w^0(H_1+r_h^0)+W_1r_h^0\qquad\text{one has}\qquad\frac{\defect_0}{2\cvx}<\frac d\Gamma .
\end{equation}
\end{enumerate}
For each $s\in[\tb-d,\tb+d]$ take the fixed point $(a_s,h_s)$ of Lemma~\ref{lem:reference-newton}. It solves \eqref{eq:reference-E1} with \eqref{eq:reference-radii}. In this family exactly one $s_*\in[\tb-d,\tb+d]$ satisfies $\int w_{s_*}h_{s_*}=1$. Let $(a_*,h_*,w_*)$ be the solution for $s=s_*$ and $m_*=a_*+\int h_*$. Then, with $\Delta_a:=\defect_0/(2\cvx)$,
\begin{equation}\label{eq:reference-errors}
\begin{aligned}
 \abs{a_*-\ta}&\le E_a:=r_a^0+\Delta_a,\qquad\qquad \abs{s_*-\tb}\le E_b:=\Gamma\Delta_a,\\
 \norm{h_*-\tih}&\le E_h:=r_h^0+\max\bigl((P+P_c)\Delta_a+\Rn C_gE_b^2,\ c_2E_b\bigr),\\
 \abs{w_*-\tw}&\le E_w:=\Rt\bigl(\varepsilon_3+E_aW_\infty+2E_h(W_1+E_bW_\infty)+E_bW_\infty(2H+T)\bigr),\\
 \Bigl|m_*-\ta-\int\tih\Bigr|&\le E_m:=r_a^0+(1-\tb)r_h^0+\frac{\defect_0^2}{4\cvx}
\end{aligned}
\end{equation}
(the third line on $[s_*,1]\cap[\tb,1]$), and $m(s)\ge m_*+\cvx(a_s-a_*)^2$ for all $s\in[\tb-d,\tb+d]$.
\status{paper}
\end{thm}
\begin{proof}
The conditions are the hypotheses of the lemmas above. By Lemma~\ref{lem:reference-convex}(i),(iv) the map $s\mapsto a_s$ is continuous and strictly decreasing, and $\abs{a_{\tb\pm d}-a_{\tb}}\ge d/\Gamma$. Since $U_{\tb}(0)=\int w_{\tb}h_{\tb}$,
\[
 \abs{\defect(\tb)}\le\abs{r_5}+\int\abs{w_{\tb}-\tw}\,\abs{h_{\tb}}+\int\tw\,\abs{h_{\tb}-\tih}\le\defect_0 .
\]
By Lemma~\ref{lem:reference-convex}(iii), $\defect(\tb-d)\ge-\defect_0+2\cvx d/\Gamma>0$ and $\defect(\tb+d)\le\defect_0-2\cvx d/\Gamma<0$. So $\defect$ has a zero $s_*$ by continuity, and only one, because $\defect(s_1)=\defect(s_2)$ implies $\xi=0$ and $s_1=s_2$. Applied to $s_*$ and $\tb$, (iii) gives $\abs{a_*-a_{\tb}}\le\Delta_a$ and then (i) gives the bound for $s_*$.
The bound for $h_*$ follows from \eqref{eq:reference-Deltap} on $[\max(s_*,\tb),1]$ and from the slope bound on the gap. The bound for $w_*$ is the proof of Lemma~\ref{lem:reference-dual} with the radii $E_a,E_h,E_b$ in place of $r_a,R_h,d$. Lemma~\ref{lem:reference-convex}(ii) with $s_1=s_*$ is the last claim; with $s=\tb$ it gives $m_*\le m(\tb)$.
With $s_1=\tb$, $s_2=s_*$ it gives $m_*\ge m(\tb)-\defect_0\abs\xi+\cvx\xi^2\ge m(\tb)-\defect_0^2/(4\cvx)$. Finally $\abs{m(\tb)-\ta-\int\tih}\le r_a^0+(1-\tb)r_h^0$.
\end{proof}

\begin{rem}[What is needed for more digits]\label{rem:reference-digits}
Up to terms of second order, $r_a^0=(\varepsilon_2+\Rn\varepsilon_1)/p_0$ and $r_h^0=\Rn\varepsilon_1+Pr_a^0$. With the constants for $d=10^{-6}$ below, the bound for the mass is
\begin{equation}\label{eq:reference-digits}
 E_m\approx12.2\,\varepsilon_1+1.03\,\varepsilon_2+0.11\,\defect_0^2 .
\end{equation}
So the error of $m_*$ is linear in the residual of the quadratic equation \eqref{eq:reference-E1} and only quadratic in the residual of the linear equation \eqref{eq:reference-E2}; the residual $\varepsilon_4$ of $\tp$ enters only through the constants.
For a fixed certificate, the estimates for the norms and the convexity constant hold throughout the stated window. To enclose $m_*$ with a smaller error it is enough to give a better triple $(\ta,\tb,\tih)$, together with $\tw$ and $\tp$ of
moderate quality, and to evaluate \eqref{eq:reference-residuals} and the conditions (C1)--(C6) again. This is done in Section~\ref{sec:digits}, where moreover the linear part of the error is removed by a first order correction of $\ta+\int\tih$ (Lemma~\ref{lem:digits-mass}).
\end{rem}

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<11\baselineskip\newpage\fi
\subsection{Proof of Theorem~\ref{thm:reference}}\label{app:reference-proof}

\begin{certificate}{reference}{The criterion for two windows}\label{cert:reference-criterion}
\certfield{Statement} With the approximation of Section~\ref{app:reference-approx} the conditions \textup{(C1)}--\textup{(C6)} hold for $d=10^{-6}$ and for $d=10^{-4}$. The constants satisfy the bounds of Table~\ref{tab:reference-criterion}. For $d=10^{-6}$ the errors in \eqref{eq:reference-errors} are
\[
\begin{aligned}
 E_a&\le8.48\cdot10^{-34}, & E_b&\le1.47\cdot10^{-33}, & E_h&\le4.48\cdot10^{-33},\\
 E_w&\le9.42\cdot10^{-32}, & E_m&\le3.03\cdot10^{-43}, & \defect_0&\le3.89\cdot10^{-33},
\end{aligned}
\]
and $\ta+\int\tih=1.56101782110329920343813586785035540358191931\pm2\cdot10^{-45}$.
\certfield{Arithmetic} Every constant is computed in ball arithmetic from Table~\ref{tab:reference-data} and Certificate~\ref{cert:reference-norms} by the formulas printed above, rounding outward. The radii $r_a,r_h$ are found by iteration, and then \eqref{eq:reference-newtoncond} is checked.
\certfield{Success} All inequalities in \textup{(C1)}--\textup{(C6)} hold as inequalities between balls. The smallest relative margins are: $\defect_0/(2\cvx)\le8.5\cdot10^{-34}$ against $d/\Gamma\ge5.79\cdot10^{-7}$; $1-\max\widetilde U-r_U\ge0.1011$ for $d=10^{-6}$ and $\ge0.0648$ for $d=10^{-4}$. Negative controls: adding $10^{-12}$ to $\ta$ raises the bound $E_m$ to $1.9\cdot10^{-11}$; adding $10^{-10}$ to $\tw$ on one interval raises it only to $1.3\cdot10^{-20}$, in accordance with \eqref{eq:reference-digits}; with $-\tp$ in place of $\tp$ the criterion is rejected.
\certfield{Used in} Theorem~\ref{thm:reference}.
\end{certificate}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
upper bounds & $d=10^{-6}$ & $d=10^{-4}$ & bounds & $d=10^{-6}$ & $d=10^{-4}$\\
\midrule
$c_+$ & $3.062515$ & $3.063047$ & $\sigma_-\ge$ & $1.918967$ & $1.918633$\\
$r_a$ & $2.9470\cdot10^{-6}$ & $3.5465\cdot10^{-4}$ & $\sigma_+\le$ & $1.918978$ & $1.919644$\\
$R_h$ & $3.1137\cdot10^{-5}$ & $3.7463\cdot10^{-3}$ & $p_0\ge$ & $5.2826$ & $5.2479$\\
$E_T$ & $3.7621\cdot10^{-4}$ & $4.5333\cdot10^{-2}$ & $\widehat P\le$ & $5.2832$ & $5.3155$\\
$r_w$ & $2.7016\cdot10^{-4}$ & $3.5572\cdot10^{-2}$ & $[c_1,c_2]\subset$ & $[3.0621,3.0629]$ & $[3.0218,3.1038]$\\
$C_g$ & $4.8883$ & $4.9767$ & $\Gamma\le$ & $1.7258$ & $1.8246$\\
$P_c$ & $1.5638\cdot10^{-3}$ & $0.21658$ & $\tp(\tb)-dL_p-P_c\ge$ & $5.2813$ & $5.0639$\\
$Z$ & $1.4267\cdot10^{-3}$ & $0.19588$ & $\cvx\ge$ & $2.2938$ & $1.1794$\\
\bottomrule
\end{tabular}
\caption{The constants of the criterion for the two windows.}
\label{tab:reference-criterion}
\end{table}

\begin{certificate}{reference}{The window of Theorem~\ref{thm:reference}}\label{cert:reference-window}
\certfield{Statement} $\sup_{0\le t\le1}\abs{f^0(t)-\tih(t)}\le4.4\cdot10^{-4}$ for the function $f^0$ of \eqref{eq:reference-h0}; and the left side of \eqref{eq:reference-uniq} for $d=10^{-4}$ and $\varrho=0.018$ is at most $0.9405$.
\certfield{Arithmetic} Ball arithmetic. Every interval of the common refinement of the two partitions is divided into $64$ parts; on each part $f^0-\tih$ is bounded by its value at the centre and a bound for its derivative.
\certfield{Success} The two printed upper bounds are $4.3998\cdot10^{-4}$ and $0.94045$.
\certfield{Used in} Theorem~\ref{thm:reference}(i),(iv).
\end{certificate}

\begin{proof}[Proof of Theorem~\ref{thm:reference}]
Let $d=10^{-4}$. By \eqref{eq:reference-approxab}, $[0.160103,0.160297]\subset[\tb-d,\tb+d]$.

\emph{The solutions of \eqref{eq:reference-E1} in $\Win$.} Fix $s\in[0.160103,0.160297]$. The solution $(a_s,h_s)$ of Theorem~\ref{thm:reference-criterion} lies in the window, because $\abs{a_s-0.6266}\le3.55\cdot10^{-4}+10^{-6}$ and
$\sup\abs{h_s-f^0}\le3.75\cdot10^{-3}+4.4\cdot10^{-4}$. Conversely let $(a,s,f)\in\Win$ satisfy \eqref{eq:reference-E1}. Then $\abs{a-\ta}\le0.017+10^{-6}$ and $\sup_{[s,1]}\abs{f-\tih}\le0.017+4.4\cdot10^{-4}$. Both are less than $0.018$. The pair $(a_s,h_s)$ satisfies the same bounds, so
$(a,f)=(a_s,h_s)$ by the uniqueness statement of Lemma~\ref{lem:reference-newton} and Certificate~\ref{cert:reference-window}. This is the first sentence of (iv).

\emph{(i) and (iv).} For the triple $(a_s,s,h_s)$ the only bounded solution of \eqref{eq:reference-E2} is $w_s$, and \eqref{eq:reference-E3} says $\defect(s)=0$. By Theorem~\ref{thm:reference-criterion} there is exactly one such $s=s_*$ in $[\tb-d,\tb+d]$, and by the error bounds it lies in $[0.160103,0.160297]$. The function $w=w_{s_*}$ is continuous,
because $S_h^Tw$ is continuous as a sum of a convolution and a correlation of bounded functions with compact support. The rest of (iv) is Lemma~\ref{lem:reference-convex}(i),(iv) and the last statement of Theorem~\ref{thm:reference-criterion}, with $\cvx\ge1.179$.

\emph{(iii).} The criterion also holds for $d=10^{-6}$. Its solution lies in the larger window, so it is the same one, and \eqref{eq:reference-enclosures} follows from Certificate~\ref{cert:reference-criterion} and the exact decimals of $\ta$, $\tb$, $\ta+\int\tih$ by adding the rounding errors of the printed decimals. In bounding the square, keep the extra digit in the certificate. Write
\[
\begin{aligned}
  c_{\rm mid}&=1.56101782110329920343813586785035540358191931,\\
  q_{\rm mid}&=2.43677663780209183593473984689836487345132.
\end{aligned}
\]
We have $\abs{\mref-c_{\rm mid}}\le 3.03\cdot10^{-43}+2\cdot10^{-45}<3.07\cdot10^{-43}$.
At the two positive endpoints $x=c_{\rm mid}\pm3.07\cdot10^{-43}$, integer arithmetic gives
$\abs{x^2-q_{\rm mid}}<1.295\cdot10^{-42}$. Monotonicity of squaring gives the desired bound.
Rounding $\mref$ first to the shorter interval in \eqref{eq:reference-enclosures} would lose this margin.

\emph{(ii).} $w=w_{s_*}>0$ by Lemma~\ref{lem:reference-dual}. On $[1-\bref,1]$ we have $h\ac h=0$ and $h=1/\aref$. By Lemma~\ref{lem:reference-slope} with $d=10^{-6}$, $h'\ge3.06$ on $[\bref,\tb+2\cdot10^{-6}]$, so $h>0$ on $(\bref,\tb+2\cdot10^{-6}]$. On $[\tb+2\cdot10^{-6},1]$ the function $\tih$ is
nondecreasing up to jumps of total size $j$, and $\tih(\tb+2\cdot10^{-6})\ge6\cdot10^{-6}$; the error $E_h$ is less than $5\cdot10^{-33}$. So $h>0$ there.
\end{proof}

\subsection{An independent check over the rationals}\label{app:reference-exact}

For Theorem~\ref{thm:reference} and Section~\ref{sec:polynomial} one can bypass
ball arithmetic altogether. Run
\begin{center}{\footnotesize\texttt{\detokenize{python3 -IB checks/reference.py }-{}-\detokenize{controls}}}\end{center}
\noindent The input file \file{checks/candidates/fixed/refaudit/approx.json}
provides only coefficients and nodes. The program checks the first four certificates of this appendix through
the enclosures of Theorem~\ref{thm:reference}. It does not check the subsequent
derivative transfers or the lower bound. We give details to make the check
independently reproducible.

For $f$ polynomial on each interval of a finite partition, zero off a compact
set, put $J_i^f(u)=f^{(i)}(u+)-f^{(i)}(u-)$, including the two ends of the
support. Then, with $y_+=\max(y,0)$,
\begin{equation}\label{eq:rational-correlation}
 (f\ac g)(t)=-\sum_{u,v,i,j}(-1)^iJ_i^f(u)J_j^g(v)
                     \frac{(t+u-v)_+^{i+j+1}}{(i+j+1)!}.
\end{equation}
Indeed, telescope the Taylor polynomials from the right for $f$ and from the
left for $g$. Away from the nodes this gives
\[
 f(x)=-\sum_{u>x,i}J_i^f(u)(x-u)^i/i!,\qquad
 g(x+t)=\sum_{v<x+t,j}J_j^g(v)(x+t-v)^j/j!.
\]
The product integrates from $v-t$ to $u$ when that interval has positive length.
Integrating the two powers gives \eqref{eq:rational-correlation}. Thus the
polynomial on each piece can be built by adding terms as $t$ passes $v-u$.
The implementation takes $X=10^{45}x$ for integral nodes and divides the
integrals by $10^{45}$. This calculation shares neither the splitting code
nor the primitive recurrence of \file{constant.py}.

For residuals the verifier computes the Chebyshev coefficients exactly by
expanding $\cos^k\theta$ in powers of $\exp(\ii\theta)$ and its inverse.
Other range checks use the convex hull of Bernstein coefficients, with
subdivision as needed. For $\sum_{i=0}^n c_i z^i$ on $[0,1]$ these are
$\sum_{i\le k}c_i\binom{k}{i}/\binom{n}{i}$ for $0\le k\le n$, since
the Bernstein basis is nonnegative and sums to one.
The fixed trial profile is nondecreasing on each of its thirteen
pieces. Nine of its twelve internal joins have downward jumps.
The estimate uses the sum $j$ of the absolute jumps, including the
initial jump at $\tb$. Starting from zero and summing the increments
gives $\tih\ge-j$. The integrated positive slopes total at most
$H+j$, and adding the jumps and the final drop gives
$T\le 2(H+j)$. Thus $\int\tih+2j$ bounds $H_1$.
For the regenerated profile, rational comparison of all twelve
joins and the derivative test on each piece also give monotonicity on
the entire interval $[\tb,1]$. Cauchy--Schwarz gives $P_1^2\le(1-\tb)\int\tp^2$
when $P_1$ denotes the actual integral of $\abs{\tp}$.

Finally set $Q=2^{86}$. Floor the two summands of each entry of $QM$
separately, obtaining an integer matrix $M_0$, and put $a_0=\lfloor Q\ta\rfloor$.
Thus $\norm{M-M_0/Q}_\infty\le\delta:=800/Q$. Use any proposed integer matrix
$X$ for $Q(\ta I+M)^{-1}$. With $Y=X/Q$, form the rational numbers
\[
 e=\frac{\norm{Q^2 I-X(a_0 I+M_0)}_\infty}{Q^2}
       +\norm{Y}_\infty(\delta+1/Q),\qquad
 L_0=\norm{M_0}_\infty/Q+\delta .
\]
Then $\norm{I-Y(\ta I+M)}_\infty\le e$. If $e<1$, the Neumann series gives
\[
 \norm{M(\ta I+M)^{-1}}_\infty\le
 \frac{\norm{M_0 X}_\infty}{Q^2}+\delta\norm{Y}_\infty+
       L_0\norm{Y}_\infty\,e/(1-e).
\]
Repeat with the transposes. The two defects are below $7.39\cdot10^{-15}$
and $4.85\cdot10^{-15}$ in our run. The verifier requires $e<10^{-13}$
and directly checks both row bounds of Certificate~\ref{cert:reference-norms},
so no accuracy assumption on the inverter is needed. It checks all four
inequalities of \eqref{eq:reference-newtoncond} on both rectangles, their
nesting, the conditions (C1)--(C6) for both windows, and the decimal rounding
in \eqref{eq:reference-enclosures}. Every acceptance comparison uses integers
or rational numbers. The eight controls test the left strip tangent, cell oscillations,
an inverse entry, a coefficient, the direction $\tp$, the signed moment,
the inverse bound and the sign of the slope bound.

\paragraph{One box for all competitors.}\label{app:reference-onebox}
There is a shorter alternative to the two rectangles for existence and uniqueness.
For $s$ on the printed axis take $g,\widehat p$ as in Lemma~\ref{lem:reference-newton}.
The same residual tests give $\norm{g-f^0}\le0.00075$ on $[0,1]$,
$\abs{g(s)}\le0.000307$ and $\norm{\ta g+g\ac g-1}\le0.000192$ on $[s,1]$.
Take $R=7.726$, $P_-=5.24$ and $P_+=5.32$, so $\norm{A^{-1}}\le R$,
$\widehat p(s)\ge P_-$ and $\norm{\widehat p}\le P_+$. Every competitor in the
window has $\max(\abs\xi,\norm\Delta)\le r=0.018$. In \eqref{eq:reference-fixedpoint}
the bound on $N$ is $0.000192+1.68r^2=0.00073632$, and $\norm{N_1-N_2}$
is at most $3.36r$ times the distance in the maximum norm. For any right
side $N$ and boundary datum $d_0$ the two output bounds are
\[
 P_-\abs{\xi'}\le\abs{d_0}+R\norm N,\qquad
 \norm{\Delta'}\le R\norm N+P_+\abs{\xi'} .
\]
Thus the closed box maps into the box of radius $0.012$ and the Lipschitz
constant is at most $3.36rR(1+P_+/P_-)<0.942$. This proves both existence
and uniqueness, including among signed competitors. The fixed point is
continuous by $L^1$ approximation of one factor of its autocorrelation.
The pointwise norm matters because of evaluation at $s$.

\paragraph{A signed test at the central boundary.}\label{app:reference-signed}
The trial tangent gives a way to resolve the sign of the defect, even
though the printed error on $\tw$ is much larger than the defect itself.
At $s=\tb$ write $a=a_s$, $f=h_s$ and $v=w_s$. In the preceding estimates
take $R=6.514$, $P_-=5.282$, $P_+=5.284$,
$\abs{d_0}\le3.115\cdot10^{-44}$ and
$\norm N\le 2.225\cdot10^{-44}+\abs{\xi}\norm\Delta+0.68\norm\Delta^2$.
Using $r$ on one factor in each product first gives
$\max(\abs\xi,\norm\Delta)\le6\cdot10^{-43}$. Substituting this bound gives
$\abs{a-\ta}\le3.34\cdot10^{-44}$ and $\norm{f-\tih}\le3.22\cdot10^{-43}$.
By Fubini, $\int v(a+S_f)\tp=\int\tp$, whence
\[
 \defect(\tb)=1+\int\tp-\int v\bigl[(a+S_f)\tp+f\bigr].
\]
Exact integration of the thirteen trial pieces gives
$\abs{1+\int\tp+7.02333\cdot10^{-40}}\le10^{-45}$.
The bracket has norm at most
\[
  2.63\cdot10^{-43} +5.3\cdot3.34\cdot10^{-44}
      +(1+2\cdot2.43)\,3.22\cdot10^{-43}
   <2.33\cdot10^{-42}.
\]
Since $\norm v\le1.35$, it follows that
$-7.06\cdot10^{-40}\le\defect(\tb)\le-6.99\cdot10^{-40}$.
In particular, applying Lemma~\ref{lem:reference-convex} on the narrower
interval with $\cvx\ge2.2938$ and $\Gamma\le1.7258$ gives
\[
 0<\aref-a_{\tb}<1.54\cdot10^{-40},\qquad
 0<\tb-\bref<2.66\cdot10^{-40}.
\]
In Lean the three lists of rational polynomials are, in the namespace
\id{Ruler170}, the data \id{Exact.Short.input}, \id{Enclose.dualData}
and \id{Enclose.slopeData}. On the last two panels the profile and
the slope take the exact values $1/\ta$ and $-1/\ta^2$.
The signed moment above uses the fixed slope polynomial
(\id{Enclose.p_area}). The moment of the regenerated polynomial
lies outside that particular interval. The rational check here
uses only the fixed polynomial.
The program \file{review/supplement/witness.py} identifies the panels
and checks both moments. The file \file{checks/reference.py} supplies
an independent test of the fixed moment.
Lean proves the tests on the linear operator, the trial data and $\norm v$
for these three lists (\id{Enclose.verified_residuals} and
\id{Enclose.Residuals.narrow}). The corresponding implications are also
stated with the tests as hypotheses.

\paragraph{Identification of the two enclosures.}
Write $i=1$ for the fixed data used in the rational calculation and $i=2$
for the regenerated data used in the ball calculation.
The input parameters $\ta,\tb$ and the partition agree.
Write $\tih_i$ for the two trial profiles.
Apply the criterion to each set of data separately, including its own
dual and slope polynomials and its own residual estimates.
Each application gives an exact solution $(a_i,s_i,f_i,v_i)$ of
\eqref{eq:reference-E1}--\eqref{eq:reference-E3}.
In each case
\[
  \begin{aligned}
  \abs{a_i-0.6266}&\le \abs{\ta-0.6266}+8.48\cdot10^{-34}<0.017,\\
  s_i&\in [\tb-1.47\cdot10^{-33},\tb+1.47\cdot10^{-33}]
       \subset[0.160103,0.160297].
  \end{aligned}
\]
In particular $s_i$ lies in the displayed outer interval. Extending by
zero below the corresponding left endpoints gives
\[
  \sup_{[0,1]}\abs{f_i-f^0}
  \le \sup_{[0,1]}\abs{f_i-\tih_i}
       +\sup_{[0,1]}\abs{\tih_i-f^0}
  \le 4.48\cdot10^{-33}+4.4\cdot10^{-4}<0.017 .
\]
Thus both triples belong to $\Win$. By Theorem~\ref{thm:reference}(i)
they coincide, and the two bounded Borel solutions of the adjoint
equation coincide on their common domain. In particular both
calculations enclose the same exact mass. The same uniqueness statement
identifies this quadruple, with the functions extended by zero off
$[\bref,1]$, with the one in \id{Erdos170.erdos170.integral_limit}.

\subsection{Derivatives and break points}\label{app:reference-breaks}

From now on we consider the exact reference $(\aref,\bref,h,w)$ of Definition~\ref{defn:reference} and the functions $\phi$, $\sigma_a$, $W$, $\U$, $p$ of Section~\ref{sec:reference}. Differentiating the equations gives formulas for the derivatives in terms of lower derivatives. They hold on the open intervals indicated on the left,
except at the break points of Lemma~\ref{lem:reference-breaks}; $h'$, $w'$, $W'$, $p'$ are the derivatives away from jumps, set equal to $0$ outside the supports:
\begin{subequations}\label{eq:reference-derivs}
\begin{align}
 0<t<1:\quad&\phi'(t)=-(h'\ac h)(t),\qquad\phi''(t)=-(h'\ac h')(t)+\tfrac1{\aref}h'(1-t);\label{eq:reference-dphi}\\
 \bref<t<1:\quad&\aref h'=-\phi',\qquad\aref h''=-\phi'';\label{eq:reference-dh}\\
 x>\bref:\quad&\aref W'(x)=\tfrac1{\aref}W(x-1)-(h'\conv W)(x),\label{eq:reference-dW}\\
 &\aref W''(x)=\tfrac1{\aref}W'(x-1)-(h'\conv W')(x)-w(\bref)\bigl[h'(x-\bref)-h'(x+\bref)\bigr];\label{eq:reference-ddW}\\
 0<x<\bref:\quad&\U'(x)=\int w(y)h'(y+x)\dd y-\tfrac1{\aref}w(1-x),\label{eq:reference-dU}\\
 &\U''(x)=\tfrac1{\aref}w'(1-x)-\!\int h'(y)w'(y-x)\dd y-w(\bref)h'(\bref+x);\label{eq:reference-ddU}\\
 \bref<t<1:\quad&\aref p'(t)=-h'(t)+\int\bigl[h'(x)p(x+t)-p(x)h'(x+t)\bigr]\dd x+\tfrac1{\aref}p(1-t).\label{eq:reference-dp}
\end{align}
\end{subequations}
Each formula follows from $\frac{\dd}{\dd t}\int f(x)g(x+t)\dd x=\int f(x)g'(x+t)\dd x+\sum_z[g]_z\,f(z-t)=-\int f'(x)g(x+t)\dd x-\sum_z[f]_z\,g(z+t)$, where $[f]_z$ is the jump of $f$ at $z$. The function $h$ has the single jump $-1/\aref$ at $1$, $W$ has the jumps $\pm w(\bref)$ at $\pm\bref$, and
$\aref h+\phi=1$, $\aref W+W\conv h=1$, $\aref p+S_hp=-h$, $\U=W\conv h$ on the respective intervals.

\begin{lem}[Break points]\label{lem:reference-breaks}
$h$ is $C^1$ on $[\bref,1]$ and $C^3$ on $(\bref,1-\bref)$, and $h'(1-\bref)=0$. $W$ is continuous on $[\bref,\infty)$. The jumps (right limit minus left limit) of $h,\phi,W,\U,p$ and of their first two derivatives on $(0,3)$, and of $\phi'''$ at $\bref$, are those of Table~\ref{tab:reference-breaks}. Moreover $\phi'(0+)=-1/(2\aref^2)$,
$\phi''(0+)=-\int h'^2$, $\phi''(\bref)=-\aref h''(\bref)$ and $\U'(\bref-)=-\aref w'(\bref)$.
\status{paper}
\end{lem}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
function & point & jump\\
\midrule
$h$ & $\bref$; \ $1-\bref$; \ $1$ & $[h']=h'(\bref)$; \ $[h'']=h'(\bref)/\aref^2$; \ $[h]=-1/\aref$\\
$\phi$ (even) & $0$; \ $\bref$; \ $1-\bref$ & $[\phi']=-1/\aref^2$; \ $[\phi''']=h'(\bref)/\aref^3$; \ $[\phi'']=-h'(\bref)/\aref$\\
$W$ (even) & $\bref$; \ $2\bref$ & $[W]=w(\bref)$; \ $[W'']=-w(\bref)h'(\bref)/\aref$\\
 & $1-\bref$ & $[W']=-w(\bref)/\aref^2$, $[W'']=w'(\bref)/\aref^2$\\
 & $1+\bref$ & $[W']=w(\bref)/\aref^2$, $[W'']=w'(\bref)/\aref^2$\\
 & $2-\bref$; \ $2+\bref$ & $[W'']=-w(\bref)/\aref^4$; \ $[W'']=w(\bref)/\aref^4$\\
$\U$ & $-\bref$; \ $0$; \ $\bref$ & $[\U]=-\aref w(\bref)$; \ $[\U'']=-w(\bref)h'(\bref)$; \ $[\U]=\aref w(\bref)$\\
$p$ & $\bref$; \ $1-\bref$; \ $1$ & $[p]=p(\bref)$; \ $[p']=-p(\bref)/\aref^2$; \ $[p]=1/\aref^2$\\
\bottomrule
\end{tabular}
\caption{Break points of the reference functions. At $\bref$ only the discontinuity of lowest order is listed for $W$, $\U$ and $p$. One-sided derivatives at $\bref$, such as $h'(\bref)$ and $w'(\bref)$, are taken from the right.}
\label{tab:reference-breaks}
\end{table}
\begin{proof}
$h=1/\aref$ on $[1-\bref,1]$. By Lemma~\ref{lem:reference-slope}, $h$ is Lipschitz on $[\bref,1]$, so \eqref{eq:reference-dphi} holds almost everywhere for $\phi'$, and its right side is continuous for $t>0$; so $\phi$ and $h$ are $C^1$ on $(0,1)$ and $(\bref,1)$. Since $\phi(t)=\int_{\bref}^{1-t}h(x)h(x+t)\dd x$ and $h(x)=O(x-\bref)$, $\phi(t)=O((1-\bref-t)^2)$ as
$t\uparrow1-\bref$, and $h'(1-\bref)=0$. In the second formula of \eqref{eq:reference-dphi} the integral is continuous in $t$, and $h'(1-t)$ jumps only at $t=1-\bref$, from $h'(\bref)$ to $0$. This gives $[\phi'']$ at $1-\bref$ and, by \eqref{eq:reference-dh}, $[h'']$; also $\phi''(0+)=-\int h'^2$, because $h'(1)=0$, and $\phi'(0+)=-\int h'h=-1/(2\aref^2)$. One more
differentiation gives $\phi'''(t)=-\int h'(x)h''(x+t)\dd x-\frac1{\aref}h''(1-t)$ for $0<t<1-\bref$, $t\ne\bref$; here $h'$ is continuous on $(\bref,1]$, and its jump at $\bref$ is multiplied by $h'(\bref-t)=0$. The integral is continuous, $h''(1-t)=0$ for $t<\bref$ and $h''(1-t)\to-h'(\bref)/\aref^2$ for $t\downarrow\bref$. Hence
$[\phi''']=h'(\bref)/\aref^3$ at $\bref$, and $h=(1-\phi)/\aref$ is $C^3$ on $(\bref,1-\bref)$.

In \eqref{eq:reference-dW} the integral is continuous in $x$, and $W(x-1)$ jumps by $-w(\bref)$ at $x=1-\bref$ and by $w(\bref)$ at $x=1+\bref$. This gives $[W']$. In \eqref{eq:reference-ddW} the integral is again continuous. The odd function $W'$ has the jumps $w'(\bref)$ at $\pm\bref$, $-w(\bref)/\aref^2$ at $\pm(1-\bref)$; and $h'(x-\bref)$ jumps by $h'(\bref)$ at $x=2\bref$. At $x=1$ the
functions $W'(x-1)$ and $h'(x\mp\bref)$ are continuous. This gives $[W'']$. The jumps of $\U=\aref W+W\conv h$ at $\pm\bref$ are those of $\aref W$. On $(-\bref,\bref)$, $\U''=(W\conv h)''=W'\conv h'-\frac1{\aref}W'(\cdot-1)+w(\bref)[h'(\cdot-\bref)-h'(\cdot+\bref)]$, and only the last term jumps, at $0$, by $-w(\bref)h'(\bref)$.
The function $(W\conv h)'=W\conv h'-\frac1{\aref}W(\cdot-1)$ is continuous at $\bref$, and $W\conv h=1-\aref W$ to the right of $\bref$; so $\U'(\bref-)=-\aref w'(\bref)$. For $p$: $S_hp$ is continuous, $p$ is therefore continuous on $[\bref,1]$, and in \eqref{eq:reference-dp} only $p(1-t)$ jumps, at $t=1-\bref$, by $-p(\bref)$.
\end{proof}

\subsection{From the approximation to the exact functions}\label{app:reference-transfer}

Let $\widetilde\phi=\tih\ac\tih$, let $\widetilde W$ be even, equal to $\tw$ on $[\tb,1]$ and to a further piecewise polynomial on $[1,5]$ ($59$ pieces of degree at most $23$), and put $\widetilde U=\ta\widetilde W+\widetilde W\conv\tih$. A \emph{strip} is an interval of radius $8E_b$ around
one of the points $n+k\tb$, $n\in\Z$, $\abs k\le2$. Every break point of Table~\ref{tab:reference-breaks} lies in a strip together with the corresponding point for $\tb$, since $\abs{\bref-\tb}\le E_b$. Near a moving break point we compare corresponding one-sided traces. The additional cost of moving to the edge of a strip is bounded in Lemma~\ref{lem:transfer-rules} using the appropriate derivative on each side. This cost is added to the error outside the strips. No estimate across a discontinuity is inferred by continuity.

\begin{prop}[Transfer]\label{prop:reference-transfer}
Outside the strips the differences between the exact functions and their approximations, and between their first two derivatives, are at most the numbers of Table~\ref{tab:reference-transfer}.
\status{paper + Certificates~\ref{cert:reference-residuals}, \ref{cert:reference-criterion}, \ref{cert:reference-table}}
\end{prop}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
function & on & value & first derivative & second derivative\\
\midrule
$h$ & $[\bref,1]$ & $4.5\cdot10^{-33}$ & $5.1\cdot10^{-32}$ & $8.4\cdot10^{-31}$\\
$\phi$ & $(0,1]$ & $8.5\cdot10^{-33}$ & $2.9\cdot10^{-32}$ & $5.2\cdot10^{-31}$\\
$w$ & $[\bref,1]$ & $9.5\cdot10^{-32}$ & $1.1\cdot10^{-29}$ & $3.3\cdot10^{-26}$\\
$W$ & $[1,5]$ & $3.0\cdot10^{-27}$ & $2.3\cdot10^{-26}$ & $2.2\cdot10^{-25}$\\
$\U$ & $[0,\bref)$ & $9.5\cdot10^{-32}$ & $5.8\cdot10^{-31}$ & $5.6\cdot10^{-29}$\\
$\U$ & $(-4,0)$ & $4.7\cdot10^{-27}$ & $3.6\cdot10^{-26}$ & $3.5\cdot10^{-25}$\\
$p$ & $[\bref,1]$ & $8.3\cdot10^{-31}$ & $1.9\cdot10^{-29}$ & see Appendix~\ref{app:transfer}\\
\bottomrule
\end{tabular}
\caption{Certified upper bounds for exact minus approximate function, outside the strips.}
\label{tab:reference-transfer}
\end{table}
\begin{proof}
Here is an estimate with explicit allowances for moving jumps. All numerical
comparisons below are reproduced by \file{checks/propagation.py}, following
\file{checks/reference.py}. The former uses the very same $59$ extension pieces
as the remaining certificates (\id{wext.extend} at $500$ bits with arguments
$5,16,24$). The input file \file{checks/extension.json} gives their knots
and coefficients, each coefficient represented by a pair $(m,e)$ for $m2^e$.
The optional \file{checks/extension.py} reproduces these data. Only the rational
calculation of the residuals by \eqref{eq:rational-correlation} is needed
for the proof.

\emph{Input bounds.} In this proof only, abbreviate the upper bounds for
$E_a,E_b,E_h,E_w$ obtained in Section~\ref{app:reference-exact} by
\[
 A_0=8.47303\cdot10^{-34},\qquad B_0=1.46225\cdot10^{-33},\qquad
 e=4.47864\cdot10^{-33},\qquad u=9.40798\cdot10^{-32}.
\]
Put $a_-=\ta-A_0$, $H_0=1.596$, $L_0=3.455$, $W_0=1.301$, $D_0=2.93$,
$j_0=1.415\cdot10^{-43}$ and $j_1=1.79\cdot10^{-33}$. We have
$\norm{\tih''}\le8.8$, and on $[\tb,5]$ the three piecewise norms of
$\widetilde W,\widetilde W',\widetilde W''$ are at most $1.30,D_0,13$,
respectively. The sum of the jumps of $\widetilde W$ in $(\tb,5)$, including
the join at $1$, is at most $j_1$. With
$r_W=\ta\widetilde W+\tih\conv\widetilde W-1$ on $[1,5]$,
\[
 (\norm{r_W},\norm{r_W'},\norm{r_W''})\le
 (5.43\cdot10^{-36},\,2.69\cdot10^{-32},\,6.69\cdot10^{-29}).
\]
Piecewise derivative estimates hold almost everywhere and extend to the
corresponding one-sided limits. Isolated atoms in a distributional derivative
do not count as a value of its density.

\emph{The profile.} In \eqref{eq:reference-slopeconst} use
$(A_0,e,B_0)$ for $(r_a,R_h,d)$, obtaining $E_T<10^{-27}$.
Put $f_1=e(2T+E_T)$ and $e_1=(f_1+A_0 L_0+\varepsilon_1')/a_-$.
Subtracting the two first equations as in Lemma~\ref{lem:reference-slope}
bounds the errors of $\phi'$ and $h'$ by $f_1,e_1$ on their common domains.
On the unmatched interval the slope bound for $h$ or $\tih$ applies.
Thus $\abs{h'}\le L_0$ and $\int\abs{h'-\tih'}\le l:=0.84e_1+B_0L_0$.
Lemma~\ref{lem:profile} gives $h'\ge0$ on $[\bref,1]$ and
$\int\abs{h'}=1/\aref<H_0$. By \eqref{eq:reference-dphi} and
\eqref{eq:reference-dh}, $h''$ is a difference of two nonnegative terms,
each at most $L_0/a_-^2<9$. For values of $\phi$ the error is at most
$2e\cdot0.935$, by expanding the difference of the two products. For
$\phi''$ and $h''$ use respectively
\[
 f_2=2L_0 l+H_0e_1+L_0e+4L_0j_0,\qquad
 e_2=(f_2+8.8A_0+\varepsilon_1'')/a_- .
\]
Indeed the integral of the product of first derivatives costs $2L_0l$.
The term at $1-t$ is on the corresponding side of the left endpoint off
the strip at $1-\bref$. Interior jumps and the jump of $\tih$ at $\tb$
have total size at most $j_0$. Differentiating once in each variable gives
at most $2L_0j_0$ in the density from these jumps, covered by the last term.

\emph{The extension in value.} We first bound $W-\widetilde W$ at all
points of common support. Set $d_{-1}=d_0=u$ and, for $1\le i\le25$, take
\begin{equation}\label{eq:two-cell}
 d_i=\max\left\{d_{i-1},
 \frac{0.045d_{i-1}+0.890d_{i-2}
       +2B_0 H_0 W_0+(e+A_0)W_0+\norm{r_W}}{a_-}\right\}.
\end{equation}
Then $d_i$ works through $1+0.16i$. Indeed the integral in
\eqref{eq:reference-Wrec} samples only earlier cells, since $\bref>0.16$.
At most $L_0(0.16)^2/2<0.045$ of the mass of $h$ lies below $0.32$, by
$h(\bref)=0$. The rest samples points at least two cells earlier.
As $\int h<0.935$ and $d_{i-2}\le d_{i-1}$, the first two terms in the
numerator suffice on common support. Where one function vanishes because
of a displaced endpoint, use $H_0W_0$ over at most $2B_0$ of length.
The terms with $e,A_0$ multiply the approximation. Induction uses only
$W_0$ on the initial unmatched interval. Direct iteration gives
$d_{25}<2.636\cdot10^{-29}$, in particular $\norm W\le W_0$ on $[-5,5]$.
Consequently \eqref{eq:reference-dW} gives $\abs{W'}\le2H_0W_0/a_-<7$
there, including both sides of any moving break point.

\emph{Derivatives of the convolution.}
Write $C=W\conv h$. If the error of $W$ on the part of its common support
in use is $v$, and that of $W'$ is $v_1$ off its displaced jumps, the
errors of $C'$ and $C''$ off the respective strips are at most
\begin{align*}
 B_1(v)&=2H_0v+W_0e+2L_0B_0W_0+W_0l+2W_0j_0,\\
 B_2(v_1)&=2H_0v_1+D_0e+60L_0B_0+D_0l\\
 &\quad +2\bigl((u+7B_0)L_0+W_0(e_1+9B_0)\bigr)+4j_1L_0+2D_0j_0 .
\end{align*}
To see this, differentiate first on $h$, then on $W$. Away from jumps,
\[
 C'=h'\conv W-W(\cdot-1)/\aref,\qquad
 C''=h'\conv W'-W'(\cdot-1)/\aref
       +w(\bref)\bigl(h'(\cdot-\bref)-h'(\cdot+\bref)\bigr).
\]
The two appearances of $H_0$ pay for $\int\abs{h'}$ and $1/\aref$.
The reciprocal error is at most $e$, by the constant tails. In $C'$ the only
displaced jumps in $W$ are at $\pm\bref$. Thus the estimate for $W'$ by
the first equation of \eqref{eq:reference-dW} works everywhere on common
support except between each of $\pm(1\pm\bref)$ and its approximation.
Including the two support endpoints, the exceptional intervals for $W'$
have total length at most $6B_0$. There use $7+D_0<10$, giving $60L_0B_0$.
For the traces use $\abs{w(\bref)-\tw(\tb)}\le u+7B_0$, and compare
$h'(x\mp\bref)$ with $\tih'(x\mp\tb)$ using the exact slope bound $9$
for $h'$ on either side of $\bref$. No crossing occurs off the strips.
The remaining terms pay for either sign of the interior jumps of the
approximations. Products of two jump measures contribute only atoms.

It follows that the derivative errors for $w$ are bounded by
\[
 u_1=(B_1(u)+A_0D_0+\varepsilon_3')/a_-,\qquad
 u_2=(B_2(u_1)+13A_0+\varepsilon_3'')/a_- .
\]
On $[0,\bref)$ use the value estimate $r_U$ in
\eqref{eq:reference-dualconst} with $(u,e,B_0)$ in place of $(r_w,R_h,d)$,
and $B_1(u),B_2(u_1)$ for the derivatives. On $[1,5]$ take
\begin{align*}
 v&=d_{25},\qquad
 v_1=\max\{u_1,(B_1(v)+A_0D_0+\norm{r_W'})/a_-\},\\
 v_2&=\max\{u_2,(B_2(v_1)+13A_0+\norm{r_W''})/a_-\}.
\end{align*}
Finally for $-4<x<0$ apply $\U=\aref W+C$ directly on this interval.
The bounds are $(\ta+A_0+0.935)v+(e+A_0)W_0+2B_0H_0W_0$ for the value
and $(\ta+A_0)v_i+A_0 D_i+B_i(v_{i-1})$ for orders $i=1,2$,
where $v_0=v$, $D_1=D_0$, $D_2=13$. Here $x-1\ge-5$.

\emph{The direction.} Step~2 of Lemma~\ref{lem:reference-convex} at
$(\aref,h)$ bounds the error of $p$ on common support by
\[
 e_p=\Rn\bigl(\varepsilon_4+\varepsilon_2+g_p+
                    e(1+2P_1+2B_0P)+A_0P\bigr),
\]
with $d=B_0$ in $g_p$. Subtracting \eqref{eq:reference-dp}, using
$\int\abs{h'}<H_0$ twice and covering each unmatched interval by $B_0$,
gives the derivative bound
\[
 \bigl(e_1+3H_0e_p+2L_0 B_0\cdot5.283+2Pl+Pe+
     2Pj_0+24.29A_0+\norm{r_4'}\bigr)/a_-.
\]
The rational check gives $\norm{r_4'}\le10^{-36}$, $e_p<6.016\cdot10^{-31}$
and derivative error below $5.631\cdot10^{-30}$. All these estimates
fit the stated allowances, including the finer ones used in
Table~\ref{tab:transfer-errors}.
\end{proof}

\clearpage
\subsection{Certified values}\label{app:reference-table}

\begin{certificate}{reference}{Values, derivatives and ranges of the reference functions}\label{cert:reference-table}
\certfield{Statement} The entries of Tables~\ref{tab:reference-transfer} and~\ref{tab:reference-values} are correct. In Table~\ref{tab:reference-values} a decimal number differs from the exact value by at most one unit of its last digit, and a range $[u,v]$ is the exact range up to the same error at each end.
\certfield{Arithmetic} Ball arithmetic (500 bits) on the piecewise polynomials: values at break points and integrals exactly, zeros by bisection with a certified sign of the derivative, ranges by certified monotone pieces. To every ball the program adds $10^{-24}$ ($10^{-22}$ for $\U$ on the negative axis), which exceeds the sum of the transfer error of Table~\ref{tab:reference-transfer} and the effect of the strips.
\certfield{Success} The program prints the enclosures; the relations in the third column hold inside the balls. The residual of $\widetilde W$ on $[1,5]$ is at most $5.44\cdot10^{-36}$.
\certfield{Used in} \eqref{eq:reference-Uquad}, Appendix~\ref{app:auxiliary}, Sections~\ref{sec:cluster} and~\ref{sec:gapexcess}.
\end{certificate}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{50mm}>{\raggedright\arraybackslash}p{58mm}>{\raggedright\arraybackslash}p{45mm}@{}}
\caption{Certified values of the reference functions.}\label{tab:reference-values}\\
\toprule
quantity & value & exact relation or remark\\
\midrule
\endfirsthead
\toprule
quantity & value & exact relation or remark\\
\midrule
\endhead
\bottomrule
\endfoot
$1/\aref$;\ \ $1/\aref^2$ & $1.595912488647$;\ \ $2.546936671418$ & \\
$h'(\bref)$;\ \ $\beta:=\aref h'(\bref)$ & $3.062509132217$;\ \ $1.918970591435$ & $\beta=-\phi'(\bref)$\\
$h''(\bref)$;\ \ $h''(1-\bref-)$ & $5.373232019896$;\ \ $-7.800016815398$ & $h''(1-\bref-)=-h'(\bref)/\aref^2$\\
range of $h'$ on $[\bref,1-\bref]$ & $[0,\,3.454308742695]$ & maximum at $0.304247279992$\\
range of $h''$ on $(\bref,1-\bref)$ & $[-8.797905611172,\,5.373232019896]$ & witness at $0.69575272$\\
$\int h$;\ \ $\int h^2$ & $0.934417047493$;\ \ $1.258296575594$ & $\mref-\aref$;\ \ $\phi(0)$\\
$\int h'^2$;\ \ $\int xh$ & $4.563826481206$;\ \ $0.640427178328$ & \\
\midrule
$w(\bref)=\min w$;\ \ $\aref w(\bref)$ & $0.161928485356$;\ \ $0.101464514193$ & $\aref w(\bref)=1-\U(\bref-)$\\
$w(1)=\int w$;\ \ $\max w$ & $0.780508910552$;\ \ $1.298275045879$ & $\frac12\mref$;\ \ at $0.699718175250$\\
$w'(\bref)$;\ \ $w'(1-)$ & $1.943627471567$;\ \ $-2.774306224479$ & \\
$w'(1-\bref\mp)$ & $-1.681150553722$;\ \ $-2.093572151221$ & left; right\\
range of $w'$ on $[\bref,1]$ & $[-2.774306224479,\,2.920979429341]$ & witness at $0.34677505$\\
$w''(\bref)$;\ \ range of $w''$ & $9.407068022818$;\ \ $[-12.944993046911,\,9.407068022818]$ & \\
$\int w^2$ & $0.822340939366$ & \\
range of $W$ on $[1,1.2]$ & $[0.2265322627,\,0.7805089106]$ & \\
range of $W'$ on $(1,1+\bref)$ & $[-2.915436780788,\,-2.774306224479]$ & \\
range of $W''$ on $(1,1+\bref)$ & $[-2.662993546769,\,1.380364871506]$ & \\
range of $W''$ on $(1+\bref,2-\bref)$ & $[-5.153138216876,\,12.784027577382]$ & \\
\midrule
range of $\phi'$ on $(0,\bref)$ & $[-1.918970591435,\,-1.273468335709]$ & ends: $-\beta$ at $\bref$, $-1/(2\aref^2)$ at $0+$\\
range of $\phi''$ on $(0,\bref)$ & $[-4.563826481206,\,-3.366871340453]$ & ends: $-\int h'^2$ at $0+$, $-\aref h''(\bref)$ at $\bref$\\
range of $\phi'$ on $(\bref,1-\bref)$ & $[-2.164472530461,\,0]$ & $\phi'=-\aref h'$\\
range of $\phi''$ on $(\bref,1-\bref)$ & $[-3.366871340453,\,5.512774462109]$ & \\
$\phi''(1-\bref-)$ & $4.887496570700$ & $h'(\bref)/\aref$\\
$\int_0^{\bref}\sigma_a$;\ \ $\sigma_a(0)$ & $0.022074054157$;\ \ $0.258296575594$ & $\frac12(\mref^2-2-\aref^2)$;\ \ $\int h^2-1$\\
$\sigma_a(0)/\bref$ & $1.612366753317$ & lower constant in \eqref{eq:reference-Uquad}\\
\midrule
$\U(\bref-)$;\ \ $\U'(\bref-)$ & $0.898535485807$;\ \ $-1.217878477293$ & $\U'(\bref-)=-\aref w'(\bref)$\\
range of $\U''$ on $(0,\bref)$ & $[-8.359192436786,\,-6.552664878537]$ & ends: at $0+$, at $\bref-$\\
range of $\U''$ on $(-\bref,0)$ & $[-7.863284971618,\,-6.544552552]$ & ends: at $0-$, at $-\bref+$\\
$\U(-\bref+)$;\ \ $\U(-\bref-)$ & $0.902015198524$;\ \ $1.003479712718$ & \\
\midrule
$p(\bref)=\max p$;\ \ $\min p$ & $5.282904404162$;\ \ $-3.64806549728$ & \\
$\int\abs p$ & $\le2.6403$ & \\
$\Vtwo:=-\int w\,(p+p\ac p)$ & $2.301765075817$ & \\
$c_0:=\int_{\bref}^1w\,\phi''$ & $2.463570223166$ & $w'(1-)-\aref\U''(0+)$\\
$w(\bref)\,\beta$ & $0.310736001313$ & $\aref w(\bref)\,h'(\bref)$\\
\end{longtable}}

\paragraph{Ranges and one-sided traces.}
The rational check in \file{checks/reference_values.py} reads the middle column of
Table~\ref{tab:reference-values} directly from the source. It bounds each
polynomial range by Bernstein coefficients and also requires witnesses near
each stated endpoint, allowing a one-sided limit. For a printed decimal it
subtracts $10^{-20}$ from the tolerance of one last-place unit before testing
the approximations. The two zeros of $h'$ and $\phi'$ at the end of the
nonconstant part follow exactly from Lemma~\ref{lem:reference-breaks}.

Here is why $10^{-20}$ suffices. The off-strip estimates are below $10^{-24}$.
The total variation of the ordinary derivative $h'$ extended by zero is at
most $9+3.455<13$. By \eqref{eq:reference-dphi}, $\phi''$ is Lipschitz with
constant $3.455\cdot13+1.596\cdot9<60$ on either side of $1-\bref$ for
positive arguments. Hence $h''$ has Lipschitz constant below $100$ between
break points. On the ranges used in the table, \eqref{eq:reference-ddW} gives
$\abs{W''}\le(2\cdot1.596\cdot7+2\cdot1.301\cdot3.455)/a_-<51$
on positive support and by evenness on its reflection. In the expression for
$C''$ above, translation of $h'$ in the integral costs at most $7\cdot13$
per unit distance. The remaining terms cost at most
$1.596\cdot51+2\cdot1.301\cdot9$. Thus $C''$ and $W''$ have Lipschitz
constants below $200$ and $320$, respectively, between break points.
Likewise \eqref{eq:reference-dp} gives $\abs{p'}<47$ and a piecewise
Lipschitz bound $(9+2\cdot5.283\cdot13+1.596\cdot47)/a_-<400$ for $p'$.

All corresponding one-sided slopes needed from the approximations are
below $1000$ in absolute value, checked directly on their pieces. At each
moving endpoint compare from the common side at distance $8B_0$ from
the approximate endpoint. The two paths have length at most $10B_0$
each and meet no other polynomial node. Thus $10^{-24}+20000B_0<10^{-22}$
suffices for the one-sided comparisons, both from an exact point to an
approximate point and conversely. This compares infima and suprema even
when a discontinuity moves. On the intervals of integration in the table,
each displaced jump contributes at most its width times the two absolute
bounds. There are fewer than $20$ such jumps in any integral, of size
below $100$ for the integrands in use. The products, integrals, and division
by $\bref>0.16$ in the table are consequently covered by $10^{-20}$.
For $\Vtwo$ one may also expand the two products and apply
Lemma~\ref{lem:reference-correlation}(c), using
$\norm{p-\tp}_1\le 6.016\cdot10^{-31}+5.283B_0$.
For $c_0$ use the final identity below.

The endpoint extremizers in the table follow from $\tw'>1/2$ and
$\tp'<-9$ up to $0.17$, followed by $\tw\ge0.17$ and $\tp\le5.2$.
The two interior maxima located to twelve places are bracketed by the
opposite derivative signs at distance $10^{-12}$ and beyond on either
side, with margin $10^{-14}$ before transfer. For the two locations
marked as witnesses we check the displayed value there. The endpoint
remarks on ranges give traces to the indicated precision.

\paragraph{Proof of \eqref{eq:reference-Uquad}.}
For $0<t<\bref$, $h'(1-t)=0$ and $h'\ge0$. Hence
$\phi''(t)=-(h'\ac h')(t)\le0$ by \eqref{eq:reference-dphi}.
The chord and tangent at the ends of this interval give
\[
  \frac{\sigma_a(0)}{\bref}(\bref-t)\le\sigma_a(t)
  \le\aref h'(\bref)(\bref-t).
\]
The two constants are enclosed in Table~\ref{tab:reference-values}.

By Lemma~\ref{lem:reference-identities}, $\U(0)=1$ and $\U'(0)=0$.
For $0<s<\bref$ we have
\begin{equation}\label{eq:reference-Taylor}
 1-\U(\pm s)=-\int_0^s(s-t)\U''(\pm t)\dd t .
\end{equation}
Define $P_\pm(s)$ by the right side with the ordinary piecewise
derivative $\widetilde U''$ in place of $\U''$. Compute two primitives
in succession, matching their values at every node and starting at zero.
This convention discards jumps of the approximation and of its first
derivative. Direct Bernstein bounds on the polynomial differences give,
including the endpoint $s=0$,
\[
 \begin{aligned}
 3.9537076441\,s^2&\le P_+(s)\le4.1795962184\,s^2,\\
 3.8181157391\,s^2&\le P_-(s)\le3.9316424859\,s^2
 \end{aligned}
 \qquad(0\le s\le\tb).
\]
The ordinary second derivatives differ by less than $10^{-20}$ throughout
$0<t<\min(\tb,\bref)$, apart from finitely many nodes. Indeed at either
end we use the preceding same-side estimate. The error in the integral
is at most $10^{-20}s^2/2$. If $\tb<\bref$, the remaining interval has
length at most $B_0$. There $\abs{\U''}\le100$ by the formula for $C''$,
so the derivative of $(1-\U(\pm s))/s^2$ is bounded by $200/s$ by
\eqref{eq:reference-Taylor}. Its variation on that interval is less than
$10^{-28}$. This proves all of \eqref{eq:reference-Uquad}.\qed

\paragraph{The number $c_0$.}
Since $\phi''=-\aref h''$ on $(\bref,1-\bref)$ and $\phi''=0$ on $(1-\bref,1)$, one has $c_0=-\aref\int_{\bref}^1wh''$; formula \eqref{eq:reference-ddU} as $x\to0+$ and an integration by parts give $c_0=w'(1-)-\aref\U''(0+)$. The number $c_0$ is the coefficient of the main term of the cluster budget (Section~\ref{sec:cluster}).

\providecommand{\Rt}{\mathsf R'}              
\providecommand{\ta}{\tilde a}\providecommand{\tb}{\tilde b}\providecommand{\tih}{\tilde h}
\providecommand{\tw}{\tilde w}\providecommand{\tp}{\tilde p}
\section{The response function and the one-variable inequalities}\label{app:auxiliary}

The proof of the local minimality theorem uses a few functions of one variable that are built from the reference and do not depend on the competitor $\mu$. This appendix defines them, proves
that they are well defined, and certifies the inequalities that later sections quote. Everything rests on Appendix~\ref{app:reference}: we use its notation, in particular the approximate functions $\tilde h,\tilde w,\widetilde W,\tilde p$,
the errors $E_a,E_b,E_h$ of \eqref{eq:reference-errors}, the bound $\Rt=4.44929$ of Certificate~\ref{cert:reference-norms} and Table~\ref{tab:reference-transfer}. As in Section~\ref{sec:identity}, $S_f^Tv=f\conv(v+v^-)$ with $v^-(x)=v(-x)$; so
$(S_h^Tv)(x)=\int v(t)[h(x-t)+h(x+t)]\dd t$ if $v$ vanishes on $(-\infty,0)$.

\subsection{The response function \texorpdfstring{$Y$}{Y}}\label{app:auxiliary-Y}

\begin{lem}[Existence and uniqueness]\label{lem:auxiliary-Y}
There is exactly one bounded Borel function $Y$ on $\R$ with $Y=0$ outside $[\bref,\frac65]$ and
\begin{equation}\label{eq:auxiliary-Y}
 \aref Y+S_h^TY=\mathcal R:=W+W\conv p\qquad\text{on }[\bref,\tfrac65].
\end{equation}
It is continuous on $[\bref,\frac65]$. \status{paper}
\end{lem}
\begin{proof}
Let $x\in[\bref,1]$ and $t\ge\bref$. If $h(x-t)\ne0$, then $t\le x-\bref\le1-\bref$; if $h(x+t)\ne0$, then $t\le1-x\le1-\bref$. So on $[\bref,1]$ equation \eqref{eq:auxiliary-Y} only contains the restriction of $Y$ to $[\bref,1]$, and it reads $(\aref+S_h^T)Y=\mathcal R$ in $B[\bref,1]$. By Lemma~\ref{lem:reference-inverse} it has exactly one
solution. For $x>1$ the term with $h(x+t)$ vanishes, and
\begin{equation}\label{eq:auxiliary-Volterra}
 Y(x)=\frac1{\aref}\Bigl[\mathcal R(x)-\int_{\bref}^{x-\bref}Y(t)\,h(x-t)\dd t\Bigr]\qquad(1<x\le\tfrac65).
\end{equation}
The right side uses $Y$ only up to $x-\bref$. It determines $Y$ first on $(1,1+\bref]$ and then on $(1+\bref,\frac65]$, since $\frac65<1+2\bref$. The functions $W\conv p$ and $S_h^TY=h\conv(Y+Y^-)$ are convolutions of bounded functions with compact support (only a bounded part of $W$ matters), hence continuous; $W$ is continuous on $[\bref,\infty)$.
So $Y$ is continuous on $[\bref,\frac65]$.
\end{proof}

The \emph{function $\zeta$} and the number $\beta_0$ are, as in \eqref{eq:identity-zeta},
\begin{equation}\label{eq:auxiliary-zeta}
 \zeta:=W\conv p-S_h^TY,\qquad \beta_0:=-\zeta(\bref);\qquad \zeta=\aref Y-W\ \text{ on }[\bref,\tfrac65].
\end{equation}
Thus $\zeta$ is continuous on $\R$, and $\beta_0=w(\bref)-\aref Y(\bref)$. The second formula is restricted to that interval. On $(0,\bref)$ both $Y$ and $W$ vanish, while $\zeta$ need not vanish.

\begin{lem}[Derivatives and break points of $\zeta$]\label{lem:auxiliary-breaks}
On $(0,\frac65)$, away from $2\bref$, $1-\bref$ and $1+\bref$,
\begin{align}
 (W\conv p)'(x)&=\int W'(x-y)p(y)\dd y+w(\bref)\,[p(x-\bref)-p(x+\bref)],\label{eq:auxiliary-dWp}\\
 (S_h^TY)'(x)&=\int Y(t)\,[h'(x-t)+h'(x+t)]\dd t-\frac{Y(x-1)+Y(1-x)}{\aref}.\label{eq:auxiliary-dST}
\end{align}
$\zeta$ is $C^1$ on $(0,\frac65)$ except for the following jumps of $\zeta'$:
\begin{equation}\label{eq:auxiliary-jumps}
 [\zeta']_{2\bref}=w(\bref)p(\bref),\qquad[\zeta']_{1-\bref}=-\frac{w(\bref)}{\aref^2}-\frac{Y(\bref)}{\aref},\qquad[\zeta']_{1+\bref}=-[\zeta']_{1-\bref} .
\end{equation}
In particular $\zeta'$ is continuous at $\bref$. \status{paper}
\end{lem}
\begin{proof}
\eqref{eq:auxiliary-dWp}: $W$ has the jumps $\pm w(\bref)$ at $\pm\bref$ and is otherwise continuous and piecewise $C^1$. \eqref{eq:auxiliary-dST}: $h$ has the jump $-1/\aref$ at $1$ and is otherwise continuous and piecewise $C^1$. The two integrals are continuous in $x$. In \eqref{eq:auxiliary-dWp}, $p(x-\bref)$ jumps by $p(\bref)$ at $2\bref$ and by $1/\aref^2$ at $1+\bref$, and $p(x+\bref)$ jumps
by $1/\aref^2$ at $1-\bref$. In \eqref{eq:auxiliary-dST}, $Y(x-1)$ jumps by $Y(\bref)$ at $1+\bref$, and $Y(1-x)$ jumps by $-Y(\bref)$ at $1-\bref$. Inside $(\bref,1)$ the functions $p$ and $Y$ are continuous. This gives \eqref{eq:auxiliary-jumps}.
\end{proof}

\paragraph{The approximation and its error.}
$\widetilde Y$ is given on $[\tilde b,1]$ by polynomials of degree at most $27$ with rational coefficients, on the same $13$ intervals as $\tilde h$. On $(1,\frac65]$ it is defined by \eqref{eq:auxiliary-Volterra} with $\ta,\tb,\tih,\widetilde W,\tp$ in place of the exact objects; the result is again a piecewise polynomial, computed exactly. Let
$\varepsilon_Y$ bound the residual $\ta\widetilde Y+S_{\tih}^T\widetilde Y-\widetilde W-\widetilde W\conv\tp$ on $[\tb,1]$, and let $Y_\infty\ge\sup\abs{\widetilde Y}$, $Y_1\ge\int\abs{\widetilde Y}$. For $Y$ the comparison is made on common support. Extend $\widetilde Y$ by
its right trace at $\tb$ when comparing on $[\bref,\tb)$, and by zero when
integrating outside its support. We give bounds from a second calculation
using \file{checks/response.py}. The original rounded bounds are used later
only as allowances.

Let $K=W\conv p$, $\mathcal Y(t)=Y(\abs t)$, $F=\mathcal Y\conv h=S_h^TY$.
Thus $\zeta=K-F$. The rational calculation reads the Chebyshev coefficients
in \file{Ytilde.json}. It converts them to polynomials, computes the two
Volterra steps exactly and checks the following bounds on the approximation
using \eqref{eq:rational-correlation}. In this paragraph $\varepsilon_Y$ and
its primed versions denote norms of the residual and its ordinary derivatives.
\[
 \begin{aligned}
 (\varepsilon_Y,\varepsilon_Y',\varepsilon_Y'')&\le
 (2.58\cdot10^{-30},3.884\cdot10^{-27},1.70\cdot10^{-23}),\\
 (\norm{\widetilde Y},\norm{\widetilde Y'},\norm{\widetilde Y''})&\le(6,40,160).
 \end{aligned}
\]
The internal jumps of $\widetilde Y$ on the positive half-line total at
most $7\cdot10^{-31}$, those of $\tp$ at most $10^{-42}$. The residual
vanishes on the two open intervals of continuation.

\emph{Values.} Use $B=1.463\cdot10^{-33}$, $A=8.474\cdot10^{-34}$,
$a_-=\ta-A$, and $H=1.596$, $L=3.455$, $D=1.301$, $P=5.283$ as respective
bounds for the endpoint errors and the sizes of $h,h',W,p$ and their
approximations. For errors of order $i$ on common support use
\[
\begin{array}{c|ccc}
 & i=0&i=1&i=2\\ \hline
 h_i&4.479\cdot10^{-33}&5.031\cdot10^{-32}&8.307\cdot10^{-31}\\
 p_i&6.016\cdot10^{-31}&5.631\cdot10^{-30}&\\
 w_i&2.636\cdot10^{-29}&1.345\cdot10^{-28}&3.251\cdot10^{-26}.
\end{array}
\]
Here $w_i$ covers $W$ through $5$. These are the bounds proved in
Proposition~\ref{prop:reference-transfer}, before relaxing its table entries.
In particular $\norm p_1<2.429$ where the subscript on the norm indicates
integration. As shorthand put
\[
 l_0=p_0+PB,\qquad l_h=h_1+LB,\qquad
 l_p=p_1+144B,\qquad l_w=w_1+60B .
\]
They bound, respectively, the integral errors of $p,h',p'$ and of $W'$ on
any interval of length at most one. For $p'$ the displaced jumps at
$\bref,1-\bref$ cost at most $2(47+25)B$, and for $W'$ use the six
intervals in Appendix~\ref{app:reference}. The point $1$ is fixed.
Then
\begin{equation}\label{eq:auxiliary-errors}
\begin{aligned}
 k_0&=2.429w_0+D l_0+4BDP,\quad
 q=w_0+k_0+6A+14h_0+200B,\\
 y^{(0)}&=4.44929(\varepsilon_Y+q),\qquad
 y^{(i)}=\max\{y^{(i-1)},(q+0.935y^{(i-1)})/a_-\}\quad(i=1,2).
\end{aligned}
\end{equation}
Here $k_0$ bounds the error of $K$, using the common domain and both
displaced jumps of $W$. On the common part of $[\bref,1]$ replace the
coefficients of the equation for $\widetilde Y$. The term $6A$ pays for
the scalar, $14h_0$ for the kernel, since $\int\abs{\widetilde Y}<7$
on the positive side. Changing the integration domain costs at most
$12HB$. If $\bref<\tb$, compare the residual on $[\bref,\tb)$ to its
value at $\tb$ with the exact operator and exact right side, keeping the
constant continuation of $\widetilde Y$. The first term is constant.
The Lipschitz costs per unit length are at most $12H$ for the integral
and $7+7P+2DP$ for $W+K$ by \eqref{eq:auxiliary-dWp}. Together with the
domain charge these are covered by $200B$. Applying the adjoint inverse
proves the bound $y^{(0)}$. The other two bounds follow from
\eqref{eq:auxiliary-Volterra} using $\int h<0.935$ and intervals ending
at $1+\bref$ and $6/5$. The approximation satisfies its Volterra equation
throughout $1<x\le6/5$, regardless of the location of its internal node.
The three bounds are below $4.20\cdot10^{-28}$, $7.72\cdot10^{-28}$ and
$1.30\cdot10^{-27}$ respectively. Use $y=2\cdot10^{-27}$ on the union,
so $\abs Y<7$. For $\zeta$ we obtain $k_0+0.935y+14h_0+14BH<2\cdot10^{-27}$.

\emph{First derivatives.}
Write $j_h=1.415\cdot10^{-43}$, $j_w=1.79\cdot10^{-33}$,
$j_p=10^{-42}$ and $j_y=7\cdot10^{-31}$ for the rounding jumps on one
side. Put $b_w=w_0+7B$, $b_p=p_0+47B$ for trace errors. The two formulas
of Lemma~\ref{lem:auxiliary-breaks} imply $\abs{Y'}<140$, since
$(7+7P+2DP+14H)/a_-<140$. They bound the derivative errors for $K,F$ by
\begin{align*}
 k_1&=P l_w+3l_0+2(b_wP+Db_p)+2j_wP,\\
 f_1&=2Hy+14BL+6l_h+6h_0+6j_h .
\end{align*}
Indeed $\abs{\widetilde W'}<3$, the trace terms in $K'$ use the same
side of the shifted jumps, and $\int\abs{h'}=1/\aref$. In $F'$ the
two displaced ends of the even extension cost at most $14BL$.
Thus $k_1+f_1<7.38\cdot10^{-27}$. Subtracting the differentiated
equations gives
\begin{equation}\label{eq:response-first}
 \abs{Y'-\widetilde Y'}\le(w_1+k_1+f_1+\varepsilon_Y'+40A)/a_-<
 y_1:=3\cdot10^{-26}.
\end{equation}
For this first derivative only, the exclusion on common support need cover
just the intervals from the exact to the approximate locations of
$2\bref,1-\bref,1+\bref$, since the trace arguments remain on the same
side elsewhere.

\emph{Second derivatives.}
For $0<x<6/5$, away from break points, differentiate on different factors:
\begin{equation}\label{eq:response-mixed}
\begin{aligned}
 K''(x)&=(W'\conv p')(x)+w(\bref)[p'(x-\bref)-p'(x+\bref)]\\
       &\qquad{}+p(\bref)W'(x-\bref)+W'(x-1)/\aref^2,\\
 F''(x)&=(\mathcal Y'\conv h')(x)+Y(\bref)[h'(x-\bref)-h'(x+\bref)]
                    -\mathcal Y'(x-1)/\aref .
\end{aligned}
\end{equation}
The traces from $\pm6/5$ vanish since $h'$ is zero off $[\bref,1]$.
For products involving a moving argument, the errors of $p'$ and $W'$
at $x\mp\bref$ compared to $x\mp\tb$ are at most $p_1+4000B$ and
$w_1+1000B$ on corresponding sides. To check this, compare first at
the same argument if it is outside the actual displacement interval.
Otherwise move to its nearer edge on the required side, moving each
argument at most $3B$. Use the Lipschitz bounds $400$ and $51$ from
Appendix~\ref{app:reference} and the bounds $100,13$ on the approximations.
At the fixed point $x=1$ the two shifted arguments meet their respective
jumps simultaneously, so one-sided comparison applies. The two sides of
zero are also compared separately.

For $\mathcal Y'$ the displaced intervals, including both support ends,
have total length at most $2(1+2+1+1)B\le12B$. Subtraction now gives
\begin{align*}
 k_2={}&47l_w+3l_p+2(47b_w+D(p_1+4000B))+7b_p+P(w_1+1000B)\\
       &{}+H^2w_1+6Hh_0+50j_w+3j_p,\\
 f_2={}&2Hy_1+12BL(140+40)+40l_h+40h_0\\
       &{}+2\bigl((y+140B)L+6(h_1+9B)\bigr)+2j_y L+40j_h .
\end{align*}
Here $k_i,f_i$ bound errors in the ordinary derivatives. The final two
terms of each expression account for replacing the exact jumps by
those of the approximations at the additional nodes. Consequently
\begin{equation}\label{eq:response-second}
 \abs{\zeta''-\tilde\zeta''}\le k_2+f_2<1.20\cdot10^{-25},\qquad
 \abs{Y''-\widetilde Y''}\le
 \frac{w_2+k_2+f_2+\varepsilon_Y''+160A}{a_-}<2.738\cdot10^{-23}.
\end{equation}
These inequalities apply outside strips about the moving breaks in
\eqref{eq:response-mixed}, with the one-sided convention at fixed breaks.

\begin{certificate}{auxiliary}{Enclosure of $Y$ and $\zeta$}\label{cert:auxiliary-Y}
\certfield{Statement} $\varepsilon_Y\le2.58\cdot10^{-30}$, and
\[
\begin{aligned}
 &\abs{Y-\widetilde Y}\le4.8\cdot10^{-26}\ \text{on }[\bref,1],\quad\le8.8\cdot10^{-26}\ \text{on }[1,1+\bref],\quad\le1.5\cdot10^{-25}\ \text{on }[1+\bref,\tfrac65];\\
 &\abs{\zeta-\tilde\zeta}\le2.9\cdot10^{-25},\qquad\abs{\zeta'-\tilde\zeta'}\le7.7\cdot10^{-25},\qquad\abs{\zeta''-\tilde\zeta''}\le5.0\cdot10^{-24}\qquad\text{on }(0,\tfrac65],
\end{aligned}
\]
and $\abs{Y'-\widetilde Y'}\le1.3\cdot10^{-24}$ on $[\bref,1]$, the derivatives outside the strips of Section~\ref{app:reference-transfer}. Here $\tilde\zeta:=\widetilde W\conv\tp-S_{\tih}^T\widetilde Y$.
\certfield{Arithmetic} The coefficients of $\widetilde Y$ are fixed rational numbers; how they were found (collocation) is irrelevant. All convolutions are computed exactly as in \eqref{eq:reference-parts}, in ball arithmetic with 500 bits. The independent rational calculation in \file{checks/response.py} gives \eqref{eq:auxiliary-errors}--\eqref{eq:response-second}. These justify the tighter allowances even when a diagnostic in the original log rounds to a larger number.
\certfield{Success} The rational bounds are below the thresholds of the statement. The two formulas for $\zeta(\bref)$ in \eqref{eq:auxiliary-zeta} give overlapping balls. Negative control: a change of one Chebyshev coefficient of $\widetilde Y$ by $10^{-6}$ raises the residual above $6\cdot10^{-7}$ (six coefficients, on the first, the middle and the last piece, were tried one at a time).
\certfield{Used in} Certificates~\ref{cert:auxiliary-values}, \ref{cert:identity-P1}, and wherever values of $Y$ or $\zeta$ are used.
\end{certificate}

\subsection{Values}\label{app:auxiliary-values}

Table~\ref{tab:auxiliary-values} collects values and extrema of $Y$, $\zeta$ and $S_hp$. The weighted norms that Section~\ref{sec:cluster} needs are suprema over shifts; they are defined in \eqref{eq:cluster-Hdef} and certified in Certificate~\ref{cert:cluster-couplings}.

\begin{certificate}{auxiliary}{Values of $Y$, $\zeta$ and $S_hp$}\label{cert:auxiliary-values}
\certfield{Statement} The entries of Table~\ref{tab:auxiliary-values} are correct: a decimal number differs from the exact value by at most one unit of its last digit.
\certfield{Arithmetic} As in Certificate~\ref{cert:reference-table}, on the exact piecewise polynomials $\widetilde Y,\tilde\zeta$; the errors of Certificate~\ref{cert:auxiliary-Y} are added to every ball. The slope jumps are those of $\tilde\zeta$ at the break points; they agree with \eqref{eq:auxiliary-jumps}.
\certfield{Success} The program prints the enclosures; the radii are below $10^{-10}$.
\certfield{Used in} Sections~\ref{sec:identity}, \ref{sec:cluster} and Appendices~\ref{app:cluster}--\ref{app:transfer}: the values $Y(\bref)$, $\beta_0$, $\sup\abs Y$, $\sup\abs\zeta$, $\zeta'(\bref)$, $S_hp(\bref)$, the slope jumps of $\zeta$ and $\int Y(p+p\ac p)$. The other entries describe the functions and are not used in the proof.
\end{certificate}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
quantity & value & quantity & value\\
\midrule
$Y(\bref)=\min Y$, $\ \sup\abs Y=-Y(\bref)$ & $-5.89582483144$ & $\zeta'(\bref)$ & $9.15722592167$\\
$\max Y$, near $0.68766$ & $5.38128067146$ & $[\zeta']_{2\bref}$ & $0.855452708444$\\
$Y(1)=\max_{[1,1.2]}Y$ & $1.35641772113$ & $[\zeta']_{1-\bref}=-[\zeta']_{1+\bref}$ & $8.99679888188$\\
$Y(1.2)=\min_{[1,1.2]}Y$ & $-3.50088501044$ & $\int Y(p+p\ac p)$ & $-12.7500706334$\\
$Y'(\bref)$ & $17.7159905649$ & $S_hp(\bref)=-\aref p(\bref)$ & $-3.31027198656$\\
$\beta_0=-\zeta(\bref)=-\min_{[\bref,1.2]}\zeta$ & $3.85625688581$ & $\inf_{(0,\bref)}S_hp$ & $-4.38485340552$\\
$\max_{[\bref,1.2]}\zeta$ & $2.07473636180$ & $\sup_{(0,\bref)}S_hp$ & $-3.31027198656$\\
$\inf_{(0,\bref)}\zeta=-\sup\abs\zeta$ & $-4.60815055051$ & & \\
\bottomrule
\end{tabular}
\caption{Certified values. On $(0,\bref)$, $\zeta\le-\beta_0$, and $-\beta_0$ is the limit at $\bref$. The supremum of $\abs\zeta$ is taken over $(0,1.2]$.}
\label{tab:auxiliary-values}
\end{table}

\paragraph{Endpoint assertions in the table.}
The rational check in \file{checks/smoothing.py} uses $K-F$ for $\zeta$
on both sides of $\tb$. It checks the fifteen entries in the source of
Table~\ref{tab:auxiliary-values}, with a reserve of $10^{-18}$ in the
last-place comparison. For $S_hp=h\ac p+p\ac h$ the value error is
at most $2(7h_0+Hl_0)$ by expansion. In the integral of $Y(p+p\ac p)$
the errors in the two factors on common support are at most $y$ and
$p_0+2Pl_0$. The unmatched interval costs at most $7B(P+P^2)$.
All these terms and the trace errors above are below the reserve.

For each reported interior extremum, a global polynomial bound is
paired with a rational witness on a piece or its one-sided endpoint.
For the claims that extrema occur \emph{at} support endpoints a
further step is necessary. Write $T=10^{-6}$. On one-sided intervals
of length $2T$ the approximate derivatives of $Y$ exceed $1$ at the
left end and are below $-1$ to the right of $1$ and to the left of
$6/5$. For $\zeta$ the slope exceeds $1$ on both sides of $\tb$ and
for $S_hp$ it exceeds $1$ on the left. The latter derivative on
$0<t<\bref$ is
\[
 -(h'\ac p)(t)+(p\ac h')(t)-p(1-t)/\aref .
\]
Its error is bounded by $2(Ll_0+P l_h)+Hp_0+Ph_0+2Pj_h$, since the
trace $1-t$ is on common support there away from $t=0$. For comparisons
at $t=\bref$ use limits on the same side. The positive slope of $\zeta$
persists across $\bref$ by \eqref{eq:auxiliary-dWp} and \eqref{eq:auxiliary-dST}.
For $Y'$ and the other endpoint slopes the first-derivative comparison
extends to the respective side of each endpoint by the same formulas.
On the rest, starting at distance $T$ rather than $2T$, the polynomial
ranges have a gap of at least $10^{-7}$ from the proposed extremum.
The intervals overlap even after the displacement of the endpoint.

\subsection{The main term: a lower bound for \texorpdfstring{$Q_1''$}{Q1''}}\label{app:auxiliary-H1}

The next two subsections concern the functions $q_e$ and $\vartheta$ of Section~\ref{sec:cluster-main}. We recall them in the form in which they are evaluated. Let $\Psi(z)=\int W(s)\phi(s+z)\dd s$ and $q_e=\frac12(\Psi-\Psi(0))$. Since $W$ and $\phi$ are even and $W=0$ on $(-\bref,\bref)$,
\begin{equation}\label{eq:auxiliary-qe}
 q_e(z)=\tfrac12\bigl(\Psi_+(z)+\Psi_+(-z)\bigr)-\Psi_+(0),\qquad\Psi_+(z):=\int_{\bref}^1w(t)\,\phi(t+z)\dd t\qquad(\abs z\le0.16).
\end{equation}
The integral ends at $1$ because $\phi(t+z)=0$ for $t\ge1$, $\abs z\le0.16<\bref$. Since $t+z>0$ on the domain of integration and $\phi'$ is continuous on $(0,\infty)$, $\Psi_+$ is twice differentiable with
\begin{equation}\label{eq:auxiliary-qe2}
 q_e''(z)=\tfrac12\int_{\bref}^1w(t)\,[\phi''(t+z)+\phi''(t-z)]\dd t,\qquad q_e''(0)=c_0 ,
\end{equation}
where $c_0=\int_{\bref}^1w\,\phi''$ is the number in Table~\ref{tab:reference-values}.
For $0\le u,v\le0.16$ put
\begin{equation}\label{eq:auxiliary-ABCE}
 \mathsf A(u)=w(\bref+u),\quad\mathsf B(v)=\sigma_a(\bref-v),\quad\mathsf C(v)=1-\U(\bref-v),\quad\mathsf E(u)=h(\bref+u),
\end{equation}
where $\mathsf C(0)$ is the limit $1-\U(\bref-)$. Then for $0\le x\le0.16$ the function $\vartheta$ of \eqref{eq:cluster-theta} is
\begin{equation}\label{eq:auxiliary-theta}
 \vartheta(x)=\int_0^x\bigl[\mathsf A(x-v)\mathsf B(v)+\mathsf C(v)\mathsf E(x-v)\bigr]\dd v,\qquad\vartheta(-x)=\vartheta(x).
\end{equation}
All four functions are $C^2$ on $[0,0.16]$ (Table~\ref{tab:reference-breaks}; $0.16<\bref$ and $\bref+0.16<2\bref$), and by Lemmas~\ref{lem:reference-identities} and~\ref{lem:reference-breaks}
\begin{equation}\label{eq:auxiliary-startvalues}
\begin{aligned}
 &\mathsf B(0)=0, & &\mathsf B'(0)=-\phi'(\bref)=\beta=\aref h'(\bref), & &\mathsf B''(0)=\phi''(\bref)=-\aref h''(\bref),\\
 &\mathsf E(0)=0, & &\mathsf C(0)=\aref w(\bref), & &\mathsf C'(0)=\U'(\bref-)=-\aref w'(\bref).
\end{aligned}
\end{equation}
Differentiating \eqref{eq:auxiliary-theta} twice we get, because $\mathsf B(0)=\mathsf E(0)=0$,
\begin{equation}\label{eq:auxiliary-theta2}
\begin{aligned}
 \vartheta''(x)={}&\mathsf A(0)\mathsf B'(x)+\mathsf A'(0)\mathsf B(x)+\mathsf C(x)\mathsf E'(0)\\
 &+\int_0^x\bigl[\mathsf A''(x-v)\mathsf B(v)+\mathsf C(v)\mathsf E''(x-v)\bigr]\dd v,
\end{aligned}
\end{equation}
and $\vartheta(0)=\vartheta'(0)=0$, $\vartheta''(0)=w(\bref)\beta+\aref w(\bref)h'(\bref)=2w(\bref)\beta$. So the even extension is $C^2$ on $[-0.16,0.16]$. Let $Q_1:=q_e-\frac12\vartheta$, which is even as well.

\begin{prop}[Lower bound for $Q_1''$]\label{prop:auxiliary-H1}\status{paper + Certificate~\ref{cert:auxiliary-H1}}
\begin{equation}\label{eq:auxiliary-H1}
 Q_1''(z)\ \ge\ 2.1528-22.6\,z^2\qquad\text{for }\abs z\le0.16 .
\end{equation}
\end{prop}
\begin{proof}
Use \eqref{eq:auxiliary-qe2} and \eqref{eq:auxiliary-theta2}.
The script \file{checks/smoothing.py} uses the right sides with the
rational approximations. It forms the derivatives \emph{inside} their
integrals on the separate open pieces. Thus a small discontinuity of
the approximations at a knot is never differentiated as if it were
part of the exact function.

Here are explicit transfer estimates. In $\Psi_+''$ the factor $w$
has error below $10^{-30}$ on common support. The error in $\phi''$
is below $10^{-30}$ off the strips, and both second derivatives have
absolute value at most $20$ by \eqref{eq:reference-dphi} and the
polynomial bounds. There are at most two strips on the positive
half-line and the integration endpoints differ by at most $B$. Using
$\abs{w}<1.301$ gives an error below $10^{-26}$.
On $[0,0.16]$ the arguments defining $\mathsf A,\mathsf B,\mathsf C,\mathsf E$
stay on their respective sides of the endpoint. Shifting that endpoint by
at most $B$ costs at most $10^3\cdot 4B$ in each of orders $0,1,2$,
by the one-sided bounds of Appendix~\ref{app:reference}. The factor
$4$ allows comparison at a common interior point. For traces at an
edge of a strip of width $16B$ use $16B$ instead of $4B$.
The resulting errors in the four functions and the first derivatives
used here are below $10^{-27}$. Those in $\mathsf A''$ and
$\mathsf E''$ are below $4\cdot10^{-26}$ and $10^{-27}$. Each
undifferentiated factor has size below $4$, and each derivative in
\eqref{eq:auxiliary-theta2} has size below $20$. Expanding the differences
of the five products, with length at most $0.16$ for the last two,
gives an error below $10^{-23}$. The check reserves $10^{-20}$
before testing the eight polynomial pieces. This proves the claimed
inequality, including the values at the knots by continuity. At zero,
$Q_1''(0)=c_0-w(\bref)\beta=2.1528342\ldots$.
\end{proof}

\begin{certificate}{auxiliary}{Lower bound for $Q_1''$}\label{cert:auxiliary-H1}
\certfield{Statement} $\min_{0\le z\le0.16}\bigl(Q_1''(z)-2.1528+22.6z^2\bigr)\ge3.42\cdot10^{-5}$.
\certfield{Arithmetic} Ball arithmetic (500 bits); $Q_1''$ with approximate functions is an exact piecewise polynomial; its range is found by certified monotone pieces, and the transfer error ($4.3\cdot10^{-26}$ for $q_e''$, $2.2\cdot10^{-25}$ for $\vartheta''$) is subtracted.
\certfield{Success} The program prints a minimum $3.42218534\ldots\cdot10^{-5}$, attained at $z=0$, and $Q_1''(0)=2.15283422185$, $Q_1''(0.16)=1.61669430684$.
\certfield{Used in} Proposition~\ref{prop:cluster-main} through \eqref{eq:cluster-H1}.
\end{certificate}

\subsection{The cost of smoothing: an upper bound for \texorpdfstring{$\vartheta$}{theta}}\label{app:auxiliary-H2}

\begin{prop}[Upper bound for $\vartheta$]\label{prop:auxiliary-H2}\status{paper + Certificate~\ref{cert:auxiliary-H2}}
\begin{equation}\label{eq:auxiliary-H2}
 \vartheta(x)\ \le\ w(\bref)\,\beta\,x^2\,(1+2.7\,x^2)\qquad\text{for }\abs x\le0.11 .
\end{equation}
\end{prop}

Both sides agree up to the order $x^3$ at $x=0$, so a computation on intervals cannot succeed near $0$. There we use an exact expansion.

\begin{lem}[Fourth order bound near $0$]\label{lem:auxiliary-fourth}\status{paper}
Let $0<x_1<0.16$. On $[0,x_1]$ suppose that $\mathsf B,\mathsf E\ge0$ are $C^3$ and $\mathsf A,\mathsf C$ are $C^2$, and let
\[
\begin{aligned}
 \mathsf B'''&\le\beta_3, &\mathsf E'''&\le e_3, &\mathsf A''&\le\alpha_2, &\mathsf C''&\le\gamma_2,\\
 \mathsf B(v)&\le M_Bv, &\mathsf E(u)&\le M_Eu, &\abs{\mathsf B'''}&\le M_{3B}, &\abs{\mathsf E'''}&\le M_{3E}
\end{aligned}
\]
with $\alpha_2,\gamma_2\ge0$. Then for $0<x\le x_1$
\begin{equation}\label{eq:auxiliary-fourth}
\begin{aligned}
 \frac{\vartheta(x)-w(\bref)\beta x^2}{x^4}\le{}&\frac1{24}\Bigl[-2\aref w'(\bref)h''(\bref)+w(\bref)\beta_3+\aref w(\bref)e_3+\alpha_2M_B+\gamma_2M_E\Bigr]\\
 &+\frac{x_1}{120}\,w'(\bref)\,(M_{3B}+\aref M_{3E}).
\end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Write $w_0=w(\bref)$, $w_1=w'(\bref)>0$, $h_1=h'(\bref)$, $h_2=h''(\bref)$. By \eqref{eq:auxiliary-startvalues} and Taylor's formula
\begin{align*}
 \mathsf A(u)&=w_0+w_1u+\mathsf A_2(u), & \mathsf B(v)&=\aref h_1v-\tfrac12\aref h_2v^2+\mathsf B_3(v),\\
 \mathsf C(v)&=\aref w_0-\aref w_1v+\mathsf C_2(v), & \mathsf E(u)&=h_1u+\tfrac12h_2u^2+\mathsf E_3(u),
\end{align*}
with $\mathsf A_2\le\frac12\alpha_2u^2$, $\mathsf C_2\le\frac12\gamma_2v^2$, $\mathsf B_3\le\frac16\beta_3v^3$, $\mathsf E_3\le\frac16e_3u^3$, $\abs{\mathsf B_3}\le\frac16M_{3B}v^3$, $\abs{\mathsf E_3}\le\frac16M_{3E}u^3$. Insert this in \eqref{eq:auxiliary-theta} with $u=x-v$. The terms of degree one in $(u,v)$ are
$\aref w_0h_1(u+v)=w_0\beta x$; they integrate to $w_0\beta x^2$. The terms of degree two are $\frac12\aref w_0h_2(u^2-v^2)+(\aref w_1h_1-\aref w_1h_1)uv$, and they integrate to $0$. The remaining terms are
\[
 -\tfrac12\aref w_1h_2(uv^2+u^2v)+w_0\mathsf B_3(v)+\aref w_0\mathsf E_3(u)+\mathsf A_2(u)\mathsf B(v)+\mathsf C_2(v)\mathsf E(u)+w_1u\,\mathsf B_3(v)-\aref w_1v\,\mathsf E_3(u).
\]
Now use $\int_0^xu^mv^n\dd v=\frac{m!\,n!}{(m+n+1)!}x^{m+n+1}$. The first term gives $-\frac1{12}\aref w_1h_2x^4$. The next four are bounded with $\mathsf B,\mathsf E\ge0$ by $\frac{x^4}{24}$ times $w_0\beta_3$, $\aref w_0e_3$, $\alpha_2M_B$ and $\gamma_2M_E$. The last two are at most $\frac{x^5}{120}w_1M_{3B}$ and $\frac{x^5}{120}\aref w_1M_{3E}$.
\end{proof}

\paragraph{Endpoint calculation.}
Set $I(t)=\int h'(x)h''(x+t)\dd x$, with ordinary derivatives extended
by zero. From \eqref{eq:reference-dphi}, for $0<t<\bref$ one has
$\phi'''(t)=-I(t)$, since $h'$ vanishes for $x>1-\bref$ and is
continuous at $1-\bref$. For $\bref<t<1-\bref$ one has
\begin{equation}\label{eq:auxiliary-third}
 \aref h'''(t)=I(t)+h''(1-t)/\aref.
\end{equation}
In particular $\mathsf B'''(0+)=I(\bref)$ and
$\aref\mathsf E'''(0+)=I(\bref)+h''((1-\bref)-)/\aref$. The side in this
last term matters. We compute $I(\tb)$ for the approximations by
\eqref{eq:rational-correlation}. Changing the argument by $B$ costs at
most $117B$ since $\TV(h')\le13$ and $\abs{h''}\le9$. Changing the two
factors costs at most
\[
 9l_h+3.455(h_2+2\cdot 16B\cdot18)<10^{-26},
\]
using the two strips for $h''$. Here $h_2$ is the error bound from
the beginning of this appendix. This calculation avoids any need to
compare third derivatives across a jump of $h''$.

Take $t_0=10^{-7}$. On $[0,t_0]$ the Lipschitz bounds for
$\mathsf A'',\mathsf C''$ are $320,200$ by Appendix~\ref{app:reference}.
For $\mathsf B''',\mathsf E'''$ they are $117,310$ by the translation
bound on $I$ and \eqref{eq:auxiliary-third}, since
\[
 \abs I\le 1.596\cdot9<15,\qquad
 \abs{h'''}\le2\cdot1.596\cdot9/0.626<46,\qquad
 (117+1.596\cdot46)/0.626<310.
\]
Use the right endpoint derivative values at zero plus these Lipschitz
bounds times $t_0$ as upper bounds for the four derivatives, taking the
maximum with zero for the first two. Also take
$M_B=\beta+15t_0$, $M_E=h'(\bref)+9t_0$, $M_{3B}=15$, $M_{3E}=46$.
The bound for $M_B$ uses $\abs{\phi''}\le1.596\cdot3.455$ on $(0,\bref)$.
The sign conditions follow from feasibility and $h\ge0$.

All endpoint inputs, including the two third derivatives, have errors
below $10^{-20}$ by the preceding estimates. In particular for the
trace of $h''$ at $1-\bref$ use the common left side and the bound $46$.
The script \file{checks/smoothing.py} uses the corresponding rational
values and adds $10^{-14}$ to the final right side of
\eqref{eq:auxiliary-fourth}. This covers substitution of the inputs
by the product rule for differences, since the four second and third
derivatives have absolute value below $50$, the other factors below $10$
and $\max(0,\cdot)$ is $1$-Lipschitz. The result is below $0.83120955$.

\paragraph{The interval away from zero.}
For $t_0\le x\le0.11$ take the convolution in
\eqref{eq:auxiliary-theta} of the four approximations as written,
translating the endpoint in their definitions to $\tb$. The error in
each factor is at most $10^{-29}$ by its value bound and its first
derivative bound on the same side. Their sizes are below $4$. In
$w(\bref)\beta$ the error is at most $10^{-28}$ by the same comparison
and $\beta=\aref h'(\bref)$. Thus $10^{-27}x$ covers the total error in
$w(\bref)\beta x^2(1+2.7x^2)-\vartheta(x)$. Subtract this allowance and
$0.00635x^4$ and check nonnegativity on the four rational polynomial
pieces. In particular no division by a small number is involved.

\begin{certificate}{auxiliary}{Upper bound for $\vartheta$}\label{cert:auxiliary-H2}
\certfield{Statement} (a) $w(\bref)\beta x^2(1+2.7x^2)-\vartheta(x)\ge0.00635\,x^4$ for $10^{-7}\le x\le0.11$. (b) With $x_1=10^{-7}$ the right side of \eqref{eq:auxiliary-fourth} is at most $0.83121$, while $2.7\,w(\bref)\beta\ge0.83898$.
\certfield{Arithmetic} Rational arithmetic as above. Independently the ball computation with 500 bits uses the split at $10^{-6}$ and encloses the quotient on geometric cells $[u,1.05u]$ above that point.
\certfield{Success} The rational comparison gives $0.83120955<0.83898$ in (b) and a nonnegative difference after subtracting the required margin in (a). The ball calculation gives $0.8312095\ldots$ at its own split and a lower bound $0.006353\ldots$ for the quotient above it.
\certfield{Used in} Proposition~\ref{prop:cluster-main} through \eqref{eq:cluster-H2}.
\end{certificate}

\begin{proof}[Proof of Proposition~\ref{prop:auxiliary-H2}]
Use evenness and $\vartheta(0)=0$. For $10^{-7}\le x\le0.11$ apply part (a) of Certificate~\ref{cert:auxiliary-H2}. For $0<x\le10^{-7}$ apply Lemma~\ref{lem:auxiliary-fourth} and part (b).
\end{proof}

The constant $2.7$ is nearly optimal. Letting $x_1\to0$ in \eqref{eq:auxiliary-fourth} and in the corresponding lower bound one finds
\[
 \lim_{x\to0}\frac{\vartheta(x)-w(\bref)\beta x^2}{w(\bref)\beta x^4}=2.67495016\ldots
\]
In \eqref{eq:auxiliary-H1} the constant $2.1528$ is the exact value $Q_1''(0)$ rounded down in the fourth decimal.

\subsection{The pointwise inequality (P1)}\label{app:auxiliary-P1}

The inequality \eqref{eq:identity-P1} is stated in Certificate~\ref{cert:identity-P1}, and Appendix~\ref{app:identity-positivity} reduces it to $a_1=0.6219$ and the two end points of the range of $\alpha'$. Here is how it is evaluated. On $[\bref,1]$ all of $w,Y,h,p$ are approximated on the \emph{same} partition. So on each of the $13$ intervals $\tw-\alpha'\widetilde Y$ and $\tih+\alpha'\tp$ are single polynomials. For a
closed subinterval $[u,v]$, with $\kappa=1.3$ and $E_w,E_Y,E_h,E_p$ the error bounds,
\begin{equation}\label{eq:auxiliary-P1}
\begin{aligned}
 \Xi\ \ge\ {}&\min_{[u,v]}(\tw-\alpha'\widetilde Y)-E_w-\abs{\alpha'}E_Y\\
 &-\kappa\Lambda(v)\Bigl(\frac1{a_1}-\min_{[u,v]}(\tih+\alpha'\tp)+E_h+\abs{\alpha'}E_p\Bigr)_+\quad\text{on }[u,v].
\end{aligned}
\end{equation}
Subintervals are bisected until the bound is sharp to $10^{-7}$. The first one starts at $\tb-10^{-32}<\bref$. Table~\ref{tab:auxiliary-P1} lists the minima; the outer two columns prove \eqref{eq:identity-P1}, the inner ones show how the margin depends on $\alpha'$.

Here is a second calculation giving the location of the first minimum.
It uses only the polynomial inputs. For all four displayed values of
$\alpha'$ and $x\in[\bref,\bref+0.0002]$ the positive part is active.
Indeed $h(x)\le3.455\cdot0.0002$, $\abs p<5.283$ and $a_1=0.6219$.
In this interval $w'>1.94$, $\abs{Y'}<41$, $\abs{p'}<47$,
$\kappa\Lambda<0.072$, and $h'\ge0$. The one-sided comparisons follow
from the derivative bounds on the adjacent polynomial pieces. Hence
\[
 \Xi'\ge1.94-0.009\cdot41-
       0.072(4\cdot1.66+0.009\cdot47)>1 .
\]
For $x\in[\tb+0.0001,1]$ set $t=4(x-\tb)+10^{-30}$ and bound
$\kappa\Lambda$ from above by
\[
 U_+(x)=1.3\cdot0.055\left(\sum_{j=0}^{28}\frac{t^j}{j!}
                             +\frac{2\cdot4^{29}}{29!}\right).
\]
Here $4(x-\bref)\le t\le4$ and the successive ratios in the tail are
less than $1/2$. For the approximations the script checks that
$\tw-\alpha'\widetilde Y$ and
$\tw-\alpha'\widetilde Y-U_+(1/a_1-\tih-\alpha'\tp)$ both exceed the
approximate value at $\tb$ by at least $10^{-18}$. Taking the lesser
of the two allows either sign of the parenthesis. Since $U_+<4$, the
transfer costs less than $10^{-20}$, including the endpoint value.
The check on $[1,1.2]$ uses a lower bound on every piece and an upper
witness on one of them. The program is \file{checks/smoothing.py}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
$\alpha'$ & $-0.0048$ & $-0.0047$ & $0.0071$ & $0.0089$\\
\midrule
$\min_{[\bref,1]}\Xi$ for $a_1=0.6219$ (attained at $\bref$) & $0.0168451$ & $0.0174725$ & $0.0915004$ & $0.1027928$\\
$\min_{[1,1.2]}(W-\alpha'Y)$ & $0.2097280$ & -- & $0.2513885$ & $0.2576901$\\
\bottomrule
\end{tabular}
\caption{Minima for \eqref{eq:identity-P1}. The errors are at most $10^{-7}$.}
\label{tab:auxiliary-P1}
\end{table}

\providecommand{\fmu}{\widehat{\mu}}   
\providecommand{\waste}{\bar\sigma}    
\providecommand{\mur}{\mu^{\mathrm r}} 
\providecommand{\sci}[2]{\ensuremath{#1\cdot10^{-#2}}} 
\section{Proof of the Localization Theorem and of the numerical data}\label{app:localization}

This appendix proves Theorem~\ref{thm:localization} and Proposition~\ref{prop:data}. The setting is that of
Section~\ref{sec:localization}: $\mu$ is a \emph{competitor}, that is, a feasible measure with
$\mass{\mu}^2\le\Mbound=2.43677664$; $\sigma$ is its waste~\eqref{eq:loc-waste}, $\waste$ the folded waste,
$S=\waste([0,1])$, and $\fmu$, $s$, $\xi_0$ are as in Section~\ref{sec:loc-theorem}. We write $m:=\mass{\mu}$. The letters
$A$, $B$, $a$, $c$, $d$, $f$, $g$, $h$, $l$, $n$, $p$, $q$, $r$, $t$, $u$, $v$, $w$, $z$, $\omega$, $\chi$, $\varsigma$, $\vartheta$, $\lambda$, $\Lambda$ are local to this appendix. The appendix has three parts:
the inequalities (Sections~\ref{app:loc-lemmas}--\ref{app:loc-certificates}), the finite computation
(Sections~\ref{app:loc-chain}--\ref{app:loc-ball}), and the data (Section~\ref{app:loc-data}).

\subsection{Analytic lemmas}\label{app:loc-lemmas}

\paragraph{Constants.} The number $\xi_0=5059129290065581/2^{50}$ is rational. The following was verified in ball arithmetic:
\begin{equation}\label{eq:loc-constants}
\begin{gathered}
 K_0=2-s(\xi_0)=2.434467256422\ldots,\qquad 1-\cos\xi_0=1.217233628\ldots,\\
 \varepsilon_0=\Mbound-K_0\in(0.00230938357,\,0.00230938358),\\
 m_0:=1.56027794204<\sqrt{K_0},\qquad m_1:=1.5610178219>\sqrt{\Mbound}.
\end{gathered}
\end{equation}
Moreover $\pi<\xi_0<2\pi$, $2\pi/\xi_0>1.398$ and $\sin(\xi_0/2)>0.780$.

\begin{lem}[First consequences]\label{lem:loc-first}
For every competitor and every real $\xi$, \eqref{eq:loc-F} and~\eqref{eq:loc-L} hold. Moreover
\[
 m_0\le m\le m_1,\qquad K_0-2\le S\le\Mbound-2,\qquad
 \abs{\fmu(\xi_0)}^2+\int_{[0,1]}(1-\cos\xi_0t)\dd\waste(t)=m^2-K_0\in[0,\varepsilon_0],
\]
and $\waste([t,1])\le\varepsilon_0/\min\{1-\cos\xi_0t,\,1-\cos\xi_0\}$ for $0<t\le1$. \status{paper}
\end{lem}
\begin{proof}
By Fubini's theorem $\int\cos(\xi t)\dd(\mu\ac\mu)(t)=\operatorname{Re}\iint\ee^{\ii\xi(y-x)}\dd\mu(x)\dd\mu(y)
=\abs{\fmu(\xi)}^2$; the centre $\frac12$ cancels. Also $\int_{-1}^1\cos(\xi t)\dd t=s(\xi)$, and
$\int\cos(\xi t)\dd\sigma=\int_{[0,1]}\cos(\xi t)\dd\waste$ because $\sigma$ is even. This is~\eqref{eq:loc-F}, and
\eqref{eq:loc-L} is the difference of~\eqref{eq:loc-F} at $0$ and at $\xi_0$. The right side of~\eqref{eq:loc-L} is
nonnegative, so $K_0\le m^2\le\Mbound$, and $S=m^2-2$. Finally, $1-\cos\xi_0t$ increases on $[0,\pi/\xi_0]$ and decreases
on $[\pi/\xi_0,1]$, since $\pi<\xi_0<2\pi$. Its minimum on $[t,1]$ is therefore attained at an end point.
\end{proof}
At $t=0.2$ the last bound is less than $0.00612$.

\begin{lem}\label{lem:loc-ratio}
For $\xi>0$ put $r(\xi)=(1-\cos\xi)/(1-\cos\xi_0)$ if $\xi\le\xi_0$ and $r(\xi)=(\xi/\xi_0)^2$ if $\xi\ge\xi_0$. Then
$1-\cos\xi t\le r(\xi)\,(1-\cos\xi_0t)$ for all $t\in[0,1]$. \status{Lean}
\end{lem}
\begin{proof}
The case $t=0$ is immediate. Write $q=\xi/\xi_0$, $y=\xi_0/2$ and
$x=ty$. We use $1-\cos\theta=2\sin^2(\theta/2)$.

\emph{Case $0<q\le1$.} The numerator of the derivative of
$\sin(qx)/\sin x$ is $q\cos(qx)\sin x-\sin(qx)\cos x$. It vanishes
at zero and has derivative $(1-q^2)\sin(qx)\sin x\ge0$ on $[0,y]$.
Thus the quotient is nondecreasing up to $y$ and its square is
bounded by $r(\xi)$.

\emph{Case $q\ge1$.} Concavity of sine on $[0,\pi]$ gives
$x\sin z\le z\sin x$ for $x\le z\le\pi$. For $qx\le\pi$ this gives
$\abs{\sin(qx)}\le q\sin x$. If $qx>\pi$, then
\[
 y\le \pi\sin y\le qx\sin y\le qy\sin x,
\]
where the first inequality follows from the numerical bounds after
\eqref{eq:loc-constants}. Hence $q\sin x\ge1$. This argument is
formalized in \file{SineRatio.lean} and \file{RootIntervals.lean}.
\end{proof}

\begin{lem}\label{lem:loc-size}
For every competitor and every $\xi>0$ the inequalities~\eqref{eq:loc-size} hold. \status{Lean}
\end{lem}
\begin{proof}
By~\eqref{eq:loc-F}, $\abs{\fmu(\xi)}^2=s(\xi)+S-\int(1-\cos\xi t)\dd\waste$. This is at most $s(\xi)+\Mbound-2$. Put
$I=\int(1-\cos\xi_0t)\dd\waste$ and $\varepsilon=m^2-K_0$. By Lemma~\ref{lem:loc-first}, $0\le I\le\varepsilon\le\varepsilon_0$
and $S=K_0-2+\varepsilon$. By Lemma~\ref{lem:loc-ratio},
\[
 \abs{\fmu(\xi)}^2\ge s(\xi)+K_0-2+\varepsilon-r(\xi)I\ge s(\xi)+K_0-2-(r(\xi)-1)_+\varepsilon_0 .\qedhere
\]
\end{proof}

\begin{lem}[The two ends]\label{lem:loc-ends}
For a feasible $\mu$ and $0<t\le1$: $\mu([0,t))\,\mu((1-t,1])\ge t$. \status{Lean}
\end{lem}
\begin{proof}
If $x,y\in[0,1]$ and $y-x>1-t$, then $x<t$ and $y>1-t$. So the product is at least $(\mu\ac\mu)((1-t,1])\ge t$.
\end{proof}

\begin{lem}[Cones]\label{lem:loc-cones}
Let $\mu$ be feasible, $0<t\le1$, $0\le u<v$, $t+v\le1$, and suppose $\waste([1-t-v,1])\le B$. Put
$\chi=t/(t+v-u+\frac12B)$. Then
\[
 \mu([0,t))\ge\chi\,\mu([u,v])\qquad\text{and}\qquad \mu((1-t,1])\ge\chi\,\mu([1-v,1-u]).
\]
\status{Lean}
\end{lem}
\begin{proof}
If $x\in[u,v]$ and $y\in(1-t,1]$, then $y-x\in(1-t-v,1-u]\subset(0,1]$. On $(0,1]$ the waste $\sigma$ is $\frac12\waste$. Hence
\[
 \mu([u,v])\,\mu((1-t,1])\le(\mu\ac\mu)((1-t-v,1-u])\le t+v-u+\tfrac12B .
\]
By Lemma~\ref{lem:loc-ends}, $\mu((1-t,1])>0$ and $\mu([0,t))\ge t/\mu((1-t,1])\ge\chi\,\mu([u,v])$. The second inequality is
the first one for the reflected measure, which has the same waste.
\end{proof}

The next lemma uses a cluster of known mass at the left end. If $\mu$ has mass at least $A$ in $[0,d]$, then much mass
of $\mu$ near a point $z$ creates many pairs with lags near $z$; the total amount of such pairs is limited by Lebesgue
measure plus waste.

\begin{lem}[Cosine arches]\label{lem:loc-lobe}
Let $\mu$ be a competitor, $0<d<2g$, $d+g\le z\le1$, $\omega=\pi/(2g)$, and $\mu([0,d])\ge A>0$. Suppose that
\[
 A_\omega^2:=A^2-r(\omega)\Bigl(\varepsilon_0+2\Bigl(d-\frac{\sin\xi_0d}{\xi_0}\Bigr)\Bigr)>0,\qquad A_\omega>0 .
\]
Let $L(x)=\cos(\omega x)$ for $\abs x<g$ and $L(x)=0$ otherwise, and for $t\in[0,1]$ let
$L^\sharp(t)=\max_{0\le x\le d}L(t-z+x)$, that is,
\[
 L^\sharp(t)=\begin{cases}
 1,& z-d\le t\le z,\\ \cos\omega(t-z),& z<t<z+g,\\ \cos\omega(t-z+d),& z-d-g<t<z-d,\\ 0,&\text{otherwise.}\end{cases}
\]
Then
\begin{equation}\label{eq:loc-arch}
 A_\omega\int L(y-z)\dd\mu(y)\ \le\ \frac{1+\sin(\omega\min\{g,1-z+d\})}{\omega}+\frac12\int_{[0,1]}L^\sharp\dd\waste .
\end{equation}
\status{Lean}
\end{lem}
\begin{proof}
Let $\nu=\mu|_{[0,d]}$ and $\widehat\nu=\int\ee^{\ii\omega x}\dd\nu(x)$.

\emph{Step 1: $\abs{\widehat\nu}\ge A_\omega$.} Since $\nu\le\mu$, since differences of points of $[0,d]$ lie in $[-d,d]$,
and by Lemma~\ref{lem:loc-ratio},
\begin{align*}
 \mass\nu^2-\abs{\widehat\nu}^2&=\iint\bigl(1-\cos\omega(x-y)\bigr)\dd\nu\dd\nu
 \le\int_{[-d,d]}(1-\cos\omega t)\dd(\mu\ac\mu)(t)\\
 &\le r(\omega)\Bigl[\int_{-d}^d(1-\cos\xi_0t)\dd t+\int_{[0,d]}(1-\cos\xi_0t)\dd\waste(t)\Bigr]
 \le r(\omega)\Bigl[2\Bigl(d-\frac{\sin\xi_0d}{\xi_0}\Bigr)+\varepsilon_0\Bigr].
\end{align*}
The last step is Lemma~\ref{lem:loc-first}. Now use $\mass\nu\ge A$.

\emph{Step 2.} The numbers $\ee^{\ii\omega x}$, $0\le x\le d$, lie on an arc of length $\omega d<\pi$. Hence
$\widehat\nu=\abs{\widehat\nu}\,\ee^{\ii\omega x_1}$ for some $x_1\in[0,d]$.

\emph{Step 3.} Put $z'=z-x_1$, so $z-d\le z'\le z$ and $z'\ge g$. We claim that for every $y\in[0,1]$
\[
 \abs{\widehat\nu}\,L(y-z)\le\int L(y-x-z')\dd\nu(x).
\]
The right side is nonnegative, so we may assume $\abs{y-z}<g$. For $x\in[0,d]$ we have
$\abs{y-x-z'}=\abs{(y-z)+(x_1-x)}<g+d<3g$. On $(-3g,3g)$ we have $L(x)\ge\cos\omega x$: equality holds for $\abs x<g$, and
$\cos\omega x\le0$ for $g\le\abs x\le3g$. Therefore the right side is at least
$\int\cos\omega(y-x-z')\dd\nu(x)=\operatorname{Re}\bigl(\ee^{-\ii\omega(y-z')}\widehat\nu\bigr)
=\abs{\widehat\nu}\cos\omega(y-z'-x_1)=\abs{\widehat\nu}\,L(y-z)$.

\emph{Step 4.} Integrate over $\mu(\mathrm dy)$ and use $\nu\le\mu$ and $L\ge0$. The support of $t\mapsto L(t-z')$ lies in
$t\ge z'-g\ge0$, and this function vanishes at $t=0$. So
\[
 \abs{\widehat\nu}\int L(y-z)\dd\mu(y)\le\int_{(0,1]}L(t-z')\dd(\mu\ac\mu)(t)
 =\int_0^1L(t-z')\dd t+\frac12\int_{(0,1]}L(t-z')\dd\waste(t).
\]
The first integral is $\omega^{-1}\bigl(1+\sin(\omega\min\{g,1-z'\})\bigr)$, and $1-z'\le1-z+d$, while $\sin\omega x$ increases on
$[0,g]$. In the second integral $L(t-z')=L(t-z+x_1)\le L^\sharp(t)$. Since $\abs{\widehat\nu}\ge A_\omega$ and the integral on the left is
nonnegative, \eqref{eq:loc-arch} follows. The explicit form of $L^\sharp$ follows from the fact that $t-z+x$ runs through
$[t-z,t-z+d]$; note $d<2g$ and that $L^\sharp$ is continuous.
\end{proof}

\subsection{The linear inequalities}\label{app:loc-inequalities}

\begin{defn}\label{defn:loc-description}
A \emph{description} consists of frequencies $\xi_1,\dots,\xi_K>0$; for each $j$ either a closed arc
$[\vartheta_j-D_j,\vartheta_j+D_j]$ or the entry ``free''; for each $j$ an interval $[n_j^-,n_j^+]$ with $0\le n_j^-\le n_j^+$ and
$n_j^+>0$; and a finite list of \emph{window statements}, each of one of the forms
\begin{equation}\label{eq:loc-windows}
 \mu([0,d))\ge A,\qquad \mu([u,v])\le B,\qquad \waste([u,v])\le B .
\end{equation}
A competitor \emph{belongs} to the description if $\abs{\fmu(\xi_j)}^2\in[n_j^-,n_j^+]$ for all $j$, if for every $j$ that is not
free some argument of $\fmu(\xi_j)$ lies in the arc, and if all window statements hold.
\end{defn}
Every real number is an argument of $0$. The form of~\eqref{eq:loc-windows} matters: lower bounds are for half-open windows,
upper bounds for closed windows. These are the stronger forms.

Let $\mu$ belong to a description. Write $c_j=\fmu(\xi_j)$. All the following inequalities hold for $\mu$; all are linear
in $(\mu,\waste)$. In~\eqref{eq:loc-I1}--\eqref{eq:loc-I3}, $m$ stands for $\int1\dd\mu$ and $S$ for $\int1\dd\waste$.
\begin{align}
 &(m_0+m_1)\,m-S\ge2+m_0m_1. \label{eq:loc-I1}\\
 &-S\ge-(\Mbound-2). \label{eq:loc-I2}\\
 &2qm+S\ge-2-q^2 && (q\in\R). \label{eq:loc-I3}\\
 &\int\cos(\xi_jt)\dd\waste+2\operatorname{Re}(\bar zc_j)\ge-s(\xi_j)-\abs z^2 && (z\in\mathbb C). \label{eq:loc-I4}\\
 &\operatorname{Re}(\ee^{-\ii\vartheta_j}c_j)-\varsigma_j\cos D_j\!\int\!\cos(\xi_jt)\dd\waste
 \ge\cos D_j\bigl(l_j+\varsigma_js(\xi_j)\bigr) && (D_j\le\tfrac\pi2). \label{eq:loc-I5}\\
 &\sin D_j\operatorname{Re}(\ee^{-\ii\vartheta_j}c_j)\pm\cos D_j\operatorname{Im}(\ee^{-\ii\vartheta_j}c_j)\ge0
 && (D_j\le\tfrac\pi2). \label{eq:loc-I6}\\
 &u\,\mu([0,t))+v\,\mu((1-t,1])\ge2\sqrt{uvt} && (u,v\ge0). \label{eq:loc-I7}\\
 &\mu([0,t))-\chi\mu([u,v])\ge0,\quad \mu((1-t,1])-\chi\mu([1-v,1-u])\ge0 &&\text{(cones)}. \label{eq:loc-I8}\\
 &-A_\omega\int L(y-z)\dd\mu(y)+\tfrac12\int L^\sharp\dd\waste\ge-\frac{1+\sin(\omega\min\{g,1-z+d\})}\omega
 &&\text{(arches)}. \label{eq:loc-I9}\\
 &\mu([0,d))\ge A,\quad -\mu([u,v])\ge-B,\quad -\waste([u,v])\ge-B &&\text{(windows)}. \label{eq:loc-I10}
\end{align}
Here $\varsigma_j:=1/\bigl(\sqrt{n_j^-}+\sqrt{n_j^+}\bigr)$ and $l_j:=\varsigma_j\sqrt{n_j^-n_j^+}$, and $0<t\le1$ in~\eqref{eq:loc-I7}. In~\eqref{eq:loc-I8} the
numbers $t,u,v$ satisfy the hypotheses of Lemma~\ref{lem:loc-cones}, a statement $\waste([1-t-v,1])\le B$ is in the list, and
$0\le\chi\le t/(t+v-u+B/2)$. In~\eqref{eq:loc-I9} the numbers $d,g,z,A$ satisfy the hypotheses of
Lemma~\ref{lem:loc-lobe}, and $\mu([0,d))\ge A$ is in the list. In~\eqref{eq:loc-I10} the statement is in the list.

\begin{proof}[Proof of \eqref{eq:loc-I1}--\eqref{eq:loc-I10}]
\eqref{eq:loc-I1} is $(m-m_0)(m_1-m)\ge0$ with $m^2=2+S$; \eqref{eq:loc-I2} is Lemma~\ref{lem:loc-first};
\eqref{eq:loc-I3} is $(m+q)^2\ge0$; \eqref{eq:loc-I4} is $\abs{c_j+z}^2\ge0$ with~\eqref{eq:loc-F}.
For~\eqref{eq:loc-I5} and~\eqref{eq:loc-I6} let $c_j=\abs{c_j}\ee^{\ii(\vartheta_j+\delta)}$ with $\abs\delta\le D_j\le\pi/2$. Then
$\operatorname{Re}(\ee^{-\ii\vartheta_j}c_j)=\abs{c_j}\cos\delta\ge\abs{c_j}\cos D_j$. The function $\sqrt n$ is concave, and
$l_j+\varsigma_jn$ is its chord on $[n_j^-,n_j^+]$; so $\abs{c_j}\ge l_j+\varsigma_j\abs{c_j}^2$, and~\eqref{eq:loc-F} gives the
claim. The left side of~\eqref{eq:loc-I6} is $\abs{c_j}\sin(D_j\pm\delta)$ with $0\le D_j\pm\delta\le2D_j\le\pi$.
\eqref{eq:loc-I7} is the inequality between arithmetic and geometric mean with Lemma~\ref{lem:loc-ends}.
\eqref{eq:loc-I8} is Lemma~\ref{lem:loc-cones}, \eqref{eq:loc-I9} is Lemma~\ref{lem:loc-lobe}.
\end{proof}
The real linear forms are explicit: $\operatorname{Re}(\bar zc_j)=\int\bigl(\operatorname{Re}z\cos\xi_j(x-\tfrac12)
+\operatorname{Im}z\sin\xi_j(x-\tfrac12)\bigr)\dd\mu(x)$. So each of~\eqref{eq:loc-I1}--\eqref{eq:loc-I10} has the form
$\int f_i\dd\mu+\int g_i\dd\waste\ge b_i$, where $f_i$ and $g_i$ are trigonometric polynomials, step functions, or the arches
$L(\cdot-z)$ and $L^\sharp$.

\subsection{Certificates and break points}\label{app:loc-certificates}

Feasible measures may have atoms, and an atom may sit at a break point of a step function. So one has to say what the
infimum in~\eqref{eq:loc-C} means and which windows are closed. The following example shows that this is not a formality.
Take the ``hypothesis'' $\mu([0,d])\ge A$ with a \emph{closed} window. Away from the point $d$ we have $\one_{[0,d]}+\one_{[d,1]}=1$, and a
certificate that ignores the point $d$ would ``prove'' $\mu([d,1])\le m_1-A$. An atom of mass $m_1$ at $d$ satisfies the
hypothesis and violates the conclusion.

Let $\mathcal P\subset[0,1]$ be the finite set of all break points, with $0,1\in\mathcal P$. The \emph{cells} are the open
intervals between neighbouring break points. Let $\mathcal F$ be the space of functions defined on the union of the cells
that extend continuously to the closure of each cell. A \emph{side selection} $\epsilon$ assigns to every
$p\in\mathcal P\cap(0,1)$ one of the two signs $\pm$. For $\varphi\in\mathcal F$ let $\varphi^\epsilon$ be the function on
$[0,1]$ that equals $\varphi$ on the cells, the one-sided limit $\varphi(p\pm)$ at $p$ according to $\epsilon$, and
$\varphi(0+)$, $\varphi(1-)$ at $0$ and $1$. The map $\varphi\mapsto\varphi^\epsilon$ is linear, and $\varphi^\epsilon\ge\inf\varphi$, the
infimum being taken over the cells.

\begin{lem}[Certificates]\label{lem:loc-dual}
Let $\mu$ belong to a description. Let $(f_i,g_i,b_i)$ be finitely many of the
inequalities~\eqref{eq:loc-I1}--\eqref{eq:loc-I10} for this description, with $f_i,g_i$ read as elements of $\mathcal F$, let
$y_i\ge0$ and $f,g\in\mathcal F$. Define $R_\mu=f-\sum y_if_i$, $R_{\waste}=g-\sum y_ig_i$ on the cells and
\begin{equation}\label{eq:loc-beta}
 \beta:=\sum_iy_ib_i+m_1\min\bigl(0,\inf R_\mu\bigr)+(\Mbound-2)\min\bigl(0,\inf R_{\waste}\bigr).
\end{equation}
Then $\int f^\epsilon\dd\mu+\int g^{\epsilon'}\dd\waste\ge\beta$ for every choice of side selections $\epsilon,\epsilon'$. \status{paper}
\end{lem}
\begin{proof}
First, $\int f_i^\epsilon\dd\mu+\int g_i^{\epsilon'}\dd\waste\ge b_i$ for all $i$ and all $\epsilon,\epsilon'$. The functions
in~\eqref{eq:loc-I1}--\eqref{eq:loc-I6} and~\eqref{eq:loc-I9} are continuous, so nothing changes. For half-open windows with a
positive sign, $(\one_{[0,t)})^\epsilon$ is $\one_{[0,t)}$ or $\one_{[0,t]}$, hence at least $\one_{[0,t)}$; similarly
$(\one_{(1-t,1]})^\epsilon\ge\one_{(1-t,1]}$. For closed windows with a negative sign, $(-\one_{[u,v]})^\epsilon\ge-\one_{[u,v]}$. By linearity this
covers~\eqref{eq:loc-I7}, \eqref{eq:loc-I8} and~\eqref{eq:loc-I10}, also when break points of the two windows of a cone coincide.
Second, $f^\epsilon=R_\mu^\epsilon+\sum y_if_i^\epsilon$ and $g^{\epsilon'}=R_{\waste}^{\epsilon'}+\sum y_ig_i^{\epsilon'}$ hold at every
point of $[0,1]$. Integrate and use $\int R_\mu^\epsilon\dd\mu\ge m\min(0,\inf R_\mu)\ge m_1\min(0,\inf R_\mu)$ and
$S\le\Mbound-2$.
\end{proof}

The conclusion holds for \emph{every} side selection. When $0<d<1$,
the right limit of $f=\one_{[0,d]}$ at $d$ gives $\mu([0,d))\ge\beta$.
When $0<t<1$, the left limit of $f=\one_{[1-t,1]}$ at $1-t$ gives
$\mu((1-t,1])\ge\beta$. At width $1$ either test bounds only the
total mass. For $f=-\one_{[u,v]}$ with $u<v$, the right limit at $u$
and the left limit at $v$ give $\mu([u,v])\le-\beta$, also for $\waste$.
These choices give the strong window statements of~\eqref{eq:loc-windows}
needed in later certificates. For $f=\pm(\one_{[0,x]}-c\one_{[0,D]})$ or $f=p\,\one_{[0,d]}$ with a polynomial $p$ we take the closed
windows.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\begin{lem}[Deductions]\label{lem:loc-deductions}
Let $\mathfrak B$ be a description and $\beta$ a number~\eqref{eq:loc-beta} computed for it.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f=0$, $g=1$ and $\beta>\Mbound-2$, then no competitor belongs to $\mathfrak B$.
\item If $f$ is $\one_{[0,d]}$, $\one_{[1-t,1]}$ or $-\one_{[u,v]}$ and $g=0$, or if $f=0$ and $g=-\one_{[u,v]}$, then the corresponding strong window
 statement holds for all competitors in $\mathfrak B$. If $\beta>0$ in the case $-\one_{[u,v]}$, no competitor belongs to $\mathfrak B$.
\item Let $f(x)=\cos(\xi_j(x-\frac12)-\vartheta)$, $g=0$. Put $w=\beta/\sqrt{n_j^+}$ if $\beta>0$, and $w=\beta/\sqrt{n_j^-}$ if
 $\beta\le0<n_j^-$. If $w>1$, no competitor belongs to $\mathfrak B$. Otherwise every argument of $\fmu(\xi_j)$ has distance at most
 $\arccos\max(w,-1)$ from $\vartheta$, modulo $2\pi$. If $\beta\le0=n_j^-$ nothing is deduced.
\item If $f=0$ and $g(t)=\cos\xi_jt$, then $\abs{\fmu(\xi_j)}^2\ge s(\xi_j)+\beta$. If $g(t)=-\cos\xi_jt$, then
 $\abs{\fmu(\xi_j)}^2\le s(\xi_j)-\beta$.
\end{enumerate}
\status{paper}
\end{lem}
\begin{proof}
(a) $S\ge\beta>\Mbound-2$ contradicts Lemma~\ref{lem:loc-first}. (b) was shown above, and masses are nonnegative. (c) With
$c_j=\abs{c_j}\ee^{\ii\varphi}$ the certificate says $\abs{c_j}\cos(\varphi-\vartheta)\ge\beta$. If $\beta>0$, then $c_j\ne0$ and
$\cos(\varphi-\vartheta)\ge\beta/\abs{c_j}\ge\beta/\sqrt{n_j^+}$. If $\beta\le0<n_j^-$, then
$\cos(\varphi-\vartheta)\ge\beta/\abs{c_j}\ge\beta/\sqrt{n_j^-}$. (d) is~\eqref{eq:loc-F}.
\end{proof}
In (a) all multipliers may be multiplied by a common factor in $(0,1]$; they stay nonnegative. The first program uses this
freedom: for an infeasible problem the solver returns a direction of unboundedness, and the program evaluates it with the
factors $1$, $0.1$, $0.01$ and $0.001$. The second program uses the factor $1$ only.

\subsection{The chain of statements}\label{app:loc-chain}

\paragraph{Frequencies.} The frequencies are $\xi_j=j\xi_0/2$ for $1\le j\le18$ and $\xi_{18+i}=9\xi_0+3.1\,i$ for
$1\le i\le62$, rounded to binary64 numbers; the largest is $232.64068\ldots$. In all formulas a frequency is the stored binary64
number itself, so this rounding is not an error. The files contain $110$ different numbers: for $51\le j\le80$ the number $\xi_j$ was rounded in two ways in
different files of stage~9, with a difference of at most $5.7\cdot10^{-14}$. The two versions count as two frequencies. They never occur in the same description, and nothing is
transferred from one to the other (see the proof of Proposition~\ref{prop:loc-coverage}). Stage~0 uses $\xi_1,\dots,\xi_{12}$, stages 1--7 use
$\xi_1,\dots,\xi_{18}$, stage~8 up to $40$, stages~9 and~10 up to $80$ frequencies. All break points are multiples of
$1/4000$. A certificate uses~\eqref{eq:loc-I7} for at most $24$ values of $t$, all in $[0.001,0.5]$.

\paragraph{Stages 0--6: trees.} The \emph{root interval} of a frequency $\xi_j$ is the interval $[n_j^-,n_j^+]$ with
\begin{equation}\label{eq:loc-root}
 n_j^-=\max\bigl\{0,\ s(\xi_j)+K_0-2-(r(\xi_j)-1)_+\,\varepsilon_0\bigr\},\qquad n_j^+=s(\xi_j)+\Mbound-2 .
\end{equation}
By Lemma~\ref{lem:loc-size} it contains $\abs{\fmu(\xi_j)}^2$ for every competitor. The maximum is needed: the second number in the braces is $0$ for $j=2$ and
negative for $j\ge25$. Each of the stages 0--5 is a branching tree. Its root has free arguments
and the root intervals; only in stage~0 the argument of $\fmu(\xi_1)$ is restricted at the root, by the reflection (see the proof of Proposition~\ref{prop:loc-coverage}). An inner node cuts one arc into two or more. A leaf is either empty (Lemma~\ref{lem:loc-deductions}(a)) or
carries a certificate of the conclusion of the stage. Stage~6 is one tree in which the list of window statements grows: at
sixteen moments a statement is certified simultaneously in \emph{all} nodes that are alive at that moment; from then on it is
available in all of them. In the stages 0--6 only arguments are cut; the intervals $[n_j^-,n_j^+]$ remain the root intervals in all nodes.
Tables~\ref{tab:loc-trees} and~\ref{tab:loc-claims} give the details.

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cllrrrcc@{}}
\toprule
 & & & & \multicolumn{2}{c}{certificates} & \multicolumn{2}{c}{smallest margins (empty; claim)}\\
\cmidrule(lr){5-6}\cmidrule(l){7-8}
stage & hypotheses & conclusion & splits & empty & claim & first verifier & second verifier\\
\midrule
0 & none & \begin{tabular}[t]{@{}l@{}}$\mu([0,0.1))\ge0.5$ or\\ $\mu((0.9,1])\ge0.5$\end{tabular} & 1\,124 & 1\,843 & 60 & \sci{1.4}{5}, \sci{5.3}{5} & \sci{1.5}{5}, \sci{5.6}{5}\\
1 & $\mu([0,0.1))\ge0.5$ & $\mu([0,0.1))\ge0.55$ & 163 & 306 & 26 & \sci{1.5}{4}, \sci{1.5}{3} & \sci{1.5}{4}, \sci{1.5}{3}\\
2 & $\mu([0,0.1))\ge0.55$ & $\mu([0,0.1))\ge0.58$ & 292 & 473 & 56 & \sci{5.3}{5}, \sci{1.9}{4} & \sci{6.3}{5}, \sci{1.9}{4}\\
3 & $\mu([0,0.1))\ge0.58$ & $\mu([0,0.08))\ge0.55$ & 391 & 560 & 66 & \sci{3.3}{5}, \sci{5.8}{5} & \sci{3.5}{5}, \sci{6.2}{5}\\
4 & $\mu([0,0.1))\ge0.58$ & $\mu([0,0.1])\le0.655$ & 70 & 112 & 45 & \sci{1.2}{4}, \sci{8.8}{6} & \sci{1.2}{4}, \sci{9.4}{6}\\
5 & \begin{tabular}[t]{@{}l@{}}$\mu([0,0.1))\ge0.58$,\\ $\mu([0,0.1])\le0.655$\end{tabular} & $\mu([0.1,0.16])\le0.06$ & 179 & 299 & 35 & \sci{6.4}{6}, \sci{2.7}{4} & \sci{7.4}{6}, \sci{2.8}{4}\\
6 & \begin{tabular}[t]{@{}l@{}}conclusions of\\ stages 2--5\end{tabular} & Table~\ref{tab:loc-claims} & 1\,196 & 1\,576 & 1\,586 & \sci{1.1}{5}, \sci{6.8}{6} & \sci{1.3}{5}, \sci{8.8}{6}\\
\bottomrule
\end{tabular}
\caption{The branching trees. For an empty leaf the margin is $\beta-(\Mbound-2)$; for a claim it is the certified value minus
the bound needed for the conclusion. In stage~0 the 60 claim leaves are 29 for the left and 31 for the right end. Margins are
rounded to two digits. In stage~6 the $1\,586$ certificates for claims belong to the 16 statements of Table~\ref{tab:loc-claims}, and 125 nodes remain alive.}\label{tab:loc-trees}
\end{table}

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}rlr@{\qquad}rlr@{}}
\toprule
no. & statement & nodes & no. & statement & nodes\\
\midrule
1 & $\mu([0.08,0.16])\le0.08703$ & 57 & 9 & $\mu([0.08,0.16])\le0.05552$ & 103\\
2 & $\mu([0,0.1])\le0.64604$ & 77 & 10 & $\mu([0,0.1])\le0.64455$ & 114\\
3 & $\mu([0,0.06))\ge0.41367$ & 68 & 11 & $\mu([0,0.06))\ge0.49507$ & 115\\
4 & $\mu([0,0.08))\ge0.55622$ & 74 & 12 & $\mu([0,0.08))\ge0.57621$ & 118\\
5 & $\mu([0,0.1))\ge0.58861$ & 83 & 13 & $\mu([0,0.1))\ge0.59356$ & 124\\
6 & $\mu([0.1,0.16])\le0.03739$ & 90 & 14 & $\mu([0.1,0.16])\le0.03189$ & 128\\
7 & $\mu([0,0.05))\ge0.27558$ & 91 & 15 & $\mu([0,0.05))\ge0.29788$ & 129\\
8 & $\mu([0.06,0.16])\le0.15076$ & 90 & 16 & $\mu([0.06,0.16])\le0.12339$ & 125\\
\bottomrule
\end{tabular}
\caption{The window statements of stage~6, in the order in which they were certified. ``Nodes'' is the number of nodes alive
at that moment, each with its own certificate; the sum is $1\,586$.}\label{tab:loc-claims}
\end{table}

\paragraph{Arches and cones.} Arches~\eqref{eq:loc-I9} are used in stages 1--8, with $g\in\{0.1,0.2\}$, with
$d\in\{0.03,0.05,0.06,0.08,0.1\}$, and with $z=1,0.95,0.9,\dots$ as long as $z\ge d+g$. Cones~\eqref{eq:loc-I8} are used in
stages 9 and~10, with $t\ge0.0005$.

\paragraph{Stage 7: the hull.} The 125 surviving nodes are replaced by one description: for each $j$ an arc that contains the
$j$th arcs of all of them modulo $2\pi$, or ``free'', and an interval that contains the root interval, which is the same for all nodes. It is then improved in 27 \emph{steps}. A step consists of finitely many
certificates, all computed from the same description $\mathfrak B$, with the window statements known before the step. Their
conclusions (Lemma~\ref{lem:loc-deductions}(b)--(d)) are then used together to form the next description. After the 27 steps the arc of
$\fmu(\xi_{15})$, $\xi_{15}=\frac{15}2\xi_0$, is $[2.0227,3.5229]$.

\paragraph{Stage 8: sixteen arcs.} This arc is cut into 16 arcs of equal length $0.0937576$, and each of the 16 resulting
descriptions is improved by further steps. The number of frequencies grows to $K$. Six of the arcs survive; the other ten are
proved empty (Table~\ref{tab:loc-sixteen}).

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}rcrrll@{}}
\toprule
 & left end & & & \multicolumn{2}{c}{outcome}\\
\cmidrule(l){5-6}
arc & of the arc & $K$ & certificates & first verifier & second verifier\\
\midrule
0 & 2.0227 & 40 & 1\,677 & survives & survives\\
1 & 2.1165 & 40 & 1\,721 & survives & survives\\
2 & 2.2102 & 40 & 1\,799 & survives & survives\\
3 & 2.3040 & 40 & 1\,742 & survives & survives\\
4 & 2.3978 & 40 & 1\,830 & survives & survives\\
5 & 2.4915 & 40 & 1\,980 & survives & survives\\
6 & 2.5853 & 40 & 1\,085 & empty interval, \sci{3.0}{3} & empty interval, \sci{1.6}{5}\\
7 & 2.6790 & 32 & 972 & negative mass, \sci{1.6}{3} & (a), $>1$\\
8 & 2.7728 & 32 & 992 & empty arc, \sci{1.9}{2} & empty arc, \sci{1.9}{2}\\
9 & 2.8665 & 24 & 406 & negative mass, \sci{8.8}{4} & (a), $>1$\\
10 & 2.9603 & 24 & 317 & (a), \sci{1.78}{4} & (a), \sci{1.79}{4}\\
11 & 3.0541 & 18 & 350 & negative mass, \sci{2.0}{4} & (a), $>1$\\
12 & 3.1478 & 18 & 126 & empty arc, \sci{2.7}{3} & empty arc, \sci{2.8}{3}\\
13 & 3.2416 & 18 & 72 & empty arc, 0.25 & empty arc, 0.25\\
14 & 3.3353 & 18 & 55 & empty arc, \sci{6.4}{2} & empty arc, \sci{6.4}{2}\\
15 & 3.4291 & 18 & 46 & empty arc, \sci{3.9}{2} & empty arc, \sci{3.9}{2}\\
\bottomrule
\end{tabular}
\caption{Stage 8. The reasons for emptiness: an arc or an interval for a modulus has negative length (the number is the
amount); a window has a certified negative mass (Lemma~\ref{lem:loc-deductions}(b)); or Lemma~\ref{lem:loc-deductions}(a) applies, written
``(a)'', with the margin shown. The amounts are rounded to the digits printed. The certificates are those of the first verifier; their sum is $15\,170$.}\label{tab:loc-sixteen}
\end{table}

\paragraph{Stage 9: halves and quarters.} Bisect each of the six arcs of $\fmu(\xi_{15})$ contracted in stage~8.
With up to 56 frequencies, eight halves survive. Bisect these again and use up to 80 frequencies.
The twelve surviving quarters (Table~\ref{tab:loc-refinement}) give the boxes of
Theorem~\ref{thm:localization}. The initial cuts, rounded to six decimal places, are
\begin{gather*}
 2.049024,\ 2.065785,\ 2.082546,\ 2.099516,\ 2.116486,\ 2.139925,\ 2.163365,\\
 2.186804,\ 2.210244,\ 2.233683,\ 2.257123,\ 2.280562,\ 2.304001
\end{gather*}
Stage~9 raises the first lower endpoint from $2.049024$ to $2.049246$ at this precision.
The other endpoints remain unchanged.

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcrrll@{}}
\toprule
 & & & & \multicolumn{2}{c}{outcome}\\
\cmidrule(l){5-6}
part & arc of $\arg\fmu(\xi_{15})$ & $K$ & certificates & first verifier & second verifier\\
\midrule
arc 0, halves & $2.0486\,|\,2.0825\,|\,2.1165$ & 56 & 2\,811 & survive & survive\\
arc 1, halves & $2.1165\,|\,2.1634\,|\,2.2102$ & 56 & 2\,272 & survive & survive\\
arc 2, halves & $2.2102\,|\,2.2571\,|\,2.3040$ & 56 & 3\,439 & survive & survive\\
arc 3, halves & $2.3040\,|\,2.3509\,|\,2.3978$ & 56 & 2\,910 & survive & survive\\
arc 4, half 1 & $[2.3978,2.4446]$ & 52 & 782 & (a), \sci{1.44}{2} & (a), \sci{1.75}{2}\\
arc 4, half 2 & $[2.4446,2.4915]$ & 48 & 313 & empty arc, \sci{2.2}{2} & empty arc, \sci{2.65}{2}\\
arc 5, half 1 & $[2.4915,2.5293]$ & 48 & 118 & (a), \sci{2.41}{2} & (a), \sci{2.58}{2}\\
arc 5, half 2 & $[2.5293,2.5670]$ & 48 & 69 & (a), \sci{3.07}{2} & (a), \sci{3.25}{2}\\
\midrule
arc 0, quarters & boxes 1--4 & 80 & 5\,486 & survive & survive\\
arc 1, quarters & boxes 5--8 & 80 & 5\,891 & survive & survive\\
arc 2, quarters & boxes 9--12 & 80 & 6\,086 & survive & survive\\
arc 3, quarter 1 & $[2.3040,2.3274]$ & 80 & 1\,037 & negative mass, \sci{1.3}{2} & empty arc\\
arc 3, quarter 2 & $[2.3274,2.3509]$ & 80 & 678 & empty arc, \sci{4.6}{3} & empty arc, \sci{8.2}{4}\\
arc 3, quarter 3 & $[2.3509,2.3646]$ & 64 & 188 & (a), \sci{1.24}{2} & (a), \sci{1.65}{2}\\
arc 3, quarter 4 & $[2.3646,2.3782]$ & 64 & 97 & empty arc, \sci{6.1}{3} & empty arc\\
\bottomrule
\end{tabular}
\caption{Stage 9. Notation as in Table~\ref{tab:loc-sixteen}. Where no amount is given, the deduced arc does not meet the known arc. The sum of the certificates is $32\,177$. End points are
rounded to four decimals. Arc~5 had been contracted to $[2.4915,2.5670]$ in stage~8, and the second half of arc~3 to $[2.3509,2.3782]$ before it
was cut into quarters.}\label{tab:loc-refinement}
\end{table}

\paragraph{Stage 10: final functionals.} In each of the twelve boxes 236 functionals are bounded below: $S$ itself; $71$
windows of $\mu$; $19$ windows of $\waste$; $25$ first and second moments of $\mu|_{[0,d]}$; and $120$ combinations
$\pm(\mu([0,x])-c\,\mu([0,D]))$. The proof uses only those in Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs}
and~\ref{tab:loc-closeness}.

\subsection{Coverage}\label{app:loc-coverage}

\begin{prop}\label{prop:loc-coverage}
Let $\mu$ be a competitor. Assume that every certificate listed in Tables~\ref{tab:loc-trees}--\ref{tab:loc-refinement} is valid,
that is, that $\beta$ in~\eqref{eq:loc-beta} is at least the value used. Then $\mu$ or $\mur$ belongs to one of the twelve
final descriptions, up to an error of at most $10^{-13}$ in the ends of the arcs. \status{paper + Certificate~\ref{cert:localization-chain}}
\end{prop}
\begin{proof}
\emph{Stage 0.} We have $\widehat{\mur}(\xi)=\overline{\fmu(\xi)}$. So for $\mu'=\mu$ or $\mu'=\mur$ some argument of $\widehat{\mu'}(\xi_1)$ lies in
$[-\pi,0]$, and the root of the tree of stage~0 is the description with this arc for $\xi_1$ and with all other arguments free. By
Lemma~\ref{lem:loc-size}, $\mu'$ belongs to the root. If $\mu'$ belongs to an inner node, it belongs to at least one child, because
the closed child arcs cover the parent arc. The tree is finite. So $\mu'$ belongs to a leaf. The leaf is not empty; hence
$\mu'([0,0.1))\ge0.5$ or $\mu'((0.9,1])\ge0.5$. Consequently $\mu$ or $\mur$, which we now call $\mu$, satisfies
$\mu([0,0.1))\ge0.5$. There is no further reflection.

\emph{Stages 1--5.} The same argument, with free arguments at the root, shows that this $\mu$ satisfies the conclusion of each stage;
the hypotheses of each stage are conclusions of earlier ones.

\emph{Stage 6.} The invariant is: $\mu$ belongs to some node that is alive, and $\mu$ satisfies all window statements known so far. A split
preserves it. The removal of an empty node preserves it. A statement is added only after it has been certified in all nodes alive,
so it holds for $\mu$ whichever node $\mu$ belongs to.

\emph{Stages 7--9.} The hull contains each of the 125 nodes. In a step, all certificates are computed for a description to
which $\mu$ belongs. By Lemma~\ref{lem:loc-deductions}, $\mu$ satisfies all conclusions, so it belongs to the intersection of
$\mathfrak B$ with them. The program then takes as the next description any description that contains this intersection; it uses the
union of what it has deduced and of what the search program had recorded. If a contraction leaves two separate arcs, the first program
ignores the contraction, and the second takes an arc containing both. A new frequency enters as free, with its root
interval~\eqref{eq:loc-root}. When an arc is cut into 16 or 2 parts, the first and last cut points are moved outwards, if necessary, to
the ends of the parent arc, and the program checks that all parts are present. A part is dropped only if it is empty.

\emph{Frequencies.} An arc or an interval that has been proved for $\fmu(\xi)$ says nothing about $\fmu(\xi')$ with $\xi'\ne\xi$, however close $\xi'$ is. The programs
therefore identify a frequency by its binary64 value. When a description is passed from one certificate file to the next, both programs check that the list of frequencies of the
file is the list of the description, or continues it, with equality of binary64 numbers. The numbers added at the end enter as new frequencies, with a free argument and
the root interval, even if they differ only by rounding from a number used in another file.

\emph{Rounded end points: moduli.} There is no tolerance for $\abs{\fmu(\xi_j)}^2$. Both programs round the intervals $[n_j^-,n_j^+]$ outward
(Sections~\ref{app:loc-float} and~\ref{app:loc-ball}), so $\abs{\fmu(\xi_j)}^2\in[n_j^-,n_j^+]$ holds exactly for the stored binary64 numbers.

\emph{Rounded end points: arcs.} It remains to say what ``some argument lies in the arc'' means for arcs with binary64 end points. We allow the
distance $10^{-13}$, modulo $2\pi$, and check that the invariants survive in the first program; the second rounds all arcs outward (Section~\ref{app:loc-ball}).
A free argument has a representative in $[-\pi,\pi]$, whose distance from the arc with ends $\pm\mathrm{fl}(\pi)$ is less than $10^{-15}$,
where $\mathrm{fl}(\pi)$ is the binary64 number nearest to~$\pi$.
Cutting an arc at a common binary64 point loses nothing. Whenever a certificate uses an arc, $D_j$ is enlarged by $10^{-11}$, so the
certificate is valid for all arguments within the tolerance. In a contraction the program uses the half-length
$\arccos w+10^{-12}$; rounding in its evaluation is below $10^{-14}$. So the argument $\varphi$ lies in one of the arcs $J+2\pi k$ of
this half-length, at a distance of more than $9\cdot10^{-13}$ from its ends. As $\varphi$ has distance at most $10^{-13}$ from the known arc
$[l,h]$, this arc meets that $J+2\pi k$. So a true component is never discarded, and $\varphi$ has distance at most $10^{-13}$ from the
intersection. For the same reason an arc is declared empty only if its computed length is below $-10^{-12}$. The only operation that
could increase the error is the shift of a stored arc by a multiple of $2\pi$ in floating point, which costs less than $10^{-14}$. This happens
when the hull of stage~7 is formed, once for the arc of $\xi_8$ in each of the 125 nodes, and four times later, once for $\xi_{32}$ in stage~8 and three times
for $\xi_{56}$ in stage~9. So no arc is shifted more than three times, and the error stays below $10^{-13}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:localization}]
By Proposition~\ref{prop:loc-coverage}, $\mu$ (after at most one reflection) belongs to one of the twelve descriptions. The arcs
$I_\ell$ in Table~\ref{tab:loc-boxes} are the final arcs of $\fmu(\xi_{15})$, rounded outward to four decimals. The rounding moves every end point by more
than $4\cdot10^{-6}$. This covers the tolerance $10^{-13}$. It also covers the difference between the exact number $\xi=\frac{15}2\xi_0$ in the theorem and the binary64 number
$\xi_{15}$, which is less than $1.4\cdot10^{-15}$: we have $\abs{\fmu(\xi)-\fmu(\xi_{15})}\le\frac12\abs{\xi-\xi_{15}}\,m<1.1\cdot10^{-15}$ because $\abs{x-\frac12}\le\frac12$ on $[0,1]$, and
$\abs{\fmu(\xi_{15})}>0.59$ by~\eqref{eq:loc-size}, so the arguments differ by less than $2\cdot10^{-15}$ modulo $2\pi$. The final certificates and Lemma~\ref{lem:loc-dual} give the inequalities in Tables~\ref{tab:loc-inputs}
and~\ref{tab:loc-closeness} and all entries in Table~\ref{tab:loc-boxes} except the two for $\eta$. For these, see (D2) and (D3) in
Section~\ref{app:loc-data}. Certificates~\ref{cert:localization-chain} and~\ref{cert:localization-ball} verify these claims. Certificate~\ref{cert:loc-bernstein} checks the same conclusions by a third method.
\end{proof}

\subsection{First verifier: binary64 with an a-priori error bound}\label{app:loc-float}

For each certificate the program must bound $\beta$ in~\eqref{eq:loc-beta} from below. Let $h=1/8000$. Since the break points are multiples of
$1/4000$, the residuals $R_\mu$ and $R_{\waste}$ are smooth on each interval $[ih,(i+1)h]$, one-sided limits being taken at the ends.

\paragraph{Discretization.} If $R$ is twice differentiable on an interval of length $h$ and $\abs{R''}\le M_2$, then $R$ is at least the minimum
of its two end values minus $h^2M_2/8$. (This is the error bound of linear interpolation.) The program uses
\begin{align*}
 M_2&=\sum_j\xi_j^2\sqrt{P_j^2+Q_j^2}+\sum_iy_iA_{\omega_i}\omega_i^2+M_2(f)&&\text{for }R_\mu,\\
 M_2&=\sum_j\xi_j^2\abs{T_j}+\tfrac12\sum_iy_i\omega_i^2+M_2(g)&&\text{for }R_{\waste},
\end{align*}
where $P_j,Q_j$ and $T_j$ are the coefficients of $\cos\xi_j(x-\frac12)$, $\sin\xi_j(x-\frac12)$ and $\cos\xi_jt$ in the residuals, the sums over $i$
run over the arches, and $M_2(f)$, $M_2(g)$ bound the second derivatives of the objective. The product $h^2M_2/8$ is increased by the relative amount $10^{-9}$, which
covers the rounding errors in its evaluation.

\paragraph{Trigonometric tables.} The values of $\cos$ and $\sin$ at the grid points are computed in binary64. Before a frequency is used, the $3\cdot8001$
values are compared with enclosures in 90-bit ball arithmetic. The program requires an error of at most $10^{-13}$; the largest error found is below
$2.7\cdot10^{-14}$.

\paragraph{Rounding.} Let $\mathsf u=2^{-53}$. If a sum of products is evaluated in binary64 with rounding to nearest, in any order,
and every term takes part in at most $N$ operations, then the error is at most $\frac{N\mathsf u}{1-N\mathsf u}\sum\abs{\text{terms}}$; see~\cite{higham}. If nested sums
are expanded, then no residual value and no constant $\sum y_ib_i$ in the computation has $800$ or more terms. For $N\le2000$ the bound is
$2.3\cdot10^{-13}\sum\abs{\text{terms}}$. With the table error the
total is less than $4\cdot10^{-13}\sum\abs{\text{terms}}$. The program accumulates upper bounds $\Sigma_\mu,\Sigma_{\waste},\Sigma_b$ of the three sums of absolute
values and subtracts
\[
 10^{-12}(1+\Sigma_\mu),\qquad10^{-12}(1+\Sigma_{\waste}),\qquad10^{-12}(1+\Sigma_b)
\]
from $\inf R_\mu$, from $\inf R_{\waste}$ and from $\sum y_ib_i$. The factors $m_1$ and $\Mbound-2$ in~\eqref{eq:loc-beta} are increased by a relative amount
$10^{-14}$. The largest $\Sigma$ that occurs is $6.5\cdot10^7$, and the three allowances together never exceed $1.3\cdot10^{-4}$; for most certificates they are far smaller. All values
and margins that we report are those after subtraction.

\paragraph{Intervals for the moduli.} The estimate just given concerns sums with given terms. The numbers $n_j^\pm$ enter the terms through $\sqrt{n_j^\pm}$, and near $0$ the square root
is not stable: an error of $10^{-16}$ in $n_j^-$ can change $\sqrt{n_j^-}$ by $10^{-8}$. Therefore errors in $n_j^\pm$ are not estimated but avoided. The program applies~\eqref{eq:loc-I5} and
Lemma~\ref{lem:loc-deductions}(c) with the stored binary64 numbers $n_j^\pm$, regarded as exact, and it only has to make sure that $[n_j^-,n_j^+]$ contains
$\abs{\fmu(\xi_j)}^2$. For this it rounds outward. In~\eqref{eq:loc-root} it first increases $\varepsilon_0$ by $10^{-12}$ and $r(\xi_j)$ by the relative amount $10^{-11}$. Then it adds
$10^{-12}$ to the upper end and subtracts $10^{-11}$ from the lower end, before it takes the maximum with $0$. So $n_2^-=0$ holds exactly. A bound obtained from
Lemma~\ref{lem:loc-deductions}(d) is moved outward by $10^{-13}$. Each of these amounts is more than $100$ times the rounding error that it has to cover.

\paragraph{Other constants.} The cosines and sines of $\vartheta_j$ and $D_j$, the numbers $\varsigma_j$, $l_j$, $s(\xi_j)$, $2\sqrt{uvt}$, and the arches with their constants are computed in binary64. Here we use IEEE
arithmetic and one more assumption: the library values of $\sin$, $\cos$, $\arccos$, $\arctan$ and $\sqrt{p^2+q^2}$ have errors below $5\cdot10^{-16}$ at the arguments that occur (the results are
at most $\pi$ in absolute value). The numbers
$\vartheta_j$ and $D_j$ may be regarded as exact, because the enlargement of $D_j$ by $10^{-11}$ covers their rounding. The relative error of $s(\xi_j)$ is below
$10^{-13}$, since $\abs{\sin\xi_j}>0.018$ for all $110$ frequencies. In the cones $\chi$ is rounded down. In the arches $A_\omega$ is rounded down and the constant in~\eqref{eq:loc-I9} is
rounded up, by factors that differ from $1$ by at least $10^{-12}$; the values of the arches on the grid have errors below $10^{-14}$. The inequality~\eqref{eq:loc-I5} with multiplier $y$ enters $\Sigma_\mu$ with
$2y$, $\Sigma_{\waste}$ with $y\varsigma_j$ and $\Sigma_b$ with $y(\sqrt{n_j^+}+\varsigma_j+1)$; the other inequalities enter with upper bounds for the absolute values of their terms. Consequently the errors
in the constants change the three sums by at most $10^{-13}$ times $\Sigma_\mu$, $\Sigma_{\waste}$ and $\Sigma_b$. Together with the $4\cdot10^{-13}$ above they stay below the allowance $10^{-12}$.
In Lemma~\ref{lem:loc-deductions}(c) the computed number $w$ is lowered by $10^{-15}(1+\abs w)$, which covers its rounding, and the angle is increased by $10^{-12}$.

\paragraph{Logic.} The program starts from no hypothesis and processes the stages in the order of Table~\ref{tab:loc-chain}. The certificate files contain
multipliers, cuts, and the descriptions recorded by the search program. The program trusts none of them. It checks that every multiplier is nonnegative
and finite; that every inner node of a tree is cut completely; that every window hypothesis is implied by a statement that it has itself
proved before, whose constant it uses; that the hypotheses of Lemmas~\ref{lem:loc-cones} and~\ref{lem:loc-lobe} hold; and that a node is dropped only
because of Lemma~\ref{lem:loc-deductions}. It keeps its own descriptions, as explained in the proof of Proposition~\ref{prop:loc-coverage}. A failed check stops
the program.

Three conditions on the input are not tested by this program: that the frequencies and the numbers $d,g$ of the arches are positive, and that a
statement added in the stages 6--9 is about a window of $\mu$ or $\waste$. They are tested by a separate scan of all 64 certificate files, which finds no violation: all
frequencies lie in $[2.2467,232.6407]$, all $g\in\{0.1,0.2\}$, all $d>0$. The second verifier excludes such inputs by its own checks.

\subsection{Second verifier: ball arithmetic}\label{app:loc-ball}

The second program was written from the mathematical statements alone. It shares with the first only the routine that reads the certificate files. It uses balls with an 80-bit midpoint throughout
(Arb~\cite{flint}, through python-flint). Every binary64 number in a certificate is converted exactly. The differences from the first program are the
following.
\begin{itemize}
\item \emph{Minima.} On each cell $[c-\rho,c+\rho]$, $\rho=1/16000$, a residual is bounded below by the minimum over $\abs x\le\rho$ of its second-order Taylor
 polynomial at the midpoint, minus $\rho^3M_3/6$, where $M_3$ bounds the third derivative. No interpolation bound is used.
\item \emph{Rounding.} There is no a-priori rounding bound; the radius of the ball contains the error. A value is used only through the lower end of its
 ball.
\item \emph{Constants.} The factor $\sqrt\Mbound$ replaces $m_1$ in~\eqref{eq:loc-beta}. The number $r(\omega)$ and the constants of the arches are recomputed in balls.
\item \emph{Hypotheses.} Window statements are compared exactly, without tolerance: a hypothesis is accepted only if a proved statement implies it as
 a statement about binary64 numbers. For the stages 0--5 the program prints the hypotheses and the conclusion of each tree, and it starts
 stage~6 from a list of the conclusions of stages 2--5. The script
 \file{checks/localization.py} checks that every hypothesis in this sequence
 occurs among earlier conclusions, starting with either alternative after
 the reflection in stage~0. The comparison uses the stored constants. Each
 margin in the six trees is greater than $10^{-6}$, so converting these
 constants to the decimals of Table~\ref{tab:loc-trees} is harmless.
 The ball program checks the later hypotheses directly.
\item \emph{Arcs and intervals.} All shifts, all contracted arcs and all intervals $[n_j^-,n_j^+]$ are rounded outward to binary64 numbers. The only tolerance is the enlargement of $D_j$ by $2^{-40}$, which covers the difference
 between $\pi$ and $\mathrm{fl}(\pi)$.
\end{itemize}
The program keeps its own descriptions. The two programs do not always stop at the same certificate when a part turns out to be empty; in total the second evaluates $57\,562$
certificates instead of $57\,745$. It accepts all of them, removes the same parts, and ends with the same twelve boxes. For each of the $2\,832$ final functionals
its lower bound is at least the one used in the combined table.

\paragraph{Why five translates suffice.}
In the ball calculation keep the following invariant for a finite arc
$[l,h]$. Some representative $u$ of the argument satisfies
$l-\epsilon\le u\le h+\epsilon$ with $\epsilon=10^{-15}$. This covers
the initial representation of $\pi$. Outward rounding of a translation,
taking a hull and cutting at shared endpoints all preserve the invariant.
The extra $2^{-40}$ in a certificate is larger than $\epsilon$.

In an intersection with $\abs{u-t}\le A$ modulo $2\pi$, take a
representative of $u$ in the expanded old interval closest to its centre
$c=(l+h)/2$. Its distance to $c$ is at most $\pi$, even for arcs of length
greater than $2\pi$. If $A<\pi$ and $\abs{u-t-2k\pi}\le A$, then
$\abs{k-(c-t)/(2\pi)}\le1$. The program checks the nearest integer to
the computed quotient and its two neighbours on either side. Each
candidate interval is formed by outward rounding. The test for
disjointness leaves a margin of $10^{-11}$. It therefore retains the
candidate containing $u$, and taking the maximum of the lower ends and
minimum of the upper ends preserves the same $\epsilon$. The use of a
rounded threshold in this strict comparison is safe since the other
endpoint is itself representable. Taking the hull of the retained
intersections preserves the invariant as well.

For completeness the error required of the quotient here is only
$\frac12$. In the 45 files of stages 7--9 there are $16\,573$ contraction
steps and $29\,801$ nonzero directions, and all input arc coordinates
have absolute value below $100$ (checked by \file{checks/localization.py}).
All intermediate endpoints have absolute value below $10^7$. Indeed,
while this holds, rounding the centre, subtracting the angle in
$[-\pi,\pi]$ and dividing by $2\pi$ cost less than $10^{-6}$ in the
quotient by the binary64 unit roundoff bound. In one intersection the
new endpoints are within $25$ of $c$ before clipping. Aligning an
interval to an input arc moves its centre to within $11$ of the input
centre and preserves its half-length to within $10^{-6}$, even for
the neighbouring shifts tried when forming a hull. Thus the maximum
absolute endpoint increases by at most $120$ per such operation on a
given coordinate. There are fewer than $50\,000$ operations on any
path, counting also the $125$ arcs at stage~7 and the subsequent
cuts. This proves the claimed bound by induction and shows that the
integer search includes the required $k$.

\paragraph{Checking the coverage across files.}
The same script compares the seventeen cut points in all sixteen files of
stage~8, including every common endpoint. It checks which children survive
and reconstructs all splits of stage~9 from their parent indices. There
are exactly twelve live leaves. It matches each final objective by leaf,
interval, sign and coefficients, and checks that the ball lower bound
dominates the input used in the tables. The counts from the ball program
are $22\,711+32\,019+2\,832=57\,562$. The command \verb|python3 -IB checks/localization.py --controls|
detects a missing child, a shift of one unit in the last binary place of a shared endpoint,
or an interchange of two dependent trees.

\begin{certificate}{localization}{Localization, binary64 verifier}\label{cert:localization-chain}
\certfield{Statement} For each of the $57\,745$ certificates of Table~\ref{tab:loc-chain} the number $\beta$ in~\eqref{eq:loc-beta} is at least the value used
in the chain: $\beta>\Mbound-2$ for an empty node; $\beta$ at least the stated bound for a claim; and for the final functionals, $\beta$ at least the value from which
Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs} and~\ref{tab:loc-closeness} are obtained by outward rounding. The structure of the tree is that of
Section~\ref{app:loc-chain}, and every hypothesis used has been proved before it is used.
\certfield{Arithmetic} IEEE binary64 with rounding to nearest and the a-priori error bound of Section~\ref{app:loc-float}; trigonometric tables validated in
90-bit ball arithmetic; outward rounding of the intervals for the moduli; library functions with errors below $5\cdot10^{-16}$ for the other constants; a separate scan of the input conditions.
\certfield{Success} The program ends without a failed check and reports 12 surviving boxes. Smallest margins, rounded to two digits: $6.4\cdot10^{-6}$ (empty node, stage~5) and
$6.8\cdot10^{-6}$ (claim, stage~6). The scan reports 64 files and no violation. One run takes less than two minutes on one core and less than 1~GB.
\certfield{Used in} Theorem~\ref{thm:localization}, Propositions~\ref{prop:loc-coverage} and~\ref{prop:data}.
\end{certificate}

\begin{certificate}{localization}{Localization, ball-arithmetic verifier}\label{cert:localization-ball}
\certfield{Statement} The same chain, with the descriptions deduced by the second program: $57\,562$ certificates, of which $22\,711$ belong to stages 0--8,
$32\,019$ to stage~9 and $2\,832$ to stage~10.
\certfield{Arithmetic} 80-bit ball arithmetic throughout (Section~\ref{app:loc-ball}); no rounding analysis is needed.
\certfield{Success} No certificate is rejected, and the surviving boxes are the twelve of Table~\ref{tab:loc-boxes}. Smallest margins, rounded down: $7.36\cdot10^{-6}$ (empty node), $8.8\cdot10^{-6}$
(claim). In stage~10 each value exceeds that of the first program; the smallest difference is $3.8\cdot10^{-12}$.
\certfield{Used in} Theorem~\ref{thm:localization}. It is independent of Certificate~\ref{cert:localization-chain}; either one suffices for the theorem. This one needs no assumption on
library functions.
\end{certificate}

\subsection{A shorter check using integer Bernstein coefficients}\label{app:loc-bernstein}

There is an alternative to sampling a mesh of $8000$ cells for every
dual functional. Use the same input multipliers and prove the two
residual bounds in Lemma~\ref{lem:loc-dual} on $125$ intervals, cutting
them further only at break points or where the lower bound is not
sharp enough. This check starts again at the six trees. It does not read the
stored outcomes of either verifier, including the table of final
functionals. We describe it separately since it reduces both the time and
the assumptions needed to verify the localization bounds.

\paragraph{One table for each frequency.}
Use the Bernstein basis $B_k(u)=\binom{19}{k}u^k(1-u)^{19-k}$ on $[0,1]$.
In bin $i=0,\ldots,124$, write $x=(i+u)/125$. For a frequency $0<\xi<233$,
including the arches, and a shift $a=0$ or $1/2$, put
\[
 P_i(u)=\exp\!\left(\ii\xi\left(\frac{2i+1}{250}-a\right)\right)
     \sum_{r=0}^{19}\frac{(\ii\xi/250)^r}{r!}(2u-1)^r.
\]
The real and imaginary parts approximate $\cos(\xi(x-a))$ and
$\sin(\xi(x-a))$ with uniform error at most
$(233/250)^{20}/20!<1/U$, where $U=2^{60}$.
Indeed each of the real sine and cosine derivatives has absolute value
at most $1$. The coefficient of $B_k$ in $(2u-1)^r$ is
\[
 \binom{19}k^{-1}\sum_{s=0}^r(-1)^{r-s}
 \binom rs\binom{19-r}{k-s}.
\]
This follows by expanding $(u-(1-u))^r(u+(1-u))^{19-r}$. A binomial
coefficient outside its usual range is zero. For $1,x,x^2$ use coefficients
$1$, $(i+k/19)/125$ and
$(i^2+2ik/19+k(k-1)/(19\cdot18))/125^2$.

Use Arb at $106$ bits to enclose these coefficients. For each coefficient
$c$ find an integer $c'$ and check $\abs{Uc-c'}<1$. Since the $B_k$ are
nonnegative and sum to $1$, the table divided by $U$ is accurate to
$2/U$ in function value throughout the bin. Both an arch and its two
shoulders use the same pair of trigonometric columns, with the phase
absorbed in the weights. The program checks the ratio constants of
Lemma~\ref{lem:loc-ratio} and the frequency range as it builds the tables.

\begin{lem}[Integer residual bound]\label{lem:loc-bernstein}
On the open cells let $R$ be a sum of $n$ terms $b_j f_j$, with $f_j$
one of these basis functions restricted to a window or the full interval.
Let $T>0$ and choose integers $w_j$ such that
\[
 \abs{U b_j/T-w_j}<1,\qquad \sum_j\abs{w_j}\le U .
\]
On each segment of a bin on which the active terms are fixed, use the
degree-$19$ polynomial with integer Bernstein coefficients
\[
 d_k=\left\lfloor U^{-1}\sum_{\text{active }j}w_j c'_{jk}\right\rfloor .
\]
The basis on this line is that of the whole bin. If $b\le0$ bounds all
these polynomials from below on their respective segments, then
\[
  \min(0,\inf R)\ \ge\ (b-n-2)T/U .
\]
\status{Lean + integer arithmetic}
\end{lem}
\begin{proof}
Dividing $R$ by $T$, replacing $b_j/T$ by $w_j/U$ costs at most $n/U$,
since $\abs{f_j}\le1$. Replacing the functions by their tables then
costs at most $2/U$ by the bound on the weights. Rounding the resulting
coefficients multiplied by $U$ down can only lower the polynomial.
Taking the infimum over segments gives the claim, including the two
one-sided traces at a break point.
\end{proof}

All break points have denominator dividing $4000=125\cdot32$. The kernel
uses the coefficient minimum on a whole bin, or bisects at $u=1/2$
by the de Casteljau algorithm, rounding each average down. The rounded
averages give lower bounds for the exact averages at every level.
Each of the two new coefficient lists therefore gives a lower
polynomial on its half. Recursion visits only halves meeting the
specified segment in positive length and keeps the lower of their
bounds. A lower bound on a larger interval also works on a smaller
one. Thus the stopping rules, including a depth limit, affect only
the strength of the certificate. If a node has all coefficients at
least the running minimum, it cannot invalidate that bound.

The kernel checks $\abs{c'_{jk}}\le3U$ and the weight sum before the
corresponding arithmetic. Every partial dot product has absolute value
at most $3U^2$, which fits in a signed $128$-bit word. Each $d_k$ and
each coefficient after bisection lies in $[-3U,3U]$, so that even a
sum or difference of two fits in a signed $64$-bit word. Both integer
divisions round towards $-\infty$, also on negative inputs. The choice
of a scale $T$ uses a floating-point estimate. The two inequalities in
the lemma are checked independently of that estimate.

As in Lemma~\ref{lem:loc-dual}, an endpoint atom sees one of the
two traces in each residual. At $0$ and $1$ only the inward trace is
available. In particular we never infer a lower bound on $[0,1)$
from a lower bound on total mass. We use $\sqrt{\Mbound}$ in place
of $m_1$ multiplying the nonpositive minimum in \eqref{eq:loc-beta}.
This is valid because $m\le\sqrt{\Mbound}$. The secant in
\eqref{eq:loc-I1} still uses $m_0,m_1$.

\paragraph{Replay at a fixed lower bound.}
For each nonempty list of terms, a second program,
\file{checks/bernstein_verify.c}, receives the same integer
weights and columns and just the claimed lower bound $b$.
It builds the single sorted partition given by all ends of bins
and all ends of windows. It sends each term to its full range of
segments before testing any segment. On each one it checks
a finite tree of inequalities. A leaf has all coefficients
at least $b$. At a branch it constructs the full triangle of
rounded averages, takes the two outer diagonals and checks the
children that intersect the segment in positive length.
Reaching a depth limit without a proof causes rejection.
This program uses shifts on nonnegative integers for division,
including $-1-\lfloor(-1-a)/2^s\rfloor$ when $a<0$.
It shares the inputs and the analytic estimates with the first
calculation. It does not read the search tree or use its pruning
decisions.

\paragraph{Formal implication.}
For a row $p$, let $A_xp$ have entries $(1-x)p_i+xp_{i+1}$.
The value of the degree-$n$ polynomial is $(A_x^np)_0$.
The two exact diagonals are $(A_{1/2}^ip)_0$ and
$(A_{1/2}^{n-i}p)_i$, $0\le i\le n$. Their polynomial values at $x$
are the original values at $x/2$ and $(1+x)/2$, respectively.
The file \file{Casteljau.lean} proves these identities.
The inductive predicate \id{Bernstein.Proof} checks just the leaves
and branches above. \id{Proof.lower} proves its implication
on a closed subinterval, including the case of a bisection point.
For the linear and quadratic columns the moment identities are
obtained by applying $A_x$ to the rows $i$ and $i(i-1)$.
For the trigonometric columns \file{DegreeElevation.lean} proves the
displayed binomial formula, and \file{BinTaylor.lean} proves the
Taylor error bound. Given the lattice enclosures, \id{Bernstein.bound}
then gives the stated allowance. On a segment use only its active
terms. Their number is at most $n$, so the allowance with $n$ works
on every segment. The zero residual is allowed separately.

The theorem \id{Branches.Frame.bernstein} applies the two bounds,
including the trace conditions at all break points, to
Lemma~\ref{lem:loc-dual}. This proves the generic inference used
by the calculation. The concrete multipliers, identities of each
active sum, enclosures, subdivision trees and branch coverage are
checked outside Lean.

\paragraph{Angular coverage.}
At stage 0 the argument of the first frequency may be taken nonpositive
by reflection. If the large end mass obtained is the right one, reflect
again before stage 1. In stages 0--5 we check every split and child.
The $2^{-40}$ enlargement of the half-width covers the difference between
$\pi$ and its binary64 representation here. In stage 6 we start with
outward rounded $\pm\pi$ and extend the outer children of each cut
to the parent ends when necessary. Each global window bound is used
only after proving it on every live node.

From stage 7 onwards the intervals for the arguments are real intervals
whose endpoints are rounded outwards. For example, intersecting $[l,h]$
with $\abs{u-\vartheta}\le D$ modulo $2\pi$ requires only translates
by $2k\pi$ with
\[
 (l-\vartheta-D)/(2\pi)\le k\le(h-\vartheta+D)/(2\pi).
\]
The program rounds both bounds outwards, tries every integer in the
enlarged interval and takes the hull of the nonempty intersections.
When the lower bound for a projection is nonpositive and the squared
modulus might vanish, no angle is excluded. A positive projection
lower bound and zero modulus upper bound are incompatible.

One subtlety is that a tighter arc changes the coefficients of the
linear forms in \eqref{eq:loc-I5}--\eqref{eq:loc-I6}, sometimes weakening
a bound obtained with fixed multipliers. After deriving an interval,
we are free to take its hull with a suggested interval, first shifting
by an integer number of turns for angles. The program uses the search
data only for such enlargements, for the choice of representatives,
and for the cuts and inequalities to try. All claimed objective values
in contraction steps are ignored. In particular a proposed interval
can never cut off a possible competitor. The common partition of
stage 8 and all later cuts are checked for coverage, including both
outside ends of each parent. A box can disappear only by a contradiction
in its derived bounds.

\begin{certificate}{checks/bernstein.py}{Localization from input multipliers}
\label{cert:loc-bernstein}
\certfield{Command} {\footnotesize\texttt{\detokenize{python3 -IB checks/bernstein.py }-{}-\detokenize{controls}}}.
A C compiler with signed $128$-bit integers is required.
\certfield{Arithmetic} \file{checks/bernstein_dual.py} forms the
two residuals by \eqref{eq:loc-I1}--\eqref{eq:loc-I10}.
The integer calculation of Lemma~\ref{lem:loc-bernstein} is in
\file{checks/bernstein_min.c}, with the separate replay just described.
The option {\footnotesize\texttt{-{}-\detokenize{first}}} checks both programs on four residuals, including
an interior minimum and both one-sided traces. It also checks rejection
of four invalid bounds differing by one unit.
The script \file{checks/bernstein.py}
checks the implications and passes the new lower bounds, rounded
down, to the rational comparisons in \file{checks/localization.py}.
\certfield{Success} All six trees pass, and the $16$ common statements
in stage 6 hold. The $125$ boxes at the end of stage 6 lead to $12$
final boxes. The program checks $236$ functionals in each of these boxes,
giving $57\,562$ certificates in all.
The comparisons with the four tables give \textup{(D1)--(D10)}, including
the reserve of $5.33\cdot10^{-8}$ below $81/128$.
\certfield{Used in} Theorem~\ref{thm:localization} and Proposition~\ref{prop:data}.
\end{certificate}

\subsection{The certified numbers of the twelve boxes, and proof of Proposition~\ref{prop:data}}\label{app:loc-data}

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rccccccccccccccc@{}}
\toprule
 & $10^6\cdot$ & $10^3\cdot$ & \multicolumn{11}{c}{$10^3\mu([u,0.16])\le$, for $u=$} & $10^3\cdot$ & $10^5\cdot$\\
\cmidrule(lr){4-14}
$\ell$ & $m_{2}$ & $m_{1}'$ & 0.015 & 0.02 & 0.025 & 0.03 & 0.035 & 0.04 & 0.06 & 0.08 & 0.1 & 0.12 & 0.14 & $\mu([\frac1{20},\frac15])$ & $\waste([\frac25,1])$\\
\midrule
1 & 6.441 & 0.341 & 20.406 & 15.012 & 9.920 & 6.996 & 5.190 & 3.979 & 1.773 & 1.002 & 0.646 & 0.480 & 0.474 & 6.128 & 6.638\\
2 & 8.256 & 0.657 & 35.232 & 20.514 & 13.334 & 9.259 & 6.760 & 5.122 & 2.230 & 1.247 & 0.800 & 0.592 & 0.578 & 6.830 & 8.162\\
3 & 8.719 & 0.974 & 40.291 & 22.931 & 14.656 & 10.039 & 7.244 & 5.458 & 2.339 & 1.305 & 0.834 & 0.609 & 0.590 & 7.011 & 8.592\\
4 & 8.821 & 1.288 & 43.899 & 24.292 & 15.272 & 10.356 & 7.400 & 5.521 & 2.354 & 1.305 & 0.831 & 0.596 & 0.573 & 7.072 & 8.307\\
5 & 10.083 & 1.727 & 54.076 & 29.275 & 18.141 & 12.216 & 8.722 & 6.504 & 2.731 & 1.507 & 0.956 & 0.679 & 0.645 & 7.665 & 9.452\\
6 & 10.032 & 2.158 & 58.519 & 30.463 & 18.524 & 12.398 & 8.783 & 6.505 & 2.691 & 1.475 & 0.933 & 0.653 & 0.610 & 7.575 & 9.104\\
7 & 9.861 & 2.589 & 62.808 & 31.084 & 18.478 & 12.108 & 8.495 & 6.284 & 2.566 & 1.391 & 0.880 & 0.610 & 0.558 & 7.324 & 8.464\\
8 & 9.586 & 3.017 & 67.964 & 31.281 & 17.889 & 11.485 & 7.957 & 5.810 & 2.336 & 1.264 & 0.794 & 0.548 & 0.490 & 6.953 & 7.522\\
9 & 9.134 & 3.445 & 68.390 & 29.337 & 16.315 & 10.363 & 7.128 & 5.183 & 2.059 & 1.107 & 0.693 & 0.477 & 0.415 & 6.376 & 6.470\\
10 & 8.725 & 3.872 & 67.727 & 28.000 & 14.673 & 8.949 & 6.010 & 4.303 & 1.666 & 0.896 & 0.559 & 0.385 & 0.327 & 5.691 & 5.315\\
11 & 7.951 & 4.290 & 59.584 & 19.860 & 9.922 & 5.949 & 3.965 & 2.829 & 1.092 & 0.580 & 0.361 & 0.250 & 0.203 & 4.571 & 3.261\\
12 & 7.157 & 4.616 & 37.380 & 10.781 & 4.928 & 2.798 & 1.806 & 1.266 & 0.474 & 0.250 & 0.155 & 0.106 & 0.082 & 3.464 & 1.382\\
\bottomrule
\end{tabular}
\caption{Certified upper bounds, rounded up. Here and in Table~\ref{tab:loc-boxes} a bound certified for a larger window is also used for the windows inside it; the same holds for the two moments. The number $m_2$ bounds $\int_{[0,1/20]}(x-\bar x_\ell)^2\dd\mu$ with $\bar x_\ell$ from
Table~\ref{tab:loc-boxes}, and $m_1'$ bounds $\int_{[0,1/20]}x\dd\mu$.}\label{tab:loc-inputs}
\end{table}

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}rcccc@{}}
\toprule
 & & \multicolumn{3}{c}{$10^3\bigl(\mu([0,x])-c(x)\,\mu([0,0.16])\bigr)$ lies in}\\
\cmidrule(l){3-5}
$\ell$ & $\mu([0,0.16])\le$ & $x=0.18$ & $x=0.2$ & $x=0.22$\\
\midrule
1 & 0.6296468 & $[-63.440,-61.384]$ & $[-121.296,-117.386]$ & $[-172.517,-166.659]$\\
2 & 0.6299910 & $[-63.475,-61.294]$ & $[-121.620,-117.224]$ & $[-172.907,-166.515]$\\
3 & 0.6300499 & $[-63.481,-61.331]$ & $[-121.825,-117.235]$ & $[-173.015,-166.546]$\\
4 & 0.6300282 & $[-63.479,-61.401]$ & $[-121.857,-117.313]$ & $[-173.081,-166.649]$\\
5 & 0.6302872 & $[-63.504,-61.364]$ & $[-122.214,-117.232]$ & $[-173.370,-166.574]$\\
6 & 0.6302143 & $[-63.498,-61.474]$ & $[-122.243,-117.357]$ & $[-173.438,-166.746]$\\
7 & 0.6301033 & $[-63.485,-61.606]$ & $[-122.241,-117.510]$ & $[-173.486,-166.946]$\\
8 & 0.6299196 & $[-63.467,-61.764]$ & $[-122.217,-117.697]$ & $[-173.468,-167.180]$\\
9 & 0.6296851 & $[-63.444,-61.932]$ & $[-122.163,-117.904]$ & $[-173.532,-167.441]$\\
10 & 0.6293592 & $[-63.411,-62.133]$ & $[-122.104,-118.106]$ & $[-173.494,-167.711]$\\
11 & 0.6288426 & $[-63.357,-62.427]$ & $[-121.921,-118.405]$ & $[-173.480,-168.060]$\\
12 & 0.6281706 & $[-63.288,-62.777]$ & $[-121.909,-118.777]$ & $[-173.427,-168.400]$\\
\bottomrule
\end{tabular}
\caption{Joint bounds, rounded outward. The factors are the binary64 numbers nearest to $c(0.18)=1.1007549319579923$,
$c(0.2)=1.1944809842385218$ and $c(0.22)=1.2796089798632337$. The search program took for $c(x)$ a floating-point approximation of the
derivative, with respect to the atom $a$ at $0$, of the mass of $[0,x]$ along the one-parameter family of solutions of~\eqref{eq:reference-E1}. The proof does not use this. Any real
factors would be admissible; the proof of (D7) uses only that the three factors increase with $x$.}\label{tab:loc-closeness}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:data}]
Let $\mu$ satisfy row $\ell$ of the three tables. Let $a$ be the certified lower bound for $a_1$ in this row. We use the decomposition~\eqref{eq:loc-decomp}: $\eta$ is a probability
measure on $[0,\cutp)$, $\tau=\mu|_{[\cutp,1]}$, and $\hb$ is the image of $\eta\otimes\tau$ under $(y,t)\mapsto t-y$. The number $\bref$ of Definition~\ref{defn:reference} satisfies $0.16<\bref<0.1601971606$.
$P_\eta$ and $E_\eta$ denote probability and expectation for $y$ distributed according to~$\eta$.

\emph{(D1), (D5), (D6)} The bounds for $a_1$, for $\mu([u,v])$ and for $\waste$ are entries of the tables. The bounds for $\alpha=a_1-\aref$ use the
certified values of box~5 before rounding, $0.6219226812\le a_1\le0.6302871081$ (Table~\ref{tab:loc-deciding}); in every other box the entries of Table~\ref{tab:loc-boxes} suffice. With
$\aref=0.62660077361\ldots$ we get $-0.0046780925\le\alpha\le0.0036863345$.

\emph{(D2)} $\Var(\eta)\le\int(y-\bar x_\ell)^2\dd\eta\le m_2/a$. \emph{(D3)} $\operatorname{mean}(\eta)\le m_1'/a$.
\emph{(D4)} $P_\eta(y\ge u)=\mu([u,\cutp))/a_1\le\mu([u,0.16])/a$.

\emph{(D7)} For $y<\cutp\le t$ we have $t-y>0$. So
\[
 \gamma=\hb((0,b))=E_\eta\,\mu([\cutp,y+b)),\qquad a_1+\gamma=E_\eta\,\mu([0,y+b)),
\]
the second formula because $y+b>\cutp$. Put $s_1=0.18-b$ and $s_2=0.2-b$; then $s_1>0.0198028$ and $s_2>0.0398028$. If $y<s_1$, then $y+b<0.18$; if $y<s_2$, then
$y+b<0.2$; and always $y+b<0.2102<0.22$. Hence, with $p_i:=P_\eta(y\ge s_i)$,
\begin{equation}\label{eq:loc-gamma}
\begin{aligned}
 \gamma&\le\mu([0.05,0.18])+p_1\,\mu((0.18,0.2])+p_2\,\mu((0.2,0.22]),\\
 a_1+\gamma&\le\mu([0,0.18])+p_1\,\mu((0.18,0.2])+p_2\,\mu((0.2,0.22]).
\end{aligned}
\end{equation}
By (D4) and Chebyshev's inequality about $\bar x_\ell$,
\[
 p_1\le\min\Bigl\{\frac{\mu([0.015,0.16])}{a},\frac{m_2}{a(s_1-\bar x_\ell)^2}\Bigr\},\qquad
 p_2\le\min\Bigl\{\frac{\mu([0.035,0.16])}{a},\frac{m_2}{a(s_2-\bar x_\ell)^2}\Bigr\}.
\]
Let $[\lambda(x),\Lambda(x)]$ be the interval for $\mu([0,x])-c(x)\mu([0,0.16])$ in Table~\ref{tab:loc-closeness}. Since $c(x)$ increases with $x$,
\begin{align*}
 \mu((0.18,0.2])&\le\bigl(c(0.2)-c(0.18)\bigr)\mu([0,0.16])+\Lambda(0.2)-\lambda(0.18),\\
 \mu((0.2,0.22])&\le\bigl(c(0.22)-c(0.2)\bigr)\mu([0,0.16])+\Lambda(0.22)-\lambda(0.2),\\
 \mu([0,0.18])&\le c(0.18)\,\mu([0,0.16])+\Lambda(0.18).
\end{align*}
Insert the upper bound for $\mu([0,0.16])$. Table~\ref{tab:loc-derived} contains the results. The largest values are $\gamma\le0.0044156486$ and $a_1+\gamma\le0.6328124467<\frac{81}{128}$,
both in box~5. The range of $\alpha'$ on $\mathcal B$ is $[0.621922-\aref,\frac{81}{128}-\aref]\subset[-0.004679,0.006212]$.

\emph{(D8), (D9)} By Lemma~\ref{lem:split}, $a_1e\le\sigma$ on $[b,1]$. On this interval $\sigma=\frac12\waste$, and $b>0.16$. Hence $\mass e\le\waste([0.16,1])/(2a)$ and
$e([0.2,1])\le\waste([0.2,1])/(2a)$.

\emph{(D10)} If $y<\cutp\le t$ and $t-y<0.02$, then $y>0.03$ and $t<0.07$. So
\[
 G((0,0.02))\le P_\eta(y\ge0.03)\,\mu([0.05,0.07))\le P_\eta(y\ge0.03)\,\mu([0.05,0.16]).
\]
The absolute bound follows from (D4). With Chebyshev's inequality about the mean, $P_\eta(y\ge0.03)\le V/(0.03-\operatorname{mean}\eta)^2$, and
$\mu([0.05,0.16])/(0.03-\operatorname{mean}\eta)^2\le5.6981$ in every box.
\end{proof}

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rcccccccccccc@{}}
\toprule
 & & $10^3\cdot$ & & $10^3\cdot$ & $10^3\cdot$ & & & $10^4\cdot$ & $10^4\cdot$ & & $10^5\cdot$\\
$\ell$ & $p_1$ & $\Delta_1$ & $p_2$ & $\Delta_2$ & $\gamma$ & $\mu([0,0.18])$ & $a_1+\gamma$ & $\mass e$ & $e([0.2,1])$ & factor & $G((0,0.02))$\\
\midrule
1 & 0.02698 & 5.069 & 0.00660 & 8.237 & 3.2301 & 0.631703 & 0.6318937 & 4.1021 & 1.6911 & 2.939 & 2.862\\
2 & 0.03589 & 5.297 & 0.00862 & 8.734 & 3.7879 & 0.632171 & 0.6324362 & 5.3735 & 2.0802 & 3.854 & 4.801\\
3 & 0.03992 & 5.298 & 0.00934 & 8.913 & 3.8958 & 0.632199 & 0.6324933 & 5.1356 & 2.1375 & 4.211 & 5.491\\
4 & 0.04263 & 5.215 & 0.00970 & 8.841 & 3.8866 & 0.632106 & 0.6324131 & 5.0792 & 2.1187 & 4.388 & 5.696\\
5 & 0.05215 & 5.346 & 0.01145 & 9.295 & 4.4157 & 0.632428 & 0.6328125 & 5.7471 & 2.4125 & 5.408 & 7.872\\
6 & 0.05619 & 5.207 & 0.01182 & 9.145 & 4.3697 & 0.632238 & 0.6326379 & 5.9053 & 2.3235 & 5.639 & 7.912\\
7 & 0.06015 & 5.032 & 0.01208 & 8.933 & 4.2150 & 0.631983 & 0.6323933 & 5.2036 & 2.1611 & 5.699 & 7.404\\
8 & 0.06374 & 4.809 & 0.01219 & 8.660 & 3.8983 & 0.631623 & 0.6320349 & 5.0426 & 1.9180 & 5.510 & 6.432\\
9 & 0.06682 & 4.557 & 0.01145 & 8.325 & 3.4870 & 0.631197 & 0.6315958 & 4.4324 & 1.6488 & 5.156 & 5.136\\
10 & 0.06986 & 4.292 & 0.00964 & 7.969 & 2.9137 & 0.630637 & 0.6310131 & 3.6656 & 1.3232 & 4.445 & 3.610\\
11 & 0.07078 & 3.890 & 0.00635 & 7.392 & 1.9782 & 0.629775 & 0.6300967 & 2.1128 & 0.8321 & 3.095 & 1.578\\
12 & 0.05978 & 3.386 & 0.00289 & 6.983 & 0.9481 & 0.628685 & 0.6289073 & 0.9604 & 0.3535 & 1.419 & 0.325\\
\bottomrule
\end{tabular}
\caption{Derived upper bounds, rounded up; $\Delta_1=\mu((0.18,0.2])$, $\Delta_2=\mu((0.2,0.22])$. ``Factor'' is the bound for $\mu([0.05,0.16])/(0.03-\operatorname{mean}\eta)^2$. The entries were computed
from the certified numbers before rounding; a recomputation from the rounded entries of Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs} and~\ref{tab:loc-closeness} can give a slightly
larger last digit. Table~\ref{tab:loc-deciding} lists the places where this matters.}\label{tab:loc-derived}
\end{table}

\paragraph{The critical box in full.} The bound $a_1+\gamma\le\frac{81}{128}$ has the smallest margin, about $5\cdot10^{-8}$, so we give the numbers of box~5 with more digits. The
certified values are
\begin{gather*}
 a_1\ge0.6219226812,\qquad \int_{[0,1/20]}(x-0.00217)^2\dd\mu\le1.0082374\cdot10^{-5},\\
 \mu([0,0.16])\le0.6302871139,\\
 \mu([0,0.18])-c(0.18)\,\mu([0,0.16])\in[-0.0635039678,-0.0613643438],\\
 \mu([0,0.2])-c(0.2)\,\mu([0,0.16])\in[-0.1222136298,-0.1172323362],\\
 \mu([0,0.22])-c(0.22)\,\mu([0,0.16])\le-0.1665740288,\quad \mu([0.05,0.18])\le0.0040305072 .
\end{gather*}
With $s_1\ge0.0198028394$ and $s_2\ge0.0398028394$ they give $p_1\le0.05214131$, $\mu((0.18,0.2])\le0.0053459547$, $p_2\le0.01144702$,
$\mu((0.2,0.22])\le0.0092946797$, $\mu([0,0.18])\le0.6324273055$, and therefore
\[
 \gamma\le0.0044156487,\qquad a_1+\gamma\le0.6328124470<0.6328125 .
\]
These two lines can be checked with a pocket calculator. The last digits are larger than in the proof because the numbers above are already rounded.

\paragraph{The other places where rounding matters.} Take a box, a bound among (D1)--(D10), and the rounded entries of Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs} and~\ref{tab:loc-closeness}. The formulas
of the proof then give the printed bound, except for (D7) in box~5, which has just been treated, and for the cases of Table~\ref{tab:loc-deciding}. There the bounds are printed so close to the certified
values that more digits of the inputs are needed.

\begin{table}[!htb]
\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabularx}{\textwidth}{@{}lr>{\raggedright\arraybackslash}Xll@{}}
\toprule
bound & box & certified inputs, rounded outward & result & printed\\
\midrule
(D1), $\alpha\ge$ & 5 & $a_1\ge0.6219226812$ & $-0.0046780925$ & $-0.0046781$\\
(D1), $\alpha\le$ & 5 & $a_1\le0.6302871081$ & $0.0036863345$ & $0.0036864$\\
(D4), $u=0.015$ & 9 & $\mu([0.015,0.16])\le0.068389629$, $a_1\ge0.6229246793$ & $0.10978796$ & $0.109788$\\
(D4), $u=0.02$ & 8 & $\mu([0.02,0.16])\le0.031280197$, $a_1\ge0.6225071845$ & $0.050248733$ & $0.050249$\\
(D4), $u=0.025$ & 6 & $\mu([0.025,0.16])\le0.018523797$, $a_1\ge0.6219849863$ & $0.029781743$ & $0.029782$\\
(D4), $u=0.04$ & 5 & $\mu([0.04,0.16])\le0.0065032380$, $a_1\ge0.6219226812$ & $0.010456667$ & $0.010457$\\
(D4), $u=0.04$ & 6 & $\mu([0.04,0.16])\le0.0065040938$, $a_1\ge0.6219849863$ & $0.010456995$ & $0.010457$\\
(D8) & 6 & $\waste([0.16,1])\le7.3460001\cdot10^{-4}$, $a_1\ge0.6219849863$ & $5.9052874\cdot10^{-4}$ & $5.9053\cdot10^{-4}$\\
(D9) & 5 & $\waste([0.2,1])\le3.0006929\cdot10^{-4}$, $a_1\ge0.6219226812$ & $2.4124325\cdot10^{-4}$ & $2.4125\cdot10^{-4}$\\
(D10), absolute & 6 & $\mu([0.03,0.16])\le0.012397584$, $\mu([0.05,0.16])\le0.0039690667$, $a_1\ge0.6219849863$ & $7.9112582\cdot10^{-5}$ & $7.912\cdot10^{-5}$\\
(D10), factor & 7 & $\mu([0.05,0.16])\le0.0038045608$, $\int_{[0,1/20]}x\dd\mu\le0.0025883908$, $a_1\ge0.6221843763$ & $5.6980351$ & $5.6981$\\
\bottomrule
\end{tabularx}
\caption{The cases in which (D1)--(D10) need more digits than Tables~\ref{tab:loc-boxes}, \ref{tab:loc-inputs} and~\ref{tab:loc-closeness} print. In (D4) the result is the quotient of the two inputs, in (D8) and
(D9) half of it; for (D10) see the proof. The last column is the number printed in (D1)--(D10); for the factor in (D10) it is the number $5.6981$ of the proof, which (D10) rounds up to $5.70$.}\label{tab:loc-deciding}
\end{table}

\clearpage
\begin{certificate}{data}{The data (D1)--(D10)}\label{cert:data}
\certfield{Statement} For each of the twelve boxes, the inequalities (D1)--(D10) of Proposition~\ref{prop:data} follow from the certified values of the final
functionals by the formulas in the proof above.
\certfield{Arithmetic} Use \file{checks/localization.py} for the following
exact rational calculation, including the comparison with the four tables
as typeset. Each grid point is interpreted as $j/4000$ and each binary64
coefficient as a rational. Use $b<0.1601971606$ and
$0.62660077360<\aref<0.62660077362$ from Appendix~\ref{app:reference}.
For a stored objective $c_0+c_1x-x^2$ on $[0,r]$ with $r\ge1/20$ and
the \emph{printed} centre $u=\bar x_\ell$, add to the upper bound for
the negative of its integral the quantity
\[
  1.5610178219\max\{0,c_0+u^2+r\max(0,c_1-2u)\}.
\]
This covers rounding in both coefficients because $\mass\mu\le1.5610178219$.
The resulting bound on $\int_{[0,r]}(x-u)^2\dd\mu$ also holds on $[0,1/20]$.
The check uses only the windows in the proof of (D7) and the base
interval $[0,0.16]$. It does not depend on the extra choices of windows
or moment centres in \file{data_exact.py}.
\certfield{Success} Every bound computed is at most the number printed in (D1)--(D10). The largest values are
$V\le1.62117\cdot10^{-5}$, $\operatorname{mean}\eta\le0.00738147$, $P_\eta(y\ge0.03)\le0.01993229$, $\gamma\le0.00441565$, $a_1+\gamma\le0.63281245$, $\mass e\le5.90529\cdot10^{-4}$,
$e([0.2,1])\le2.41244\cdot10^{-4}$, $G((0,0.02))\le7.91126\cdot10^{-5}$.
\certfield{Used in} Proposition~\ref{prop:data}, and through it in Sections~\ref{sec:cluster}--\ref{sec:assembly}.
\end{certificate}

\paragraph{What this appendix does not use.} The proof uses neither the optimality of $\muref$ nor any property of $\muref$ except, in the choice of $\Mbound$, the numerical
upper bound for $\mref$, and in (D1) and (D7)--(D9) the numerical values of $\aref$ and $\bref$.

\providecommand{\grp}[1]{\textsf{#1}}
\providecommand{\gD}{g_{D}}
\providecommand{\Uh}{U_h}
\providecommand{\taub}{\tau_b}

\section{The exact identity, its consequence and positivity}\label{app:identity}

This appendix proves Proposition~\ref{prop:identity}, Lemma~\ref{lem:consequence} and Lemma~\ref{lem:positivity}. The proof of the identity is written so that it can be checked by hand, group by group. We work with a general mixture; a single smoothing kernel is the case of one component. The conventions of Section~\ref{sec:identity-conventions} are in force.

\subsection{Rules of calculation}\label{app:identity-rules}

Let $\nu,\nu'$ be measures, $\varphi$ a function, and $\varkappa$ an even measure. The following rules are Fubini's theorem and a change of variables.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item $\nu\ac\nu'=\nu^-\conv\nu'$ and $(\nu\ac\nu')^-=\nu'\ac\nu$. If $\nu$ lives on $A$ and $\nu'$ on $B$, then $\nu\ac\nu'$ lives on $B-A$.
\item $\ip{\varphi}{\nu\ac\nu'}=\ip{\nu\conv\varphi}{\nu'}=\ip{\nu'\conv\varphi^-}{\nu}$. In particular $N_\varphi(\nu,\nu')=\ip{\nu\conv\varphi}{\nu'}$, and $N_\varphi$ is symmetric if $\varphi$ is even.
\item $\ip{\varkappa\conv\varphi}{\nu}=\ip{\varphi}{\varkappa\conv\nu}$ and $\varkappa\conv(\nu\ac\nu')=(\varkappa\conv\nu)\ac\nu'=\nu\ac(\varkappa\conv\nu')$.
\item $\ip{\varphi}{S_\xi\nu}=\ip{S^T_\xi\varphi}{\nu}$ and $S_\xi^T(\varkappa\conv\varphi)=\varkappa\conv S_\xi^T\varphi$.
\item $N_\varphi(\delta_0,\nu)=\ip\varphi\nu$, and $N_\varphi(\delta_0,\delta_0)=\varphi(0)$.
\end{enumerate}
For (R4) note that $\ip\varphi{\xi\ac\nu}=\ip{\xi\conv\varphi}\nu$ and $\ip\varphi{\nu\ac\xi}=\ip{\xi\conv\varphi^-}\nu$ by (R2).

\subsection{Hypotheses, and what is not used}\label{app:identity-hypotheses}

The identity holds under the following hypotheses, and the proof uses nothing else about the data. All of them hold in the setting of Section~\ref{sec:identity}.
\begin{enumerate}[label=\textup{(I\arabic*)},start=0]
\item $\mu$ is a finite signed Borel measure that lives on $[0,1]$, $0<\cutp<1$, and $a_1=\mu([0,\cutp))\ne0$. The objects $\eta,\tau,k,\hb,\mub$ are defined by \eqref{eq:identity-cluster}, $G=\hb|_{(0,\bref)}$, and $\gamma,\alpha,\alpha',\hap,D,\Dt$ are defined by \eqref{eq:identity-split} and \eqref{eq:identity-Dt} with the $u$ of (I8). The bars $\mass{\cdot}$ in the definitions of $J$ and $\gamma$ mean the total integral.
\item $h$ vanishes outside $[\bref,1]$, $0<\bref<1$, and $\aref h+\phi=1$ almost everywhere on $[\bref,1]$, with $\phi=h\ac h$. Equivalently, \eqref{eq:identity-rhoref} holds with $\sigma_a=0$ outside $(-\bref,\bref)$.
\item $\mref=\aref+\int h$, so that $J=\ip1{\mub-\muref}$.
\item $W$ is even and vanishes on $(-\bref,\bref)$; $\U:=W\conv\muref$ and $\Uh:=W\conv h$ are names.
\item $p$ vanishes outside $[\bref,1]$.
\item $Y$ vanishes on $(-\infty,\bref)$, and $\aref Y+S_h^TY=W+W\conv p$ almost everywhere on $[\bref,1+2\delta+\cutp)$; $\zeta:=W\conv p-S_h^TY$.
\item $K=\sum_i\eta_iM_i\conv M_i$ with finitely many $M_i$, each a bounded even function vanishing outside $[-\delta,\delta]$, or $\delta_0$; and $\int K=1$. The function $\Lambda$ is any locally bounded Borel function.
\item $\cutp+2\delta\le\bref$.
\item $\hb|_{[\bref,1]}=u\dd x+e$ with a bounded function $u$ vanishing outside $[\bref,1]$ and a finite signed measure $e$ on $[\bref,1]$. The number $\beta_0$ is arbitrary.
\end{enumerate}
The assumption (I0) has these consequences. The measure $\eta$ has total integral $1$ and lives on $[0,\cutp)$, so $k$ is even, lives on $(-\cutp,\cutp)$, and $\int\dd k=1$. As $\mu$ has no mass outside $[0,1]$, $\hb$ lives on $(0,1]$ and $\rho$, $\sigma$ live on $[-1,1]$; this is used below each time a term is dropped because of its support. The total integrals of $\mub$ and $\mu$ agree. Part (iii) and the first formula of part (ii) of Lemma~\ref{lem:identity-condensation}, and the first formula of Lemma~\ref{lem:split}(iii), are algebraic; their proofs do not use a sign and hold for signed measures.

Table~\ref{tab:identity-unused} lists the facts that hold in our setting but are not used by the identity, together with the place where they are needed.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{72mm}p{82mm}@{}}
\toprule
Not used by the identity & Needed for\\
\midrule
feasibility and positivity of $\mu$; $u\le1/a_1$; $e\ge0$ & Lemmas~\ref{lem:consequence}, \ref{lem:positivity} and all estimates\\
$\U=1$ on $[\bref,\infty)$, $\U(0)=1$ & smallness of \grp{P1} and \grp{A1} (Section~\ref{sec:cluster}); the terms of first order in $G$ and $e$ (Section~\ref{sec:gapexcess})\\
$\int p=-1$ & $J=\int\Dt+\mass e$, the splitting of \grp{J2}\\
$\aref p+S_hp+h=0$ & smallness of $\rho_p$ in \grp{B} and \grp{Lrho} (Section~\ref{sec:cluster})\\
\eqref{eq:identity-Y} on $[1+2\delta+\cutp,1.2]$ & nothing: these values of $Y$ do not enter $\Etot$\\
$\Lambda$ exponential; $K\ge0$; condition (K1) & Lemma~\ref{lem:positivity} and the estimates\\
$\int M_i=+1$ for each $i$ (only $\int K=1$ is used) & $\int f_i=\int\Dt$ in the splitting of \grp{J2}\\
$\beta_0=-\zeta(\bref)$ & continuity of $(\zeta+\beta_0)\one_{[\bref,\infty)}$, hence smallness of $\psi$\\
\bottomrule
\end{tabular}
\caption{Facts that the exact identity does not use.}
\label{tab:identity-unused}
\end{table}

We record the consequences for the supports of the smoothed objects. The measure $K_2=k\conv K$ lives on $(-\cutp-2\delta,\cutp+2\delta)\subset(-\bref,\bref)$. Hence
\begin{equation}\label{eq:identity-zeros}
 KW(0)=K_2W(0)=q(0)=0 .
\end{equation}
The functions $f_i=M_i\conv\Dt$ vanish outside $[\bref-\delta,1+\delta]$, and $\gD=\sum_i\eta_iM_i\conv(\Lambda f_i)$ and $KY$ vanish on $(-\infty,\bref-2\delta)$. As $\bref-2\delta\ge\cutp$,
\begin{equation}\label{eq:identity-gzero2}
 g=\gD+\alpha'KY=0\quad\text{on }(-\infty,\cutp).
\end{equation}

\subsection{Three exact steps}\label{app:identity-steps}

Put $\nu:=\mub-\muref$, $\bar\rho:=\mub\ac\mub$, $\rho_*:=\muref\ac\muref$, $L:=\Leb|_{[-1,1]}$.

\paragraph{Step 1.} For an even function $\varphi$, (R2) gives
$\ip\varphi{\bar\rho-\rho_*}=N_\varphi(\muref+\nu,\muref+\nu)-N_\varphi(\muref,\muref)=2\ip{\muref\conv\varphi}{\nu}+N_\varphi(\nu,\nu)$.
Take $\varphi=KW$; then $\muref\conv KW=K\conv\U$. Since $J=\ip1\nu$ by (I2) and $K\conv1=1$,
\begin{equation}\label{eq:identity-D1}
 J=\ip{K\conv(1-\U)}\nu+\tfrac12\ip{KW}{\bar\rho-\rho_*}-\tfrac12N_{KW}(\nu,\nu).
\end{equation}

\paragraph{Step 2.} Insert $\rho=L+\sigma$ in Lemma~\ref{lem:identity-condensation}(iii), and $\rho_*=\aref^2\delta_0+L+\sigma_a$ from (I1):
\begin{align}
 \bar\rho-\rho_*&=k\conv\sigma+B,\label{eq:identity-D2}\\
 B&:=-(\delta_0-k)\conv L-\sigma_a+(a_1^2-\aref^2)\delta_0-a_1^2\,k\conv k+a_1(\delta_0-k)\conv(\hb+\hb^-).\notag
\end{align}

\paragraph{Step 3.} The measures $\sigma$ and $k$ are even, so $\ip{g^-}{k\conv\sigma}=\ip g{k\conv\sigma}$, and
$-\frac12\int k\conv y\dd\sigma=-\frac12\ip{KW}{k\conv\sigma}+\ip{g}{k\conv\sigma}$. Together with \eqref{eq:identity-D1} and \eqref{eq:identity-D2},
\begin{equation}\label{eq:identity-D3}
 \Etot=\frac{J^2}{2\mref}+\ip{K\conv(1-\U)}\nu-\tfrac12N_{KW}(\nu,\nu)+\tfrac12\ip{KW}{B}+\ip gR,\qquad R:=k\conv\sigma .
\end{equation}
This formula is valid for every function $g$. The special form of $g$ is used from now on.

\subsection{Four lemmas}\label{app:identity-lemmas}

Put $\Delta:=\hb-h=G+\alpha'p+\Dt+e$.

\begin{lem}\label{lem:identity-D1}
$\tfrac12\ip{KW}{B}=\grp{TW}+\grp{KK}+\alpha\ip qh+a_1\ip q\Delta$. \status{paper}
\end{lem}

\begin{proof}
For an even measure or function $X$ one has $\ip{KW}{(\delta_0-k)\conv X}=\ip{KW-k\conv KW}{X}=\ip qX$ by (R3). The coefficient of $KW(0)$ is irrelevant by \eqref{eq:identity-zeros}. Hence $\ip{KW}B=-\ip qL-\ip{KW}{\sigma_a}-a_1^2\ip{KW}{k\conv k}+a_1\ip q{\hb+\hb^-}$. The function $q$ is even, so the last term is $2a_1\ip q{\hb}=2a_1\ip qh+2a_1\ip q\Delta$, and $2a_1\ip qh=\aref\ip q{h+h^-}+2\alpha\ip qh$. Divide by two.
\end{proof}

\begin{lem}\label{lem:identity-D2}
Let $R_0,\rho_p,R_G$ be as in \eqref{eq:identity-aux} and $R_e:=a_1k\conv e+u\ac e+e\ac u+G\ac e+e\ac e$. Then
\[
 \ip gR=\ip g{\,R_0+\alpha'\rho_p+\alpha'^2(k\conv p+p\ac p)+R_G+a_1k\conv\Dt+S_{\hap}\Dt+\Dt\ac\Dt+R_e}.
\]\status{paper}
\end{lem}

\begin{proof}
From Lemma~\ref{lem:identity-condensation}, $k\conv\rho=a_1^2k\conv k+a_1k\conv(\hb+\hb^-)+k\conv(\tau\ac\tau)$, and $k\conv(\tau\ac\tau)=\hb\ac\hb$. Therefore $R=k\conv\rho-k\conv L=\hb\ac\hb+a_1k\conv(\hb+\hb^-)+a_1^2k\conv k-k\conv L$. By (I1), $L=\aref(h+h^-)+\phi-\sigma_a$, and $\hb\ac\hb=\phi+S_h\Delta+\Delta\ac\Delta$. Hence
\begin{equation}\label{eq:identity-R}
 R=R_0+\alpha\,k\conv(h+h^-)+a_1\,k\conv(\Delta+\Delta^-)+S_h\Delta+\Delta\ac\Delta .
\end{equation}
Now drop what $g$ does not see. By \eqref{eq:identity-gzero2} these are all measures that live on $(-\infty,\cutp)$:
\begin{itemize}
\item $k\conv h^-$ and $k\conv\Delta^-$, because $h^-$ and $\Delta^-$ live on $[-1,0)$ and $k$ on $(-\cutp,\cutp)$;
\item $X\ac G$ for $X\in\{h,p,\Dt,e\}$, because $X$ lives on $[\bref,1]$ and $G$ on $(0,\bref)$, so that $X\ac G$ lives on $(-1,0)$ by (R1).
\end{itemize}
Insert $\Delta=G+\alpha'p+\Dt+e$ in \eqref{eq:identity-R}, and write $\alpha=\alpha'-\gamma$, $a_1=\aref+\alpha'-\gamma$ in the terms that contain only $h$ and $p$. We sort by the deviations.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Only $h$ and $p$:
$\alpha k\conv h+a_1\alpha'k\conv p+\alpha'S_hp+\alpha'^2p\ac p=\alpha'\rho_p+\alpha'^2(k\conv p+p\ac p)-\gamma\,k\conv\hap$.
\item Terms with $G$ but not $e$: $a_1k\conv G+S_hG+\alpha'S_pG+G\ac\Dt+\Dt\ac G+G\ac G$. Without the dropped parts this is $a_1k\conv G+G\ac\hap+G\ac\Dt+G\ac G$. With $-\gamma k\conv\hap$ from (a) it is $R_G$.
\item Terms with $\Dt$ but neither $G$ nor $e$: $a_1k\conv\Dt+S_h\Dt+\alpha'S_p\Dt+\Dt\ac\Dt=a_1k\conv\Dt+S_{\hap}\Dt+\Dt\ac\Dt$.
\item Terms with $e$: $a_1k\conv e+S_he+\alpha'S_pe+S_{\Dt}e+G\ac e+e\ac G+e\ac e$. As $h+\alpha'p+\Dt=u$, this is $R_e+e\ac G$, and $e\ac G$ is dropped.
\end{enumerate}
All 16 products in $\Delta\ac\Delta$ have been used once.
\end{proof}

\begin{lem}\label{lem:identity-D3}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $K\conv(1-\U)=K_2\conv(1-\U)-\aref q-K\conv(\Uh-k\conv\Uh)$.
\item For every real $\beta_0$,
\[
 \alpha'\ip{-K_2W-KW\conv p+\aref\,k\conv KY+K\conv S_h^TY}{\Dt}=\alpha'\beta_0\ip{\taub}{\Dt}+\alpha'\ip{K\conv\psi}{\Dt}=\grp{b0}+\grp{psi}.
\]
\end{enumerate}\status{paper}
\end{lem}

\begin{proof}
(i) $(K-K_2)\conv1=0$, so $K\conv(1-\U)-K_2\conv(1-\U)=-(K-K_2)\conv(\aref W+\Uh)$, and $(K-K_2)\conv W=q$, $(K-K_2)\conv\Uh=K\conv(\Uh-k\conv\Uh)$.

(ii) By (R3) the left side is $\alpha'\ip{H}{K\conv\Dt}$ with $H:=k\conv(\aref Y-W)-(W\conv p-S_h^TY)=k\conv(\aref Y-W)-\zeta$. The measure $K\conv\Dt$ has a density and lives on $I':=[\bref-2\delta,1+2\delta]$. For $x\in I'$ the number $k\conv(\aref Y-W)(x)$ involves $\aref Y-W$ only on $(\bref-2\delta-\cutp,1+2\delta+\cutp)$. On $[\bref,1+2\delta+\cutp)$ this function is equal to $\zeta$ almost everywhere by (I5). On $(\bref-2\delta-\cutp,\bref)\subset[0,\bref)$, see (I7), both $Y$ and $W$ vanish. Therefore, almost everywhere on $I'$,
\[
 H=k\conv(\zeta\one_{[\bref,\infty)})-\zeta=\psi+\beta_0\,k\conv\one_{(-\infty,\bref)} .
\]
Finally $\ip{k\conv\one_{(-\infty,\bref)}}{K\conv\Dt}=\ip{\taub}{\Dt}$ and $\ip\psi{K\conv\Dt}=\ip{K\conv\psi}\Dt$.

The exceptional null sets are harmless although $k$ may have atoms: the convolution of a measure with a function that vanishes almost everywhere vanishes almost everywhere, and $K\conv\Dt$ is absolutely continuous.
\end{proof}

\begin{lem}\label{lem:identity-D4}
For a function $\varphi$ and a measure $\xi$,
\begin{align*}
 \ip{K\conv\varphi}{\Dt}&=\sum_i\eta_i\ip{M_i\conv\varphi}{f_i},&
 \ip{\gD}{\xi}&=\sum_i\eta_i\ip{\Lambda f_i}{M_i\conv\xi},\\
 N_{KW}(\Dt,\Dt)&=\sum_i\eta_i\ip{W\conv f_i}{f_i},&
 \ip{KY}{\Dt\ac\Dt}&=\sum_i\eta_i\ip{Y}{f_i\ac f_i},
\end{align*}
and $M_i\conv(k\conv\Dt)=k\conv f_i$, $M_i\conv(\Dt\ac\xi)=f_i\ac\xi$, $M_i\conv(\xi\ac\Dt)=\xi\ac f_i$. \status{paper}
\end{lem}

\begin{proof}
All formulas are (R2) and (R3) with the even measures $M_i$. For the third one, $N_{KW}(\Dt,\Dt)=\ip{\Dt\conv K\conv W}{\Dt}=\sum_i\eta_i\ip{M_i\conv\Dt\conv W}{M_i\conv\Dt}$.
\end{proof}

\subsection{Collecting the 17 groups}\label{app:identity-collect}

Write $\pi:=\delta_0+p$ and $\hat G:=G-\gamma\delta_0$, so that $\nu=\alpha'\pi+\hat G+\Dt+e$ by Lemma~\ref{lem:split}(iii), and $N:=N_{KW}$. We insert this and $\Delta=G+D+e$, $D=\alpha'p+\Dt$, in \eqref{eq:identity-D3} and Lemma~\ref{lem:identity-D1}. The part of $\Etot$ that does not contain $g$ is the sum of
\begin{align*}
 &w_1=\grp{TW}, && w_2=\grp{KK}, && w_3=J^2/(2\mref),\\
 &w_4=\alpha'(K\conv(1-\U))(0), && w_5=\ip{K\conv(1-\U)}{D}, && w_6=\ip{K\conv(1-\U)}{\hat G},\\
 &w_7=\ip{K\conv(1-\U)}{e}, && w_8=-\tfrac12\alpha'^2N(\pi,\pi), && w_9=-\alpha'N(\pi,\hat G),\\
 &w_{10}=-\alpha'N(\pi,\Dt), && w_{11}=-\alpha'N(\pi,e), && w_{12}=-\tfrac12N(\hat G,\hat G),\\
 &w_{13}=-N(\hat G,\Dt), && w_{14}=-N(\hat G,e), && w_{15}=-\tfrac12N(\Dt,\Dt),\\
 &w_{16}=-N(\Dt,e), && w_{17}=-\tfrac12N(e,e), && w_{18}=\alpha\ip qh,\\
 &w_{19}=a_1\ip qG, && w_{20}=a_1\ip qD, && w_{21}=a_1\ip qe .
\end{align*}
The part with $g=\gD+\alpha'KY$ is, by Lemma~\ref{lem:identity-D2}, the sum of
\begin{align*}
 g_1&=\ip{\gD}{\phi-k\conv\phi}, & g_2&=\ip{\gD}{k\conv\sigma_a+a_1^2k\conv k},\\
 g_3&=\alpha'\ip{KY}{R_0}, & g_4&=\alpha'\ip{\gD}{\rho_p}+\alpha'^2\ip{\gD}{k\conv p+p\ac p},\\
 g_5&=\alpha'^2\ip{KY}{\rho_p}+\alpha'^3\ip{KY}{k\conv p+p\ac p}, & g_6&=\ip g{R_G},\\
 g_7&=\ip{\gD}{a_1k\conv\Dt+S_{\hap}\Dt+\Dt\ac\Dt}, & g_8&=\alpha'\ip{KY}{\aref k\conv\Dt+S_h\Dt},\\
 g_9&=\alpha'^2\ip{KY}{k\conv\Dt+S_p\Dt}, & g_{10}&=-\gamma\alpha'\ip{KY}{k\conv\Dt},\\
 g_{11}&=\alpha'\ip{KY}{\Dt\ac\Dt}, & g_{12}&=\ip g{R_e} .
\end{align*}
Here the linear terms in $\Dt$ of $\alpha'KY$ have been split into $g_8,g_9,g_{10}$ by $a_1=\aref+\alpha'-\gamma$ and $S_{\hap}=S_h+\alpha'S_p$. Lemma~\ref{lem:identity-D3}(i) gives
\[
 w_5=\ip{K_2\conv(1-\U)}{D}-\aref\ip qD-\ip{K\conv(\Uh-k\conv\Uh)}{D}.
\]
We now combine terms.

\paragraph{(A) $q$ against $h$ and $p$.} From $w_{18}$, from $w_{20}$ and from $w_5$ we take
\[
 \alpha\ip qh+a_1\alpha'\ip qp-\aref\alpha'\ip qp=\alpha\ip q{\hap}=(\alpha'-\gamma)\ip q{\hap}
 =\alpha'\ip qh+\alpha'^2\ip qp-\gamma\ip q{\hap}.
\]

\paragraph{(B) Terms linear in $\Dt$ through $K$.} By (R2) and (R5), $w_{10}=-\alpha'\ip{KW+KW\conv p}\Dt$ and $w_{13}=-\ip{KW\conv\Dt}{G}+\gamma\ip{KW}\Dt$. By (R3) and (R4), $g_8=\alpha'\ip{\aref k\conv KY+K\conv S_h^TY}\Dt$. From $w_{20}$ and $w_5$ we take $(a_1-\aref)\ip q\Dt=(\alpha'-\gamma)\ip q\Dt$. As $q-KW=-K_2W$, the sum of these four contributions is
\[
 \alpha'\ip{-K_2W-KW\conv p+\aref k\conv KY+K\conv S_h^TY}\Dt+\gamma\ip{K_2W}{\Dt}-\ip{KW\conv\Dt}G
 =\grp{b0}+\grp{psi}+\grp{GD},
\]
by Lemma~\ref{lem:identity-D3}(ii).

\paragraph{(C) Terms with $G$ through $K$.} For every function $\varphi$, $\ip\varphi{\hat G}=\ip{\osc\varphi}G$. By Lemma~\ref{lem:identity-D3}(i) and $q(0)=0$,
\[
 w_6=\ip{\osc(K_2\conv(1-\U))-\osc(K\conv(\Uh-k\conv\Uh))}G-\aref\ip qG .
\]
Further $w_9=-\alpha'\ip{\osc(KW+KW\conv p)}G=-\alpha'\ip{KW}G-\alpha'\ip{\osc(KW\conv p)}G$ and
$w_{12}=-\frac12N(G,G)+\gamma\ip{KW}G$, both by \eqref{eq:identity-zeros}, and $w_{19}=a_1\ip qG$. The coefficients of $q$ and $KW$ add up to $\alpha q-\alpha'KW+\gamma KW=\alpha(q-KW)=-\alpha K_2W$. So $w_6+w_9+w_{12}+w_{19}=\grp{Gmain}+\gamma\ip q{\hap}$, and the term $-\gamma\ip q\hap$ of (A) completes \grp{Gmain}.

\paragraph{(D) Smoothing terms linear in $f$.} From $w_5$ we take $-\ip{K\conv(\Uh-k\conv\Uh)}\Dt$ and add $g_1$. By Lemma~\ref{lem:identity-D4} the sum is
\[
 \sum_i\eta_i\ip{\ell_i}{f_i},\qquad \ell_i:=-M_i\conv(\Uh-k\conv\Uh)+\Lambda\cdot M_i\conv(\phi-k\conv\phi),
\]
which is \grp{ell}.

\paragraph{(E) Terms quadratic in $f$.} By Lemma~\ref{lem:identity-D4}, $w_{15}=-\frac12\sum_i\eta_i\ip{W\conv f_i}{f_i}$, $g_{11}=\alpha'\sum_i\eta_i\ip Y{f_i\ac f_i}$ and
\[
 g_7=\sum_i\eta_i\ip{\Lambda f_i}{a_1k\conv f_i+\hap\ac f_i+f_i\ac\hap+\Dt\ac f_i}
 =\sum_i\eta_i\ip{\Lambda f_i}{a_1k\conv f_i+u\ac f_i+f_i\ac\hap},
\]
because $\hap+\Dt=u$. The sum is $\sum_i\eta_i\,\grp{Q}(f_i)$, where $\grp{Q}(f)$ is the entry of Table~\ref{tab:identity}.

\paragraph{Assignment.} Table~\ref{tab:identity-assignment} shows where every term goes. For the row \grp{e} note that $N(\pi,e)=\ip{KW\conv\pi}e$, $N(\hat G,e)=\ip{KW\conv G-\gamma KW}e$ and $N(\Dt,e)=\ip{KW\conv\Dt}e$. Each of $w_1,\dots,w_{21}$, $g_1,\dots,g_{12}$ is used exactly once; $w_5$ and $w_{20}$ are split as indicated above. This proves the following statement, which contains Proposition~\ref{prop:identity} as the case of one component.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Group & Terms & Group & Terms\\
\midrule
\grp{TW}, \grp{KK}, \grp{J2} & $w_1$, $w_2$, $w_3$ & \grp{Lrho} & $g_4$\\
\grp{P1} & $\ip{K_2\conv(1-\U)}{D}$ of $w_5$ & \grp{KYD} & $g_9$\\
\grp{b0}, \grp{psi}, \grp{GD} & (B): $w_{10}$, $w_{13}$, $g_8$, parts of $w_5$, $w_{20}$ & \grp{Q} & (E): $w_{15}$, $g_7$, $g_{11}$\\
\grp{ell} & (D): $g_1$ and part of $w_5$ & \grp{Gmain} & (C): $w_6$, $w_9$, $w_{12}$, $w_{19}$; $-\gamma\ip q\hap$ of (A)\\
\grp{LS} & $g_2$ & \grp{Gg} & $g_6$, $g_{10}$\\
\grp{A1} & $w_4$; $\alpha'\ip qh$ of (A); $g_3$; & \grp{e} & $w_7$, $w_{11}$, $w_{14}$, $w_{16}$, $w_{17}$, $w_{21}$, $g_{12}$\\
 & $-\alpha'\ip{K\conv(\Uh-k\conv\Uh)}p$ of $w_5$ & & \\
\grp{B} & $w_8$; $\alpha'^2\ip qp$ of (A); $g_5$ & & \\
\bottomrule
\end{tabular}
\caption{Assignment of the elementary terms to the 17 groups.}
\label{tab:identity-assignment}
\end{table}

\begin{prop}[Exact identity for mixtures]\label{prop:identity-mixture}
Under \textup{(I0)--(I8)}, with $K=\sum_i\eta_iM_i\conv M_i$, $f_i=M_i\conv\Dt$ and $\gD=\sum_i\eta_iM_i\conv(\Lambda f_i)$, the quantity $\Etot$ of \eqref{eq:identity-Etot} is the sum of the 17 groups of Table~\ref{tab:identity}, where \grp{ell} is read as $\sum_i\eta_i\ip{\ell_i}{f_i}$ and \grp{Q} as $\sum_i\eta_i\,\grp{Q}(f_i)$. \status{paper}
\end{prop}

\begin{rem}[How mixtures enter the estimates]\label{rem:identity-mixture}
The mixture cannot be replaced by the averaged kernel $\bar M=\sum_i\eta_iM_i$, since $K\ne\bar M\conv\bar M$ in general. The groups \grp{TW}, \grp{KK}, \grp{P1}, \grp{b0}, \grp{psi}, \grp{A1}, \grp{B}, \grp{KYD}, \grp{Gmain}, \grp{GD}, \grp{J2} and the $KW$ part of \grp{e} depend on the kernel only through $K$. The groups \grp{LS}, \grp{Lrho}, \grp{Gg} and the $g$ part of \grp{e} depend on it through $K$ and $\gD$, and $\ip\gD\xi=\sum_i\eta_i\ip{\Lambda f_i}{M_i\conv\xi}$ is a weighted sum of pairings with the $f_i$. The same holds for any $\ip{K\conv\varphi}\Dt$. Quadratic lower bounds and all applications of Young's inequality can therefore be made for each component separately and then averaged with the weights $\eta_i$. If $\int M_i=1$ for every $i$, then $\int f_i=\int\Dt$ and $(\int\Dt)^2=\sum_i\eta_i(\int f_i)^2$, so that the part $(\int\Dt)^2/(2\mref)$ of \grp{J2} is also a weighted sum over the components.
\end{rem}

\subsection{Proof of Lemma~\ref{lem:consequence}}\label{app:identity-consequence}

The measure $\sigma$ is positive, even and lives on $[-1,1]$. The function $k\conv y$ is even, because $k$ and $y$ are, and nonnegative on $[-1,1]$. Therefore
\begin{equation}\label{eq:identity-half}
 \tfrac12\int k\conv y\dd\sigma=\tfrac12(k\conv y)(0)\,\sigma(\{0\})+\int_{(0,1]}k\conv y\dd\sigma\ \ge\ \int_{(0,1]}k\conv y\dd\sigma\ \ge\ a_1\int k\conv y\dd e .
\end{equation}
The last step uses Lemma~\ref{lem:split}(ii); recall that $e$ lives on $[\bref,1]$. Adding $\Etot$ gives \eqref{eq:identity-Phi}. If $\Phi\ge0$, then $J\,(1+J/(2\mref))\ge0$. Since $\mass\mu\ge0$ we have $J\ge-\mref$, so the second factor is at least $\frac12$, and $J\ge0$. \qed

\subsection{Forms of the gap and excess groups used later}\label{app:identity-forms}

\begin{lem}\label{lem:identity-forms}
Assume \textup{(I0)--(I8)}; recall that $\alpha'=a_1+\gamma-\aref$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The gap part is
\begin{align*}
 \Egap={}&\ip{\osc(K\conv(1-\U))-\alpha KW+a_1q-\alpha'\osc(KW\conv p)}{G}-\gamma\ip q\hap\\
 &-\ip{KW\conv\Dt}G+\gamma\ip{K_2W}\Dt+\ip g{R_G}-\gamma\alpha'\ip{KY}{k\conv\Dt}-\tfrac12N_{KW}(G,G).
\end{align*}
\item The excess group and the term added in \eqref{eq:identity-Phi} combine to
\begin{equation}\label{eq:identity-excess}
 \grp{e}+a_1\int k\conv y\dd e=\ip{C+C_f+C_G}{e}-\tfrac12N_{KW}(e,e)+\ip g{e\ac e},
\end{equation}
where, on $[\bref,1]$,
\begin{align*}
 C&:=1-K\conv\Uh-\alpha'K\conv\zeta+\alpha'^2K\conv S_p^TY,\\
 C_f&:=-KW\conv\Dt+\alpha'S_{\Dt}^T(KY)+S_u^T\gD,\qquad C_G:=G\conv(g-KW).
\end{align*}
\end{enumerate}\status{paper}
\end{lem}

\begin{proof}
(i) By Lemma~\ref{lem:identity-D3}(i) and $q(0)=0$, $\osc(K_2\conv(1-\U))-\osc(K\conv(\Uh-k\conv\Uh))=\osc(K\conv(1-\U))+\aref q$. Add $-\alpha K_2W=-\alpha KW+\alpha q$, and note $\aref+\alpha=a_1$.

(ii) For $t\ge\bref$ the numbers $t-z$ with $\abs z<\cutp$ are positive, and $g^-$ vanishes on $(0,\infty)$. Hence $(k\conv g^-)(t)=0$ and $a_1(k\conv y)(t)=a_1K_2W(t)-a_1(k\conv g)(t)$. The term $\ip g{a_1k\conv e}=a_1\ip{k\conv g}e$ of \grp{e} cancels the last one. Next, $a_1q+a_1K_2W=a_1KW$, and with $-\alpha'KW$ and $+\gamma KW$ the total coefficient of $KW$ is $a_1-\alpha'+\gamma=\aref$. By (R4), $\ip g{u\ac e+e\ac u}=\ip{S_u^Tg}e$, and by (R2), $\ip g{G\ac e}=\ip{G\conv g}e$. So the coefficient of $e$ is
\[
 K\conv(1-\U)+\aref KW-\alpha'KW\conv p-KW\conv G-KW\conv\Dt+S_u^Tg+G\conv g .
\]
Here $K\conv(1-\U)+\aref KW=1-K\conv\Uh$. In $S_u^Tg=S_u^T\gD+\alpha'S_u^T(KY)$ write $u=h+\alpha'p+\Dt$; then $\alpha'S_h^T(KY)-\alpha'KW\conv p=\alpha'K\conv(S_h^TY-W\conv p)=-\alpha'K\conv\zeta$ and $\alpha'^2S_p^T(KY)=\alpha'^2K\conv S_p^TY$.
\end{proof}

The right side of \eqref{eq:identity-excess} no longer contains $k$: the law of the cluster has disappeared from the excess. The function $C$ is explicit and contains neither $\Dt$ nor $G$ nor $e$. The function $C_f$ contains $\Dt$ linearly, and also quadratically through $S_{\Dt}^T\gD$. The cross term $(\mass e/\mref)\int\Dt$ of \eqref{eq:identity-Egap} has to be added.

\subsection{Proof of Lemma~\ref{lem:positivity}}\label{app:identity-positivity}

Let $K=\sum_i\eta_iM_i\conv M_i$ satisfy \eqref{eq:identity-K1}, and suppose first that the $M_i$ are functions.

\emph{(i) A formula for $\gD$.} We have $\gD(t)=\sum_i\eta_i\iint M_i(t-s)\Lambda(s)M_i(s-r)\Dt(r)\dd r\dd s$. Substitute $s=\frac{t+r}2+w$. Then $\Lambda(s)=\Lambda(\frac{t+r}2)\ee^{\lambda w}$, $t-s=\frac{t-r}2-w$, $s-r=\frac{t-r}2+w$. The product $M_i(\frac{t-r}2-w)M_i(\frac{t-r}2+w)$ is even in $w$, so $\ee^{\lambda w}$ may be replaced by $\cosh(\lambda w)$. By \eqref{eq:identity-Klambda},
\begin{equation}\label{eq:identity-gDformula}
 \gD(t)=\int\Lambda\Bigl(\frac{t+r}2\Bigr)\Kl(t-r)\,\Dt(r)\dd r .
\end{equation}

\emph{(ii) Upper bound for $g$.} By Lemma~\ref{lem:split}(i), $\Dt\le(1/a_1-\hap)_+\one_{[\bref,1]}=:v$ everywhere. Moreover $\Lambda(\frac{t+r}2)=\Lambda(r)\ee^{\lambda(t-r)/2}\le\Lambda(r)\ee^{\lambda\abs{t-r}/2}$. As $\Lambda>0$ and $\Kl\ge0$, \eqref{eq:identity-gDformula} and \eqref{eq:identity-K1} give
\[
 \gD(t)\le\int\Lambda(r)\,\ee^{\lambda\abs{t-r}/2}\Kl(t-r)\,v(r)\dd r\le\kappa\int K(t-r)\Lambda(r)v(r)\dd r .
\]
Therefore $g\le K\conv(\kappa\Lambda v+\alpha'Y)$. The sign of $\alpha'$ plays no role.

\emph{(iii) Supports.} $g$ vanishes outside $[\bref-2\delta,1.2+2\delta]$, and $\bref-2\delta>\cutp>0$. So for $t\ge0$ we have $g^-(t)=g(-t)=0$, and with $\Xi_0=W-\alpha'Y-\kappa\Lambda v$
\[
 y(t)=KW(t)-g(t)\ge(K\conv\Xi_0)(t),\qquad t\ge0 .
\]

\emph{(iv) Sign of $\Xi_0$.} Let $0\le t\le1+\cutp$. Since $K$ lives on $[-2\delta,2\delta]$, $(K\conv\Xi_0)(t)$ depends only on $\Xi_0$ on $[-2\delta,1+\cutp+2\delta]\subset[-0.11,1.16]$. On $[-2\delta,\bref)$ all three terms of $\Xi_0$ vanish, because $2\delta<\bref$, $W=0$ on $(-\bref,\bref)$ and $Y=v=0$ to the left of $\bref$. On $[\bref,1]$ we have $\Xi_0=\Xi\ge0$, and on $(1,1.16]$ we have $\Xi_0=W-\alpha'Y\ge0$, both by \eqref{eq:identity-P1}. As $K\ge0$, $y\ge K\conv\Xi_0\ge0$ on $[0,1+\cutp]$.

\emph{(v) Conclusion.} The function $y=KW-g-g^-$ is even, because $K$ and $W$ are. Hence $y\ge0$ on $[-1-\cutp,1+\cutp]$. For $\abs t\le1$ the number $(k\conv y)(t)=\int y(t-z)\dd k(z)$ is an average of values of $y$ on $(-1-\cutp,1+\cutp)$, and it is nonnegative.

If $M=\delta_0$, then $\gD=\Lambda\Dt\le\kappa\Lambda v$ holds at every point, since $\kappa\ge1$ and $v\ge0$; steps (iii)--(v) are unchanged with $\delta=0$. \qed

\paragraph{Reduction of \eqref{eq:identity-P1} to two parameter values.}
Fix $x$. As $a_1$ increases, $1/a_1-\hap(x)$ decreases, so $\Xi(x)$ does not decrease; it suffices to treat the smallest $a_1$. As a function of $\alpha'$, $\Xi(x)$ is an affine function minus a positive multiple of the positive part of an affine function, hence concave. On an interval of $\alpha'$ its minimum is attained at an end point, and the minimum over $x$ inherits this. The function $W-\alpha'Y$ is affine in $\alpha'$. This is the reduction used in Certificate~\ref{cert:identity-P1}. Since $\Xi$ is evaluated on closed intervals that cover $[\bref,1]$, and all functions are continuous there, the end points are included.

\subsection{The algebraic identity in Lean}\label{app:identity-lean}

The declaration \id{Ruler170.Identity.assemble} checks the rearrangement
for arbitrary linear and bilinear maps with explicit hypotheses.
The modules from \file{Tests.lean} through \file{Realization.lean}
construct the model for the actual competing measure. The space in
\id{Ruler170.Borel} consists of differences of the actions of finite
positive measures on bounded Borel tests. Indicators of Borel sets
separate measures. Fubini gives a well-defined bilinear correlation
on this space by evaluating a test $\varphi$ at $y-x$. Indeed, fixing
either variable and integrating out the other gives another bounded
Borel test. Thus two representations of one difference give the
same result. Reflection acts on the test by $t\mapsto-t$.
We may use bounded extensions of the locally bounded tests here by
the support bounds in Section~\ref{app:block-data}.

In \id{Ruler170.Identity.Terms}, take
\[
  (a,\beta,\gamma)=(\aref,\alpha',\gamma),\quad
  (o,h,p,G,d,e)=(\delta_0,h\,\dd x,p\,\dd x,G,\Dt\,\dd x,e).
\]
Thus $A=a+\beta-\gamma=a_1$, $H=\hap$, $u=H+d$ and
$\widehat G=G-\gamma\delta_0$. The remaining entries are as follows.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{25mm}X@{}}
\toprule
field & interpretation\\
\midrule
$P_0,P_1$ & $\phi-k\conv\phi$ and $k\conv\sigma_a+a_1^2 k\conv k$\\
$k,c,N$ & convolution by $k$, ordered correlation, and the form $N_{KW}$\\
$r,r_2,q,l$ & pairing with $K\conv(1-\U)$, $K_2\conv(1-\U)$, $q$ and $K\conv(\Uh-k\conv\Uh)$\\
$L,Y$ & pairing with $\gD$ and $KY$ respectively\\
\bottomrule
\end{tabularx}
\end{center}
In the formal model $r$ acts by total mass less $N_{KW}(\muref,\cdot)$,
$r_2$ by applying $r$ after convolution by $k$, and $l=r_2-\aref q-r$.
These agree with the table by symmetry and unit mass of $K,k$.
The two zero values follow from \eqref{eq:identity-zeros}. The last
field \id{first} now follows by substitution. Reflection supplies
\id{neg}. Use $\Leb|_{[-1,1]},\sigma_a,k\conv k$ as the three additional
measure arguments of \id{Terms.Realizes}. In the code the reference
excess is defined as $\aref(h+h^-)+h\ac h-\Leb|_{[-1,1]}$.
Equation~\eqref{eq:identity-rhoref} identifies it with $\sigma_a$
and distinguishes it from the competitor's slack.

The declaration \id{Ruler170.Borel.Smoothed.realizes} supplies the
fields of \id{Terms.Realizes}. These include the support cancellations
of Lemma~\ref{lem:identity-D2}. For the field \id{adjoint} only a sum
is required. Its two arguments are \id{Terms.response} and zero.
Lemma~\ref{lem:identity-D3}(ii) splits their sum into \grp{b0} and
\grp{psi} for the analytic estimates. No vanishing of \grp{psi}
is assumed. The field \id{derivative} follows from the definition
of $r$ and the equality of the original and condensed masses.
Take $v=\int\Dt$ and $z=\mass e$. For \id{mass} use
Lemma~\ref{lem:split}(iii). For \id{full} and \id{paid} use
\[
 P=\int k\conv y\,\dd\sigma,\qquad
 D_{\rm paid}=a_1\int k\conv y\,\dd e.
\]
Indeed \id{residual} equals $k\conv\sigma$ by condensation,
and $g^-$ vanishes at the shifts of $e$ used in the second integral.
The last three fields specify the values of the three budgets:
\[
 (B,G_{\rm scalar},E)=
 (\Ecl,\Egap,\Eexc+D_{\rm paid}).
\]
In making these identifications, move the smoothing operators by
Lemma~\ref{lem:identity-D4} and the linear forms by (R2)--(R4).
For $E$ use the right side of \eqref{eq:identity-excess} plus $zv/\mref$.
Lean checks its equality to the paid excess in \id{Terms.cancel}.
The groups \grp{TW}, \grp{KK} and the mass term are also included.
The conclusion, with no division by the mass of the gap or of the excess, is
\[
 B+G_{\rm scalar}+E+\frac{z^2}{2\mref}
     =J+\frac{J^2}{2\mref}-\frac P2+D_{\rm paid}.
\]
It is this equality that \id{Ruler170.Dual.estimates} uses.
The bound $D_{\rm paid}\le P/2$ follows in Lean from the two-sided
measure comparison \eqref{eq:identity-bothsides}.

\subsection{An exact control of the transcription}\label{app:identity-lattice}

The proof above is complete and does not depend on a computation. The formulas were also evaluated by programs, in exact rational arithmetic, on a discrete model.

The rules (R1)--(R5) hold on the lattice $n^{-1}\Z$ if measures are finite families of point masses, functions are arbitrary functions on the lattice, and a function $\xi$ is identified with the measure of masses $\xi(x)/n$. So the whole proof of Sections~\ref{app:identity-steps}--\ref{app:identity-collect} applies word for word, provided that (I0)--(I8) hold on the lattice. This can be arranged with random data. One chooses $\aref$, $h$, $p$, $W$, $\Lambda$, $\mu$, the kernels, $\beta_0$ and the split $u,e$ at random; one replaces Lebesgue measure on $[-1,1]$ by the even measure with masses $1/n$ at $\abs t<\bref$ and $\frac1n(\aref h+\phi)(\abs t)$ at $\bref\le\abs t\le1$, so that (I1) is true by construction; and one solves (I5) exactly for $Y$.

\begin{certificate}{identity}{Exact lattice control of Table~\ref{tab:identity}}\label{cert:identity-lattice}
\certfield{Statement} For each instance of a finite list of random lattice data that satisfy (I0)--(I8), the number $\Etot$, computed from $\mu$ by its definition \eqref{eq:identity-Etot}, minus the sum of the 17 expressions of Table~\ref{tab:identity} is the rational number $0$. The list contains instances with $n=25$ and $n=50$, with $\cutp+2\delta=\bref$ exactly, and an instance with a mixture of three kernels. In the instances with one kernel the facts of Table~\ref{tab:identity-unused} that concern $\U$ and the equation of $p$ are false; the output shows by how much.
\certfield{Arithmetic} Rational numbers with exact numerators and denominators (the denominator of $\Etot$ has up to 157 digits). There is no rounding.
\certfield{Success} Every residual is printed as $0$. In the negative controls one used fact is made false and the residual must be different from $0$: changing $Y$ by $1/1000$ at the point $x=1$ gives $-6.340\cdot10^{-6}$ for $n=25$ and $-2.538\cdot10^{-5}$ for $n=50$.
\certfield{Used in} Transcription check for Proposition~\ref{prop:identity}. The finite instances test the formulas. Sections~\ref{app:identity-rules}--\ref{app:identity-collect} give the algebraic proof, and Section~\ref{app:identity-lean} describes its formalization in Lean.
\end{certificate}

Two further programs, written independently, evaluate on such instances the splitting \eqref{eq:identity-assembly} and Lemma~\ref{lem:identity-forms}, with residual $0$ (here $\int p=-1$ is imposed on the lattice as well). Another program evaluates the table in double precision for discretizations of the actual reference data with $n=200$ and $n=400$, also for mixtures of three kernels. In this floating-point check the largest absolute residuals
reported for groups A, B and C are $8.3\cdot10^{-16}$,
$8.9\cdot10^{-16}$ and $1.8\cdot10^{-15}$, respectively.
These figures describe the archived computation. The identity follows
from the algebraic proof above.

\providecommand{\uM}{\mathsf M}            
\providecommand{\uK}{\mathsf K}            
\providecommand{\uKt}{\widetilde{\mathsf K}}
\providecommand{\Leak}{\mathrm L}           
\providecommand{\lamO}{\lambda_\Omega}     
\providecommand{\prof}{\mathsf q}          
\providecommand{\Ku}{K^{\natural}}         
\providecommand{\Kut}{\widetilde K^{\natural}}
\providecommand{\mm}{\mathsf m}            
\providecommand{\jj}{\mathsf j}            
\providecommand{\wt}{\mathsf w_3}\providecommand{\ww}{\mathsf w_2} 
\section{Smoothing kernels: proofs and certificates}\label{app:kernels}

This appendix proves Theorem~\ref{thm:kernels}. Definitions are those of Section~\ref{sec:kernels}. Throughout $\theta=0.95$, $\kappa=1.3$, $\lambda=4$, $\lamO=\lambda/\Omega$, $\Omega=\sqrt{\theta/V}$, and $\Delta=\Omega\delta$, so that
\begin{equation}\label{eq:kernels-lamD}
 \lamO\Delta=4\delta\le0.22 .
\end{equation}

\subsection{Unit coordinates and elementary facts}\label{sec:kernels-unit}

For a kernel $(\eta_i,M_i)$ let $\uM_i$ be as in \eqref{eq:kernels-unit}, and for $v\in\R$ let
\[
 \uK(v)=\sum_i\eta_i\int\uM_i(v-x)\uM_i(x)\dd x,\qquad
 \uKt(v)=\sum_i\eta_i\int\uM_i(v-x)\uM_i(x)\,\ee^{\lamO x}\dd x .
\]

\begin{lem}\label{lem:kernels-elementary}
Let $(\eta_i,M_i)$ be a kernel for $V>0$ in the sense of Definition~\ref{defn:kernels-admissible}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K(u)=\Omega\,\uK(\Omega u)$ and $\ee^{\lambda u/2}\Kl(u)=\Omega\,\uKt(\Omega u)$ for all $u\in\R$. Hence \textup{(K1)} is equivalent to
\begin{equation}\label{eq:kernels-K1unit}
 \uK(v)\ge0,\qquad 0\le\uKt(v)\le\kappa\,\uK(v)\qquad\text{for }0\le v<2\Delta .
\end{equation}
\item Put $m_{2k}(\uM_i):=\int x^{2k}\uM_i(x)\dd x$. Then $\int\uK=1$ and
\[
 \int v^2\uK=\sum_i2\eta_i\,m_2(\uM_i),\qquad \int v^4\uK=\sum_i\eta_i\bigl(2m_4(\uM_i)+6m_2(\uM_i)^2\bigr).
\]
\item The formulas \eqref{eq:kernels-unitmoments} hold.
\status{paper}
\end{enumerate}
\end{lem}
\begin{proof}
(i) The first formula is the change of variables $x\mapsto\Omega x$. For the second put $x=\frac u2+s$ in $\int M_i(u-x)M_i(x)\ee^{\lambda x}\dd x=\ee^{\lambda u/2}\int M_i(\frac u2-s)M_i(\frac u2+s)\ee^{\lambda s}\dd s$. The product of the two values of $M_i$ is an even function of $s$, so $\ee^{\lambda s}$ may be replaced by $\cosh(\lambda s)$. The functions $K$ and $\Kl$ are even and vanish for $\abs u\ge2\delta$; this gives \eqref{eq:kernels-K1unit}.
(ii) Expand $(x+x')^{2k}$ in $\iint(x+x')^{2k}\uM_i(x)\uM_i(x')\dd x\dd x'$; the odd moments vanish and $\int\uM_i=1$. No sign of $\uM_i$ is used.
(iii) Change of variables; $\widehat{M_i}(\xi)=\widehat{\uM_i}(\xi/\Omega)$.
\end{proof}

The last inequality of \eqref{eq:kernels-K1unit} says $(\ee^{\lamO\,\cdot}\uM)\conv\uM\le\kappa\,\uM\conv\uM$ on $[0,\infty)$ for a single kernel.

\paragraph{Arithmetic.}\label{par:kernels-arithmetic}
Three kinds of arithmetic are used in the certificates of this appendix.
\begin{enumerate}
\item \emph{Exact rational arithmetic.} Binary64 input numbers are read as the dyadic rationals which they are.
\item \emph{Ball arithmetic} (Arb through \file{python-flint} 0.9.0). A ball is a midpoint with a radius, and every operation returns a ball that contains all exact results.
\item The supplied cross-checks also use binary64 summation. The sign
argument for every two-component kernel below uses rational inequalities.
\end{enumerate}

\subsection{Legendre kernels}\label{sec:kernels-legendre}

\paragraph{Definition.} Let $m_0,\dots,m_{N-1}$ be the numbers of one column of Table~\ref{tab:kernels-coef1} or~\ref{tab:kernels-coef2}. Each decimal stands for the binary64 number nearest to it, read as an exact rational. Put
\begin{equation}\label{eq:kernels-legendre}
 \mathsf p(x):=\frac1{2m_0}\sum_{j=0}^{N-1}m_jP_{2j}(x)\quad(\abs x\le1),\qquad \mathsf p(x):=0\quad(\abs x>1),\qquad
 \uM(x):=\frac1\Delta\,\mathsf p\Bigl(\frac x\Delta\Bigr),
\end{equation}
with the Legendre polynomials $P_{2j}$. So $\mathsf p$ is even with rational coefficients, and $\int\mathsf p=1$ because $\int_{-1}^1P_{2j}=0$ for $j\ge1$. (For A, B, C and G80c $m_0=\frac12$.) In units of $\delta$ put, for $0\le v\le2$ and $\beta\ge0$,
\[
 \Ku(v):=\int_{v-1}^1\mathsf p(x)\mathsf p(v-x)\dd x,\qquad \Kut_\beta(v):=\int_{v-1}^1\ee^{\beta x}\,\mathsf p(x)\mathsf p(v-x)\dd x .
\]
Then $\uK(\Delta v)=\Delta^{-1}\Ku(v)$ and $\uKt(\Delta v)=\Delta^{-1}\Kut_\beta(v)$ with $\beta=\lamO\Delta=4\Delta\sqrt{V/\theta}=\lambda\delta\in(0,0.22]$. So the kernel $\uM$ satisfies (K1) for $V$ if and only if
\begin{equation}\label{eq:kernels-K1legendre}
 \Ku(v)\ge0,\qquad0\le\Kut_\beta(v)\le1.3\,\Ku(v)\qquad(0\le v<2),\qquad \beta=4\Delta\sqrt{V/\theta}.
\end{equation}

\paragraph{Positivity for a whole interval of \texorpdfstring{$\beta$}{beta}.} Let $R_n(v):=\int_{v-1}^1x^n\,\mathsf p(x)\mathsf p(v-x)\dd x$ and $B(v):=\int_{v-1}^1\mathsf p(x)^2\dd x$. These are polynomials in $v$ with rational coefficients, $R_0=\Ku$, and all of them vanish at $v=2$, where the interval of integration shrinks to a point.

\begin{lem}\label{lem:kernels-bernstein}
Let $0\le\beta_a<\beta_b\le\ln2$, $Q\ge1$, $\varepsilon:=2\beta_b^{Q+1}/(Q+1)!$. Define the polynomials $\mathsf P_q$ and $g_l$ in $v$ by
\[
 \sum_{n=0}^Q\frac{(\beta_a+\tau(\beta_b-\beta_a))^n}{n!}R_n(v)=\sum_{q=0}^Q\mathsf P_q(v)\,\tau^q,\qquad
 g_l:=\sum_{q=0}^l\binom lq\binom Qq^{-1}\mathsf P_q\quad(0\le l\le Q).
\]
If on $[0,2)$
\begin{equation}\label{eq:kernels-bernstein}
 \Ku>0,\qquad g_l-\varepsilon B>0,\qquad 1.3\,\Ku-g_l-\varepsilon B>0\qquad\text{for }l=0,\dots,Q,
\end{equation}
then \eqref{eq:kernels-K1legendre} holds for every $\beta\in[\beta_a,\beta_b]$.
\status{paper}
\end{lem}
\begin{proof}
Expanding the exponential, $\Kut_\beta=\sum_{n\ge0}\beta^nR_n/n!$. On $[v-1,1]\subset[-1,1]$ we have $\abs{x^n}\le1$, and the map $x\mapsto v-x$ sends this interval onto itself; hence $\abs{R_n(v)}\le\int_{v-1}^1\abs{\mathsf p(x)\mathsf p(v-x)}\dd x\le B(v)$ by the Cauchy--Schwarz inequality. For $\beta\le\ln2$, $\sum_{n>Q}\beta^n/n!\le2\beta^{Q+1}/(Q+1)!\le\varepsilon$. So $\Kut_\beta$ differs from the partial sum by at most $\varepsilon B$. With $\beta=\beta_a+\tau(\beta_b-\beta_a)$, $0\le\tau\le1$, the partial sum is $\sum_lg_l\binom Ql\tau^l(1-\tau)^{Q-l}$, because $\tau^q=\sum_{l\ge q}\binom lq\binom Qq^{-1}\binom Ql\tau^l(1-\tau)^{Q-l}$. The Bernstein weights are nonnegative and have sum $1$. So $\min_lg_l-\varepsilon B\le\Kut_\beta\le\max_lg_l+\varepsilon B$, and \eqref{eq:kernels-bernstein} gives the claim.
\end{proof}

Every polynomial in \eqref{eq:kernels-bernstein} is $(2-v)$ times a polynomial $\mathsf h$ with rational coefficients. To prove $\mathsf h>0$ on an interval $[a,a']$, let $D=\deg\mathsf h$ and expand $(1+s)^D\mathsf h\bigl(a+\frac{a'-a}{1+s}\bigr)$ in powers of $s$. If all coefficients are positive, then $\mathsf h>0$ on $[a,a']$: the points of $(a,a']$ correspond to $s\in[0,\infty)$ and the leading coefficient is $\mathsf h(a)$. Otherwise the interval is halved. All this is done in exact arithmetic, starting from $[0,2]$.

\begin{certificate}{kernels-legendre}{Positivity and moments of the Legendre kernels}\label{cert:kernels-legendre}
\certfield{Statement} For each of the five kernels and every $V$ in its certified range of Table~\ref{tab:kernels-legendre}:
\eqref{eq:kernels-K1legendre} holds; $\delta=\Delta\sqrt{V/\theta}\le0.055$, which is checked as $\Delta^2V/\theta\le0.055^2$ at the upper end; and
\begin{gather*}
 p_2=2\Delta^2\!\int_{-1}^1x^2\mathsf p,\qquad E S^4=C_4V^2,\quad C_4=\frac{\Delta^4}{\theta^2}\Bigl(2\!\int_{-1}^1x^4\mathsf p+6\Bigl(\int_{-1}^1x^2\mathsf p\Bigr)^2\Bigr),\\
 P(\abs S\ge0.0602)\le2\int_{0.0602/0.055}^2\Ku(v)\dd v
\end{gather*}
have the values in Tables~\ref{tab:kernels} and~\ref{tab:kernels-legendre}. The exact values of $p_2$ are
\[\begin{gathered}
\text{A: }\tfrac{2219462144796073769}{219902325555200000},\quad \text{B: }\tfrac{169884339792269}{16492674416640},\quad \text{C: }\tfrac{2929276676732343}{281474976710656},\\
\text{G43: }\tfrac{48508588669867005}{4503599627586494},\quad \text{G80c: }\tfrac{68852694087695}{6597069766656}.
\end{gathered}\]
\certfield{Arithmetic} Exact rational arithmetic, no rounding. The range of $\beta$ is enlarged to rational end points and divided into two intervals of equal length; on each one Lemma~\ref{lem:kernels-bernstein} is applied with $Q=13$, for which $\varepsilon\le1.43\cdot10^{-20}$. The inequality for the tail uses $\Ku\ge0$ and $\delta\le0.055$.
\certfield{Success} All $29$ polynomial inequalities \eqref{eq:kernels-bernstein} are proved on both intervals. The number of intervals of $v$ visited in all is $743$, $801$, $891$, $1909$, $3697$ (A, B, C, G43, G80c).
\certfield{Used in} Theorem~\ref{thm:kernels}, (K1)--(K3).
\end{certificate}

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrllllrr@{}}
\toprule
 & $\Delta$ & $\deg\mathsf p$ & certified range of $V$ & range of $\beta=\lambda\delta$ & $C_4\le$ & $\sup\Leak_V\le$ & sub. & cells\\
\midrule
A & $13.27$ & $28$ & $[1.122\cdot10^{-5},\,1.63\cdot10^{-5}]$ & $[0.1824,\,0.2199]$ & $405.68$ & $1.90\cdot10^{-6}$ & $2$ & $1857$\\
B & $16$ & $30$ & $[6.51\cdot10^{-6},\,1.1225\cdot10^{-5}]$ & $[0.1675,\,0.22]$ & $542.39$ & $8.45\cdot10^{-7}$ & $3$ & $784$\\
C & $21$ & $38$ & $[1.5\cdot10^{-6},\,6.5164\cdot10^{-6}]$ & $[0.1055,\,0.22]$ & $716.06$ & $2.67\cdot10^{-7}$ & $7$ & $4745$\\
G43 & $43.5$ & $66$ & $[1.15\cdot10^{-7},\,1.5186\cdot10^{-6}]$ & $[0.0605,\,0.22]$ & $1712.87$ & $2.05\cdot10^{-8}$ & $12$ & $7276$\\
G80c & $80$ & $110$ & $[2.9\cdot10^{-9},\,4.49\cdot10^{-7}]$ & $[0.0176,\,0.22]$ & $2174.50$ & $5.25\cdot10^{-10}$ & $23$ & $16680$\\
\bottomrule
\end{tabular}
\caption{The Legendre kernels on their certified ranges. ``Sub.'' counts subranges of $V$ in the earlier leakage calculation, ``cells'' the total number of rectangles visited in that calculation, and $\sup\Leak_V$ is taken over the certified range. The range of $\beta$ contains $4\Delta\sqrt{V/\theta}$ for all $V$ of the certified range.}\label{tab:kernels-legendre}
\end{table}

\paragraph{A second convolution and sign test.}
For a proof from the printed columns alone take $y=1-v/2$ and let
$u_j(t)=(1-2t)^j\mathsf p(1-2t)=\sum_k u_{jk}t^k$. Substitute
$x=1-2yt$ in the definition of $R_j$. The beta integral gives
\[
 \frac{R_j(v)}{2y}=
 \sum_{k,l} u_{jk}u_{0l}\frac{k!\,l!}{(k+l+1)!}\,y^{k+l},
 \qquad
 \frac{B(v)}{2y}=\int_0^1 u_0(yt)^2\dd t .
\]
These expressions include the limiting values at $y=0$. Applied once with
$[\beta_a,\beta_b]=[0,0.22]$ and $Q=13$, the tests of
Lemma~\ref{lem:kernels-bernstein} on the quotients have respectively
$214,256,250,499,964$ terminal intervals over all $29$ tests.
Here and below the order is A, B, C, G43, G80c.
For an upper bound on $\int\abs M$, subdivide $[0,1]$ in halves until
the Bernstein coefficients of $\mathsf p$ have a common weak sign
or depth $20$ is reached. On a cell of width $l$ and degree $n$
use $l\sum_{j=0}^n\abs{b_j}/(n+1)$ for the integral of the absolute
value, where $b_j$ are the Bernstein coefficients. This follows by the
triangle inequality and integrates exactly on sign-definite cells.
Double the sum by symmetry. The test in \file{checks/legendre.py}
starts at the decimals and verifies both nearest rounding and the
two exact sums of Table~\ref{tab:kernels-checksums}.

\paragraph{Leakage.} Here $\widehat{\uM}(\zeta)=\widehat{\mathsf p}(\Delta\zeta)$, so that by \eqref{eq:kernels-unitmoments}
\begin{equation}\label{eq:kernels-leaklegendre}
 \Leak_V(M)=\sup_{x\ge\Delta}\,d(x/\Delta)\,\bigl\lvert\widehat{\mathsf p}\bigl(x+\tfrac{\ii\beta}2\bigr)\bigr\rvert^2,\qquad \beta=4\Delta\sqrt{V/\theta}.
\end{equation}

\begin{lem}\label{lem:kernels-disc}
Let $\norm{\mathsf p}_1=\int_{-1}^1\abs{\mathsf p}$ and let $\mathsf p^{(k)}(\pm1)$ be the one-sided derivatives of the polynomial.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $\zeta\ne0$: $\displaystyle\widehat{\mathsf p}(\zeta)=\sum_{k=0}^{\deg\mathsf p}\frac{(-1)^k}{(\ii\zeta)^{k+1}}\bigl[\mathsf p^{(k)}(1)\ee^{\ii\zeta}-\mathsf p^{(k)}(-1)\ee^{-\ii\zeta}\bigr]$, and the derivatives $\widehat{\mathsf p}^{(j)}$ are given by the same formula with $(\ii x)^j\mathsf p(x)$ in place of $\mathsf p$.
\item For $\zeta_0\in\mathbb C$, $\rho>0$, $J\ge1$ and $\abs{\zeta-\zeta_0}\le\rho$:
\[
 \abs{\widehat{\mathsf p}(\zeta)}\le\sum_{j<J}\frac{\rho^j}{j!}\bigl\lvert\widehat{\mathsf p}^{(j)}(\zeta_0)\bigr\rvert+\frac{\rho^J\ee^\rho}{J!}\,\ee^{\abs{\operatorname{Im}\zeta_0}}\norm{\mathsf p}_1,\qquad \norm{\mathsf p}_1\le\Bigl(2\int_{-1}^1\mathsf p^2\Bigr)^{1/2}.
\]
\item For $\operatorname{Re}\zeta\ge Z>0$ and $0\le\operatorname{Im}\zeta\le y$: $\displaystyle\abs{\widehat{\mathsf p}(\zeta)}\le2\ee^y\sum_k\abs{\mathsf p^{(k)}(1)}\,Z^{-k-1}$.
\status{paper}
\end{enumerate}
\end{lem}
\begin{proof}
(i) Integrate by parts until the polynomial is exhausted; since $\mathsf p$ is even the sign of the exponent is immaterial. (ii) $\abs{\widehat{\mathsf p}^{(j)}(\zeta)}\le\ee^{\abs{\operatorname{Im}\zeta}}\norm{\mathsf p}_1$ for all $j$, since $\abs x\le1$. Use Taylor's formula at $\zeta_0$ with remainder of order $J$ and $\abs{\operatorname{Im}\zeta}\le\abs{\operatorname{Im}\zeta_0}+\rho$ on the disc. (iii) follows from (i), $\abs{\ee^{\pm\ii\zeta}}\le\ee^y$ and $\abs{\mathsf p^{(k)}(-1)}=\abs{\mathsf p^{(k)}(1)}$.
\end{proof}

\paragraph{One strip per column.}\label{app:legendre-strip}
We can dispense with the subdivisions in $V$ altogether. Write
$F(z)=\int_{-1}^1\mathsf p(t)\ee^{\ii zt}\dd t$ and $Y_0=0.11$.
The interval $0\le\beta\le0.22$ is covered if we work on
$0\le\operatorname{Im} z\le Y_0$. To avoid cancellation in the
endpoint formula at moderate frequencies, put
\[
 j_0(x)=\frac{\sin x}x,\qquad
 j_1(x)=\frac{j_0(x)-\cos x}x,\qquad
 j_{k+1}(x)=\frac{2k+1}x j_k(x)-j_{k-1}(x)\quad(k\ge1).
\]
Then $\int_{-1}^1 P_k(t)\ee^{\ii xt}\dd t=2\ii^k j_k(x)$.
For $k=0,1$ integrate directly. For $k\ge1$ integrate the identity
$(2k+1)P_k=P'_{k+1}-P'_{k-1}$ by parts, using
$P_{k+1}(\pm1)=P_{k-1}(\pm1)$. Write
$t^s\mathsf p(t)=\sum_k c_{sk}P_k(t)$, obtained recursively from
$(2k+1)tP_k=(k+1)P_{k+1}+kP_{k-1}$. Terms with odd $k+s$ vanish, so
\[
 a_s(x):=\frac{F^{(s)}(x)}{s!}=
 \frac2{s!}\sum_{k+s\ {\rm even}}(-1)^{(k+s)/2} c_{sk}j_k(x)
 \quad\text{is real.}
\]

On a real interval $[x-h,x+h]$ let $G(u)=\sum_{s<24}\abs{a_s(x)}u^s$
and $r=h+Y_0$. For $\abs t\le h$ and $0\le y\le Y_0$,
\begin{equation}\label{eq:kernels-strip}
 \abs{F(x+t+\ii y)}
 \le \sqrt{\frac{G(r)^2+G(h-Y_0)^2}{2}}
 +\Bigl(2\int_{-1}^1\mathsf p^2\Bigr)^{1/2}
     \frac{\ee^{Y_0}r^{24}}{24!}.
\end{equation}
Indeed, expand each $(t+\ii y)^s$. The majorants for the real and
imaginary parts of the polynomial are the sums over even and odd powers
of $y$, respectively, hence $(G(r)\pm G(h-Y_0))/2$. Square and add.
For the remainder integrate along the segment from $x$ to $x+t+\ii y$,
where $\abs{F^{(24)}}\le\ee^{Y_0}\norm{\mathsf p}_1$.

\begin{certificate}{kernels-legendre}{Leakage on the full strips}\label{cert:kernels-legendre-leakage}
\certfield{Statement} For the five columns, on the whole respective
half-strip $x\ge\Delta$, $0\le y\le0.11$, the bounds on
$d(x/\Delta)\abs{F(x+\ii y)}^2$ are
\[
 1.888\cdot10^{-6},\quad 8.395\cdot10^{-7},\quad
 2.627\cdot10^{-7},\quad 2.027\cdot10^{-8},\quad 5.187\cdot10^{-10}.
\]
\certfield{Arithmetic} In \file{checks/legendre.py} use $320$-bit
balls. At infinity use Lemma~\ref{lem:kernels-disc}(iii), with the
first $Z=128\cdot2^k$, $k\ge0$, that gives the claimed strict bound
after squaring and multiplying by $\cos^2\!\sqrt\theta$. Bisect
$[\Delta,Z]$, accepting a cell of half-width at most $2$ when the
right-hand side of \eqref{eq:kernels-strip}, squared, times
$d((x+h)/\Delta)$ is strictly below the target. Bound $d$ by
$\cos^2\!\sqrt\theta$ whenever the argument of the cosine may reach
$\pi/2$. This works by monotonicity on $[1,\infty)$.
\certfield{Success} $Z=256,256,256,1024,2048$, with respectively
$130,106,121,310,590$ accepted cells. The bounds are below \emph{every}
one of the $47$ corresponding stored upper estimates. Thus the original
rectangle tests (\id{filtA}) are a cross-check. Their binary endpoints
and rounding of their output play no part in this proof.
Multiplication by $0.6303\cdot0.8833/V$ at the lower endpoints
gives the bounds in Table~\ref{tab:kernels} and at most
$0.0938,0.0718,0.0976,0.0982,0.0996$ on the larger ranges of
Table~\ref{tab:kernels-legendre}.
\certfield{Used in} Theorem~\ref{thm:kernels}, (K4), and Appendix~\ref{app:cluster}.
\end{certificate}

\subsection{The band-limited function \texorpdfstring{$\mathsf m$}{m}}\label{sec:kernels-profile}

Let $\prof$, $\mm$, $\jj$, $\wt$, $\ww$ be as in \eqref{eq:kernels-r}--\eqref{eq:kernels-two}. Exact differentiation of the polynomial $\prof$ of degree $10$ gives
\begin{equation}\label{eq:kernels-qderiv}
\begin{aligned}
 \bigl(\prof^{(k)}(0)\bigr)_{k=0}^{10}:\quad&1,\ 0,\ -\tfrac{144}{25},\ \tfrac{162}{25},\ \tfrac{46914}{125},\ -\tfrac{232293}{25},\ \tfrac{3062538}{25},\ -\tfrac{21975282}{25},\\
 &2220624,\ \tfrac{284080608}{25},\ -70870464;\\
 \bigl(\prof^{(k)}(1)\bigr)_{k=0}^{10}:\quad&0,\ 0,\ 0,\ -\tfrac{123381}{500},\ -\tfrac{672399}{125},\ -\tfrac{1832784}{25},\ -\tfrac{17631576}{25},\ -\tfrac{119712978}{25},\\
 &-\tfrac{546284592}{25},\ -\tfrac{1487680992}{25},\ -70870464 .
\end{aligned}
\end{equation}

\begin{lem}\label{lem:kernels-profile}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $\widehat{\mm}(\xi)=\prof(\abs\xi)$ for $\abs\xi\le1$ and $0$ otherwise; $\int\mm=1$, $\int x^2\mm=-\prof''(0)=5.76$, and $\abs{\mm}\le\mm(0)\le0.16323103$.
\item For $x>0$, $\ \pi\,\mm(x)=a(x)+\operatorname{Re}\bigl(\ee^{\ii x}b(x)\bigr)$ with
\[
 a(x)=\frac{6.48}{x^4}+\frac{9291.72}{x^6}-\frac{879011.28}{x^8}-\frac{11363224.32}{x^{10}},\qquad
 b(x)=\sum_{k=3}^{10}\frac{(-1)^k\,\prof^{(k)}(1)}{(\ii x)^{k+1}} .
\]
\item For $j=0,1,2$, $\ \int_\R\mm(x)\,x^j\,\ee^{-\ii x}\dd x=0$.
\status{paper + Certificate~\ref{cert:kernels-profile}}
\end{enumerate}
\end{lem}
\begin{proof}
(i) is Fourier inversion: the function $\prof(\abs\xi)\one_{[-1,1]}$ is continuous, and by (ii) $\mm(x)=O(x^{-4})$. The transform is twice continuously differentiable, since $\prof'(0)=0$ and $\prof(1)=\prof'(1)=\prof''(1)=0$. The bound for $\abs{\mm}$ uses $\prof\ge0$ on $[0,1]$ (Certificate~\ref{cert:kernels-profile}). (ii) Integrate $\int_0^1\prof(s)\ee^{\ii sx}\dd s$ by parts eleven times: it is equal to $\sum_{k\le10}(-1)^k\bigl[\prof^{(k)}(1)\ee^{\ii x}-\prof^{(k)}(0)\bigr](\ii x)^{-k-1}$. Take real parts. For even $k$ the term with $\prof^{(k)}(0)$ is imaginary; for odd $k$ it is $(-1)^{(k+1)/2}\prof^{(k)}(0)x^{-k-1}$, and $\prof'(0)=0$. (iii) The integral is $\ii^j\,\widehat{\mm}^{(j)}(1)$. The $j$-th derivative exists for $j\le2$ because $x^2\mm$ is integrable, and it vanishes because $\prof$ has a zero of order three at $1$.
\end{proof}

Part (iii) is the cancellation on which the uniform theorem rests. By (ii) the oscillating part of $\mm$ has amplitude $\abs{\prof'''(1)}/(\pi x^4)\approx79/x^4$, and the other part is $6.48/(\pi x^4)\approx2.1/x^4$, both up to terms of higher order in $1/x$.

For $X>0$ let $E_X:=\sup_{\abs x\ge X}x^4\abs{\mm(x)}$, and for $j=0,\dots,4$ let $\bar{\mathsf m}_j:=\int_{-100}^{100}\abs x^j\abs{\mm(x)}\dd x$. For $i=0,\dots,3$ let $\mathsf a_i,\mathsf b_i$ be upper bounds for $y^{4+i}\abs{a^{(i)}(y)}$ and $y^{4+i}\abs{b^{(i)}(y)}$ on $[300,\infty)$, and $\mathsf b_i^*$ upper bounds for $y^{4+i}\abs{b^{(i)}(y)}$ on $[100,\infty)$.

\begin{certificate}{kernels-uniform}{Constants of the profile}\label{cert:kernels-profile}
\certfield{Statement} $\mathsf r\ge0.9999999$ on $[0,1]$, so $\prof\ge0$; $\ \max_{[0,1]}\mathsf r\le41.1271$; $\ \int_0^1\prof=\frac{2842993}{5544000}\le0.51280538$. Furthermore
\begin{center}
\begin{tabular}{@{}llllll@{}}
\toprule
 & $i=0$ & $i=1$ & $i=2$ & $i=3$ & $i=4$\\
\midrule
$\mathsf a_i$ & $6.58335$ & $26.54032$ & $133.94396$ & $812.36725$ & \\
$\mathsf b_i$ & $248.22751$ & $995.99990$ & $4998.68081$ & $30123.49028$ & \\
$\mathsf b_i^*$ & $259.919$ & $1067.172$ & & & \\
$\bar{\mathsf m}_i\le$ & $1.05625435$ & $2.41301492$ & $13.5988483$ & $230.513169$ & $8724.14893$\\
\bottomrule
\end{tabular}
\end{center}
$y^4a(y)\ge6.37665$ for $y\ge300$ and $y^4a(y)\ge5.5420$ for $y\ge100$; $E_{100}\le85.095992$, $E_{400}\le80.890367$, $E_{800}\le80.679674$.
\certfield{Arithmetic} For the uniform family the short independent check is \texttt{checks/band.py}. All
comparisons use integers and fractions. The degree-seven Bernstein
coefficients of $\mathsf r$ lie in $[1,41.127]$. For $a,b$ use
Lemma~\ref{lem:kernels-profile}(ii). After multiplying the $i$th derivative
by $y^{4+i}$, bound each term separately at the left endpoint. For $b$,
combine the sums for the real and imaginary parts by the Euclidean norm.
To bound $y^4a$ below one can subtract from $6.48$ the sum of the absolute
values of all the remaining terms.

For the absolute moments write $x=100u$, $0\le u\le1$. Replace
$\pi\mm(100u)$ by the degree-$300$ polynomial obtained by integrating the
Taylor polynomial of $\cos(100us)$ through order $301$ against $\prof(s)$.
The error is at most $100^{302}\int_0^1s^{302}\prof(s)\dd s/302!$.
On a cell $u=(i+w)2^{-l}$, $0\le w\le1$, write the polynomial in the
Bernstein basis of degree $n=300$ in $w$. Bisect if the coefficients
have both signs and $l<6$. On each final cell replace the Bernstein
coefficients by their absolute values. This majorizes the absolute
value even on a cell containing a zero. Integrate with the factor
$u^j$ using
\[
 \int_0^1 w^r\binom nk w^k(1-w)^{n-k}\dd w
 =\frac{(k+1)\cdots(k+r)}{(n+1)\cdots(n+r+1)} .
\]
Add the integrated error and multiply by $2\cdot100^{j+1}/\pi$.
\certfield{Success} There are $62$ final cells. Rounding the five upper
bounds outwards gives $1.050500$, $2.373305$, $13.345226$, $226.527362$,
$8579.818223$, all below the stated bounds.
\certfield{Used in} Sections~\ref{sec:kernels-two}--\ref{sec:kernels-proof}.
\end{certificate}

By the definition of $E_X$, for $j\le2$ and $X=100$,
\begin{equation}\label{eq:kernels-Cj}
\begin{gathered}
 \int_\R\abs x^j\abs{\mm}\dd x\le\mathsf C_j:=\bar{\mathsf m}_j+\frac{2E_{100}}{(3-j)100^{3-j}},\\
 \mathsf C_0\le1.0563111,\qquad\mathsf C_1\le2.4215246,\qquad\mathsf C_2\le15.3007682 .
\end{gathered}
\end{equation}

\subsection{The second component}\label{sec:kernels-second}

From here to Section~\ref{sec:kernels-uniform} let $\Delta>0$, let $\uM_1,\uM_2,Z_1,Z_2$ be as in \eqref{eq:kernels-two}, $\uK_i:=\uM_i\conv\uM_i$ and $\uKt_i(v):=\int\uM_i(v-x)\uM_i(x)\ee^{\lamO x}\dd x$. Let $\lamO\Delta\le0.22$ and, for $0\le v\le2\Delta$,
\[
 \gamma(v):=\ee^{\lamO v/2}\cosh\bigl(\lamO(\Delta-\tfrac v2)\bigr)=\tfrac12\bigl(\ee^{\lamO\Delta}+\ee^{\lamO(v-\Delta)}\bigr).
\]

\begin{lem}\label{lem:kernels-fejer}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $0\le\uK_2(v)\le\uKt_2(v)\le\gamma(v)\,\uK_2(v)$ for $0\le v\le2\Delta$.
\item If $0\le\eta\le1$ and $\uK=(1-\eta)\uK_1+\eta\uK_2$, then \eqref{eq:kernels-K1unit} holds for all $v\in[\Delta,2\Delta]$.
\item $1-\frac{12}{\pi\Delta}\le Z_2\le1$.
\item $\displaystyle\uK_2(v)\ge\frac{2}{\pi v^2}\Bigl(1-\frac1v\Bigr)-\frac4{\pi\Delta^2}$ for $v>0$.
\item $\displaystyle\uK_2(v)\ge\frac{16}{\pi^2v^4}\Bigl(1-\frac{9v^2}{16\Delta^2}\Bigr)^4\Bigl(\frac v4-\frac92\Bigr)$ for $18\le v\le\Delta$.
\status{paper}
\end{enumerate}
\end{lem}
\begin{proof}
(i) $\uM_2\ge0$. As in Lemma~\ref{lem:kernels-elementary}, $\uKt_2(v)=\ee^{\lamO v/2}\int\uM_2(\frac v2-s)\uM_2(\frac v2+s)\cosh(\lamO s)\dd s$. The integrand vanishes unless $\abs s\le\Delta-\frac v2$, and $1\le\cosh(\lamO s)\le\cosh(\lamO(\Delta-\frac v2))$ there.

(ii) $\uM_1$ is supported in $[-\Delta/2,\Delta/2]$, so $\uK_1(v)=\uKt_1(v)=0$ for $v\ge\Delta$. By (i), $\uK=\eta\uK_2\ge0$ and $0\le\uKt=\eta\uKt_2\le\gamma(v)\uK$, and $\gamma(v)\le\gamma(2\Delta)=\ee^{\lamO\Delta}\le\ee^{0.22}<1.2461<1.3$.

(iii) $\ww\le1$ and $\int\jj=1$ give $Z_2\le1$. For $\abs x\le\Delta$ we have $1-\ww(x/\Delta)\le2x^2/\Delta^2$ and $x^2\jj(x)=(1-\cos x)/\pi\le2/\pi$; for $\abs x>\Delta$, $\jj(x)\le2/(\pi x^2)$. So $1-Z_2\le\frac{8}{\pi\Delta}+\frac4{\pi\Delta}$.

(iv) By (iii) $\uK_2(v)\ge\int\jj(x)\jj(v-x)\ww(\frac x\Delta)\ww(\frac{v-x}\Delta)\dd x$. Without the windows the integral is $(\jj\conv\jj)(v)=\frac1\pi\int_0^1(1-s)^2\cos(sv)\dd s=\frac2{\pi v^2}(1-\frac{\sin v}v)$. For all real $x,x'$, $1-\ww(\frac x\Delta)\ww(\frac{x'}\Delta)\le2(x^2+x'^2)/\Delta^2$. By symmetry the windows remove at most
\[
 \frac4{\Delta^2}\int x^2\jj(x)\jj(v-x)\dd x=\frac4{\pi\Delta^2}\int(1-\cos x)\,\jj(v-x)\dd x=\frac4{\pi\Delta^2},
\]
because $\int\jj=1$ and $\int\jj(v-x)\cos x\dd x=\cos(v)\,\widehat{\jj}(1)=0$.

(v) Restrict the integral in (iv) to $x\in[\frac v4,\frac{3v}4]$. There $x$ and $v-x$ are at most $\frac34v\le\frac34\Delta$, so each window is at least $(1-\frac{9v^2}{16\Delta^2})^2$, and $x^2(v-x)^2\le v^4/16$. Finally
\[
 \int_{v/4}^{3v/4}(1-\cos x)(1-\cos(v-x))\dd x\ge\frac v2-2-2+\Bigl(\frac v4\cos v-\frac12\Bigr)\ge\frac v4-\frac92 ,
\]
where $\cos x\cos(v-x)=\frac12\cos v+\frac12\cos(2x-v)$ was used.
\end{proof}

\subsection{A common sign theorem for all two-component profiles}\label{sec:kernels-sign}

The choice of variable in this proof is the product of the two arguments
of the convolution. It handles the moving support and the exponential
weight at the same time. Only one polynomial test on a compact interval
is needed for the entire range of widths.

\begin{thm}\label{thm:kernels-sign}
Let $\Delta=2R$, $R\ge179$, $0\le\lamO\Delta\le0.22$ and
$(7/4)R^{-3/2}\le\eta\le1$. Then \eqref{eq:kernels-two} satisfies
\eqref{eq:kernels-K1unit}.
\status{paper + Certificates~\ref{cert:kernels-profile}, \ref{cert:kernels-uniform-near}, \ref{cert:kernels-uniform}}
\end{thm}

First $Z_2>0$ by Lemma~\ref{lem:kernels-fejer}. Because
$0\le1-\wt(x/R)\le3x^2/R^2$, \eqref{eq:kernels-Cj} gives
\begin{equation}\label{eq:kernels-mass}
 |1-Z_1|\le 3\mathsf C_2/R^2\le12\cdot15.3007682/\Delta^2,\qquad
 Z_1>0.998 .
\end{equation}

\paragraph{The four integrals.}
For $j=0,1,2$ put
\[
 C_j(v)=\int_\R x^j(v-x)^j\mm(x)\mm(v-x)\dd x
       =\frac{(-1)^j}\pi\int_0^1\prof^{(j)}(u)^2\cos(uv)\dd u .
\]
Indeed the Fourier transform of $x^j\mm(x)$ is $\ii^j$ times the
$j$th derivative of the even profile extended by zero. The squared
derivative is even. The extension is $C^2$ with third weak derivative
in $L^2$, so that Plancherel and Cauchy--Schwarz give, uniformly in $v$,
\begin{equation}\label{eq:kernels-third}
 \int_\R |x(v-x)|^3|\mm(x)\mm(v-x)|\dd x
 \le\int_\R x^6\mm(x)^2\dd x=\frac1\pi\int_0^1(\prof'''(u))^2\dd u<462 .
\end{equation}

\begin{certificate}{kernels-uniform}{The unwindowed integrals}\label{cert:kernels-uniform-near}
\certfield{Statement} Put $r=179$, $c_*=1-v^2/r^2$. For $0\le v\le80$,
\begin{equation}\label{eq:kernels-compact}
 c_*^3 C_0(v)>
 \frac{6.1c_*^2}{r^2}|C_1(v)|+\frac{16c_*}{r^4}|C_2(v)|+
 \frac{35\cdot462}{r^6}.
\end{equation}
For $v\ge80$,
\begin{equation}\label{eq:kernels-jet}
 \pi v^4 C_0(v)>8,\qquad v^2|C_1(v)|<0.45,\qquad v^2|C_2(v)|<883 .
\end{equation}
\certfield{Arithmetic} For $j=0,1,2$ put $P_j=(\prof^{(j)})^2$.
On $[0,80]$ take $w=(v/80)^2$ and form
\[
 T_j(w)=\sum_{k=0}^{132}\frac{(-1)^k80^{2k}}{(2k)!}
          \left(\int_0^1u^{2k}P_j(u)\dd u\right) w^k .
\]
Taylor's formula through order $265$ gives
$|\pi C_j-(-1)^j T_j|\le e_j=80^{266}\int_0^1u^{266}P_j(u)\dd u/266!
<10^{-26}$. For both signs independently, test the polynomial
\[
 c_*^3T_0\ \pm\frac{6.1c_*^2}{r^2}T_1
 \ \pm\frac{16c_*}{r^4}T_2
 -\frac{35\cdot462\cdot3.14159265358980}{r^6}
 -e_0-\frac{6.1}{r^2}e_1-\frac{16}{r^4}e_2 .
\]
Use the six intervals with successive endpoints
$0,1/32,1/16,1/8,1/4,1/2,1$ in $w$. For coefficients $d_k$ in powers
of the rescaled coordinate on each interval, the degree-$135$
Bernstein coefficient at $i$ is $\sum_{k\le i}\binom ik d_k/\binom{135}k$.

For the other range integrate by parts as in Lemma~\ref{lem:kernels-profile}.
Use $P=P_j$, $p=4$ for $j=0$ and $p=2$ otherwise. Separating the two
phases at $1$ gives
\[
 \left|\pi(-1)^j v^p C_j-
 \sum_{k\ {\rm odd}}(-1)^{(k+1)/2}P^{(k)}(0)v^{p-1-k}\right|
 \le\sqrt{B_0^2+B_1^2},\qquad
 B_l=\sum_{k\equiv l\bmod 2}|P^{(k)}(1)|80^{p-1-k}.
\]
The sums end at the degree of $P$. Coefficients of positive powers vanish.
For $j=0$ retain $P'''(0)=12.96$, discard positive terms of higher
derivative order and bound negative terms at $80$. For $j=1,2$ sum
absolute values at $80$.
\certfield{Success} All $4\cdot6\cdot136$ Bernstein coefficients are
strictly positive. The three endpoint comparisons hold after squaring
the positive margins. See \texttt{compact\_band} and \texttt{jet\_band}
in \texttt{checks/band.py}.
\certfield{Used in} Theorem~\ref{thm:kernels-sign}.
\end{certificate}

\paragraph{The product variable.}
For $0\le v\le\Delta$ put $t=v/(2R)$, $z=v-x$, $s=xz/R^2\le t^2$ and
$\alpha=\lamO R\le0.11$. Both $|x|,|z|\le R$ if and only if
$s\ge2t-1$. Indeed, $(R-x)(R-z)=R^2(1-2t+s)$ and $x+z\le2R$.
If both arguments are at most $R$, they are also at least $-R$ since
their sum is nonnegative. Thus
\begin{equation}\label{eq:kernels-product}
 \wt(x/R)\wt(z/R)=P(s):=
 \begin{cases}
 (1-4t^2+2s+s^2)^3,&2t-1\le s\le t^2,\\
 0,&s<2t-1.
 \end{cases}
\end{equation}
The zero of order at least three makes $P$ twice continuously
differentiable at the join.

By symmetry the tilt is $T(s)=\ee^{\alpha t}\cosh(\alpha\sqrt{t^2-s})$.
For the three target quantities $\uK,\uKt,1.3\uK-\uKt$ respectively
take $\chi=1,T,1.3-T$ and put $H(s)=\chi(s)/\chi(0)$. We have
$T(0)=(1+\ee^{2\alpha t})/2$ and $\chi(0)>0.1768$.
For $j=1,2,3$ on $2t-1\le s\le t^2$ the power series gives
\[
 \frac{|T^{(j)}(s)|}{j!}
 \le\ee^\alpha\frac{\alpha^{2j}}{(2j)!}\cosh\alpha .
\]
Indeed $t^2-s\le(1-t)^2\le1$ and $\binom{k}{j}\le\binom{2k}{2j}$.
The same estimates hold up to $s=0$ when $2t-1>0$. Hence
\[
 |H'|\le0.04,\qquad |H''|/2\le0.001,\qquad |H'''|/6\le0.001,
 \qquad |H|\le1.04 .
\]
For the last inequality use $H(0)=1$ and $|s|\le1$ on the support.

The second component has the larger support $|x|,|z|\le2R$.
There $0\le t^2-s\le(2-t)^2$. For $\chi=T$ we have
$H\ge1/\cosh\alpha>3/4$. For $\chi=1.3-T$ use
\[
 T(s)-T(0)\le2\alpha^2\ee^\alpha\cosh(2\alpha)
 <0.1768/4
\]
by the same first-derivative estimate with $t^2-s\le4$ and $|s|\le4$.
Consequently $H\ge3/4$ on the second support in all three cases.
This is where nonnegativity of $\uM_2$ is essential. After multiplication
by $Z_1^2/\chi(0)$ the three targets are bounded below by
\begin{equation}\label{eq:kernels-common}
 (1-\eta)\int\mm(x)\mm(z)P(s)H(s)\dd x+A R^{-3/2}\uK_2(v),
 \qquad A=0.98\cdot(3/4)\cdot(7/4).
\end{equation}

\paragraph{Taylor's formula for the first component.}
Let $0\le v\le R$ and $c=1-v^2/R^2\ge0$. At zero the coefficients of
$P$ through degree two are $c^3,6c^2,3c^2+12c$. On the active interval
$0\le c+2s+s^2\le(1-t^2)^2\le1$ and $0\le1+s\le5/4$.
Differentiating \eqref{eq:kernels-product} gives
\[
 |P|\le1,\quad |P'|\le7.5,\quad |P''|/2\le21.75,\quad
 |P'''|/6\le 8(5/4)^3+12(5/4).
\]
The third-derivative bound holds almost everywhere. The product rule
gives $|(PH)'''|/6<35$ there and the product is zero to the left of the
join. Taylor's integral remainder applies across it since $(PH)''$ is
locally absolutely continuous. Thus for \emph{all} $s\le t^2$,
\[
 PH=c^3+b_1s+b_2s^2+\rho,\qquad
 |b_1|\le6.1c^2,\quad |b_2|\le16c,\quad |\rho|\le35|s|^3 .
\]
This includes $v=R$, where $c=b_1=b_2=0$. By \eqref{eq:kernels-third},
the integral in \eqref{eq:kernels-common} is at least
\begin{equation}\label{eq:kernels-lower}
 c^3 C_0(v)-\frac{6.1c^2}{R^2}|C_1(v)|
           -\frac{16c}{R^4}|C_2(v)|-\frac{35\cdot462}{R^6}.
\end{equation}

For $R\le v\le2R$ the first support requires $0\le2t-1\le s\le t^2$.
For positive $s$ the function $(1-4t^2)/s+2+s$ is increasing, so that
\[
 0\le P(s)\le s^3\,\frac{(1-t^2)^6}{t^6}.
\]
This holds at $s=0$ and, with $|s|^3$, off the support. Hence the
absolute value of the integral in \eqref{eq:kernels-common} is at most
\begin{equation}\label{eq:kernels-upper}
 \frac{1.04\cdot462}{R^6}\,\frac{(1-t^2)^6}{t^6}.
\end{equation}

\begin{certificate}{kernels-uniform}{Comparison with the second component}\label{cert:kernels-uniform}
\certfield{Statement} The lower bound \eqref{eq:kernels-common} is
nonnegative for all three choices of $\chi$.
\certfield{Arithmetic} For $v\le80$, divide \eqref{eq:kernels-lower}
by $c^3>0$. Each subtracted term is largest at $R=179$ because
$cR^2=R^2-v^2$. Apply \eqref{eq:kernels-compact}.

For $80\le v\le R$ drop the first term of \eqref{eq:kernels-lower}
and multiply by $R^{3/2}v^2$. By \eqref{eq:kernels-jet} the cost is at most
\[
 \frac{6.1\cdot0.45}{\sqrt R}+
 \frac{16\cdot883+35\cdot462}{R^{5/2}}<0.28 .
\]
Here and below $1-\eta\le1$ is used only on the cost. By
Lemma~\ref{lem:kernels-fejer}(iv) the second component contributes at least
$2A(1-1/80-1/2)/\pi>0.39$ in these units.

For $R\le v\le2R$ multiply by $R^6$ instead. For $1/2\le t\le0.69$
the cost from \eqref{eq:kernels-upper} is at most
$1.04\cdot462\cdot(3/2)^6<5500$, while by part (iv) the gain is at least
\[
 \frac{2A R^{5/2}}{\pi(2t)^2}\bigl(1-1/R-2t^2\bigr)>7500.
\]
For $0.69\le t\le1$ use part (v). The comparison to prove is
\[
 1.04\cdot462\,\frac{(1-t^2)^6}{t^6}
 <
 \frac{16 A R^{3/2}}{\pi^2(2t)^3}
 \left(\frac14-\frac9{4Rt}\right)\left(1-\frac{9t^2}{16}\right)^4.
\]
The ratio of left to right decreases in $R$ and in $t$, since
$(1-t^2)/(1-9t^2/16)$ decreases. At $R=179$, $t=0.69$ the two sides
are below $93$ and above $120$, respectively.
\certfield{Success} All comparisons are strict on the indicated closed
intervals. It suffices to use $\pi<3.15$ and $\sqrt{179}>13.37$ in the
last three ranges. See \texttt{tilted\_band} in \texttt{checks/band.py}.
\certfield{Used in} Theorem~\ref{thm:kernels-sign}.
\end{certificate}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:kernels-sign}]
The last certificate and \eqref{eq:kernels-common} give all three signs
for $0\le v\le\Delta$. Lemma~\ref{lem:kernels-fejer}(ii) covers the rest.
\end{proof}

\subsection{The \texorpdfstring{$26$}{26} two-component kernels}\label{sec:kernels-two}

\paragraph{Definition.} The profiles are \eqref{eq:kernels-two} with $\Delta=\Delta_i$, $i=1,\dots,26$, from Table~\ref{tab:kernels-two}. The weight $\eta_i$ is a fixed binary64 number, equal to $5\Delta_i^{-3/2}$ up to a relative error below $10^{-15}$; the kernel is defined with this number. Put $\Delta_{27}:=41002$ and
\[
 V_i:=\theta\Bigl(\frac{0.055}{\Delta_i}\Bigr)^2 .
\]
The $i$-th kernel is used for $V\in[V_{i+1},V_i]$. Then $\delta=\Delta_i\sqrt{V/\theta}\le0.055$ and $\lamO=4\sqrt{V/\theta}$ runs over $[0.22/\Delta_{i+1},\,0.22/\Delta_i]$.

\begin{certificate}{kernels-mixture}{The fixed two-component profiles}\label{cert:kernels-mixture}
\certfield{Statement} Each of the $26$ profiles satisfies
\eqref{eq:kernels-K1unit} for every $V$ in its stated closed interval.
\certfield{Arithmetic} For the exact dyadic weights represented by the
\texttt{eta} fields of \texttt{data/asym/shapes.json} in the certificate
archive, compare $\eta_i^2\Delta_i^3$ with
$25(1\pm10^{-15})^2$. No approximate value of $\lamO$ is needed.
\certfield{Success} All $26$ comparisons hold, hence
$\eta_i^2(\Delta_i/2)^3\ge49/16$. Now apply Theorem~\ref{thm:kernels-sign}.
The separate lag calculations of \texttt{filtB} remain as a cross-check.
\certfield{Used in} Theorem~\ref{thm:kernels}, (K1).
\end{certificate}

\paragraph{Leakage of truncated band-limited functions.} The next lemma holds for all $\Delta>0$ and is also used for the uniform family. For $z\ge1$ put
\begin{equation}\label{eq:kernels-I12}
\begin{aligned}
 I_1(z)&:=\int_{-1}^1\prof(\abs s)\,\min\Bigl\{\frac{16\Delta}{35},\ \frac{2224}{\Delta^3(z-s)^4}\Bigr\}\dd s,\\
 I_2(z)&:=\int_{-1}^1(1-\abs s)\,\min\Bigl\{\frac{16\Delta}{15},\ \frac{40}{\Delta^2(z-s)^3}\Bigr\}\dd s .
\end{aligned}
\end{equation}

\begin{lem}\label{lem:kernels-majorant}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item For real $\sigma,\tau$: $\ \abs{\widehat{\wt}(\sigma+\ii\tau)}\le\ee^{\abs\tau}\min\{\frac{32}{35},\frac{278}{\sigma^4}\}$ and $\abs{\widehat{\ww}(\sigma+\ii\tau)}\le\ee^{\abs\tau}\min\{\frac{16}{15},\frac{40}{\abs\sigma^3}\}$.
\item For $z\ge1$ and $y\ge0$: $\displaystyle\ \abs{\widehat{\uM_1}(z+\ii y)}\le\frac{\ee^{\Delta y/2}}{2\pi Z_1}I_1(z),\quad\abs{\widehat{\uM_2}(z+\ii y)}\le\frac{\ee^{\Delta y}}{2\pi Z_2}I_2(z)$.
\status{paper}
\end{enumerate}
\end{lem}
\begin{proof}
(i) $\int\wt=\frac{32}{35}$ and $\int\ww=\frac{16}{15}$ give the first bounds. The function $\wt=(1-t^2)^3$ vanishes at $\pm1$ with its first two derivatives; $\wt'''=72t-120t^3$ has the values $\mp48$ at $\pm1$, and $\wt''''=72-360t^2$ satisfies $\int_{-1}^1\abs{\wt''''}<181.9$. Four integrations by parts give $\abs{\widehat{\wt}}\le\ee^{\abs\tau}(96+181.9)/\abs{\sigma+\ii\tau}^4$. In the same way $\ww=\ww'=0$, $\ww''=8$ at $\pm1$ and $\ww'''=24t$, so three integrations give $16+24=40$.

(ii) For real $\zeta$ the transform of the product $\mm(x)\wt(2x/\Delta)$ is the convolution
\[
 \frac1{2\pi}\int_{-1}^1\prof(\abs s)\,\frac\Delta2\,\widehat{\wt}\Bigl(\frac\Delta2(\zeta-s)\Bigr)\dd s,
\]
and by analytic continuation this holds for all $\zeta\in\mathbb C$. Insert (i) with $\sigma=\frac\Delta2(z-s)$, $\tau=\frac\Delta2y$; note $\frac\Delta2\cdot\frac{32}{35}=\frac{16\Delta}{35}$ and $278\cdot8=2224$. For $\uM_2$ use $\widehat{\jj}(s)=1-\abs s$ on $[-1,1]$.
\end{proof}

With $y=\lamO/2$ and \eqref{eq:kernels-lamD} the exponentials are at most $\ee^{0.055}$ and $\ee^{0.11}$. Let
\begin{equation}\label{eq:kernels-U}
 U_1(z):=\frac{\ee^{0.055}}{2\pi Z_1}I_1(z),\qquad U_2(z):=\frac{\ee^{0.11}}{2\pi Z_2}I_2(z).
\end{equation}
Both are nonincreasing on $[1,\infty)$, while $d$ is nondecreasing. So for any partition $1=z_0<z_1<\dots<z_n$
\begin{equation}\label{eq:kernels-supgrid}
 \sup_{z\ge1}d(z)\bigl\lvert\widehat{\uM_i}(z+\tfrac{\ii\lamO}2)\bigr\rvert^2\le\max\Bigl\{\max_{0\le l<n}d(z_{l+1})U_i(z_l)^2,\ \cos^2\!\sqrt\theta\;U_i(z_n)^2\Bigr\}.
\end{equation}

\begin{certificate}{kernels-mixture}{Moments, leakage and norms, two components}\label{cert:kernels-mixture-leakage}
\certfield{Statement} For $i=1,\dots,26$ and all $V\in[V_{i+1},V_i]$ the kernel satisfies the bounds in row $i$ of Table~\ref{tab:kernels-two}. In particular $p_2\le11.568050$, $E S^4\le1.20\cdot10^{-4}\,V$, $P(\abs S\ge0.0602)\le1.18\cdot10^{-6}$ and $0.6303\times0.8833\,\Leak\le0.0444\,V$. Moreover, in physical coordinates and for both components,
\[
 \int\abs{M}\le1.0568760,\qquad\int\abs x\abs{M}\dd x\le5.61\cdot10^{-4},\qquad\int x^2\abs{M}\dd x\le2.89\cdot10^{-6}.
\]
\certfield{Arithmetic} In addition to the data of \texttt{asym}, the
following verification uses \texttt{checks/mixtures.py} with $256$-bit
ball arithmetic. Read the weights as dyadic rationals and take the
extreme tilt $\lamO\Delta=0.22$ exactly.

\emph{Moments.} Write $A_j^\circ=Z_j\uM_j$. For $k=0,1,2$ integrate
$x^{2k}A_j^\circ$ on the positive half of the support and double.
Do the same for $xA_2^\circ$ to obtain the absolute first moment.
On $[0,1]$ use the first $39$ terms of each of the series for
$\pi\mm(x)$ and $\pi\jj(x)$. Their coefficients of $x^{2l}$ are,
respectively, $(-1)^l\int_0^1u^{2l}\prof(u)\dd u/(2l)!$ and
$(-1)^l/(2l+2)!$. The absolute error in either series is at most
$1/78!$. On $[1,r]$ for $r=\Delta_i/2$ or $\Delta_i$ use
Lemma~\ref{lem:kernels-profile}(ii) and
$\pi x^2\jj(x)=1-\cos x$. Besides integrals of powers we need
$J_n=\int_1^r x^n\ee^{\ii x}\dd x$. Compute $J_{-1}$ by differences
of the cosine and sine integrals. Compute the others in both directions
from $nJ_{n-1}+\ii J_n=r^n\ee^{\ii r}-\ee^{\ii}$.
Apply Lemma~\ref{lem:kernels-elementary}(ii) for $p_2$ and $C_4$.
Since $\uK_1$ has no contribution for physical lags above $0.055$,
the tail is bounded by
$\eta_i\,2m_2(\uM_2)\,(0.055/\Delta_i)^2/0.0602^2$ by Chebyshev's
inequality for $\uK_2$. For the remaining norms use
$\int |x|^j|\uM_1|\le\mathsf C_j/Z_1$, $\uM_2\ge0$ and
$\sqrt{V/\theta}\le0.055/\Delta_i$.

\emph{Leakage.} Use \eqref{eq:kernels-supgrid} on $[1,2]$, bisecting
a closed interval until its upper bound is below the proposed component
bound (\texttt{L1} or \texttt{L2} in \texttt{data/asym/shapes.json}).
The last interval extends to infinity since $d(2)=\cos^2\sqrt\theta$.
For $I_j(z)$ substitute $y=z-s$ separately on each side of zero in $s$.
In the minimum use the constant bound up to
$y=8.35/\Delta_i$ for $j=1$, $y=3.34716475/\Delta_i$ for $j=2$,
and the inverse power thereafter. Either bound is valid on both sides
of the switch. Expansion in $y$ leaves only integrals of powers and a
logarithm. Combine the two verified upper bounds with weights
$1-\eta_i,\eta_i$ and divide by $V_{i+1}$.

\emph{Verification from the printed tables alone.}
The option {\footnotesize\texttt{-{}-\detokenize{paper}}} uses none of the saved component bounds or
weights. Enclose $5\Delta_i^{-3/2}[1-10^{-15},1+10^{-15}]$ by a ball
for the entire calculation. This proves the moment estimates for any
weight in the prescribed interval. For leakage maintain two separate
partitions, starting each at $[1,2]$ with the last bound extended to
infinity as above. Include the weights and $0.6303\cdot0.8833$ in the
two interval bounds. While the \emph{sum of their separate maxima} is
at least the printed bound times $V_{i+1}$, bisect a cell with the
largest upper bound, alternating between components. The use of two
maxima matters, since the two suprema need not occur at the same frequency.
With this procedure $3966$ final cells suffice for all $26$ rows.

\certfield{Success} All $52$ component bounds hold on a total of $4751$
final intervals. The program also checks the upper bounds in both
Tables~\ref{tab:kernels-two} and~\ref{tab:cluster-two}, the two-sided
bounds on the second moment in the cluster computation and the uses of
the leakage estimate on all $104$ subintervals for the fixed mixtures.
\certfield{Used in} Theorem~\ref{thm:kernels}, (K2)--(K4) and \eqref{eq:kernels-H}.
\end{certificate}

\begin{table}[ht]
\centering\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrllllll@{}}
\toprule
$i$ & $\Delta_i$ & $V_i$ (rounded) & $\eta_i$ (rounded) & $p_2\le$ & $C_4\le$ & $P(\abs S\ge0.0602)\le$ & leakage $\le$\\
\midrule
1 & 358 & $2.24224\cdot10^{-8}$ & $7.3815\cdot10^{-4}$ & 11.490525 & $5.314\cdot10^{3}$ & $1.18\cdot10^{-6}$ & $4.44\cdot10^{-2}$\\
2 & 430 & $1.55422\cdot10^{-8}$ & $5.6075\cdot10^{-4}$ & 11.516729 & $6.658\cdot10^{3}$ & $7.43\cdot10^{-7}$ & $2.25\cdot10^{-2}$\\
3 & 516 & $1.07932\cdot10^{-8}$ & $4.2658\cdot10^{-4}$ & 11.535393 & $8.383\cdot10^{3}$ & $4.71\cdot10^{-7}$ & $1.15\cdot10^{-2}$\\
4 & 620 & $7.47594\cdot10^{-9}$ & $3.2388\cdot10^{-4}$ & 11.548519 & $1.064\cdot10^{4}$ & $2.97\cdot10^{-7}$ & $5.74\cdot10^{-3}$\\
5 & 744 & $5.19162\cdot10^{-9}$ & $2.4638\cdot10^{-4}$ & 11.557310 & $1.354\cdot10^{4}$ & $1.89\cdot10^{-7}$ & $2.91\cdot10^{-3}$\\
6 & 892 & $3.61176\cdot10^{-9}$ & $1.8768\cdot10^{-4}$ & 11.562918 & $1.729\cdot10^{4}$ & $1.20\cdot10^{-7}$ & $1.50\cdot10^{-3}$\\
7 & 1070 & $2.51004\cdot10^{-9}$ & $1.4285\cdot10^{-4}$ & 11.566202 & $2.218\cdot10^{4}$ & $7.58\cdot10^{-8}$ & $7.70\cdot10^{-4}$\\
8 & 1284 & $1.74309\cdot10^{-9}$ & $1.0867\cdot10^{-4}$ & 11.567759 & $2.857\cdot10^{4}$ & $4.81\cdot10^{-8}$ & $4.01\cdot10^{-4}$\\
9 & 1540 & $1.21173\cdot10^{-9}$ & $8.2735\cdot10^{-5}$ & 11.568050 & $3.689\cdot10^{4}$ & $3.05\cdot10^{-8}$ & $2.14\cdot10^{-4}$\\
10 & 1848 & $8.41482\cdot10^{-10}$ & $6.2939\cdot10^{-5}$ & 11.567432 & $4.777\cdot10^{4}$ & $1.94\cdot10^{-8}$ & $1.15\cdot10^{-4}$\\
11 & 2218 & $5.84152\cdot10^{-10}$ & $4.7866\cdot10^{-5}$ & 11.566169 & $6.202\cdot10^{4}$ & $1.23\cdot10^{-8}$ & $6.31\cdot10^{-5}$\\
12 & 2662 & $4.05539\cdot10^{-10}$ & $3.6405\cdot10^{-5}$ & 11.564463 & $8.065\cdot10^{4}$ & $7.76\cdot10^{-9}$ & $3.53\cdot10^{-5}$\\
13 & 3194 & $2.81695\cdot10^{-10}$ & $2.7699\cdot10^{-5}$ & 11.562469 & $1.050\cdot10^{5}$ & $4.92\cdot10^{-9}$ & $2.01\cdot10^{-5}$\\
14 & 3832 & $1.95703\cdot10^{-10}$ & $2.1078\cdot10^{-5}$ & 11.560301 & $1.369\cdot10^{5}$ & $3.12\cdot10^{-9}$ & $1.17\cdot10^{-5}$\\
15 & 4598 & $1.35929\cdot10^{-10}$ & $1.6037\cdot10^{-5}$ & 11.558039 & $1.786\cdot10^{5}$ & $1.98\cdot10^{-9}$ & $6.87\cdot10^{-6}$\\
16 & 5518 & $9.43812\cdot10^{-11}$ & $1.2198\cdot10^{-5}$ & 11.555746 & $2.333\cdot10^{5}$ & $1.26\cdot10^{-9}$ & $4.10\cdot10^{-6}$\\
17 & 6622 & $6.55346\cdot10^{-11}$ & $9.2787\cdot10^{-6}$ & 11.553469 & $3.049\cdot10^{5}$ & $7.95\cdot10^{-10}$ & $2.48\cdot10^{-6}$\\
18 & 7946 & $4.55147\cdot10^{-11}$ & $7.0591\cdot10^{-6}$ & 11.551242 & $3.988\cdot10^{5}$ & $5.04\cdot10^{-10}$ & $1.51\cdot10^{-6}$\\
19 & 9536 & $3.16021\cdot10^{-11}$ & $5.3693\cdot10^{-6}$ & 11.549087 & $5.220\cdot10^{5}$ & $3.20\cdot10^{-10}$ & $9.29\cdot10^{-7}$\\
20 & 11444 & $2.19429\cdot10^{-11}$ & $4.0842\cdot10^{-6}$ & 11.547020 & $6.835\cdot10^{5}$ & $2.03\cdot10^{-10}$ & $5.75\cdot10^{-7}$\\
21 & 13732 & $1.52399\cdot10^{-11}$ & $3.1072\cdot10^{-6}$ & 11.545054 & $8.952\cdot10^{5}$ & $1.29\cdot10^{-10}$ & $3.58\cdot10^{-7}$\\
22 & 16478 & $1.05838\cdot10^{-11}$ & $2.3638\cdot10^{-6}$ & 11.543191 & $1.173\cdot10^{6}$ & $8.14\cdot10^{-11}$ & $2.24\cdot10^{-7}$\\
23 & 19774 & $7.34954\cdot10^{-12}$ & $1.7982\cdot10^{-6}$ & 11.541436 & $1.538\cdot10^{6}$ & $5.16\cdot10^{-11}$ & $1.41\cdot10^{-7}$\\
24 & 23728 & $5.10419\cdot10^{-12}$ & $1.3680\cdot10^{-6}$ & 11.539788 & $2.016\cdot10^{6}$ & $3.27\cdot10^{-11}$ & $8.82\cdot10^{-8}$\\
25 & 28474 & $3.54448\cdot10^{-12}$ & $1.0406\cdot10^{-6}$ & 11.538246 & $2.644\cdot10^{6}$ & $2.08\cdot10^{-11}$ & $5.56\cdot10^{-8}$\\
26 & 34168 & $2.46156\cdot10^{-12}$ & $7.9166\cdot10^{-7}$ & 11.536808 & $3.468\cdot10^{6}$ & $1.32\cdot10^{-11}$ & $3.51\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\caption{The two-component kernels. Kernel $i$ is used for $V_{i+1}\le V\le V_i$, where $V_i=\theta(0.055/\Delta_i)^2$ and $V_{27}=\Vm=\theta(0.055/41002)^2$. $E S^4\le C_4V^2$; the last column bounds $0.6303\times0.8833\,\Leak/V$ on this interval.}\label{tab:kernels-two}
\end{table}

\subsection{The uniform family: every \texorpdfstring{$\Delta\ge20000$}{Delta >= 20000}}\label{sec:kernels-uniform}

Let $\Delta_0:=20000$. For real $\Delta\ge\Delta_0$ consider the kernel \eqref{eq:kernels-two} with
\begin{equation}\label{eq:kernels-par2}
 \delta=0.055,\qquad V=\theta\Bigl(\frac{0.055}\Delta\Bigr)^2,\qquad\lamO=\frac{0.22}\Delta,\qquad\eta=5\Delta^{-3/2}.
\end{equation}

\begin{thm}[Uniform kernel theorem]\label{thm:kernels-uniform}
For every real $\Delta\ge20000$ this kernel is admissible for $V=\theta(0.055/\Delta)^2$, and
\begin{gather*}
 p_2\le11.544913,\qquad E S^4\le3.79\cdot10^{-5}\,V,\qquad P(\abs S\ge0.0602)\le5.02\cdot10^{-11},\\
 0.6303\times0.8833\;\Leak\le7.46\cdot10^{-6}\,V .
\end{gather*}
Moreover $\int\abs{M_1}\le1.0563116$, $\int\abs{M_2}=1$, and for $i=1,2$ $\ \int\abs x\abs{M_i}\dd x\le1.84\cdot10^{-5}$, $\int x^2\abs{M_i}\dd x\le5.14\cdot10^{-8}$.
\status{paper + Certificates~\ref{cert:kernels-profile}, \ref{cert:kernels-uniform-near}--\ref{cert:kernels-uniform-moments}}
\end{thm}

By Theorem~\ref{thm:kernels-sign}, (K1) holds since
$\eta^2(\Delta/2)^3=25/8>49/16$.

For the remaining estimates set
$\mathsf W(x)=\wt(2x/\Delta)$, $Z_-=1-12\cdot15.3007682/\Delta^2$
and use \eqref{eq:kernels-mass}. The only use of this lower bound on
$Z_1$ is through the decreasing majorant $1/Z_-$.

Let $\underline Z_2:=1-\frac{12}{\pi\Delta}$, $m_{2k,i}:=\int x^{2k}\uM_i$, $p_{2,i}:=2m_{2,i}$.

\begin{lem}\label{lem:kernels-moments}
For $\Delta\ge\Delta_0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\displaystyle0<p_{2,1}\le\bar p_{2,1}:=\frac2{Z_-}\Bigl(5.76+\frac{12\bar{\mathsf m}_4}{\Delta^2}+\mathsf D\Bigr)$ with
\[
 \mathsf D:=\frac2{\pi\Delta^2}\Bigl[16\,\mathsf b_0^*+2\,\mathsf b_1^*+12\,(4\,\mathsf b_0^*+\mathsf b_1^*)\ln\frac\Delta{200}\Bigr];
\]
\item $\displaystyle0\le p_{2,2}\le\bar p_{2,2}:=\frac2{\pi\underline Z_2}\Bigl(\frac{16\Delta}{15}+\frac{40}{\Delta^2}\Bigr)$;
\item $\displaystyle\abs{m_{4,1}}\le\frac{\bar{\mathsf m}_4+E_{100}(\Delta-200)}{Z_-}$, $\displaystyle\quad0\le m_{4,2}\le\frac1{\pi\underline Z_2}\Bigl(\frac{16\Delta^3}{105}+47.2\Bigr)$;
\item $\displaystyle\sup_{z\ge1}d(z)\bigl\lvert\widehat{\uM_1}(z+\tfrac{\ii\lamO}2)\bigr\rvert^2\le\cos^2\!\sqrt\theta\;\bar U^2$, where, with $t_0^4=278\cdot\frac{35}{32}$,
\[
 \bar U:=\frac{8\,\ee^{0.055}}{2\pi Z_-\Delta^3}\Bigl[41.1271\Bigl(\frac8{35}t_0^4+278\ln\frac\Delta{t_0}\Bigr)+278\int_0^1\prof\Bigr];
\]
\item $\displaystyle\sup_{z\ge1}d(z)\bigl\lvert\widehat{\uM_2}(z+\tfrac{\ii\lamO}2)\bigr\rvert^2\le\Bigl(\frac{\ee^{0.11}}{2\pi\underline Z_2}\Bigr)^2\max\Bigl\{\frac{\sqrt\theta\,t_1(I_0+\frac{10}\Delta)^2}{\Delta^3},\ \frac{\sqrt\theta(\frac{1600}{t_1}+\frac{900}\Delta)}{\Delta^3},\ \frac{2500\cos^2\!\sqrt\theta}{\Delta^4}\Bigr\}$ with $t_1^3=37.5$ and $I_0=\frac8{15}t_1^2+\frac{40}{t_1}$.
\status{paper}
\end{enumerate}
\end{lem}
\begin{proof}
(i) $Z_1m_{2,1}=\int x^2\mm-\int x^2\mm(1-\mathsf W)$, and $\int x^2\mm=5.76$. The part $\abs x\le100$ of the second integral is at most $12\bar{\mathsf m}_4/\Delta^2$ in absolute value. For $x>100$ insert $\pi\mm=a+\operatorname{Re}(\ee^{\ii x}b)$. Since $a>0$ there (Certificate~\ref{cert:kernels-profile}), the part with $a$ is nonnegative and may be dropped in an upper bound for $m_{2,1}$. Put $G(x):=x^2(1-\mathsf W(x))b(x)$; then $\bigl\lvert\int_{100}^\infty\ee^{\ii x}G\bigr\rvert\le\abs{G(100)}+\int_{100}^\infty\abs{G'}$. For $100\le x\le\frac\Delta2$ we have $1-\mathsf W\le12x^2/\Delta^2$, $\abs{\mathsf W'}\le24x/\Delta^2$, so $\abs{G(100)}\le12\mathsf b_0^*/\Delta^2$ and $\abs{G'}\le(48\mathsf b_0^*+12\mathsf b_1^*)/(\Delta^2x)$. For $x\ge\frac\Delta2$, $\mathsf W=0$ and $\abs{G'}\le(2\mathsf b_0^*+\mathsf b_1^*)/x^3$, with integral $2(2\mathsf b_0^*+\mathsf b_1^*)/\Delta^2$. Adding, and multiplying by $\frac2\pi$ for the two half lines, gives $\mathsf D$. For the lower bound $Z_1m_{2,1}\ge5.76-12\bar{\mathsf m}_4/\Delta^2-2E_{100}/100>4>0$.

(ii) $Z_2m_{2,2}=\frac1\pi\int(1-\cos x)\ww(\frac x\Delta)\dd x=\frac1\pi\bigl(\frac{16\Delta}{15}-\Delta\,\widehat{\ww}(\Delta)\bigr)$; use Lemma~\ref{lem:kernels-majorant}(i) and Lemma~\ref{lem:kernels-fejer}(iii).

(iii) $x^4\abs\mm\le E_{100}$ for $100\le\abs x\le\frac\Delta2$. For the second, $Z_2m_{4,2}=\frac{\Delta^3}\pi\int_{-1}^1t^2(1-t^2)^2(1-\cos\Delta t)\dd t$. Here $\int_{-1}^1t^2(1-t^2)^2=\frac{16}{105}$, and three integrations by parts bound the integral with the cosine by $(2\cdot8+31.2)/\Delta^3$.

(iv) By Lemma~\ref{lem:kernels-majorant} we need $I_1(z)$ for $z\ge1$. Put $\Delta_1=\frac\Delta2$. For $s\in[0,1]$ use $\prof(s)\le41.1271(1-s)^3$ and $z-s\ge1-s=:\rho$; the substitution $x=\Delta_1\rho$ gives
\[
 \int_0^1\rho^3\min\Bigl\{\frac{32}{35}\Delta_1,\frac{278}{\Delta_1^3\rho^4}\Bigr\}\dd\rho=\Delta_1^{-3}\Bigl(\frac{32}{35}\cdot\frac{t_0^4}4+278\ln\frac{\Delta_1}{t_0}\Bigr),
\]
and $\Delta_1<\Delta$. For $s\in[-1,0]$, $z-s\ge1$. Finally $d\le\cos^2\!\sqrt\theta$.

(v) Put $T:=\Delta(z-1)$. For $s\in[0,1]$ substitute $x=\Delta(1-s)$; for $s\in[-1,0]$ use $\int_0^1(1-s)(1+s)^{-3}\dd s=\frac14$. This gives $I_2(z)\le\Delta^{-1}\bigl(J(T)+\frac{10}\Delta\bigr)$ with $J(T)=\int_0^\infty x\min\{\frac{16}{15},\frac{40}{(T+x)^3}\}\dd x$. Splitting at $t_1$, $J(T)\le J(0)\le I_0$; and $J(T)\le\int_0^\infty\frac{40x\dd x}{(T+x)^3}=\frac{20}T<\frac{40}T$. Moreover $d(z)\le\min\{\sqrt\theta\,(z-1),\cos^2\!\sqrt\theta\}$, because $\cos^2$ is Lipschitz with constant $1$. The three entries of the maximum bound $d\,I_2^2$ for $T\le t_1$, for $t_1\le T\le\Delta$ and for $T\ge\Delta$: in the second case $\frac{\sqrt\theta T}{\Delta^3}\bigl(\frac{40}T+\frac{10}\Delta\bigr)^2=\frac{\sqrt\theta}{\Delta^3}\bigl(\frac{1600}T+\frac{800}\Delta+\frac{100T}{\Delta^2}\bigr)$.
\end{proof}

\begin{certificate}{kernels-uniform}{Constants of the uniform family}\label{cert:kernels-uniform-moments}
\certfield{Statement} At $\Delta=\Delta_0=20000$: $\bar p_{2,1}\le11.520920$, $\eta\,\bar p_{2,2}\le0.0240131$, $(1-\eta)\bar p_{2,1}+\eta\bar p_{2,2}\le11.544913$; the bound for $\int v^4\uK$ that follows from Lemmas~\ref{lem:kernels-elementary}(ii) and~\ref{lem:kernels-moments} is at most $4.7602\cdot10^6$; $\eta\,\bar p_{2,2}(0.055/\Delta_0)^2/0.0602^2\le5.02\cdot10^{-11}$; the right sides in Lemma~\ref{lem:kernels-moments}(iv), (v) are at most $8.893\cdot10^{-17}$ and $4.138\cdot10^{-12}$; and with $V_{\mathrm u}=7.184375\cdot10^{-12}$
\[
 0.6303\times0.8833\times\bigl(8.893\cdot10^{-17}+5\Delta_0^{-3/2}\cdot4.138\cdot10^{-12}\bigr)\le7.46\cdot10^{-6}\,V_{\mathrm u} .
\]
\certfield{Arithmetic} In \texttt{checks/band.py} use the displayed bounds
of Certificate~\ref{cert:kernels-profile} and outward rational bounds for
the elementary functions. In detail, use Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ through power $25$ with the
alternating remainder, bisection for positive roots, Taylor's formula
for $\exp$ through degree $12$ with the first omitted term doubled
for $0\le x\le1$, and the even sum through degree $16$ for
$\cos\sqrt\theta$. For the logarithm remove powers of two to reduce
the argument to $1\le x\le2$. Put $u=(x-1)/(x+1)$ and use
$2\sum_{j=0}^{21}u^{2j+1}/(2j+1)$ with error at most
$2u^{45}/(45(1-u^2))$.
\certfield{Success} All displayed bounds hold. For the fourth moment of
the first component one may even omit the factor $1-\eta$ in the upper
bound for its contribution.
\certfield{Used in} Theorem~\ref{thm:kernels-uniform}, (K2)--(K4).
\end{certificate}

\begin{proof}[Proof of Theorem~\ref{thm:kernels-uniform}]
$M_1$, $M_2$ are bounded, even, supported in $[-\delta,\delta]$ with $\delta=0.055$, and have integral $1$; $Z_1>0$ by \eqref{eq:kernels-mass}. Condition (K1) follows from Theorem~\ref{thm:kernels-sign}. It remains to see that the bounds of Certificate~\ref{cert:kernels-uniform-moments}, valid at $\Delta_0$, hold for all $\Delta\ge\Delta_0$.

\emph{Second moment.} $\bar p_{2,1}$ is decreasing in $\Delta$, since $\Delta^{-2}\ln(\Delta/200)$ is decreasing for $\Delta>200\sqrt{\ee}$; and $\bar p_{2,1}>11.52$. For the sum $(1-\eta)\bar p_{2,1}+\eta\bar p_{2,2}$, the derivative of $-\eta$ contributes at most $\frac{3\eta}{2\Delta}\bar p_{2,1}\le\frac32\cdot5\cdot11.53\,\Delta^{-5/2}<87\,\Delta^{-5/2}$, and the derivative of $\eta\bar p_{2,2}$ is at most $-\frac12\cdot5\cdot\frac{32}{15\pi}\Delta^{-3/2}<-1.69\,\Delta^{-3/2}$. So the sum is decreasing.

\emph{Fourth moment.} $E S^4/V=\frac V{\theta^2}\int v^4\uK=\frac{0.055^2}{\theta\Delta^2}\int v^4\uK$. Replace $1-\eta$ by $1$ in the upper bound for the first contribution. After division by $\Delta^2$ the bound for $|m_{4,1}|$ decreases since $(\Delta-200)/\Delta^2$ decreases for $\Delta>400$. The other three bounds, for $m_{2,1}^2$, $\eta m_{4,2}$ and $\eta m_{2,2}^2$, decrease after this division as well, by (i)--(iii). At $\Delta_0$ the value is at most $7.5625\cdot10^{-12}\cdot4.7602\cdot10^6/0.95\le3.79\cdot10^{-5}$.

\emph{Tail.} $M_1\conv M_1$ vanishes where $\abs u\ge\delta=0.055$, since $\uM_1$ is supported in $[-\frac\Delta2,\frac\Delta2]$. Chebyshev's inequality for $M_2\conv M_2\ge0$ gives $P(\abs S\ge0.0602)\le\eta \bar p_{2,2}(0.055/\Delta)^2/0.0602^2$, which is decreasing.

\emph{Leakage.} $\Leak/V$ is at most $\frac{\Delta^2}{\theta\,0.055^2}$ times the sum of the bound in (iv) and $\eta$ times the bound in (v). Apart from the decreasing factor $Z_-^{-2}$ the first is proportional to $\Delta^{-6}(\text{const}+\text{const}\ln(\Delta/t_0))^2$ with positive constants, and the second decreases at least like $\Delta^{-9/2}$; both remain decreasing after multiplication by $\Delta^2$.

\emph{Norms.} $\int\abs{M_1}\le\mathsf C_0/Z_-$. In physical coordinates $\int\abs x^j\abs{M_1}\le(0.055/\Delta)^j\mathsf C_j/Z_-$, which is at most $6.7\cdot10^{-6}$ and $1.2\cdot10^{-10}$ for $j=1,2$. For the second component $\int x^2M_2\le(0.055/\Delta)^2\frac12\bar p_{2,2}\le5.14\cdot10^{-8}$, and
\[
 \int\abs xM_2\le\frac{0.055}\Delta\cdot\frac2{\pi\underline Z_2}\int_0^\Delta\frac{1-\cos x}x\dd x\le\frac{0.055}\Delta\cdot\frac2{\pi\underline Z_2}\Bigl(\ln\Delta+0.59+\frac1\Delta\Bigr)\le1.84\cdot10^{-5}.
\]
Indeed, integrate the cosine term from $20$ to $\Delta$ twice by parts.
The integral of $(1-\cos x)/x$ from $0$ to $\Delta$ is at most
$\ln\Delta+1/\Delta$ plus
\[
 \int_0^{20}\frac{1-\cos x}{x}\dd x-\ln20+
       \frac{\sin20}{20}+\frac2{20^2}<0.59.
\]
For the last inequality truncate the integrated series at the term with
$20^{122}$ and $\sin20/20$ at the term with $20^{120}$. Both are upper
sums by the alternating remainder. All these bounds decrease in $\Delta$
after including the physical scale.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:kernels}}\label{sec:kernels-proof}

(a) \emph{The five Legendre rows.} The kernels are bounded, even, have integral $1$ and support $[-\delta,\delta]$ with $\delta=\Delta\sqrt{V/\theta}$. At the upper ends of the ranges of Table~\ref{tab:kernels} one has $\delta\le0.054968$, $0.054987$, $0.054973$, $0.054661$, $0.054999$ (A, B, C, G43, G80c), so $\delta<0.055$. The ranges are contained in the certified ranges of Table~\ref{tab:kernels-legendre}; for G80c this uses $\Vs=2.24224\ldots\cdot10^{-8}>2.9\cdot10^{-9}$. By Certificate~\ref{cert:kernels-legendre} and Lemmas~\ref{lem:kernels-elementary},~\ref{lem:kernels-bernstein}, conditions (K1), (K2), (K3) hold with the constants of the tables; $E S^4/V=C_4V$ is largest at the upper end of the range. (K4) is Certificate~\ref{cert:kernels-legendre-leakage}.

\emph{The two-component row.} The intervals $[V_{i+1},V_i]$, $1\le i\le26$, are closed, have common end points, and cover $[\Vm,\Vs]$ because $V_1=\Vs$ and $V_{27}=\Vm$ by definition \eqref{eq:kernels-VsVb}. Theorem~\ref{thm:kernels-sign} with Certificate~\ref{cert:kernels-mixture} gives (K1), and Certificate~\ref{cert:kernels-mixture-leakage} gives (K2)--(K4).

\emph{The uniform row.} The map $\Delta\mapsto\theta(0.055/\Delta)^2$ is a bijection of $[20000,\infty)$ onto $(0,V_{\mathrm u}]$, and $\Vm<V_{\mathrm u}$. Theorem~\ref{thm:kernels-uniform} applies to every $V\in(0,V_{\mathrm u}]$.

The seven ranges are $[1.122\cdot10^{-5},\Vo]$, $[6.51\cdot10^{-6},1.122\cdot10^{-5}]$, $[1.5\cdot10^{-6},6.51\cdot10^{-6}]$, $[4.49\cdot10^{-7},1.5\cdot10^{-6}]$, $[\Vs,4.49\cdot10^{-7}]$, $[\Vm,\Vs]$, $(0,\Vm]$. Their union is $(0,\Vo]$.

(b) For $V\in[\Vm,\Vs]$ use Certificate~\ref{cert:kernels-mixture-leakage}, for $V\in(0,V_{\mathrm u}]$ Theorem~\ref{thm:kernels-uniform}. Since $\int\abs{M_2}=1$, $\sum_i\eta_i\bigl(\int\abs{M_i}\bigr)^2\le\max\{1,(\int\abs{M_1})^2\}$, which is at most $1.0568760^2<1.1170$ and $1.0563116^2<1.1158$ in the two cases.

(c) is immediate from the definitions, with $\Leak_0(\delta_0)=0$ as in Section~\ref{sec:coercivity}.\qed

\subsection{Coefficients of the Legendre kernels}\label{sec:kernels-coefficients}

Tables~\ref{tab:kernels-coef1} and~\ref{tab:kernels-coef2} determine the polynomials \eqref{eq:kernels-legendre} completely. The printed decimals are the shortest ones that identify the binary64 numbers. The tables were checked by a program of the package that reads the decimals from the source file of this appendix.
\begin{enumerate}
\item Each of the $141$ decimals, rounded to binary64, is equal to the number used in the programs.
\item The exact computation of Certificate~\ref{cert:kernels-legendre}, started from the printed decimals, proves all inequalities \eqref{eq:kernels-bernstein} again. It gives the same five fractions $p_2$ and the same numbers of visited intervals $743$, $801$, $891$, $1909$, $3697$.
\end{enumerate}
The fractions $p_2$ alone would not be a control of the tables: since $x^2=\frac13(P_0+2P_2)$ and the $P_{2j}$ are orthogonal, $p_2=2\Delta^2\bigl(\frac13+\frac{2m_1}{15m_0}\bigr)$ depends on $m_0$ and $m_1$ only. For a reader who copies the tables, Table~\ref{tab:kernels-checksums} gives two check sums that involve all coefficients. A single wrong entry changes the first sum, and an interchange of two different entries of one kernel changes the second.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}lrll@{}}
\toprule
kernel & $N$ & $\sum_jm_j$ & $\sum_jj\,m_j$\\
\midrule
A & $15$ & \texttt{0.0580163246906581372} & \texttt{0.2666707622532178767}\\
B & $16$ & \texttt{0.01337702852410588314} & \texttt{-0.0708743464157648345}\\
C & $20$ & \texttt{0.0241243458994343345} & \texttt{0.0350896017653320068}\\
G43 & $34$ & \texttt{0.0046745472499886819} & \texttt{-0.0882875945547857074}\\
G80c & $56$ & \texttt{0.00095896984404513201} & \texttt{-0.1598711617196026133}\\
\bottomrule
\end{tabular}
\caption{Check sums of the printed decimals of Tables~\ref{tab:kernels-coef1} and~\ref{tab:kernels-coef2}, $0\le j<N$. The sums are exact: the decimals are added as they are printed, without rounding.}\label{tab:kernels-checksums}
\end{table}

\begin{table}[ht]
\centering\scriptsize
\begin{tabular}{@{}rlll@{}}
\toprule
$j$ & A & B & C\\
\midrule
0 & \texttt{0.5} & \texttt{0.5} & \texttt{0.5}\\
1 & \texttt{-1.1425324504772618} & \texttt{-1.1745561977757517} & \texttt{-1.20575305561897}\\
2 & \texttt{1.2716159471765338} & \texttt{1.3976230057602157} & \texttt{1.5128757129040709}\\
3 & \texttt{-1.0961410995367844} & \texttt{-1.3819220800870262} & \texttt{-1.6242027950247953}\\
4 & \texttt{0.7383128503012566} & \texttt{1.1653598488002583} & \texttt{1.589440823486149}\\
5 & \texttt{-0.34567070331265376} & \texttt{-0.7973773820642472} & \texttt{-1.4333363535406058}\\
6 & \texttt{0.12190741389296815} & \texttt{0.4141488383105195} & \texttt{1.1773506688629785}\\
7 & \texttt{-0.02879005318377302} & \texttt{-0.15463018540178958} & \texttt{-0.8209442469707979}\\
8 & \texttt{0.013153292499912601} & \texttt{0.05040167167729608} & \texttt{0.4663728676520345}\\
9 & \texttt{0.008130569778618138} & \texttt{-0.012496686470389137} & \texttt{-0.20365899900676257}\\
10 & \texttt{0.0040472066572663536} & \texttt{-0.0001408659253672147} & \texttt{0.07268486435342235}\\
11 & \texttt{0.0032100124657793738} & \texttt{0.002520981984284172} & \texttt{-0.01774103875634215}\\
12 & \texttt{0.0041819362146772055} & \texttt{0.0019221064189207059} & \texttt{0.009291448466893022}\\
13 & \texttt{-0.0029360839977182187} & \texttt{-0.001439112590723159} & \texttt{-0.0036091404708403917}\\
14 & \texttt{0.009527486211837114} & \texttt{0.0037005762543048694} & \texttt{-0.0008732426838772835}\\
15 &  & \texttt{0.00026250963360074654} & \texttt{0.005718864159317105}\\
16 &  &  & \texttt{0.0008377090827660146}\\
17 &  &  & \texttt{-0.0017786228835919165}\\
18 &  &  & \texttt{-0.0005430061770224184}\\
19 &  &  & \texttt{0.001991888065408673}\\
\bottomrule
\end{tabular}
\caption{Coefficients $m_j$ of the kernels A, B, C in \eqref{eq:kernels-legendre}.}\label{tab:kernels-coef1}
\end{table}

\begin{table}[ht]
\centering\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rl@{\hspace{5mm}}rl@{\hspace{5mm}}rl@{}}
\toprule
$j$ & G43 & $j$ & G80c ($0$--$27$) & $j$ & G80c ($28$--$55$)\\
\midrule
0 & \texttt{0.5000000000239806} & 0 & \texttt{0.5} & 28 & \texttt{1.513603750138917}\\
1 & \texttt{-1.2393271201484657} & 1 & \texttt{-1.2469423261486547} & 29 & \texttt{-1.336978843642585}\\
2 & \texttt{1.6432434801544886} & 2 & \texttt{1.6741728359465315} & 30 & \texttt{1.1623364562331564}\\
3 & \texttt{-1.9241951815557} & 3 & \texttt{-1.9981880620533534} & 31 & \texttt{-0.9908620290221796}\\
4 & \texttt{2.1225362495663913} & 4 & \texttt{2.2606553729718306} & 32 & \texttt{0.8207497046261939}\\
5 & \texttt{-2.254820955375868} & 5 & \texttt{-2.4779338716138635} & 33 & \texttt{-0.6503516417300113}\\
6 & \texttt{2.3287325505175924} & 6 & \texttt{2.658543966255855} & 34 & \texttt{0.48436043719547184}\\
7 & \texttt{-2.3502880907291246} & 7 & \texttt{-2.8075939247090402} & 35 & \texttt{-0.3335123880891602}\\
8 & \texttt{2.325336207145161} & 8 & \texttt{2.928374533778577} & 36 & \texttt{0.21034806376235615}\\
9 & \texttt{-2.2559658129269953} & 9 & \texttt{-3.0231932890161093} & 37 & \texttt{-0.12125660824983801}\\
10 & \texttt{2.148149620434515} & 10 & \texttt{3.0939650735836324} & 38 & \texttt{0.06421280042953803}\\
11 & \texttt{-2.0050963411905363} & 11 & \texttt{-3.1418900201990327} & 39 & \texttt{-0.03121809290178542}\\
12 & \texttt{1.8315236459537234} & 12 & \texttt{3.1685803072945817} & 40 & \texttt{0.013690460328759419}\\
13 & \texttt{-1.6325252262280332} & 13 & \texttt{-3.174698187887093} & 41 & \texttt{-0.005237730405006931}\\
14 & \texttt{1.4146981754445027} & 14 & \texttt{3.161576410230475} & 42 & \texttt{0.001909703223360755}\\
15 & \texttt{-1.1785696409624946} & 15 & \texttt{-3.1299201522892215} & 43 & \texttt{-0.0009149275021953804}\\
16 & \texttt{0.927485113384009} & 16 & \texttt{3.081032789834897} & 44 & \texttt{0.0005276918663993054}\\
17 & \texttt{-0.6694765682454791} & 17 & \texttt{-3.015567193819712} & 45 & \texttt{-0.0001030045302017504}\\
18 & \texttt{0.43108852287721217} & 18 & \texttt{2.9347504004213945} & 46 & \texttt{-0.0002710411829871692}\\
19 & \texttt{-0.24185478493393253} & 19 & \texttt{-2.8392873174054776} & 47 & \texttt{0.000204709513349512}\\
20 & \texttt{0.11751037208753949} & 20 & \texttt{2.730502788001499} & 48 & \texttt{0.00012039026915642461}\\
21 & \texttt{-0.04937679976254847} & 21 & \texttt{-2.609455626046672} & 49 & \texttt{-0.0002796173296282483}\\
22 & \texttt{0.019518556699745084} & 22 & \texttt{2.4772681519697257} & 50 & \texttt{0.00011112535054367585}\\
23 & \texttt{-0.007354896508584058} & 23 & \texttt{-2.334534783439951} & 51 & \texttt{0.00019109404845775883}\\
24 & \texttt{0.002332266144764242} & 24 & \texttt{2.183037291762218} & 52 & \texttt{-0.00021461806571383978}\\
25 & \texttt{0.0005327552551337038} & 25 & \texttt{-2.024077898073938} & 53 & \texttt{3.950462082125805e-5}\\
26 & \texttt{-0.000703406135349931} & 26 & \texttt{1.8592625860931422} & 54 & \texttt{0.00011000838308345025}\\
27 & \texttt{0.0012991411463949283} & 27 & \texttt{-1.6886435525757948} & 55 & \texttt{-0.0001526903606727979}\\
28 & \texttt{-0.0006034101296175513} & & & &\\
29 & \texttt{-0.0008333882572572428} & & & &\\
30 & \texttt{0.002334140886650876} & & & &\\
31 & \texttt{-0.001258530934177487} & & & &\\
32 & \texttt{-0.0010904877161011814} & & & &\\
33 & \texttt{0.0016943912684494393} & & & &\\
\bottomrule
\end{tabular}
\caption{Coefficients $m_j$ of the kernels G43 ($0\le j\le33$) and G80c ($0\le j\le55$).}\label{tab:kernels-coef2}
\end{table}
\FloatBarrier

\providecommand{\grp}[1]{\textsf{#1}}
\providecommand{\QC}{\mathcal Q_{\mathrm C}}
\providecommand{\Kfl}{\mathcal K}
\providecommand{\Ep}{\mathcal E}
\providecommand{\rE}{r_{\mathcal E}}
\providecommand{\Leak}{\mathrm L}
\providecommand{\Is}{I^{\sharp}}                 
\providecommand{\Kb}{\Kfl^{\mathrm s}}           
\providecommand{\Jop}{\mathcal J}                
\providecommand{\uu}{\mathsf u}                  
\providecommand{\eps}{\epsilon}
\providecommand{\fl}{\operatorname{fl}}

\section{Proof of the coercivity inequality}\label{app:coercivity}

For a short route through the matrix comparison, use
Sections~\ref{app:coercivity-finite} and~\ref{app:coercivity-derivative},
the mesh and entry formulas of Section~\ref{app:coercivity-second},
then Sections~\ref{app:coercivity-model} and~\ref{app:coercivity-integer}.
The two older positivity tests are included as separate checks.

This appendix proves Lemma~\ref{lem:formreduction} and Theorem~\ref{thm:coercivity}. Section~\ref{app:coercivity-reduction} contains the proof of the lemma. Section~\ref{app:coercivity-finite} reduces the theorem to one operator $T$ at four parameter points, and Section~\ref{app:coercivity-derivative} describes the derivative of the integral part. Sections~\ref{app:coercivity-first} and~\ref{app:coercivity-second} give two proofs of $T\ge\eps$ that do not depend on each other. Section~\ref{app:coercivity-floating} proves the statements on floating-point arithmetic that are used, Section~\ref{app:coercivity-model} bounds the effect of the approximations of the reference functions, and Section~\ref{app:coercivity-certificates} contains the certificates.

Throughout, $\lambda=4$, $\ell_0=0.055$, $\theta=0.95$, $k_\theta=\cos^2\sqrt\theta=0.31520741\ldots$, $E(x)=\ee^{-\lambda(x-\bref)/2}$, $s_0:=\sqrt{\Vo}=0.00403732\ldots$, $\Omega_0:=\sqrt{\theta/\Vo}=241.41\ldots$, and $\widehat F(\zeta)=\int F(x)\ee^{-\ii\zeta x}\dd x$. Functions on an interval are extended by $0$. The norm of an operator is its norm on $L^2$.

\subsection{Reduction to an explicit form}\label{app:coercivity-reduction}

\begin{lem}\label{lem:coercivity-cosine}
Let $\eta$ be a probability measure on $\R$ with bounded support and variance $V$. If $\sqrt V\,\abs\xi\le\pi/2$, then $\abs{\widehat\eta(\xi)}\ge\cos(\sqrt V\,\xi)\ge0$. Hence $\widehat k(\xi)=\abs{\widehat\eta(\xi)}^2\ge\cos^2(\sqrt V\,\xi)$ for $k=\eta\ac\eta$. \status{paper + Lean for the normalized front}
\end{lem}

\begin{proof}
Let $s_\xi:=\sqrt V\abs\xi$; we may assume $s_\xi>0$. For fixed $s_*\in(0,\pi/2]$ consider
\[
 g(s):=\cos s-\cos s_*+\frac{\sin s_*}{2s_*}\,(s^2-s_*^2),\qquad g'(s)=s\Bigl(\frac{\sin s_*}{s_*}-\frac{\sin s}{s}\Bigr).
\]
The function $\sin s/s$ decreases strictly on $(0,\pi]$, and for $s>\pi$ it is less than $1/\pi<2/\pi\le\sin s_*/s_*$. So $g'<0$ on $(0,s_*)$ and $g'>0$ on $(s_*,\infty)$. As $g$ is even and $g(s_*)=0$, we have $g\ge0$ on $\R$. Let $y$ have law $\eta$ and mean $\bar y$, take $s=\xi(y-\bar y)$ and $s_*=s_\xi$. Since $E s^2=\xi^2V=s_*^2$, the expectation of $g(s)\ge0$ gives $E\cos(\xi(y-\bar y))\ge\cos s_*$. Finally $\abs{\widehat\eta(\xi)}=\abs{E\,\ee^{-\ii\xi(y-\bar y)}}\ge E\cos(\xi(y-\bar y))$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:formreduction}]
Here $\Dt$ is bounded with compact support, and $M$ is a finite
signed measure with compact support, including the case $M=\delta_0$.
Thus $f$ is bounded and supported in $I_\delta$. Only bounded portions
of $\Lambda$ and $v$ occur in the pairings. Fubini's theorem applies
to the spatial integrals. Write $f=\fL/\sqrt\Lambda$ and $F:=\fL$. Note that $\sqrt{\Lambda(x)/\Lambda(y)}=\ee^{\lambda(x-y)/2}$.

\emph{The terms with explicit kernels.} The kernel $v(x-y)$ is symmetric because $v=1-\mref W$ is even. So $\frac1{2\mref}\ip{v\conv f}f$ has, as a form in $F$, the kernel $E(x)E(y)v(x-y)/(2\ell_0\mref)$. Next,
\[
 \ip{\Lambda f}{f\ac\hap}=\iint\Lambda(x)f(x)f(y)\,\hap(x+y)\dd x\dd y ,
\]
and the symmetric part of $\Lambda(x)/\sqrt{\Lambda(x)\Lambda(y)}=\ee^{\lambda(x-y)/2}$ is $\cosh(\lambda(x-y)/2)$. Finally $\alpha'\ip Y{f\ac f}=\frac{\alpha'}2\iint Y(\abs{x-y})f(x)f(y)\dd x\dd y$, because $Y=0$ on $(-\infty,\bref)$. The three terms together are $\ip F{CF}-\frac1{2a_1}\ip F{\Ep F}$, by the definition \eqref{eq:coercivity-c} of $c$.

\emph{The term with $k$.} Put $A:=F\ac F$, that is $A(z)=\int F(x)F(x+z)\dd x$. This is an even function with $\abs A\le A(0)=\norm F^2$. We have
\[
 a_1\ip{\Lambda f}{k\conv f}=a_1\iint\ee^{\lambda z/2}F(x)F(x-z)\dd x\dd k(z)=a_1\int\cosh\bigl(\tfrac{\lambda z}2\bigr)A(z)\dd k(z),
\]
since $k$ and $A$ are even. The measure $\eta$ gives full mass to $[0,\cutp)$, so $\abs z<\cutp$ for $k$-almost all $z$, and $\int z^2\dd k=2V$. From $\cosh r-1=2\sinh^2\frac r2\le\frac{r^2}2\cosh^2\frac r2\le\frac{r^2}2\cosh r$ we get
\[
 a_1\int\Bigl(\cosh\bigl(\tfrac{\lambda z}2\bigr)-1\Bigr)A\dd k\ \ge\ -a_1\,\frac{\lambda^2}8\cosh\Bigl(\frac{\lambda\cutp}2\Bigr)\,2V\,\norm F^2 ,
\]
which is the second term on the right of \eqref{eq:coercivity-reduction}. Since $F\in L^1\cap L^2$, $A$ is continuous and
$\widehat A=\abs{\widehat F}^2\in L^1$. Fourier inversion followed
by integration against the finite even measure $k$ gives $a_1\int A\dd k=\frac{a_1}{2\pi}\int\widehat k\,\abs{\widehat F}^2\dd\xi$. If $V=0$, then $k=\delta_0$, $\widehat k=1=\chi_0$, and nothing is lost. Let $V>0$. For $\abs\xi\le\Omega$ Lemma~\ref{lem:coercivity-cosine} gives $\widehat k\ge\chi_V$. For $\abs\xi>\Omega$ the same lemma and $\widehat k\ge0$ give $\widehat k\ge\cos_+^2(\sqrt V\,\xi)$, so that $\widehat k-\chi_V\ge-\bigl(\cos^2\sqrt\theta-\cos_+^2(\sqrt V\,\xi)\bigr)$, and the bracket is nonnegative. Now
\[
 F(x)=\int\sqrt{\Lambda(x)}\,\Dt(x-s)\dd M(s)=\int\ee^{\lambda s/2}\bigl(\sqrt\Lambda\,\Dt\bigr)(x-s)\dd M(s) ,
\]
hence $\widehat F(\xi)=\widehat M(\xi+\tfrac{\ii\lambda}2)\,(\sqrt\Lambda\,\Dt)^{\wedge}(\xi)$. Therefore
\[
 \frac{a_1}{2\pi}\int\widehat k\,\abs{\widehat F}^2\dd\xi\ \ge\ a_1\ip F{\Kfl_VF}-\frac{a_1}{2\pi}\Leak_V(M)\int\bigl\lvert(\sqrt\Lambda\,\Dt)^\wedge\bigr\rvert^2\dd\xi
 =a_1\ip F{\Kfl_VF}-a_1\Leak_V(M)\int\Lambda\Dt^2 .
\]

\emph{The term with $u$.} Since $u$ lives on $[\bref,1]$,
\[
 \ip{\Lambda f}{u\ac f}=\iint\Lambda(x)f(x)\,u(s)\,f(x+s)\dd x\dd s=\int_{\bref}^1u(s)\,\ee^{-\lambda s/2}A(s)\dd s .
\]
Write $u=\frac1{2a_1}(1+\omega)$ on $[\bref,1]$; then $\abs\omega\le1$. By \eqref{eq:coercivity-pair}, $\int_{\bref}^1\ee^{-\lambda s/2}A(s)\dd s=\ip F{\Ep F}$, and $\abs{\int_{\bref}^1\omega(s)\ee^{-\lambda s/2}A(s)\dd s}\le\ip{\abs F}{\Ep\abs F}\le\rE\norm F^2$. So the term is at least $\frac1{2a_1}\ip F{\Ep F}-\frac{\rE}{2a_1}\norm F^2$.

Adding the three parts gives \eqref{eq:coercivity-reduction}.

\emph{The numerical statements.} For $a_1\le0.630288$ the factor in front of $V\norm F^2$ is at most $0.630288\cdot4\cosh(0.1)=2.53376\ldots\le2.5338$. By Lemma~\ref{lem:split}(i), $-\hap\le\Dt\le1/a_1-\hap$ on $[\bref,1]$, so $\int\Lambda\Dt^2$ is at most the integral in \eqref{eq:coercivity-I2}. For fixed $x$ the numbers $\hap(x)$ and $1/a_1-\hap(x)$ are affine functions of $(1/a_1,\alpha')$. Their squares are convex, so the maximum of the two squares and its integral are convex functions of $(1/a_1,\alpha')$. A convex function on a rectangle attains its maximum at a vertex. The four vertex values are in Certificate~\ref{cert:coercivity-I2}.
\end{proof}

\subsection{Reduction to four parameter points}\label{app:coercivity-finite}

Let $\Is=[l,l']$ be an interval with $I'\subset\Is$, $2l>\bref$ and $l'-l<1$. Then the kernel \eqref{eq:coercivity-c} is defined on $\Is\times\Is$ by the same formula; the restriction $\abs{x-y}\le1$ in \eqref{eq:coercivity-pair} is void, and $x+y>\bref$. Let $r^+$ be a number not smaller than the largest eigenvalue of $\Ep$ on $L^2(\Is)$. Define on $L^2(\Is)$
\begin{equation}\label{eq:coercivity-T}
\begin{gathered}
 T=T_{a_1,\alpha'}:=d+a_1\Kb+C-\varrho_1\,\omega_1\otimes\omega_1-\varrho_2\,\omega_2\otimes\omega_2,\\
 d:=a_1k_\theta-\frac{r^+}{2a_1}-\varrho_0,\qquad \Kb:=\Kfl_{\Vo}-k_\theta ,
\end{gathered}
\end{equation}
where $\omega\otimes\omega$ is the operator $F\mapsto\ip\omega F\omega$ and $\Kb$, $C$ are compressed to $L^2(\Is)$. The operator $\Kb$ has the Fourier multiplier $(\cos^2(s_0\xi)-k_\theta)\one_{\{\abs\xi\le\Omega_0\}}$. It is nonnegative, since $s_0\Omega_0=\sqrt\theta<\pi/2$; so
\[
 \Kb\ge0 .
\]

\begin{lem}\label{lem:coercivity-corners}
If $T_{a_1,\alpha'}\ge\eps$ on $L^2(\Is)$ at the four vertices of $[0.6219,0.6303]\times[-0.0048,0.0071]$, then, for all $(a_1,\alpha')$ in this rectangle, all $V\in[0,\Vo]$ and all $F\in L^2(I')$,
\[
 \ip F{\QC F}\ge(\varrho_0+\eps)\norm F^2+\varrho_1\ip{\omega_1}F^2+\varrho_2\ip{\omega_2}F^2 .
\]\status{paper}
\end{lem}

\begin{proof}
\emph{The variance.} If $V\le\Vo$, then $\min\{\sqrt V\abs\xi,\sqrt\theta\}\le\min\{\sqrt{\Vo}\abs\xi,\sqrt\theta\}$ and both numbers lie in $[0,\sqrt\theta]\subset[0,\pi/2]$, where $\cos^2$ decreases. So $\chi_V\ge\chi_{\Vo}$ and $\Kfl_V\ge\Kfl_{\Vo}$. As $a_1>0$, it suffices to take $V=\Vo$.

\emph{The interval.} Extend $F\in L^2(I')$ by $0$ to $\Is$. The largest eigenvalue of a self-adjoint operator does not increase under compression to a subspace, so $\rE\le r^+$. Hence $\ip F{\QC F}-\varrho_0\norm F^2-\sum_j\varrho_j\ip{\omega_j}F^2\ge\ip F{TF}$. The dependence on $\delta$ is contained in this step: $L^2(I_\delta)\subset L^2(I')$ for $\delta\le0.055$.

\emph{The parameters.} For fixed $F\in L^2(\Is)$, by \eqref{eq:coercivity-c} and \eqref{eq:coercivity-T},
\[
 \ip F{T_{a_1,\alpha'}F}=c_0+a_1\ip F{\Kfl_{\Vo}F}+\alpha'c_1-\frac1{2a_1}\ip F{(r^+-\Ep)F}
\]
with $c_0,c_1$ independent of $(a_1,\alpha')$; here it is used that $\omega_1,\omega_2$ do not depend on the parameters. Since $r^+-\Ep\ge0$ and $-1/a_1$ is concave for $a_1>0$, the right side is a concave function of $(a_1,\alpha')$. It attains its minimum over a rectangle at a vertex, and there it is at least $\eps\norm F^2$.
\end{proof}

It remains to prove $T\ge\eps$ at the four vertices.

\subsection{The derivative of the integral part}\label{app:coercivity-derivative}

Put $s=x-y$, $r=x+y$, and
\[
 \varphi(s):=\frac{1}{2\ell_0}\Bigl[\frac{v(s)}{\mref}+\alpha'\,Y(\abs s)\Bigr],\qquad
 c(x,y)=E(x)E(y)\,\varphi(s)+\cosh\bigl(\tfrac{\lambda s}2\bigr)\hap(r)+\frac{1}{4a_1}\ee^{-\lambda\abs s/2}\one_{\{\abs s\ge\bref\}} .
\]
The functions $h$, $p$, $W$ and $Y$ are Lipschitz on $[\bref,1]$. So $c$ is bounded, and it is Lipschitz except for jumps across the lines $s=\pm\bref$ and $r=1$. (On $\Is\times\Is$ we have $r>\bref$, so the jump of $\hap$ at $\bref$ is not met.)

\begin{lem}\label{lem:coercivity-derivative}
For $u\in L^2(\Is)$ the function $Cu$ belongs to $H^1(\Is)$ and $(Cu)'=C'u+\Jop u$. Here $C'$ is the integral operator with the kernel
\begin{equation}\label{eq:coercivity-cprime}
\begin{split}
 c'(x,y)={}&E(x)E(y)\bigl[\varphi'-\tfrac\lambda2\varphi\bigr](s)+\tfrac\lambda2\sinh\bigl(\tfrac{\lambda s}2\bigr)\hap(r)+\cosh\bigl(\tfrac{\lambda s}2\bigr)\hap'(r)\\
 &-\frac{\lambda\sgn(s)}{8a_1}\,\ee^{-\lambda\abs s/2}\one_{\{\abs s\ge\bref\}},
\end{split}
\end{equation}
in which the derivatives are taken piecewise, and, with terms omitted when the argument of $u$ is outside $\Is$,
\begin{equation}\label{eq:coercivity-J}
\begin{gathered}
 \Jop u(x)=c_-(x)\,u(x-\bref)-c_-(x+\bref)\,u(x+\bref)+c_r(x)\,u(1-x),\\
 c_-(x)=\frac{\alpha'Y(\bref)-W(\bref)}{2\ell_0}\,\ee^{-\lambda(x-3\bref/2)}+\frac{\ee^{-\lambda\bref/2}}{4a_1},\qquad
 c_r(x)=-\cosh\bigl(\tfrac\lambda2(2x-1)\bigr)\Bigl(\frac1{\aref}-\frac{\alpha'}{\aref^2}\Bigr).
\end{gathered}
\end{equation}
Moreover
\begin{equation}\label{eq:coercivity-Jschur}
 \norm{\Jop}\le\sup_{x\in\Is}\Bigl(\abs{c_-(x)}\one_{\{x-\bref\in\Is\}}+\abs{c_-(x+\bref)}\one_{\{x+\bref\in\Is\}}+\abs{c_r(x)}\one_{\{1-x\in\Is\}}\Bigr).
\end{equation}\status{paper}
\end{lem}

\begin{proof}
For continuous $u$ split the integral $\int c(x,y)u(y)\dd y$ at the points $y=x\mp\bref$ and $y=1-x$, and differentiate. The interior gives $C'u$. A line $y=\sigma(x)$ with $\abs{\sigma'}=1$ gives the jump of $c(\cdot,y)$ in the direction of increasing $x$, times $u(\sigma(x))$. At $s=\bref$ the term with $v=1-\mref W$ jumps by $-\mref W(\bref)$, $Y$ jumps by $Y(\bref)$ and the last term of $c$ by $\ee^{-\lambda\bref/2}/(4a_1)$; since $E(x)E(x-\bref)=\ee^{-\lambda(x-3\bref/2)}$ this is $c_-(x)$. At $s=-\bref$ the same quantities jump with the opposite sign and $E(x)E(x+\bref)=\ee^{-\lambda(x+\bref-3\bref/2)}$. At $r=1$ the function $\hap$ falls from $h(1)+\alpha'p(1)=1/\aref-\alpha'/\aref^2$ to $0$. For general $u\in L^2$ use density: both sides of $(Cu)'=C'u+\Jop u$ are continuous from $L^2$ to the distributions on $\Is$, and the right side is in $L^2$.

The operator $\Jop$ acts by weighted translations and a weighted reflection. For the row $x$ the sum of the absolute weights is the bracket in \eqref{eq:coercivity-Jschur}. The column $y$ receives $\abs{c_-(y+\bref)}$ from $x=y+\bref$, $\abs{c_-(y)}$ from $x=y-\bref$ and $\abs{c_r(1-y)}=\abs{c_r(y)}$ from $x=1-y$, which is the same bracket at $y$. Schur's test gives the bound.
\end{proof}

\begin{lem}[Projection constants]\label{lem:coercivity-projection}
Let $J$ be an interval of length $t$ and let $\Pi_0,\Pi_1$ be the orthogonal projections of $L^2(J)$ onto the polynomials of degree at most $0$ and at most $1$. For $g\in H^1(J)$
\[
 \norm{g-\Pi_0g}\le\frac t\pi\norm{g'},\qquad\norm{g-\Pi_1g}\le\frac t{2\pi}\norm{g'} .
\]\status{paper}
\end{lem}

\begin{proof}
Let $J=(0,t)$, $\rho:=g-\Pi_ig$ and $\psi(x):=\int_0^x\rho$. Since $\rho\perp1$, $\psi(0)=\psi(t)=0$. Since $\rho\perp\Pi_ig$,
\[
 \norm\rho^2=\ip g\rho=\ip g{\psi'}=-\ip{g'}\psi\le\norm{g'}\norm\psi .
\]
A function in $H^1_0(0,t)$ satisfies $\norm\psi\le\frac t\pi\norm{\psi'}$, which settles $i=0$ because $\psi'=\rho$. If $i=1$, then in addition $\int_0^t\psi=-\int_0^tx\rho(x)\dd x=0$. So $\psi$ extends to a $t$-periodic function in $H^1$ with mean $0$, for which $\norm\psi\le\frac t{2\pi}\norm{\psi'}$.
\end{proof}

If $P$ is the projection of $L^2(\Is)$ onto the functions that are polynomials of degree at most $i$ on each cell of a uniform mesh of width $t$, the lemma holds cell by cell. Hence, with $t_0:=t/\pi$ and $t_1:=t/(2\pi)$,
\begin{equation}\label{eq:coercivity-betaC}
 \norm{(1-P)C}\le t_i\bigl(\norm{C'}+\norm{\Jop}\bigr)=:\beta_C .
\end{equation}
The same argument for $\Ep$, whose derivative has the regular kernel $-\frac\lambda4\sgn(s)\ee^{-\lambda\abs s/2}\one_{\{\abs s\ge\bref\}}$ and the two jump coefficients $\pm\frac12\ee^{-\lambda\bref/2}$, gives a bound for $\norm{(1-P)\Ep}$.

\begin{lem}[The number $r^+$]\label{lem:coercivity-pair}
Let $\rho\ge\lambda_{\max}(P\Ep P)$ and $\beta\ge\norm{(1-P)\Ep}$. The largest eigenvalue of $\Ep$ on $L^2(\Is)$ is at most the largest eigenvalue of $\bigl(\begin{smallmatrix}\rho&\beta\\\beta&\beta\end{smallmatrix}\bigr)$; if $\rho>\beta$, this is at most $\rho+\beta^2/(\rho-\beta)$. \status{paper}
\end{lem}

\begin{proof}
For $F=u+w$ with $u=PF$ we have $\ip F{\Ep F}\le\rho\norm u^2+2\beta\norm u\norm w+\beta\norm w^2$, since $\ip w{\Ep w}=\ip w{(1-P)\Ep w}$. The larger root $x$ of $(x-\rho)(x-\beta)=\beta^2$ satisfies $x\ge\rho$, so $x-\rho=\beta^2/(x-\beta)\le\beta^2/(\rho-\beta)$.
\end{proof}

\subsection{First discretization: piecewise linear functions}\label{app:coercivity-first}

\paragraph{Mesh.} Let $N=600$, $t=(1-\bref)/N=0.0013996\ldots$, and let the nodes be $\bref+jt$ for $-40\le j\le640$. Then $\bref$ and $1$ are nodes, $40t=0.0559\ldots>0.055$, and
\[
 \Is=[\bref-40t,\,1+40t]=[0.104210\ldots,\,1.055986\ldots]\supset I',\qquad \abs{\Is}=0.951776\ldots<1 .
\]
Let $S$ be the space of functions that are affine on each of the $680$ cells, without continuity conditions; $\dim S=1360$. A basis $(e_i)$ of $S$ is formed by $t^{-1/2}$ and $\sqrt3\,t^{-1/2}\cdot2(x-x_c)/t$ on each cell with centre $x_c$; it is orthonormal. For $u\in S$ let $\mathbf u\in\R^{1360}$ be its coefficient vector.

\begin{lem}[Block lemma]\label{lem:coercivity-block}
Let $T$ be as in \eqref{eq:coercivity-T} and let $P$ be the orthogonal projection onto a finite-dimensional space $S\subset L^2(\Is)$ with orthonormal basis $(e_i)$. Let $\beta_C\ge\norm{(1-P)C}$, let $\Gamma\succeq0$ be a matrix with $\norm{(1-P)a_1\Kb u}^2\le\mathbf u^{\mathsf T}\Gamma\mathbf u$ for $u\in S$, let $q_j\ge\norm{(1-P)\omega_j}^2$, let $\mathbf a_j$ be the coefficient vector of $P\omega_j$, and $A:=(\ip{e_i}{Te_k})_{i,k}$. Let $z_1,z_2,z_{31},z_{32}>0$ and
\begin{equation}\label{eq:coercivity-m2}
 m_2:=d-\beta_C-z_1-z_2-\sum_{j=1}^2\bigl(\varrho_jq_j+z_{3j}\bigr).
\end{equation}
If $m_1$ is a number with
\begin{equation}\label{eq:coercivity-m1}
 A-\frac1{z_1}\Gamma-\frac{\beta_C^2}{z_2}-\sum_{j=1}^2\frac{\varrho_j^2q_j}{z_{3j}}\,\mathbf a_j\mathbf a_j^{\mathsf T}\ \succeq\ m_1 ,
\end{equation}
then $T\ge\min\{m_1,m_2\}$ on $L^2(\Is)$. \status{paper}
\end{lem}

\begin{proof}
Let $F=u+w$ with $u=PF$. Since $\Kb\ge0$, the term $\ip w{\Kb w}$ may be dropped, and
\begin{align*}
 a_1\ip F{\Kb F}&\ge a_1\ip u{\Kb u}+2\ip w{(1-P)a_1\Kb u}\ge a_1\ip u{\Kb u}-z_1\norm w^2-\tfrac1{z_1}\mathbf u^{\mathsf T}\Gamma\mathbf u,\\
 \ip F{CF}&=\ip u{Cu}+2\ip w{(1-P)Cu}+\ip w{(1-P)Cw}\\
 &\ge\ip u{Cu}-z_2\norm w^2-\tfrac{\beta_C^2}{z_2}\norm u^2-\beta_C\norm w^2 .
\end{align*}
Moreover $\ip{\omega_j}F=\mathbf a_j\cdot\mathbf u+\ip{(1-P)\omega_j}w$, so that
\[
 \varrho_j\ip{\omega_j}F^2\le\varrho_j(\mathbf a_j\cdot\mathbf u)^2+\tfrac{\varrho_j^2q_j}{z_{3j}}(\mathbf a_j\cdot\mathbf u)^2+z_{3j}\norm w^2+\varrho_jq_j\norm w^2 .
\]
Add $d\norm F^2=d\norm u^2+d\norm w^2$ and collect. The terms with $u$ alone are $\ip u{Tu}$ minus the three corrections in \eqref{eq:coercivity-m1}.
\end{proof}

\paragraph{The coupling with the floor operator.} The kernel of $\Kb$ is an entire function. With $S_0(z):=\sin(\Omega_0z)/z=\int_0^{\Omega_0}\cos(\xi z)\dd\xi$ and $c_\theta:=\frac12-k_\theta$,
\begin{equation}\label{eq:coercivity-ks}
 k^{\mathrm s}(z)=\frac1\pi\Bigl[c_\theta S_0(z)+\tfrac14S_0(z+2s_0)+\tfrac14S_0(z-2s_0)\Bigr],\qquad k^{\mathrm s}(0)=32.51\ldots,
\end{equation}
because $\cos^2(s_0\xi)-k_\theta=c_\theta+\frac12\cos(2s_0\xi)$. For $u\in S$ the function $\Kb u$ on $\Is$ is the restriction of $k^{\mathrm s}\conv u$, and Lemma~\ref{lem:coercivity-projection} gives
\[
 \norm{(1-P)a_1\Kb u}^2\le t_1^2a_1^2\,\norm{(k^{\mathrm s}\conv u)'}_{L^2(\R)}^2=t_1^2a_1^2\,\frac1{2\pi}\int\xi^2\,\widehat{k^{\mathrm s}}(\xi)^2\abs{\widehat u(\xi)}^2\dd\xi .
\]
So one may take $\Gamma:=t_1^2a_1^2\bigl(\ip{e_i}{k_3\conv e_k}\bigr)_{i,k}$, where $k_3$ has the Fourier transform $\xi^2(\widehat{k^{\mathrm s}})^2$. Squaring $c_\theta+\frac12\cos(2s_0\xi)$ gives
\[
 k_3=-k_2'',\quad k_2(z)=\frac1\pi\Bigl[\bigl(c_\theta^2+\tfrac18\bigr)S_0(z)+\tfrac{c_\theta}2\bigl(S_0(z+2s_0)+S_0(z-2s_0)\bigr)+\tfrac1{16}\bigl(S_0(z+4s_0)+S_0(z-4s_0)\bigr)\Bigr].
\]
The factor $\xi^2$ makes $\Gamma$ large only at high frequencies, and there the form of $A$ is far above its smallest eigenvalue. This is why the term $\Gamma/z_1$ costs little in \eqref{eq:coercivity-m1}.

\paragraph{The constant $\beta_C$.} The number $\norm\Jop$ is bounded by \eqref{eq:coercivity-Jschur}; the supremum is enclosed on $4000$ subintervals of $\Is$. For $\norm{C'}$ we use the matrix of $PC'P$ and one more derivative:
\begin{equation}\label{eq:coercivity-derivnorm}
 \norm{C'}\le\norm{PC'P}+\norm{(1-P)C'}+\norm{(1-P)(C')^*}\le\norm{PC'P}+t_1(D_x+D_y),
\end{equation}
where $D_x$ and $D_y$ bound the operators that map $u$ to $(C'u)'$ and to $((C')^*u)'$. We estimate them crudely. An integral operator on $\Is$ with a kernel bounded by $B$ has norm at most $\abs{\Is}B$, and a weighted translation or reflection has norm at most the supremum of its weight. On $\Is\times\Is$ we have $E(x)E(y)\le\ee^{\lambda(\bref-l)}$, and $E(x)E(y)\le\ee^{\lambda(\bref-l-\abs z/2)}$ on the line $x-y=z$. Let $[\cdot]_z$ denote the absolute value of a jump at $z$. The second derivatives of the three parts of $c$ are
\begin{gather*}
 E(x)E(y)\bigl[\varphi''-\lambda\varphi'+\tfrac{\lambda^2}4\varphi\bigr],\qquad
 \tfrac{\lambda^2}{16a_1}\ee^{-\lambda\abs s/2}\one_{\{\abs s\ge\bref\}},\\
 \tfrac{\lambda^2}4\cosh(\tfrac{\lambda s}2)\hap+\lambda\sinh(\tfrac{\lambda s}2)\hap'+\cosh(\tfrac{\lambda s}2)\hap'',
\end{gather*}
so that $D_x$ may be taken as the sum of
\begin{align*}
 &\ee^{\lambda(\bref-l)}\abs{\Is}\Bigl(\sup\abs{\varphi''}+\lambda\sup\abs{\varphi'}+\tfrac{\lambda^2}4\sup\abs\varphi\Bigr)
 +\sum_z\ee^{\lambda(\bref-l-\abs z/2)}\Bigl([\varphi']_z+\tfrac\lambda2[\varphi]_z\Bigr),\\
 &\abs{\Is}\Bigl(\tfrac{\lambda^2}4c_h\sup\abs{\hap}+\lambda s_h\sup\abs{\hap'}+c_h\sup\abs{\hap''}\Bigr)
 +\sum_z\Bigl(\tfrac\lambda2s_h[\hap]_z+c_h[\hap']_z\Bigr),\qquad \frac{\lambda\,\ee^{-\lambda\bref/2}}{2a_1},
\end{align*}
with $c_h=\cosh(\lambda\abs{\Is}/2)$, $s_h=\sinh(\lambda\abs{\Is}/2)$. The last term is the $L^1$ norm $\frac{\lambda}{4a_1}\ee^{-\lambda\bref/2}$ of the regular part of $(\frac1{4a_1}\ee^{-\lambda\abs s/2}\one_{\{\abs s\ge\bref\}})''$ plus its two jump weights $\frac{\lambda}{8a_1}\ee^{-\lambda\bref/2}$. The operator $((C')^*u)'$ has kernels in which some of these terms cancel and none is new, so $D_y:=D_x$ is allowed. In $\varphi$ the parts with $v$ and with $Y$ are bounded separately. We use the following upper bounds for the suprema. Each of them is the largest $\ell^1$ norm of the Chebyshev coefficients of a polynomial piece, rounded up, and is therefore slightly larger than the supremum itself (for example $\sup\abs{v'}\approx4.56$):
\begin{center}\small
\begin{tabular}{@{}lrrr@{\qquad}lrrr@{}}
\toprule
 & $\sup\abs\cdot$ & $\sup\abs{\cdot'}$ & $\sup\abs{\cdot''}$ & & $\sup\abs\cdot$ & $\sup\abs{\cdot'}$ & $\sup\abs{\cdot''}$\\
\midrule
$v$ & $1.0397$ & $4.712$ & $20.31$ & $h$ & $1.5975$ & $3.477$ & $8.864$\\
$Y$ & $5.9154$ & $30.671$ & $153.69$ & $p$ & $5.2953$ & $24.600$ & $96.165$\\
\bottomrule
\end{tabular}
\end{center}
The parts with $v$, with $Y$, with $\hap$ and the last term contribute at most $339.55$, $18.29$, $107.30$, $2.34$ for $\alpha'=-0.0048$ and $339.55$, $27.05$, $109.03$, $2.34$ for $\alpha'=0.0071$. So $D_x\le467.5$ and $D_x\le478.0$, and $t_1(D_x+D_y)\le0.2130$. The norm of the matrix $PC'P$ is bounded by a positivity test for $\sigma_C^2-(PC'P)^{\mathsf T}(PC'P)$ with a suitable number $\sigma_C$; the test and its error budget are described in Section~\ref{app:coercivity-floating}.

\paragraph{The number $r^+$.} The regular part of $(\Ep u)'$ is a convolution with a function of $L^1$ norm $\ee^{-\lambda\bref/2}$, and the two jumps have the sum of weights $\ee^{-\lambda\bref/2}$. So $\norm{(1-P)\Ep}\le t_1\cdot2\ee^{-\lambda\bref/2}\le3.2340\cdot10^{-4}$. The largest eigenvalue of $P\Ep P$ is at most $0.1511850004$, by a positivity test for $0.1511850004-P\Ep P$ (Section~\ref{app:coercivity-floating}). Lemma~\ref{lem:coercivity-pair} gives $r^+=0.151185694$.

\paragraph{The projections of $\omega_1,\omega_2$.} The coefficients of $P\omega_j$ and the numbers $\norm{(1-P)\omega_j}^2=1-\abs{\mathbf a_j}^2$ are integrals of polynomials times exponentials, enclosed in ball arithmetic:
\[
 q_1=5.5187\cdot10^{-7},\qquad q_2=3.1806\cdot10^{-6} .
\]

\paragraph{The entries.} Every kernel in $A$, $\Gamma$, $P\Ep P$ and $PC'P$ is a finite sum of kernels $\ee^{\nu_1x}G(x\mp y)\ee^{\nu_2y}$ with a function $G$ of one variable. For two cells with centres $x_c$, $y_c$ the substitution $x=x_c+\cdot$, $y=y_c+\cdot$ gives
\[
 \iint\ee^{\nu_1x}G(x\mp y)\ee^{\nu_2y}e_i(x)e_k(y)\dd x\dd y=\ee^{\nu_1x_c+\nu_2y_c}\;t\int_{-1}^1G\bigl(x_c\mp y_c+t\rho\bigr)\Psi_{ik}(\rho)\dd\rho ,
\]
where $\Psi_{ik}$ is an explicit function, the correlation of two affine functions with exponential weights. So the matrices are determined by about $680$ or $1359$ values of $x_c\mp y_c$ for each kernel. The functions $v,Y,h,p$ and their derivatives are represented by piecewise polynomials with rational break points (Section~\ref{app:coercivity-model}), and the integrals are split at the break points and evaluated exactly up to ball rounding. Exponentials are replaced by Taylor polynomials with the Lagrange remainder. For $S_0$ the bound $\abs{S_0^{(n)}}\le\Omega_0^{n+1}/(n+1)$ gives explicit remainders of Taylor polynomials. All radii of these integrals are at most $4.8\cdot10^{-33}$.

\paragraph{Result.} Table~\ref{tab:coercivity-first} lists the data of the block lemma at the four vertices, with $z_{31}=z_{32}=0.001$ and $z_2=0.014$. The parameters $z_1$ were found by a numerical search; no property of the search is used. The numbers $m_1$ and $m_2$ are certified.

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$(a_1,\alpha')$ & $d\ge$ & $\norm{PC'P}\le$ & $\norm{C'}\le$ & $\norm{\Jop}\le$ & $\beta_C\le$ & $z_1$ & $m_1\ge$ & $m_2\ge$\\
\midrule
$(0.6219,-0.0048)$ & $0.0334760$ & $3.6548$ & $3.8631$ & $4.8925$ & $0.00195042$ & $0.009586$ & $0.0059311$ & $0.0059382$\\
$(0.6219,\phantom{-}0.0071)$ & $0.0334760$ & $3.3317$ & $3.5446$ & $5.3948$ & $0.00199137$ & $0.008617$ & $0.0068468$ & $0.0068663$\\
$(0.6303,-0.0048)$ & $0.0377436$ & $3.6529$ & $3.8611$ & $4.8964$ & $0.00195086$ & $0.009023$ & $0.0107620$ & $0.0107684$\\
$(0.6303,\phantom{-}0.0071)$ & $0.0377436$ & $3.3298$ & $3.5428$ & $5.3987$ & $0.00199182$ & $0.008148$ & $0.0115840$ & $0.0116025$\\
\bottomrule
\end{tabular}
\caption{First discretization, $N=600$. Upper bounds are rounded up, lower bounds down.}
\label{tab:coercivity-first}
\end{table}

The same programs certify $T\ge0.00567,\,0.00655,\,0.01047,\,0.01132$ with $N=480$ and $T\ge0.00509,\,0.00595,\,0.00988,\,0.01072$ with $N=360$, in the order of the table.

\subsection{Second discretization: piecewise constant functions}\label{app:coercivity-second}

\paragraph{Mesh.} Let $N=1252$, $t=(1-\bref)/N=6.70769\ldots\cdot10^{-4}$, with $82$ cells added on each side. Then $82t=0.0550030\ldots>0.055$,
\[
 \Is=[0.105194\ldots,\,1.055003\ldots]\supset I',\qquad\abs{\Is}=0.949808\ldots,
\]
there are $n=1416$ cells $J_i=(x_i,x_{i+1})$, and $\bref$, $1$ are nodes. This is important, since $\omega_1$ and $\omega_2$ jump at $\bref$ and $1$. Let $S$ be spanned by the orthonormal functions $e_i=t^{-1/2}\one_{J_i}$, let $P$ be the projection onto $S$, and denote matrices with respect to this basis by $[\cdot]$.

\begin{prop}\label{prop:coercivity-schur}
Let $T$ be as in \eqref{eq:coercivity-T}, $\beta_C\ge\norm{(1-P)C}$, $\mathbf a_j$ the coefficient vector of $P\omega_j$, and
\begin{gather*}
 A:=[PTP],\qquad \Gamma:=\bigl(\ip{\Kb e_i}{\Kb e_k}_{L^2(\Is)}\bigr)_{i,k},\qquad X:=a_1^2\bigl(\Gamma-[P\Kb P]^2\bigr),\\
 M_R:=\sum_{j,l=1}^2\varrho_j\varrho_l\,\ip{(1-P)\omega_j}{(1-P)\omega_l}\,\mathbf a_j\mathbf a_l^{\mathsf T},\qquad
 d_\perp:=d-\beta_C-\sum_{j=1}^2\varrho_j\norm{(1-P)\omega_j}^2 .
\end{gather*}
Let $p_1,p_2,p_3>0$ with $p_1+p_2+p_3\le1$ and $0\le\eps<d_\perp$. If
\begin{equation}\label{eq:coercivity-schur}
 A-\eps-\frac1{d_\perp-\eps}\Bigl(\frac1{p_1}X+\frac{\beta_C^2}{p_2}+\frac1{p_3}M_R\Bigr)\succeq0 ,
\end{equation}
then $T\ge\eps$ on $L^2(\Is)$. \status{paper}
\end{prop}

\begin{proof}
Let $F=u+w$, $u=PF$. Then $\ip F{TF}=\ip u{Tu}+2\ip{(1-P)Tu}w+\ip w{Tw}$. By $\Kb\ge0$ and $\ip w{Cw}=\ip w{(1-P)Cw}$ we have $\ip w{Tw}\ge d_\perp\norm w^2$; here the rank-two part is bounded by $\sum_j\varrho_j\ip{(1-P)\omega_j}w^2$. The mixed term is governed by
\[
 (1-P)Tu=a_1(1-P)\Kb u+(1-P)Cu-\sum_j\varrho_j(\mathbf a_j\cdot\mathbf u)(1-P)\omega_j .
\]
The squared norms of the three parts are $a_1^2(\norm{\Kb u}^2-\norm{P\Kb u}^2)=\mathbf u^{\mathsf T}X\mathbf u$, at most $\beta_C^2\norm u^2$, and $\mathbf u^{\mathsf T}M_R\mathbf u$. By the Cauchy--Schwarz inequality $(a+b+c)^2\le a^2/p_1+b^2/p_2+c^2/p_3$ if $p_1+p_2+p_3\le1$. Minimizing over $\norm w$,
\[
 \ip F{(T-\eps)F}\ge\ip u{(T-\eps)u}-\frac{\norm{(1-P)Tu}^2}{d_\perp-\eps},
\]
and the right side is nonnegative by \eqref{eq:coercivity-schur}.
\end{proof}

Since $\omega_1,\omega_2$ are orthonormal, $\ip{(1-P)\omega_j}{(1-P)\omega_l}=\delta_{jl}-\mathbf a_j\cdot\mathbf a_l$. The certified values are $\norm{(1-P)\omega_1}^2\le9.5702\cdot10^{-7}$, $\norm{(1-P)\omega_2}^2\le7.5150\cdot10^{-6}$ and $\mathbf a_1\cdot\mathbf a_2=1.19605\ldots\cdot10^{-6}$. We use $(p_1,p_2,p_3)=(0.30,0.67,0.03)$ if $\alpha'<0$ and $(0.25,0.72,0.03)$ if $\alpha'>0$.

\paragraph{The entries of $A$.} For a kernel $\tau(x-y)$ and cells with centres $x_c,y_c$, substitute $\sigma=(x-x_c)-(y-y_c)$ and the sum of the two local variables. The square becomes $\{\abs\sigma+\abs{\sigma'}\le t\}$. With the weight $\varpi(\sigma):=\frac2\lambda\sinh\bigl(\frac\lambda2(t-\abs\sigma)\bigr)$ the entries for the kernels $E(x)\tau(x-y)E(y)$ and $\cosh(\frac\lambda2(x-y))\hap(x+y)$ are
\[
 \frac{E(x_c)E(y_c)}t\int_{-t}^t\tau(x_c-y_c+\sigma)\,\varpi(\sigma)\dd\sigma
 \quad\text{and}\quad
 \frac{\cosh\bigl(\frac\lambda2(x_c-y_c)\bigr)}t\int_{-t}^t\hap(x_c+y_c+\sigma)\,\varpi(\sigma)\dd\sigma .
\]
In the second formula the part with $\sinh(\frac\lambda2(x_c-y_c))$ is odd in the integration variable and vanishes. For a kernel $\tau(x-y)$ without the factors $E$ the weight is $t-\abs\sigma$. The entries of $[P\Kb P]$ are second differences:
\begin{gather*}
 t^{-1}\bigl[H\bigl((m+1)t\bigr)-2H(mt)+H\bigl((m-1)t\bigr)\bigr],\qquad m=\abs{i-k},\\
 H(z)=\frac1\pi\Bigl[c_\theta H_0(z)+\tfrac14H_0(z+2s_0)+\tfrac14H_0(z-2s_0)\Bigr],
\end{gather*}
with $H_0(z)=z\operatorname{Si}(\Omega_0z)+\cos(\Omega_0z)/\Omega_0$, because $H_0''=S_0$. All these numbers are computed in ball arithmetic with radii at most $2.9\cdot10^{-44}$.

\paragraph{The constant $\beta_C$.} In \eqref{eq:coercivity-betaC} the operator $C'$ is bounded by its Hilbert--Schmidt norm. The square $\Is\times\Is$ is divided into $1000\times1000$ equal squares; on each of them $\abs{c'}$ is bounded with one-dimensional interval enclosures of the functions of $s$ and $r$ in \eqref{eq:coercivity-cprime}, where a square that meets a jump line receives both one-sided values. For $\Jop$ we add the suprema of its three weights. In the first two weights $\ee^{-\lambda(x-3\bref/2)}$ enters linearly, so the supremum is attained at an end point; in the third it is attained at $x=l$ or $x=1-l$.

\paragraph{The number $r^+$.} Here $\norm{(1-P)\Ep}\le\frac t\pi(0.38073+2\cdot0.36294)\le2.37\cdot10^{-4}$, where the first number bounds the Hilbert--Schmidt norm of the regular part of the derivative and $0.36294\ge\frac12\ee^{-\lambda\bref/2}$. With $\lambda_{\max}(P\Ep P)\le0.1508908$ Lemma~\ref{lem:coercivity-pair} gives, for the unrounded numbers, $r^+=0.150891161$.

\paragraph{The matrix $\Gamma$.} Let $H_1(z)=\frac1\pi[c_\theta\operatorname{Si}(\Omega_0z)+\frac14\operatorname{Si}(\Omega_0(z+2s_0))+\frac14\operatorname{Si}(\Omega_0(z-2s_0))]$, a primitive of $k^{\mathrm s}$. Then
\[
 \Kb e_i(x)=t^{-1/2}\bigl[H_1(x-x_i)-H_1(x-x_{i+1})\bigr],
\]
and $\Gamma_{ik}$ is the sum over the $1416$ cells of the integrals of $\Kb e_i\cdot\Kb e_k$. On each cell the $10$-point Gauss formula is applied. Its error is bounded by the next lemma.

\begin{lem}\label{lem:coercivity-gauss}
Let $g$ be holomorphic in a neighbourhood of the closed region bounded by the ellipse with foci $\pm1$ and semiaxis sum $R>1$, and $\abs g\le M$ there. The $q$-point Gauss formula on $[-1,1]$, $q\ge2$, has an error of at most $\frac{64}{15}\,M\,R^{2-2q}/(R^2-1)$. \status{paper}
\end{lem}

\begin{proof}
The Chebyshev coefficients of $g$ satisfy $\abs{a_k}\le2MR^{-k}$ for $k\ge1$. The formula is exact up to degree $2q-1$. For odd $k$ the integral of $T_k$ and its Gauss sum vanish. For even $k\ge2q$ the integral is at most $2/(k^2-1)\le2/15$ in absolute value and the Gauss sum at most $2$. So the error is at most $\sum_{j\ge q}2MR^{-2j}\cdot\frac{32}{15}=\frac{64}{15}M\,R^{-2q}/(1-R^{-2})$.
\end{proof}

We take $R=4$. Since $\widehat{k^{\mathrm s}}\ge0$ is supported in $[-\Omega_0,\Omega_0]$, we have $\abs{k^{\mathrm s}(z)}\le k^{\mathrm s}(0)\cosh(\Omega_0\operatorname{Im}z)$ for complex $z$, hence $\abs{\Kb e_i(z)}\le\sqrt t\,k^{\mathrm s}(0)\cosh(\Omega_0\operatorname{Im}z)$. After scaling a cell to $[-1,1]$ the ellipse reaches $\abs{\operatorname{Im}z}\le\frac t2\cdot\frac{4-1/4}2$, and $M=t\,k^{\mathrm s}(0)^2\cosh^2(\frac{15}{16}\Omega_0t)\le0.726$. The quadrature error of an entry of $\Gamma$ is at most $1416\cdot\frac t2\cdot\frac{64}{15}\cdot0.726\cdot4^{-18}/15\le1.43\cdot10^{-12}$, so the quadrature error of $\Gamma$ has a norm of at most $1416\cdot1.43\cdot10^{-12}\le2.025\cdot10^{-9}$. The rounding errors of the values $\Kb e_i$ and of the matrix products add less than $5\cdot10^{-12}$. So $\Gamma-[P\Kb P]^2$ is known up to an error of norm at most $2.03\cdot10^{-9}$. Its norm times $a_1^2$ is about $4.7\cdot10^{-5}$.

\paragraph{Result.} Table~\ref{tab:coercivity-second} contains the constants and the certified $\eps$ in Proposition~\ref{prop:coercivity-schur}. The mesh with $N=1023$ gives $\eps=0.00602,\,0.00683,\,0.01082,\,0.01155$ in the same order.

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}ccccccc@{}}
\toprule
$(a_1,\alpha')$ & $d\ge$ & $\norm{C'}_{\mathrm{HS}}\le$ & $\norm\Jop\le$ & $\beta_C\le$ & $d_\perp\ge$ & $\eps$\\
\midrule
$(0.6219,-0.0048)$ & $0.0337128$ & $5.1289$ & $5.6805$ & $0.0023080$ & $0.0314021$ & $0.0062606$\\
$(0.6219,\phantom{-}0.0071)$ & $0.0337128$ & $4.6500$ & $6.7576$ & $0.0024357$ & $0.0312743$ & $0.0070961$\\
$(0.6303,-0.0048)$ & $0.0379773$ & $5.1260$ & $5.6882$ & $0.0023090$ & $0.0356655$ & $0.0110657$\\
$(0.6303,\phantom{-}0.0071)$ & $0.0379773$ & $4.6472$ & $6.7654$ & $0.0024368$ & $0.0355377$ & $0.0118130$\\
\bottomrule
\end{tabular}
\caption{Second discretization, $N=1252$. Upper bounds are rounded up, lower bounds and $\eps$ down; $d_\perp$ is computed from the unrounded $d$ and $\beta_C$.}
\label{tab:coercivity-second}
\end{table}

\begin{rem}[What is lost]
The operator $T$ in \eqref{eq:coercivity-T} depends on $\Is$ and $r^+$. The two discretizations therefore bound the spectra of two different operators, and a bound for one says nothing about the other. By the variational principle the smallest eigenvalue of the matrix $[PTP]$ is an upper bound for the bottom of the spectrum of the same $T$. With these eigenvalues (Table~\ref{tab:coercivity-corners}; they are computed without error control) the bottom at the first vertex lies in $[0.00593,\,0.00638]$ for the first operator and in $[0.00626,\,0.00686]$ for the second. The first interval $\Is$ exceeds $I'$ by almost $10^{-3}$ at each end, which explains its smaller values; the second exceeds $I'$ only by $3.1\cdot10^{-6}$. So the largest surplus that one can expect in Theorem~\ref{thm:coercivity} for the chosen $\varrho_0,\varrho_1,\varrho_2$ is a little below $0.0069$, compared with the proved $0.00593$ and $0.00626$. Nothing in the proof depends on this remark.
\end{rem}

\subsection{Positive definiteness in floating-point arithmetic}\label{app:coercivity-floating}

\paragraph{Assumptions.} Scalars and one-dimensional integrals are computed in ball arithmetic~\cite{flint}. The matrices are rounded to IEEE~754 binary64 numbers and the rest is done in this format, with the unit roundoff $\uu=2^{-53}$. We assume:
\begin{enumerate}[label=(\alph*)]
\item the operations $+,-,\times,\div,\sqrt{\ }$ are rounded to nearest: $\fl(a\circ b)=(a\circ b)(1+\zeta)$ with $\abs\zeta\le\uu$, and also $a\circ b=\fl(a\circ b)(1+\zeta')$ with $\abs{\zeta'}\le\uu$;
\item no overflow or invalid operation occurs in a successful run (an infinity or a NaN makes the final comparison false), and an underflow adds an absolute error of at most $2^{-1074}$ per operation, which is negligible against all reserves below;
\item the programs are compiled without the option that lets a compiler use algebraic identities that fail in rounded arithmetic (``fast math'').
\end{enumerate}
Let $\eps_n:=n\uu/(1-n\uu)$. The error of an inner product of length $n$ satisfies
\begin{equation}\label{eq:coercivity-inner}
 \Bigl\lvert\fl\Bigl(\sum_{i\le n}a_ib_i\Bigr)-\sum_{i\le n}a_ib_i\Bigr\rvert\le\eps_n\sum_{i\le n}\abs{a_i}\abs{b_i}
\end{equation}
\emph{for every order of summation}. In any order the sum is evaluated along a binary tree with $n$ leaves. Each product $a_ib_i$ passes one rounding of the multiplication and at most $n-1$ roundings of additions, so it is multiplied by at most $n$ factors $1+\zeta$, and $\abs{\prod(1+\zeta)-1}\le\eps_n$. This is why blocking, vectorization and threads in a matrix library do not affect the bound. A fused multiply--add only removes a rounding. What \eqref{eq:coercivity-inner} does not cover is a matrix product of Strassen type, in which the entries are not computed as inner products. See \cite[Sections~3.1, 3.5]{higham}.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\begin{lem}[Cholesky factorization as a test]\label{lem:coercivity-demmel}
Let $H$ be a symmetric $n\times n$ matrix of binary64 numbers, $\eps_{n+1}<1$. Suppose that the usual Cholesky algorithm, which computes
\[
 l_{jj}=\Bigl(h_{jj}-\sum_{k<j}l_{jk}^2\Bigr)^{1/2},\qquad l_{ij}=\Bigl(h_{ij}-\sum_{k<j}l_{ik}l_{jk}\Bigr)\Big/l_{jj}\quad(i>j),
\]
runs to completion in binary64 with all pivots positive. Then $\lambda_{\min}(H)\ge-\dfrac{\eps_{n+1}}{1-\eps_{n+1}}\operatorname{tr}H$. \status{paper}
\end{lem}

\begin{proof}
This is Demmel's argument~\cite{demmel}; see \cite[Theorems~10.3, 10.5]{higham}. By the argument for \eqref{eq:coercivity-inner} the computed numbers satisfy $\sum_{k\le\min(i,j)}l_{ik}l_{jk}=h_{ij}+\Delta_{ij}$ with $\abs{\Delta_{ij}}\le\eps_{n+1}\sum_k\abs{l_{ik}}\abs{l_{jk}}$. Let $r_i^2:=\sum_kl_{ik}^2$. Then $\abs{\Delta_{ij}}\le\eps_{n+1}r_ir_j$, and for $i=j$ we get $r_j^2\le h_{jj}+\eps_{n+1}r_j^2$, that is $r_j^2\le h_{jj}/(1-\eps_{n+1})$. For a unit vector $x$,
\[
 x^{\mathsf T}Hx=\abs{L^{\mathsf T}x}^2-x^{\mathsf T}\Delta x\ge-\eps_{n+1}\Bigl(\sum_ir_i\abs{x_i}\Bigr)^2\ge-\eps_{n+1}\sum_ir_i^2 .\qedhere
\]
\end{proof}

\begin{lem}[A posteriori test]\label{lem:coercivity-posteriori}
Let $\widetilde M$ be an $n\times n$ matrix of binary64 numbers, $s>0$ a binary64 number, $H:=\fl(\widetilde M-s)$, and let $L$ be any lower triangular matrix of binary64 numbers. Compute $G:=\fl(LL^{\mathsf T})$, $G_1:=\fl(\abs L\abs L^{\mathsf T})$, $R:=\fl(G-H)$, where $\abs{\,\cdot\,}$ is taken entrywise and products are formed by inner products. Then, entrywise,
\[
 \bigl\lvert LL^{\mathsf T}-(\widetilde M-s)\bigr\rvert\le B:=(1+\uu)\abs R+\eps_{n+2}(1+2\eps_{n+2})G_1+\uu\,\abs{\operatorname{diag}H} .
\]
If $M$ is a symmetric matrix with $\norm{M-\widetilde M}\le\beta_M$, then $\lambda_{\min}(M)\ge s-\beta_B-\beta_M$, where $\beta_B$ is the larger one of the maximal row sum and the maximal column sum of $B$. \status{paper}
\end{lem}

\begin{proof}
By \eqref{eq:coercivity-inner}, $\abs{LL^{\mathsf T}-G}\le\eps_n\abs L\abs L^{\mathsf T}\le\frac{\eps_n}{1-\eps_n}G_1$. By (a), $\abs{G-H-R}\le\uu\abs R$, and $\widetilde M-s-H$ is diagonal with entries at most $\uu\abs{h_{jj}}$. This gives the first claim. For a unit vector $x$, $x^{\mathsf T}Mx\ge x^{\mathsf T}\widetilde Mx-\beta_M$ and $x^{\mathsf T}\widetilde Mx\ge s+\abs{L^{\mathsf T}x}^2-\norm B$, and $\norm B\le\beta_B$. (The sums that form $\beta_B$ are rounded up.)
\end{proof}

In the second test the way in which $L$ was obtained is irrelevant, so a library routine may be used for the factorization.

\paragraph{Application to the first discretization.} Lemma~\ref{lem:coercivity-demmel} is used for three kinds of matrices of size $n=1360$:
\begin{itemize}
\item $H_1$, the left side of \eqref{eq:coercivity-m1} minus $m_1$, at each vertex;
\item $H_2:=\sigma_C^2-\widetilde K^{\mathsf T}\widetilde K$, at each vertex, where $\widetilde K$ is the stored matrix of $PC'P$;
\item $H_3:=0.1511850004-P\Ep P$, once.
\end{itemize}
The test is always the same. Let $H$ be one of these symmetric matrices, let $\widetilde H$ be the stored symmetric matrix of binary64 numbers, and let $\beta_H\ge\norm{H-\widetilde H}$. The factorization is applied to $\fl(\widetilde H-\sigma)$ with a shift $\sigma>0$. If it runs to completion, the diagonal entries of this matrix are positive; as $\sigma$ exceeds $\uu\,\tilde h_{jj}$ in all cases, they are at most $\tilde h_{jj}$, and the rounding error of the shift is at most $\uu\max_j\tilde h_{jj}$. Since $\eps_{n+1}/(1-\eps_{n+1})\le1.512\cdot10^{-13}$, Lemma~\ref{lem:coercivity-demmel} gives
\begin{equation}\label{eq:coercivity-shift}
 \lambda_{\min}(H)\ \ge\ \sigma-\sigma_*,\qquad \sigma_*:=\beta_H+1.512\cdot10^{-13}\operatorname{tr}\widetilde H+\uu\max_j\tilde h_{jj} .
\end{equation}
So $H\succeq0$ is proved if $\sigma\ge\sigma_*$. The numbers $\sigma_*$ of the three tests are very different, because the traces are:
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
matrix & $\beta_H\le$ & $\operatorname{tr}\widetilde H\le$ & $\sigma_*\le$ & shift $\sigma\ge$\\
\midrule
$H_1$, all vertices & $3.9\cdot10^{-14}$ & $57.2$ & $8.7\cdot10^{-12}$ & $2.14\cdot10^{-10}$\\
$H_2$, $\alpha'=-0.0048$ & $1.1\cdot10^{-11}$ & $18140$ & $2.76\cdot10^{-9}$ & $2.95\cdot10^{-9}$\\
$H_2$, $\alpha'=0.0071$ & $1.1\cdot10^{-11}$ & $15075$ & $2.30\cdot10^{-9}$ & $2.49\cdot10^{-9}$\\
$H_3$ & $1.2\cdot10^{-15}$ & $205.7$ & $3.2\cdot10^{-11}$ & $2.36\cdot10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}
The bounds $\beta_H$ are obtained as follows. Every entry of the matrix in \eqref{eq:coercivity-m1} and of the matrices of $PC'P$ and $P\Ep P$ is a sum of products formed with fewer than $60$ operations. If $\abs M_{\mathrm{abs}}$ denotes the matrix $M$ with every term replaced by its absolute value, the stored matrix $\widetilde M$ satisfies $\abs{M-\widetilde M}\le\eps_{60}\abs M_{\mathrm{abs}}$ entrywise, up to the ball radii. For $H_1$ and $H_3$ the row sums give $\beta_H$. The matrix of $PC'P$ is not symmetric; for it the row sums and the column sums together give $\norm{PC'P-\widetilde K}\le1.0\cdot10^{-13}$. In $H_2$ there is also the rounding error of the product $\widetilde K^{\mathsf T}\widetilde K$; by \eqref{eq:coercivity-inner} its norm is at most $\eps_n\bigl\lVert\abs{\widetilde K}^{\mathsf T}\abs{\widetilde K}\bigr\rVert\le\eps_n\norm{\widetilde K}_{\mathrm{HS}}^2\le1.1\cdot10^{-11}$. From $H_2\succeq0$ we get $\norm{PC'P}\le\sigma_C+1.0\cdot10^{-13}$, where
\[
 \sigma_C=3.654761,\quad3.331653,\quad3.652832,\quad3.329796
\]
(rounded up) in the order of Table~\ref{tab:coercivity-first}, below the numbers used there. There is room for the shifts because $m_1$, $\sigma_C^2$ and $0.1511850004$ were chosen at distances of $2.0\cdot10^{-7}$, at least $1.1\cdot10^{-8}$ and $1.0\cdot10^{-9}$ from the extreme eigenvalues computed by a library, respectively; this choice needs no justification. The factorizations and the product $\widetilde K^{\mathsf T}\widetilde K$ are computed by plain loops, not by a library.

\paragraph{Application to the second discretization.} Lemma~\ref{lem:coercivity-posteriori} is applied to the matrix in \eqref{eq:coercivity-schur} with $n=1416$. The bound $\beta_M$ is between $1.03\cdot10^{-7}$ and $1.36\cdot10^{-7}$; it comes almost entirely from the error $2.03\cdot10^{-9}$ of $\Gamma-[P\Kb P]^2$, multiplied by $a_1^2/(p_1(d_\perp-\eps))$. The number $s$ is about $2\beta_M$, and $s-\beta_B-\beta_M>1.0\cdot10^{-7}$ in all four cases. The same lemma, applied to $0.1508908-[P\Ep P]$, proves the bound for $\lambda_{\max}(P\Ep P)$ that is used for $r^+$. The stored matrices are symmetric up to $3\cdot10^{-18}$ in the norm of row sums. The matrix products are done by a numerical library. To make the certificate independent of the algorithm of the library, all products were also evaluated by plain loops; the certified values are the same.

\subsection{Exact and approximate reference functions}\label{app:coercivity-model}

The computations use explicit approximations: rational numbers $\tilde a,\tilde b$ and functions $\tilde h,\tilde w,\tilde p,\widetilde Y$ on $[\tilde b,1]$ that are polynomials with rational coefficients on each of $13$ intervals with rational end points. The number $\mref$ is represented by a ball of radius $10^{-40}$. The mesh and the interval $\Is$ are formed with $\tilde b$; the inclusion $I'\subset\Is$ holds with a reserve of at least $3\cdot10^{-6}$. We use the following bounds of Appendices~\ref{app:reference} and~\ref{app:auxiliary}, in which $w=W|_{[\bref,1]}$ and the suprema are over the common domain:
\begin{equation}\label{eq:coercivity-distances}
\begin{gathered}
 \abs{\aref-\tilde a}\le8.5\cdot10^{-34},\qquad\abs{\bref-\tilde b}\le1.5\cdot10^{-33},\qquad\sup\abs{h-\tilde h}\le4.5\cdot10^{-33},\\
 \sup\abs{h'-\tilde h'}\le6\cdot10^{-32},\qquad\sup\abs{w-\tilde w}\le9.5\cdot10^{-32},\\
 \sup\abs{w'-\tilde w'}\le2\cdot10^{-29},\qquad\sup\abs{p-\tilde p}\le10^{-29} .
\end{gathered}
\end{equation}

\paragraph{The function $Y$.} On $[\bref,1]$ the equation \eqref{eq:identity-Y} involves only the values of $Y$ on $[\bref,1]$, and
\begin{equation}\label{eq:coercivity-Yinverse}
 \bigl\lVert(\aref+S_h^T)^{-1}\bigr\rVert_{L^\infty(\bref,1)}\le4.4493
\end{equation}
by Appendix~\ref{app:reference}. The residual $\tilde a\widetilde Y+S^T_{\tilde h}\widetilde Y-\widetilde W-\widetilde W\conv\tilde p$ is a piecewise polynomial, computed exactly. Its supremum is at most the largest $\ell^1$ norm of the Chebyshev coefficients of its pieces. Two approximations were computed by collocation, one for each discretization: with $21$ Chebyshev points per interval, residual at most $1.4725\cdot10^{-14}$, and with $16$ points, residual at most $1.330\cdot10^{-14}$. The passage from $\tilde a,\tilde h,\tilde w,\tilde p$ to $\aref,h,w,p$ changes the residual by less than $10^{-28}$. With \eqref{eq:coercivity-Yinverse},
\[
 \sup_{[\bref,1]}\abs{Y-\widetilde Y}\le6.56\cdot10^{-14}\quad\text{and}\quad\le5.92\cdot10^{-14},\text{ respectively.}
\]

\paragraph{The effect on $T$.} Let $\widetilde T$ be formed with the approximations. The difference of the kernels of $T$ and $\widetilde T$ is estimated in the Hilbert--Schmidt norm on $\Is\times\Is$.
\begin{itemize}
\item \emph{The term with $Y$} contributes at most $\frac{\abs{\alpha'}}{2\ell_0}\sup\abs{Y-\widetilde Y}\int_{\Is}E^2$, and $\int_{\Is}E^2\dd x\le\frac1\lambda\ee^{\lambda(\bref-l)}\le0.313$. This is at most $1.4\cdot10^{-15}$.
\item \emph{The strips.} The two jump lines $x-y=\pm\bref$ are displaced by at most $1.5\cdot10^{-33}$. The two strips between the exact and the displaced lines have a total area below $3\cdot10^{-33}$ in $\Is\times\Is$, and the kernels are bounded by $20$ there; this contributes less than $1.2\cdot10^{-15}$. The change of $r^+$ is below $10^{-16}$. The support of $\hap$ ends at $1$ for the exact and for the approximate functions, and its left end is not met.
\item \emph{All other differences of kernels} are smaller than $10^{-26}$ pointwise.
\item \emph{The functions $\omega_j$.} By \eqref{eq:coercivity-f1Lb}, $\abs{f_1}\le20$ and $\abs{L_{\bref}}\le20$. The approximations $\tilde f_1$, $\widetilde L_{\bref}$ differ from $f_1$, $L_{\bref}$ by at most $10^{-27}$ on the common domain and by at most $20$ on an interval of length $1.5\cdot10^{-33}$ at $\bref$. The function $L_{\bref}$ has no jump at the break points $2\bref$ and $1-\bref$, because $w_c(\bref)=0$ and $h(1)=1/\aref$. So both differences are at most $8\cdot10^{-16}$ in $L^2$. With \eqref{eq:coercivity-omegaconst} this gives $\norm{\omega_1-\tilde\omega_1}\le3\cdot10^{-16}$ and $\norm{\omega_2-\tilde\omega_2}\le1.5\cdot10^{-14}$. The change of $\varrho_j\,\omega_j\otimes\omega_j$ is at most $2\varrho_j\norm{\omega_j-\tilde\omega_j}$, together at most $1\cdot10^{-14}$.
\end{itemize}
The certificates subtract $\norm{T-\widetilde T}\le8.4\cdot10^{-14}$ in the first and $\le1.02\cdot10^{-13}$ in the second discretization, more than the sum of these contributions. Both are irrelevant for the digits that are printed. The approximation errors also cause small artificial jumps of $\widetilde Y$ (at most $2\cdot10^{-14}$) and of the other functions at the interior break points. They are included in the bounds of $\norm{\Jop}$.

\subsection{A proof with integer matrix products}\label{app:coercivity-integer}

Here is a separate route to the required bound $0.00593$.
Use the mesh of Section~\ref{app:coercivity-second}, with $\tilde b$
in the nodes, $n=1416$, and let $\Is=[l,l']$ be its closed span.
The calculation starts from the coefficients of the approximation in
Appendix~\ref{app:reference} and the degree-$27$ approximation to $Y$ in
Appendix~\ref{app:auxiliary}. No matrix or enclosure from either of
the preceding discretizations is an input. Appendix~\ref{app:spectrum} gives the formal implications of the
entry tests and projection estimates. There are two changes in
the proof. A Fourier upper bound replaces the quadrature for the
coupling to the complement. We verify the five matrix inequalities by
integer multiplication and diagonal dominance.

\paragraph{The operator tested.}
In $C,\Ep,\omega_j$ use the indicated approximations, their own support
endpoints, and $\tilde m=\tilde a+\int\tilde h$. In the two functions
to be orthonormalized in \eqref{eq:coercivity-f1Lb} replace the
exponentials by their Taylor polynomials through degree $48$. The
orthonormalization is that of these functions in the full function
space, before projection. Write a tilde for the resulting quantities.
We use the same $r^+=0.150900$ for both $T$ and $\widetilde T$.

The perturbation in operator norm is less than $10^{-10}$. To see this,
$|\tilde m-\mref|<10^{-28}$ by \eqref{eq:coercivity-distances} and the
length of the strip. Use the same strip and direction estimates as in
Section~\ref{app:coercivity-model}. The error in $Y$ on the common
interval is now below $2\cdot10^{-27}$. All exponential arguments to
which we apply Taylor's formula have absolute value at most $4$, so
the additional errors in the exponential factors are bounded by
$55\cdot4^{49}/49!<10^{-30}$. For a direct check, the input polynomials
and their first derivatives have absolute values below $100$ on each
piece by the coefficient sums after rescaling to $[-1,1]$. Thus the
exponential errors in the two functions are below $10^{-26}$, and the
normalizing denominators exceed $5$ and $0.28$. These estimates give
the asserted tolerance even with the jumps at the ends. For $\Ep$ alone
the displacement changes the operator norm by less than $10^{-15}$
by the same area estimate.

\paragraph{A Toeplitz upper bound.}
Write $P$ for cell averaging, $Q=1-P$ and $c_\theta=1/2-k_\theta$.
For $u=Pu$ extend the derivative norm beyond the mesh:
\[
 \norm{Q\Kb u}^2\le\frac{t^2}{\pi^2}
       \int_\R|(\Kb u)'|^2
       =\mathbf u^{\mathsf T}D\,\mathbf u .
\]
On the right $\Kb$ denotes the whole-line Fourier multiplier acting on
the zero extension of $u$. Put $B_j=B(jt)$, with $S_0$ as in
Section~\ref{app:coercivity-first}. Then
\begin{align*}
 \pi B(y)&=(c_\theta^2+1/8)S_0(y)
 +\tfrac12c_\theta\bigl(S_0(y-2s_0)+S_0(y+2s_0)\bigr)\\
 &\hspace{12mm}+\tfrac1{16}\bigl(S_0(y-4s_0)+S_0(y+4s_0)\bigr),\\
 D_{ij}&=\frac t{\pi^2}\bigl(2B_{i-j}-B_{i-j-1}-B_{i-j+1}\bigr).
\end{align*}
In fact $B$ is the inverse transform of the square of the multiplier
$(c_\theta+\frac12\cos(2s_0\xi))\one_{\{|\xi|\le\Omega_0\}}$.
In Plancherel's formula the derivative times a normalized cell
indicator contributes the factor $(2-2\cos(t\xi))/t$ after squaring.
This proves the formula including its scale.

Fix $e=0.00594$, $\beta=0.00243$, $b_R=0.00120$ and
$g=d-\beta-0.000003-e$, with $d$ as in \eqref{eq:coercivity-T}.
Let $q_j=\norm{Q\tilde\omega_j}^2$. The numerical conditions are
\begin{equation}\label{eq:integer-conditions}
 \norm{Q\widetilde C}\le\beta,\qquad
 q_1+q_2/4<0.000003,\qquad q_1+q_2/16<b_R^2,\qquad g>0.025 .
\end{equation}
They imply $\ip w{\widetilde T w}\ge(g+e)\norm w^2$ for $w=Qw$.
For $u=Pu$ the part in the mixed block coming from the two fixed
directions has norm at most $\sqrt{q_1+q_2/16}\norm u$, by
Cauchy--Schwarz and Bessel's inequality. Therefore
\[
 \norm{Q\widetilde T u}^2\le
  5a_1^2\,\mathbf u^{\mathsf T}D\,\mathbf u+
  \frac54(\beta+b_R)^2\norm u^2 .
\]
This is the weighted square inequality with weights $1/5,4/5$.
Completing the square as in Proposition~\ref{prop:coercivity-schur}
reduces $\widetilde T\ge e$ to
\begin{equation}\label{eq:integer-schur}
 [P\widetilde T P]-e\,{\rm Id}-
 \frac{5a_1^2}{g}D-\frac{5(\beta+b_R)^2}{4g}\,{\rm Id}\succeq0 .
\end{equation}
To justify $r^+$, the regular derivative of $\widetilde{\Ep}$ has
Hilbert--Schmidt norm below $1$ and the sum of the jump weights is
below $1$. Thus $\norm{Q\widetilde{\Ep}}<2t/\pi<0.00043$.
Lemma~\ref{lem:coercivity-pair} with $\rho=0.150897$ gives a bound
below $0.150899$, provided that
\begin{equation}\label{eq:integer-pair}
 0.150897\,{\rm Id}-[P\widetilde{\Ep} P]\succeq0 .
\end{equation}
The displacement estimate above leaves $r^+$ valid for $\Ep$.

\paragraph{Computing the scalar bounds.}
The Hilbert--Schmidt norm of the regular derivative can be computed
by one-dimensional polynomial primitives. In the variables
$s=|x-y|$, $r=x+y$ the domain has
$0\le s\le l'-l$, $2l+s\le r\le2l'-s$. With tildes on the profiles
understood, use the four factors
\[
 G(r)=(\ee^{-2(r-2\tilde b)},\,\hap(r),\,\hap'(r),\,1)
\]
and the two coefficient vectors
\begin{align*}
 U(s)&=(-2\varphi(s),\,0,\,\cosh(2s),\,0),\\
 V(s)&=(\varphi'(s),\,2\sinh(2s),\,0,\,
        -\ee^{-2s}\one_{\{s\ge\tilde b\}}/(2a_1)).
\end{align*}
On the two halves the integrand before squaring is $G\cdot(U\pm V)$
by \eqref{eq:coercivity-cprime}. Averaging the squares accounts for
the Jacobian $1/2$. Integrate each $G_iG_j$ between the affine limits,
multiply by $U_iU_j+V_iV_j$ and integrate in $s$, splitting at all knots
and at all images of knots under the affine limits. Use degree-$48$
Taylor polynomials for the exponentials. The error in the norm is below
$10^{-18}$ by the preceding bounds on the factors and the area below
one. Add the absolute jumps separately. On a difference line
$|x-y|=s$ they are the jumps of $\varphi$ times
$\ee^{-2(r-2\tilde b)}$, with $\ee^{-2\tilde b}/(4a_1)$ added to
the signed jump at $s=\tilde b$. The largest absolute value occurs
at an end of the $r$ interval. Count both signs of the difference.
On a sum line $x+y=r$ use the jump of $\hap$ times
$\cosh(2\min(r-2l,2l'-r))$. This includes every internal seam.
Use \eqref{eq:coercivity-betaC} with the resulting sum.

\paragraph{The integer test.}
Let $M$ be any one of the five real symmetric matrices to be tested,
and $D_0=2^{60}$. Compute a symmetric integer matrix $H$ and a
rational $b_0$ with
\[
 |D_0M_{ij}-H_{ij}|\le b_0,\qquad nb_0<10^{-6}D_0 .
\]
This needs only $O(n)$ real enclosures. The band and pair terms and
the scalar diagonal depend on $|i-j|$ only. The other entries are
products. In Section~\ref{app:coercivity-second} the exponential factor
depends on $i+j$ and the other factor on $|i-j|$. In the term with
$\hap$, these roles are reversed. Finally the two negative rank-one
terms are outer products of the projected direction vectors, with
the second vector halved.

Round each single term after scaling by $2^{60}$. For a product of
two vectors round the factors after scaling by $2^a,2^{60-a}$
respectively. The pairs of exponents for the difference and sum factors
are $(34,26)$ for the exponential term and $(24,36)$ for the term with
$\hap$. Use $(30,30)$ for the outer products. In each case verify the
scaled rounding error is below $0.51$. For rounded factors bounded by
$A_0,B_0$ in absolute value the product contributes at most
$0.51(A_0+B_0)+1$ to $b_0$. The sum of the corresponding integer
magnitude bounds is below $D_0$.

Obtain any integer matrix $L$ and set $Z=H-LL^{\mathsf T}$. The test is
\begin{equation}\label{eq:integer-test}
 \min_i\Bigl(Z_{ii}-\sum_{j\ne i}|Z_{ij}|\Bigr)>nb_0 .
\end{equation}
It works because a symmetric matrix with entries bounded by $b_0$
has operator norm at most $nb_0$. The location of every eigenvalue
above the row lower bound follows also by $2|x_i x_j|\le x_i^2+x_j^2$.
There is no rounding assumption on the computation proposing $L$.
Each squared row norm of $L$ is checked below $D_0$ with unbounded
integers. Cauchy--Schwarz then bounds even the sum of the absolute
products in every dot product by $D_0$. Integer multiplication and
addition in signed $64$-bit words are exact here. Before summing the
off-diagonal absolute residuals the program checks that $n$ times the
largest one is below $2^{62}$.

\begin{certificate}{checks/coercivity.py}{Integer comparison at the four vertices}\label{cert:integer-coercivity}
\certfield{Statement} Conditions \eqref{eq:integer-conditions}
and the matrix inequalities \eqref{eq:integer-schur},
\eqref{eq:integer-pair} hold for the model above.
\certfield{Arithmetic} Run \texttt{checks/coercivity.py}. Use $1024$-bit
balls in the scalar calculations to allow for cancellation in the
power basis. For entries use the formulas of
Section~\ref{app:coercivity-second}. Replace $\sinh(2u)/2$ on
$0\le u\le t$ by its polynomial through order $10$, with error
below $2(2t)^{11}/11!<10^{-38}$. After the cell integration and
division by $t$ add $10^{-31}$ to the radii of the resulting profile
integrals and $10^{-28}$ to those for $\widetilde{\Ep}$. Both allowances
follow from the polynomial size and Taylor bounds above. For the
proposed $L$ the program uses a numerical Cholesky factor after a small
downward diagonal shift, multiplied by $2^{30}$ and rounded.
The acceptance test uses only the integer entries and the rational
allowance in \eqref{eq:integer-test}.
\certfield{Success} The discarded squared norms $q_1,q_2$ are below
$9.58\cdot10^{-7}$ and $7.52\cdot10^{-6}$. In the order of
Table~\ref{tab:coercivity-second} the bounds for $\norm{Q\widetilde C}$
are below $0.002300$, $0.002428$, $0.002301$ and $0.002429$.
For each of the five matrices the verified margin in
\eqref{eq:integer-test}, divided by $D_0$, exceeds $10^{-6}$.
\certfield{Used in} Theorem~\ref{thm:coercivity}.
\end{certificate}

\begin{proof}[Conclusion of the integer proof]
By \eqref{eq:integer-schur}, $\widetilde T\ge0.00594$ at the four
vertices. Since $0.00594-10^{-10}>0.00593$, the same argument gives
$T\ge0.00593$ for the exact profiles. Apply
Lemma~\ref{lem:coercivity-corners}.
\end{proof}

The same independent program checks the four integrals in
Certificate~\ref{cert:coercivity-I2}. On each polynomial piece centre
and rescale to $[-1,1]$ and test the sign of
$\hap-1/(2a_1)$ by comparing the constant coefficient with the sum of
the other absolute coefficients. Bisect if undecided. At depth $50$
a remaining absolute value below $10^{-8}$ allows either square with
an error of $10^{-6}$ times the length, since the difference of the
squares is $2(\hap-1/(2a_1))/a_1$ and $\Lambda<2$. The weight uses
the same Taylor bound as before. An allowance of $10^{-18}$ covers
this and the passage back to the exact profiles by
\eqref{eq:coercivity-distances}. In particular
\[
 0.88277962583<I_2<0.882779625831062 .
\]
The shorter decimal on the left is used as a lower bound when
dividing the stored leakage cost in \texttt{core/printed\_formula.py}.

\subsection{Certificates and conclusion}\label{app:coercivity-certificates}

\begin{certificate}{cluster}{The integral $I_2$}\label{cert:coercivity-I2}
\certfield{Statement} The integral in \eqref{eq:coercivity-I2} at the four vertices satisfies
\begin{center}\footnotesize
\begin{tabular}{@{}lcccc@{}}
\toprule
$(a_1,\alpha')$ & $(0.621922,-0.004679)$ & $(0.621922,0.006212)$ & $(0.630288,-0.004679)$ & $(0.630288,0.006212)$\\
value $\le$ & $0.8827797$ & $0.8482037$ & $0.8817065$ & $0.8471497$\\
\bottomrule
\end{tabular}
\end{center}
Hence $I_2\le0.8827797$.
\certfield{Arithmetic} Ball arithmetic with $300$ bits. The larger one of the two squares is $\hap^2$ where $\hap\ge1/(2a_1)$ and the other one elsewhere. The sign of $\hap-1/(2a_1)$ is decided by bisection with enclosures on each polynomial piece. The cells that remain undecided have a total length below $10^{-18}$ and are estimated by $\Lambda\cdot9$, where $9$ exceeds both squares. On the other cells polynomials times $\ee^{\lambda x}$ are integrated with an explicit Taylor remainder.
\certfield{Success} The four enclosures have radii below $4\cdot10^{-11}$ and their upper ends are below the printed values.
\certfield{Used in} Lemma~\ref{lem:formreduction}; the leakage term of the cluster budget.
\end{certificate}

\begin{certificate}{coercivity}{Coercivity, piecewise linear elements}\label{cert:coercivity-P1}
\certfield{Statement} For $N=600$ and each of the four vertices the hypotheses of Lemma~\ref{lem:coercivity-block} hold with the constants of Table~\ref{tab:coercivity-first}, $\Gamma=t_1^2a_1^2(\ip{e_i}{k_3\conv e_k})$, $q_1=5.5187\cdot10^{-7}$, $q_2=3.1806\cdot10^{-6}$ and $r^+=0.151185694$. Consequently $T\ge0.00593$, $0.00684$, $0.01076$, $0.01158$, after subtraction of $\norm{T-\widetilde T}$.
\certfield{Arithmetic} Integrals, suprema, jumps, $\beta_C$, $d$ and $m_2$: ball arithmetic with $200$ to $300$ bits. The matrices of size $1360$: binary64 with the entrywise bound $\eps_{60}\abs M_{\mathrm{abs}}$. Three kinds of positivity tests by Lemma~\ref{lem:coercivity-demmel}, with loops written out: for \eqref{eq:coercivity-m1}, for $\norm{PC'P}$, and for $\lambda_{\max}(P\Ep P)$, each with its own error budget \eqref{eq:coercivity-shift}.
\certfield{Success} All nine factorizations run to completion. The shift $\sigma$ exceeds the required $\sigma_*$ in each of them; it is at most $2.15\cdot10^{-10}$ for \eqref{eq:coercivity-m1}, $2.97\cdot10^{-9}$ for $\norm{PC'P}$ and $2.37\cdot10^{-10}$ for $\lambda_{\max}(P\Ep P)$. The smaller one of $m_1$ and $m_2$ is at least $0.0059311$, $0.0068468$, $0.0107620$, $0.0115840$.
\certfield{Used in} Theorem~\ref{thm:coercivity}.
\end{certificate}

\begin{certificate}{coercivity}{Coercivity, piecewise constant elements}\label{cert:coercivity-P0}
\certfield{Statement} For $N=1252$ and each of the four vertices the matrix inequality \eqref{eq:coercivity-schur} holds with the constants of Table~\ref{tab:coercivity-second}, $r^+=0.150891161$ and the weights $(p_1,p_2,p_3)$ given in Section~\ref{app:coercivity-second}. Consequently $T\ge0.00626$, $0.00709$, $0.01106$, $0.01181$.
\certfield{Arithmetic} Entries, norms of $(1-P)\omega_j$ and jumps: ball arithmetic with $160$ bits. Hilbert--Schmidt norm: binary64 intervals widened outward after each operation. Matrices of size $1416$: binary64 with entrywise error bounds; quadrature error of $\Gamma$ by Lemma~\ref{lem:coercivity-gauss}; positivity by Lemma~\ref{lem:coercivity-posteriori}.
\certfield{Success} $s-\beta_B-\beta_M>0$ at the printed $\eps$; the reserve is at least $1.0\cdot10^{-7}$.
\certfield{Used in} Theorem~\ref{thm:coercivity}, as a second proof. The two proofs share the reductions of Sections~\ref{app:coercivity-finite} and~\ref{app:coercivity-derivative}, the approximations $\tilde a,\tilde b,\tilde h,\tilde w,\tilde p$ with their error bounds, and a library for piecewise polynomials in ball arithmetic.
\end{certificate}

\begin{proof}[Two further checks of Theorem~\ref{thm:coercivity}]
By Certificate~\ref{cert:coercivity-P1} and Lemma~\ref{lem:coercivity-block}, $T\ge0.00593$ on $L^2(\Is)$ at the four vertices of $[0.6219,0.6303]\times[-0.0048,0.0071]$. Lemma~\ref{lem:coercivity-corners} with $\eps=0.00593$ is the assertion. Certificate~\ref{cert:coercivity-P0} and Proposition~\ref{prop:coercivity-schur} give the same conclusion, with $\eps=0.00626$, without Certificate~\ref{cert:coercivity-P1}.
\end{proof}

\providecommand{\grp}[1]{\textsf{#1}}
\providecommand{\gD}{g_{D}}
\providecommand{\Uh}{U_h}
\providecommand{\taub}{\tau_b}
\providecommand{\Leak}{\mathrm L}
\providecommand{\tailK}{\mathfrak t}
\providecommand{\tailE}{\mathfrak e}
\providecommand{\Meff}{M_{\mathrm{eff}}}
\providecommand{\acd}[1]{\{#1\}}          

\section{Proof of the cluster budget}\label{app:cluster}

This appendix proves Theorem~\ref{thm:cluster}. Section~\ref{app:cluster-facts} lists the facts on the reference functions and on the kernel that are used. Section~\ref{app:cluster-regrouping} rearranges the thirteen terms of $\Ecl$ by an exact identity. Sections~\ref{app:cluster-main}--\ref{app:cluster-onesided} bound the rearranged terms one by one, and Section~\ref{app:cluster-assembly} adds the bounds. The case $V=0$ is Section~\ref{app:cluster-zero}. The remaining sections describe how the input constants were certified, how they are transferred from the approximants to the exact reference functions, and how the final function of $V$ was evaluated.

The setting and the notation are those of Section~\ref{sec:cluster-setting}. In particular $(a_1,\alpha')$ is any point of the box \eqref{eq:cluster-box}, $V\in(0,\Vo]$, $k=\eta\ac\eta$, $(\eta_i,M_i)$ is a kernel for $V$ that satisfies (K1), $u$ is admissible, and $S$, $Z$, $Z'$, $T=S+Z$, $R=Z+Z'$ are the random variables introduced there. We write $a_1^-=0.621922$, $a_1^+=0.630288$ and $\alpha'_+=\max(\alpha',0)$. The interval $I_\delta=[\bref-\delta,1+\delta]$ contains the support of $f_i=M_i\conv\Dt$. For a function $F$ that is twice differentiable off a finite set, $\acd{F'}$ and $\acd{F''}$ denote the derivatives at the points where they exist.

\subsection{Facts that are used}\label{app:cluster-facts}

\paragraph{Reference functions.} Put
\[
 X:=h+\aref p,\qquad X_b:=X(\bref+)=\aref p(\bref+),\qquad \beta:=\aref h'(\bref+),\qquad w:=W|_{[\bref,\infty)} .
\]
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3em]
\item $h$ vanishes outside $[\bref,1]$, is continuous and nonnegative on $[\bref,1]$, $h(\bref)=0$ and $h(1)=1/\aref$; $\aref h+\phi=1$ on $[\bref,1]$. The function $\sigma_a=(\phi-1)\one_{(-\bref,\bref)}$ is even and continuous, and $0\le\sigma_a(t)\le\beta(\bref-\abs t)$ for $\abs t<\bref$.
\item $W$ is even and vanishes on $(-\bref,\bref)$; $0\le W\le w_1$ on $[-0.2102,0.2102]$. Moreover $\U=1$ on $[\bref,\infty)$ and $\U(0)=1$. Hence $\Uh=\U$ on $(-\bref,\bref)$ and $\Uh=1-\aref W$ on $[\bref,\infty)$.
\item $3.9537076\,y^2\le1-\U(y)\le4.179597\,y^2$ for $0\le y<\bref$, and $3.818115\,y^2\le1-\U(y)\le3.931643\,y^2$ for $-\bref<y\le0$.
\item $p$ vanishes outside $[\bref,1]$ and is continuous on $[\bref,1]$. It satisfies
\begin{equation}\label{eq:cluster-peq}
 \aref p+S_hp+h=0\qquad\text{on }[\bref,\infty),
\end{equation}
that is, $X=-S_hp$ there. The function $S_hp$ is continuous on $(0,\infty)$, so $S_hp(\bref)=-X_b$. Moreover $p>0$ on $[\bref,0.37]$ and $p\le p_{\max}=p(\bref+)$ on $[\bref,\bref+0.11]$.
\item $Y$ vanishes outside $[\bref,1.2]$, $\aref Y+S_h^TY=W+W\conv p$ on $[\bref,1.2]$, and $\abs Y\le y_{\max}$ on $[\bref,0.2102]$. The function $\zeta=W\conv p-S_h^TY$ is continuous on $(0,1.2]$, equals $\aref Y-W$ on $[\bref,1.2]$, and $\beta_0=-\zeta(\bref)=w(\bref)-\aref Y(\bref+)$.
\item For $0<y\le0.11$: $\ -\bar\rho_1y\le S_hp(\bref-y)+X_b\le0$ and $-\bar\zeta_1y\le\zeta(\bref-y)+\beta_0\le0$.
\item For $0\le s\le0.16$: $\ h(\bref+s)\,\ee^{\lambda\min(s,\cutp)}\le g_1s+g_2s^2$ and $p(\bref+s)\,\ee^{\lambda\min(s,\cutp)}\le\pi_0+\pi_1s$. On $[\bref,0.2102]$: $h+0.006212\,p\le h_{\max}$.
\item The inequalities \eqref{eq:cluster-H1} and \eqref{eq:cluster-H2}; the function $Q_1$ is continuously differentiable on $[-0.16,0.16]$ with an absolutely continuous derivative.
\end{enumerate}
(F1)--(F3) are part of Theorem~\ref{thm:reference}, Lemma~\ref{lem:reference-identities} and \eqref{eq:reference-Uquad}; (F3) shows more decimals of the certified values (Appendix~\ref{app:reference}). On $[\bref,1]$ \eqref{eq:cluster-peq} is the definition \eqref{eq:reference-p} of $p$, and for $t>1$ all three terms vanish, because $S_hp$ lives on $\abs t\le1-\bref$. (F5) contains the definitions of $Y$, $\zeta$ and $\beta_0$, see \eqref{eq:identity-Y} and \eqref{eq:identity-zeta}; $\zeta$ is continuous because it is a sum of convolutions of bounded functions. The two inequalities in (F8) are certified in Appendix~\ref{app:auxiliary}. The regularity of $Q_1$ follows from Lemma~\ref{lem:cluster-jumps} below: $\Psi$ and the two integrals in \eqref{eq:cluster-theta} are correlations in which one factor is continuous at every point that matters, because $\phi$ is continuous, $\sigma_a(\bref)=0$ and $h(\bref)=0$; and $\vartheta(0)=\vartheta'(0+)=0$, so that the even extension is again continuously differentiable. The constants in (F2) and (F4)--(F7) are listed in Table~\ref{tab:cluster-constants} and certified in Section~\ref{app:cluster-inputs}.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llllll@{}}
\toprule
constant & value & constant & value & constant & value\\
\midrule
$w_1=\max_{[\bref,0.2102]}W$ & $\le0.270051012$ & $g_1=h'(\bref+)$ & $\le3.062509133$ & $\beta$ & $\le1.918970592$\\
$h_{\max}$ & $\le0.185524741$ & $g_2$ & $\le16.770567506$ & $X_b$ & $\le3.310271987$\\
$p_{\max}=p(\bref+)$ & $\le5.282904405$ & $\pi_0=p(\bref+)$ & $\le5.282904405$ & $\beta_0$ & $=3.8562568858\ldots$\\
$y_{\max}$ & $\le5.895824832$ & $\pi_1$ & $\le2.157367301$ & $\frac12w(\bref)\beta$ & $\le0.155368001$\\
$\bar\rho_1$ & $\le8.827041130$ & $\bar\zeta_1$ & $\le9.157225922$ & $\Vtwo$ & $\ge2.301765075$\\
$\min_{[\bref,0.37]}p$ & $\ge0.463953619$ & $\bref$ & $>0.1601971605$ & $\ip Y{p+p\ac p}$ & $=-12.7500706334\ldots$\\
\bottomrule
\end{tabular}
\caption{One-variable constants of the reference.}
\label{tab:cluster-constants}
\end{table}

\paragraph{Moments.}

\begin{lem}\label{lem:cluster-moments}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $Z$ is symmetric, $\abs Z<\cutp$, $E Z^2=2V$, $E Z^4\le2\cutp^2V$, $E\abs Z^3\le2\cutp V$, and $P(Z>0)\le\frac12\le P(Z\ge0)$.
\item $S$ and $T$ are symmetric, $\abs S\le2\delta\le0.11$, $\abs T<2\delta+\cutp\le0.16<\bref$, and $E T^2=t_2V$, $E\abs T^3\le t_3V$, $E T^4\le t_4V$.
\item $R$ is symmetric, $\abs R<2\cutp$, $E R^2=4V$, and $P(R\ge x)\le2V/x^2$ for $x>0$.
\item $P(S+R\ge\bref)\le\tailK V$ and $P(\abs{S+R}\ge\bref)\le2\tailK V$.
\end{enumerate}\status{paper}
\end{lem}

\begin{proof}
(i) is clear, since $Z=y'-y$ with independent $y,y'\in[0,\cutp)$ of variance $V$, and $E\abs Z^{2+j}\le\cutp^jE Z^2$.

(ii) $K$ is an even probability density on $[-2\delta,2\delta]$. The odd moments of $Z$ vanish, which gives $E T^2=E S^2+2V$ and $E T^4=E S^4+6E S^2\cdot2V+E Z^4$. For the third moment fix $x$ and $z\ge0$. Then $\frac12(\abs{x+z}^3+\abs{x-z}^3)$ equals $\abs x^3+3\abs xz^2$ if $z\le\abs x$, and $z^3+3zx^2\le\abs x^3+3\abs xz^2+z^3$ if $z>\abs x$, because then $zx^2\le\abs xz^2$. Averaging over the symmetric variable $Z$ and then over $S$ gives $E\abs T^3\le E\abs S^3+6V E\abs S+2\cutp V$.

(iii) $E R^2=2E Z^2$ and $P(R\ge x)=\frac12P(\abs R\ge x)\le E R^2/(2x^2)$.

(iv) Let $S=s$. Since $\abs R<2\cutp$ and $\abs s\le0.11$, $\abs{s+R}\ge\bref$ is possible only if $\abs s>\bref-2\cutp$ and only on the side of the sign of $s$. By (iii) its conditional probability is at most $2V/(\bref-\abs s)^2$. Integration over $s$ gives the second inequality, and the first follows by symmetry.
\end{proof}

\paragraph{The kernel.}

\begin{lem}\label{lem:cluster-kernel}
For all real $t$
\[
 \gD(t)=\int\Lambda\bigl(\tfrac{t+r}2\bigr)\Kl(t-r)\,\Dt(r)\dd r,\qquad
 0\le\Lambda\bigl(\tfrac{t+r}2\bigr)\Kl(t-r)\le\kappa\,\Lambda(\min(t,r))\,K(t-r).
\]\status{paper, uses (K1)}
\end{lem}

\begin{proof}
The first formula is \eqref{eq:kernels-MLf}, applied to each $M_i$ and summed. For the second, $\Lambda(\frac{t+r}2)=\Lambda(\min(t,r))\,\ee^{\lambda\abs{t-r}/2}$ and (K1).
\end{proof}

\subsection{Exact regrouping}\label{app:cluster-regrouping}

Define $\taub=K_2\conv\one_{(-\infty,\bref)}$ as in \eqref{eq:identity-aux}; by symmetry $\taub(x)=P(T>x-\bref)$. Let
\begin{align*}
 c_P&:=K_2\conv(1-\U), &
 \chi_k(x)&:=P(x+Z<\bref),\\
 Z_1&:=(\zeta+\beta_0)\one_{[\bref,\infty)}, &
 \widetilde X&:=X-X_b\one_{[\bref,\infty)},\\
 \psi_A&:=k\conv Z_1-Z_1, &
 \rho_r&:=k\conv\widetilde X-\widetilde X,\\
 \psi_B&:=-(\zeta+\beta_0)\one_{(0,\bref)}, &
 \omega&:=-X_b\chi_k+(S_hp+X_b)\one_{(0,\bref)} .
\end{align*}
Put $\mathrm{Main}:=\grp{TW}-\ip{c_P}h$ and $\mathrm{Pos}:=\ip{c_P+\alpha'\beta_0\taub}u$, let $\Psi_A:=\ip{K\conv\psi_A}{\Dt}$, $\Psi_B:=\ip{K\conv\psi_B}{\Dt}$, and
\begin{align*}
 \mathcal A&:=(K\conv(1-\U))(0)+\ip qh-\ip{K\conv(\Uh-k\conv\Uh)}p+\ip{KY}{R_0}-\beta_0\ip{\taub}h,\\
 \mathcal B&:=-\tfrac12N_{KW}(\delta_0+p,\delta_0+p)+\ip qp+\ip{KY}{\rho_p}-\beta_0\ip{\taub}p,\\
 \mathcal C&:=\ip{KY}{k\conv p+p\ac p},\\
 \mathcal D&:=\ip{\gD}{k\conv p+p\ac p}+\ip{KY}{k\conv\Dt+p\ac\Dt+\Dt\ac p}.
\end{align*}
$R_0$, $\rho_p$ and $q$ are defined in \eqref{eq:identity-aux} and before \eqref{eq:identity-g}.

\begin{prop}[Regrouping]\label{prop:cluster-regrouping}
Suppose that $k$ is an even probability measure on $(-\cutp,\cutp)$, that every $M_i$ is even with $\int M_i=1$ and support in $[-\delta,\delta]$, that $\cutp+2\delta<\bref$, that $\Dt=u-h-\alpha'p$, and that the equation \eqref{eq:cluster-peq} of $p$ holds on $[\bref,1+2\delta]$. Then
\begin{equation}\label{eq:cluster-regrouped}
\begin{aligned}
 \Ecl={}&\mathrm{Main}+\grp{KK}+\grp{LS}+\grp{ell}+\Bigl[\grp Q+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2\Bigr]
 +\bigl[\mathrm{Pos}+\alpha'\ip{\gD}\omega\bigr]\\
 &+\alpha'(\mathcal A+\Psi_B)+\alpha'\bigl(\Psi_A+\ip{\gD}{\rho_r}\bigr)+\alpha'^2(\mathcal B+\mathcal D)+\alpha'^3\,\mathcal C .
\end{aligned}
\end{equation}\status{paper}
\end{prop}

\begin{proof}
No inequality is used. All functions paired with $\Dt$ through $K$, and with $f_i$, $\gD$ or $KY$, are needed only at points $x\ge\bref-2\delta>0$, because $\Dt$ and $Y$ vanish to the left of $\bref$.

\emph{Group} \grp{psi}. Since $k\conv1=1$, for $x>0$
\[
 \psi=k\conv(\zeta\one_{[\bref,\infty)})-\zeta-\beta_0+\beta_0\,k\conv\one_{[\bref,\infty)}
 =k\conv Z_1-(\zeta+\beta_0)=\psi_A+\psi_B .
\]

\emph{Groups} \grp{P1} \emph{and} \grp{b0}. Here $D=u-h$ and $\Dt=u-h-\alpha'p$. Hence
\[
 \grp{P1}+\grp{b0}=\ip{c_P}{u-h}+\alpha'\beta_0\ip{\taub}{u-h-\alpha'p}=\mathrm{Pos}-\ip{c_P}h-\alpha'\beta_0\ip{\taub}h-\alpha'^2\beta_0\ip{\taub}p .
\]

\emph{Group} \grp{Lrho}. We claim that $\rho_p=\omega+\rho_r$ at every $x\in(0,1+2\delta]$. By symmetry of $k$, $k\conv\one_{[\bref,\infty)}=1-\chi_k$, so $k\conv X=k\conv\widetilde X+X_b(1-\chi_k)$. If $x\ge\bref$, then $\widetilde X(x)=X(x)-X_b$ and by \eqref{eq:cluster-peq}
\[
 \rho_p=k\conv X+S_hp=(k\conv\widetilde X-\widetilde X)+(X+S_hp)-X_b\chi_k=\rho_r-X_b\chi_k .
\]
If $0<x<\bref$, then $\widetilde X(x)=0$ and $\rho_p=\rho_r-X_b\chi_k+(X_b+S_hp)$. This is the claim. As $\gD$ lives on $[\bref-2\delta,1+2\delta]$, $\grp{Lrho}=\alpha'\ip{\gD}\omega+\alpha'\ip{\gD}{\rho_r}+\alpha'^2\ip{\gD}{k\conv p+p\ac p}$.

\emph{Collection.} The rest is bookkeeping, displayed in Table~\ref{tab:cluster-regrouping}. The auxiliary quantities $\ip{c_P}h$, $\beta_0\ip{\taub}h$, $\beta_0\ip{\taub}p$ occur twice with opposite signs. Adding the right column gives \eqref{eq:cluster-regrouped}.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Term of $\Ecl$ & Image\\
\midrule
\grp{TW} & $\mathrm{Main}+\ip{c_P}h$\\
\grp{P1} & $\ip{c_P}u-\ip{c_P}h$\\
\grp{b0} & $\alpha'\beta_0\ip{\taub}u-\alpha'\beta_0\ip{\taub}h-\alpha'^2\beta_0\ip{\taub}p$\\
\grp{psi} & $\alpha'\Psi_A+\alpha'\Psi_B$\\
\grp{A1} & $\alpha'\mathcal A+\alpha'\beta_0\ip{\taub}h$\\
\grp{B} & $\alpha'^2\mathcal B+\alpha'^2\beta_0\ip{\taub}p+\alpha'^3\mathcal C$\\
\grp{Lrho}, \grp{KYD} & $\alpha'\ip{\gD}\omega+\alpha'\ip{\gD}{\rho_r}$, and together $\alpha'^2\mathcal D$\\
\grp{KK}, \grp{LS}, \grp{ell} & unchanged\\
\grp{Q}, $\frac1{2\mref}(\int\Dt)^2$ & unchanged\\
\bottomrule
\end{tabular}
\caption{Bookkeeping for Proposition~\ref{prop:cluster-regrouping}. Every one of the thirteen terms of $\Ecl$ is used once.}
\label{tab:cluster-regrouping}
\end{table}

The equation of $p$ is not among the hypotheses of the exact identity (Proposition~\ref{prop:identity}); it enters here. Without it the two sides of \eqref{eq:cluster-regrouped} differ by $\alpha'\int_{\bref}^{1+2\delta}\gD\,(X+S_hp)$.

\subsection{The main term}\label{app:cluster-main}

\begin{proof}[Proof of Proposition~\ref{prop:cluster-main}]
\emph{Identity.} First, $\one_{[-1,1]}-\aref(h+h^-)=\phi-\sigma_a$ almost everywhere. On $[\bref,1]$ this is $\aref h+\phi=1$; on $(-\bref,\bref)$ both sides are $1$; outside $[-1,1]$ both sides vanish; and all functions are even. With $q=KW-K_2W$,
\[
 \grp{TW}=-\tfrac12\ip{KW-K_2W}{\phi-\sigma_a}-\tfrac12\ip{KW}{\sigma_a}
 =-\tfrac12\ip{KW-K_2W}\phi-\tfrac12\ip{K_2W}{\sigma_a}.
\]
Since $W$ and $\phi$ are even, $\ip{KW}\phi=E\Psi(S)$ and $\ip{K_2W}\phi=E\Psi(T)$. Let $0<z<\bref$. As $W=0$ on $(-\bref,\bref)$ and $\sigma_a$ lives on $(-\bref,\bref)$, only $t<z-\bref$ contributes to $\int W(t-z)\sigma_a(t)\dd t$, and the substitution $t\to-t$ gives $\int_{\bref-z}^{\bref}w(t+z)\sigma_a(t)\dd t=:B_1(z)$. The integral is even in $z$, so $\ip{K_2W}{\sigma_a}=E B_1(\abs T)$. Finally let $x\in[\bref,1]$. By (F2) the function $1-\U$ vanishes on $[\bref,\infty)$, so $c_P(x)=E[(1-\U)(x-T);\,T>x-\bref]$, and with $x=\bref+s$
\[
 \ip{c_P}h=E\int_0^{T_+}\bigl(1-\U(\bref+s-T)\bigr)h(\bref+s)\dd s=E B_2(T_+)=\tfrac12E B_2(\abs T),
\]
where $B_2(x)$ is the second integral in \eqref{eq:cluster-theta} and $B_2(0)=0$. Thus $\vartheta=B_1+B_2$ on $[0,\bref)$ and
\[
 \mathrm{Main}=E[q_e(T)-q_e(S)]-\tfrac12E\vartheta(T)=E[Q_1(T)-Q_1(S)]-\tfrac12E\vartheta(S).
\]

\emph{Bound.} Write $A=2.1528$, $B=22.6$. For $\abs x\le0.11$ and $\abs{x+z}\le0.16$, (F8) gives
\[
 Q_1(x+z)-Q_1(x)-Q_1'(x)z=z^2\int_0^1(1-t)\,Q_1''(x+tz)\dd t\ \ge\ z^2\Bigl[\frac A2-B\Bigl(\frac{x^2}2+\frac{xz}3+\frac{z^2}{12}\Bigr)\Bigr].
\]
Put $x=S$, $z=Z$ and average over $Z$: $E Z=E Z^3=0$, $E Z^2=2V$ and $E Z^4\le2\cutp^2V$. Then average over $S$. The result is at least $V[A-B(E S^2+\cutp^2/6)]$. By \eqref{eq:cluster-H2}, $\frac12E\vartheta(S)\le\frac12w(\bref)\beta\,(E S^2+2.7\,E S^4)$. With $E S^2=s_2V$, $E S^4=s_4V$ and Table~\ref{tab:cluster-constants} this is the first line of \eqref{eq:cluster-beta}.
\end{proof}

\subsection{The groups \texorpdfstring{\grp{KK}}{KK} and \texorpdfstring{\grp{LS}}{LS}}\label{app:cluster-KKLS}

\begin{prop}\label{prop:cluster-KKLS}
\begin{align*}
 \grp{KK}&\ge-(a_1^+)^2w_1\,\tailK V,\\
 \grp{LS}&\ge-\kappa\beta\ell_0\Bigl(\frac{g_1}{12}t_3+\frac{g_2}{24}t_4\Bigr)V-\kappa\ell_0(a_1^+)^2h_{\max}\,\tailK V
 -\alpha'_+\,\kappa\beta\ell_0\Bigl(\frac{\pi_0}4t_2+\frac{\pi_1}{12}t_3\Bigr)V .
\end{align*}\status{paper + certified constants}
\end{prop}

\begin{proof}
\emph{The group} \grp{KK}. We have $\ip{KW}{k\conv k}=E W(S+R)$. Here $W(S+R)=0$ unless $\abs{S+R}\ge\bref$, and $\abs{S+R}<0.21<0.2102$. By (F2) and Lemma~\ref{lem:cluster-moments}(iv) the expectation is at most $2w_1\tailK V$.

\emph{The group} \grp{LS}. The weight $\varpi:=k\conv\sigma_a+a_1^2\,k\conv k$ is nonnegative and $\grp{LS}=\ip{\gD}\varpi$. By Lemma~\ref{lem:cluster-kernel} the kernel of $\gD$ is nonnegative, and $\Dt\ge-\hap$ because $u\ge0$. Hence
\[
 \grp{LS}\ge-\kappa\iint\Lambda(\min(t,r))\,K(t-r)\,(\hap)_+(r)\,\varpi(t)\dd r\dd t ,
\]
where $t$ is integrated against the measure $\varpi$. The first part of $\varpi$ lives on $\abs t<\bref+\cutp$ and the second on $\abs t<2\cutp$. So only $r\in[\bref,\bref+\cutp+2\delta]\subset[\bref,0.3202)$ matters; there $p>0$ by (F4), and $(\hap)_+\le h+\alpha'_+p$.

\emph{Part with $\sigma_a$.} Write $r=\bref+s$, $t=r-S$. Then $k\conv\sigma_a(t)=E_Z\sigma_a(\bref+s-S-Z)=E_Z\,\sigma_a(\bref+s-T)$. This vanishes unless $T>s$, and then $\sigma_a\le\beta(T-s)$ by (F1). On the event $T>s$ one has $s-S_+\le s-S<Z<\cutp$ and $s-S_+\le s$, so $\min(t,r)=\bref+s-S_+\le\bref+\min(s,\cutp)$ and $\Lambda(\min(t,r))\le\ell_0\ee^{\lambda\min(s,\cutp)}$. By (F7) this part of the double integral is at most
\[
 \beta\ell_0\,E\int_0^{T_+}(T-s)\bigl[g_1s+g_2s^2+\alpha'_+(\pi_0+\pi_1s)\bigr]\dd s
 =\beta\ell_0\,E\Bigl[\frac{g_1T_+^3}6+\frac{g_2T_+^4}{12}+\alpha'_+\Bigl(\frac{\pi_0T_+^2}2+\frac{\pi_1T_+^3}6\Bigr)\Bigr],
\]
and $E T_+^j=\frac12E\abs T^j$. Insert Lemma~\ref{lem:cluster-moments}(ii).

\emph{Part with $k\conv k$.} Now $\abs t<2\cutp<\bref$, so $\Lambda(\min(t,r))\le\ell_0$. Also $r\le t+2\delta<0.21$, hence $(\hap)_+(r)\le h_{\max}$. The remaining factor is $\int_{\bref}^\infty K(t-r)\dd r=P(S\ge\bref-t)$, whose integral against $k\conv k$ is $P(S+R\ge\bref)\le\tailK V$.
\end{proof}

\subsection{The coefficients of \texorpdfstring{$\alpha'$}{alpha'} that do not contain \texorpdfstring{$u$}{u}}\label{app:cluster-coefficients}

Consider the following functions of one variable:
\begin{align*}
 \Phi_1(s)&=\int p(x)\,\Uh(x+s)\dd x, & \Phi_2(s)&=\int\phi(y-s)\,Y(y)\dd y,\\
 \Phi_3(s)&=\int\sigma_a(y-s)\,Y(y)\dd y, & \Phi_5(s)&=(W\conv p)(s),\\
 \Phi_6(s)&=\int(p\ac p)(t)\,W(t+s)\dd t, & \Phi_7(s)&=\int X(t)\,Y(t+s)\dd t,\\
 \Phi_8(s)&=\int(S_hp)(y-s)\,Y(y)\dd y, & \Phi_{10}(s)&=\int p(y-s)\,Y(y)\dd y,\\
 \Phi_{11}(s)&=\int(p\ac p)(y-s)\,Y(y)\dd y,
\end{align*}
and, for $s\ge0$, $\Phi_4(s)=\int_{\bref}^{\bref+s}h$ and $\Phi_9(s)=\int_{\bref}^{\bref+s}p$. Each of the nine displayed functions is a correlation $F_1\ac F_2$ of two piecewise smooth functions.

\begin{lem}[Slope jumps]\label{lem:cluster-jumps}
Let $F_1$, $F_2$ have compact support and be piecewise $C^2$ up to the finitely many break points, and let $\Phi(s)=\int F_1(x)F_2(x+s)\dd x$. Take one-sided traces in computing jumps, so isolated point
values are immaterial. Then $\Phi$ is continuous. If $s$ is not a difference $y-x$ of a point $x$ where $F_1$ is discontinuous and a point $y$ where $F_2$ is discontinuous, then $\Phi$ is continuously differentiable at $s$. At such a difference $\Phi'$ jumps by $-\sum[F_1]_x[F_2]_y$, summed over the pairs with $y-x=s$. Between consecutive differences of break points $\Phi$ is $C^2$, with bounded second derivative.

Consequently, on $[-0.16,0.16]$ the functions $\Phi_1$, $\Phi_2$, $\Phi_3$, and on $[-0.11,0.11]$ the functions $\Phi_6$, $\Phi_8$, $\Phi_{11}$, are $C^1$ with a Lipschitz derivative. On $[-0.16,0.16]$ the functions $\Phi_5$, $\Phi_7$, $\Phi_{10}$ have this property on each side of $0$, and their derivatives jump at $0$ by
\begin{equation}\label{eq:cluster-jumps}
 -w(\bref)p(\bref+),\qquad -X_bY(\bref+),\qquad -p(\bref+)Y(\bref+),
\end{equation}
whose values are $-0.855452708\ldots$, $19.516783777\ldots$ and $31.147078968\ldots$, in this order. Moreover $\Phi_3(s)=0$ for $s\le0$. \status{paper}
\end{lem}

\begin{proof}
Write $F_2$ as a Lipschitz function plus $\sum_y[F_2]_y\one_{[y,\infty)}$ (with a cut-off far away). Then $\Phi'(s)=\int F_1(x)\acd{F_2'}(x+s)\dd x+\sum_y[F_2]_yF_1(y-s)$ whenever no $y-s$ is a break point of $F_1$. The integral is continuous in $s$, and $F_1(y-s)$ jumps by $-[F_1]_x$ when $s$ increases through $y-x$. Differentiating once more gives the last statement.

For this application it suffices to truncate $W$ at $\pm1.2$.
The new endpoints do not enter any of the displayed intervals,
since $1.2-1>0.16$ and $2\bref>0.16$. For $\Uh$ the arguments of $W$
are even in $[-1,1]$ since $\bref>0.16$.
The relevant discontinuities are $W$ at $\pm\bref$; $h$ at $1$; $p$ at $\bref$ and $1$; $X$ at $\bref$ only, because $X=0$ on $[1-\bref,1]$; $Y$ at $\bref$ and $1.2$. The functions $\phi$, $\sigma_a$, $S_hp$, $p\ac p$ and $\Uh$ are continuous, since correlations of bounded functions are continuous and $\sigma_a(\pm\bref)=0$. So $\Phi_1$, $\Phi_2$, $\Phi_3$, $\Phi_6$, $\Phi_8$, $\Phi_{11}$ have one continuous factor. For $\Phi_5=W\ac p$ the differences are $0$, $2\bref$, $1-\bref$, $1+\bref$; for $\Phi_7=X\ac Y$ they are $0$, $1.2-\bref$; for $\Phi_{10}=p\ac Y$ they are $0$, $1.2-\bref$, $\bref-1$, $0.2$. Only $0$ lies in $[-0.16,0.16]$. The jumps at $0$ come from the pairs at $\bref$, with $[W]_{\bref}=w(\bref)$. If $s\le0$ and $y\ge\bref$, then $y-s\ge\bref$ and $\sigma_a(y-s)=0$.
\end{proof}

We use Taylor's formula in this form: if $\Phi$ is $C^1$ on $[0,L]$ with a Lipschitz derivative and $m\le\Phi''\le m'$, then $\Phi(x)-\Phi(0)-\Phi'(0+)x\in[\frac m2x^2,\frac{m'}2x^2]$, and similarly on $[-L,0]$. Table~\ref{tab:cluster-ranges} contains the certified ranges. The printed entries now suffice for all the outward roundings in
Propositions~\ref{prop:cluster-A}--\ref{prop:cluster-C}. To check them
separately run \file{checks/cluster_inputs.py} with {\footnotesize\texttt{-{}-\detokenize{scalars}}}.

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{$0<s\le L$} & \multicolumn{2}{c}{$-L\le s<0$}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
quantity & $L$ & lower & upper & lower & upper\\
\midrule
$\Phi_1''$ & $0.16$ & $-14.023477106$ & $-6.686066694$ & $-14.023477106$ & $-6.686066694$\\
$\Phi_2''$ & $0.16$ & $3.667256998$ & $11.639801885$ & $3.667256998$ & $11.639801885$\\
$\Phi_3(s)/s^2$ & $0.16$ & $-5.656957242$ & $-4.051035900$ & \multicolumn{2}{c}{($\Phi_3=0$)}\\
$\Phi_4(s)/s^2$ & $0.16$ & $1.531254556$ & $1.638943716$ & &\\
$(\Phi_9(s)-p(\bref+)s)/s^2$ & $0.16$ & $-10.931895162$ & $-9.487340863$ & &\\
\midrule
$\Phi_5''$ & $0.16$ & $22.031708972$ & $33.496827831$ & $10.670377338$ & $20.156288226$\\
$\Phi_6''$ & $0.11$ & $36.139997945$ & $37.700628395$ & $36.139997945$ & $37.700628395$\\
$\Phi_7''$ & $0.16$ & $1.085004848$ & $55.689936084$ & $-17.303327014$ & $62.291995088$\\
$\Phi_8''$ & $0.11$ & $-86.990257508$ & $-62.291995087$ & $-62.291995088$ & $-4.968566756$\\
$\Phi_{10}''$ & $0.16$ & $91.769782935$ & $191.533025956$ & $4.144878444$ & $173.253510727$\\
$\Phi_{11}''$ & $0.11$ & $16.270816394$ & $99.799996998$ & $-67.685095439$ & $16.270816395$\\
\bottomrule
\end{tabular}
\caption{Certified ranges for the exact functions, rounded outward. For $\Phi_1''$ and $\Phi_2''$ one range was computed for $\abs s\le0.16$.}
\label{tab:cluster-ranges}
\end{table}

\begin{prop}[The coefficient $\mathcal A$]\label{prop:cluster-A}
\begin{equation}\label{eq:cluster-A}
 \mathcal A=E(1-\U)(T)+E[\Phi_1(T)-\Phi_1(S)]-E[\Phi_2(T)-\Phi_2(S)]+E\Phi_3(T)+a_1^2E Y(S+R)-\beta_0E\Phi_4(T_+),
\end{equation}
and
\[
 -\bigl(25.663279+2.102661\,t_2+2.342193\,\tailK\bigr)V\ \le\ \mathcal A\ \le\ -\bigl(10.353323+0.922354\,t_2-2.342193\,\tailK\bigr)V .
\]\status{paper + certified ranges}
\end{prop}

\begin{proof}
By (F2), $\Uh=\U$ on $(-\bref,\bref)$, and $S$ and $T$ take values there. Since $K$, $K_2$ and $W$ are even,
\[
 (K\conv(1-\U))(0)+\ip qh=E(1-\U)(S)+E\Uh(S)-E\Uh(T)=E(1-\U)(T).
\]
The other terms follow from Fubini's theorem and the symmetry of $S$ and $T$: $\ip{K\conv(\Uh-k\conv\Uh)}p=E\Phi_1(S)-E\Phi_1(T)$; the four parts of $\ip{KY}{R_0}$ are $E\Phi_2(S)-E\Phi_2(T)$, $E\Phi_3(T)$ and $a_1^2E Y(S+R)$; and $\ip{\taub}h=\int h(x)P(T>x-\bref)\dd x=E\Phi_4(T_+)$.

\emph{Range.} The variable $T$ is symmetric, so $E[T^2;T>0]=E[T^2;T<0]=\frac12t_2V$, and (F3) gives $E(1-\U)(T)\in\frac12[3.9537076+3.818115,\,4.179597+3.931643]\,t_2V$. For $\Phi=\Phi_1$ or $\Phi_2$, $E[\Phi(T)-\Phi(S)]=E\int_0^1(1-t)\Phi''(S+tZ)Z^2\dd t$ lies in $[\min\Phi'',\max\Phi'']\,V$. The terms with $\Phi_3$ and $\Phi_4$ are bounded with the ratios of Table~\ref{tab:cluster-ranges} and $E T_+^2=\frac12t_2V$. Finally $Y(S+R)=0$ unless $S+R\ge\bref$, and $S+R<0.2102$, so $\abs{a_1^2E Y(S+R)}\le(a_1^+)^2y_{\max}\tailK V$. For instance, using the following rounded bounds
from Appendix~\ref{app:reference} and
$3.8562568858<\beta_0<3.8562568859$, the lower and upper
coefficients of $t_2$ satisfy respectively
\begin{align*}
 &\tfrac12(3.953707644+3.818115739-5.656957242-1.638943716\,\beta_0)
    \ge-2.102661,\\
 &\tfrac12(4.179596219+3.931642486-4.051035900-1.531254556\,\beta_0)
    \le-0.922354 .
\end{align*}
For the constant in the lower bound note that
$14.023477106+11.639801885=25.663278991<25.663279$.
\end{proof}

\begin{prop}[The coefficient $\mathcal B$]\label{prop:cluster-B}
\begin{equation}\label{eq:cluster-B}
 \mathcal B=-\tfrac12E\Phi_6(S)-E\Phi_5(T)+E\Phi_7(T)+E\Phi_8(S)-\beta_0E\Phi_9(T_+),
\end{equation}
and $\ \mathcal B\ge2.301765+0.824952\,t_2V-46.745721\,s_2V$. For $V=0$, $\mathcal B=\Vtwo$. \status{paper + certified ranges}
\end{prop}

\begin{proof}
\emph{Identity.} $N_{KW}(\delta_0+p,\delta_0+p)=KW(0)+2\ip{KW}p+\ip{KW}{p\ac p}$ and $KW(0)=0$, so $-\frac12N_{KW}(\delta_0+p,\delta_0+p)=-E\Phi_5(S)-\frac12E\Phi_6(S)$. Further $\ip qp=E\Phi_5(S)-E\Phi_5(T)$, $\ip{KY}{k\conv X}=E\Phi_7(T)$, $\ip{KY}{S_hp}=E\Phi_8(S)$ and $\ip{\taub}p=E\Phi_9(T_+)$.

\emph{Constant term.} $-\frac12\Phi_6(0)-\Phi_5(0)=-\ip{W\one_{[\bref,1]}}{p+p\ac p}=\Vtwo$, because $W$ and $p\ac p$ are even. And $\Phi_7(0)+\Phi_8(0)=\int Y(X+S_hp)=0$ by \eqref{eq:cluster-peq}.

\emph{First-order terms.} $E S=E T=0$, so only the slope jumps contribute, multiplied by $E T_+$. By Lemma~\ref{lem:cluster-jumps} and $\Phi_9'(0+)=p(\bref+)$ the coefficient of $E T_+$ is
\[
 w(\bref)p(\bref+)-X_bY(\bref+)-\beta_0p(\bref+)=p(\bref+)\bigl[w(\bref)-\aref Y(\bref+)-\beta_0\bigr]=0 .
\]
This is the choice of $\beta_0$ in (F5). Without it a term of order $V^{1/2}$ would remain.

\emph{Second-order terms.} Using one-sided ranges and $E[T^2;T>0]=E[T^2;T<0]=\frac12t_2V$, and the same for $S$,
\begin{multline*}
 \mathcal B-\Vtwo\ \ge\ \Bigl[-\tfrac14(33.496827831+20.156288226)\\
 +\tfrac14(1.085004848-17.303327014)+\tfrac12\beta_0\cdot9.487340863\Bigr]t_2V\\
 -\tfrac14\bigl[37.700628395+86.990257508+62.291995088\bigr]s_2V .
\end{multline*}
With the printed bounds the coefficients are at least $0.824952$ and $-46.745721$.
\end{proof}

\begin{prop}[The coefficient $\mathcal C$]\label{prop:cluster-C}
$\mathcal C=E\Phi_{10}(T)+E\Phi_{11}(S)$, and
\begin{align*}
 \mathcal C&\ge-12.750071+23.978665\,t_2V-12.853570\,s_2V,\\
 \mathcal C&\le-12.750070+15.573540\,(t_2V)^{1/2}+91.196635\,t_2V+29.017704\,s_2V .
\end{align*}
For $V=0$, $\mathcal C=\ip Y{p+p\ac p}$. \status{paper + certified ranges}
\end{prop}

\begin{proof}
The identity is Fubini's theorem. The constant term is $\Phi_{10}(0)+\Phi_{11}(0)=\ip Y{p+p\ac p}$. The first-order term is $-p(\bref+)Y(\bref+)\,E T_+$; it is positive and is dropped in the lower bound. In the upper bound $E T_+=\frac12E\abs T\le\frac12(t_2V)^{1/2}$. The second-order terms are treated as before.
\end{proof}

\subsection{Smoothing, and the terms linear in \texorpdfstring{$\fL$}{f}}\label{app:cluster-smoothing}

\begin{lem}[Smoothing]\label{lem:cluster-smoothing}
Let $M$ be a bounded function supported in $[-\delta,\delta]$, and $J:=I_\delta+[-\cutp-\delta,\cutp+\delta]$. For $j=1,\dots,n$ let $\varrho^{(j)}\ge0$ be a bounded weight on $I_\delta$ and $G_j$ a continuous function on $J$ whose derivative exists and is Lipschitz off a finite set, and jumps by $c_{j,\xi}$ at the points $\xi$ of that set. Then
\begin{multline*}
 \Bigl\lVert\sum_j\varrho^{(j)}\,M\conv(k\conv G_j-G_j)\Bigr\rVert_{L^2(I_\delta)}
 \le\int\abs M\ \Bigl[V\sup_{\abs v\le\cutp+\delta}\Bigl\lVert\sum_j\varrho^{(j)}\acd{G_j''}(\cdot+v)\Bigr\rVert_{L^2(I_\delta)}\\
 +c_\varepsilon V^{3/4}\sum_{j,\xi}\abs{c_{j,\xi}}\,\sup\bigl\{\varrho^{(j)}(x):x\in I_\delta,\ \abs{x-\xi}\le\cutp+\delta\bigr\}\Bigr],
 \qquad c_\varepsilon:=\bigl(\tfrac23\bigr)^{1/2}2^{-1/4}.
\end{multline*} \status{paper}
\end{lem}

\begin{proof}
Write $G_j=G_j^0+\sum_\xi c_{j,\xi}(\cdot-\xi)_+$; then $G_j^0$ is $C^1$ with a Lipschitz derivative, and $(G_j^0)''=\acd{G_j''}$ almost everywhere.

\emph{Smooth part.} As $E Z=0$, $k\conv G_j^0(y)-G_j^0(y)=E\int_0^1(1-t)(G_j^0)''(y-tZ)Z^2\dd t$. Convolve with $M$ and use Minkowski's inequality in $(s,Z,t)$. The shift $v=-s-tZ$ satisfies $\abs v\le\delta+\cutp$, and it is the same for all $j$. Since $E\int_0^1(1-t)Z^2\dd t=V$, the first term results.

\emph{One kink.} For $G=(\cdot-\xi)_+$ one finds $k\conv G-G=\varepsilon(\cdot-\xi)$ with $\varepsilon(v):=E(Z-\abs v)_+$: for $v\ge0$, $E(v-Z)_+-v=E(Z-v)_+$, and for $v<0$, $E(v-Z)_+=E(-Z-\abs v)_+$, and $Z$ is symmetric. The function $\varepsilon$ is nonnegative and vanishes for $\abs v\ge\cutp$. So $M\conv\varepsilon(\cdot-\xi)$ vanishes at distance more than $\cutp+\delta$ from $\xi$, and its $L^2$ norm is at most $\int\abs M\,\norm\varepsilon_2$.

\emph{The norm of $\varepsilon$.} With an independent copy $Z'$ of $Z$,
\[
 \norm\varepsilon_2^2=E\int(Z-\abs v)_+(Z'-\abs v)_+\dd v=E\,\varphi(Z_+,Z'_+),\qquad \varphi(x,y)=2\int_0^{\min(x,y)}(x-v)(y-v)\dd v .
\]
If $m\le m'$ are the two numbers $x,y$ in increasing order, then $\varphi=m'm^2-\frac13m^3$. We claim $\varphi\le\frac23(mm')^{3/2}$. For $m>0$ put $m'=m\rho^2$ with $\rho\ge1$; the claim is $2\rho^3-3\rho^2+1=(\rho-1)^2(2\rho+1)\ge0$. Therefore, by H\"older's inequality, $E Z_+^2=V$ and $P(Z>0)\le\frac12$,
\[
 \norm\varepsilon_2^2\le\tfrac23\bigl(E Z_+^{3/2}\bigr)^2\le\tfrac23\,(E Z_+^2)^{3/2}P(Z>0)^{1/2}\le\tfrac23\,2^{-1/2}\,V^{3/2}. \qedhere
\]
\end{proof}

For $\delta\le0.055$ the interval $J$ is contained in $[\bref-0.16,1.16]\subset(0.0001,1.1601)$. We write $I'=[\bref-0.055,1.055]$ and let $\norm\cdot$ be the norm of $L^2(I')$. Put
\begin{equation}\label{eq:cluster-Hdef}
\begin{aligned}
 H_\ell&:=\sup_{\abs v\le0.105}\Bigl\lVert\frac{\acd{\Uh''}(\cdot+v)}{\sqrt\Lambda}-\sqrt\Lambda\,\acd{\phi''}(\cdot+v)\Bigr\rVert,&
 H_A&:=\sup_{\abs v\le0.105}\Bigl\lVert\frac{\acd{Z_1''}(\cdot+v)}{\sqrt\Lambda}\Bigr\rVert,\\
 H_r&:=\sup_{\abs v\le0.105}\bigl\lVert\sqrt\Lambda\,\acd{\widetilde X''}(\cdot+v)\bigr\rVert,\\
 P_*&:=\sup_{\abs v\le0.105}\norm{\sqrt\Lambda\,p(\cdot+v)}+\sup_{\abs v\le0.055}\norm{\sqrt\Lambda\,(p\ac p)(\cdot+v)},\hspace{-3em}\\
 Y_*&:=\sup_{\abs v\le0.105}\Bigl\lVert\frac{Y(\cdot+v)}{\sqrt\Lambda}\Bigr\rVert+\sup_{\abs v\le0.055}\Bigl\lVert\frac{(S_p^TY)(\cdot+v)}{\sqrt\Lambda}\Bigr\rVert .\hspace{-3em}
\end{aligned}
\end{equation}

\begin{prop}[Linear couplings]\label{prop:cluster-couplings}
With $n_\ell$, $n_A$, $n_{\mathcal D}$ from \eqref{eq:cluster-n},
\[
 \abs{\grp{ell}}+\abs{\alpha'}\,\bigl\lvert\Psi_A+\ip{\gD}{\rho_r}\bigr\rvert+\alpha'^2\abs{\mathcal D}
 \ \le\ \Meff\bigl(V^{1/2}n_\ell+\abs{\alpha'}V^{1/2}n_A+\alpha'^2n_{\mathcal D}\bigr)\norm{\fL} .
\]\status{paper + Certificate~\ref{cert:cluster-couplings}}
\end{prop}

\begin{proof}
Let first the kernel have one component $M$. Recall $\fL=\sqrt\Lambda f$, supported in $I_\delta$.

\emph{Kinks.} The derivative of a convolution $F_1\conv F_2$ jumps only at sums of discontinuities, by the product of the jumps (compare Lemma~\ref{lem:cluster-jumps}). The jumps of $W$ are $w(\bref)$ at $\bref$ and $-w(\bref)$ at $-\bref$; those of $h$: $-1/\aref$ at $1$; of $p$: $p(\bref+)$ at $\bref$ and $-p(1)=1/\aref^2$ at $1$; of $Y$: $Y(\bref+)$ at $\bref$ and one at $1.2$. In $(0.0001,1.1601)$ this gives the following, since $1+\bref>1.1601$.
\begin{itemize}
\item $\Uh=W\conv h$: at $1-\bref$ with jump $w(\bref)/\aref$. The function $\phi=h\ac h$ has no kink there, because $h(\bref)=0$.
\item $\zeta=W\conv p-h\conv(Y+Y^-)$: at $2\bref$ with jump $w(\bref)p(\bref+)$, and at $1-\bref$ with jump $-w(\bref)/\aref^2-Y(\bref+)/\aref$. The function $Z_1$ is continuous at $\bref$ and has there the additional kink $\zeta'(\bref+)$.
\item $S_hp$ on $(0,\infty)$: at $1-\bref$ with jump $p(\bref+)/\aref$. By \eqref{eq:cluster-peq} $\widetilde X=-S_hp-X_b$ on $[\bref,\infty)$ and $\widetilde X=0$ to the left, so $\widetilde X$ has signed slope jumps $-(S_hp)'(\bref)$ at $\bref$ and $-p(\bref+)/\aref$ at $1-\bref$. We use their absolute values.
\end{itemize}
The weights that multiply them are the suprema of $\Lambda^{\mp1/2}$ at distance at most $0.105$ inside $I'$. Table~\ref{tab:cluster-kinks} lists the numbers.

\emph{The four pairings.} Since $K=M\conv M$ and $M$ is even, and by the rules for $S_p$ and $\ac$ of Section~\ref{sec:identity-conventions},
\begin{align*}
 \grp{ell}&=\ip{\Lambda^{-1/2}M\conv(k\conv\Uh-\Uh)-\Lambda^{1/2}M\conv(k\conv\phi-\phi)}{\fL},\\
 \Psi_A&=\ip{M\conv\psi_A}f=\ip{\Lambda^{-1/2}M\conv(k\conv Z_1-Z_1)}{\fL},\\
 \ip{\gD}{\rho_r}&=\ip{\Lambda f}{M\conv\rho_r}=\ip{\Lambda^{1/2}M\conv(k\conv\widetilde X-\widetilde X)}{\fL},\\
 \mathcal D&=\ip{\Lambda^{1/2}M\conv(k\conv p+p\ac p)}{\fL}+\ip{\Lambda^{-1/2}M\conv(k\conv Y+S_p^TY)}{\fL}.
\end{align*}
Lemma~\ref{lem:cluster-smoothing}, with two weights for the first line and with one weight for the second and the third, gives
\begin{align*}
 \abs{\grp{ell}}&\le\int\abs M\,\bigl[H_\ell V+0.3491844\,c_\varepsilon V^{3/4}\bigr]\norm{\fL},\\
 \abs{\Psi_A}+\abs{\ip{\gD}{\rho_r}}&\le\int\abs M\,\bigl[(H_A+H_r)V+(59.0097665+12.0503550)\,c_\varepsilon V^{3/4}\bigr]\norm{\fL}.
\end{align*}
In the fourth line $M\conv k\conv p$ is an average over shifts $\abs v\le\delta+\cutp$ of $p$, with total weight $\int\abs M$, and $M\conv(p\ac p)$ over shifts $\abs v\le\delta$. The same holds for $Y$ and $S_p^TY$. By Minkowski's inequality $\abs{\mathcal D}\le\int\abs M\,(P_*+Y_*)\norm{\fL}$.

With Table~\ref{tab:cluster-couplings} and $c_\varepsilon\le0.68658905$ the bounds are $\int\abs M\,V^{1/2}n_\ell\norm{\fL}$, $\int\abs M\,V^{1/2}n_A\norm{\fL}$ and $\int\abs M\,n_{\mathcal D}\norm{\fL}$.

\emph{Mixtures.} All four quantities are weighted sums over the components: $\grp{ell}=\sum\eta_i\ip{\ell_i}{f_i}$, $\ip{K\conv\psi_A}\Dt=\sum\eta_i\ip{M_i\conv\psi_A}{f_i}$, and similarly for $\gD=\sum\eta_iM_i\conv(\Lambda f_i)$ and $KY$. So the left side is at most $\bigl(V^{1/2}n_\ell+\dots\bigr)\sum_i\eta_i\int\abs{M_i}\,\norm{\sqrt\Lambda f_i}$. Apply the Cauchy--Schwarz inequality to the sum and use \eqref{eq:cluster-mixnorm}.
\end{proof}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llllll@{}}
\toprule
function (weight) & point $\xi$ & kink & size $\le$ & weight $\le$ & sum of products $\le$\\
\midrule
$\Uh$ $(\Lambda^{-1/2})$ & $1-\bref$ & $w(\bref)/\aref$ & $0.2584237$ & $1.3512090$ & $0.3491844$\\
\midrule
$Z_1$ $(\Lambda^{-1/2})$ & $\bref$ & $\zeta'(\bref+)$ & $9.1572260$ & $4.7598257$ & \\
 & $2\bref$ & $w(\bref)p(\bref+)$ & $0.8554528$ & $3.8183437$ & \\
 & $1-\bref$ & $-w(\bref)/\aref^2-Y(\bref+)/\aref$ & $8.9967989$ & $1.3512090$ & $59.0097665$\\
\midrule
$\widetilde X$ $(\Lambda^{1/2})$ & $\bref$ & $-(S_hp)'(\bref)$ & $8.8270412$ & $0.2893232$ & \\
 & $1-\bref$ & $-p(\bref+)/\aref$ & $8.4310532$ & $1.1263703$ & $12.0503550$\\
\bottomrule
\end{tabular}
\caption{Slope jumps in $[\bref-0.16,1.16]$ and their weights. The sums were formed before rounding.}
\label{tab:cluster-kinks}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llllll@{}}
\toprule
$H_\ell\le$ & $H_A\le$ & $H_r\le$ & $P_*\le$ & $Y_*\le$ & $c_\varepsilon\le$\\
\midrule
$13.6299887$ & $102.1891494$ & $23.1142413$ & $2.7220234$ & $20.0249003$ & $0.68658905$\\
\bottomrule
\end{tabular}
\caption{Certified norms. $P_*$ is the sum of $1.9795727$ (for $p$) and $0.7424507$ (for $p\ac p$); $Y_*$ is the sum of $8.9821328$ (for $Y$) and $11.0427675$ (for $S_p^TY$). Each term includes the transfer allowance.}
\label{tab:cluster-couplings}
\end{table}

\subsection{Two one-sided estimates}\label{app:cluster-onesided}

\begin{prop}[The term $\Psi_B$]\label{prop:cluster-PsiB}
If $\alpha'\ge0$, then
\[
 \alpha'\Psi_B\ge-\alpha'\bar\zeta_1\Bigl(\frac{g_1}{12}s_3+\frac{g_2}{24}s_4\Bigr)V-\alpha'^2\bar\zeta_1\Bigl(\frac{\pi_0}4s_2+\frac{\pi_1}{12}s_3\Bigr)V .
\]
If $\alpha'<0$, then $\ \alpha'\Psi_B\ge-\abs{\alpha'}\Bigl(\dfrac1{a_1^-}+\abs{\alpha'}p_{\max}\Bigr)\dfrac{\bar\zeta_1}4s_2V$. \status{paper + certified constants}
\end{prop}

\begin{proof}
By (F6), $0\le\psi_B(\bref-y)\le\bar\zeta_1y$ for $0<y\le0.11$, and $\psi_B=0$ on $[\bref,\infty)$. As $K\ge0$, for $s\ge0$
\[
 0\le(K\conv\psi_B)(\bref+s)\le\bar\zeta_1E(S-s)_+ .
\]
In particular only $s\le2\delta\le0.11$ matters. Let $\alpha'\ge0$. Then $\Dt\ge-\hap$, and by (F7), whose exponential weights are at least $1$, $\hap(\bref+s)\le g_1s+g_2s^2+\alpha'(\pi_0+\pi_1s)$. Use $\int_0^{S_+}(S-s)s^j\dd s=S_+^{j+2}/((j+1)(j+2))$ and $E S_+^j=\frac12E\abs S^j$. Let $\alpha'<0$. Then $\Dt\le1/a_1-\hap\le1/a_1+\abs{\alpha'}p$, because $h\ge0$, and $\int_0^\infty E(S-s)_+\dd s=\frac12E S_+^2=\frac14s_2V$.
\end{proof}

\begin{prop}[The boundary layer]\label{prop:cluster-Pos}
If $\alpha'\ge0$, then $\mathrm{Pos}+\alpha'\ip{\gD}\omega\ge0$. If $\alpha'<0$, then $\mathrm{Pos}+\alpha'\ip{\gD}\omega\ge-\abs{\alpha'}\,\Pi V$ with
\begin{equation}\label{eq:cluster-Pi}
 \Pi:=\frac{\beta_0}{a_1^-}\,\tailE+\kappa X_b\ell_0\Bigl(\frac{g_1}4t_2+\frac{g_2}6t_3\Bigr)+\kappa\ell_0\bar\rho_1\Bigl(\frac{g_1}{12}s_3+\frac{g_2}{24}s_4\Bigr).
\end{equation}\status{paper + certified constants}
\end{prop}

\begin{proof}
Only points $t\ge\bref-2\delta\ge\bref-0.11$ occur in $\ip{\gD}\omega$. There $\omega\le0$ by (F6). Set $\omega^-=-\omega$ on $[\bref-2\delta,1+2\delta]$
and zero elsewhere, and for $x\in[\bref,1]$ put
\[
 \Omega_-(x):=\int\omega^-(t)\,\Lambda\bigl(\tfrac{t+x}2\bigr)\Kl(t-x)\dd t\ \ge0 .
\]
By Lemma~\ref{lem:cluster-kernel}, $\ip{\gD}\omega=-\int\Dt\,\Omega_-$, and with $\Dt=u-\hap$
\begin{equation}\label{eq:cluster-Pos}
 \mathrm{Pos}+\alpha'\ip{\gD}\omega=\int u\,\bigl[c_P+\alpha'(\beta_0\taub-\Omega_-)\bigr]+\alpha'\int\hap\,\Omega_- .
\end{equation}

\emph{Claim: $\Omega_-\le0.428\,\taub$ on $[\bref,1]$.} Let $x=\bref+s$, $s\ge0$. By Lemma~\ref{lem:cluster-kernel}, $\Omega_-(x)\le\kappa E[\omega^-(t)\Lambda(\min(t,x))]$ with $t=x-S$. The function $\omega^-$ has two parts.

First part, $X_b\chi_k$. We have $\chi_k(x-S)=P(S-Z>s\mid S)$. On the event $S-Z>s$ one has $s-S_+\le s-S<-Z<\cutp$, so $\min(t,x)=\bref+s-S_+\le\bref+\min(s,\cutp)$. Since $(S,-Z)$ and $(S,Z)$ have the same law, this part is at most
\begin{equation}\label{eq:cluster-chipart}
 \kappa X_b\ell_0\,\ee^{\lambda\min(s,\cutp)}P(T>s)\le\kappa X_b\ell_0\,\ee^{\lambda\cutp}\,\taub(x)\le0.2891\,\taub(x).
\end{equation}
Second part, $-(S_hp+X_b)\one_{(0,\bref)}$. It is at most $\bar\rho_1(\bref-t)$ by (F6), and $t<\bref\le x$ gives $\Lambda(\min(t,x))\le\ell_0$. So it contributes at most
\begin{equation}\label{eq:cluster-spart}
 \kappa\ell_0\bar\rho_1E(S-s)_+\le\kappa\ell_0\bar\rho_1\,2\delta\,P(S>s)\le4\delta\,\kappa\ell_0\bar\rho_1\,\taub(x)\le0.1389\,\taub(x),
\end{equation}
because $P(T>s)\ge P(S>s)P(Z\ge0)\ge\frac12P(S>s)$. The sum is at most $0.428\,\taub(x)$.

\emph{Case $\alpha'\ge0$.} Since $0.428<\beta_0$ and $c_P\ge0$, the first integral in \eqref{eq:cluster-Pos} is nonnegative. The function $\Omega_-$ vanishes for $x\ge\bref+\cutp+2\delta$, and on $[\bref,0.3202)$ we have $\hap=h+\alpha'p\ge0$ by (F4).

\emph{Case $\alpha'<0$.} The term $\abs{\alpha'}\int u\,\Omega_-\ge0$ is dropped. For $x\in[\bref,1]$, by (F2),
\[
 c_P(x)-\abs{\alpha'}\beta_0\taub(x)=E\bigl[(1-\U)(x-T)-\abs{\alpha'}\beta_0;\ T>x-\bref\bigr].
\]
On this event $0<x-T<\bref$, and $(1-\U)(y)\ge3.9537076\,y^2\ge\abs{\alpha'}\beta_0$ as soon as $y\ge\xi_0:=(0.004679\,\beta_0/3.9537076)^{1/2}$, and $\xi_0\le0.067554958$. Hence the expression is at least $-\abs{\alpha'}\beta_0P(T>x-\xi_0)$. As $0\le u\le1/a_1$ and $T\le S+\cutp$, the integral against $u(x)\dd x$ is at least $-\abs{\alpha'}\frac{\beta_0}{a_1^-}E(S-(\bref-\cutp-\xi_0))_+\ge-\abs{\alpha'}\frac{\beta_0}{a_1^-}\tailE V$, because $\bref-\cutp-\xi_0\ge0.1601971605-0.05-0.067554958>r_0=0.042642202$.

In the second integral of \eqref{eq:cluster-Pos} $\hap\le h$ on the support of $\Omega_-$, since $p>0$ there. So it is at least $-\abs{\alpha'}\int h\,\Omega_-$. With the first bound in \eqref{eq:cluster-chipart} and (F7) the first part of $\Omega_-$ contributes at most
\[
 \kappa X_b\ell_0E\int_0^{T_+}(g_1s+g_2s^2)\dd s=\kappa X_b\ell_0E\Bigl[\frac{g_1T_+^2}2+\frac{g_2T_+^3}3\Bigr]\le\kappa X_b\ell_0\Bigl(\frac{g_1}4t_2+\frac{g_2}6t_3\Bigr)V .
\]
With the first bound in \eqref{eq:cluster-spart} the second part contributes at most $\kappa\ell_0\bar\rho_1E\int_0^{S_+}(S-s)(g_1s+g_2s^2)\dd s=\kappa\ell_0\bar\rho_1(\frac{g_1}{12}s_3+\frac{g_2}{24}s_4)V$.
\end{proof}

\subsection{The quadratic form and the constant \texorpdfstring{$I_2$}{I2}}\label{app:cluster-form}

\begin{prop}\label{prop:cluster-form}
\[
 \grp{Q}+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2\ \ge\ (\varrho_0-2.533769\,V)\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2-0.556406\,\Leak .
\]\status{paper + certificates of Section~\ref{sec:coercivity}}
\end{prop}

\begin{proof}
This is Corollary~\ref{cor:coercivity-use}, with the constants written out. The floor loss in \eqref{eq:coercivity-reduction} has the coefficient $a_1\frac{\lambda^2}4\cosh(\frac{\lambda\cutp}2)\le4\cdot0.630288\cosh(0.1)\le2.533769$. The leakage is $a_1I_2\Leak$ with $\Leak=\sum_i\eta_i\Leak(M_i)$ from \eqref{eq:kernels-leak}, and $0.630288\cdot0.8827797\le0.556406$ by the next lemma.
\end{proof}

\begin{lem}\label{lem:cluster-I2}
Let $I_2$ be the number defined in \eqref{eq:coercivity-I2}. For $(a_1,\alpha')$ in the box \eqref{eq:cluster-box} and every admissible $u$, $\int\Lambda\Dt^2\le I_2\le0.8827797$. \status{paper + Certificate~\ref{cert:coercivity-I2}}
\end{lem}

\begin{proof}
From $-\hap\le\Dt\le1/a_1-\hap$ we get $\Dt^2\le\max\{\hap^2,(1/a_1-\hap)^2\}$. At each point $x$ the numbers $\hap$ and $1/a_1-\hap$ are affine functions of $(1/a_1,\alpha')$, so the maximum of their squares is convex in $(1/a_1,\alpha')$, and so is its integral with the weight $\Lambda$. The box is a rectangle in the variables $(1/a_1,\alpha')$. A convex function on a rectangle attains its maximum at a corner. The four corner values are in Certificate~\ref{cert:coercivity-I2}; the largest one, below $0.8827797$, belongs to $(a_1,\alpha')=(0.621922,-0.004679)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cluster}(a)}\label{app:cluster-assembly}

Put $a:=\abs{\alpha'}$, so $a\le a_{\max}$ with $a_{\max}=0.006212$ if $\alpha'\ge0$ and $a_{\max}=0.004679$ if $\alpha'<0$. We insert the estimates in \eqref{eq:cluster-regrouped}.

\emph{Square completion.} The terms linear in $\fL$ are bounded in Proposition~\ref{prop:cluster-couplings}. From Proposition~\ref{prop:cluster-form} we split off $r\norm{\fL}^2$ with $r=0.0158-2.533769\,V>0$. As $r t^2-nt\ge-n^2/(4r)$,
\begin{equation}\label{eq:cluster-square}
 r\norm{\fL}^2-\Meff\bigl(V^{1/2}n_\ell+aV^{1/2}n_A+a^2n_{\mathcal D}\bigr)\norm{\fL}\ \ge\ -\frac{\Meff^2n_\ell^2}{4r}V-d_1Va-d_2a^2-d_3a^3-d_4a^4,
\end{equation}
where $d_1,\dots,d_4$ are the numbers \eqref{eq:cluster-x}, obtained by expanding the square. What is left of Proposition~\ref{prop:cluster-form} is $(\varrho_0-0.0158)\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2-0.556406\,\Leak$.

\emph{Terms without $\alpha'$.} Propositions~\ref{prop:cluster-main} and~\ref{prop:cluster-KKLS}, the leakage and the first term on the right of \eqref{eq:cluster-square} give all terms of $V\bcl(V)$ except the last maximum.

\emph{Terms with $\alpha'$.} Let $\alpha'\ge0$. By Propositions~\ref{prop:cluster-A}, \ref{prop:cluster-B}, \ref{prop:cluster-C}, \ref{prop:cluster-PsiB}, \ref{prop:cluster-Pos}, the last term in Proposition~\ref{prop:cluster-KKLS} and \eqref{eq:cluster-square}, the sum of the terms with $\alpha'$ is at least
\[
 c_1^+V\,a+\bar c_2^+a^2+c_3^+a^3-d_4a^4,
\]
where $\bar c_2^+$ is $c_2^+$ without its last two terms. Let $\alpha'<0$. Then $\alpha'\mathcal A=-a\mathcal A$ and $\alpha'^3\mathcal C=-a^3\mathcal C$, so the upper bounds for $\mathcal A$ and $\mathcal C$ are used, and the sum is at least $c_1^-Va+\bar c_2^-a^2+c_3^-a^3-d_4a^4$. Table~\ref{tab:cluster-coefficients} shows how the numerical coefficients in \eqref{eq:cluster-c} arise. Since $0\le a\le a_{\max}$ and $d_4\ge0$,
\[
 c_3^\pm a^3-d_4a^4\ge\bigl(\min(0,c_3^\pm)a_{\max}-d_4a_{\max}^2\bigr)a^2 ,
\]
and the sum is at least $c_1^\pm Va+c_2^\pm a^2$. If $c_2^\pm>0$, then its minimum over $a\ge0$ is $-V^2(c_1^\pm)_-^2/(4c_2^\pm)$. This is the last term of $V\bcl(V)$, and \eqref{eq:cluster-budget} is proved. \qed

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
coefficient & upper bound for & coefficient & upper bound for\\
\midrule
$0.035017$ & $\kappa\beta\ell_0g_1/12$ & $2.337008$ & $\bar\zeta_1g_1/12$\\
$0.095877$ & $\kappa\beta\ell_0g_2/24$ & $6.398829$ & $\bar\zeta_1g_2/24$\\
$0.112552$ & $(a_1^+)^2(w_1+\kappa\ell_0h_{\max})$ & $1.646292$ & $\bar\zeta_1\pi_1/12$\\
$0.556406$ & $a_1^+I_2$ & $58.839909$ & $46.745721+\bar\zeta_1\pi_0/4$\\
$2.283874$ & $2.102661+\kappa\beta\ell_0\pi_0/4$ & $3.681019$ & $\bar\zeta_1/(4a_1^-)$\\
$0.024668$ & $\kappa\beta\ell_0\pi_1/12$ & $6.200548$ & $\beta_0/a_1^-$\\
$2.342193$ & $(a_1^+)^2y_{\max}$ & $0.661556$ & $\kappa X_b\ell_0g_2/6$\\
$-0.741141$ & $-0.922354+\kappa X_b\ell_0g_1/4$ & $0.161071$, $0.441020$ & $\kappa\ell_0\bar\rho_1g_1/12$, $\kappa\ell_0\bar\rho_1g_2/24$\\
\bottomrule
\end{tabular}
\caption{Origin of the coefficients in \eqref{eq:cluster-c} and \eqref{eq:cluster-beta}. For $\alpha'<0$ the coefficient $58.839909$ of $s_2V$ in $c_2^-$ contains $\bar\zeta_1p_{\max}/4$, which has the same value because $p_{\max}=\pi_0$.}
\label{tab:cluster-coefficients}
\end{table}

\subsection{The case \texorpdfstring{$V=0$}{V=0}}\label{app:cluster-zero}

\begin{proof}[Proof of Theorem~\ref{thm:cluster}(c)]
Now $k=\delta_0$ and $M=K=\Kl=\delta_0$, so $S=Z=T=R=0$, $f=\Dt$ and $\gD=\Lambda\Dt$. Proposition~\ref{prop:cluster-regrouping} holds; its proof uses no property of $V$. We go through \eqref{eq:cluster-regrouped}. $\mathrm{Main}=0$ by \eqref{eq:cluster-mainidentity} and $\vartheta(0)=0$. $\grp{KK}=-\frac12a_1^2W(0)=0$. $\grp{LS}=\ip{\Lambda\Dt}{\sigma_a+a_1^2\delta_0}=0$, because $\Dt$ vanishes to the left of $\bref$. $\grp{ell}=0$, because $k\conv G=G$. $\mathrm{Pos}=0$, because $1-\U$ and $\taub=\one_{(-\infty,\bref)}$ vanish on $[\bref,1]$. For the same reason $\ip{\gD}\omega=0$ and $\Psi_B=0$, and $\psi_A=\rho_r=0$. $\mathcal A=0$ by \eqref{eq:cluster-A}, since $(1-\U)(0)=0$, $\Phi_3(0)=\Phi_4(0)=0$ and $Y(0)=0$. Finally $\mathcal B=\Vtwo$ and $\mathcal C=\ip Y{p+p\ac p}$. Hence
\[
 \Ecl=\Bigl[\grp Q+\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2\Bigr]+\alpha'^2(\Vtwo+\alpha'\mathcal C)+\alpha'^2\mathcal D,\qquad
 \mathcal D=\ip{\Lambda\Dt}{p+p\ac p}+\ip{Y+S_p^TY}\Dt .
\]
As in Proposition~\ref{prop:cluster-couplings}, with $v=0$ and $\int\abs M=1$, $\abs{\mathcal D}\le n_{\mathcal D}\norm{\fL}$. By Corollary~\ref{cor:coercivity-use} for $V=0$, where floor loss and leakage are $0$, the bracket is at least $\varrho_0\norm{\fL}^2+\varrho_1\ip{\omega_1}{\fL}^2+\varrho_2\ip{\omega_2}{\fL}^2$. And $0.0158\norm{\fL}^2-\alpha'^2n_{\mathcal D}\norm{\fL}\ge-\alpha'^4n_{\mathcal D}^2/(4\cdot0.0158)$. So \eqref{eq:cluster-zero} holds with the coefficient \eqref{eq:cluster-zerobracket} of $\alpha'^2$, which is
\begin{align*}
 &\ge2.301765-0.006212\cdot12.750071-0.006212^2\cdot\frac{22.746924^2}{0.0632}\ge1.90663&&(\alpha'\ge0),\\
 &\ge2.301765-0.004679^2\cdot\frac{22.746924^2}{0.0632}\ge2.12252&&(\alpha'<0),
\end{align*}
where $\alpha'\mathcal C>0$ was dropped in the second case.
\end{proof}

\subsection{Certification of the one-variable constants}\label{app:cluster-inputs}

\paragraph{A second calculation from the approximation coefficients.}
Use \file{checks/cluster_inputs.py}. The input functions are the rational
approximations of Appendices~\ref{app:reference} and~\ref{app:auxiliary},
including the two steps of continuation for $Y$. The program does not
read a table of ranges from a previous computation. Knots are rational,
and arithmetic on polynomial coefficients uses $2048$-bit balls in
physical coordinates. For piecewise polynomials $f,g$, the polynomial
of $f\conv g$ on an interval is the sum, over knots $x,y$ with $x+y<t$,
of
\[
  \sum_{i,j\ge0} [f^{(i)}]_x[g^{(j)}]_y
       \frac{(t-x-y)^{i+j+1}}{(i+j+1)!}.
\]
Indeed, expand both factors from the left in truncated powers and
integrate monomials on their common interval. The formula includes
every rounding jump of the approximations. It also applies to a
correlation after reflection. Only ordinary derivatives inside the
resulting pieces are used for their ranges. For example $\Phi_1$ uses
$\Uh$ on $[\bref-0.16,1.16]$ and $\Phi_5$ needs $W$ through $1.16$.
In $\Phi_2,\Phi_3,\Phi_8,\Phi_{11}$ the argument $y-s$ is positive.
No negative part may be discarded in $\Phi_6$.
To enclose a polynomial on a closed interval, bound its Bernstein
coefficients there, bisecting if needed.

\paragraph{Vanishing denominators.}
For $\Phi_3$, $\Phi_4$ and $\Phi_9-p(\bref+)s$ the value and right derivative
at zero are zero. For $\Phi_3$ this follows also from
$\sigma_a(\bref)=0$ and the length $s$ of the overlap.
For each function use its piecewise second derivative on $[0,0.16]$
and take two continuous primitives starting at zero. This removes
spurious slope jumps in the approximating correlation. Test the two
polynomial inequalities with the constants in Table~\ref{tab:cluster-ranges}
multiplying $s^2$, cancelling $s^2$ on the first piece. A uniform
error $e$ in the second derivative contributes at most $e s^2/2$.
No division by an interval containing zero is used.

\paragraph{Weighted bounds and slopes.}
For (F7) let $G(s)=h(\bref+s)\ee^{4s}$ and
$P(s)=p(\bref+s)\ee^{4s}$. On $[0,0.02]$ the tests give
$G''\le33.541135012$ and $P'\le2.157367301$. Use $G(0)=0$,
$G'(0+)=g_1$ and $P(0)=\pi_0$. On $[0.02,0.16]$ test the desired
inequalities with the smaller coefficients $16.498187$ and $0.686247$
in place of $g_2,\pi_1$, splitting at $0.05$ for the exponential.
Its Taylor polynomial through degree $22$ on $[0,0.2]$ has error
at most $2(1/5)^{23}/23!<10^{-37}$. The transfer margin given below
includes this error. For (F6) the derivatives $(S_hp)'$ and $\zeta'$
lie in $[5.886638,8.827041130]$ and $[2.924436,9.157225922]$,
respectively, from $\bref-0.11$ to $\bref$. Integrate back from the
exact endpoint identities.

\begin{certificate}{cluster}{One-variable constants of the cluster budget}\label{cert:cluster-onevariable}
\certfield{Statement} Tables~\ref{tab:cluster-constants}
and~\ref{tab:cluster-ranges}, the three slope jumps at zero and the
outward rounding in Table~\ref{tab:cluster-coefficients}.
\certfield{Arithmetic} The polynomial tests above, with errors from
Certificate~\ref{cert:cluster-transfer}. The final $40$ scalar
comparisons use fractions, except for two exponential evaluations.
The bounds on the reference alone are also checked in
Appendix~\ref{app:reference}.
\certfield{Success} All $11$ rows of Table~\ref{tab:cluster-ranges}
and both sign branches of \eqref{eq:cluster-c} pass, including the
separate inequalities at $V=0$. The input $p_{\max}=p(\bref+)$ uses
the location of the maximum proved in Appendix~\ref{app:reference}.
\certfield{Used in} Propositions~\ref{prop:cluster-KKLS}--\ref{prop:cluster-C},
\ref{prop:cluster-PsiB}, \ref{prop:cluster-Pos}.
\end{certificate}

\subsection{Certification of the norms}\label{app:cluster-norms}

\begin{lem}\label{lem:cluster-supnorm}
Let $F$ be a bounded function, $\epsilon=\pm1$, and $\mathsf C(y):=\int_{-\infty}^y\ee^{-\epsilon\lambda t}F(t)^2\one_{[0,2]}(t)\dd t$. For $0<v^*<\bref-0.055$ and every $v\in[v_1,v_2]\subset[-v^*,v^*]$
\[
 \int_{\bref-0.055}^{1.055}\ee^{-\epsilon\lambda x}F(x+v)^2\dd x\ \le\ \max\bigl(\ee^{\epsilon\lambda v_1},\ee^{\epsilon\lambda v_2}\bigr)\bigl[\mathsf C(1.055+v_2)-\mathsf C(\bref-0.055+v_1)\bigr].
\]\status{paper}
\end{lem}

\begin{proof}
Substitute $t=x+v$: the left side is $\ee^{\epsilon\lambda v}[\mathsf C(1.055+v)-\mathsf C(\bref-0.055+v)]$, and $\mathsf C$ is nondecreasing.
\end{proof}

We give a shorter test which includes the cross term of $H_\ell$.
For any two of the functions $F,G$ in \eqref{eq:cluster-Hdef}, allowing
either to be zero, the squared norm in question has the form
\[
 N(v)=\int_{l+v}^{r+v}\!
  \left[\frac{\ee^{4v}}{\Lambda(t)} F(t)^2
            +\ee^{-4v}\Lambda(t)G(t)^2-2F(t)G(t)\right]\dd t ,
 \qquad [l,r]=I'.
\]
For $v_1\le v\le v_2$ replace the interval by $[l+v_1,r+v_2]$,
since the integrand is a square. On this fixed interval the integral
is convex in $v$. Its larger endpoint value bounds every $N(v)$
in the cell. This uses exactly three primitives on the common
partition and treats the cross term without an absolute-value estimate.
For each primitive of the approximation use the Taylor polynomial
through degree $67$ for the exponential, with pointwise error
$2\cdot4^{68}/68!<10^{-54}$ as $\abs{4(t-\tb)}<4$. The convexity
and enlargement refer to the square with the true exponential.
The polynomial is used only to enclose its integrals.

\begin{certificate}{cluster}{Norms and slope jumps}\label{cert:cluster-couplings}
\certfield{Statement} Tables~\ref{tab:cluster-kinks} and~\ref{tab:cluster-couplings}.
\certfield{Arithmetic} Start with the full symmetric interval of
shifts, bisecting until the larger endpoint bound above, increased
by $10^{-10}$ in the \emph{squared} norm, is below the square of
the corresponding printed bound. For $H_r$ use the regular second
derivative of $-S_hp$ on $[\bref,1]$ and zero elsewhere.
For $H_A$ use the regular second derivative of $\zeta$ to the right
of $\bref$ only. For each slope jump use the two traces and the
larger endpoint weight on the intersection with $I'$.
\certfield{Success} The script \file{checks/cluster_inputs.py} accepts $104$ cells.
For $H_\ell,H_A,H_r,p,p\ac p,Y,S_p^TY$ the counts are $20,17,1,37,1,15,13$, respectively.
The three sums of absolute weighted jumps are below $0.3491844$,
$59.0097665$ and $12.0503550$. A separate calculation using
Lemma~\ref{lem:cluster-supnorm} on $2100$ cells is retained in
\id{core}.
\certfield{Used in} Proposition~\ref{prop:cluster-couplings}, Section~\ref{app:cluster-zero}.
\end{certificate}

\subsection{From the approximants to the exact functions}\label{app:cluster-transfer}

We give a common error estimate for the computation from the printed
coefficients above. It will be enough to bound a second derivative on
each open piece. An atom of a distributional second derivative is
handled instead by the exact jump formulas of Lemma~\ref{lem:cluster-jumps}.

\paragraph{Comparing at a moving break.}
Use the functions $h,p,W,Y$, their reflections and restrictions, and
$X=h+\aref p$. Truncate $W$ at $\pm1.2$ where needed. For $\Phi_3$
we may take $\sigma_a$ only on $[0,\bref]$, zero elsewhere, since
$y-s\ge\bref-0.16>0$ whenever $Y(y)\ne0$.
Call these the factors. By
Tables~\ref{tab:transfer-errors} and~\ref{tab:transfer-sups},
Propositions~\ref{prop:transfer-breaks} and~\ref{prop:transfer-second},
and the same-side comparisons of Appendix~\ref{app:transfer}, the
following generous constants apply to each factor and its approximation:
\begin{itemize}
\item the support has length at most $3$, the function has absolute
value at most $8$, its ordinary derivative at most $200$ and its
piecewise second derivative at most $4000$;
\item for the function and the regular first derivative, the error is
at most $10^{-22}$ at arguments at distance at most $10^{-29}$
lying on corresponding sides of each true break, including one-sided
limits. Indeed outside the strips the error for each primitive is
below $2\cdot10^{-24}$, and moving to a common point on that side
costs at most $4\cdot4000\cdot10^{-29}$ plus the rounding jumps
of Appendix~\ref{app:transfer}. For $X$ use also
$\abs{\aref-\ta}<10^{-33}$. For the restriction of $\sigma_a$
use the row for $\phi$ on the positive side;
\item with an arbitrary translation of at most $10^{-29}$ the
$L^1$ error of either density is at most $4\cdot10^{-22}$. Add
to $3\cdot10^{-22}$ at most $50$ intervals of length $2\cdot10^{-29}$
and height $400$ for mismatched sides.
\end{itemize}
There are fewer than $10$ true value jumps in any factor, counting
the endpoints. In the first derivative measure the sum of absolute
atomic weights is at most $200$. After matching the true jumps, the
sum of absolute errors of the weights, including unmatched rounding
jumps, is at most $2\cdot10^{-20}$. This follows by taking the two
traces and using the jump sums of Appendix~\ref{app:transfer}.
The variation of each derivative measure is thus at most $800$.

For a pointwise comparison of a convolution, compare $t$ with a point
$\tilde t$ on the same side of all corresponding sums of breaks.
The displacement can be taken below $10^{-30}$. Indeed the true
breaks of the factors or their first derivatives have the form
$m/5+k\bref$ with $\abs k\le3$ by
Proposition~\ref{prop:transfer-breaks}. The sums of up to three
of them, together with the endpoints in use, have the form
$m/10000+k\bref$, $\abs k\le 10$. They retain their order on replacing
$\bref$ by $\tb$. For $1\le j\le20$ the distance from $j\tb$ to
the nearest multiple of $10^{-4}$ exceeds $10^{-8}$ by direct rational
comparison. Equal formal sums stay equal. Interpolate linearly between
the corresponding points. This prescription also compares traces
at the endpoints of the ranges. Any argument obtained by subtracting
the locations of at most two matched atoms still moves by less than
$10^{-29}$, and is on the corresponding side of the remaining
factor's breaks.

\begin{lem}[Convolution errors]\label{lem:cluster-termbounds}
For two factors the error of a convolution, its first derivative
or the regular part of its second derivative at corresponding points
is below $9\cdot10^{-18}$. For three factors it is below $10^{-14}$.
The same estimates apply to correlations.
\status{paper}
\end{lem}
\begin{proof}
Reflect to obtain convolutions. In the derivative of order $j\le2$
differentiate $j$ distinct factors once each. For two factors the
product of the two atomic parts produces only atoms. For the two
ordinary densities the error is bounded by
$2\cdot200\cdot4\cdot10^{-22}$. For each of the two possible
atom-density terms it is at most
$200\cdot2\cdot10^{-20}+200\cdot10^{-22}$, using matched arguments
for the second summand. Adding proves the first assertion.

For three factors leave one undifferentiated. Replacing the two
lists of atomic weights costs altogether at most
$2\cdot2\cdot10^{-20}\cdot800\cdot200$. Now expand the first two
factors into densities and atoms, hence at most four terms.
When both are atomic the remaining error is at most $200^2\cdot10^{-22}$.
In any other term there are at least two densities. Move the total
translation into one of them, including the displacement of the
matched atom if present. Change the densities in turn. Use the
$L^1$ error for the one being changed, the supremum for another
and total variation for the last factor. This costs at most
$3\cdot4\cdot10^{-22}\cdot200\cdot800$ per term.
These bounds sum to less than $10^{-14}$.
\end{proof}

All the second derivatives in Table~\ref{tab:cluster-ranges} are
of this form or sums of at most two such terms, apart from the
single derivatives for $\Phi_4,\Phi_9$. For instance
$\Phi_1=p\ac(W\conv h)$, $\Phi_6=(p\ac p)\ac W$ and
$\Phi_8=(h\ac p+p\ac h)\ac Y$. For the three ratios the second
derivatives can be compared at the same $s\in(0,0.16)$.
In $\Phi_3$ the only moving comparison near zero is between
$\bref-s$ and $\tb-s$, both strictly inside the positive part of
the corresponding support. The left endpoint of the restriction
at $0$ has no overlap with $Y$ there. For $\Phi_4,\Phi_9$ compare
at $\bref+s,\tb+s$, below the next possible break.
Thus two integrations with the exact initial conditions give
the ratio estimates directly. The weighted tests near zero use
the second derivative of $h$ on the same side of $\bref$, with
error below $10^{-22}$ by Appendix~\ref{app:reference}.
The estimates also cover the traces used in the jump sums and
the endpoint and integral constants. In particular these
comparisons fit inside the $10^{-12}$ reserved in the scalar tests.

\paragraph{Norms.}
The factors $F,G$ in the squared norm are single functions or
regular parts of at most two two-factor convolutions. Indeed,
$\Uh=W\conv h$, $\zeta=W\conv p-(Y+Y^-)\conv h$ and we use
$-S_hp$ for the second derivative of $\widetilde X$ on $[\bref,1]$.
Their errors are at most $2\cdot10^{-17}$ outside the displaced
breaks. The absolute values for the approximations are checked
below $999$, hence the exact ones are below $1000$ by the
same-side estimates. The factors $\Lambda^{1/2}$ and
$\Lambda^{-1/2}$ are below $2$ and $5$, respectively, on $I'$.
At a common point the quantity being squared is at most $7000$
in absolute value and changes by at most $1.5\cdot10^{-16}$,
including the change of $\bref$ in the weight.
The error in the square is therefore below $3\cdot10^{-12}$.
For fixed $v$ mismatched sides of pairs of knots and the change
of the integration endpoints have total length below
$10^4\cdot2\cdot10^{-29}$, since each factor has fewer than
$50$ relevant true breaks. On that set use $2\cdot7000^2$.
Thus $10^{-10}$ in the squared norm covers every error, including
the polynomial replacement of the exponential. This argument
compares each original norm with its approximate counterpart
\emph{before} the interval of integration is enlarged.

\begin{certificate}{transfer}{Transfer for the cluster budget}\label{cert:cluster-transfer}
\certfield{Statement} The scalar comparisons in
Certificate~\ref{cert:cluster-onevariable} allow $10^{-12}$
and the squared norms in Certificate~\ref{cert:cluster-couplings}
allow $10^{-10}$ for transfer.
\certfield{Arithmetic} Lemma~\ref{lem:cluster-termbounds} and
the squared-norm calculation above, starting at the bounds of
Appendices~\ref{app:reference}, \ref{app:auxiliary} and
\ref{app:transfer}. The separate term-by-term computation in
\id{coreT4} checks the earlier interval implementation.
\certfield{Success} The regular second derivatives require at
most $2\cdot10^{-14}$ and the squared norms less than $10^{-11}$.
The corner integrals $I_2$ have their own error estimate in
Appendix~\ref{app:coercivity}.
\certfield{Used in} Certificates~\ref{cert:cluster-onevariable}
and~\ref{cert:cluster-couplings}.
\end{certificate}

\subsection{The functionals of the kernels}\label{app:cluster-functionals}

The function $\bcl$ depends on the kernel through $s_1,\dots,s_4$, $\tailK$, $\tailE$, $\Meff$ and $\Leak$.

\paragraph{Legendre kernels.} Let $\Delta$ be the shape parameter and $\delta=\Delta(V/\theta)^{1/2}$. Then $S=\delta\,\mathsf S$, where $\mathsf S$ has a fixed polynomial density on $[0,2]$ and on $[-2,0]$, with rational coefficients. Hence, with $C_4=\Delta^4E\mathsf S^4/\theta^2$,
\begin{equation}\label{eq:cluster-legendre}
 s_1=\Delta\Bigl(\frac V\theta\Bigr)^{1/2}E\abs{\mathsf S},\qquad s_2=\frac{p_2}\theta,\qquad s_3=\frac{\Delta^3V^{1/2}}{\theta^{3/2}}E\abs{\mathsf S}^3,\qquad s_4=C_4V .
\end{equation}
All moments are exact rational numbers. Both $\tailK$ and $E(S-r_0)_+=V\tailE$ are nondecreasing in $\delta$. On an interval $[V_1,V_2]$ they are bounded by their values at a rational number $\delta_2\ge\Delta(V_2/\theta)^{1/2}$, and $\tailE$ by $E(\delta_2\mathsf S-r_0)_+/V_1$. For $\tailK$ the range $[(b_--2\cutp)/\delta_2,2]$ of $\mathsf S$, $b_-:=0.1601971605<\bref$, is divided into $64$ cells, and $(b_--\delta_2x)^{-2}$ is replaced by its value at the right end of each cell; this uses $K\ge0$. $E(\delta_2\mathsf S-r_0)_+$ is an exact integral. The number $\int\abs M$ is bounded above by splitting $[0,1]$ into intervals on which the sign of the polynomial is certified by its Bernstein coefficients, and by $\sup\abs M$ on the remaining intervals, which are shorter than $2^{-40}$. Certificate~\ref{cert:kernels-legendre-leakage} bounds $\Leak$ independently of $V$.

A uniform check using the polynomial from Appendix~\ref{app:kernels}
will be useful below. The $\tailK$ column of Table~\ref{tab:cluster-legendre}
bounds all $0<\delta\le0.055$ by monotonicity. For the other column put
$y=r_0/\delta$, $y_*=r_0/0.055$. For $y\ge2$ the tail vanishes.
On $[y_*,2]$ it is the polynomial
\[
 \tailE=L(y):=\frac{\Delta^2y}{\theta r_0}\int_y^2(x-y)\Ku(x)\dd x .
\]
The sign test in \file{checks/legendre.py} verifies positivity of
$(L(y_*)-L(y))/(y-y_*)$ on this closed interval after cancelling
the linear factor. Thus $L(y_*)$ suffices for \emph{all} the widths.
The same program verifies both columns and the first five quantities
in each row with exact rational arithmetic.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}lllllllll@{}}
\toprule
kernel & $\Delta$ & $p_2\le$ & $C_4\le$ & $\int\abs M\le$ & $E\abs{\mathsf S}\le$ & $E\abs{\mathsf S}^3\le$ & $\tailK\le$ & $\tailE\le$\\
\midrule
A & $13.27$ & $10.092946$ & $405.68$ & $1.023148$ & $0.190528$ & $0.0229182$ & $0.07054$ & $1.4295$\\
B & $16$ & $10.300594$ & $542.39$ & $1.036957$ & $0.156849$ & $0.0147070$ & $0.01603$ & $1.3613$\\
C & $21$ & $10.406882$ & $716.06$ & $1.046140$ & $0.118994$ & $0.0071178$ & $0.00686$ & $1.1639$\\
G43 & $43.5$ & $10.771071$ & $1712.87$ & $1.054426$ & $0.057398$ & $0.0010551$ & $0.000121$ & $0.7158$\\
G80c & $80$ & $10.436861$ & $2174.50$ & $1.054301$ & $0.031205$ & $0.0001613$ & $0.000002$ & $0.2441$\\
\bottomrule
\end{tabular}
\caption{Functionals of the Legendre kernels. The last two bounds hold for $0<\delta\le0.055$.}
\label{tab:cluster-legendre}
\end{table}

\paragraph{Two-component kernels.} On $[V_{i+1},V_i]$ the profile with parameter $\Delta_i$ is used (Section~\ref{sec:kernels-families}). Its second moment $p_2$ is enclosed in ball arithmetic, and an upper bound for $E S^4=C_4V^2$ is known. The rest follows from general inequalities:
\begin{equation}\label{eq:cluster-two}
\begin{aligned}
 E\abs S&\le(s_2V)^{1/2},\qquad s_3\le(s_2s_4)^{1/2},\qquad s_4=C_4V,\\
 \tailK&\le\frac{s_4V}{(\bref-0.11)^2(\bref-0.1)^4},\qquad \tailE\le\frac{27\,s_4}{512\,r_0^3},\qquad
 \Meff^2\le(1-\eta)\Bigl(\int\abs{M_1}\Bigr)^2+\eta .
\end{aligned}
\end{equation}
The first two are the Cauchy--Schwarz inequality. The third uses $\abs S\le0.11$ and Markov's inequality for $S^4$. For the fourth, $(y-r_0)_+\le27y^4/(256r_0^3)$, because $(y-r_0)/y^4$ is largest at $y=\frac43r_0$, and one half is gained by symmetry. In the last one $\eta$ is the weight of the second component (Section~\ref{sec:kernels-families}), not the cluster law, and $M_2\ge0$, $\int M_2=1$. All of them use $K\ge0$. Table~\ref{tab:cluster-two} lists the inputs. The bounds for $\Meff^2$ used here are cruder than those of Theorem~\ref{thm:kernels}(b). The bounds for $\Leak$ exceed the rigorous bounds in Table~\ref{tab:kernels-two} for all $26$ profiles; the quotient of the latter by the former is below $0.90$.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}rllllll@{}}
\toprule
$\Delta_i$ & lower end $V_{i+1}$ & $p_2\le$ & $C_4\le$ & $\Meff^2\le$ & $a_1^+I_2\,\Leak/V_{i+1}\le$ & $\bcl\ge$\\
\midrule
$358$ & $1.5542\cdot10^{-8}$ & $11.49053$ & $5314$ & $1.15710$ & $4.983\cdot10^{-2}$ & $0.2086$\\
$430$ & $1.0793\cdot10^{-8}$ & $11.51673$ & $6658$ & $1.15602$ & $2.529\cdot10^{-2}$ & $0.2291$\\
$516$ & $7.4759\cdot10^{-9}$ & $11.53540$ & $8383$ & $1.15528$ & $1.291\cdot10^{-2}$ & $0.2385$\\
$620$ & $5.1916\cdot10^{-9}$ & $11.54852$ & $10633$ & $1.15477$ & $6.531\cdot10^{-3}$ & $0.2429$\\
$744$ & $3.6118\cdot10^{-9}$ & $11.55731$ & $13534$ & $1.15442$ & $3.338\cdot10^{-3}$ & $0.2448$\\
$892$ & $2.5100\cdot10^{-9}$ & $11.56292$ & $17284$ & $1.15418$ & $1.731\cdot10^{-3}$ & $0.2455$\\
$1070$ & $1.7431\cdot10^{-9}$ & $11.56621$ & $22177$ & $1.15401$ & $9.074\cdot10^{-4}$ & $0.2459$\\
$1284$ & $1.2117\cdot10^{-9}$ & $11.56776$ & $28568$ & $1.15389$ & $4.825\cdot10^{-4}$ & $0.2461$\\
$1540$ & $8.4148\cdot10^{-10}$ & $11.56805$ & $36882$ & $1.15381$ & $2.638\cdot10^{-4}$ & $0.2463$\\
$1848$ & $5.8415\cdot10^{-10}$ & $11.56744$ & $47769$ & $1.15376$ & $1.481\cdot10^{-4}$ & $0.2466$\\
$2218$ & $4.0554\cdot10^{-10}$ & $11.56617$ & $62013$ & $1.15372$ & $8.545\cdot10^{-5}$ & $0.2469$\\
$2662$ & $2.8170\cdot10^{-10}$ & $11.56447$ & $80643$ & $1.15369$ & $5.111\cdot10^{-5}$ & $0.2472$\\
$3194$ & $1.9570\cdot10^{-10}$ & $11.56247$ & $104983$ & $1.15367$ & $3.184\cdot10^{-5}$ & $0.2476$\\
$3832$ & $1.3593\cdot10^{-10}$ & $11.56031$ & $136820$ & $1.15366$ & $2.072\cdot10^{-5}$ & $0.2480$\\
$4598$ & $9.4381\cdot10^{-11}$ & $11.55804$ & $178530$ & $1.15365$ & $1.337\cdot10^{-5}$ & $0.2484$\\
$5518$ & $6.5535\cdot10^{-11}$ & $11.55575$ & $233216$ & $1.15364$ & $9.673\cdot10^{-6}$ & $0.2489$\\
$6622$ & $4.5515\cdot10^{-11}$ & $11.55347$ & $304876$ & $1.15364$ & $7.268\cdot10^{-6}$ & $0.2493$\\
$7946$ & $3.1602\cdot10^{-11}$ & $11.55125$ & $398746$ & $1.15364$ & $5.457\cdot10^{-6}$ & $0.2497$\\
$9536$ & $2.1943\cdot10^{-11}$ & $11.54909$ & $521909$ & $1.15364$ & $3.838\cdot10^{-6}$ & $0.2500$\\
$11444$ & $1.5240\cdot10^{-11}$ & $11.54702$ & $683427$ & $1.15363$ & $2.875\cdot10^{-6}$ & $0.2504$\\
$13732$ & $1.0584\cdot10^{-11}$ & $11.54506$ & $895134$ & $1.15363$ & $2.729\cdot10^{-6}$ & $0.2507$\\
$16478$ & $7.3495\cdot10^{-12}$ & $11.54320$ & $1172905$ & $1.15363$ & $2.760\cdot10^{-6}$ & $0.2511$\\
$19774$ & $5.1042\cdot10^{-12}$ & $11.54144$ & $1537464$ & $1.15363$ & $2.961\cdot10^{-6}$ & $0.2514$\\
$23728$ & $3.5445\cdot10^{-12}$ & $11.53979$ & $2015741$ & $1.15363$ & $3.341\cdot10^{-6}$ & $0.2517$\\
$28474$ & $2.4616\cdot10^{-12}$ & $11.53825$ & $2643647$ & $1.15363$ & $3.924\cdot10^{-6}$ & $0.2519$\\
$34168$ & $1.7094\cdot10^{-12}$ & $11.53681$ & $3467724$ & $1.15363$ & $4.774\cdot10^{-6}$ & $0.2522$\\
\bottomrule
\end{tabular}
\caption{The $26$ two-component kernels. The profile $\Delta_i$ is used on $[V_{i+1},V_i]$ with $V_i=\theta(0.055/\Delta_i)^2$, $V_1=\Vs$ and $V_{27}=\Vm$. The column $V_{i+1}$ is rounded to nearest; the exact rational value is used in the computation. The last column gives lower bounds from the original calculation, checked again by Lemma~\ref{lem:cluster-endpoints}.}
\label{tab:cluster-two}
\end{table}

\paragraph{Uniform family.} For $0<V\le7.184375\cdot10^{-12}$ Theorem~\ref{thm:kernels} gives, uniformly in $V$, $p_2\le11.544913$, $s_4\le3.8\cdot10^{-5}$, $\Meff^2\le1.1158$ and $a_1^+I_2\Leak\le7.46\cdot10^{-6}\,V$. The other functionals are bounded by \eqref{eq:cluster-two}.

\begin{certificate}{cluster}{Functionals of the kernels}\label{cert:cluster-functionals}
\certfield{Statement} The bounds of Table~\ref{tab:cluster-legendre} and, for the $26$ profiles, the bounds for $p_2$, $C_4$ and $\Meff^2$ of Table~\ref{tab:cluster-two}.
\certfield{Arithmetic} Exact rational arithmetic for the polynomials; ball arithmetic for $\tailK$ and for the two-component moments.
\certfield{Success} The program asserts that $\int M=1$, $E\mathsf S^2=2\int x^2M$ and $E\mathsf S^4=2\int x^4M+6(\int x^2M)^2$ exactly, that $p_2$ and $C_4$ coincide with the numbers certified in Appendix~\ref{app:kernels}, and that $r_0\le\bref-\cutp-\xi_0$.
\certfield{Used in} Certificate~\ref{cert:cluster-evaluation}.
\end{certificate}

\subsection{Evaluation for all \texorpdfstring{$V$}{V}}\label{app:cluster-evaluation}

The functionals of the kernels are known through upper bounds. These may be inserted in \eqref{eq:cluster-beta}, for the following reason.

\begin{lem}[Monotonicity in the functionals]\label{lem:cluster-monotone}
Fix $V\in(0,\Vo]$ and regard \eqref{eq:cluster-c} and \eqref{eq:cluster-beta}, with \eqref{eq:cluster-moments}, as functions of the eight independent variables $s_1,s_2,s_3,s_4,\tailK,\tailE,\Meff,\Leak\ge0$. Then $c_1^\pm$ and $c_2^\pm$ are nonincreasing in each variable, and so is $\bcl$ where $c_2^+>0$ and $c_2^->0$. Consequently, if $c_2^\pm>0$ holds with upper bounds for the functionals of a kernel, then $c_2^\pm>0$ holds for the kernel, and the value of \eqref{eq:cluster-beta} with these upper bounds is a lower bound for $\bcl(V)$. \status{paper}
\end{lem}

\begin{proof}
The numbers $r>0$, $n_\ell$, $n_A$, $n_{\mathcal D}$ depend only on $V$. So $d_1,\dots,d_4$ are nondecreasing in $\Meff$ and do not depend on the other variables, and they enter $c_1^\pm$, $c_2^\pm$, $c_3^\pm$ with the sign $-$ (in $c_2^\pm$ this uses that $\min(0,\cdot)$ is nondecreasing). The variables $s_1,s_3,s_4,\tailK,\tailE,\Leak$ occur, directly or through $t_3=s_3+6s_1+2\cutp$ and $t_4$, only with coefficients $\le0$. It remains to look at $s_2$, which also occurs in $t_2=s_2+2$ and in $t_4$. Its coefficient is $-2.283874$ in $c_1^+$ and $0.741141-3.681019<0$ in $c_1^-$, and all terms of $c_3^-$ with $s_2$ are nonincreasing. In $c_2^\pm$ the coefficient of the terms written explicitly is $(0.824952-58.839909)V=-58.014957\,V$. The only increasing function of $s_2$ is $c_3^+$, with the coefficient $(23.978665-12.853570)V=11.125095\,V$. It enters $c_2^+$ through $0.006212\min(0,c_3^+)$, which grows with $s_2$ at a rate of at most $0.0692\,V<58.014957\,V$. So $c_2^+$ is decreasing in $s_2$. Finally, in \eqref{eq:cluster-beta} all functionals outside the maximum have coefficients $\le0$, and $(c)_-^2/(4c')$ is nonincreasing in $c$ and in $c'>0$.
\end{proof}

Here are the substitutions used in the proof. In all three cases $s_2$
is replaced by a constant upper bound $s\ge1$ and $\Meff^2$ by a
constant upper bound. In particular, we do \emph{not} assume an
unproved lower bound of $1$ on a kernel moment.
\begin{itemize}
\item For Legendre profiles use Table~\ref{tab:cluster-legendre} in
\eqref{eq:cluster-legendre}, both tail bounds on the full range as
proved above, and the five constant bounds for $\Leak$ from
Certificate~\ref{cert:kernels-legendre-leakage}. The last named bound
is divided by the variable $V$ in \eqref{eq:cluster-beta}.
\item For the $26$ fixed mixtures use the entries $p_2,C_4,\Meff^2$
of Table~\ref{tab:cluster-two} and \eqref{eq:cluster-two} with
$\bref$ replaced in the denominator by $0.1601971605$. For $\Leak/V$
use the last column of Table~\ref{tab:kernels-two} divided by
$0.6303\cdot0.8833$.
\item For the uniform family use the same moment and tail inequalities
with $p_2\le11.544913$, $s_4\le3.8\cdot10^{-5}$ and
$\Meff^2\le1.1158$. Here $\Leak/V\le7.46\cdot10^{-6}/(0.6303\cdot0.8833)$
by Appendix~\ref{app:kernels}.
\end{itemize}
Denote the expressions after these substitutions by bars.

\begin{lem}[Reduction to endpoints]\leavevmode\label{lem:cluster-endpoints}\ignorespaces
For each of these choices $\bar c_2^\pm$ are nonincreasing and
concave in $t=\log V$. On the interval where both are positive,
$\overline{\bcl}$ is concave in $t$. For each of the mixtures and
the uniform family it is also nonincreasing. Thus both endpoints of
each Legendre interval, and just the upper endpoint of each other
interval, suffice to give lower bounds for the original quantities.
\status{paper}
\end{lem}
\begin{proof}
Every nonnegative power $V^\gamma$ is a nonnegative, nondecreasing
convex function of $t$. So is $1/r$ since $r$ is positive, concave
and decreasing. This class is closed under addition, maximum and
products. For products this follows by applying convexity to the
factors and using that their increments have the same sign.
The bounds on $s_j,t_j$, the tails and $d_i$ are in the class, and
so are $(\bar c_1^\pm)_-$, since all terms of $-\bar c_1^\pm$ that
depend on $V$ are in the class. Constants of either sign do not
affect convexity or monotonicity.

Write each $\bar c_2^\pm$ as the minimum of the two branches in
\eqref{eq:cluster-c}. Except for a constant, the negative of either
branch is in the class. Indeed the only possible cancellation is in
the coefficient of $V$ for the plus sign, and for $s\ge1$
\[
 58.839909s-0.824952(s+2)
 >0.006212\bigl(23.978665(s+2)-12.853570s\bigr)>0.
\]
Thus $\bar c_2^\pm$ are nonincreasing and concave. Where they are
positive their reciprocals are in the class. The losses in
\eqref{eq:cluster-beta} are therefore nondecreasing and convex
except possibly for the leakage. For a Legendre profile the latter
is a positive multiple of $\exp(-t)$, still convex, and for every
other profile it is constant. The assertions follow since concavity
bounds a function below by its endpoint chord.
Lemma~\ref{lem:cluster-monotone} transfers the bounds to each actual
kernel. At a shared endpoint this proof works for either indicated
choice, with its own bounds.
\end{proof}

\begin{certificate}{cluster}{Evaluation of the cluster budget}\label{cert:cluster-evaluation}
\certfield{Statement} Theorem~\ref{thm:cluster}(b), Table~\ref{tab:cluster-values}
and the last column of Table~\ref{tab:cluster-two}.
\certfield{Arithmetic} In \file{checks/cluster.py}, use rational numbers
for the exact endpoints of Table~\ref{tab:kernels}, the $26$ numbers
$\theta(0.055/\Delta_i)^2$, and $\theta(0.055/20000)^2$.
For $x\ge0$ use
$2^{-80}(1+\lfloor\sqrt{\lfloor2^{160}x\rfloor}\rfloor)$
as an upper bound on $\sqrt x$. The square root inside the outer floor
is evaluated by integer square root. In \eqref{eq:cluster-n},
\eqref{eq:cluster-x}, the loss in $c_3^-$ and the moment upper bounds,
all occurrences of roots have the required direction. The positive
term in $c_3^+$ uses the exact rational $V$. Evaluate $c_2^\pm$
before dividing by either one.
\certfield{Success} All $37$ evaluations give $c_2^+>1.59479$ and
$c_2^->1.88577$. Lower bounds for $\bcl$ are $0.306118$ for the
Legendre kernels, $0.213828$ for the fixed mixtures and $0.250501$
for the uniform family. This check uses the printed bounds directly.
The separate $360$-cell computations in \id{core} are retained for
comparison. No coverage assertion here depends on their stored endpoints.
\certfield{Used in} Theorem~\ref{thm:cluster}(b).
\end{certificate}

This proves Theorem~\ref{thm:cluster}(b). \qed

\subsection{An exact control of the algebra}\label{app:cluster-lattice}

The regrouping \eqref{eq:cluster-regrouped} and the one-variable formulas were also tested on a discrete analogue in which every identity must hold exactly in rational numbers. This is a control and is not used in the proof.

\begin{certificate}{cluster}{Lattice control of the regrouping}\label{cert:cluster-lattice}
\certfield{Statement} On ten grids $\{j/n\}$ with $16\le n\le50$ all functions are replaced by rational vectors and all integrals by finite sums. For $900$ random instances the difference of the two sides of \eqref{eq:cluster-regrouped} is exactly $0$. The same holds row by row for Table~\ref{tab:cluster-regrouping}, and for the exact formulas \eqref{eq:cluster-mainidentity}, \eqref{eq:cluster-A}, \eqref{eq:cluster-B} and Proposition~\ref{prop:cluster-C} on all instances that satisfy their hypotheses.
\certfield{Arithmetic} Rational numbers only. The instances include single kernels and mixtures, signed and positive kernels, $k=\delta_0$, $M=\delta_0$, and both signs of $\alpha'$.
\certfield{Success} The residual is $0$ in every instance. In negative controls, violating the equation of $p$, the evenness of $k$ or of $M$, or $\int k=1$, and omitting or doubling any single group or any single term of \eqref{eq:cluster-regrouped}, each produced a nonzero residual.
\certfield{Used in} Algebra check for Proposition~\ref{prop:cluster-regrouping} and Sections~\ref{app:cluster-main} and~\ref{app:cluster-coefficients}. The proof does not use it.
\end{certificate}

\providecommand{\grp}[1]{\textsf{#1}}
\providecommand{\gD}{g_{D}}
\providecommand{\Uh}{U_h}
\providecommand{\Qst}{Q^{*}}
\providecommand{\Qg}{\Qst_{\mathrm g}}
\providecommand{\Qe}{\Qst_{\mathrm e}}
\providecommand{\Wa}{W_{\alpha'}}
\providecommand{\nk}{n_k}
\providecommand{\Ce}{C_{\mathrm e}}
\providecommand{\Dq}{\mathsf D}          
\providecommand{\prf}{\mathsf p}         
\providecommand{\EE}{\mathsf E}          
\providecommand{\uM}{\mathsf M}          
\providecommand{\prof}{\mathsf q}        

\section{The gap budget and the excess budget: proofs and certificates}\label{app:gapexcess}

This appendix proves Theorems~\ref{thm:gap} and~\ref{thm:excess}. Sections~\ref{app:gap-conventions}--\ref{app:gap-law} contain the expansions, which hold for all $V\in[0,\Vo]$ and all kernels. Section~\ref{app:gap-large} verifies the pointwise inequalities for $V\in[\Vs,\Vo]$, and Sections~\ref{app:gap-smallV} and~\ref{app:gap-monotone} for $V\in[0,\Vs]$. The passage from the stored approximations to the exact reference functions is the subject of Appendix~\ref{app:transfer}. The last section contains the arithmetic of the assembly.

\subsection{Conventions}\label{app:gap-conventions}

The setting is that of Section~\ref{sec:gapexcess}. The kernel $K=\sum_i\eta_iM_i\conv M_i$ satisfies (K1) and $\int M_i=1$, and lives on $[-2\delta,2\delta]$ with $2\delta\le0.11$. Let $S$ and $Z$ be independent random variables with laws $K$ and $k$, and $T:=S+Z$. They are symmetric, and
\begin{equation}\label{eq:gap-STbounds}
 \abs S\le2\delta\le0.11,\qquad\abs Z<\cutp=0.05,\qquad\abs T<0.16<\bref .
\end{equation}
We write $\EE$ for expectations. Since the laws are symmetric, $(K\conv\varphi)(y)=\EE\varphi(y+S)$, $(k\conv\varphi)(y)=\EE\varphi(y+Z)$ and $(k\conv K\conv\varphi)(y)=\EE\varphi(y+T)$. If $V=0$, then $S=Z=0$, $M=\delta_0$, and $\Kl=\delta_0$. The notation $\varphi_+$, $[\varphi]_+$ means the positive part.

\paragraph{Reference functions.} $W$ is even, vanishes on $(-\bref,\bref)$ and is piecewise $C^2$ elsewhere. $h$, $p$ vanish outside $[\bref,1]$, $Y$ vanishes outside $[\bref,1.2]$, and all three are piecewise $C^2$ inside. We use the values
\begin{equation}\label{eq:gap-values}
\begin{gathered}
 W(\bref)=0.161928485\ldots,\qquad Y(\bref)=-5.895824831\ldots,\qquad p(\bref)=5.282904404\ldots,\\
 h(\bref)=0,\qquad h(1)=\frac1{\aref}=1.595912488\ldots,\qquad p(1)=-\frac1{\aref^2}=-2.546936671\ldots
\end{gathered}
\end{equation}
The last two follow from the equations $\aref h+\phi=1$ and $\aref p+S_hp+h=0$ on $[\bref,1]$ at the point $1$, where $\phi$ and $S_hp$ vanish. The other constants that we need are in Table~\ref{tab:gap-window}; they are certified enclosures, valid for the exact functions by Appendix~\ref{app:transfer}. In the terms where we split off the jump of $W$ in
\eqref{eq:gap-jumpsplit}, its argument lies in
$[-0.16,1.17]\subset(-\bref,1.2)$.
In $N_{KW}(G,G)$ we first use evenness to take a nonnegative difference.
Inside other convolutions, and in the excess expansion, both signs
of the argument are retained.

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
quantity & on & bound & quantity & on & bound\\
\midrule
$\min W'$ & $[\bref,\bref+0.12]$ & $\ge1.943627$ & $\sup\abs{W'}$ & $[\bref,1.11]$ & $\le2.920980$\\
$\max W'$ & $[\bref,\bref+0.12]$ & $\le2.769946$ & $\sup\abs{Y'}$ & $[\bref,1.2]$ & $\le36.368699$\\
$\max W'$ & $[\bref,\bref+0.17]$ & $\le2.913023$ & $\sup\abs{h'}$ & $[\bref,1]$ & $\le3.454309$\\
$\sup\abs{Y'}$ & $[\bref,\bref+0.17]$ & $\le28.695632$ & $\sup\abs{p'}$ & $[\bref,1]$ & $\le24.289079$\\
$\max Y$ & $[\bref,\bref+0.12]$ & $\le-3.146189$ & $\min W,\ \max W$ & $[\bref,1.11]$ & $\ge0.161928$, $\le1.298276$\\
$\min p,\ \max p$ & $[\bref,\bref+0.17]$ & $\ge1.409749$, $\le5.282905$ & $\sup\abs Y$, $\sup\abs p$ & all & $\le5.895825$, $\le5.282905$\\
\bottomrule
\end{tabular}
\caption{Certified constants of the reference functions. In all windows the value at $\bref$ is the limit from the right.}
\label{tab:gap-window}
\end{table}

\begin{lem}\label{lem:gap-signs}
Let $(a_1,\gamma)\in\mathcal B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $0.13434\le\Wa(\bref)\le0.19856$, $\ 1.58009\le\hap(1)\le1.60783$, and
\[
 0\le d_1:=\frac1{a_1}-\hap(1)=\frac\gamma{\aref^2}+\frac{\alpha^2}{\aref^2a_1}\le0.011338 .
\]
\item $KW$ is nonnegative and nondecreasing on $[0,\bref)$.
\item $-\Phi_-\le\gD\le\Phi_+$ on $\R$, with $\Phi_\pm$ from \eqref{eq:gap-Phi}, and $g=0$ on $(-\infty,\bref-2\delta)$.
\item $\int\Kl=\EE\cosh(\lambda S/2)=\sum_i\eta_i\bigl(\int M_i(x)\cosh(\lambda x/2)\dd x\bigr)^2\le1+2\cosh(\lambda\delta)\,\EE S^2$, and $\Phi_-(z)\le\kappa\Lambda(z)\,\EE(\hap)_+(z+S)$ for all $z$.
\end{enumerate}
\status{paper; constants from Table~\ref{tab:gap-window}}
\end{lem}

\begin{proof}
(i) $\Wa(\bref)=W(\bref)-\alpha'Y(\bref)$ and $\hap(1)=1/\aref-\alpha'/\aref^2$ are affine functions of $\alpha'$ on the interval $[-0.004679,\,0.006212]$; insert \eqref{eq:gap-values}. From $a_1=\aref+\alpha$ we get $1/a_1=1/\aref-\alpha/\aref^2+\alpha^2/(\aref^2a_1)$, and $\alpha'=\alpha+\gamma$ gives the formula for $d_1$.

(ii) For $0\le y<\bref$ we have $y+S\in(-\bref,\bref+0.11)$, where $W$ is $0$ to the left of $\bref$ and $W(z)=W(\bref)+\int_{\bref}^zW'$ to the right. Hence $KW(y)=W(\bref)P(S\ge\bref-y)+\int_{\bref}^{\bref+0.11}W'(z)P(S\ge z-y)\dd z$. Here $W(\bref)>0$, $W'>0$ on the interval, and both probabilities are nondecreasing in $y$. This uses $K\ge0$.

(iii) By \eqref{eq:identity-gDformula}, $\gD(z)=\int\Lambda(\frac{z+r}2)\Kl(z-r)\Dt(r)\dd r$. Since $\Lambda>0$ and $\Kl\ge0$, the pointwise bounds \eqref{eq:gap-pointwise} can be inserted. The support of $g$ was determined in Section~\ref{app:identity-hypotheses}.

(iv) In $\iint M_i(\frac v2-s)M_i(\frac v2+s)\cosh(\lambda s)\dd s\dd v$ substitute $x=\frac v2-s$, $x'=\frac v2+s$, which has Jacobian $1$. We obtain $\iint M_i(x)M_i(x')\cosh(\frac\lambda2(x'-x))\dd x\dd x'$, and because $M_i$ is even this is $(\int M_i\cosh(\lambda x/2))^2$, and it is also $\iint M_i(x)M_i(x')\cosh(\frac\lambda2(x+x'))\dd x\dd x'=\int M_i\conv M_i(v)\cosh(\lambda v/2)\dd v$. Now sum over $i$. As $\lambda\abs S/2\le\lambda\delta$, we have $\cosh(\lambda S/2)\le1+\frac{\lambda^2}8S^2\cosh(\lambda\delta)$, and $\lambda=4$. For the last claim, $\Lambda(\frac{z+r}2)\le\Lambda(z)\ee^{\lambda\abs{z-r}/2}$ and $\ee^{\lambda\abs{z-r}/2}\Kl(z-r)\le\kappa K(z-r)$ by (K1).
\end{proof}

\subsection{The gap expansion}\label{app:gap-expansion}

Let $w^c_{\alpha'}=w_c-\alpha'y_c$ and $h^c_{\alpha'}$ be as in \eqref{eq:gap-cont}. On $(-\bref,1.2]$ and on $\R$, respectively,
\begin{equation}\label{eq:gap-jumpsplit}
 \Wa=w^c_{\alpha'}+\Wa(\bref)\one_{[\bref,\infty)},\qquad \hap=h^c_{\alpha'}-\hap(1)\one_{(1,\infty)} .
\end{equation}
The function $h^c_{\alpha'}$ is continuous except for the possible jump $\alpha'p(\bref)$ at $\bref$, and $w^c_{\alpha'}$ is continuous.

\begin{lem}[Exact form]\leavevmode\label{lem:gap-exact}\ignorespaces
Let $\Psi_k$ be the sum of the first two lines of \eqref{eq:gap-n}, and for $x\ge0$ let
\begin{equation}\label{eq:gap-cf}
 c_f(x):=\sum_i\eta_i\int\Lambda(s)f_i(s)f_i(s+x)\dd s .
\end{equation}
Then, with $\beta_x$ from Section~\ref{sec:gap-integrand} and $L^{(i)}_x$ from \eqref{eq:gap-L},
\begin{equation}\label{eq:gap-exact}
\begin{aligned}
 \Egap=\int_{(0,\bref)}\Bigl[&\Psi_k(x)+\sum_i\eta_i\ip{L_x^{(i)}}{F_i}+\Wa(\bref)\int\beta_x\Dt-\hap(1)\int_{1-x}^1\gD\\
 &+a_1(k\conv\gD)(x)+c_f(x)\Bigr]\dd G(x)-\tfrac12N_{KW}(G,G)+\ip g{G\ac G}.
\end{aligned}
\end{equation}
\status{paper}
\end{lem}

\begin{proof}
Start from Lemma~\ref{lem:identity-forms}(i) and insert $g=\gD+\alpha'KY$ and $R_G=G\ac\hap-\gamma k\conv\hap+G\ac\Dt+a_1k\conv G+G\ac G$. A term that carries the factor $\gamma$ is written as an integral over $x$ with $\gamma=\int\dd G$.

\emph{Terms without $\Dt$.} The first four terms of Lemma~\ref{lem:identity-forms}(i) and $-\gamma\ip q\hap$ give the first line of \eqref{eq:gap-n}. Next, $\ip{KY}{G\ac\hap}=\int(KY\ac\hap)(x)\dd G(x)$, and $\ip{KY}{k\conv\hap}=\iint KY(z)\hap(z-\xi)\dd k(\xi)\dd z=(k\conv(KY\ac\hap))(0)$ since $k$ is even. Finally $\ip{KY}{k\conv G}=\int k\conv KY\dd G$. This is the second line.

\emph{Terms with $\gD$ that are quadratic in $\Dt$ or contain $k$.} Because $M_i$ is even, $\int\gD(y-x)\Dt(y)\dd y=\sum_i\eta_i\iint M_i(y-x-s)\Lambda(s)f_i(s)\Dt(y)\dd s\dd y=c_f(x)$; this is $\ip{\gD}{G\ac\Dt}=\int c_f\dd G$. Moreover $\ip{\gD}{a_1k\conv G}=a_1\int k\conv\gD\dd G$.

\emph{Terms linear in $\Dt$.} What is left is
\begin{align*}
 \int\Bigl[&-(KW\conv\Dt)(x)+\ip{K_2W}\Dt+\alpha'\Bigl(\int KY(y-x)\Dt(y)\dd y-\ip{k\conv KY}{\Dt}\Bigr)\\
 &+\ip{\gD}{\hap(\cdot+x)-k\conv\hap}\Bigr]\dd G(x).
\end{align*}
In the support of $\Dt$, for $0\le x<\bref$, the arguments of $W$ and $Y$ in $KW(y-x)$, $KY(y-x)$, $K_2W(y)$, $k\conv KY(y)$ are larger than $\bref-\bref-0.11>-\bref$, so that $-W+\alpha'Y=-\Wa$ with $\Wa=0$ on $(-\bref,\bref)$. Write $K=\sum\eta_iM_i\conv M_i$ and move one factor $M_i$ to $\Dt$. Similarly $\ip{\gD}\xi=\sum_i\eta_i\ip{\Lambda f_i}{M_i\conv\xi}$. The bracket is $\sum_i\eta_i\int f_i(s)B^{(i)}_x(s)\dd s$ with
\begin{align*}
 B^{(i)}_x(s)={}&-(M_i\conv\Wa)(s-x)+(k\conv M_i\conv\Wa)(s)\\
 &+\Lambda(s)\bigl[(M_i\conv\hap)(s+x)-(k\conv M_i\conv\hap)(s)\bigr]\\
 ={}&-(M_i\conv\Wa)(s-x)+(M_i\conv\Wa)(s)+\sqrt{\Lambda(s)}\,\Xi_i(s)\\
 &+\Lambda(s)\bigl[(M_i\conv\hap)(s+x)-(M_i\conv\hap)(s)\bigr].
\end{align*}
Insert \eqref{eq:gap-jumpsplit} in the second expression. The remaining parts, including the possible jump of
$h^c_{\alpha'}$ at $\bref$, and $\sqrt\Lambda\,\Xi_i$ give $\sqrt\Lambda L^{(i)}_x$. The jump of $\Wa$ gives, after moving $M_i$ back and summing over $i$,
\[
 -\Wa(\bref)\int\Dt(r)\bigl[(K\conv\one_{[\bref,\infty)})(r-x)-(K\conv\one_{[\bref,\infty)})(r)\bigr]\dd r=\Wa(\bref)\int\beta_x\Dt,
\]
because $(K\conv\one_{[\bref,\infty)})(r)=P(S\le r-\bref)$. The jump of $\hap$ at $1$ gives
\[
 -\hap(1)\int\gD(z)\bigl[\one_{(1,\infty)}(z+x)-\one_{(1,\infty)}(z)\bigr]\dd z=-\hap(1)\int_{1-x}^1\gD .
\]
The remaining terms $-\frac12N_{KW}(G,G)$ and $\ip g{G\ac G}$ are unchanged.
\end{proof}

\begin{prop}\label{prop:gap-expansion}
Statement \textup{(i)} of Theorem~\ref{thm:gap} holds:
$\Egap\ge\int[\nk(x)+\sum_i\eta_i\ip{L_x^{(i)}}{F_i}]\dd G(x)-\gamma\norm{\fL}^2$.
\status{paper}
\end{prop}

\begin{proof}
We bound the six terms of \eqref{eq:gap-exact} that are not in $\Psi_k$ or in the coupling.

\emph{Step 1.} $\Wa(\bref)>0$, $\beta_x\ge0$ and $\Dt\ge-\hap$ on $[\bref,1]$, $\Dt=\hap=0$ elsewhere. So $\Wa(\bref)\int\beta_x\Dt\ge-\Wa(\bref)\int\beta_x\hap$.

\emph{Step 2.} $\hap(1)>0$ and $\gD\le\Phi_+$ by Lemma~\ref{lem:gap-signs}(iii). So $-\hap(1)\int_{1-x}^1\gD\ge-\hap(1)\int_{1-x}^1\Phi_+$.

\emph{Step 3.} $\gD\ge-\Phi_-$ and $k\ge0$, so $a_1(k\conv\gD)(x)\ge-a_1(k\conv\Phi_-)(x)$.

\emph{Step 4.} $\Lambda(s)=\ee^{-\lambda x/2}\sqrt{\Lambda(s)\Lambda(s+x)}$. By the Cauchy--Schwarz inequality $\abs{c_f(x)}\le\ee^{-\lambda x/2}\sum_i\eta_i\norm{F_i}^2\le\norm{\fL}^2$, and $\int c_f\dd G\ge-\gamma\norm{\fL}^2$.

\emph{Step 5.} For $x,y\in(0,\bref)$ we have $\abs{y-x}\le\max(x,y)$. As $KW$ is even, nonnegative and nondecreasing on $[0,\bref)$, $KW(y-x)\le KW(\max(x,y))\le KW(x)+KW(y)$. Hence $-\frac12N_{KW}(G,G)\ge-\gamma\int KW\dd G$.

\emph{Step 6.} $\ip g{G\ac G}=\iint g(y-x)\dd G(x)\dd G(y)$, and $g=0$ on $(-\infty,\cutp]$. For $0<x<y$ we have $0<y-x<y$ and $g(y-x)\ge-[\Phi_--\alpha'KY]_+(y-x)\ge-m_y$. Hence $\ip g{G\ac G}\ge-\gamma\int m_y\dd G(y)$.

The bounds of steps 1, 2, 3, 5, 6 form the last line of \eqref{eq:gap-n}, and step 4 gives $-\gamma\norm{\fL}^2$.
\end{proof}

\subsection{The excess expansion}\label{app:gap-excess}

\begin{prop}\label{prop:gap-excexpansion}
Statement \textup{(i)} of Theorem~\ref{thm:excess} holds:
$\Eexc+a_1\int k\conv y\dd e\ge\int[\Ce(t)+\sum_i\eta_i\ip{E_t^{(i)}}{F_i}]\dd e(t)-0.00107\norm{\fL}^2$.
\status{paper}
\end{prop}

\begin{proof}
\emph{(a) The exact form.} By \eqref{eq:identity-Egap} and Lemma~\ref{lem:identity-forms}(ii), the left side is
\begin{equation}\label{eq:gap-excexact}
\begin{aligned}
 &\Bigl\langle C-KW\conv\Dt+\alpha'S^T_{\Dt}(KY)+S_u^T\gD+\frac1{\mref}\int\Dt,\ e\Bigr\rangle\\
 &\qquad{}+\ip{G\conv(g-KW)}e-\tfrac12N_{KW}(e,e)+\ip g{e\ac e},
\end{aligned}
\end{equation}
with $C$ from \eqref{eq:gap-C}. We expand the terms with $\Dt$ at $t\in[\bref,1]$. First, $(KW\conv\Dt)(t)=\sum\eta_i\int(M_i\conv W)(t-s)f_i(s)\dd s$, and $S^T_{\Dt}(KY)(t)=\int\Dt(r)[KY(t-r)+KY(r-t)]\dd r=\sum\eta_i\int f_i(s)[(M_i\conv Y)(t-s)+(M_i\conv Y)(s-t)]\dd s$. Since $\int M_i=1$, $\int\Dt=\sum_i\eta_i\int f_i$; this is the place where the normalization $\int M_i=+1$ of each component is used. With $u=\hap+\Dt$,
\[
 S_{\hap}^T\gD(t)=\int\gD(z)[\hap(t-z)+\hap(t+z)]\dd z=\sum_i\eta_i\!\int\!\Lambda f_i(s)\bigl[(M_i\conv\hap)(t-s)+(M_i\conv\hap)(t+s)\bigr]\dd s .
\]
Together these are $\sum\eta_i\ip{E_t^{(i)}}{F_i}$, with $E_t^{(i)}$ from \eqref{eq:gap-Et}. The last term is $S_{\Dt}^T\gD(t)=\int\gD(z)[\Dt(t-z)+\Dt(t+z)]\dd z=\varrho_f(t)+c_f(t)$ with $c_f$ from \eqref{eq:gap-cf} and
\[
 \varrho_f(t):=\sum_i\eta_i\int\Lambda(s)f_i(s)f_i(t-s)\dd s .
\]

\emph{(b) The quadratic terms.} As in step 4 above, $\abs{c_f(t)}\le\ee^{-\lambda t/2}\norm{\fL}^2\le\ee^{-2\bref}\norm{\fL}^2$. In $\varrho_f$ both $s$ and $t-s$ lie in $[\bref-\delta,1+\delta]$. So $\varrho_f(t)=0$ if $t<2\bref-2\delta$. Moreover $\Lambda(s)=\sqrt{\Lambda(s)\Lambda(t-s)}\,\ee^{\lambda(s-t/2)}$; symmetrizing in $s\leftrightarrow t-s$ replaces the exponential by $\cosh(\lambda(s-t/2))$, and $\abs{s-\frac t2}\le\frac t2-\bref+\delta$. This proves \eqref{eq:gap-cubic}. Since $2\bref-2\delta\ge0.21039>0.2$, the second bound is integrated only over $[0.2,1]$, where $e$ has mass at most $e_2$, and it is largest at $t=1$, $\delta=0.055$. Hence
\[
 \int(c_f+\varrho_f)\dd e\ge-\bigl[\ee^{-2\bref}e_0+\cosh(4(\tfrac12-\bref+0.055))e_2\bigr]\norm{\fL}^2 .
\]
Here $\ee^{-2\bref}\le0.725863$ and the hyperbolic cosine is at most $2.528634$, and the bracket is at most $4.28645\cdot10^{-4}+6.10033\cdot10^{-4}\le1.03868\cdot10^{-3}<0.00107$.

\emph{(c) The interaction with $G$.} $\ip{G\conv(g-KW)}e=\iint(g-KW)(t-x)\dd G(x)\dd e(t)$ with $t-x\in(t-\bref,t)$, and $g\ge-[\Phi_--\alpha'KY]_+$. So this term is at least
$-\gamma\int\bigl(\sup_{(t-\bref,t)}KW+\sup_{(t-\bref,t)}[\Phi_--\alpha'KY]_+\bigr)\dd e(t)$.

\emph{(d) The interaction of $e$ with itself.} Two points of $[\bref,1]$ have distance at most $1-\bref$. So $-\frac12N_{KW}(e,e)\ge-\frac12\mass e\sup_{[0,1]}KW\,\int\dd e$, and $\mass e\le e_0$. (The supremum is nonnegative because $KW(0)=0$.) In $\ip g{e\ac e}=\iint g(t'-t)\dd e(t)\dd e(t')$ only pairs with $t'-t\ge\bref-2\delta$ matter; then $t'\ge2\bref-2\delta>0.2$, and $e([0.2,1])\le e_2$. So this term is at least $-e_2\sup_{[\bref-2\delta,1]}[\Phi_--\alpha'KY]_+\int\dd e$.

The terms of (c) and (d) are those subtracted in \eqref{eq:gap-Ce}.
\end{proof}

\begin{rem}
The functions $x\mapsto L^{(i)}_x$, $[0,\bref]\to L^2(I_\delta)$, and $t\mapsto E_t^{(i)}$, $[\bref,1]\to L^2(I_\delta)$, are continuous, because translation is continuous in $L^2$ on bounded functions with compact support. They are bounded, and so are $\nk$ and $\Ce$. This includes $V=0$, with $M=\delta_0$. For translations of a
noncompact factor we may first cut it off beyond the bounded window
being used. The suprema in \eqref{eq:gap-Ce} over $(t-\bref,t)$
are lower semicontinuous in $t$, since a strict superlevel set
is a union of open intervals. The function $m_x$ is nondecreasing.
All these terms are therefore Borel even at $V=0$.
Hence Lemma~\ref{lem:coercivity-shares} can be applied as in Section~\ref{sec:gap-results}.
\end{rem}

\subsection{The worst cluster laws}\label{app:gap-law}

\begin{proof}[Proof of Lemma~\ref{lem:gap-law}]
Put $\varphi(z)=z^{-2}-1/(2V)$. A probability measure $\nu$ on $(0,\cutp)$ belongs to $\mathcal N_V$ if and only if $\int\varphi\dd\nu\le0$. The listed measures belong to $\mathcal N_V$: for the point masses $\varphi(z)\le0$, for the two-point measures $\int\varphi=0$. We show that every $\nu\in\mathcal N_V$ is an average of listed measures; then a supporting affine functional gives the lower bound by
the infimum over the list.

Let $A_1=(0,\sqrt{2V})$, $A_2=[\sqrt{2V},\cutp)$, $a=\int_{A_1}\varphi\dd\nu\ge0$ and $\beta=\int_{A_2}\abs\varphi\dd\nu\ge a$. If $a=0$, then $\nu(A_1)=0$ and $\nu=\int\delta_z\dd\nu(z)$ is an average of point masses. Let $a>0$; then $\beta>0$. Write $\nu=\rho_1+\rho_2+(1-\frac a\beta)\nu|_{A_2}$ with $\rho_1=\nu|_{A_1}$, $\rho_2=\frac a\beta\nu|_{A_2}$. The last part is an integral of point masses $\delta_z$, $z\in A_2$. For $z_1\in A_1$, $z_2\in A_2$ let
\[
 \nu_{z_1,z_2}=\frac{\abs{\varphi(z_2)}\,\delta_{z_1}+\varphi(z_1)\,\delta_{z_2}}{\varphi(z_1)+\abs{\varphi(z_2)}},\qquad
 \dd\pi(z_1,z_2)=\frac{\varphi(z_1)+\abs{\varphi(z_2)}}a\dd\rho_1(z_1)\dd\rho_2(z_2).
\]
Each $\nu_{z_1,z_2}$ is on the list (it is $\delta_{\sqrt{2V}}$ if $z_2=\sqrt{2V}$). Since $\int\varphi\dd\rho_1=a=\int\abs\varphi\dd\rho_2$, we get $\int\nu_{z_1,z_2}\dd\pi=\rho_1+\rho_2$. So $\nu$ is an average of listed measures, and the total weight is $\nu((0,\cutp))=1$. It remains to justify the concavity argument at this barycentre.
Both integrals in the statement exist for each law by the inverse
second moment assumption. Let $\ell$ be a continuous affine supporting
minorant of $q$ at $\int B\dd\nu$. Such a minorant exists by the
supporting hyperplane theorem for a continuous convex function on
the whole space. For the quadratic cost one can simply use its tangent
there. On every law in the decomposition the functional
$\int A-\ell(\int B)$, with both integrals against that law,
is at least $\Psi$, hence at least the infimum over the list.
The affine functional averages exactly to $\Psi(\nu)$, since the
moment bound justifies Fubini, including Bochner integration for $B$.
This proves the lemma without a boundedness hypothesis on difference
quotients at the origin.
\end{proof}

For the application to $\nk(x)-\gamma\Qg(L_x^{(i)})$, translations
of each bounded factor over the windows in use are uniformly bounded
in $L^2$. Thus the difference quotients in \eqref{eq:gap-Q} are at
worst $O(z^{-2})$ in the appropriate norm. In fact
Lemma~\ref{lem:gap-Xi} below contains a term of order $z^{-1/2}$
from the ends of the Legendre profiles. The proof of the budget uses
the moment bound directly and does not require the extremal reduction.

\subsection{The regime \texorpdfstring{$\Vs\le V\le\Vo$}{Vs <= V <= V0}}\label{app:gap-large}

Here the kernel is one of the five Legendre kernels, $M(x)=\delta^{-1}\prf(x/\delta)$ with a fixed even polynomial $\prf$ on $[-1,1]$, $\int\prf=1$, and $\delta=\Delta\sqrt{V/\theta}$ with the shape parameter $\Delta$ of Table~\ref{tab:kernels}. The function $K(u)=\delta^{-1}(\prf\conv\prf)(u/\delta)$ is Lipschitz, and so are $\Kl$ and
\begin{equation}\label{eq:gap-Ktilde}
 \widetilde K(u):=\ee^{-\lambda u/2}\Kl(u),\qquad\text{for which}\qquad
 \int\Lambda\bigl(\tfrac{z+r}2\bigr)\Kl(z-r)\varphi(r)\dd r=\Lambda(z)\,(\widetilde K\conv\varphi)(z).
\end{equation}

\paragraph{1. The integrand in terms of the size-biased law.}
Let $\Psi_5:=KW\ac\hap$ and $\Psi_6:=KY\ac\hap$. Then $-\ip q\hap=(k\conv\Psi_5)(0)-\Psi_5(0)$, and \eqref{eq:gap-Q} gives $\nk(x)=n_0(x)+2V\int N_x(z)\dd\nu(z)$ with
\begin{align}
 n_0(x):={}&\osc(K\conv(1-\U))(x)-\alpha'KW(x)-\alpha'\osc(KW\conv p)(x)+\alpha'\osc\Psi_6(x)+a_1\alpha'KY(x)\notag\\
 &-\Wa(\bref)\int\beta_x\hap-\hap(1)\int_{1-x}^1\Phi_+-a_1\Phi_-(x)-\gamma m_x,\label{eq:gap-large-n0}\\
 N_x(z):={}&-a_1\Dq^{KW}_x(z)+\Dq^{\Psi_5}_0(z)-\alpha'\Dq^{\Psi_6}_0(z)+a_1\alpha'\Dq^{KY}_x(z)-a_1\Dq^{\Phi_-}_x(z).\label{eq:gap-large-N}
\end{align}
The terms $-\alpha KW-\gamma KW$ have been combined to $-\alpha'KW$. All functions in \eqref{eq:gap-large-N} are $C^1$ with Lipschitz derivative, because $K$ and $\widetilde K$ are Lipschitz and the reference functions are piecewise $C^2$ with jumps. For such $\Phi$,
\begin{equation}\label{eq:gap-Qint}
 \Dq^\Phi_y(z)=\frac12\int_{-1}^1(1-\abs s)\,\Phi''(y+sz)\dd s .
\end{equation}

\paragraph{2. Dependence on $(a_1,\gamma)$.}
The box $\mathcal B$ is covered by $20$ rectangles $[a',a'']\times[\gamma',\gamma'']$: the bands $[0.621922,0.6262]$ and $[0.6262,0.6283965]$ of $a_1$ with $0\le\gamma\le0.004416$, and the eight equal parts of $[0.6283965,0.630288]$ with $0\le\gamma\le\frac{81}{128}-a'$; each is halved in $\gamma$. Fix a rectangle and $x$. In $\hap(1)\int_{1-x}^1\Phi_+$ write $1/a_1-\hap=d_1+(\hap(1)-\hap)$. The coefficient $\hap(1)\int_{1-x}^1\Lambda\,\widetilde K\conv\one_{[\bref,1]}$ of $d_1$ is nonnegative, so $d_1$ may be replaced by its maximum over the rectangle. Then $n_0+\gamma m_x$ becomes a polynomial of degree two in $(a_1,\gamma)$ with $\alpha'=a_1+\gamma-\aref$. The products are $\alpha'^2$, with coefficient
\[
 c_2=\osc(KY\ac p)(x)+Y(\bref)\int\beta_xp+\aref^{-2}\int_{1-x}^1\Lambda\,\widetilde K\conv[(p(1)-p)\one_{[\bref,1]}],
\]
and $a_1\alpha'$, with coefficient $c_{11}=KY(x)-\Lambda(x)(\widetilde K\conv p)(x)$. For a polynomial $P$ of degree two on a rectangle with sides $\Delta_1,\Delta_2$,
\begin{equation}\label{eq:gap-vertex}
 P\ \ge\ \min_{\text{vertices}}P-\tfrac18\bigl[(\partial_1^2P)_+\Delta_1^2+(\partial_2^2P)_+\Delta_2^2\bigr].
\end{equation}
(Apply $P\ge\min(\text{end values})-\frac18(P'')_+\Delta^2$ first in one variable and then in the other.) Here $\partial_\gamma^2P=2c_2$ and $\partial_{a_1}^2P=2(c_2+c_{11})$.

\paragraph{3. The law.}
By \eqref{eq:gap-Qint}, for $x$ in a cell $[x_1,x_2]$ and all $z\in(0,\cutp)$, $\Dq_x^\Phi(z)$ lies between half the infimum and half the supremum of $\Phi''$ on $[x_1-\cutp,x_2+\cutp]$. With interval arithmetic for the coefficients this gives a number $\underline N$ with $N_x(z)\ge\underline N$. As $\nu$ is a probability measure,
\begin{equation}\label{eq:gap-lawbound}
 2V\int N_x\dd\nu\ \ge\ 2V\min(0,\underline N).
\end{equation}

\paragraph{4. The term $m_x$.}
If $x\le\bref-2\delta$, then $m_x=0$. Otherwise, by Lemma~\ref{lem:gap-signs}, for $x\le x_2$,
\begin{equation}\label{eq:gap-mx}
\begin{gathered}
 m_x\le\Lambda(x_2+\delta)\,\sigma_\lambda\,\sup_{[\bref,\,x_2+2\delta]}\bigl(h+\abs{\alpha'p}\bigr)+\abs{\alpha'}\sup_{[\bref,\,x_2+2\delta]}\abs Y,\\
 \sigma_\lambda:=\bigl(1+\norm\prf_1(\cosh\tfrac{\lambda\delta}2-1)\bigr)^2\ge\int\Kl .
\end{gathered}
\end{equation}

\paragraph{5. Interpolation in $\delta$.}
The interval of $\delta$ that belongs to the range of $V$ is covered by cells $[\delta_j,\delta_{j+1}]$ with $\delta_{j+1}\le1.05\,\delta_j$.

\begin{lem}[Interpolation]\label{lem:gap-interpolation}
Fix $x$, $(a_1,\gamma)$, a number $V_1>0$ and $\nu\in\mathcal N_{V_1}$. For $\delta\in[\delta_j,\delta_{j+1}]$ let $f(\delta)$ be the number $n_0(x)+\gamma m_x+2V_1\int N_x\dd\nu$ formed with the kernel of half-width $\delta$. Then $f$ is $C^1$ with Lipschitz derivative and
\[
 f(\delta)\ge\min\{f(\delta_j),f(\delta_{j+1})\}-\tfrac18(\delta_{j+1}-\delta_j)^2\sup\abs{f''} .
\]
Every term $T$ of $n_0+\gamma m_x$ after cancellation of $m_x$ contributes $\sup\abs{\partial_\delta^2T}$ to the bound of $\sup\abs{f''}$, and every term $c\,\Dq_y^{T}$ of $N_x$ contributes $2\abs c\sup\abs{\partial_\delta^2T}$, the supremum taken over $[y-\cutp,y+\cutp]$. Suppose $T(y)=\int G_\beta(v)\Phi(y-\delta v)\dd v$,
$\beta=\lambda\delta$, where $G_\beta$ and its first two
$\beta$ derivatives are supported on $[-2,2]$ and uniformly
Lipschitz in $v$, and $G_\beta$ is twice continuously differentiable in
$\beta$. For $\Phi$ piecewise $C^2$ with jumps $J_p$ and jumps $j_p$ of the derivative one has almost everywhere
\begin{equation}\label{eq:gap-D2}
\begin{aligned}
 \abs{\partial_\delta^2T}\le{}&\lambda^2\norm{\partial_\beta^2G}_1\sup\abs\Phi+2\lambda\Bigl(\norm{v\partial_\beta G}_1\sup\abs{\Phi'}+\sum_p\frac{\abs{J_p}}\delta\sup\abs{v\partial_\beta G}\Bigr)\\
 &+\norm{v^2G}_1\sup\abs{\Phi''}+\sum_p\frac{\abs{j_p}}\delta\sup\abs{v^2G}+\sum_p\frac{\abs{J_p}}{\delta^2}\sup\abs{(v^2G)'},
\end{aligned}
\end{equation}
where the suprema of $\Phi$ and the sums extend over $[y-2\delta,y+2\delta]$.
\status{paper}
\end{lem}

\begin{proof}
Put $D=\mathop{\rm ess\,sup}\abs{f''}$. Then $f''\le D$
almost everywhere, so $f(\delta)-D\delta^2/2$ lies above its chord.
The error is at most
$D(\delta-\delta_j)(\delta_{j+1}-\delta)/2$. In the law terms $V_1$ and $\nu$ are fixed, $\abs{\partial_\delta^2\Dq_y^T(z)}\le2\sup\abs{\partial_\delta^2T}/z^2$, and $2V_1\int z^{-2}\dd\nu\le1$. For \eqref{eq:gap-D2} differentiate under the integral: $\partial_\delta^2T=\int[\lambda^2\partial_\beta^2G\,\Phi-2\lambda v\,\partial_\beta G\,\Phi'+v^2G\,\Phi''](y-\delta v)\dd v$, where $\Phi'$ and $\Phi''$ are distributions. A point mass at $p$ in $\Phi'$ or $\Phi''$ gives the value of the kernel at $v=(y-p)/\delta$ divided by $\delta$. A derivative of a point mass in $\Phi''$ gives the derivative of $v^2G$ there, divided by $\delta^2$.

For a direct justification, subtract the jumps times step functions
and the derivative jumps times $(\,\cdot-p)_+$. The remainder has
Lipschitz derivative, so the two differentiations above hold in the
weak sense with bounded second derivative. For a step, integrate the
kernel up to $(y-p)/\delta$ and use the ordinary first derivative
and the almost everywhere second derivative of that primitive.
For a ramp, its first derivative gives the step calculation.
The extensions by zero of the kernels are Lipschitz, including at the
ends of their support. Indeed the tilted kernel and its first two
parameter derivatives are convolutions of bounded, compactly supported
functions of bounded variation with uniformly bounded variation on
$0\le\beta\le0.23$. Use the $L^1$ translation bound for either
factor and the sup norm of the other. The ordinary kernel has the same
property. This also proves the claimed regularity at a knot.
Finally the bounds for a term with the second difference quotient
and for both its first and weak second derivatives are at most a
constant times $z^{-2}$ on the cell. Integrate first in $\delta$ and
use Fubini with $2V_1\int z^{-2}\dd\nu\le1$. This gives the Lipschitz
derivative for the integral, even when $\nu$ charges a point of
nondifferentiability of an integrand.
\end{proof}

The lemma is applied with $V_1=V$ and the given law $\nu$. At the grid values $\delta_j$ the bounds of paragraphs 2 and 3 hold for every $\nu\in\mathcal N_V$, so that for all $V$ with $\delta\in[\delta_j,\delta_{j+1}]$
\begin{equation}\label{eq:gap-large-nlow}
 \nk(x)\ \ge\ \min_{l=j,j+1}n_0^{\mathrm{low}}(\delta_l)+2V_{j+1}\min\bigl(0,\min_{l=j,j+1}\underline N(\delta_l)\bigr)-\frac{(\delta_{j+1}-\delta_j)^2}8D_2-\gamma''\,\overline m-10^{-12},
\end{equation}
with $V_{j+1}=\theta(\delta_{j+1}/\Delta)^2$, $D_2$ the bound of the lemma, and $\overline m$ from \eqref{eq:gap-mx}. For the terms with $K$ the kernel is $G=\prf\conv\prf$ and does not depend on $\beta$. For those with $\widetilde K$ it is the family $G_\beta(v)=\ee^{-\beta v/2}\int\prf(\frac v2-s)\prf(\frac v2+s)\cosh(\beta s)\dd s$; the factor $\Lambda$ in \eqref{eq:gap-Ktilde} does not depend on $\delta$. The number $10^{-12}$ covers the difference between exact and stored reference functions (Theorem~\ref{thm:transfer-large}).

\paragraph{6. The couplings.}
Let $\Qst$ be the cost for a share $(r,r_1,r_2)$. For an interval $I\supset[\bref,1]$ write $\Qst_I(L)=\Qst(L\one_I)$.

\begin{lem}\label{lem:gap-domain}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item $\sqrt{\Qst}$ is a norm on $L^2$ and $\sqrt{\Qst(L)}\le\norm L/(2\sqrt r)$.
\item If $[\bref,1]\subset I\subset I'$, then $\Qst_I(L)\le\Qst_{I'}(L)$ for every $L\in L^2(I')$.
\end{enumerate}
\status{paper}
\end{lem}

\begin{proof}
(i) By \eqref{eq:coercivity-Qstar}, $\Qst(L)$ is a positive definite quadratic form in $L$, and it is at most $\norm L^2/(4r)$. (ii) $\omega_1,\omega_2$ vanish outside $[\bref,1]$, so the numbers $c_i$ are the same for $I$ and $I'$, while $\norm{L-c_1\omega_1-c_2\omega_2}^2$ does not decrease.
\end{proof}

Let $L^0_x$ be the function $L_x-\Xi$ of \eqref{eq:gap-L}; it is affine in $\alpha'$. For $\delta\in[\delta_j,\delta_{j+1}]$ and $x$ in a cell with end points $x_1,x_2$, let $\underline x$ be the nearer end point. Formula \eqref{eq:gap-L} makes sense for $s$ in the larger interval $I_{\delta_{j+1}}$. By Lemma~\ref{lem:gap-domain}, with norms in $L^2(I_{\delta_{j+1}})$ for the differences of the first term,
\begin{equation}\label{eq:gap-large-Q}
 \sqrt{\Qg(L_x)}\le\sqrt{\Qg\bigl(L^0_{\underline x}(\delta_{j+1})\bigr)}+\frac1{2\sqrt r}\Bigl[\tfrac12(x_2-x_1)\,\ell_x+(\delta_{j+1}-\delta_j)\,\ell_\delta+\norm\Xi\Bigr],
\end{equation}
where $\ell_x$, $\ell_\delta$ are Lipschitz constants of $L^0$ in $x$ and $\delta$. The first term is the norm of an affine function, equivalently
the square root of a nonnegative convex quadratic polynomial in $\alpha'$, so its maximum over an interval of $\alpha'$ is attained at an end point. Its coefficients are the numbers $\norm A^2$, $\ip AB$, $\norm B^2$, $\ip A{\omega_l}$, $\ip B{\omega_l}$ for $L^0_{\underline x}=A+\alpha'B$; they are computed at the $82$ nodes.

\begin{lem}[Lipschitz constants]\label{lem:gap-lipschitz}
Let $n_-:=\norm{\Lambda^{-1/2}}$, $n_+:=\norm{\Lambda^{1/2}}$ in $L^2(I_{\delta_{j+1}})$, $s_o:=\sup\abs{W'}+\abs{\alpha'}\sup\abs{Y'}$ and $s_i:=\sup\abs{h'}+\abs{\alpha'}\sup\abs{p'}$. For $\delta\in[\delta_j,\delta_{j+1}]$ one may take
\begin{align*}
 \ell_x&=\norm\prf_1(s_on_-+s_in_+)+\abs{\alpha'}p(\bref)\Lambda(\bref+\delta_{j+1})^{1/2}\delta_j^{-1/2}\norm\prf_2,\\
 \ell_\delta&=2\norm{v\prf}_1(s_on_-+s_in_+)+2\abs{\alpha'}p(\bref)\Lambda(\bref+\delta_{j+1})^{1/2}\delta_j^{-1/2}\norm{v\prf}_2 .
\end{align*}
For $E_t$ the corresponding constants are
\[
 \ell_t=\norm\prf_1(s_on_-+2s_in_+)+\delta_j^{-1/2}\norm\prf_2J_*,\qquad
 \ell_\delta^{\mathrm e}=\norm{v\prf}_1(s_on_-+2s_in_+)+\delta_j^{-1/2}\norm{v\prf}_2J_* .
\]
Here $J_*$ is the sum, over the jumps of $W$ at $\pm\bref$, of $\alpha'Y$ at $\bref$, of $\hap$ at $\bref$ and at $1$, for each of the shifted functions in \eqref{eq:gap-Et}, of the size of the jump times the maximum of the weight $\Lambda^{\mp1/2}$ over the part of $I_{\delta_{j+1}}$ within distance $\delta_{j+1}$ of the jump.
\status{paper}
\end{lem}

\begin{proof}
The derivative of $x\mapsto(M\conv\varphi)(s\mp x)$ is $\mp M\conv\varphi'$, where $\varphi'$ is the sum of the piecewise derivative and of point masses at the jumps. For the piecewise part use $\norm{\Lambda^{\mp1/2}(M\conv\varphi')}\le\norm M_1\sup\abs{\varphi'}n_\mp$ and $\norm M_1=\norm\prf_1$; for a jump $J$ at $p$ use $\norm{M(\cdot-p)}_2=\delta^{-1/2}\norm\prf_2$ and the largest weight on its support. In $L^0_x$ only $h^c_{\alpha'}$ jumps, at $\bref$. In $\delta$, $\partial_\delta(M\conv\varphi)(s)=-\int v\prf(v)\varphi'(s-\delta v)\dd v$, and the same estimates hold with $v\prf$; there are two terms, shifted and unshifted, which gives the factor $2$. In $E_t$, for fixed $s$ at most one of $Y(t-s)$ and $Y(s-t)$ is different from $0$ near the point in question, so that $Y'$ counts once, while $\hap$ occurs twice. (The program counts $Y'$ twice; this makes its constants larger.)
\end{proof}

\begin{lem}[Effect of the cluster width]\leavevmode\label{lem:gap-Xi}\ignorespaces
For every $\nu\in\mathcal N_V$, $\ \norm\Xi_{L^2(I_\delta)}\le2V\bigl(A+B\,(2V)^{-1/4}\bigr)$ with
\begin{align*}
 A&=\tfrac12\ee^{\lambda\cutp/2}\Bigl[\ee^{\lambda\delta/2}\norm\prf_1(N_o+N_i)+\delta^{-1/2}\norm\prf_2\,\Sigma_1+\delta^{-3/2}\norm{\prf'}_2\,\Sigma_0\Bigr],\qquad
 B=\sqrt{\tfrac23}\,\frac{\abs{\prf(1)}}\delta\,\Sigma_0,\\
 N_o&=\norm{\Lambda^{-1/2}W''}_{L^2[\bref,1.17]}+\abs{\alpha'}\norm{\Lambda^{-1/2}Y''}_{L^2[\bref,1.17]}\le15.2291+170.0395\,\abs{\alpha'},\\
 N_i&=\norm{\Lambda^{1/2}h''}_{L^2[\bref,1]}+\abs{\alpha'}\norm{\Lambda^{1/2}p''}_{L^2[\bref,1]}\le3.3682+35.2591\,\abs{\alpha'} .
\end{align*}
$\Sigma_0$ is the sum of the jumps and $\Sigma_1$ the sum of the jumps of the first derivative of $\Wa$ and $\hap$, in absolute value, each multiplied by the maximum of $\Lambda^{-1/2}$ (for $\Wa$) or $\Lambda^{1/2}$ (for $\hap$) over the points of $I_\delta$ within distance $\delta+\cutp$ of the jump. The jumps are $\Wa(\bref)$ at $\bref$, $\alpha'p(\bref)$ at $\bref$ and $\hap(1)$ at $1$. The first derivatives jump at the following points, by at most
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
 & at $\bref$ & at $2\bref$ & at $1-\bref$\\
\midrule
$\Wa'$ & $1.943628+17.715991\,\abs{\alpha'}$ & $1.365228\,\abs{\alpha'}$ & $0.412422+13.699915\,\abs{\alpha'}$\\
$\hap'$ & $3.062510+18.974682\,\abs{\alpha'}$ & $0$ & $13.455223\,\abs{\alpha'}$\\
\bottomrule
\end{tabular}
\end{center}
The left derivative of $\hap$ at $1$ is $0$.
\status{paper}
\end{lem}

\begin{proof}
By \eqref{eq:gap-Q}, $\Xi(s)=2V\int\bigl[\Lambda(s)^{-1/2}\Dq_s^{M\conv\Wa}(z)-\Lambda(s)^{1/2}\Dq_s^{M\conv\hap}(z)\bigr]\dd\nu(z)$. By Minkowski's inequality it suffices to bound the $L^2$ norm in $s$ of each term, for fixed $z\in(0,\cutp)$. Formula \eqref{eq:gap-Qint} holds with $\Phi''$ a measure. For $\Phi=M\conv\varphi$,
\[
 \Phi''=M\conv\varphi''_{\mathrm{pc}}+\sum_pj_pM(\cdot-p)+\sum_pJ_pM'(\cdot-p),
\]
where $\varphi''_{\mathrm{pc}}$ is the piecewise second derivative, and $M'$ consists of the density $\delta^{-2}\prf'(\cdot/\delta)$ and the point masses $\pm\delta^{-1}\prf(1)$ at $\mp\delta$. The factor $\frac12(1-\abs{s'})$ has integral $\frac12$, and a shift by $s'z$ changes the weight at most by the factor $\ee^{\lambda\cutp/2}$; in the first term the convolution with $M$ costs another factor $\ee^{\lambda\delta/2}\norm\prf_1$. The terms with a jump at $p$ vanish at $s+s'z$ if $\abs{s-p}>\delta+\cutp$, and only $s\in I_\delta$ matters; so the weight is at most the maximum in the definition of $\Sigma_0,\Sigma_1$, and for these terms the factor $\ee^{\lambda\cutp/2}$ is not even needed. Further $\norm{M(\cdot-p)}_2=\delta^{-1/2}\norm\prf_2$ and $\norm{\delta^{-2}\prf'(\cdot/\delta)}_2=\delta^{-3/2}\norm{\prf'}_2$. This gives $A$. A point mass $a\delta_{p'}$ in $\Phi''$ contributes $\frac a{2z}(1-\abs{s-p'}/z)_+$ to $\Dq_s^\Phi(z)$, whose $L^2$ norm is $\abs a/\sqrt{6z}$. There are two point masses for every jump, and $2/\sqrt6=\sqrt{2/3}$. Finally $\int z^{-1/2}\dd\nu\le(\int z^{-2}\dd\nu)^{1/4}\le(2V)^{-1/4}$ by Jensen's inequality. The jumps at $-\bref$ and at $1+\bref$ are not reached, because $s\pm(\delta+\cutp)$ lies between $\bref-2\delta-\cutp>0$ and $1+2\delta+\cutp\le1.16<1+\bref$ for $s\in I_\delta$.
\end{proof}

\paragraph{Use on a whole cell.}
Lemmas~\ref{lem:gap-interpolation} and~\ref{lem:gap-Xi} are used for all $\delta\in[\delta_j,\delta_{j+1}]$ at once. The bound of Lemma~\ref{lem:gap-Xi} is $2VA+(2V)^{3/4}B$. The half-width $\delta$ occurs in it in the negative powers $\delta^{-1/2}$, $\delta^{-3/2}$, $\delta^{-1}$, which are largest at $\delta_j$, in the exponent $\lambda\delta/2$, and in the sets over which the maxima of the weights are taken, which grow with $\delta$. The bound is nondecreasing in $V$ and in the sizes of the jumps. The program therefore takes $\delta=\delta_j$ in the three negative powers, $\delta=\delta_{j+1}$ everywhere else, also in $I_\delta$ and in the distance $\delta+\cutp$, further $V=V_{j+1}$, and for $\abs{\alpha'}$ its maximum over the rectangle. It bounds the three jumps by the triangle inequality: $W(\bref)+\abs{\alpha'Y(\bref)}$, $\abs{\alpha'}p(\bref)$ and $1/\aref+\abs{\alpha'}/\aref^2$. In \eqref{eq:gap-D2} the denominators are formed with $\delta_j$ and the windows with $\delta_{j+1}$, and in \eqref{eq:gap-mx} one takes $\delta=\delta_{j+1}$.

\paragraph{7. The excess.}
For each grid value of $\delta$, $C(t)$ is a quadratic polynomial in $\alpha'$ with leading coefficient $(K\conv S_p^TY)(t)$. The interval $[0.621922-\aref,\frac{81}{128}-\aref]$ of $\alpha'$ is divided into eight equal parts; on each part $C(t)$ is at least the smaller of its end values minus $\frac14(K\conv S_p^TY)_+(\Delta\alpha')^2$, and $\gamma\le\min(0.004416,\alpha'-0.621922+\aref)$. Lemma~\ref{lem:gap-interpolation} is used for the three functions in \eqref{eq:gap-C}. The four costs in \eqref{eq:gap-Ce} are bounded by means of $K\ge0$, $\int K=1$ and \eqref{eq:gap-mx}; the multiplier of $e_2$ is at most $3.29336$. The couplings are treated as in \eqref{eq:gap-large-Q}, without $\Xi$.

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}lccccc@{}}
\toprule
 & A & B & C & G43 & G80c\\
\midrule
$\norm\prf_1$ & $1.02437$ & $1.03845$ & $1.04814$ & $1.05861$ & $1.06196$\\
$\norm{v\prf}_1$ & $0.149421$ & $0.129096$ & $0.102488$ & $0.0524967$ & $0.0296099$\\
$\norm\prf_2$ & $1.28185$ & $1.41972$ & $1.63157$ & $2.34936$ & $3.17263$\\
$\norm{\prf'}_2$ & $5.12255$ & $6.85370$ & $10.3863$ & $30.9457$ & $76.1791$\\
$\norm{v\prf}_2$ & $0.165635$ & $0.151614$ & $0.132919$ & $0.0928002$ & $0.0685964$\\
$\abs{\prf(1)}$ & $0.0580165$ & $0.0133772$ & $0.0241245$ & $0.00467456$ & $0.000958971$\\
$\sigma_\lambda$, $\lambda\delta\le0.23$ & $1.01362$ & $1.01381$ & $1.01394$ & $1.01408$ & $1.01412$\\
\midrule
$G=\prf\conv\prf$:\quad $\int v^2G$ & $0.0573162$ & $0.0402368$ & $0.0235985$ & $0.00569222$ & $0.00163077$\\
$\sup v^2G$ & $0.0731392$ & $0.0595444$ & $0.0451359$ & $0.0218251$ & $0.0120015$\\
$\sup\abs{(v^2G)'}$ & $0.342090$ & $0.342952$ & $0.343395$ & $0.343868$ & $0.344122$\\
\midrule
$G_\beta$, $\beta\le0.23$:\quad $\norm{\partial_\beta^2G}_1$ & $0.0374122$ & $0.0265171$ & $0.0155703$ & $0.00380972$ & $0.00112514$\\
$\norm{v\partial_\beta G}_1$ & $0.0374556$ & $0.0264279$ & $0.0155454$ & $0.00382138$ & $0.00113568$\\
$\sup\abs{v\partial_\beta G}$ & $0.0470040$ & $0.0381207$ & $0.0287725$ & $0.0138202$ & $0.00757791$\\
$\norm{v^2G}_1$ & $0.0731807$ & $0.0515762$ & $0.0304286$ & $0.00752903$ & $0.00225361$\\
$\sup v^2G$ & $0.0920886$ & $0.0749823$ & $0.0568275$ & $0.0274739$ & $0.0151057$\\
$\sup\abs{(v^2G)'}$ & $0.441306$ & $0.440480$ & $0.438851$ & $0.435993$ & $0.434859$\\
\bottomrule
\end{tabular}
\caption{Upper bounds for the constants of the Legendre profiles $\prf$ on $[-1,1]$ used in Section~\ref{app:gap-large}.}
\label{tab:gap-unit}
\end{table}

\begin{certificate}{gap-excess-large}{Gap and excess integrands for $V\in[\Vs,\Vo]$}\label{cert:gapexcess-large}
\certfield{Statement} Let $V\in[\Vs,\Vo]$, let $M$ be the Legendre kernel of Table~\ref{tab:kernels} for $V$ (at a common end point of two ranges, either of them), let $(a_1,\gamma)\in\mathcal B$, and let $k$ be any even probability measure on $(-\cutp,\cutp)$ with $\int z^2\dd k=2V$. Then
\begin{align*}
 &\nk(x)\ge8.5318\cdot10^{-4},\quad \gamma\,\Qg(L_x)\le0.58779\,\nk(x)&&(0.02\le x<\bref),\\
 &\gamma\,\Qg(L_x)-\nk(x)\le4.4696\cdot10^{-4}&&(0<x\le0.02),\\
 &\Ce(t)\ge0.081493,\quad e_0\,\Qe(E_t)\le0.14622\,\Ce(t)&&(\bref\le t\le1).
\end{align*}
The bounds for each kernel are in Table~\ref{tab:gap-results}.
\certfield{Arithmetic} Grid values of $\delta$ are rational with denominator $10^6$. There are $5+7+17+14+32=75$ of them, forming $4+6+16+13+31=70$ closed cells; the first and the last grid value of each kernel are rounded outward, so that the cells cover the range of $V$. All cells of $x$ ($81$ cells: length $0.002$ on $[0,0.16]$ and $[0.16,\bref]$), of $t$ ($140$ cells: $[\bref,0.162]$, length $0.002$ up to $0.30$, length $0.01$ up to $1$), of $(a_1,\gamma)$ and of $\alpha'$ are closed, and their coverage is checked with exact rationals. The reference functions are replaced by piecewise polynomials with rational break points; the kernels are exact. Convolutions and scalar products of such functions are computed exactly piece by piece in ball arithmetic with $400$ bits, the exponential in \eqref{eq:gap-Ktilde} is replaced by a Taylor polynomial of degree $34$. Every lower bound is lowered by $10^{-12}$ and every value of $\sqrt{\Qst}$ is raised by $10^{-12}$, which covers the truncation of the series and the passage to the exact functions (Theorem~\ref{thm:transfer-large}).
\certfield{Success} There are $113\,400$ triples ($\delta$-cell, rectangle, $x$-cell) and $78\,400$ triples ($\delta$-cell, $\alpha'$-interval, $t$-cell). For every triple of the first kind with $x\ge0.02$ the lower bound \eqref{eq:gap-large-nlow} is positive, and for every triple of the second kind the lower bound of $\Ce$ is positive; the program prints the number of failures, which must be $0$, and the extreme values per kernel. The worst ratio for the gap is $0.5877880$ (rounded up), for kernel A, $\delta\in[0.050278,0.052791]$, $x\in[0.02,0.022]$, $a_1\in[0.6262,0.6283965]$, $\gamma\in[0.002208,0.004416]$. There \eqref{eq:gap-large-nlow} is at least $8.5739\cdot10^{-4}$, composed of $n_0^{\mathrm{low}}\ge1.01572\cdot10^{-3}$, a law term $\ge-1.25813\cdot10^{-4}$ and an interpolation term $\le3.2527\cdot10^{-5}$; the upper bound of $\Qg$ is $0.114123$, with $\norm\Xi\le0.026875$, $\ell_x\le10.151$, $\ell_\delta\le2.9598$. With more digits, the four terms on the right of \eqref{eq:gap-large-Q} are at most $0.1155041$, $0.0507547$, $0.0371892$ and $0.1343719$. The last one comes from Lemma~\ref{lem:gap-Xi}, used as described after its proof with $\abs{\alpha'}\le0.0062118$ and $V_{j+1}\le1.5034935\cdot10^{-5}$: there $\Sigma_0\le3.20342$, $\Sigma_1\le11.4434$, $A\le852.974$ and $B\le3.018141$. The largest $C_0$ occurs for the same kernel, $\delta$-cell and rectangle and $x\in[0.004,0.006]$. The largest excess ratio occurs for G80c, $\delta\in[0.053085,0.054999]$, $t\in[\bref,0.162]$ and the lowest interval of $\alpha'$.
\certfield{Used in} Theorem~\ref{thm:gap}(ii), (iii) and Theorem~\ref{thm:excess}(ii) for $V\in[\Vs,\Vo]$.
\end{certificate}

\subsection{The regime \texorpdfstring{$0\le V\le\Vs$}{0 <= V <= Vs}: comparison with \texorpdfstring{$V=0$}{V=0}}\label{app:gap-smallV}

Recall $\Vs=\theta(0.055/358)^2\le2.2422444\cdot10^{-8}$. Now the kernel is any mixture $(\eta_i,M_i)$ with the following properties; $M_i$ may also be $\delta_0$.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.2em]
\item[\textup{(H0)}] $M_i$ is even, vanishes outside $[-\delta,\delta]$, $\delta\le0.055$, $\int M_i=1$; (K1) holds; and $s_S^2:=\EE S^2\le11.6\,V/\theta$.
\item $A_1:=\int\abs{M_i}\le1.08$.
\item $A_2:=\int\abs{x}\abs{M_i(x)}\dd x\le7\cdot10^{-4}$.
\item $B_3:=\int x^2\abs{M_i(x)}\dd x\le3\cdot10^{-6}$.
\end{enumerate}
These are conditions (K1), (K2) and \eqref{eq:kernels-H}. Nothing else about the kernel is used. For $V=0$ and $M=\delta_0$ they hold with $A_1=1$, $A_2=B_3=s_S=0$.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\begin{lem}\label{lem:gap-moments}
For real $\Delta\ge358$ and $\delta\le0.055$, the kernels \eqref{eq:kernels-two} satisfy conditions \textup{(H1)--(H3)}. In fact, for each of the two components one has
\[
 \int\abs{M_i}\le1.0767,\qquad\int\abs x\abs{M_i}\le6.36\cdot10^{-4},\qquad\int x^2\abs{M_i}\le2.89\cdot10^{-6}.
\]
\status{paper + \eqref{eq:kernels-Cj}, checked in \file{checks/band.py}}
\end{lem}

\begin{proof}
Use the notation of \eqref{eq:kernels-r}--\eqref{eq:kernels-two}
and put $c=\Delta\ge358$. \emph{First component.}
The window is $(1-t^2)^3_+$ with $t=2x/c$. Since
$0\le1-(1-t^2)^3_+\le3t^2$ on the entire real line and
$\int\mathsf m=\prof(0)=1$, \eqref{eq:kernels-Cj} gives
\[
 Z_1\ge1-12\mathsf C_2/c^2\ge0.99856,\qquad
 \int\abs x^j\abs{M_1(x)}\dd x\le
 \frac{\mathsf C_j}{0.99856}\left(\frac{0.055}c\right)^j .
\]
For $j=0,1,2$ these upper bounds are at most $1.058$,
$3.73\cdot10^{-4}$ and $3.62\cdot10^{-7}$, respectively.
This uses the stronger moments already needed in Appendix~\ref{app:kernels},
so the separate moment computation in part (c) below is a cross-check.

\emph{Second component.} $\uM_2\ge0$, so $\int\abs{\uM_2}=1$. Since $(1-t^2)^2\ge1-2t^2$ and $\int\mathsf j=1$, and $\abs{\int_c^\infty x^{-2}\cos x\dd x}\le2c^{-2}$ by one integration by parts,
\[
 Z_2\ge1-\frac2{c^2}\int_{-c}^c\frac{1-\cos x}\pi\dd x-\frac2\pi\int_c^\infty\frac{1-\cos x}{x^2}\dd x\ge1-\frac{6c+8}{\pi c^2}\ge0.99464 .
\]
Next $\int\abs x\uM_2\le\frac2{\pi Z_2}\int_0^c\frac{1-\cos x}x\dd x\le\frac2{\pi Z_2}\bigl(0.584+\log c+\frac1c\bigr)$.
Here the two alternating sums at $20$ used in Appendix~\ref{app:kernels},
with $-\log20+2/20^2$ included, have sum less than $0.583444$.
Also
\[
 \int x^2\uM_2=\frac2{\pi Z_2}\int_0^c(1-\cos x)\Bigl(1-\frac{x^2}{c^2}\Bigr)^2\dd x\le\frac2{\pi Z_2}\Bigl(\frac{8c}{15}+\frac{3.1}c\Bigr),
\]
by two integrations by parts, since the total variation of the derivative
of $(1-t^2)^2$ on $[0,1]$ is $16/(3\sqrt3)<3.1$. After multiplication by $0.055/c$ and $(0.055/c)^2$ both bounds are decreasing functions of $c$ for $c\ge358$, and at $c=358$ they are at most $6.36\cdot10^{-4}$ and $2.89\cdot10^{-6}$.
\end{proof}

\paragraph{1. Perturbation of expectations.}

\begin{lem}[Perturbation]\label{lem:gap-perturbation}\leavevmode
\begin{enumerate}[beginpenalty=10000,label=\textup{(\roman*)}]
\item Let $X$ be symmetric with $\EE X^2=s^2$ and let $\xi>0$. Then $P(X\ge\xi)\le\min(\frac12,\frac{s^2}{2\xi^2})$ and $\EE(X-\xi)_+\le\min(\frac s2,\frac{s^2}{8\xi})$.
\item Let $\varphi$ be piecewise $C^2$ on an interval that contains $y+\supp X$, with jumps $J_l$ and jumps $j_l$ of the first derivative. Then
\[
 \abs{\EE\varphi(y+X)-\varphi(y)}\le\tfrac12s^2\sup\abs{\varphi''}+\tfrac s2\sum_l\abs{j_l}+\tfrac12\sum_l\abs{J_l},
\]
where at a jump $\varphi(y)$ is understood as the mean of the one-sided limits.
At every jump assume that any value used in the expectation is between
the one-sided limits. Isolated changes outside these limits would
require a separate term for any atoms of the law.
\end{enumerate}
\status{paper}
\end{lem}

\begin{proof}
(i) By symmetry $P(X\ge\xi)=\frac12P(\abs X\ge\xi)$; Chebyshev. For $x>0$, $(x-\xi)_+\le x^2/(4\xi)$ and $(x-\xi)_+\le x$; take the expectation over $X>0$, where $\EE X_+^2=s^2/2$ and $\EE X_+\le s/2$. (ii) Subtract from $\varphi$ the functions $j_l(\cdot-y_l)_+$ and the step functions; the rest is $C^1$ with second derivative $\varphi''$, and its error is at most $\frac12s^2\sup\abs{\varphi''}$ because $\EE X=0$. For $(\cdot-y_l)_+$ the error is $\EE(X-\abs{y-y_l})_+\le s/2$. For a step it is at most $\frac12$.
\end{proof}

We apply the lemma to $X=S$ and $X=T$, with
\begin{equation}\label{eq:gap-sSsT}
\begin{gathered}
 s_S^2\le11.6\,\frac{\Vs}\theta\le2.737899\cdot10^{-7},\qquad s_T^2=s_S^2+2V,\\
 s_S\le5.23250\cdot10^{-4},\qquad s_T\le5.64478\cdot10^{-4},
\end{gathered}
\end{equation}
and write, for $X\in\{S,T\}$ and $\xi>0$, $P_X(\xi):=\min(\frac12,\frac{s_X^2}{2\xi^2})$, $R_X(\xi):=\min(\frac{s_X}2,\frac{s_X^2}{8\xi})$. For a function $\varphi$ with the constants of Table~\ref{tab:gap-c2} let
\[
 \epsilon(\varphi;s,s'):=\tfrac12(s^2+s'^2)\sup\abs{\varphi''}+\tfrac12(s+s')\sum\abs{j_l}.
\]

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{\quad}llll@{}}
\toprule
$\varphi$ & window & $\sup\abs{\varphi''}$ & $\sum\abs{j_l}$ & $\varphi$ & window & $\sup\abs{\varphi''}$ & $\sum\abs{j_l}$\\
\midrule
$\Uh$ & $[-0.11,\bref+0.11]$ & $8.35920$ & $0$ & $\Uh$ & $[\bref-0.11,1.11]$ & $8.11135$ & $0.258424$\\
$W\conv p$ & $[-0.11,\bref+0.11]$ & $33.49683$ & $0.855453$ & $\zeta$ & $[\bref-0.11,1.11]$ & $82.83283$ & $9.852252$\\
$Y\ac h$ & $[-0.16,\bref+0.11]$ & $65.04010$ & $0$ & $S_p^TY$ & $[\bref-0.11,1.11]$ & $230.05697$ & $46.163372$\\
$Y\ac p$ & $[-0.16,\bref+0.11]$ & $191.53303$ & $31.147079$ & $w_c$ & $(-\infty,1.16]$ & $12.94500$ & $2.356050$\\
$W\ac h$ & $[-0.16,0.16]$ & $8.35920$ & $0$ & $y_c$ & $(-\infty,1.16]$ & $152.08937$ & $32.781134$\\
$W\ac p$ & $[-0.16,0.16]$ & $33.49683$ & $0.855453$ & $h_c$ & $\R$ & $8.79791$ & $3.062510$\\
 & & & & $p_c$ & $\R$ & $92.62644$ & $32.429905$\\
\bottomrule
\end{tabular}
\caption{Second derivatives and jumps of the first derivative. The functions are continuous on the windows shown, except $p_c$, which jumps by $p(\bref)$ at $\bref$. The functions $w_c$, $y_c$ are needed only for arguments up to $1+2\delta+\cutp\le1.16$; the jumps of $w_c'$ and $y_c'$ at $1+\bref=1.1601\ldots$ lie outside this window and are not counted. An entry $0$ in the columns $\sum\abs{j_l}$ means that the function is $C^1$; the stored approximation has jumps below $1.1\cdot10^{-30}$, which are included in the computation.}
\label{tab:gap-c2}
\end{table}

The entries of the table were computed for the stored approximations. Theorem~\ref{thm:transfer-small} shows that the propositions below hold for the exact functions with these constants, if the numbers $\epsilon_n,\epsilon_C,\epsilon_L,\epsilon_E$ are increased by less than $2\cdot10^{-15}$. This increase is contained in the numerical bounds that we state for them.

\paragraph{2. The gap integrand.}

\begin{prop}\label{prop:gap-smallV-n}
Let $0\le V\le\Vs$ and let the kernel satisfy \textup{(H0)--(H3)}. For $0<x<\bref$ and $\xi:=\bref-x$,
\[
 \nk(x)\ge n^0(x)-J(\xi)-\epsilon_n,
\]
where $n^0$ is the function \eqref{eq:gap-n0},
\begin{equation}\label{eq:gap-Jcost}
\begin{aligned}
 J(\xi):={}&a_1\bigl[\Wa(\bref)P_T+l_1R_T\bigr]+a_1\kappa\Lambda(\bref)\ee^{\lambda\cutp}\bigl[\alpha'_+P_*P_T+l_2R_T\bigr]\\
 &+\gamma\bigl[W(\bref)P_S+l_3R_S\bigr]+\gamma\bigl[(\kappa\Lambda(\bref)\alpha'_+P_*+\alpha'_+Y_*)P_S+\kappa\Lambda(\bref)l_2R_S\bigr]
\end{aligned}
\end{equation}
with $P_T=P_T(\xi)$ etc., $l_1=2.913023+28.695632\abs{\alpha'}$, $l_2=3.454309$, $l_3=2.769946$, $P_*=5.282905$, $Y_*=5.895825$, and
\begin{equation}\label{eq:gap-epsn}
\begin{aligned}
 \epsilon_n:={}&\epsilon(\Uh;s_S,s_S)+\abs{\alpha'}\epsilon(W\conv p;s_S,s_S)+\epsilon(W\ac h;s_T,s_S)+\abs{\alpha'}\epsilon(W\ac p;s_T,s_S)\\
 &+\abs{\alpha'}\bigl[\epsilon(Y\ac h;s_S,s_T)+\abs{\alpha'}\epsilon(Y\ac p;s_S,s_T)\bigr]\\
 &+\Wa(\bref)\bigl[(\sup\abs{h'}+\abs{\alpha'}\sup\abs{p'})s_S^2+\abs{\alpha'}p(\bref)s_S\bigr]\\
 &+\hap(1)\bigl[2\cosh(\lambda\delta)\,X_0\,s_S^2+\tfrac12\kappa X_*s_S^2+\tfrac12\kappa\Lambda(1)d_1s_S\bigr]\ \le\ 2.66\cdot10^{-5} .
\end{aligned}
\end{equation}
Here $h'$ and $p'$ are taken on the smooth pieces. With $\phi_*:=\sup_{[0.72,1]}\abs{1/a_1-\hap}$,
\begin{gather*}
 X_0:=d_1\int_{1-\bref}^1\Lambda,\qquad
 X_*:=\ee^{\lambda\delta}\Lambda(1)\Bigl[\bigl(\tfrac{\lambda^2}4\bref+4\lambda\bigr)\phi_*+2\sup_{[0.72,1]}\abs{h'}+2\abs{\alpha'}\sup_{[0.72,1]}\abs{p'}\Bigr].
\end{gather*}
\status{paper; constants from Tables~\ref{tab:gap-window}, \ref{tab:gap-c2}}
\end{prop}

\begin{proof}
\emph{(a) Regrouping.} From $\U=\aref W+\Uh$ and $KW(0)=0$, the terms with $KW$ in the first two lines of \eqref{eq:gap-n} are
\[
\begin{aligned}
 &\osc(K\conv(1-\U))(x)-\alpha KW(x)+a_1q(x)+a_1\alpha'(k\conv KY)(x)\\
 &\qquad=\osc(K\conv(1-\Uh))(x)-a_1\EE\,\Wa(x+T),
\end{aligned}
\]
because the coefficients of $KW(x)$ add up to $-\aref-\alpha+a_1=0$. This regrouping matters: a separate bound of $a_1q$ would lose a fixed amount near $x=\bref$. The other terms of \eqref{eq:gap-n} are expectations of fixed functions as well:
\begin{align*}
 &-\alpha'\osc(KW\conv p)(x)=-\alpha'\bigl[\EE(W\conv p)(x+S)-\EE(W\conv p)(S)\bigr],\\
 &-\ip q\hap=\EE(W\ac\hap)(T)-\EE(W\ac\hap)(S),\\
 &\alpha'\bigl[(KY\ac\hap)(x)-(k\conv(KY\ac\hap))(0)\bigr]=\alpha'\bigl[\EE(Y\ac\hap)(x+S)-\EE(Y\ac\hap)(T)\bigr],\\
 &-\Wa(\bref)\int\beta_x\hap=-\Wa(\bref)\,\EE H_x(S),\qquad H_x(s):=\int_{\bref+s}^{\bref+s+x}\hap,\\
 &-\hap(1)\int_{1-x}^1\Phi_+=-\hap(1)\int\Kl(v)\ee^{\lambda v/2}X_x(v)\dd v,\\
 &\qquad X_x(v):=\int_{[1-x-v,\,1-v]\cap[\bref,1]}\Lambda(r)\Bigl(\frac1{a_1}-\hap(r)\Bigr)\dd r .
\end{align*}
For the last one substitute $v=z-r$ and use $\Lambda(\frac{z+r}2)=\Lambda(r)\ee^{\lambda v/2}$. If $S=Z=0$, these expressions have the sum $n^0(x)$: the expectations $\EE\Wa(x+T)$ and all terms with $\Phi_-$, $\gamma KW$, $m_x$ vanish for $x<\bref$, and $\hap=\hap(1)$ on $[1-\bref,1]$, because $h(r)=1/\aref$ and $p(r)=-1/\aref^2$ there.

\emph{(b) Smooth differences.} Lemma~\ref{lem:gap-perturbation} applied to $\Uh$, $W\conv p$, $W\ac\hap$, $Y\ac\hap$ gives the first five terms of \eqref{eq:gap-epsn}; each of them compares two expectations with their values at $x$ and $0$. These expectations use continuous correlations, so the convention
at a jump in Lemma~\ref{lem:gap-perturbation} is immaterial. The
discontinuous terms are estimated separately in part (d), with
the event of equality included. The function $H_x$ is continuous,
and off its break points $H_x'(s)=\hap(\bref+s+x)-\hap(\bref+s)$, $\abs{H_x''}\le2(\sup\abs{h'}+\abs{\alpha'}\sup\abs{p'})$, and $H_x'$ jumps by at most $\abs{\alpha'}p(\bref)$ at $s=0$ and at $s=-x$. This is the sixth term.

\emph{(c) The jump at $1$.} Since $\Kl$ is even, $\ee^{\lambda v/2}X_x(v)$ may be replaced by its even part $X^{\mathrm s}(v)$. Let $\vartheta(r):=\Lambda(r)(1/a_1-\hap(r))$, so that $\vartheta=\Lambda d_1\ge0$ on $[1-\bref,1]$. For $0<v\le0.11$ we have $X_x(v)=\int_{1-x-v}^{1-v}\vartheta$, for $-x\le v<0$ we have $X_x(v)=\int_{1-x-v}^1\vartheta$, and $X_x(v)=0$ for $v<-x$. Therefore $X_x'$ jumps by $-\vartheta(1)=-\Lambda(1)d_1$ at $0$ and by $+\Lambda(1)d_1$ at $-x$, and elsewhere $\abs{X_x}\le\bref\Lambda(1)\phi_*$, $\abs{X_x'}\le2\Lambda(1)\phi_*$, $\abs{X_x''}\le2\sup\abs{\vartheta'}$, where all arguments are larger than $1-\bref-0.11>0.72$. So $X^{\mathrm s}$ is even, its derivative has a nonpositive jump at $0$ and jumps at $\pm x$ of size at most $\frac12\Lambda(1)d_1$, and $\abs{(X^{\mathrm s})''}\le X_*$ otherwise. It follows that
\[
 X^{\mathrm s}(v)\le X^{\mathrm s}(0)+\tfrac12X_*v^2+\tfrac12\Lambda(1)d_1\abs v .
\]
Integrate against $\Kl\ge0$ and use $\int\Kl\le1+2\cosh(\lambda\delta)s_S^2$ (Lemma~\ref{lem:gap-signs}), $\int\Kl v^2\le\kappa s_S^2$, $\int\Kl\abs v\le\kappa s_S$ (by (K1)) and $X^{\mathrm s}(0)=d_1\int_{1-x}^1\Lambda\le X_0$. This is the last line of \eqref{eq:gap-epsn}.

\emph{(d) Terms that see the jump at $\bref$.} For $\abs{T}<0.16$ the point $x+T$ lies in $(-\bref,\bref+0.16)$, and there $\Wa(y)\le[\Wa(\bref)+l_1(y-\bref)]\one_{y\ge\bref}$. So $a_1\EE\Wa(x+T)\le a_1[\Wa(\bref)P(T\ge\xi)+l_1\EE(T-\xi)_+]$, the first bracket in \eqref{eq:gap-Jcost}. Next, by Lemma~\ref{lem:gap-signs}(iv), $\Phi_-(y)\le\kappa\Lambda(y)\EE(\hap)_+(y+S)$, and $\Lambda(x+Z)\le\Lambda(\bref)\ee^{\lambda\cutp}$, so that $a_1(k\conv\Phi_-)(x)\le a_1\kappa\Lambda(\bref)\ee^{\lambda\cutp}\EE(\hap)_+(x+T)$. On $[\bref,\bref+0.17]$ one has $0<p\le P_*$ and $h(y)\le l_2(y-\bref)$, hence $(\hap)_+(y)\le\alpha'_+P_*+l_2(y-\bref)$. This is the second bracket. The third bracket bounds $\gamma KW(x)=\gamma\EE W(x+S)$. Finally, for $z\le x$, $\Phi_-(z)-\alpha'KY(z)\le\kappa\Lambda(\bref)\EE(\hap)_+(z+S)+\alpha'_+\EE\abs{Y(z+S)}$, since $-Y_*\le Y<0$ on $[\bref,\bref+0.12]$. Use the increasing majorants $\one_{z+S\ge\bref}$ and
$(z+S-\bref)_+$ as for the preceding terms. Thus the bound obtained
with $z=x$ also bounds $m_x$. This is the fourth bracket.

The numerical bound of $\epsilon_n$ holds over $\mathcal B$ at $V=\Vs$, $\delta=0.055$. The calculation and the extension to smaller values are given in Section~\ref{app:gap-monotone}.
\end{proof}

The function $J$ is large only close to $\bref$: $J(0)\le0.0644$, $J(0.001)\le0.0204$ and $J(0.005)\le8.30\cdot10^{-4}$. This does no harm, since $n^0(x)$ tends to about $0.09$ as $x\to\bref$ (for $\alpha'=\gamma=0$ the limit is $0.09466674\ldots$).

\paragraph{3. The coupling of the gap.}

\begin{prop}\label{prop:gap-smallV-L}
Under the hypotheses of Proposition~\ref{prop:gap-smallV-n}, $\norm{L_x^{(i)}-L_x^0}_{L^2(I_\delta)}\le\epsilon_L:=\epsilon_M+\epsilon_\Xi$ for all $x\in(0,\bref)$ and all $i$, with $L^0_x$ from \eqref{eq:gap-L0}. Put
\begin{equation}\label{eq:gap-Efactors}
\begin{gathered}
 \mathcal E_J^2:=A_1\bigl(\tfrac12A_2+\ee^{\lambda\delta}B_3\bigr),\quad \mathcal E_\kappa^2:=A_2B_3\ee^{\lambda\delta},\quad A_{\mathrm e}:=A_1+2\ee^{2\delta}A_2,\\
 \mathcal E_1^2:=2\Bigl[\mu_*V+\int_0^{\cutp}\bigl(\tfrac14\ee^{\lambda y}-\mu_*y\bigr)_+\dd y\Bigr],\quad \mu_*:=(32\Vs)^{-1/2},\qquad
 \mathcal E_2^2:=\ee^{\lambda\cutp}V\sqrt{V/2},
\end{gathered}
\end{equation}
$w_1:=\Lambda(1.16)^{1/2}$, $w_2:=\Lambda(\bref-0.16)^{-1/2}$, and let $n_\mp$, $n'_\mp$ be the norms of $\Lambda^{\mp1/2}$ in $L^2$ of $[\bref-\delta,1+\delta]$ and $[\bref-2\delta,1+2\delta]$. With $\sup$ and $\sum\abs j$ from Table~\ref{tab:gap-c2},
\begin{align*}
 \epsilon_M:={}&2\Bigl\{\mathcal E_Jw_1\abs{\alpha'}p(\bref)
 +\mathcal E_\kappa\Bigl[\Lambda(\bref)^{-1/2}\bigl(\textstyle\sum\abs{j_{w_c}}+\abs{\alpha'}\sum\abs{j_{y_c}}\bigr)+w_1\bigl(\sum\abs{j_{h_c}}+\abs{\alpha'}\sum\abs{j_{p_c}}\bigr)\Bigr]\\
 &\quad+\tfrac12B_3\Bigl[\bigl(\sup\abs{w_c''}+\abs{\alpha'}\sup\abs{y_c''}\bigr)n_-+\bigl(\sup\abs{h_c''}+\abs{\alpha'}\sup\abs{p_c''}\bigr)n_+\Bigr]\Bigr\},\\
 \epsilon_\Xi:={}&A_{\mathrm e}\Bigl\{\mathcal E_1\Bigl[\bigl(\Wa(\bref)\Lambda(\bref)^{-1/2}+\abs{\alpha'}p(\bref)\Lambda(\bref)^{1/2}\bigr)^2+\hap(1)^2\Lambda(1)\Bigr]^{1/2}\\
 &\quad+\mathcal E_2\Bigl[w_2\bigl(\textstyle\sum\abs{j_{w_c}}+\abs{\alpha'}\sum\abs{j_{y_c}}\bigr)+w_1\bigl(\sum\abs{j_{h_c}}+\abs{\alpha'}\sum\abs{j_{p_c}}\bigr)\Bigr]\\
 &\quad+V\Bigl[\bigl(\sup\abs{w_c''}+\abs{\alpha'}\sup\abs{y_c''}\bigr)n'_-+\bigl(\sup\abs{h_c''}+\abs{\alpha'}\sup\abs{p_c''}\bigr)n'_+\Bigr]\Bigr\}.
\end{align*}
At $V=\Vs$, $\delta=0.055$ and the extreme values in \textup{(H1)--(H3)}: $\epsilon_M\le0.0040348$, $\epsilon_\Xi\le0.0241206$, $\epsilon_L\le0.0281554$.
\status{paper; constants from Table~\ref{tab:gap-c2}}
\end{prop}

\begin{proof}
\emph{(a) Smoothing by $M=M_i$.} The first part of \eqref{eq:gap-L} minus $L^0_x$ consists of the differences $M\conv\varphi-\varphi$ for $\varphi\in\{w_c,\alpha'y_c\}$ with weight $\Lambda^{-1/2}$ and $\varphi\in\{h_c,\alpha'p_c\}$ with weight $\Lambda^{1/2}$, each once shifted by $x$ and once unshifted. This is the factor $2$. Split $\varphi$ into a step at each jump, a multiple of $(\cdot-y_l)_+$ at each jump of $\varphi'$, and a $C^1$ function.

For the step, $e_M:=\one_{[0,\infty)}-M\conv\one_{[0,\infty)}$ satisfies $\abs{e_M(y)}\le\frac12\int_{\abs v\ge\abs y}\abs{M(v)}\dd v\le\frac12A_1$, because $M$ is even with integral $1$. Hence
\[
 \int\ee^{\lambda\abs y}e_M^2\dd y\le\frac{A_1}2\int\abs{M(v)}\,\frac{\ee^{\lambda\abs v}-1}\lambda\dd v\le\frac{A_1}2\Bigl(A_2+\frac\lambda2\ee^{\lambda\delta}B_3\Bigr)=\mathcal E_J^2 .
\]
The weight at distance $y$ from the jump exceeds the weight at the jump by at most the factor $\ee^{\lambda\abs y/2}$. For $(\cdot)_+$ the difference is $\frac12\int M(v)(\abs v-\abs y)_+\dd v$, which is at most $\frac12A_2$ and has integral at most $\frac12B_3$ in absolute value; so its weighted square integral is at most $\frac14\ee^{\lambda\delta}A_2B_3\le\mathcal E_\kappa^2$. For the $C^1$ part, $\abs{M\conv\varphi-\varphi}\le\frac12B_3\sup\abs{\varphi''}$. The singular points are at or to the right of $\bref$ for the outer functions, and the relevant points of the inner functions lie to the left of $1.16$; this gives the weights. The only jump is that of $\alpha'p_c$ at $\bref$.

\emph{(b) Smoothing by $k$.} In $\Xi_i$ the convolution with $M_i$ stands outside. Since $\Lambda^{\mp1/2}(s)=\Lambda^{\mp1/2}(s-v)\ee^{\mp\lambda v/2}$ and $\ee^{\lambda\abs v/2}=\ee^{2\abs v}\le1+2\abs v\ee^{2\delta}$ on the support of $M_i$,
\[
 \norm{\Xi_i}_{L^2(I_\delta)}\le A_{\mathrm e}\,\bigl\lVert\Lambda^{-1/2}\abs{\Wa-k\conv\Wa}+\Lambda^{1/2}\abs{\hap-k\conv\hap}\bigr\rVert_{L^2([\bref-2\delta,1+2\delta])} .
\]
Now $\Wa$ jumps by $\Wa(\bref)$ at $\bref$, and $\hap$ by $\alpha'p(\bref)$ at $\bref$ and by $-\hap(1)$ at $1$. Let $e_k:=\one_{[0,\infty)}-k\conv\one_{[0,\infty)}$. It vanishes outside $(-\cutp,\cutp)$, so the contributions of the two points are orthogonal, and they give the first line of $\epsilon_\Xi$ if $\int\ee^{\lambda\abs y}e_k^2\dd y\le\mathcal E_1^2$. To see this, let $\bar G(y)=P(Z>y)$ for $y\ge0$; then $\abs{e_k(y)}=\bar G(\abs y)$ for almost every $y$, $0\le\bar G\le\frac12$, $\bar G=0$ on $[\cutp,\infty)$ and $\int_0^{\cutp}2y\bar G(y)\dd y=\EE Z_+^2=V$. For every $\mu\ge0$ the function $\bar G\mapsto\ee^{\lambda y}\bar G^2-2\mu y\bar G$ is convex, so on $[0,\frac12]$ it is at most $(\frac14\ee^{\lambda y}-\mu y)_+$. Hence
\[
 \int\ee^{\lambda\abs y}e_k^2\dd y=2\mu V+2\int_0^{\cutp}\bigl(\ee^{\lambda y}\bar G^2-2\mu y\bar G\bigr)\dd y\le2\mu V+2\int_0^{\cutp}\bigl(\tfrac14\ee^{\lambda y}-\mu y\bigr)_+\dd y .
\]
Take $\mu=\mu_*$. For $(\cdot)_+$ the difference is $\EE(Z-\abs y)_+$; it is at most $\frac12\EE\abs Z\le\frac12\sqrt{2V}=\sqrt{V/2}$ and has integral $\EE Z_+^2=V$, so its weighted square integral is at most $\ee^{\lambda\cutp}V\sqrt{V/2}=\mathcal E_2^2$. The $C^1$ part contributes $\frac12\EE Z^2\sup\abs{\varphi''}=V\sup\abs{\varphi''}$.

The numbers at $V=\Vs$ are $\mathcal E_J\le0.0195458$, $\mathcal E_\kappa\le5.1155\cdot10^{-5}$, $A_{\mathrm e}\le1.081563$, $\mathcal E_1\le0.0102922$, $\mathcal E_2\le1.70289\cdot10^{-6}$.
\end{proof}

\paragraph{4. The excess.}

\begin{prop}\label{prop:gap-smallV-e}
Let the kernel satisfy \textup{(H0)--(H3)}, and let $C^0$, $E^0_t$ be the functions \eqref{eq:gap-C}, \eqref{eq:gap-Et} for $M_i=\delta_0$. For $t\in[\bref,1]$,
\begin{align*}
 \Ce(t)\ge{}&C^0(t)-\epsilon_C-\gamma\sup_{[\bref,t+0.11]}W-\gamma\Bigl[\kappa\Lambda(t)\sup_{[\bref,t+0.11]}(h+\abs{\alpha'p})+\abs{\alpha'}\sup_{[\bref,t+0.11]}\abs Y\Bigr]\\
 &-\frac{e_0}2\sup_{[\bref,1.11]}W-e_2\Bigl[\kappa\Lambda(1)\sup(h+\abs{\alpha'p})+\abs{\alpha'}\sup\abs Y\Bigr],
\end{align*}
$\epsilon_C:=\frac12\epsilon(\Uh;s_S,s_S)+\frac12\abs{\alpha'}\epsilon(\zeta;s_S,s_S)+\frac12\alpha'^2\epsilon(S_p^TY;s_S,s_S)\le8.53\cdot10^{-5}$ with the windows $[\bref-0.11,1.11]$ of Table~\ref{tab:gap-c2}, and
\begin{equation}\label{eq:gap-epsE}
\begin{aligned}
 &\norm{E_t^{(i)}-E_t^0}_{L^2(I_\delta)}\le\epsilon_E,\\
 &\epsilon_E:=\sqrt{\tfrac12A_1A_2}\,\bigl[w_4(0.323857+11.791650\abs{\alpha'})+2w_3(1.595913+7.829842\abs{\alpha'})\bigr]\\
 &\quad+\sqrt{A_2B_3}\,\bigl[w_4(4.712099+65.562267\abs{\alpha'})+2w_3(3.062510+32.429905\abs{\alpha'})\bigr]\\
 &\quad+\tfrac12B_3\bigl[(12.94500+152.08937\abs{\alpha'})n_-+2(8.79791+92.62644\abs{\alpha'})n_+\bigr]
\end{aligned}
\end{equation}
with $w_4=\Lambda(\bref-0.055)^{-1/2}\le4.759826$, $w_3=\Lambda(1.055)^{1/2}\le1.404098$. At the extreme values in \textup{(H1)--(H3)}, $\epsilon_E\le0.128143$.
\status{paper; constants from Table~\ref{tab:gap-c2}}
\end{prop}

\begin{proof}
$C(t)-C^0(t)$ is bounded by Lemma~\ref{lem:gap-perturbation} with $X=S$. For the costs in \eqref{eq:gap-Ce} use that $KW(z)=\EE W(z+S)$, $KY(z)=\EE Y(z+S)$ are averages and that $\Phi_-(z)\le\kappa\Lambda(z)\EE(\hap)_+(z+S)$; $W=Y=\hap=0$ on $(-\bref,\bref)$ and $W>0$ on $[\bref,1.11]$. For the couplings argue as in part (a) of the last proof. Here the position of the jumps relative to $I_\delta$ depends on $t$, so the weights are replaced by their maxima on $I_{0.055}$, and no factor $\ee^{\lambda\abs y}$ is needed. The jumps are: $W$ at $\pm\bref$ ($2W(\bref)\le0.323857$), $Y(t-s)$ and $Y(s-t)$ at $\bref$ ($2\abs{Y(\bref)}$ together), $h$ at $1$ and $p$ at $\bref$ and $1$ ($p(\bref)+\aref^{-2}\le7.829842$), the last two for $t-s$ and for $t+s$. The jumps of the first derivatives are counted in the same way.
\end{proof}

\paragraph{5. Evaluation at $V=0$.}
The functions $n^0(x)$ and $C^0(t)$ are quadratic polynomials in $\alpha'$ up to the term $-\hap(1)d_1\int_{1-x}^1\Lambda$ in $n^0$; their coefficients are piecewise polynomials that are enclosed on every cell. The couplings $L^0_x=A_x+\alpha'B_x$ are computed at the grid points $x_j=j/4000$, $0\le j\le640$, and $x=\bref$; $E^0_t$ at $\bref$ and at $t_j=j/2000$, $321\le j\le2000$. For each grid point seven numbers are stored: $\norm A^2$, $\ip AB$, $\norm B^2$ on $I_{0.055}$, and the products of $A$ and $B$ with $f_1$ and $L_{\bref}$ on $[\bref,1]$; with \eqref{eq:coercivity-omega} they determine $\Qst$. By Lemma~\ref{lem:gap-domain}(ii) the interval $I_{0.055}$ is allowed for every $\delta\le0.055$. Between grid points, at distance $d$ from the nearest one,
\begin{equation}\label{eq:gap-holder}
\begin{gathered}
 \norm{L^0_x-L^0_{x_j}}\le l_Ld+m_L\sqrt d,\qquad \norm{E^0_t-E^0_{t_j}}\le l_Ed+m_E\sqrt d,\\
 l_L=s_on_-+s_in_+,\quad m_L=\abs{\alpha'}p(\bref)\Lambda(\bref)^{1/2},\quad l_E=s_on_-+2s_in_+,\\
 m_E=w_4(0.323857+11.791650\abs{\alpha'})+2w_3(1.595913+7.829842\abs{\alpha'}),
\end{gathered}
\end{equation}
with $s_o$, $s_i$ from Lemma~\ref{lem:gap-lipschitz}. The proof is that of Lemma~\ref{lem:gap-lipschitz} with $M=\delta_0$: the piecewise derivative gives the Lipschitz term, and a step of height $J$, displaced by $d$, has a difference of $L^2$ norm $\abs J\sqrt d$. Consequently, for all $V\in[0,\Vs]$, all admissible kernels and laws and all $x$ in a cell with end points $x_j,x_{j+1}$,
\begin{equation}\label{eq:gap-smallV-Q}
 \sqrt{\Qg(L_x^{(i)})}\le\max_{l=j,j+1}\sqrt{\Qg(L^0_{x_l})}+\frac{l_Ld+m_L\sqrt d+\epsilon_L}{2\sqrt r},\qquad d=\tfrac12(x_{j+1}-x_j),
\end{equation}
and in the same way for $E_t^{(i)}$ with $\epsilon_E$. The square of the right side is convex in $\alpha'$, because $L^0_x$ is affine and $\epsilon_L$, $l_L$, $m_L$ are convex in $\alpha'$; hence its maximum on an interval of $\alpha'$ is attained at an end point.

\subsection{All \texorpdfstring{$V\le\Vs$}{V <= Vs} at once}\label{app:gap-monotone}

The numbers $J(\xi)$, $\epsilon_n$, $\epsilon_C$, $\epsilon_L$, $\epsilon_E$ depend on $V$, $\delta$ and on the moments of the kernel. They are evaluated once. This is justified by monotonicity.

\begin{lem}[Monotonicity]\label{lem:gap-monotone}
Let $\bar J(\xi),\bar\epsilon_n,\bar\epsilon_C,\bar\epsilon_L,\bar\epsilon_E$ be the numbers defined in Propositions~\ref{prop:gap-smallV-n}, \ref{prop:gap-smallV-L}, \ref{prop:gap-smallV-e} with $V=\Vs$, $\delta=0.055$, $s_S^2=11.6\,\Vs/\theta$, $A_1=1.08$, $A_2=7\cdot10^{-4}$, $B_3=3\cdot10^{-6}$. Then for every $V\in[0,\Vs]$, every kernel with \textup{(H0)--(H3)}, every even $k$ on $(-\cutp,\cutp)$ with $\EE Z^2=2V$ and every $(a_1,\gamma)\in\mathcal B$ the conclusions of these propositions hold with $\bar J,\bar\epsilon_n,\bar\epsilon_C,\bar\epsilon_L,\bar\epsilon_E$. The bound for $\gamma\Qg$ in terms of $\nk$ on $[0.02,\bref)$, the upper bound for $\gamma\Qg-\nk$, and the corresponding bounds for the excess obtained from \eqref{eq:gap-smallV-Q} are therefore valid for all these parameters. \status{paper}
\end{lem}

\begin{proof}
In each proposition the bound holds with the actual values of the parameters. It is a sum of products of nonnegative factors. Each factor is either independent of $(V,\delta,s_S,A_1,A_2,B_3)$ or a nondecreasing function of each of these variables on $[0,\Vs]\times[0,0.055]\times\dots$:
\begin{itemize}
\item $s_S^2\le11.6\,V/\theta$ and $s_T^2=s_S^2+2V$ are at most their values at $\Vs$; $P_X(\xi)$ and $R_X(\xi)$ are nondecreasing in $s_X$, and nonincreasing in $\xi$. In a cell of $x$ one uses the smallest $\xi$; for $\xi\to0$ the values $\frac12$ and $\frac12s_X$ are used, which bound $P(X\ge\xi)$, $\EE(X-\xi)_+$ for every $\xi>0$.
\item $\mathcal E_J$, $\mathcal E_\kappa$, $A_{\mathrm e}$, $\sqrt{A_1A_2/2}$, $\sqrt{A_2B_3}$, $B_3$, $\cosh(\lambda\delta)$, $\ee^{\lambda\delta}$ are nondecreasing in $\delta,A_1,A_2,B_3$.
\item $\mathcal E_1^2$ is nondecreasing in $V$ because $\mu_*$ is a fixed number; the bound for $\int\ee^{\lambda\abs y}e_k^2$ was proved for every $\mu\ge0$, so that the choice $\mu_*=(32\Vs)^{-1/2}$ is allowed for all $V$. $\mathcal E_2^2$ and the smooth term are multiples of $V^{3/2}$ and $V$.
\item The norms $n_\mp,n'_\mp$ and the maxima of the weights increase with the interval, hence with $\delta$; suprema and sums over windows increase with the window, and the windows in Table~\ref{tab:gap-c2} are those for $\delta=0.055$ and $\abs Z<\cutp$.
\end{itemize}
The functions $n^0$, $C^0$, the couplings $L^0_x$, $E^0_t$ and the constants in \eqref{eq:gap-holder}, taken on $I_{0.055}$, do not depend on $V$, $k$ or the kernel. In the final inequalities the quantities enter in the right direction: the lower bounds of $\nk$ and $\Ce$ decrease when $J,\epsilon_n,\epsilon_C$ grow, and the upper bounds \eqref{eq:gap-smallV-Q} increase when $\epsilon_L$, $\epsilon_E$ grow. At $V=0$ the original perturbations vanish. The overestimates with
the fixed $\mu_*$ and the upper bounds for the moments need not vanish.
\end{proof}

A second calculation in \file{checks/gap_inputs.py} obtains these
constants directly from the reference polynomials. Here are details
for checking the rounding. For the weighted norms in
Lemma~\ref{lem:gap-Xi}, integrate the squared ordinary second derivatives
piecewise, using the degree $72$ exponential and the uniform remainder
$2(4.04)^{73}/73!$. The four upper bounds before rounding to the values
in that lemma are $15.229001$, $170.039390$, $3.368126$ and $35.258999$.
The jumps of the first derivatives are evaluated from the two traces,
including the trace against zero at $\bref$. For the two-sided terms of
\eqref{eq:gap-epsE} the sum of derivative jumps is doubled
\emph{before} rounding. The resulting bounds for $W$ and $Y$ are
$4.712099$ and $65.562267$. This avoids multiplying two already
rounded entries of Table~\ref{tab:gap-c2}. For the norm constants one
can check $\alpha'=0$ and the two extreme values of $\alpha'$. Indeed,
on each side of zero the vector inside the norm in $\epsilon_\Xi$
is affine, and the other terms are convex. For $\mathcal E_1^2$ the
function $\ee^{4y}/4-\mu_*y$ is strictly decreasing on $[0,\cutp]$.
Bisect to bracket its zero, use the primitive up to the left endpoint
and bound the remaining integral by the width times the left value.

For \eqref{eq:gap-epsn}, the terminal window $[0.72,1]$ gives
\[
 1.536804<h<1.595913,\quad |p|<3.580700,\quad
 |h'|<1.006153,\quad |p'|<13.455223.
\]
Use the following two rows. On the second row
$a_1\ge\aref+0.00575-0.004416$, so the bound for $d_1$ improves.
\[
\begin{array}{c|ccc}
\alpha'&d_1\le&\phi_*\le&10^5\epsilon_n\le\\\hline
[-0.004679,0.00575]&0.011338&0.094&2.60640\\
{[0.00575,0.006212]}&0.01131&0.079&2.64993
\end{array}
\]
To reproduce the three bounds for $J$ use $\abs{\alpha'}\le
81/128-\aref$ also in $\Wa(\bref)\le W(\bref)+
(81/128-\aref)\abs{Y(\bref)}$. The remaining expression is linear in
$(a_1,\gamma)$ with positive coefficients. Test both ends of the segment
$a_1+\gamma=81/128$ in $\mathcal B$.

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}lcc@{\qquad\qquad}lcc@{}}
\toprule
$x$ in & $\gamma\Qg/\nk\le$ & $\nk\ge$ & $t$ in & $e_0\Qe/\Ce\le$ & $\Ce\ge$\\
\midrule
$[0.02,0.05)$ & $0.327200$ & $8.5889\cdot10^{-4}$ & $[\bref,0.2]$ & $0.215573$ & $0.081938$\\
$[0.05,0.1)$ & $0.100567$ & $0.0076326$ & $[0.2,0.3]$ & $0.127046$ & $0.136741$\\
$[0.1,0.15)$ & $0.0527754$ & $0.0328343$ & $[0.3,0.5]$ & $0.0479265$ & $0.305921$\\
$[0.15,0.159)$ & $0.0413409$ & $0.0688384$ & $[0.5,0.8]$ & $0.0187201$ & $0.647751$\\
$[0.159,\bref)$ & $0.144044$ & $0.0199107$ & $[0.8,1]$ & $0.0230815$ & $0.466625$\\
\bottomrule
\end{tabular}
\caption{Certified bounds for $V\in[0,\Vs]$ by region, uniform in the kernel, the law and $(a_1,\gamma)\in\mathcal B$.}
\label{tab:gap-regions}
\end{table}

\begin{certificate}{gap-excess-small}{Gap and excess integrands for $V\in[0,\Vs]$}\label{cert:gapexcess-small}
\certfield{Statement} (a) For every $V\in[0,\Vs]$, every kernel with \textup{(H0)--(H3)}, every component $i$, every even probability measure $k$ on $(-\cutp,\cutp)$ with $\int z^2\dd k=2V$ and every $(a_1,\gamma)\in\mathcal B$:
\begin{align*}
 &\nk(x)\ge8.5889\cdot10^{-4},\quad\gamma\,\Qg(L_x^{(i)})\le0.32720\,\nk(x)&&(0.02\le x<\bref),\\
 &\gamma\,\Qg(L_x^{(i)})-\nk(x)\le2.1847\cdot10^{-4}&&(0<x\le0.02),\\
 &\Ce(t)\ge0.081938,\quad e_0\,\Qe(E_t^{(i)})\le0.21558\,\Ce(t)&&(\bref\le t\le1).
\end{align*}
(b) The constants of Tables~\ref{tab:gap-window} and~\ref{tab:gap-c2}. (c) $\int_{-100}^{100}\abs{\mathsf m}\le1.0741$ and $\int_{-100}^{100}x^2\abs{\mathsf m}\le14.406$ for the function $\mathsf m$ of \eqref{eq:kernels-mj}.
\certfield{Arithmetic} Ball arithmetic. The closed cells are: $641$ cells of $x$ (length $1/4000$ up to $0.16$, then $[0.16,\bref]$); $1680$ cells of $t$ ($[\bref,0.1605]$, then length $1/2000$); $1879$ cells for the parameters ($\alpha'$ in intervals of length $10^{-4}$ covering $[-0.00467878,0.00621173]$, $\gamma$ in intervals of length $2\cdot10^{-4}$, and for each pair the interval of all $a_1=\aref+\alpha'-\gamma$ in $[0.621922,0.630288]$). The first cell of $t$ and the last cell of $x$ are enlarged by $2\cdot10^{-33}$ beyond the stored approximation of $\bref$, which contains the exact $\bref$. The passage to the exact reference functions is made by the individual bounds of Theorem~\ref{thm:transfer-small}, which are added before the comparison. For (c) the interval is divided into cells of length $1/8$; on each cell $\abs{\mathsf m}$ is bounded by a Taylor expansion with remainder.
\certfield{Success} The program stops if a lower bound of $\nk$ on $[0.02,\bref)$ or of $\Ce$ on $[\bref,1]$ is not positive. It prints $\max\gamma\Qg/\nk\le0.3271999808$ (attained for $x\in[0.02,0.02025]$, $\alpha'\in[0.0061212,0.0062118]$, $\gamma=0.004416$, with $\Qg\le0.0636390$ and $\nk\ge8.5889\cdot10^{-4}$), $C_0\le2.1846718\cdot10^{-4}$ ($x\in[0.005,0.00525]$), $\max e_0\Qe/\Ce\le0.2155722786$ ($t\in[0.1605,0.161]$, the lowest $\alpha'$, $\Qe\le30.0511$, $\Ce\ge0.0823205$) and $\min\Ce\ge0.0819388885$ (at $t=\bref$). Table~\ref{tab:gap-regions} contains the values by region.
\certfield{Used in} Lemma~\ref{lem:gap-moments}; Theorem~\ref{thm:gap}(ii), (iii) and Theorem~\ref{thm:excess}(ii) for $V\in[0,\Vs]$.
\end{certificate}

The certificate is not sensitive to the constants in (H1)--(H3): with $1.2$, $3\cdot10^{-3}$, $3\cdot10^{-5}$ instead, the same computation gives $\gamma\Qg/\nk\le0.56614$ and $C_0\le3.6818\cdot10^{-4}$, which would also suffice.

\subsection{A shorter verification by translation}\label{app:translation}

Here is a second way to obtain exactly the two integrated estimates
used in Section~\ref{sec:asm-local}. It bypasses the grids for the laws,
couplings and widths in Certificates~\ref{cert:gapexcess-large}
and~\ref{cert:gapexcess-small}(a). We keep those computations for the
sharper pointwise bounds in Table~\ref{tab:gap-results}. Only the
following weaker pointwise results are needed for this proof.

\begin{thm}[Translation estimates]\label{thm:translation}
With the hypotheses and notation of Theorems~\ref{thm:gap}
and~\ref{thm:excess}, take $C_0=0.00044696$ in the Legendre regime
and $C_0=0.00021847$ in the other regime, including $V=0$. For each
component $i$ and every law under consideration,
\begin{align}
 \gamma\Qg(L^{(i)}_x)&\le\nk(x)+C_0\,\one_{(0,0.02)}(x)
        &&(0<x<\bref),\label{eq:translation-n}\\
 e_0\Qe(E^{(i)}_t)&\le0.0453<0.058\le\Ce(t)
        &&(\bref\le t\le1).\label{eq:translation-e}
\end{align}
Consequently \eqref{eq:gap-final} and \eqref{eq:gap-excfinal} hold.
\status{paper, polynomial checks and Lean for the final inequalities}
\end{thm}

Write $u=\alpha'$, $c=\Wa(\bref)$, $c_1=\hap(1)$ and
$I=[\bref-0.055,1.055]$. Put
\[
 s^2=\EE S^2,\qquad t_2=\EE T^2=s^2+2V,\qquad
 s^2\le0.000174,\qquad t_2\le0.000207 .
\]
For the last two bounds use $s^2=p_2V/\theta$ in each row of
Table~\ref{tab:kernels}. For $V\le\Vs$ we can use $s^2<2.74\cdot10^{-7}$.

\paragraph{1. Absorbing the jump into one correlation.}
On $[-0.16,\bref+0.11]$ put
\[
 D(v)=(\Wa\ac\hap)(v),\qquad R(v)=(w^c_{\alpha'}\ac\hap)(v),\qquad
 H(v)=\int_{\bref}^{\bref+v}\hap .
\]
Only arguments $\xi-v\in[-0.11,1.16]$ of the first factor occur.
In particular the negative branch of $W$ cannot be reached.
The relations
\[
 D(v)=(W\conv\hap)(v)-u(Y\ac\hap)(v)
     =R(v)+c\left(\int\hap-H(v)\right)
\]
follow from evenness and the definition of $w^c_{\alpha'}$.
In part (a) of the proof of Proposition~\ref{prop:gap-smallV-n},
collect the terms involving $W\conv\hap$ and $Y\ac\hap$.
They sum to $\EE[D(T)-D(x+S)]$. The term at $\bref$ is
$-c\,\EE[H(x+S)-H(S)]$. Their sum is therefore exactly
\begin{equation}\label{eq:translation-cancel}
 \EE[D(S+Z)-D(S)]+\EE[R(S)-R(x+S)] .
\end{equation}
This identity removes the large slope jump at zero from the
correlation evaluated at the moving point $x$. It holds for atomic laws.

We give the polynomial checks for this argument next. A tilde denotes
the functions built from the approximations, at the \emph{same} $u$.
The range used for $u$ is $[-0.004679,0.006212]$. Write $j(f)$ for
the sum of the absolute interior jumps of a piecewise smooth function.
All derivative bounds below hold on the smooth pieces.
\begin{certificate}{checks/translate.py}{Translated potentials and quadratic costs}
\label{cert:translation}
\certfield{Statement}
The following are uniform bounds.
\[
\begin{array}{c|c|c}
\text{function and window}& \text{derivative bounds}&\text{jumps}\\\hline
 \widetilde D,\ [-0.16,0.16]& \widetilde D''\ge-9&
     j(\widetilde D')\le0.00653\\
 \widetilde R,\ [-0.11,0.16]& \widetilde R'''\le20&
     j(\widetilde R'')\le0.065\\
 \widetilde R,\ [-0.11,\tilde b+0.11]&\widetilde R'''\le32&
     j(\widetilde R'')\le0.86
\end{array}
\]
On its full window $j(\widetilde R')<10^{-22}$. Also
\[
 \widetilde R(0)-\widetilde R(x)\ge3.42x^2-0.00061x-10^{-16}
      \quad(0\le x\le\tilde b),\qquad
 \widetilde C^0(t)\ge0.083+10^{-8}\quad(\tilde b\le t\le1).
\]
On $I$ define
\[
 E^-_t(r)=\frac{\mref^{-1}-W(t-r)+uY(\abs{t-r})}{\sqrt{\Lambda(r)}}
                 +\sqrt{\Lambda(r)}\,\hap(t-r),\qquad
 E^+_t(r)=\sqrt{\Lambda(r)}\,\hap(t+r).
\]
For the \emph{exact} functions and directions in the costs on $I$,
\begin{equation}\label{eq:translation-duals}
\begin{gathered}
 \sqrt{\Qst_{\mathrm g,I}(L^0_x)}\le\min(0.74,0.005+6x)\quad(0\le x\le\bref),\\
 \sqrt{\Qst_{\mathrm e,I}(E^-_t)}\le4.5,\qquad
 \sqrt{\Qst_{\mathrm e,I}(E^+_t)}\le3.6\quad(t\in I).
\end{gathered}
\end{equation}
Here $L^0_x$ always means \eqref{eq:gap-L0}, with no smoothing.

\certfield{Arithmetic}
The program \file{checks/translate.py} constructs univariate polynomials
on exact rational partitions. For $\widetilde D,\widetilde R$ and
$\widetilde C^0$ it computes the two endpoints and the middle Bernstein
coefficient in $u$. For a quadratic $P$ on $[l,r]$ the latter is
$2P((l+r)/2)-(P(l)+P(r))/2$. A bound on the three coefficients proves
the bound everywhere, also for the convex sums of absolute jumps.
For a quadratic cost it suffices to take the two endpoints since the
vector is affine in $u$. The code uses the polynomial identity for
correlations described in Appendix~\ref{app:reference}, with Arb in
place of single rational coefficients. Bounds on entire polynomial
pieces use Bernstein coefficients and subdivision. The tests of
\eqref{eq:translation-duals} leave $10^{-8}$ in each \emph{squared}
cost. We give both the scalar products and the error comparison below.

\certfield{Used in}
Theorem~\ref{thm:translation}. The calculation reads no tables of
previously computed quadratic costs and uses no assumed regularity of
a law of displacements.
\end{certificate}

\paragraph{2. Scalar products for the certificate.}
All the following identities can be used with the stored data, replacing
$\bref,\aref,\mref$ by their approximations throughout. Write
$[f,g](x)=\int f(r)g(r+x)\dd r$ and set
\[
 M_-= \one_I/\Lambda,\qquad M_+=\one_I\Lambda,\qquad
 o=w^c_{\alpha'}\one_I,\qquad i=(h^c_{\alpha'}-c_1)\one_I .
\]
Here $M_\pm$ are weights, unrelated to the filters $M_i$.
For $x\ge0$ the two numerators in $L^0_x$ are
$o(r)-o(r-x)$ and $i(r+x)-i(r)$. These formulas hold on $I$
since $o$ vanishes to the left of $\bref$ and $i$ vanishes to the right
of $1$. Thus
\begin{align*}
 \norm{L^0_x}_{I}^2
  ={}&\int(M_-o^2+M_+i^2-2oi)+[o^2,M_-](x)+[M_+,i^2](x)\\
    &-2[o,M_-o](x)-2[M_+i,i](x)+4[o,i](x)-2[o,i](2x).
\end{align*}
For example, the last term comes from $o(r-x)i(r+x)$.
Its support already forces $r\in I$. Given a direction $d$ supported in
$[\bref,1]$, put $d_-=d/\sqrt\Lambda$ and $d_+=d\sqrt\Lambda$.
The corresponding scalar product is
\[
 \int (o d_--i d_+)-[o,d_-](x)+[d_+,i](x).
\]
Take $d=f_1,L_{\bref}$ and orthonormalize as in
\eqref{eq:coercivity-omega}. The cancellation of square roots leaves
only weights $1,\Lambda,\Lambda^{-1}$.

For the excess set $O(z)=\mref^{-1}-W(z)+uY(\abs z)$ on $[-1,1]$,
zero elsewhere. This is sufficient since $\abs{t-r}\le1-\bref+0.11<1$
on $I^2$. The norms squared are
\[
 (M_-\conv O^2+M_+\conv\hap^2+2\one_I\conv(O\hap))(t),\qquad
 [M_+,\hap^2](t).
\]
The two scalar products with $d$ are $(d_-\conv O+d_+\conv\hap)(t)$
and $[d_+,\hap](t)$. This proves all the formulas used in the code.

\paragraph{3. Error comparison.}
In the squared costs the degree $48$ exponential is used on
$\abs{4(r-\tilde b)}<4$. The uniform error is at most
$2\cdot4^{49}/49!<10^{-32}$. Clamp an argument $x$ or $t$ to its
approximate interval when necessary. The change is at most
$E_b<1.463\cdot10^{-33}$. The following loose accounting suffices.
Compare integrands in the original scalar products before expanding
them. Each factor is one of the two directions before
orthonormalization, a vector $L^0_x,E^\pm_t$, or one of the
functions under a correlation in part 1 or in $C^0$. The factors are
bounded by $100$. Outside the strips in Appendix~\ref{app:transfer}
they differ by less than $10^{-20}$. Indeed the first derivatives
needed for the directions have errors below $10^{-23}$, the weights
and their inverses are below $25$, and the shifted arguments move by
at most $3E_b$. Use the right trace at $\bref$ and the left trace
at $1$ in the constant terms. For $1/\mref$ use
$\tilde a+\int\tilde h$ in the denominator, greater than $1$ and
within $10^{-28}$ of $\mref$.
Each product has fewer than $10^4$ strips of width at most $16E_b$,
including the changing endpoints. Indeed there are at most $20$
shifted factors with at most $150$ knots apiece, and all their
arguments have slope $1$ or $-1$ in the integration variable.
All intervals have length less than $3$. Even allowing for sums of
ten such products, each integral changes by less than $10^{-16}$.
This applies also to the values of $D,R,C^0$ and requires no
comparison of the derivatives of the two potentials.

For clarity, let $d_1',d_2'$ be the scalar products with $f_1,L_{\bref}$
and let $g_{ij}$ be their Gram matrix. In projecting, use
$c_1'=d_1'/\sqrt{g_{11}}$ and
\[
 c_2'=\frac{d_2'-d_1'g_{12}/g_{11}}
             {\sqrt{g_{22}-g_{12}^2/g_{11}}}.
\]
The numerical bounds of Section~\ref{sec:coercivity} give
$32<g_{11}<34$, $\abs{g_{12}}<4.1$ and
$g_{22}-g_{12}^2/g_{11}>0.08$. The same bounds hold for the
approximate data. Moreover $g_{22}=n_2^2+\ip{L_{\bref}}{\omega_1}^2<1$
by \eqref{eq:coercivity-omegaconst}. Every vector being projected has
norm less than $20$ by its formula and Tables~\ref{tab:gap-window}, \ref{tab:gap-c2}.
Thus $\abs{d_1'}<120$, $\abs{d_2'}<20$, $\abs{c_i'}<20$.
Perturbing the five inputs by $10^{-16}$ changes either projection
by less than $10^{-13}$ by the displayed formulas. Indeed the change of the second denominator
squared is bounded by $2\cdot10^{-16}$ since $|g_{12}|/g_{11}<0.13$.
The change of its numerator is bounded by $6\cdot10^{-16}$ using
$|d_1'|/g_{11}<3.75$. Divide the latter bound by $\sqrt{0.08}$ and
add at most $20\cdot 2\cdot10^{-16}/(2\cdot0.08)$ for the relative
change in the denominator. The coefficients in the quadratic cost
are at most $28$, so the error is below $10^{-8}$,
including the change in the affine bound at the clamped point.
This proves the asserted transfer of \eqref{eq:translation-duals}.

\paragraph{4. Smoothing the couplings.}
Evenness gives a particularly short argument for the excess. Changing
$t$ to $t-v$ introduces the same translation in the three arguments
$t-r$, $r-t$ and $t+r$, up to reflection of $v$. More precisely
\[
 E^{(i)}_t=\int M_i(v)\bigl(E^-_{t-v}+E^+_{t-v}\bigr)\dd v
        \quad\text{on } I_\delta .
\]
This also holds for a point mass. The triangle inequality in the dual
norm, Lemma~\ref{lem:gap-domain} and \eqref{eq:translation-duals} give
\begin{equation}\label{eq:translation-excess-coupling}
 \sqrt{\Qe(E^{(i)}_t)}\le1.08(4.5+3.6).
\end{equation}
For the second row of Section~\ref{sec:gap-results}, including its endpoints,
Proposition~\ref{prop:gap-smallV-L} gives
$\norm{L^{(i)}_x-L^0_x}_{I_\delta}\le0.0281554$.
Its moment assumptions have already been checked in Lemma~\ref{lem:gap-moments}.
We next obtain $0.0283$ for all five remaining profiles.

Write $M(v)=\prf(v/\delta)/\delta$ with the polynomial set to zero
off $[-1,1]$. On this unit interval put
\[
 P(v)=\int_{\abs v}^1\prf(z)\dd z,\qquad
 B(v)=\int_{\abs v}^1(z-\abs v)\prf(z)\dd z .
\]
The absolute errors of smoothing a step and a ramp at the origin are
$\abs{P(v/\delta)}$ and $\delta\abs{B(v/\delta)}$ almost everywhere.
This follows by integrating the two halves of $M$ and using
$\int M=1$, $\int zM(z)\dd z=0$. Define
\[
 \begin{aligned}
 P_\delta&=\sqrt\delta\,\norm P_2,&
 B_\delta&=\delta^{3/2}\norm B_2,&
 D_\delta&=\delta^2\int_{-1}^1 z^2\abs{\prf(z)}\dd z .
 \end{aligned}
\]
Use the jump bounds from Lemma~\ref{lem:gap-Xi} with
$\abs u\le0.006212$. Let $N$ be its upper bound for $N_o+N_i$
and $A'$ the sum of the derivative jump bounds with the square-root
weights at the jumps themselves. Set $j=0.006212\cdot5.282905$.
The error from the first two differences of \eqref{eq:gap-L},
without $\Xi$, is at most
\begin{equation}\label{eq:translation-M}
 2\ee^{2\delta}
 \left(\sqrt{\Lambda(\bref)}\,jP_\delta+
            A' B_\delta+\tfrac12 N D_\delta\right).
\end{equation}
Indeed, after removing steps and ramps, apply the integral Taylor
formula and Minkowski to the ordinary second derivatives. Translation
by at most $\delta$ changes a square-root weight by a factor at most
$\ee^{2\delta}$. The additional translations $r-x$ of the outer
function and $r+x$ of the inner one both supply the factor
$\ee^{-2x}\le1$ upon changing variables. This proves the factor $2$.
The continuation at $1$ in $h^c_{\alpha'}$ has zero slope on both
sides. For the other terms the largest required argument of $W,Y$ is
$1+2\delta\le1.11$.

In the estimate for $\Xi$ use the proof of Lemma~\ref{lem:gap-Xi},
with two refinements. The factor $\ee^{2\cutp}$ is needed only for
the ordinary second derivatives since the jump weights are already
maximized over the enlarged intervals. For the jumps of the functions
the supports within $\delta+\cutp$ of $\bref$ and $1$ are disjoint.
Use the Euclidean norm of their two charges before applying Minkowski
to the law. In detail let
\[
 J_0=\left[\left(\frac{0.19856}{\sqrt{\Lambda(\bref-\delta)}}
       +j\sqrt{\Lambda(\bref+\delta+\cutp)}\right)^2+
         1.60783^2\Lambda(1+\delta)\right]^{1/2}
\]
and take $J_1$ to be the bound on $\Sigma_1$ in that lemma. Then
\begin{equation}\label{eq:translation-Xi}
\begin{aligned}
 \norm{\Xi}_{I_\delta}
 \le{}& V\left(\ee^{2(\cutp+\delta)}\norm\prf_1 N+
       \frac{\norm\prf_2}{\sqrt\delta}J_1+
       \frac{\norm{\prf'}_2}{\delta^{3/2}}J_0\right)\\
 &+(2V)^{3/4}\sqrt{2/3}\,\frac{\abs{\prf(1)}}\delta\,J_0 .
\end{aligned}
\end{equation}
The same disjointness applies separately to the densities and the two
endpoint masses of $M'$. Substituting $V=\theta(\delta/\Delta)^2$
makes every power of $\delta$ on the right positive. All weight maxima
are nondecreasing. Thus both \eqref{eq:translation-M} and
\eqref{eq:translation-Xi} can be checked at $\delta=0.055$.

\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Profile & A & B & C & G43 & G80c\\
\midrule
\eqref{eq:translation-M}, at most & .009996 & .007662 & .005238 & .001941 & .000917\\
\eqref{eq:translation-Xi}, at most & .018232 & .015846 & .013740 & .009158 & .006583\\
\bottomrule
\end{tabular}
\end{center}
For this table \file{checks/translation_kernels.py} uses the five
polynomials of Appendix~\ref{app:kernels}. It integrates the squares
by rational arithmetic and bounds the absolute first and second
moments by the same Bernstein construction as \file{checks/legendre.py}.
In particular $\int\abs{M_i}\le1.08$ for each component. The program
also integrates $\prf\conv\prf$ on unit intervals to give
\begin{equation}\label{eq:translation-central}
 P(\abs S<0.01)\ge0.54,\qquad P(S\ge0.06)\le0.0005 .
\end{equation}
These intervals are least favourable at $\delta=0.055$ by (K1).
For the other regime \eqref{eq:translation-central} follows directly
from $s^2\le2.74\cdot10^{-7}$, including $S=0$.

Finally $1/(2\sqrt{0.010})=5$. The triangle inequality, the bound
$5\cdot0.0283<0.1425$ and \eqref{eq:translation-duals} give
\begin{equation}\label{eq:translation-upper}
 \Qg(L_x^{(i)})\le Q(x):=\min\{(0.1475+6x)^2,\,0.8825^2\}.
\end{equation}

\paragraph{5. The price of the excess.}
In $C(t)-C^0(t)$ apply Lemma~\ref{lem:gap-perturbation} exactly as
in Proposition~\ref{prop:gap-smallV-e}, now with
$s^2\le0.000174$ and $s<0.0132$. The three rows on the right of
Table~\ref{tab:gap-c2} give an error below $0.0029$.
In the four subtractions of \eqref{eq:gap-Ce} we may use the global
bounds $1.298276$ for $KW$, on the indicated intervals, and
\[
 1.3\Lambda(1)(1.595913+0.006212\cdot5.282905)
       +0.006212\cdot5.895825
\]
for the other price by Lemma~\ref{lem:gap-signs}(iv). Here
$h\le1/\aref$ by the reference equation. Thus the four subtractions
total less than $0.022$. By Certificate~\ref{cert:translation} and
the error comparison, $\Ce(t)\ge0.083-0.0029-0.022>0.058$.
Equation~\eqref{eq:translation-excess-coupling} gives the other half
of \eqref{eq:translation-e}.

\paragraph{6. The smooth terms of the gap.}
For a continuous, piecewise $C^2$ function $f$ with $f''\ge-M$,
an even random displacement of variance $q$ changes its expectation
from the value at the centre by at least
$-(Mq+j(f')\sqrt q)/2$ by Lemma~\ref{lem:gap-perturbation}.
Apply this to $\widetilde D$ conditionally on $S$, with displacement $Z$.
The first term of \eqref{eq:translation-cancel} costs at most
\[
 L_D=9V+0.00653\sqrt{V/2}\le0.000167 .
\]
In the second term take $\tilde x=\min(x,\tilde b)$ and apply the upper
version of the same estimate to
$f(v)=\widetilde R(v+\tilde x)-\widetilde R(v)$.
The jump sum of $f'$ is below $2\cdot10^{-22}$.
Almost everywhere $f''(v)$ is at most the ordinary upper bound for
$\widetilde R'''$ times $\tilde x$ plus the sum of jumps of
$\widetilde R''$ on the intervening segment. The segment stays in
$[-0.11,0.16]$ for $x\le0.05$. Hence
\begin{equation}\label{eq:translation-R}
 \eqref{eq:translation-cancel}\ \ge\
 3.42x^2-0.00061x-L_D-\tfrac12s^2 D_R(x)-10^{-9},\quad
 D_R(x)=
 \begin{cases}
 20x+0.065&x\le0.05,\\
 32x+0.86&x>0.05 .
 \end{cases}
\end{equation}
Here $10^{-9}$ covers the jump term, the transfer of four function
values, clamping, and the $10^{-16}$ in the decrease of $\widetilde R$.
In particular no uniform comparison of difference quotients at zero
is required.

\paragraph{7. The terminal price.}
For the $X_x(v)$ of Proposition~\ref{prop:gap-smallV-n} use
$1/a_1-\hap=d_1+(c_1-\hap)$. The constant part has nonnegative
integrand. Extending its interval to the full translated interval
gives
\[
 \ee^{2v}X_x^{\rm const}(v)\le
 \ee^{-2v}d_1\int_{1-x}^1\Lambda .
\]
The even part of $\ee^{-2v}$ is $\cosh(2v)$. By (K1) and
Lemma~\ref{lem:gap-signs}(iv),
$\int\Kl(v)\cosh(2v)\dd v\le1+2\cosh(0.22)(1+\kappa)s^2$.
After multiplication by $c_1$ the result, together with the
$0.00061x$ in \eqref{eq:translation-R}, is at most $0.03x$.

For the other part $\hap=c_1$ on $[1-\bref,1]$. At distance $z$
to the left of $1-\bref$ in the required window,
\[
 c_1-\hap(1-\bref-z)
 \le0.006212\cdot13.455223\,z+
           \tfrac12(8.79791+0.006212\cdot92.62644)z^2 .
\]
Indeed $h'$ has no jump there and $p'$ has the jump of
Lemma~\ref{lem:gap-Xi}. Integration only reaches
$z\le(x+v-\bref)_+\le v_+$, and never reaches this part for
$x\le0.05$. Integrate the linear and quadratic bounds up to $v_+$.
The factor $\ee^{2v}$ is absorbed by
$\ee^{2v}\Kl(v)\le\kappa K(v)$ from (K1). Since $v_+\le0.11$
and $\int v_+^2K(v)\dd v=s^2/2$, the price for $x>0.05$ is at most
\[
 c_1\kappa\Lambda(1-\bref)\frac{s^2}2
 \left(\frac{0.006212\cdot13.455223}2+
       \frac{0.11(8.79791+0.006212\cdot92.62644)}6\right)
 <0.000035 .
\]

\paragraph{8. Crossing the left endpoint.}
Put $\xi=\bref-x$. The terms of $\nk$ still to be charged are
\[
 a_1\EE\Wa(x+T)+a_1(k\conv\Phi_-)(x)+\gamma KW(x)+\gamma m_x .
\]
An upper bound is $a_1J_T(\xi)+\gamma J_S(\xi)$, where for $X=S,T$
we set
\[
 J_X(\xi)=
 0.2015\,P(X\ge\xi)+2.36\,\EE(X-\xi)_+
                +6.95\,\EE(X-\xi)_+^2 .
\]
To see this use part (d) of Proposition~\ref{prop:gap-smallV-n}.
The right derivative of $W-uY$ at $\bref$ is at most
$1.943628+0.006212\cdot17.715991$ and its regular second derivative
in the following $0.16$ is at most $12.945+0.006212\cdot152.08937$.
The next possible slope jump at $2\bref$ lies beyond this window.
For the two $\Phi_-$ terms add
$1.3\Lambda(\bref)\ee^{0.2}$ times $0.006212\cdot5.282905$ to
the height and the same factor times $3.454309$ to the slope.
For the remaining $Y$ term in $m_x$ use
$0.006212\cdot5.895825$ together with the height of $W$ at $\bref$.
These give the three displayed coefficients. Every majorant is
nondecreasing in the base point, as required for the supremum in $m_x$.
In all cases $a_1+\gamma\le81/128$.

For $x\le0.05$, $S$ cannot cross. To cross with $T$ one needs
$S\ge0.06$ and $Z>0$, and the overshoot is at most $x$.
If $x<0.02$ one also needs $Z>0.03$, of probability at most
$V/0.03^2$. By independence and \eqref{eq:translation-central}
the whole charge is bounded by $0.0001$ for $x\le0.05$, by
$0.000002$ for $x<0.02$, and by $3\cdot10^{-9}$ for
$x<0.02$ and $V\le\Vs$.

For the other cells put $r=0.16019-x$ and $q=0.000207$.
Denote an upper bound on the whole charge by $J(x)$. We can use
\begin{equation}\label{eq:translation-J}
\frac{128}{81}J(x)=
\begin{cases}
 q\bigl(0.2015/(2r^2)+2.36/(8r)+6.95/2\bigr)
          &0.05\le x<0.14,\\
 0.2015\cdot0.41+2.36q/0.08+6.95q/2
          &0.14\le x<0.15,\\
 \bigl(0.2015+2.36(0.01439-r)+6.95q\bigr)/2
          &0.15\le x<\bref .
\end{cases}
\end{equation}
The first row follows from Lemma~\ref{lem:gap-perturbation}(i),
$\xi\ge r>0$ and $\EE X_+^2\le q/2$. For the second row
$\xi>0.01$. The events $\abs S<0.01$ and $\abs Z<0.01$ have
probabilities at least $0.54$ and $1-2V/0.01^2$, respectively.
By independence and symmetry at least half the intersection has
$SZ\le0$, and then $\abs T<0.01$. Thus $P(T\ge\xi)\le0.41$,
and the same bound holds for $S$. For the last row put
$p=P(X\ge\xi)$. Cauchy--Schwarz gives
$\EE(X-\xi)_+\le\sqrt{qp/2}-\xi p$.
Since $0.2015-2.36\xi\ge0$ in this cell, insert $p\le1/2$
after combining the first two terms. We used $\sqrt q<0.01439$.
All the strict inequalities defining the central event leave the
boundary atoms in the crossing price.

\paragraph{9. A rational comparison.}
Let $A(x)=3.42x^2-0.03x-10^{-9}$. Collecting
\eqref{eq:translation-R} and the two prices gives the following lower
bounds for $\nk(x)$.
\begin{align*}
 & A(x)-L_D-\tfrac12s^2(20x+0.065)-J(x) &&(0<x<0.05),\\
 & A(x)-0.000167-0.000087(32x+0.86)-0.000035-J(x)
               &&(0.05\le x<\bref).
\end{align*}
Use $L_D\le0.000167$ and $s^2\le0.000174$ throughout. For the
smaller value of $C_0$ on $x<0.02$, use $L_D<10^{-6}$ and
$s^2<2.74\cdot10^{-7}$. In the first line $J(x)$ is the
corresponding bound from the preceding paragraph for $x<0.05$.

Subtract $0.004416(0.1475+6x)^2$ for $x<0.05$,
and $0.004416\cdot0.8825^2$ for $x\ge0.05$. This suffices by
\eqref{eq:translation-upper}. On $(0,0.02)$ the two remaining
quadratics have minima greater than $-0.000390687$ and
$-0.000206739$, respectively. On the other cells the result is
positive. On $[0.05,0.14]$ multiply first by $r^2$, which is strictly
positive there. The Bernstein coefficients on the four closed cells
have the following lower bounds, in order from left to right:
\[
 0.0001445,\qquad 0.000009775,\qquad 0.002126,\qquad 0.000969 .
\]
In the last cell the right endpoint can be taken to be $0.16020$.
One can reproduce these comparisons with
\file{checks/translation_budget.py} using only integer arithmetic.
Lean proves \eqref{eq:translation-n} from the piecewise bounds
in \id{Ruler170.Translation.pointwise}. The proof of the quartic
identity includes all five rational coefficients.

\paragraph{10. Integration and the Lean interface.}
For either budget let $P$ denote the share of the quadratic form
in the $F_i$, including the two projections, and let $l$ be the
corresponding sum of mixed terms. By the definition of the dual norm
and Cauchy--Schwarz in the mixture,
\[
 l(t)^2\le 4P\,Q_*(t),\qquad
 Q_*=Q\ \text{for the gap},\qquad Q_*=(1.08(4.5+3.6))^2\
          \text{for the excess}.
\]
Indeed the minimum of $P+\lambda l+\lambda^2\sum_i\eta_i
\Qst(L_i)$ is nonnegative by completing the square componentwise,
for every real $\lambda$. Replace each cost by its upper bound and
take the discriminant, including the case of zero leading coefficient.
For the gap take $\nu=a_1G$, $m=\gamma$, $n=\nk$ and
$B=\Egap+\gamma\norm{\fL}^2$. For the excess use
$\nu=a_1 e$, $m=\mass e$, $n=\Ce$ and
$B=\Eexc+a_1\int k\conv y\dd e+0.00107\norm{\fL}^2$.
The first parts of Theorems~\ref{thm:gap} and~\ref{thm:excess}
give $\int(n+l)\dd\nu\le a_1 B$. The functions are bounded and
measurable by the formulas of this appendix.
Since $\nu(\R)=a_1m$, put $C=C_0$ in the first case and $C=0$
in the second. Then
\[
 m Q_*(t)\le n(t)+C\one_{(0,0.02)}(t),\qquad
 0\le P+ml(t)+m^2Q_*(t)
\]
for $\nu$-almost every $t$. Integration gives
$-C\nu((0,0.02))\le a_1(B+P)$ when $m>0$.
When $m=0$ the measure vanishes and $B\ge0$ directly.
Use (D10) in the first case and divide by $a_1>0$. This proves
\eqref{eq:gap-final} and \eqref{eq:gap-excfinal}, completing the proof
of Theorem~\ref{thm:translation}.

The declarations \id{Translation.GapData} and
\id{Translation.ExcessData} take the linear integral estimates,
the pointwise bounds and the Cauchy bounds as inputs.
\id{Translation.integrate} proves the mass argument, including the
empty part, and \id{Dual.estimates} applies it to the restricted cross
measure and its overflow. Here the namespace prefix is \id{Ruler170}.
The construction of these inputs uses the paper and the numerical checks.

\subsection{The arithmetic of the assembly}\label{app:gap-assembly}

\begin{certificate}{assembly}{Constants of Section~\ref{sec:assembly}}\label{cert:assembly}
\certfield{Statement} (a) $0.041-0.0158-0.010-0.004416-0.00894-0.00107=\frac{387}{500000}$, $1-0.5-0.3=0.2$, $0.25-0.20-0.05=0$.
(b) $\ee^{-2\bref}e_0+\cosh(4(\frac12-\bref+0.055))e_2\le1.0386765\cdot10^{-3}$ and $\ee^{0.22}\le1.2461<\kappa$.
(c) With the certified values of $\bcl$ and $C_0$ for each range of $V$,
\begin{align*}
 \bcl-5.70\,C_0&\ge0.301695&&\text{on }[\Vs,\Vo],\\
 \bcl-5.70\,C_0&\ge0.207420&&\text{on }[\Vm,\Vs],\\
 \bcl-5.70\,C_0&\ge0.249256&&\text{on }(0,7.184375\cdot10^{-12}] .
\end{align*}
(d) The closed ranges of $V$ used in Theorems~\ref{thm:kernels}, \ref{thm:cluster}, \ref{thm:gap}, \ref{thm:excess} cover $[0,\Vo]$; in particular $\Vm=\theta(0.055/41002)^2<\theta(0.055/20000)^2=7.184375\cdot10^{-12}$, and the two-component range starts exactly at $\Vm$.
\certfield{Arithmetic} Exact rational arithmetic for (a), (d) and for the subtraction in (c); the inputs of (c) are the stored lower bounds of $\bcl$ and upper bounds of $C_0$, read as exact dyadic numbers. Ball arithmetic for (b).
\certfield{Success} All comparisons return true. The printed values of (c) are $0.3016954\ldots$, $0.2074207\ldots$, $0.2492564\ldots$
\certfield{Used in} Section~\ref{sec:assembly}.
\end{certificate}

\providecommand{\Uh}{U_h}
\providecommand{\Qst}{Q^{*}}
\providecommand{\Qg}{\Qst_{\mathrm g}}
\providecommand{\Qe}{\Qst_{\mathrm e}}
\providecommand{\Wa}{W_{\alpha'}}
\providecommand{\nk}{n_k}
\providecommand{\Ce}{C_{\mathrm e}}
\providecommand{\Dq}{\mathsf D}
\providecommand{\prf}{\mathsf p}
\providecommand{\EE}{\mathsf E}
\providecommand{\Rt}{\mathsf R'}
\providecommand{\ta}{\tilde a}\providecommand{\tb}{\tilde b}\providecommand{\tih}{\tilde h}
\providecommand{\tw}{\tilde w}\providecommand{\tp}{\tilde p}
\providecommand{\tY}{\widetilde Y}             
\providecommand{\tW}{\widetilde W}             
\providecommand{\strp}{\varsigma}              
\providecommand{\PC}{\mathrm{PC}}              

\section{From the stored approximations to the exact functions}\label{app:transfer}

The certificates of Appendices~\ref{app:cluster} and~\ref{app:gapexcess} do not compute with the exact functions $h,p,W,Y$, which are only known as solutions of equations. They compute with the piecewise polynomials $\tih,\tp,\tW,\tY$ and the rational numbers $\ta,\tb$ of Appendices~\ref{app:reference} and~\ref{app:auxiliary}. This appendix bounds the error that is made in this way. The errors are below $10^{-14}$, and every certificate has room for them; but an inequality for the exact problem is only proved when the room has been compared with a proved bound.

Section~\ref{app:transfer-notation} collects the errors that are already known. Section~\ref{app:transfer-breaks} locates the break points of the exact functions. Section~\ref{app:transfer-apriori} contains a priori bounds for their derivatives, and Section~\ref{app:transfer-second} the errors of $p''$ and $Y''$. Sections~\ref{app:transfer-large} and~\ref{app:transfer-small} treat the two regimes of the gap and excess certificates, and Section~\ref{app:transfer-summary} contains the summary with all margins.

\subsection{Errors and strips}\label{app:transfer-notation}

Recall the defining equations: $h$ is continuous on $[\bref,1]$, $h(\bref)=0$, and
\begin{equation}\label{eq:transfer-equations}
\begin{gathered}
 \aref h+h\ac h=1\ \text{ on }[\bref,1],\qquad \aref W+h\conv W=1\ \text{ on }[\bref,\infty),\\
 \aref p+h\ac p+p\ac h=-h\ \text{ on }[\bref,1],\qquad \aref Y+S_h^TY=\mathcal R:=W+W\conv p\ \text{ on }[\bref,\tfrac65].
\end{gathered}
\end{equation}
$h$ and $p$ vanish outside $[\bref,1]$, $Y$ vanishes outside $[\bref,\frac65]$, and $W$ is even and vanishes on $(-\bref,\bref)$. The approximations satisfy the same equations, with $\ta,\tb$, up to small residuals. The numbers $E_a\ge\abs{\aref-\ta}$ and $E_b\ge\abs{\bref-\tb}$ are those of \eqref{eq:reference-errors},
\[
 E_a\le8.474\cdot10^{-34},\qquad E_b\le1.46225\cdot10^{-33},\qquad a_-:=\ta-E_a,\qquad \ell_0:=1-\tb+E_b .
\]

\paragraph{Strips.} A break point of an exact function has the form $m+k\bref$, and it is approximated by the partition point $m+k\tb$. For the orders of differentiation that we need, $\abs k\le3$ (Proposition~\ref{prop:transfer-breaks}). The \emph{strip} of this point is the interval of radius $8E_b$ around $m+k\tb$; its width is
\[
 \strp:=16E_b\le2.340\cdot10^{-32}.
\]
It contains the exact break point and at least $5E_b$ on either side of it. Outside the strips the errors of $F$, $F'$, $F''$ are bounded by the numbers $E_F,E_{F'},E_{F''}$ of Table~\ref{tab:transfer-errors}. The scripts may use $1.463\cdot10^{-33}$ in place of $B_0=1.46225\cdot10^{-33}$, enlarging the strip estimates there. The points $1$ and $\frac65$ do not depend on $\bref$; there the exact function and its approximation break at the same place, and no strip is needed. At the other partition points the exact functions are smooth, and the approximations have jumps that come from rounding. The sums of these jumps are at most
$1.2\cdot10^{-43}$ for $\tih$, $1.0\cdot10^{-42}$ for $\tp$, $3.6\cdot10^{-33}$ for $\tW$, $6.8\cdot10^{-31}$ for $\tY$, and for the first derivatives $1.1\cdot10^{-39}$ ($\tih'$), $1.4\cdot10^{-38}$ ($\tp'$), $4.1\cdot10^{-30}$ ($\tW'$), $6.3\cdot10^{-27}$ ($\tY'$).

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}llllll@{}}
\toprule
function & on & $E_F$ & $E_{F'}$ & $E_{F''}$ & source\\
\midrule
$h$ & $[\bref,1]$ & $4.479\cdot10^{-33}$ & $5.031\cdot10^{-32}$ & $8.307\cdot10^{-31}$ & Prop.~\ref{prop:reference-transfer}\\
$\phi=h\ac h$ & $(0,1]$ & $1.430\cdot10^{-32}$ & $2.860\cdot10^{-32}$ & $5.131\cdot10^{-31}$ & Prop.~\ref{prop:reference-transfer}\\
$W$ & $[\bref,1]$ & $9.408\cdot10^{-32}$ & $1.071\cdot10^{-29}$ & $3.254\cdot10^{-26}$ & Prop.~\ref{prop:reference-transfer}\\
$W$ & $[1,5]$ & $2.973\cdot10^{-27}$ & $2.271\cdot10^{-26}$ & $2.160\cdot10^{-25}$ & Prop.~\ref{prop:reference-transfer}\\
$\U$ & $(0,\bref)$ & $9.444\cdot10^{-32}$ & $5.725\cdot10^{-31}$ & $5.473\cdot10^{-29}$ & Prop.~\ref{prop:reference-transfer}\\
$\U$ & $(-4,0)$ & $4.640\cdot10^{-27}$ & $3.545\cdot10^{-26}$ & $3.371\cdot10^{-25}$ & Prop.~\ref{prop:reference-transfer}\\
$p$ & $[\bref,1]$ & $8.263\cdot10^{-31}$ & $1.878\cdot10^{-29}$ & $2.921\cdot10^{-28}$ & Prop.~\ref{prop:reference-transfer}, \ref{prop:transfer-second}\\
$Y$ & $[\bref,\frac65]$ & $1.414\cdot10^{-25}$ & $1.211\cdot10^{-24}$ & $3.322\cdot10^{-23}$ & \eqref{eq:auxiliary-errors}, \eqref{eq:response-first}, Prop.~\ref{prop:transfer-second}\\
$\zeta$ & $(0,\frac65]$ & $2.714\cdot10^{-25}$ & $7.310\cdot10^{-25}$ & $4.969\cdot10^{-24}$ & Cert.~\ref{cert:auxiliary-Y}\\
\bottomrule
\end{tabular}
\caption{Error allowances outside the strips. The calculations in Appendices~\ref{app:reference} and~\ref{app:auxiliary} prove the individual inequalities before rounding. They can give smaller errors.}
\label{tab:transfer-errors}
\end{table}

For $p'$ use the last estimate in Proposition~\ref{prop:reference-transfer}.
For $Y'$ and the first two derivatives of $\zeta$ we use the rational
bounds in \eqref{eq:response-first}--\eqref{eq:response-second}. These
bounds suffice even for the unrounded entries of the transfer calculation.

\paragraph{Elementary rules.} We use the following estimates without further mention.

\begin{lem}\label{lem:transfer-rules}
Let $F$ be one of the functions above, $\widetilde F$ its approximation, $\mu$ the number of strips that are met, and $B_F:=\sup\abs F+\sup\abs{\widetilde F}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $x$ and $\tilde x$ lie on the same side of the exact and of the approximate break point, respectively, with $\abs{x-\tilde x}\le3E_b$. Then $\abs{F(x)-\widetilde F(\tilde x)}\le E_F+\strp(\sup\abs{F'}+\sup\abs{\widetilde F'})+(\text{jumps of }\widetilde F)$. This holds also for the one-sided limits at the break points.
\item $\int_J\abs{F-\widetilde F}\le\abs J\,E_F+\mu\strp B_F$.
\item If $G$ is bounded and integrable, then $\sup\abs{G\conv F-G\conv\widetilde F}\le\norm G_1E_F+\mu\strp\norm GB_F$.
\item $\norm{F\ac G-\widetilde F\ac\widetilde G}\le\norm{F-\widetilde F}_1\norm G+\norm{\widetilde F}\,\norm{G-\widetilde G}_1$, and the same with the roles of the two norms exchanged. No strips remain, because correlations of bounded functions are continuous.
\end{enumerate}
\status{paper}
\end{lem}

\begin{proof}
(i) If one of the two points is in a strip, go from $x$ and from $\tilde x$ to the edge of the strip on the common side. Both paths have length at most $8E_b+3E_b<\strp$, and at the edge the bound $E_F$ holds. If neither is in a strip, one step from $x$ to $\tilde x$ suffices. (ii) Split $J$ into the strips and the rest. (iii) and (iv) follow from (ii) and the triangle inequality.
\end{proof}

\subsection{The break points of the exact functions}\label{app:transfer-breaks}

For a finite set $T$ let $\PC^K(T)$ be the set of functions on $\R$ that are $C^K$ outside $T$ and whose derivatives up to order $K$ have one-sided limits at the points of $T$. Let $[f]_x:=f(x+)-f(x-)$, and let $\{f'\}$ be the derivative away from the jumps.

\begin{lem}[Jumps of a convolution]\label{lem:transfer-conv}
Let $f\in\PC^K(T)$, $g\in\PC^K(T')$ have compact support, $K\ge1$. Then $f\conv g$ is continuous and belongs to $\PC^{K+1}(T+T')$, and for $1\le j\le K+1$
\[
 \bigl[(f\conv g)^{(j)}\bigr]_z=\sum_{x+y=z}\ \sum_{i+l=j-1}[f^{(i)}]_x\,[g^{(l)}]_y .
\]
\status{paper}
\end{lem}

\begin{proof}
Write $f=\sum_{x\in T}\sum_{i\le K}[f^{(i)}]_x\frac{(\cdot-x)_+^i}{i!}+f_0$ with $f_0\in C^K(\R)$, and $g$ in the same way; all functions vanish far to the left, so the convolutions exist. First,
\[
 \frac{(\cdot-x)_+^i}{i!}\conv\frac{(\cdot-y)_+^l}{l!}=\frac{(\cdot-x-y)_+^{i+l+1}}{(i+l+1)!},
\]
which is smooth outside $x+y$ and has there the single jump $1$ in the derivative of order $i+l+1$. The convolution of $(\cdot-x)_+^i/i!$ with $g_0$ is an $(i+1)$-fold primitive of a translate of $g_0$, hence $C^{K+1}$. Finally $(f_0\conv g_0)^{(2K)}=f_0^{(K)}\conv g_0^{(K)}$ is continuous and $2K\ge K+1$.
\end{proof}

\begin{prop}[Break points]\label{prop:transfer-breaks}
The functions $h,p$ on $[\bref,1]$, $W$ on every bounded interval, $Y$ on $[\bref,\frac65]$, $\phi$ on $(-1,1)$ and $\zeta$ on $(0,\frac65)$ are piecewise $C^K$ for every $K$. The points at which their derivatives of order at most $4$ may jump are contained in the sets of Table~\ref{tab:transfer-breaks}. Consequently:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every break point $m+k\bref$ of order at most $3$ has $\abs k\le3$, the number $m+k\tb$ is a partition point of the approximation, and the two points differ by at most $3E_b\le4.39\cdot10^{-33}$; for orders at most $2$ by at most $2E_b$;
\item two different break points of order at most $3$ of one function have distance at least $0.0398$, so that each strip contains exactly one of them.
\end{enumerate}
\status{paper + Certificate~\ref{cert:transfer}}
\end{prop}

\begin{table}[htb]
\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lllllll@{}}
\toprule
 & on & order $0$ & order $1$ & order $2$ & order $3$ & order $4$\\
\midrule
$h$ & $(0,2)$ & $1$ & $b$ & $b,1-b$ & $b,1-b$ & $b,1-2b,1-b$\\
$\phi$ & $(-1,1)$ & none & $0$ & $\pm(1-b)$ & $0,\pm b,\pm(1-b)$ & adds $\pm(1-2b)$\\
$W$ & $\abs x<1+2b$ & $\pm b$ & $\pm b,\pm(1-b)$, & adds $\pm2b$ & adds $\pm(1-2b),\pm1$ & adds $\pm3b$\\
 & & & \quad$\pm(1+b)$ & & & \\
$p$ & $(0,2)$ & $b,1$ & $b,1-b$ & $b,1-b$ & $b,1-2b,1-b$ & adds $2b$\\
$Y$ & $(0,2)$ & $b,\frac65$ & $b,2b,1-b$, & adds $1-2b,1$ & adds $3b$ & not needed\\
 & & & \quad$1+b,\frac65$ & & & \\
$\zeta$ & $(0,\frac65)$ & none & $2b,1-b,1+b$ & adds $b,1-2b,1$ & adds $3b$ & not needed\\
\bottomrule
\end{tabular}
\caption{Points at which a derivative of the given order may jump. ``Adds'' refers to the column on the left. At $b$ the point is the end at which $h$, $p$, $W$, $Y$ begin.}
\label{tab:transfer-breaks}
\end{table}

\begin{proof}
\emph{Start.} On $[1-\bref,1]$ we have $h=1/\aref$. Suppose that $h$ is $C^1$ on $[s,1]$ with $\bref<s\le1-\bref$. For $t\in[\max(\bref,s-\bref),1-\bref]$ all arguments $x+t$ with $x\ge\bref$ are at least $s$, and $\aref h'(t)=\frac1{\aref}h(1-t)-\int_{\bref}^{1-t}h(x)h'(x+t)\dd x$ is continuous in $t$; at $t=1-\bref$ it is $h(\bref)/\aref=0$. In steps of length $\bref$ one reaches $\bref$, so $h$ is $C^1$ on $[\bref,1]$. Next, $h\conv W$ is continuous, hence $W$ is continuous on $[\bref,\infty)$, and $(h\conv W)'=\{h'\}\conv W-\frac1{\aref}W(\cdot-1)$ is continuous outside $1\pm\bref$. In the same way $p$ and $Y$ are continuous on their intervals, and their derivatives are continuous outside $1-\bref$ and outside $2\bref,1-\bref,1+\bref$, respectively.

\emph{Induction.} If $h,W,p,Y$ are piecewise $C^K$, then by Lemma~\ref{lem:transfer-conv} all convolutions in \eqref{eq:transfer-equations} are piecewise $C^{K+1}$ (a correlation is a convolution with a reflected function), and the equations transfer this to the functions themselves on their intervals. The jumps of order $j$ of $h,W,p,Y$ are therefore produced by jumps of orders $i+l=j-1$, or they sit at the ends $\bref,1,\frac65$ of the intervals. As $h$ and $p$ are constant on $[1-\bref,1]$, only the functions themselves jump at $1$. If $W$ is cut off at a point $X$, new break points appear only at $X$ and to the right of $X+\bref$, so the cut has no effect inside $(-X,X)$.

\emph{Enumeration.} The recursion is carried out with the labels $m+k\bref$, which are added exactly. Only the decision whether a label lies in the interval of the second column uses the numerical value of $\bref$, enclosed in $[\tb-E_b,\tb+E_b]$; all these comparisons are strict. The result is Table~\ref{tab:transfer-breaks}. For (i) each number $m+k\tb$ is compared, as a rational number, with the stored list of partition points. For (ii) the smallest distance is that of $1+\bref$ and $\frac65$; all others are at least $0.1601$.
\end{proof}

On $(-5,5)$, $W$ has $22$ break points of order at most $3$ (with $\abs k\le2$), and $W'$ jumps only at $\pm\bref$, $\pm(1-\bref)$, $\pm(1+\bref)$. As a control, the jump formula of Lemma~\ref{lem:transfer-conv}, evaluated with the one-sided values at $\bref$ only, reproduces all jumps of the approximations in orders $0$ to $3$ up to $2.4\cdot10^{-20}$, and at all other partition points the jumps of the approximations are below $6.9\cdot10^{-20}$.

\subsection{A priori bounds for the derivatives}\label{app:transfer-apriori}

The rules of Lemma~\ref{lem:transfer-rules} need bounds for the derivatives of the \emph{exact} functions, also inside the strips. We obtain them in two steps. The first bounds are crude but use nothing about the approximations of the derivatives; they are multiplied by the width of a strip and serve to pass to the sharp ones.

Differentiate the equations once more. A derivative of a convolution may be put on either factor, and then the jumps of this factor contribute. Outside the break points this gives, in addition to \eqref{eq:reference-derivs}, \eqref{eq:auxiliary-dWp}, \eqref{eq:auxiliary-dST}, the formulas
\begin{subequations}\label{eq:transfer-derivs}
\begin{align}
 \aref h'''(t)={}&\int h'(x)h''(x+t)\dd x+\tfrac1{\aref}h''(1-t),\label{eq:transfer-h3}\\
 \aref p''(t)={}&-h''(t)+\int\bigl[h'(x)p'(x+t)+p'(x)h'(x+t)\bigr]\dd x\notag\\
 &+p(\bref)h'(\bref+t)+\tfrac1{\aref^2}h'(1-t)-\tfrac1{\aref}p'(1-t),\label{eq:transfer-p2}\\
 (W\conv p)''(x)={}&\int W''(x-y)p(y)\dd y+\sum_c[W']_c\,p(x-c)+W(\bref)\bigl[p'(x-\bref)-p'(x+\bref)\bigr],\label{eq:transfer-R2}\\
 (S_h^TY)''(x)={}&\int Y(t)\bigl[h''(x-t)+h''(x+t)\bigr]\dd t+h'(\bref)Y(x-\bref)\notag\\
 &-\tfrac1{\aref}\bigl[Y'(x-1)-Y'(1-x)\bigr],\label{eq:transfer-S2}\\
 \aref Y''={}&W''+(W\conv p)''-(S_h^TY)''.\label{eq:transfer-Y2}
\end{align}
\end{subequations}
For \eqref{eq:transfer-p2} differentiate \eqref{eq:reference-dp}. In $\int h'(x)p(x+t)\dd x$ the derivative is put on $p$, whose jumps are $p(\bref)$ at $\bref$ and $1/\aref^2$ at $1$; this gives $\int h'(x)p'(x+t)\dd x+p(\bref)h'(\bref-t)+\aref^{-2}h'(1-t)$, and $h'(\bref-t)=0$. In $-\int p(x)h'(x+t)\dd x=-\int p(y-t)h'(y)\dd y$ it is again put on $p$, which gives $\int p'(x)h'(x+t)\dd x+p(\bref)h'(\bref+t)+\aref^{-2}h'(1+t)$, and $h'(1+t)=0$. In \eqref{eq:transfer-R2} the derivatives are put on $W$; $c$ runs over the points where $W'$ jumps, and $[W']_{\pm\bref}=W'(\bref)$, $[W']_{\pm(1-\bref)}=-W(\bref)/\aref^2$, $[W']_{\pm(1+\bref)}=W(\bref)/\aref^2$. In \eqref{eq:transfer-S2} they are put on $h$, with $[h]_1=-1/\aref$ and $[h']_{\bref}=h'(\bref)$; the term $h'(\bref)Y(\bref-x)$ vanishes for $x>0$. At most one of $Y'(x-1)$, $Y'(1-x)$ is different from $0$. One more differentiation gives $p'''$, $W'''$ and $Y'''$ in the same way.

As a protection against errors in these formulas, both sides of \eqref{eq:reference-dp}, \eqref{eq:transfer-p2}, \eqref{eq:transfer-R2}, \eqref{eq:transfer-S2} and \eqref{eq:transfer-Y2} were evaluated for the approximations at $18$ to $21$ points, with points between any two break points. They agree up to $5.3\cdot10^{-41}$, $2.1\cdot10^{-37}$, $4.6\cdot10^{-29}$, $2.6\cdot10^{-39}$, $1.4\cdot10^{-25}$, which is the size of the residuals and rounding jumps.

\begin{lem}[A priori bounds]\label{lem:transfer-apriori}
The exact functions satisfy the bounds of Table~\ref{tab:transfer-sups}, on both sides of every break point.
\status{paper + Certificate~\ref{cert:transfer}}
\end{lem}

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}lllllll@{}}
\toprule
$F$ & on & $\sup\abs F$ & $\sup\abs{F'}$ & $\sup\abs{F''}$ & $\sup\abs{F'''}$ & $\sup\abs{F''''}$\\
\midrule
$h$ & $[\bref,1]$ & $1.595913$ & $3.454309$ & $8.797906$ & $38.107$ & $199.9$\\
$\phi$ & $(0,1)$ & $1.258297$ & $2.164473$ & $5.512775$ & $28.09$ & \\
$W$ & $[\bref,1+2\bref]$ & $1.298276$ & $2.920980$ & $12.945000$ & $57.929$ & $431.1$\\
$W$ & $[1,5]$ & $1.298276$ & $2.920980$ & $12.945000$ & $56.373$ & $431.1$\\
$p$ & $[\bref,1]$ & $5.282905$ & $24.289079$ & $92.626440$ & & \\
$Y$ & $[\bref,\frac65]$ & $5.895825$ & $36.368699$ & $152.089369$ & & \\
$\zeta$ & $(0,\frac65]$ & $4.608151$ & $20.323867$ & $82.832824$ & & \\
\midrule
\multicolumn{7}{@{}l}{crude bounds, used only inside the strips}\\
$h$ & & $1.596$ & $8.131$ & $62.13$ & $474.8$ & \\
$W$ & $[\bref,1.32]$ & $13.88$ & $106.0$ & $1604.9$ & $16122$ & \\
$p$ & & $5.283$ & $80.26$ & $1688.6$ & $21295$ & \\
$Y$ & & $1046.0$ & $15155$ & $2.637\cdot10^5$ & $3.008\cdot10^6$ & \\
\bottomrule
\end{tabular}
\caption{A priori bounds for the exact functions, valid on both sides of every break point.}
\label{tab:transfer-sups}
\end{table}

\begin{proof}
\emph{Crude bounds.} Take absolute values in the formulas for the derivatives. We write $\sigma_j(F)$ for a bound of $\abs{F^{(j)}}$, $T:=\TV(h)\le3.1923$ (with the jump at $1$), $\int\abs{h'}\le T$ and $H:=\int h\le0.93442$. Then
\begin{gather*}
 \sigma_1(h)=\frac{T\sigma_0(h)}{a_-},\qquad \sigma_{j+1}(h)=\frac{\sigma_j(h)}{a_-}\Bigl(T+\frac1{a_-}\Bigr)\quad(j=1,2),\\
 \sigma_1(p)=\frac1{a_-}\Bigl[\sigma_1(h)+2T\sigma_0(p)+\frac{\sigma_0(p)}{a_-}\Bigr],\\
 \sigma_2(p)=\frac1{a_-}\Bigl[\sigma_2(h)+(T+\ell_0\sigma_1(h))\sigma_1(p)+\sigma_0(p)\sigma_1(h)+\frac{\sigma_1(h)}{a_-^2}+\frac{\sigma_1(p)}{a_-}\Bigr],
\end{gather*}
and similarly for the remaining entries. For $W$ and $Y$ the start is $\sigma_0(W)=\Rt$ and $\sigma_0(Y)=\Rt\sigma_0(\mathcal R)$ on $[\bref,1]$, where the equations have the form $(\aref+S_h^T)v=\text{right side}$ and $\Rt=4.44929$ is the bound of Certificate~\ref{cert:reference-norms} for the inverse. Two steps of length $\bref$ to the right, $\sigma_0\mapsto\max(\sigma_0,(\sup\abs{\text{right side}}+H\sigma_0)/a_-)$, cover $[\bref,1+2\bref]$.

\emph{Sharp bounds up to order two.} Outside the strips $\abs{F^{(j)}}\le\sup\abs{\widetilde F^{(j)}}+E_{F^{(j)}}$. From a point inside a strip one reaches its edge, on the same side of the break, by a path of length at most $\strp$. So
\[
 \sup\abs{F^{(j)}}\le\sup\abs{\widetilde F^{(j)}}+E_{F^{(j)}}+\strp\,\sigma_{j+1}(F),\qquad \strp\,\sigma_{j+1}(F)\le7.1\cdot10^{-26}.
\]
The error bounds $E$ are proved in the order $E_{p'}$, $E_{(W\conv p)'}$, $E_{Y'}$, $E_{p''}$, $E_{\mathcal R''}$, $E_{Y''}$, and each uses only a priori bounds that are available at this stage. So there is no circle.

\emph{Third and fourth derivatives of $h$.} Let $H_j:=\sup\abs{h^{(j)}}$. By \eqref{eq:transfer-h3} and $\int\abs{h'}\le1.596289$ we have $H_3\le\kappa_hH_2$ with $\kappa_h=(1.596289+1/a_-)/a_-$, and $H_2\le\sup\abs{\tih''}+E_{h''}+\strp H_3$. Hence $H_2\le(\sup\abs{\tih''}+E_{h''})/(1-\strp\kappa_h)\le8.797906$ and $H_3\le44.83$. Now evaluate the right side of \eqref{eq:transfer-h3} with the approximations, as an exact piecewise polynomial. The error is at most $1.04\cdot10^{-29}$, and the supremum gives $H_3\le38.107$. Differentiating \eqref{eq:transfer-h3},
\begin{equation}\label{eq:transfer-h4}
 \aref h''''(t)=-\int h''(x)h''(x+t)\dd x-h'(\bref)h''(\bref+t)-\tfrac1{\aref}h'''(1-t),
\end{equation}
and with $\int\abs{h''}\le3.864858$ we get $H_4\le(3.864858\,H_2+H_1H_2+H_3/a_-)/a_-\le199.9$. For $\phi$, the bounds up to order two are obtained as above, and $\phi'''(t)=-\int h'(x)h''(x+t)\dd x-\frac1{\aref}h''(1-t)$ gives $\abs{\phi'''}\le(1.596289+1/a_-)H_2\le28.09$.

\emph{Third and fourth derivatives of $W$.} Let $N_j$ be the supremum of $\abs{W^{(j)}}$ over $(-5,5)$ outside the break points. For $x>\bref$, by \eqref{eq:reference-ddW},
\begin{align}
 \aref W'''(x)={}&-(\{h''\}\conv\{W'\})(x)-h'(\bref)W'(x-\bref)\notag\\
 &-W(\bref)\bigl[h''(x-\bref)-h''(x+\bref)\bigr]+\tfrac1{\aref}W''(x-1),\label{eq:transfer-W3}\\
 \aref W''''(x)={}&-(\{h''\}\conv\{W''\})(x)-\sum_c[W']_c\,h''(x-c)-h'(\bref)W''(x-\bref)\notag\\
 &-W(\bref)\bigl[h'''(x-\bref)-h'''(x+\bref)\bigr]+\tfrac1{\aref}W'''(x-1).\label{eq:transfer-W4}
\end{align}
For $x\in(\bref,5)$ all arguments of $W$ lie in $(-5,5)$, and $W$ is even. So the first formula gives
\[
 N_3\le\frac{3.864858+H_1}{a_-}N_1+\frac{2W(\bref)H_2}{a_-}+\frac{N_2}{a_-^2},
\]
and together with $N_j\le\sup\abs{\tW^{(j)}}+E_{W^{(j)}}+\strp N_{j+1}$ for $j=1,2$ we obtain $N_1\le2.920980$, $N_2\le12.945000$ and $N_3\le71.64$. The sum of the jumps $\abs{[W']_c}$ is at most $5.536943$. Hence
\begin{equation}\label{eq:transfer-N4}
 N_4\le\frac1{a_-}\Bigl[3.864858\,N_2+5.536943\,H_2+H_1N_2+2W(\bref)H_3+\frac{N_3}{a_-}\Bigr]\le431.1 .
\end{equation}
The five terms, divided by $a_-$, are at most $79.9$, $77.8$, $71.4$, $19.7$ and $182.5$. The sharper values of $\sup\abs{W'''}$ in the table are found as for $h$: the right side of \eqref{eq:transfer-W3} is evaluated exactly for the approximations, with an error of at most $1.02\cdot10^{-24}$, and the strips cost $4\strp N_4$.
\end{proof}

The approximations themselves have $\sup\abs{\tih'''}=38.106\ldots$, $\sup\abs{\tW'''}=57.928\ldots$ on $[\tb,1+2\tb]$ and $56.372\ldots$ on $[1,5]$. This is a consistency check of \eqref{eq:transfer-h3} and \eqref{eq:transfer-W3}. The bounds for $W'''$ and $W''''$ are used in Certificate~\ref{cert:cluster-transfer}, where a comparison of second and third derivatives enters the strips.

\subsection{The second derivatives of \texorpdfstring{$p$}{p} and \texorpdfstring{$Y$}{Y}}\label{app:transfer-second}

\begin{prop}\label{prop:transfer-second}
Outside the strips at $\bref$, $1-\bref$ one has $\abs{p''-\tp''}\le2.921\cdot10^{-28}$ on $(\bref,1)$, and outside the strips at $\bref$, $2\bref$, $1-2\bref$, $1-\bref$, $1+\bref$ one has $\abs{Y''-\tY''}\le3.322\cdot10^{-23}$ on $(\bref,\frac65)$. Inside the strips, for arguments on the same side of the break point, the bounds are $8.028\cdot10^{-28}$ and $3.329\cdot10^{-23}$.
\status{paper + Certificate~\ref{cert:transfer}}
\end{prop}

\begin{proof}
Use the notation of Appendix~\ref{app:auxiliary}, in particular $l_h,l_p$
for the integral errors of the first derivatives and $b_p=p_0+47B$ for
the error of the trace at the moving endpoint. Apply \eqref{eq:transfer-p2}
to each pair. The two integral differences are bounded by $2(Ll_p+25l_h)$,
using $\abs{\tp'}<25$. The terms at $1-t$ are compared on the same side
because $t$ is outside the two strips. For $h'(\bref+t)$ use
$h_1+9B$. Indeed, both shifted points lie strictly to the right of the
respective left endpoints, and the exact $h'$ extends continuously through
$1-\bref$ with Lipschitz bound $9$. The same-argument comparison with
$\tih'$ is valid there as well, by \eqref{eq:reference-derivs} and the
bounds of Proposition~\ref{prop:reference-transfer}.

In the approximate identity the extra terms on the right arise from
$r_4''$ and the rounding jumps of the two factors. To see the latter,
differentiate once on each factor in both correlations. An internal
jump then multiplies a regular first derivative, and two jumps yield
only a point mass. Count also the left trace of $\tih$ in $j_h$.
The bound $\norm{r_4''}\le10^{-32}$ is checked by \file{checks/reference.py}.
Since $\abs{\tp''}\le100$, subtraction gives
\[
\begin{aligned}
 a_-\abs{p''-\tp''}
 &\le h_2+2(Ll_p+25l_h)+b_p L+P(h_1+9B)\\
 &\quad +H^2h_1+2Hh_0L+Hp_1+25h_0\\
 &\quad +2j_pL+50j_h+100A+10^{-32}.
\end{aligned}
\]
Thus $\abs{p''-\tp''}<8.936\cdot10^{-29}$. For the response use the
mixed derivative formulas \eqref{eq:response-mixed} and the bound
$2.738\cdot10^{-23}$ from \eqref{eq:response-second}. The only possible
moving breaks on the positive interval for that comparison are in the
five listed strips. At $1$ the two fixed breaks agree.

Within a strip take limits at the edge on the required side and add the
width times the sum of the two bounds for the third derivatives. For
$p$ the sum is at most $21295+1500$, and for $Y$ at most
$3.008\cdot10^6+10^5$, by Lemma~\ref{lem:transfer-apriori} and rational
Bernstein bounds on the polynomial pieces. No intervening approximation
node is possible since their adjacent spacings exceed $10^{-20}$. The
script \file{checks/response.py} checks these facts about the polynomials
and the arithmetic with the larger width $16\cdot1.463\cdot10^{-33}$.
\end{proof}

\begin{rem}
With Tables~\ref{tab:transfer-errors} and~\ref{tab:transfer-sups} the suprema, minima and one-sided values of $h,p,W,Y$ and of their first two derivatives in Table~\ref{tab:gap-window}, in the entries $w_c,y_c,h_c,p_c$ of Table~\ref{tab:gap-c2} and in Lemma~\ref{lem:gap-Xi} are valid for the exact functions. They were computed for the approximations; the errors are below $4\cdot10^{-23}$, and all printed numbers were rounded outward by more than this.
\end{rem}

\subsection{The regime \texorpdfstring{$\Vs\le V\le\Vo$}{Vs <= V <= V0}}\label{app:transfer-large}

A tilde over $\nk$, $\Ce$, $L_x$, $E_t$, $\Qg$, $\Qe$ means that the object is formed as in Section~\ref{sec:gapexcess}, with the same $a_1,\gamma$, the same kernel and the same cluster law $k$, but with $\ta,\tb,\tih,\tp,\tW,\tY$ instead of the exact data. In particular $\tilde\alpha'=a_1+\gamma-\ta$; the interval is $\tilde I_\delta=[\tb-\delta,1+\delta]$; $\Lambda(s)=0.055\,\ee^{4(s-\bref)}$ is replaced by $0.055\,\ee^{4(s-\tb)}$; and the orthonormal functions $\tilde\omega_1,\tilde\omega_2$ are formed from the approximations by \eqref{eq:coercivity-omega}. All a priori constants of the computation in Section~\ref{app:gap-large} are taken from the approximations. So the computation is rigorous for the approximate problem, and it remains to compare the two problems.

\begin{thm}[Transfer for {$V\in[\Vs,\Vo]$}]\leavevmode\label{thm:transfer-large}\ignorespaces
Let $V\in[\Vs,\Vo]$, let $M$ be the Legendre kernel for $V$, $(a_1,\gamma)\in\mathcal B$, and let $k$ be any admissible cluster law. For $0<x<\bref$ and $\bref\le t\le1$ put $\tilde x:=\min(x,\tb)$, $\tilde t:=\max(t,\tb)$. Then
\begin{align*}
 \nk(x)&\ge\widetilde{\nk}(\tilde x)-3.1\cdot10^{-26}, &
 \sqrt{\Qg(L_x)}&\le\sqrt{\widetilde\Qg(\widetilde L_{\tilde x})}+2.2\cdot10^{-16},\\
 \Ce(t)&\ge\widetilde{\Ce}(\tilde t)-4.5\cdot10^{-27}, &
 \sqrt{\Qe(E_t)}&\le\sqrt{\widetilde\Qe(\widetilde E_{\tilde t})}+2.2\cdot10^{-15}.
\end{align*}
These numbers include the errors of the truncated series in the program and the effect of the rounding jumps of the approximations on the Lipschitz constants of Lemma~\ref{lem:gap-lipschitz}. The other a priori constants that contain sums over jumps, namely $D_2$ of Lemma~\ref{lem:gap-interpolation} and $\Sigma_0,\Sigma_1$ of Lemma~\ref{lem:gap-Xi}, need no such correction: the program forms these sums over all partition points of the approximations, so that the rounding jumps are included. Hence the allowance $10^{-12}$ in \eqref{eq:gap-large-nlow}, in the lower bound of $\Ce$ and in the upper bounds of $\sqrt{\Qst}$ is sufficient, with a factor of at least $458$.
\status{paper + Certificate~\ref{cert:transfer}}
\end{thm}

\begin{proof}
\emph{1. Coefficients.} $\abs{\alpha'-\tilde\alpha'}\le E_a$. With $\abs{\alpha'}\le0.006212$ this gives an error of at most $4.36\cdot10^{-33}$ for $\hap(1)=1/\aref-\alpha'/\aref^2$, and $6.32\cdot10^{-35}$ for $d_1=\gamma/\aref^2+\alpha^2/(\aref^2a_1)$. By Lemma~\ref{lem:transfer-rules}(i) the errors of $W(\bref)$ and $Y(\bref)$ are at most $2.31\cdot10^{-31}$ and $1.42\cdot10^{-25}$, and that of $\Wa(\bref)$ is at most $8.79\cdot10^{-28}$. The replacement of $\bref$ by $\tb$ in $\Lambda$ changes $\Lambda$ and $\Lambda^{\pm1/2}$ by a factor in $[1-5E_b,1+5E_b]$. The kernels $K$, $\Kl$, $\widetilde K$ do not depend on $\bref$.

\emph{2. Building blocks.} By Lemma~\ref{lem:transfer-rules} and Table~\ref{tab:transfer-errors} the errors are at most
\begin{center}\small
\begin{tabular}{@{}llllll@{}}
\toprule
$W\conv p$ & $Y\ac h$ & $Y\ac p$ & $S_p^TY$ & $1-\U$ on $(-\bref,\bref)$ & $\Uh$\\
$7.09\cdot10^{-27}$ & $1.33\cdot10^{-25}$ & $3.37\cdot10^{-25}$ & $6.74\cdot10^{-25}$ & $4.64\cdot10^{-27}$ & $1.87\cdot10^{-27}$\\
\bottomrule
\end{tabular}
\end{center}
the last two outside the strips. A convolution with $K$ is treated by rule (iii) with $\norm K_1\le\norm\prf_1^2$ and $\sup K\le\delta^{-1}\sup\prf\conv\prf$; a convolution with $\widetilde K$ in the same way, with $\int\widetilde K\le\cosh(\lambda\delta)\norm\prf_1^2$. The largest value of $\sup K$ occurs for G80c and is below $820$, so that a strip contributes less than $2\cdot10^{-29}$ times the size of the function.

\emph{3. The gap integrand.} Use the form $\nk=n_0+2V\int N_x\dd\nu$ of \eqref{eq:gap-large-n0}, \eqref{eq:gap-large-N}. Every term is a coefficient times a function $T$ from the list $\osc(K\conv(1-\U))$, $KW$, $\osc(KW\conv p)$, $\osc(KY\ac\hap)$, $KY$, $\int\beta_x\hap$, $\int_{1-x}^1\Phi_+$, $\Phi_-$, and its error is at most
\[
 \abs{\text{coefficient}}\sup\abs{T-\widetilde T}+\abs{\Delta\,\text{coefficient}}\,\sup\abs T .
\]
The term $\gamma m_x$ is $\gamma$ times a supremum of a positive part and hence changes by at most $\gamma$ times the sup norm of the change of $\Phi_--\alpha'KY$. In the law part every difference quotient satisfies
\[
 \abs{\Dq_y^{T}(z)-\Dq_y^{\widetilde T}(z)}\le\frac2{z^2}\sup\abs{T-\widetilde T},\qquad\text{and}\qquad 2V\int\frac{\dd\nu(z)}{z^2}\le1
\]
for every admissible law. So the error of the law part is at most $2\sum\abs{\text{coefficient}}\sup\abs{T-\widetilde T}$, plus the shift of the coefficients, for all laws at once. No bound for derivatives is needed here.

\emph{4. Points between $\tb$ and $\bref$.} If $\tb<x<\bref$, then $\nk(x)\ge\nk(\tb)-E_b\,l$ with a Lipschitz constant $l$ of $\nk$. Such a constant is found by putting the derivative on the kernels, with $\int\abs{K'}\le4\delta^{-1}\sup\abs{(\prf\conv\prf)'}$, and with the factor $2$ in the law part. It is at most $2.04\cdot10^5$ (for G80c), so that this effect is below $3\cdot10^{-28}$. The same argument applies to $\Ce$ on $[\bref,\tb)$ if $\bref<\tb$, with the constant $9.35\cdot10^4$.

\emph{5. The excess integrand.} $C$ consists of the three convolutions in \eqref{eq:gap-C}. The four costs in \eqref{eq:gap-Ce} are suprema of functions or of positive parts, and hence $1$-Lipschitz in the sup norm; the end points $t-\bref$ of the windows move by at most $E_b$, which costs $E_b$ times a Lipschitz constant.

\emph{6. The couplings.} $\sqrt{\Qst}$ is a norm that is bounded by $\norm\cdot/(2\sqrt r)$ (Lemma~\ref{lem:gap-domain}). There are five contributions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The change of $L_x$ or $E_t$ as a function, with fixed $\omega_i$ and fixed interval, is at most its sup norm times $\abs{I_\delta}^{1/2}/(2\sqrt r)$. The sup norm is found with rule (iii) from $M\conv w_c$, $M\conv y_c$, $M\conv h_c$, $M\conv p_c$, $M\conv W$, etc., with $\norm M_1=\norm\prf_1$, $\sup\abs M=\delta^{-1}\sup\abs{\prf}$. For the part $\Xi$, which is an average of differences of the functions $M\conv\Wa$ and $M\conv\hap$ at two points, the change is at most twice the sup norm of the change of these functions.
\item The change of $\omega_1,\omega_2$. Write $\Qst(L)=\frac{\norm L^2}{4r}-\sum_iw_ic_i^2$ with $c_i=\ip L{\omega_i}$, $w_i=\frac{r_i}{4r(r+r_i)}$. As $\Qst(L)\ge c_i^2/(4(r+r_i))$,
\[
 \Bigl|\frac{\partial\sqrt{\Qst}}{\partial c_i}\Bigr|=\frac{w_i\abs{c_i}}{\sqrt{\Qst}}\le\frac{r_i}{2r\sqrt{r+r_i}} .
\]
The segment between the two pairs $(c_1,c_2)$ stays in the disc $c_1^2+c_2^2\le\norm L^2$, where this holds. So the effect is at most $\sum_i\frac{r_i}{2r\sqrt{r+r_i}}\sup\abs L\int\abs{\omega_i-\tilde\omega_i}$. From the definition \eqref{eq:coercivity-omega}, with $\norm{\tilde f_1}\ge5.7253$ and $\tilde n_2\ge0.28852$, one finds
$\int\abs{\omega_1-\tilde\omega_1}\le1.11\cdot10^{-28}$ and $\int\abs{\omega_2-\tilde\omega_2}\le4.03\cdot10^{-22}$. Moreover $\sup\abs{L_x}\le32.7$ and $\sup\abs{E_t}\le14.9$.
\item The interval. If $\bref<\tb$, then $I_\delta$ contains at its left end an interval $J$ of length at most $E_b$ that is not in $\tilde I_\delta$. The functions $\omega_i$ vanish there. So $\Qst$ increases by $\frac1{4r}\int_J\abs L^2$, and $\sqrt{\Qst}$ by at most $\frac{\sqrt{E_b}}{2\sqrt r}\sup_J\abs L$, where $\sup_J\abs{L_x}\le1.106$ and $\sup_J\abs{E_t}\le10.80$. If $\bref\ge\tb$, use Lemma~\ref{lem:gap-domain}(ii). This contribution is of order $\sqrt{E_b}$ and dominates.
\item Points between $\tb$ and $\bref$: $E_b/(2\sqrt r)$ times a Lipschitz constant of $x\mapsto L_x$ or $t\mapsto E_t$, which is found by putting the derivative on $M$.
\item The Lipschitz constants of the computation count only the jumps listed in Lemma~\ref{lem:gap-lipschitz}. The rounding jumps of the approximations at the other partition points add less than $1.2\cdot10^{-31}$. For $D_2$, $\Sigma_0$ and $\Sigma_1$ nothing has to be added, since there the program counts the jumps of the approximations and of their first derivatives at every partition point. Their contribution is negligible; in the $\delta$-cell and rectangle of the worst gap ratio in Certificate~\ref{cert:gapexcess-large} it is below $10^{-32}$ in $\Sigma_0$ and below $5\cdot10^{-29}$ in $\Sigma_1$.
\end{enumerate}

\emph{7. Truncation.} The program replaces $\widetilde K$ by a polynomial (nine terms of a series in $\lambda\delta$, a Taylor polynomial of degree $34$ of the exponential) and $\Lambda$ by a Taylor polynomial of degree $30$. The first replacement changes $\int\abs{\widetilde K}$ by at most $2.11\cdot10^{-30}$, the second changes $\Lambda$ by a relative error of at most $1.5\cdot10^{-65}$.

Table~\ref{tab:transfer-large} contains the numerical values of all contributions. Their sums are bounded by the numbers of the theorem.
\end{proof}

\begin{table}[htb]
\centering\footnotesize
\begin{tabular}{@{}llllll@{}}
\toprule
$\nk$ & & $\Ce$ & & $\sqrt{\Qst}$ & gap / excess\\
\midrule
$\osc(K\conv(1-\U))$ & $1.098\cdot10^{-26}$ & $K\conv\Uh$ & $2.379\cdot10^{-27}$ & (a) & $3.94\cdot10^{-25}$ / $1.37\cdot10^{-25}$\\
$\alpha'KY\ac\hap$, $\alpha'KW\conv p$, & & $\alpha'K\conv\zeta$ & $1.902\cdot10^{-27}$ & (b) & $2.88\cdot10^{-19}$ / $6.89\cdot10^{-20}$\\
\quad $\alpha'KW$, $a_1\alpha'KY$ & $2.637\cdot10^{-27}$ & $\alpha'^2K\conv S_p^TY$ & $2.94\cdot10^{-29}$ & (c) & $2.12\cdot10^{-16}$ / $2.19\cdot10^{-15}$\\
terms with $\Phi_\pm$, $\beta_x$ & $2.2\cdot10^{-31}$ & shift of $\alpha'$ & $4.8\cdot10^{-33}$ & (d) & $9.37\cdot10^{-28}$ / $7.34\cdot10^{-28}$\\
coefficients & $1.886\cdot10^{-27}$ & four costs & $2.30\cdot10^{-29}$ & (e) & $1.17\cdot10^{-32}$ / $1.13\cdot10^{-31}$\\
$\gamma m_x$ & $4.41\cdot10^{-30}$ & $t\in[\bref,\tb)$ & $1.37\cdot10^{-28}$ & & \\
law part & $1.501\cdot10^{-26}$ & & & & \\
truncation; $x\in(\tb,\bref)$ & $3.01\cdot10^{-28}$ & & & & \\
\midrule
sum, largest kernel & $3.081\cdot10^{-26}$ & & $4.469\cdot10^{-27}$ & & $2.12\cdot10^{-16}$ / $2.19\cdot10^{-15}$\\
\bottomrule
\end{tabular}
\caption{Contributions to the errors in Theorem~\ref{thm:transfer-large}, each for the kernel for which it is largest. For the kernels A, B, C, G43, G80c the sums are, in units of $10^{-26}$ for $\nk$: $2.681$, $2.758$, $2.821$, $2.899$, $3.081$; in units of $10^{-27}$ for $\Ce$: $3.783$, $3.892$, $3.986$, $4.106$, $4.469$; in units of $10^{-15}$ for $\sqrt{\Qe}$: $2.128$, $2.148$, $2.163$, $2.177$, $2.183$.}
\label{tab:transfer-large}
\end{table}

\subsection{The regime \texorpdfstring{$0\le V\le\Vs$}{0 <= V <= Vs}}\label{app:transfer-small}

Here the exact integrands are compared with the integrands at $V=0$ (Section~\ref{app:gap-smallV}). The transfer bounds are not covered by a common allowance; they are added one by one to the quantities $\epsilon_n,\epsilon_C,\epsilon_L,\epsilon_E$.

\begin{thm}[Transfer for {$V\in[0,\Vs]$}]\label{thm:transfer-small}
Let $0\le V\le\Vs$, let the kernel satisfy \textup{(H0)--(H3)}, $(a_1,\gamma)\in\mathcal B$, and let $k$ be admissible. Let $\epsilon_n,\epsilon_C,\epsilon_L,\epsilon_E$ be formed with the constants of Table~\ref{tab:gap-c2}, computed for the approximations, and let $\tilde n^0,\widetilde C^0,\widetilde L^0_x,\widetilde E^0_t$ be the functions of Section~\ref{app:gap-smallV} for the approximations. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\nk(x)\ge\tilde n^0(x)-J(\bref-x)-\epsilon_n-1.4\cdot10^{-25}$ for $0<x<\bref$;
\item the bound of Proposition~\ref{prop:gap-smallV-e} for $\Ce(t)$ holds with $\widetilde C^0(t)$ instead of $C^0(t)$ and $\epsilon_C+5.0\cdot10^{-26}$ instead of $\epsilon_C$;
\item if $\abs{x-x'}\le d$, where $x'$ is a grid point, then
\[
 \sqrt{\Qg(L_x^{(i)})}\le(1+8.5\cdot10^{-13})^{1/2}\sqrt{\widetilde\Qg(\widetilde L^0_{x'})}+\frac{l_Ld+m_L\sqrt d+\epsilon_L+1.9\cdot10^{-15}}{2\sqrt r};
\]
\item if $\abs{t-t'}\le d$, where $t'$ is a grid point, then
\[
 \sqrt{\Qe(E_t^{(i)})}\le(1+5.2\cdot10^{-13})^{1/2}\sqrt{\widetilde\Qe(\widetilde E^0_{t'})}+\frac{l_Ed+m_E\sqrt d+\epsilon_E+1.5\cdot10^{-15}}{2\sqrt r} .
\]
\end{enumerate}
\status{paper + Certificate~\ref{cert:transfer}}
\end{thm}

\begin{proof}
\emph{1. Expectations.} Lemma~\ref{lem:gap-perturbation} is applied to $\widetilde\varphi$ instead of $\varphi$, and
\begin{equation}\label{eq:transfer-delta}
 \abs{\EE\varphi(y+X)-\varphi(y)}\le\abs{\EE\widetilde\varphi(y+X)-\widetilde\varphi(y)}+2\sup\abs{\varphi-\widetilde\varphi} .
\end{equation}
So the second derivatives and the jumps in Table~\ref{tab:gap-c2} are needed only for the approximations, for which they are computed exactly, including the rounding jumps, and only errors of values enter. By Lemma~\ref{lem:transfer-rules}(iv), with larger allowances for the strips than necessary, the sup norms of $\varphi-\widetilde\varphi$ are at most
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\toprule
$\Uh$, $W\ac h$ & $W\conv p$, $W\ac p$ & $Y\ac h$ & $Y\ac p$ & $\zeta$ & $S_p^TY$ & $\int_{\bref}^{\bref+x}h$\\
$1.14\cdot10^{-26}$ & $3.77\cdot10^{-26}$ & $2.35\cdot10^{-25}$ & $7.77\cdot10^{-25}$ & $5.071\cdot10^{-25}$ & $1.56\cdot10^{-24}$ & $1.21\cdot10^{-32}$\\
\bottomrule
\end{tabular}
\end{center}
and $9.921\cdot10^{-31}$ for $\int_{\bref}^{\bref+x}p$, $1.06\cdot10^{-31}$ for $W(\bref)$, $1.42\cdot10^{-25}$ for $Y(\bref)$. All bounds below are nondecreasing in $\abs{\alpha'}$; they were evaluated with $\abs{\alpha'}\le0.01$.

\emph{2. Statement (i).} In \eqref{eq:gap-n0} the values contribute at most $2.88\cdot10^{-26}$: twice the error of $\Uh$, $\abs{\alpha'}$ times twice the errors of $W\conv p$ and $Y\ac\hap$, and the errors of $\Wa(\bref)$ and of the integral of $\hap$; the last term of $n^0$ is evaluated directly with enclosures that contain $\aref$ and $\bref$. The first five terms of $\epsilon_n$ contain two expectations each. By \eqref{eq:transfer-delta} they contribute at most $1.04\cdot10^{-25}$. The constants in the remaining terms of $\epsilon_n$ and in $J$ come from Table~\ref{tab:gap-window} and are valid for the exact functions; the windows of the table were enlarged by $0.01$ in the computation, so that they contain the windows with $\bref$ and those with $\tb$. The sum is at most $1.33\cdot10^{-25}$.

\emph{3. Statement (ii).} In $C^0=1-\Uh-\alpha'\zeta+\alpha'^2S_p^TY$ the values contribute at most $1.67\cdot10^{-26}$. The expectations in $\epsilon_C$ contribute twice as much.

\emph{4. Couplings.} Let $\Delta\varphi:=\varphi-\widetilde\varphi$ for $\varphi\in\{w_c,y_c,h_c,p_c,W,Y,h,p\}$. The $L^2$ norms of these functions on the intervals that occur are dominated by the displacement of the jump at $\bref$ by at most $E_b$: they are at most $8.1\cdot10^{-16}$ for $p$, $9.1\cdot10^{-16}$ for $Y$, $2.5\cdot10^{-17}$ for $W$, and smaller than $10^{-24}$ for the functions without a jump. If the weight $\Lambda^{\mp1/2}$ is written as $\varpi$, then Young's inequality for weighted norms gives
\begin{gather*}
 \norm{\varpi\,(M_i\conv\Delta\varphi-\Delta\varphi)}_{L^2(I_\delta)}\le(1+A_{\mathrm e})\,\norm{\varpi\,\Delta\varphi}_{L^2(I_\delta+[-\delta,\delta])},\\
 \norm{\varpi\,M_i\conv(\Delta\varphi-k\conv\Delta\varphi)}_{L^2(I_\delta)}\le A_{\mathrm e}\bigl(1+\ee^{\lambda\cutp/2}\bigr)\norm{\varpi\,\Delta\varphi}_{L^2(I_\delta+[-\delta-\cutp,\delta+\cutp])} .
\end{gather*}
So Propositions~\ref{prop:gap-smallV-L} and~\ref{prop:gap-smallV-e} hold with the constants of the approximations if the contributions of $\Delta\varphi$ are added. These are
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\toprule
 & $L^0_x-\widetilde L^0_x$ & smoothing by $M_i$ & smoothing by $k$ & interval $J$\\
\midrule
gap & $2.2698\cdot10^{-17}$ & $5.5912\cdot10^{-17}$ & $1.07937\cdot10^{-15}$ & $7.3885\cdot10^{-16}$\\
excess & $2.5019\cdot10^{-16}$ & $6.1628\cdot10^{-16}$ & none & $6.3234\cdot10^{-16}$\\
\bottomrule
\end{tabular}
\end{center}
The last column is the part of $I_\delta$ of length at most $2\cdot10^{-33}$ that is not in $\tilde I_\delta$. The change of the weight costs less than $10^{-31}$. The sums are at most $1.8969\cdot10^{-15}$ and $1.4989\cdot10^{-15}$.

\emph{5. The functions $\omega_i$.} Let $\varepsilon_i\ge\norm{\omega_i-\tilde\omega_i}$. For every $L$ and $w_i=\frac{r_i}{4r(r+r_i)}$,
\begin{gather*}
 \Qst(L)-\widetilde\Qst(L)=\sum_iw_i\bigl(\ip L{\tilde\omega_i}^2-\ip L{\omega_i}^2\bigr)\le\norm L^2\sum_iw_i\varepsilon_i(2+\varepsilon_i),\\
 \norm L^2\le4\bigl(r+\max(r_1,r_2)\bigr)\widetilde\Qst(L).
\end{gather*}
So $\Qst(L)\le(1+\varepsilon_{\mathrm{rel}})\widetilde\Qst(L)$ with $\varepsilon_{\mathrm{rel}}:=4(r+\max(r_1,r_2))\sum_iw_i\varepsilon_i(2+\varepsilon_i)$. From $\norm{f_1-\tilde f_1}\le1.89\cdot10^{-15}$ and $\norm{L_{\bref}-\widetilde L_{\bref}}\le1.03\cdot10^{-16}$ one gets $\varepsilon_1\le6.6\cdot10^{-16}$ and $\varepsilon_2\le8.1\cdot10^{-15}$, hence $\varepsilon_{\mathrm{rel}}\le8.5\cdot10^{-13}$ for the gap and $\le5.2\cdot10^{-13}$ for the excess. This factor is needed only at the grid points, because all other terms are estimated by $\norm\cdot/(2\sqrt r)$.

\emph{6. Points between $\tb$ and $\bref$.} The last cell of $x$ is $[0.16,\tb+2\cdot10^{-33}]$ and the first cell of $t$ is $[\tb-2\cdot10^{-33},0.1605]$; both contain $\bref$. The functions $\tilde n^0$, $\widetilde C^0$ are continuous across $\tb$, and in $J$ the distance $\bref-x$ is replaced by its smallest possible value, which is $0$ in the last cell. As half the length of every cell is larger than $2\cdot10^{-33}$, each $x$ and $t$ is within half a cell of a grid point.
\end{proof}

\subsection{Summary}\label{app:transfer-summary}

Table~\ref{tab:transfer-margins} compares each error with the room that is available for it. The first four rows are the only places where a proved error is compared with a fixed allowance of the gap and excess certificates. In the regime $V\le\Vs$ the errors are added before any inequality is checked.

\begin{table}[!ht]
\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
quantity & bound & room & smallest factor & proof\\
\midrule
\multicolumn{5}{@{}l}{errors for $V\in[\Vs,\Vo]$, compared with the allowance of Certificate~\ref{cert:gapexcess-large}}\\
$\nk$ & $3.081\cdot10^{-26}$ & $10^{-12}$ & $3.2\cdot10^{13}$ & Thm.~\ref{thm:transfer-large}\\
$\Ce$ & $4.469\cdot10^{-27}$ & $10^{-12}$ & $2.2\cdot10^{14}$ & Thm.~\ref{thm:transfer-large}\\
$\sqrt{\Qg(L_x)}$ & $2.12\cdot10^{-16}$ & $10^{-12}$ & $4.7\cdot10^{3}$ & Thm.~\ref{thm:transfer-large}\\
$\sqrt{\Qe(E_t)}$ & $2.183\cdot10^{-15}$ & $10^{-12}$ & $458$ & Thm.~\ref{thm:transfer-large}\\
\midrule
\multicolumn{5}{@{}l}{errors for $V\in[0,\Vs]$, added inside the computation of Certificate~\ref{cert:gapexcess-small}}\\
$\nk$; added to $\epsilon_n\le2.66\cdot10^{-5}$ & $1.4\cdot10^{-25}$ & added & none needed & Thm.~\ref{thm:transfer-small}\\
$\Ce$; added to $\epsilon_C\le8.53\cdot10^{-5}$ & $5.0\cdot10^{-26}$ & added & none needed & Thm.~\ref{thm:transfer-small}\\
$L_x$; added to $\epsilon_L\le0.0281554$ & $1.9\cdot10^{-15}$ & added & none needed & Thm.~\ref{thm:transfer-small}\\
$E_t$; added to $\epsilon_E\le0.128143$ & $1.5\cdot10^{-15}$ & added & none needed & Thm.~\ref{thm:transfer-small}\\
$\Qg$, $\Qe$ at grid points, relative & $8.5\cdot10^{-13}$, $5.2\cdot10^{-13}$ & factor & none needed & Thm.~\ref{thm:transfer-small}\\
\midrule
\multicolumn{5}{@{}l}{exact functions}\\
$p''-\tp''$ & $2.921\cdot10^{-28}$ & rounding in Table~\ref{tab:transfer-sups} & $10^{21}$ & Prop.~\ref{prop:transfer-second}\\
$Y''-\tY''$ & $3.322\cdot10^{-23}$ & rounding in Table~\ref{tab:transfer-sups} & $4\cdot10^{15}$ & Prop.~\ref{prop:transfer-second}\\
break points up to order $3$ & $4.39\cdot10^{-33}$ & half a strip, $8E_b$ & $2.6$ & Prop.~\ref{prop:transfer-breaks}\\
$\sup\abs{h'''}$; $\sup\abs{W'''}$ & $38.107$; $57.929$ & $38.6$ and $59.8$ in \id{coreT4} & $1.01$ & Lemma~\ref{lem:transfer-apriori}\\
$\sup\abs{W''''}$ & $431.1$ & $10^4$ in \id{coreT4} & $23$ & Lemma~\ref{lem:transfer-apriori}\\
\bottomrule
\end{tabular}
\caption{Errors and margins. The factor is the room divided by the bound.}
\label{tab:transfer-margins}
\end{table}

\begin{certificate}{transfer}{Transfer constants for the gap and excess certificates}\label{cert:transfer}
\certfield{Statement} All numbers of Tables~\ref{tab:transfer-errors}--\ref{tab:transfer-margins} and all numerical bounds in the proofs of this appendix.
\certfield{Arithmetic} Ball arithmetic. Suprema of approximations are bounded by the Chebyshev $\ell^1$ norm on subintervals or by certified ranges; $L^1$ norms, jumps and residuals are computed exactly from the piecewise polynomials; every final constant is the upper end of a ball. The constants $E_a,E_b,E_h,E_w,\dots$ are evaluated again from the formulas of Appendix~\ref{app:reference}, not taken from a rounded table. The label sets of Table~\ref{tab:transfer-breaks} are computed with exact integers $(m,k)$; the test ``$m+k\tb$ is a partition point'' is an equality of rational numbers.
\certfield{Success} The program for $[\Vs,\Vo]$ checks that the source of the certificate \grp{gap-excess-large} contains the allowance $10^{-12}$ exactly at the five places where it is used, and that $100$ times each total error is below $10^{-12}$. It prints for $\nk$, $\Ce$, $\sqrt{\Qst}$ the largest totals $3.0807\cdot10^{-26}$, $4.4684\cdot10^{-27}$, $2.1826\cdot10^{-15}$. For $[0,\Vs]$ the six outputs of \file{fix3s/transfer.py} are bounded above, rounding outward, by $1.3257\cdot10^{-25}$, $4.9838\cdot10^{-26}$, $1.8969\cdot10^{-15}$, $1.4989\cdot10^{-15}$, $8.4419\cdot10^{-13}$ and $5.1397\cdot10^{-13}$. These are within the allowances in Theorem~\ref{thm:transfer-small}. The program for the break points prints ``true'' for every label.
\certfield{Used in} Certificates~\ref{cert:gapexcess-large}, \ref{cert:gapexcess-small} and~\ref{cert:cluster-transfer}; Tables~\ref{tab:gap-window}, \ref{tab:gap-c2}; Lemma~\ref{lem:gap-Xi}.
\end{certificate}

\section{Correspondence between the paper and the package}\label{app:correspondence}

Table~\ref{tab:correspondence} links 35 certificates to \id{verify.py} groups and \file{certificates/code} directories.
See Table~\ref{tab:correspondence-names} for abbreviations and \file{INDEX.md} and \file{CERTIFICATES.md} in \file{certificates/} for step details.
Check the other five certificates from the full archive root.
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}
\ref{cert:digits} & \verb|python3 -IB constant.py --digits 100|\\
\ref{cert:loc-bernstein} & \verb|python3 -IB checks/bernstein.py --controls|\\
\ref{cert:integer-coercivity} & \verb|python3 -IB checks/coercivity.py|\\
\ref{cert:translation} & \verb|python3 -IB checks/gap_inputs.py --controls|\\
 & \verb|python3 -IB checks/translate.py --controls|\\
\ref{cert:cluster-affine} & \verb|python3 -IB checks/cluster_split.py --controls|\\
\end{tabular}
\end{center}
\noindent The \id{coercivity} group (\id{matA}, \id{matB}) covers \ref{cert:coercivity-P1} and \ref{cert:coercivity-P0}. The integer proof of \ref{cert:integer-coercivity} is separate.\par
\ref{cert:loc-bernstein} uses multipliers from \file{data/l1fin}. In \ref{cert:translation}, \file{translate.py} calls \file{translation_kernels.py} and
\file{translation_budget.py}. See \file{lean/Ruler170/Translation.lean} for the final comparisons.

In \file{checks/}, \file{band.py} and \file{mixtures.py} prove the two-component bounds of Appendix~\ref{app:kernels}.
From the printed coefficients \file{legendre.py} proves the five full-strip bounds independently of
the \id{filtA} splitting. The \id{filtB} and \id{asym} lag grids allow comparison.
For \ref{cert:cluster-evaluation}, \file{cluster.py} uses \file{cluster_inputs.py} for an independent endpoint proof.

\begin{center}\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{34mm}>{\raggedright\arraybackslash}p{66mm}>{\raggedright\arraybackslash}p{50mm}@{}}
\caption{Groups of the verifier.}\label{tab:correspondence}\\
\toprule
group & certificates & directories\\
\midrule
\endfirsthead
\toprule
group & certificates & directories\\
\midrule
\endhead
\bottomrule
\endlastfoot
\id{reference} & \ref{cert:reference-residuals}, \ref{cert:reference-norms}, \ref{cert:reference-criterion}, \ref{cert:reference-window}, \ref{cert:reference-table} & \id{refaudit}, \id{ref2}\\
\id{auxiliary} & \ref{cert:identity-P1}, \ref{cert:auxiliary-Y}, \ref{cert:auxiliary-values}, \ref{cert:auxiliary-H1}, \ref{cert:auxiliary-H2} & \id{ref2}\\
\id{localization} & \ref{cert:localization-chain}, \ref{cert:localization-ball} & \id{l1fin}, \id{l1audit}, \id{iface}\\

\id{data} & \ref{cert:data} & \id{e2run}, \id{vcert}\\
\id{identity} & \ref{cert:identity-lattice} & \id{ident}, \id{expchk}\\
\id{kernels-legendre} & \ref{cert:kernels-legendre}, \ref{cert:kernels-legendre-leakage} & \id{filtA}\\
\id{kernels-mixture} & \ref{cert:kernels-mixture}, \ref{cert:kernels-mixture-leakage} & \id{filtB}, \id{asym}\\
\id{kernels-uniform} & \ref{cert:kernels-profile}, \ref{cert:kernels-uniform-near}, \ref{cert:kernels-uniform}, \ref{cert:kernels-uniform-moments} & \id{asym}\\
\id{coercivity} & \ref{cert:coercivity-P1}, \ref{cert:coercivity-P0} & \id{matA}, \id{matB}\\
\id{cluster} & \ref{cert:coercivity-I2}, \ref{cert:cluster-onevariable}, \ref{cert:cluster-couplings}, \ref{cert:cluster-functionals}, \ref{cert:cluster-evaluation}, \ref{cert:cluster-lattice} & \id{core}, \id{v-core}, \id{lat5}\\
\id{gap-excess-large} & \ref{cert:gapexcess-large} & \id{fix3g}, \id{e2run}\\
\id{gap-excess-small} & \ref{cert:gapexcess-small} & \id{fix3s}, \id{e2run}\\
\id{assembly} & \ref{cert:assembly} & \id{coreT4}, \id{referee2}\\
\id{transfer} & \ref{cert:cluster-transfer}, \ref{cert:transfer} & \id{coreT4}, \id{xfer4}, \id{loose5}\\
\end{longtable}
\end{center}

\begin{center}\small
\renewcommand{\arraystretch}{1.00}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{76mm}>{\raggedright\arraybackslash}p{74mm}@{}}
\caption{Names in the paper and in the programs.}\label{tab:correspondence-names}\\
\toprule
in this paper & in the programs\\
\midrule
\endfirsthead
\toprule
in this paper & in the programs\\
\midrule
\endhead
\bottomrule
\endlastfoot
Localization Theorem (Theorem~\ref{thm:localization}) & \id{L1}\\
Local Minimality Theorem (Theorem~\ref{thm:local}) & \id{L3-E}\\
box 1, \dots, box 12 & \id{b0_0_0}, \id{b0_0_1}, \id{b0_1_0}, \id{b0_1_1}, \id{b1_0_0}, \id{b1_0_1}, \id{b1_1_0}, \id{b1_1_1}, \id{b2_0_0}, \id{b2_0_1}, \id{b2_1_0}, \id{b2_1_1}\\
stages 0 to 10 of the localization & \id{stage1_K12}, \id{p_test1}, \id{p_test4}, \id{q1}, \id{q2}, \id{q3}, \id{run1}, \id{chain_root}, \id{chain_16_*}, \id{deep80/a*} and \id{deep80/b*}, \id{deep80/fin}\\
smoothing kernel $M$ & filter\\
conditions (K1)--(K4) & (F1)--(F4)\\
Legendre kernels A, B, C, G43, G80c & \id{A}, \id{B}, \id{C}, \id{G43}, \id{G80c} (\id{filtA})\\
two-component kernels & \id{filtB}\\
uniform family, $\Delta\ge20000$ & \id{asym}; $\Delta$ is called \id{c}\\
coercivity inequality; $\varrho_0,\varrho_1,\varrho_2$; $\omega_1,\omega_2$ & (C); \id{R1}, \id{mu1}, \id{mu2}; \id{phi1}, \id{phi2}\\
cluster budget, $\bcl$ & \id{core}, \id{beta_core}\\
gap budget, excess budget & \id{gap}, \id{exc}\\
$U=W\conv\muref$; $\fL$; $f$; $\Dt$; $\hap$ & \id{F}; $F$ in comments on the form; \id{ft}; \id{Dt}; \id{hh}\\
$\Vtwo$ & \id{-Vt} (the programs use the negative number)\\
$\Mbound$ & \id{M}\\
\end{longtable}
\end{center}

Table~\ref{tab:correspondence-letters} lists the most important letters that have a second meaning in some part of the paper. Letters introduced
inside a proof are local to it, and Appendix~\ref{app:localization} lists its own local letters.

\begin{center}\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{9mm}>{\raggedright\arraybackslash}p{47mm}>{\raggedright\arraybackslash}p{94mm}@{}}
\caption{Letters with two meanings.}\label{tab:correspondence-letters}\\
\toprule
letter & main meaning & other meaning\\
\midrule
\endfirsthead
\toprule
letter & main meaning & other meaning\\
\midrule
\endhead
\bottomrule
\endlastfoot
$\eta$ & law of the cluster & weight of the second component in \eqref{eq:kernels-two} and in Appendix~\ref{app:kernels}; $\eta_i$ are the weights of a mixture\\
$\beta$ & $\aref h'(\bref+)$ & $\lambda\delta$ for the Legendre kernels, Section~\ref{sec:kernels-cover} and Appendix~\ref{app:kernels}\\
$\gamma$ & mass of the gap measure $G$ & a factor $\gamma(v)$ or $\gamma(t)$ in Appendix~\ref{app:kernels}\\
$\Delta$ & $\Omega\delta$, the parameter of a kernel & difference of two functions or measures in Appendices~\ref{app:reference} and~\ref{app:identity}\\
$S$ & random variable with density $K$ & total waste in Section~\ref{sec:localization} and Appendix~\ref{app:localization}; $S_f$ is an operator\\
$T$ & random variable $S+Z$ & operator \eqref{eq:coercivity-T} in Appendix~\ref{app:coercivity}\\
$E$ & expectation, also written $\mathsf E$ & weight $E(x)$ in Section~\ref{sec:coercivity-form} and Appendix~\ref{app:coercivity}; with an index, a group of terms, a coupling or an error bound\\
$C$ & operator in \eqref{eq:coercivity-QC} & functions $C(t)$ and $\Ce(t)$ in Section~\ref{sec:gap-excess}; $C_0$, $C_4$, $C_{\min}$ are constants\\
$J$ & $\mass\mu-\mref$ & function $J(\xi)$ in Section~\ref{app:gap-smallV}\\
$f_1$ & $M_1\conv\Dt$ & function \eqref{eq:coercivity-f1Lb}\\
$d_1$ & coefficient in \eqref{eq:cluster-x} & $1/a_1-\hap(1)$ in Section~\ref{sec:gapexcess} and Appendix~\ref{app:gapexcess}\\
\end{longtable}
\end{center}

\section{The comparison with Yang and Liao}\label{app:circle}

Here $D(n)$ is the least size of a finite subset of $\Z$ realizing all
distances $1,\ldots,n$, with no condition on its diameter. Clearly
$D(n)\le F(n)$. The bound for $d^*=\lim D(n)^2/n$ in
\cite[Theorem~1.3, pp.~1237--1239]{yl} would give $c^2>2.4421$.
We first give a short check of the conflict. We then examine the step
from (4.3) to (4.4) on p.~1243 of that paper. These are separate questions.
The discussion in \cite[Section~7.5]{anon} drew attention to this step.
We use six frequencies to test it throughout the range of (3.2) of~\cite{yl}.

\subsection{An independent bound}\label{app:circle-step}

\begin{prop}\label{prop:circle-bound}
For all sufficiently large $n$, $D(n)^2/n\le F(n)^2/n<2.4421$.
\status{Lean}
\end{prop}
\begin{proof}
A check involving just $256$ nonnegative integers $v_i$ is useful here.
Take digit $i$ of \id{Ruler170.Example.X} in base $2^{64}$,
least significant first, $0\le i<256$. Put $A=16040960$,
$L=100000$ and $r_k=\sum_{0\le j<256-k} v_jv_{j+k}$. Then
\[
 \sum_i v_i=23964404,\qquad
 \min_{\substack{0\le i<256\\e=0,1}}
       (r_{i+e}+A v_i-256L^2)=1585624>0 .
\]
The cross-check \file{checks/circle.py} uses $257$ ordinary dot products.
Lean proves the needed non-strict inequalities by integer packing
adapted from~\cite{mart}. The positive measure with atom $A/(256L)$ at
$0$ and density $v_i/L$ on the $i$th cell of width $1/256$ is feasible.
Indeed the autocorrelation density at an interior point of lag cell $i$
is the linear interpolation of $(r_{i+e}+A v_i)/(256L^2)$, $e=0,1$.
The values on the finitely many boundaries do not matter and the atom
of the autocorrelation is positive. Proposition~\ref{prop:reduction} gives
\[
 c^2\le\left(\frac{16040960+23964404}{25600000}\right)^2
    =\frac{100026821798281}{40960000000000}<2.4421 .
\]
Use convergence and $D(n)\le F(n)$. In Lean,
\id{Erdos170.erdos170.squared_upper} gives the bound.
The unrestricted conclusions are \id{Ruler170.Unrestricted.eventual}
and \id{Ruler170.Unrestricted.exclusion}. Neither needs optimality of $\muref$.
\end{proof}

\subsection{A check from the first page of the short note}\label{app:circle-quintic}

The rough polynomial in the window also disproves the proposed bound.
This gives a short check with no array of marks or numerical data file.
Write $l=0.1602$, $r=1-l$, $a=0.6266$, $w=1.5959$ and take $g=f^0$
from \eqref{eq:reference-h0} on $[0,1]$, zero elsewhere.

\begin{prop}\label{prop:circle-quintic}
The measure $a\delta_0+g(t)\dd t$ divided by $\sqrt{0.999899}$ is
feasible. In particular
\[
 c^2\le\frac{1}{0.999899}
 \left(\frac{243921007760329788419}{156250000000000000000}\right)^2
 <2.4373.
\]
\status{Lean, \id{Erdos170.Article.quintic}. Direct proof below}
\end{prop}
\begin{proof}
Let $p$ be the polynomial in $t$ in \eqref{eq:reference-h0}. In
the Bernstein basis of degree five on $[l,r]$ its six coefficients
lie in $[0,2]$. Thus $g\ge0$. Direct integration gives
$a+\int g=243921007760329788419/156250000000000000000$.
Take primitives $P'=p$ and $H_t'(x)=p(x)p(x+t)$ in $x$ and write
$[F]_u^v=F(v)-F(u)$. For $0<t<1$, split the integral defining
$\Phi(g)(t)$ at $r-t$ and $r$ when these points belong to $[l,1-t]$.
This gives the following table. Its last column is a lower bound for
\emph{every} Bernstein coefficient of $a g(t)+\Phi(g)(t)$ in degree
eleven on that row, multiplied by $10^6$ and rounded down.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
$t$ & $\Phi(g)(t)$ & floor\\
\midrule
$(0,l)$ & $[H_t]_l^{r-t}+w[P]_{r-t}^{r}+(1-t-r)w^2$ & $1000104$\\
$(l,r-l)$ & $[H_t]_l^{r-t}+w[P]_{r-t}^{1-t}$ & $999899$\\
$(r-l,r)$ & $w[P]_{l}^{1-t}$ & $999942$\\
$(r,1)$ & $0$ & $999990$\\
\bottomrule
\end{tabular}
\end{center}
For an explicit way to reproduce the table, substitute
$t=u+(v-u)z$ on a row $(u,v)$ and expand the total in powers
$\sum d_i z^i$. The coefficient of index $j$ in degree $n$ is
$\sum_{i=0}^j d_i\binom ji/\binom ni$. This follows on multiplying
$z^i$ by $(z+(1-z))^{n-i}$. The Bernstein basis is nonnegative
and sums to one. The autocorrelation density is therefore at least
$0.999899$ almost everywhere on the required lags, by reflection.
Division by the indicated square root and Proposition~\ref{prop:reduction}
give the result.
\end{proof}

The independent file \file{checks/quintic.py} uses only the Python
standard library. It evaluates a polynomial of degree at most $n$
at the $n+1$ interior fractions $(i+1)/(n+2)$ and solves for its
Bernstein coefficients over the rationals. The integral is the
length times the mean of those coefficients. For fixed lag the
integrand has degree at most ten, and integrating up to an affine
endpoint gives degree at most eleven in the lag. Interpolation is
therefore exact. Taking interior points keeps the one-sided limits
at the jumps separate. The independent proof in Lean uses primitives
and polynomial identities in $t-u$ and $v-t$. It treats every
positive lag, including the breakpoints, in \id{Ruler170.Quintic.coverage}.
The final estimate is \id{Erdos170.erdos170.quintic}, and
\id{Erdos170.Article.quintic} adds the feasibility of the divided measure.

\subsection{What follows from the difference condition}\label{app:circle-data}

Let $\theta$ minimize $\sin x/x$ on $x>0$. We have $\pi<\theta<3\pi/2$.
Indeed $\sin x/x\ge-1/x$ beyond $3\pi/2$ and the derivative is positive
at $3\pi/2$. In this interval $x\cos x-\sin x$ increases from a negative
to a positive value. Put
\[
 \epsilon=0.0077,\qquad u=-2\sin\theta/\theta=-2\cos\theta
       =2/\sqrt{1+\theta^2}.
\]
We need only $0.4344<u<0.435$. For the lower bound evaluate the negative
of twice the sinc function at $9/2$, using
$\cos y\ge1-y^2/2$ for $y=3\pi/2-9/2$. For the upper bound, $\theta>4.49$
since for $d=3\pi/2-4.49>0.22$ we have
$\cos d-4.49\sin d\le\cos(0.22)-4.49\sin(0.22)<0$.
The Taylor polynomials of degrees four and three, respectively, and
$3.14<\pi<3.1416$ suffice.

In (3.2) of~\cite{yl}, take sets of marks with
$\abs{A_n}^2/n\le2+u+\epsilon+o(1)$ along a sequence tending to infinity.
Such sets exist by Proposition~\ref{prop:circle-bound}. On a subsequence
let $\abs{A_n}^2/n\to M^2$, $M>0$. Project the uniform law of $A_n$ onto
the unit circle by $j\mapsto\exp(\ii\theta j/n)$ and take a weak limit $\mu$.
In the ordered differences, set aside one pair for each nonzero lag of
absolute value at most $n$. After normalization their law tends to
$\nu$, the image of the uniform law of $[-1,1]$ under $x\mapsto\ee^{\ii\theta x}$.
The remaining law is positive. Compactness, continuity of convolution
on the compact circle and Riemann summation give
\begin{equation}\label{eq:circle}
  M^2\mu*\widetilde\mu=2\nu+S\zeta,\qquad
  S=M^2-2\le u+\epsilon,
\end{equation}
where $\widetilde\mu$ is the image under inversion and $\zeta$ is a probability
measure. For $S=0$ we could take any $\zeta$, but the first Fourier coefficient
immediately rules out this case. With $\widehat\gamma(k)=\int z^k\dd\gamma(z)$ put
\[
 h_0=2,\qquad h_k=2\widehat\nu(k)=\frac{2\sin(k\theta)}{k\theta}
 \quad(k\ge1),\qquad
 \sigma_k=S\widehat\zeta(k)=M^2\abs{\widehat\mu(k)}^2-h_k.
\]
Thus $\sigma_1\ge u$, all $\sigma_k$ are real and $S\ge u$.
This is the content of (4.3), with $\beta=\sqrt S/M$. These conclusions
also hold with angles tending to $\theta$ in the finite maps whenever the
weak limits are taken for those maps.

\subsection{A six-frequency obstruction}\label{app:circle-six}

\begin{prop}\label{prop:circle-six}
For any probabilities satisfying \eqref{eq:circle} with the above $\nu$,
all $\sigma_k$ for $1\le k\le6$ are positive. There is no probability
measure $\eta$ on the circle such that
\begin{equation}\label{eq:circle-principal}
 M\widehat\mu(k)=(M-\sqrt S)\widehat\eta(k)+\sqrt{\sigma_k}
 \qquad(1\le k\le6).
\end{equation}
Here the roots are the nonnegative real ones. Even the real-part
equalities alone are impossible, for any phases of $\widehat\mu(k)$
compatible with \eqref{eq:circle}.
\status{paper}
\end{prop}
\begin{proof}
Integrate $1-\cos(kx)\le k^2(1-\cos x)$ against $\zeta$.
This gives $S-\sigma_k\le k^2(S-\sigma_1)$ and hence
\[
 0<0.4344-(k^2-1)\epsilon<\sigma_k\le S<0.4427
       \qquad(1\le k\le6).
\]
Set $W=M-\sqrt S$ and $t_k=W\operatorname{Re}\widehat\eta(k)$.
Taking real parts in \eqref{eq:circle-principal} gives
$t_k\le\sqrt{\sigma_k+h_k}-\sqrt{\sigma_k}$.
Since $\sigma_1\le u+\epsilon$,
$t_1\le\sqrt\epsilon-\sqrt{u+\epsilon}<-0.577$. Also
$W=\sqrt{2+S}-\sqrt S<0.902$. For the other modes the following
outward bounds suffice.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$k$ & 2 & 3 & 4 & 5 & 6\\
\midrule
upper bound on $h_k$ & $0.09462$ & $0.11768$ & $-0.08541$ & $-0.04059$ & $0.07197$\\
value of $\sigma_k$ used & $0.4113$ & $0.3728$ & $0.4427$ & $0.4427$ & $0.1649$\\
upper bound on $t_k$ & $0.071$ & $0.091$ & $-0.067$ & $-0.031$ & $0.090$\\
\bottomrule
\end{tabular}
\end{center}
For the first row use $h_1=-u$ and
$(j+1)h_{j+1}=-ju h_j-(j-1)h_{j-1}$, the sine recurrence.
At each step bound the right side at the endpoints of the three intervals,
starting with $0.4344\le u\le0.435$. For fixed $h$ the difference
$\sqrt{s+h}-\sqrt s$ decreases with $s$ when $h>0$ and increases
when $h<0$. Thus the second row uses the lower bound for $s$ in
columns $2,3,6$ and the upper bound in columns $4,5$. Squaring proves
the third row. The rational comparisons are included in \file{checks/circle.py}.

Now put $P(z)=1+2z+3z^2+3z^3+3z^4+2z^5+z^6$. Then
\[
 0\le W\int\abs{P}^2\dd\eta
  =37W+68t_1+54t_2+36t_3+20t_4+8t_5+2t_6<-0.160 ,
\]
a contradiction.
\end{proof}

\subsection{If the factor is a positive measure}\label{app:circle-positive}

Equation (4.4) of~\cite{yl} writes a mixture with a probability $\eta$
and a square root of the residual. Section~4.2 uses a scalar square root
at the first mode. Proposition~\ref{prop:circle-six} tests the interpretation
by principal scalar roots at the first six modes. We also test a different
interpretation, allowing an arbitrary positive factor with arbitrary phases.

Take $P=\muref$ and $M=\mref$. Write $P_p$ for its projection modulo
$p=2\pi/\theta$, identifying this circle with the unit circle as above.
Then $\mu=P_p/M$ satisfies \eqref{eq:circle} by feasibility. In fact it
arises from optimal restricted rulers up to reflection. Apply the compactness
argument of Section~\ref{sec:reduction-outline} to the feasible
embeddings \eqref{eq:reduction-muA} of optimal rulers. Moving the mass
of each cell to its mark divided by $n$ changes a continuous test by at
most the mass times its modulus of continuity at $1/(n+1)$.
The two extra terms have total mass $2/\sqrt{n+1}$. Hence the limiting
measure on $[0,1]$ is also the limit of the empirical measures
scaled by $1/\sqrt n$, and it is feasible of mass $c$. By
Corollary~\ref{cor:rigidity}, after reflection if necessary, it is $P$.

Suppose $\mu=(1-\beta)\eta+\beta\kappa$ with $\eta,\kappa$ probabilities
and $\kappa*\widetilde\kappa=\zeta$. Then $\rho=\sqrt S\,\kappa\le P_p$
and $\rho*\widetilde\rho=S\zeta$. The only atom of $P_p$ is $\aref\delta_0$.
The mass at zero of the autocorrelation of a positive measure is the
sum of squares of its atoms, by Fubini. Since $\nu$ has no atoms,
$\rho(\{0\})=\aref$. Moreover $S\ge u>0.4344>\aref^2$ by
\eqref{eq:reference-window}, so $\rho-\aref\delta_0$ has positive mass.
It is carried by the projection of $(b,1]$. This set misses the projected
$[-b,b]$ since $p>4/3>1+b$. But by \eqref{eq:reference-E1} the residual
$S\zeta$ is carried by the projected $[-b,b]$. The cross term between the
atom and $\rho-\aref\delta_0$ is positive outside this arc, a contradiction.

Thus neither of these interpretations justifies the passage to (4.4).
We make no general assertion about signed factors with arbitrary complex
phases. The numerical conflict itself was settled above without any
interpretation of the square-root notation or any use of the main theorem.

\section{Near-minimal rulers and their long distances}\label{app:rulers}

There is a discrete consequence of the equality case. Near-minimal rulers
have to concentrate a specified fraction of their marks near one end.
Moreover, almost every integer distance from $\lceil\bref N\rceil$ to $N$
is realized by just one pair. Here we give a finite version of both
statements. The constants are chosen for ease of checking.

\subsection{An endpoint correction}\label{app:rulers-correction}

\begin{prop}\label{prop:rulers-correction}
For a restricted ruler $A$ of span $N\ge1$ put $\ell=1/(N+1)$.
There exists an absolutely continuous feasible measure $\mu$ of mass
$M=(\abs A+2/\pi)\sqrt\ell$ on $[0,1]$. It respects reflection of the ruler.
Consequently
\[
             F(N)>c\sqrt{N+1}-2/\pi .
\]
\status{paper; Lean for the last inequality, \id{Erdos170.Article.finite_rulers}}
\end{prop}
\begin{proof}
Use coordinates on $[0,N+1]$ before scaling. Start with one unit cell
$[j,j+1]$ of density $1$ for each $j\in A$. Both end cells occur
since the distance $N$ occurs. Add
\[
 E(x)+E(N+1-x),\qquad E(x)=\max\{0,(\pi x)^{-1/2}-1\}
 \quad(x>0).
\]
Values at the endpoints are immaterial. The integral of each increment
is $1/\pi$. Let $f$ be this new density, zero outside $[0,N+1]$.

By the triangle argument in Step~2 of Section~\ref{sec:reduction-outline},
$(f\ac f)(t)\ge1$ for $0\le t\le N$. For $N<t<N+1$ put $r=N+1-t$.
On $0<x<r$ the product $f(x)f(t+x)$ is at least
$1/(\pi\sqrt{x(r-x)})$, because both points are in end cells.
Its integral is at least $1$, by $x=r\sin^2 v$. Symmetry covers
negative lags. The density $\ell^{-1/2}f(x/\ell)$ therefore gives
the stated measure, since its autocorrelation density is
$(f\ac f)(t/\ell)$. Proposition~\ref{prop:reduction} gives $M\ge c$.
Equality is impossible by Corollary~\ref{cor:rigidity}, since both
minimizers have an atom.
\end{proof}

\paragraph{Comparison with the formal finite bound.}
For the numerical inequality in Proposition~\ref{prop:rulers-correction}
there is a slightly stronger conclusion in Lean.
The theorem \id{Erdos170.erdos170.strict_finite} gives
\[
   F(N)>c\sqrt{N+1}-(1-\exp(-1))\qquad (N\ge0).
\]
Indeed $1-\exp(-1)<2/\pi$. The series for $\exp(1)$ gives
$\exp(1)\le 1+1+1/2+(1/6)/(1-1/4)<11/4$, and polynomial division gives
\[
   \frac{22}{7}-\pi=\int_0^1\frac{x^4(1-x)^4}{1+x^2}\dd x>0.
\]
Thus $\exp(-1)+2/\pi>4/11+7/11=1$.
The construction in Proposition~\ref{prop:rulers-correction} also
provides a feasible measure for each ruler. We use that measure below.

\subsection{What remains after completing the squares}\label{app:rulers-reserve}

Let $\mu$ be any feasible measure of mass $M$ with $M^2\le\Mbound$.
Orient it by Theorem~\ref{thm:localization}. Throughout this appendix put
\[
 s=\sqrt{(M^2-c^2)/(2c)},\qquad z=\mass e,\qquad
 q=\norm{\fL}^2,\qquad d=\int x\dd\eta(x).
\]
Thus $s^2=J+J^2/(2c)$ and $s<3\cdot10^{-5}$ by
\eqref{eq:reference-enclosures}. Use the notation of
\eqref{eq:identity-cluster}--\eqref{eq:identity-Dt} for the oriented measure.

\begin{lem}\label{lem:rulers-reserve}
We have
\[
 V\le5s^2,\quad \sqrt q\le36s,\quad z\le80s^2,\quad
 \gamma\le7200s^2,\quad \abs{\alpha'}\le3s .
\]
\status{paper}
\end{lem}
\begin{proof}
Retain three terms discarded in Section~\ref{sec:asm-local}.
For the gap, the last four coefficient bounds of
Section~\ref{app:translation}, paragraph~9, leave at least $0.00014$
in $\nk(x)-\gamma\Qg(L_x^{(i)})$ on $[0.02,\bref)$.
The second bound there is for the polynomial multiplied by
$(0.16019-x)^2\le0.11019^2$, and $0.000009775>0.00014\cdot0.11019^2$.
For the excess, \eqref{eq:translation-e} leaves at least
$0.058-0.0453=0.0127$. Integrating as in paragraph~10 of that section
keeps $0.00014\,G([0.02,\bref))$ and $0.0127z$, respectively.

For $V>0$ take $B=c_2^\pm$ and
$u_0=V(c_1^\pm)_-/(2B)$ with the appropriate sign for $\alpha'$.
At the end of Section~\ref{app:cluster-assembly}, writing $u=\abs{\alpha'}$,
we may keep
\[
 B u^2+V c_1^\pm u\ge B(u-u_0)^2-Bu_0^2.
\]
The term $-Bu_0^2$ is already allowed for by the last term of
$V\bcl(V)$ in \eqref{eq:cluster-beta}. All subtractions in that
formula are nonnegative, so
$Bu_0^2\le(2.1528-0.2086)V$ by Theorem~\ref{thm:cluster}(b).
At $V=0$ set $B=1.906$, $u_0=0$ and use \eqref{eq:cluster-zero}.
In either case $B\ge1.594$ and \eqref{eq:asm-sum} strengthens to
\begin{equation}\label{eq:rulers-reserve}
 s^2\ge0.20735V+0.000774q+0.0127 z+
           0.00014\,G([0.02,\bref))+B(u-u_0)^2.
\end{equation}
This proves the first three bounds. For the fourth add
$G((0,0.02))\le5.70V$ from (D10). For the last, weighted
Cauchy--Schwarz gives
\[
 Bu^2\le\left(1+\frac{1.9442}{0.20735}\right)
   \left(B(u-u_0)^2+\frac{0.20735}{1.9442}Bu_0^2\right)
   \le\left(1+\frac{1.9442}{0.20735}\right)s^2<9B s^2
\]
when $s>0$. When $s=0$, $V=u_0=u=0$.
\end{proof}

\subsection{Returning to the original measure}\label{app:rulers-undo}

\begin{thm}\label{thm:rulers-stability}
For the above orientation we have
\begin{align}
 \abs{a_1-\aref}&\le4s,\qquad d\le16s,\qquad
     \int_{[0,\cutp)} x^2\dd\mu(x)\le165s^2,\label{eq:rulers-first}\\
 \mu([\cutp,\bref))&\le7200s^2,\qquad
 \sup_{\cutp\le t\le1}\abs{\mu([t,1])-\muref([t,1])}\le300s .
 \label{eq:rulers-last}
\end{align}
\status{paper}
\end{thm}
\begin{proof}
First, $\abs{a_1-\aref}\le\abs{\alpha'}+\gamma\le4s$ by
Lemma~\ref{lem:rulers-reserve}. If $d>0$, apply Lemma~\ref{lem:endpoint-masses}
at $r=d/2$. By Chebyshev's inequality,
$\mu([0,r))\le4a_1 V/d^2$. A point of law $\eta$ lies in $[0,2d]$
with probability at least $1/2$ by Markov's inequality. Subtracting
such a point from any point of $(1-r,1]$ gives a point of
$(1-5d/2,1]\subset[\bref,1]$. Hence
\[
 \tfrac12\mu((1-r,1])\le\hb((1-5d/2,1])\le\frac{5d}{2a_1}+z .
\]
If $d\ge z$ this yields $d^2\le8(5+2a_1)V\le51V\le255s^2$.
Otherwise $d<z\le80s^2$. Thus $d\le16s$, also when $d=0$.
Use $a_1\le0.630288$ to bound $a_1(V+d^2)\le165s^2$.
Further, subtracting any $y\in[0,\cutp)$ from $x\in[\cutp,\bref)$
gives $0<x-y<\bref$, so $\mu([\cutp,\bref))\le\gamma$.

It remains to control the tails of $\tau$. Write $H_t=[t,\infty)$.
The law $K$ of $S$ is nonnegative, even though its individual factors
$M_i$ need not be. By Theorem~\ref{thm:kernels},
$\EE\abs S\le\sqrt{11.6V/0.95}\le8s$. Since
$\norm{\Dt}_\infty\le 1/a_1+1/\aref+0.006212\cdot5.283<4$,
\begin{equation}\label{eq:rulers-shift}
 \left|\int_{H_t}\Dt-\int_{H_t}K\conv\Dt\right|
 \le 4\,\EE\abs S\le32s .
\end{equation}
Indeed, translating a half-line by $S$ changes it on a set of length
$\abs S$. Also
\[
 \int_{\bref-0.055}^{1.055}\Lambda(x)^{-1}\dd x
 \le\ee^{0.22}/(4\cdot0.055)<6 .
\]
For $f_i=M_i\conv\Dt$, Cauchy--Schwarz in $x$ and then in the
component weights gives
\[
 \norm{K\conv\Dt}_1
 \le\sum_i\eta_i\norm{M_i}_1\norm{f_i}_1
 \le 1.08\sqrt{6q}\le98s.
\]
Here the component norms are total variations, including $M=\delta_0$
at $V=0$. Since $\hb=G+(h+\alpha'p+\Dt)\dd x+e$,
$\int\abs p<3$ and $\gamma+z\le7280s^2$, for $t\ge\cutp$ we obtain
\[
 \abs{\hb(H_t)-\muref(H_t)}
 \le\gamma+z+9s+32s+98s\le140s .
\]

Finally, $\hb$ moves each point $x$ of $\tau$ to $x-y$ for an
independent $y$ of law $\eta$. For $y\ge0$, at least half the pairs
with $x\in[t,t+y)$ are moved, using a fresh independent shift, into
$[t-2d,t+y)$. This interval has $\hb$-mass at most
$\gamma+z+(y+2d)/a_1$ by the split. Thus
\[
 0\le\tau(H_t)-\hb(H_t)=\int\tau([t,t+y))\dd\eta(y)
 \le2(\gamma+z)+6d/a_1\le156s ,
\]
using $a_1\ge0.621922$. This proves \eqref{eq:rulers-last} since
$\mu(H_t)=\tau(H_t)$ for $t\ge\cutp$.
\end{proof}

\subsection{Integer distances realized only once}\label{app:rulers-long}

For a restricted ruler $A$ of span $N\ge1$ put
\[
 \nu_A=\sqrt\ell\sum_{j\in A}\delta_{j/N},\qquad
 r_A(j)=\#\{a\in A:a+j\in A\}.
\]
Thus $r_A(j)\ge1$ for $1\le j\le N$.

\begin{cor}\label{cor:rulers-long}
Suppose $M=(\abs A+2/\pi)/\sqrt{N+1}$ satisfies $M^2\le\Mbound$,
and take $s=\sqrt{(M^2-c^2)/(2c)}$. After possibly reflecting $A$ in
the midpoint of $[0,N]$,
\begin{align}
 \sup_{\cutp\le t\le1}\abs{\nu_A([t,1])-\muref([t,1])}
    &\le300s+2\sqrt\ell ,\label{eq:rulers-count}\\
 \ell\sum_{j=\lceil\bref N\rceil}^{N}(r_A(j)-1)
    &\le1000s+8\sqrt\ell .\label{eq:rulers-repeats}
\end{align}
In particular, if $\abs{A_N}/\sqrt N\to c$, then the oriented measures
$\nu_{A_N}$ converge weakly to $\muref$. The number of integers
$j\in[\bref N,N]$ with more than one representation is $o(N)$.
\status{paper}
\end{cor}
\begin{proof}
Use Proposition~\ref{prop:rulers-correction} and
Theorem~\ref{thm:rulers-stability}. Each $j/N$ lies in its own scaled cell
$[j\ell,(j+1)\ell]$. Replacing cell mass by a point changes a tail by
at most $\sqrt\ell$, since only the cell cut by its boundary can
contribute an error. Removing the two added densities costs at most
$(2/\pi)\sqrt\ell$. This proves \eqref{eq:rulers-count}. For $x\ge\cutp$,
take the complementary open tail, using continuity of measures along
monotone sequences. Since $\mass{\nu_A}\le M$ and $M-c\le s^2$, we get
\[
 \nu_A([0,x])-\muref([0,x])\le301s+2\sqrt\ell .
\]
For $0\le x<\cutp$ this upper bound still holds by monotonicity,
because $\muref([0,x])=\muref([0,\cutp])$. For $r\ge\bref$, first
replace the upper mark in each pair using \eqref{eq:rulers-count},
then the lower mark using this last bound. More explicitly,
\begin{align*}
  (\nu_A\ac\nu_A)([r,1])
  &=\int\nu_A([x+r,1])\dd\nu_A(x)\\
  &\le \int_{[r,1]}\nu_A([0,y-r])\dd\muref(y)
                      +M(300s+2\sqrt\ell)\\
  &\le (\muref\ac\muref)([r,1])+(M+c)(301s+2\sqrt\ell).
\end{align*}
At $r=\bref$ the first term on the last line is $1-\bref$ by
\eqref{eq:reference-E1}. The left side is
$\ell\sum_{j=\lceil\bref N\rceil}^N r_A(j)$. The contribution of one pair per
required lag is at least $1-\bref-\ell$. Now $M+c<3.2$, proving
\eqref{eq:rulers-repeats}.

Under the limit hypothesis the cutoff holds eventually and $s\to0$.
In the continuous embeddings the initial part $a_1\eta$ tends weakly
to $\aref\delta_0$ by \eqref{eq:rulers-first}. The rest tends to
$h\dd x$ by \eqref{eq:rulers-last}, since the tails determine weak
convergence there. Testing against any continuous function, passage to
$\nu_A$ costs at most $M$ times its modulus of continuity at $\ell$,
plus $(2/\pi)\sqrt\ell$ times its supremum norm. The last assertion
follows from \eqref{eq:rulers-repeats}, since each repeated lag contributes
at least one to the sum.
\end{proof}

\section{From fixed tables to an approximation at every order}\label{app:evaluation}

This appendix describes a second way to check the part of the proof that
selects and evaluates the stationary mass. It also specifies the boundary
between the Lean theorems and the external calculations. The implication
proved here has two uses. A bound on the stationary mass gives an upper
bound for the ruler constant as soon as the profile is feasible. Equality
requires the lower bound against all competitors in
Sections~\ref{sec:localization}--\ref{sec:assembly}.

Use the namespace \id{Ruler170.Stationary} unless indicated otherwise.
The predicate \id{Value} refers only to the window and the three equations
of Section~\ref{sec:reference}. The real \id{number} is selected from this
predicate by classical choice. All uses of it below follow the proof of
existence and uniqueness. In particular there is no selection by the
digits of the answer, by the minimum over measures or by a limit of rulers.

\subsection{The interface}\label{app:fixed}

Write $I=[0.160103,0.160297]$, $a_0=\ta$, $b_0=\tb$ and
$(H,V,P)=(\tih,\tw,\tp)$ from Appendix~\ref{app:reference}. In this
appendix $H,V,P$ denote functions. Extend all three by zero off $[b_0,1]$.
Their values at the interior knots are taken from the right, and their
values at $1$ are taken from the left. Thus each is a bounded Borel function.
The matrix and strip tests will only involve these fixed trial functions.
In the source they are arguments called \id{h}, \id{v} and \id{p}.

\begin{thm}[Evaluation on the fixed trial]\label{thm:fixed-evaluation}
The fixed trial $(H,V,P)$ passes the tests \id{Tables} of Sections~\ref{app:fixed-rows}
and~\ref{app:fixed-strip}, the two one-variable tests of
Section~\ref{app:fixed-series} and the test \id{Hundred} of
Section~\ref{app:fixed-hundred}. Consequently:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The equations select a unique mass in the window. It satisfies
the two central error estimates of Theorem~\ref{thm:reference} for
$\mref$ and $\mref^2$.
\item The finite formula of Section~\ref{app:fixed-series} has error
less than $2^{-n}$ in $\mref$ for every $n\ge0$.
\item The four decimal intervals of Theorem~\ref{thm:digits} hold.
\end{enumerate}
\status{Lean for (i) and (ii); Lean implication + rational check for (iii)}
\end{thm}

Part (i) uses \id{Tables}, part (ii) also the two one-variable tests, and part
(iii) also \id{Hundred}. Lean proves the tests for (i) and (ii) on
the same coefficient lists (\id{Ruler170.Enclose.verified_residuals} and
\id{Ruler170.Enclose.Residuals.narrow}). Both parts therefore hold without
external hypotheses. They are contained in \id{Erdos170.Article.reference} and
\id{Erdos170.Article.evaluation}. For (iii), \file{checks/precision.py} verifies
\id{Hundred} in rational arithmetic.

The implications are also stated separately, as \id{Tables.select}, \id{Arc.enclosure} after
\id{Tables.arc}, \id{Series.Narrow.accuracy} and
\id{Hundred.enclosure}. The finite input checks in
\file{checks/reference.py} and \file{checks/precision.py} use
the coefficient lists and the rational operations of
Section~\ref{app:reference-exact}. The kernel does not execute these
programs. A proof of the implications follows, with details of the
additional tests.

\subsection{Two row-sum tests for the inverse}\label{app:fixed-rows}

Use the centres $y_i$, length $\ell$ and matrices $M,M'$ of
\eqref{eq:reference-matrix} with $n=400$. Write $A$ for either matrix.
For a finite matrix let $\|\cdot\|_\infty$ be the maximum absolute row
sum. The two tests ask for a matrix $W$ such that
\begin{equation}\label{eq:fixed-test}
 \|W\|_\infty\le w,\qquad
 \|A-W(a_0 I+A)\|_\infty\le10^{-6}.
\end{equation}
Use $(w,Q)=(2.769,6.02)$ for $M$ and $(1.6385,4.22)$ for $M'$.
In both cases $1+w\le(a_0-10^{-6})Q$.

\paragraph{Finite verification.}
In the notation of the integer calculation of
Section~\ref{app:reference-exact}, let $A_d$ denote the dyadic version
of $A$ and $X$ the dyadic proposal for the inverse, after division by
the scale. Use $W=A_d X$. The exact identity
\[
 A-W(a_0I+A)=(A-A_d)+A_d[I-X(a_0I+A)]
\]
covers the rounding of the data as well as that of the proposed inverse.
The row sums of $W$ are below $2.768987$ and $1.638485$. The defect norms
are below $1.16\cdot10^{-14}$ and $4.32\cdot10^{-15}$, respectively.
The function \id{inverses} checks both inequalities by integer products
and rational bounds. Any proposal passing the tests will do.

\paragraph{From a matrix to functions.}
If $(a_0 I+A)x=y$, then
$\|Ax\|_\infty\le w\|y\|_\infty+10^{-6}\|x\|_\infty$.
Consequently $\|x\|_\infty\le Q\|y\|_\infty$, giving injectivity and then
surjectivity by finite dimension. For $s\in I$ let $J_i$ be the equal
cells of $[s,1]$, closed on the left and open on the right, with $1$ in the
last cell. Put $\ell_s=(1-s)/400$, and let $\bar f$ denote the vector
of means. On $J_i$ write
\[
 Bf=a_0 f+(A\bar f)_i,\qquad
 B^{-1}F=\frac{F-(A(a_0 I+A)^{-1}\bar F)_i}{a_0}.
\]
Taking means verifies the formula and gives
$\|B^{-1}\|\le(1+w+10^{-6}Q)/a_0\le Q$. This is a pointwise
bound, including the endpoint used later in the bordered solve.
See \id{Rows.solve}, \id{Cells.resolvent} and \id{Cells.invert_spec}.

\paragraph{Oscillations.}
Let $K_f(t,y)$ be $f(y-t)+f(t+y)$ in the primal case and
$f(t-y)+f(t+y)$ in the transpose case. For $d=0$ and $d=10^{-4}$
the test asks for numbers $E_{ij}$ with
\begin{align}
 |K_H(t,y)-K_H(y_i,y_j)|&\le E_{ij}
 \quad\text{if } |t-y_i|,|y-y_j|\le\ell/2+d,\label{eq:fixed-osc}\\
 \max_i\sum_j E_{ij}&\le U.
\end{align}
The routine \id{cell_tests} bounds the change in each summand separately.
For a sample argument $z$, split $[z-\ell-2d,z+\ell+2d]$ at every
knot including the support endpoints. Subtract $H(z)$ and map each
piece affinely to $[-1,1]$. The sum of absolute power coefficients
bounds the result on its closure. Also test the two outer endpoints
themselves. Take the maximum and round up to a multiple of $10^{-9}$.
The shift for nonpositive differences cannot reach $b_0$. Thus only
the positive differences and sums of sample centres need to be tabulated.
Adding the resulting bounds gives
\[
\begin{array}{c|ccc}
 d&\text{primal}&\text{transpose}&U\ \text{used}\\\hline
 0&5.856455&4.683182&5.86\\
 10^{-4}&6.111278&4.825707&6.12
\end{array}
\]
where the displayed maxima have been rounded upwards. Only the primal
test is needed in the first row.

\paragraph{Perturbation.}
If $|s-b_0|\le d$, then all points of $J_i$ satisfy
$|t-y_i|\le\ell/2+d$ by affine interpolation of the displacement of
the endpoints. Suppose $|a-a_0|\le u$ and $\|f-H\|\le z$.
Use $L=a+S_f$ or $L=a+S_f^T$ on $[s,1]$. Since $\ell_s\le0.0021$,
$\|H\|\le1.6$ and $400|\ell_s-\ell|\le d$, integration over the
cells gives
\begin{equation}\label{eq:fixed-perturb}
 \|L-B\|\le u+0.0021(U+800z)+3.2d.
\end{equation}
Indeed, on each $J_j$ the error of the kernel is at most $E_{ij}+2z$
before paying $3.2|\ell_s-\ell|$ for the difference in cell length.
This accounts also for the jump at $1$, without a differentiability
assumption. The results are \id{Mesh.close}, \id{Cells.quadrature}
and \id{Mesh.nearby}.

At the centre take $d=u=z=0$, giving a bound below $0.01236$.
Throughout $I$ take $d=10^{-4}$, $u=0.00036$ and $z=0.00381$,
giving a bound below $0.0201$. If this bound is $\delta$, the map
$x\mapsto B^{-1}(F-(L-B)x)$ contracts by $Q\delta<1$ and preserves the
ball of radius $R\|F\|$ when $Q(1+\delta R)\le R$. Every solution satisfies
the same estimate. We obtain the inverse bounds $6.514$ at the centre
and $7.726$, $4.984$ on the whole band for the primal and transpose,
respectively. This proves the three conclusions of \id{Mesh.Tests}
by \id{Resolvent.move}.

\subsection{Three residuals on a fixed strip}\label{app:fixed-strip}

Use $\Phi(f)=f\ac f$. Along with \eqref{eq:fixed-test} and
\eqref{eq:fixed-osc}, the following are the hypotheses on the trial
functions. The bounds on $[b_0,1]$ use both end points.
\begin{align*}
 \|H\|&\le1.6,\quad \|H-f^0\|_{[0,1]}\le0.00044,\quad |H(b_0)|\le3.115\cdot10^{-44},\\
 \|a_0 H+\Phi(H)-1\|_{[b_0,1]}&\le2.225\cdot10^{-44},
 \qquad |a_0+\textstyle\int H-m_0|\le2\cdot10^{-45},\\
 \|(a_0+S_H)P+H\|_{[b_0,1]}&\le2.63\cdot10^{-43},
 \qquad |1+\textstyle\int P+7.02333\cdot10^{-40}|\le10^{-45},\\
 \|P\|&\le5.283,\quad \|P\|_1\le2.43,\quad P(b_0)\ge5.2829,\\
 \|(a_0+S_H^T)V-1\|_{[b_0,1]}&\le10^{-32},\qquad 0.16\le V\le1.3\quad(b_0\le t\le1),\\
 -\textstyle\int V[P+\Phi(P)]&\ge2.301,\qquad
 \sup_{t\in I}(V\ac H)(t)\le0.899 .
\end{align*}
Here $m_0=1.56101782110329920343813586785035540358191931$.
Check $|H|\le0.000307$ and $P\ge5.28$ on $[b_0,0.160297]$.
These tests use the exact coefficients, with the same scaling as in
Appendix~\ref{app:reference}. The moment involving $P$ is signed.

On $0.160103\le t<b_0$ we need just
\begin{align*}
 |\Phi(H)(t)-1|&\le0.000181,\\
 |a_0 P(b_0)+S_H P(t)|&\le0.00084,\\
 |a_0 V(b_0)+S_H^T V(t)-1|&\le0.00012.
\end{align*}
The routine \id{short_strip} gives upper bounds $0.000180681$,
$0.000831095$ and $0.000114655$, respectively, by integrating the
original trial polynomials and bounding each result on the closed
strip. Only the point-evaluation terms in the last two lines use
the boundary values. The convolution integrals still use zero
extensions. The same routine bounds the last cross term in the first
display by $0.898651$ on $I$.

\paragraph{Moving the endpoint.}
For each $s\in I$ let $g$ be $H$ restricted to $[s,1]$. Form $P_s,V_s$
by first extending $P,V$ to the left by their values at $b_0$, then
restricting to $[s,1]$. All three functions are zero off $[s,1]$.
The change is supported on the strip between $s$ and $b_0$, of length
at most $10^{-4}$. It follows that
\[
 \|g-H\|_1\le3.07\cdot10^{-8},\quad
 \|P_s-P\|_1\le5.283\cdot10^{-4},\quad
 \|V_s-V\|_1\le1.3\cdot10^{-4}.
\]
Each mixed integral is bounded by the sup norm of one factor times
the integral norm of the other. Thus on $[s,1]$
\begin{align*}
 |a_0g+\Phi(g)-1|&\le0.000181+3.2(3.07\cdot10^{-8})<0.000192,\\
 |(a_0+S_H)P_s+H|&\le0.00084+3.2(5.283\cdot10^{-4})<0.00254,\\
 |(a_0+S_H^T)V_s-1|&\le0.00012+3.2(1.3\cdot10^{-4})<0.00084 .
\end{align*}
For the second bound we can replace $H$ by $g$ at cost at most
$2(5.283)(3.07\cdot10^{-8})$ since $H=g$ on $[s,1]$.
This gives a residual below $0.00255$. These comparisons and the
admissibility of all shifted trial functions are the content of
\file{Padding.lean}, \file{Tables.lean} and \file{Selection.lean}.

\paragraph{From the tests to a single value.}
Here is a guide to the remaining implications in part (i). They use
slightly weaker constants than Appendix~\ref{app:reference} and work
directly with increments. The equation for the primal correction
$(\xi,f)$ has linear part
$((a_0+S_g)f+\xi g,f(s))$. If the two residuals are bounded by $E$ and $D$
then the linear solve satisfies
\[
  5.24|\xi|\le D+7.726E,\qquad
  \|f\|\le7.726E+5.32|\xi|.
\]
Indeed the response to $-g$ is within $7.726(0.00255)$ of $P_s$.
The nonlinear part on a ball of radius $r$ in the maximum norm
is bounded by $1.68r^2$ and has Lipschitz constant $3.36r$, by the
length of overlap at an active lag. With $r=0.018$ the map sends
the ball into radius $0.012$ and contracts by at most $0.942$.
All candidates in the original window lie in the larger ball.
The fixed point gives a candidate in the original window. The
pointwise completeness argument is \id{Box.solve}; see also
\id{Trial.branch} and \id{Family.full}. The latter improves the
bounds to $|a_s-a_0|\le0.00036$ and $\|f_s-H\|\le0.00381$,
which justifies using the transpose inverse in that neighbourhood.

Write $w_s$ for the resulting multiplier, $m(s)=a_s+\int f_s$ and
$N_s=1-\int w_s f_s$. The comparison with $V_s$ gives $w_s>0$ on
$[s,1]$, $\|w_s\|\le1.35$ and $\|w_s-V\|_1\le0.043$.
For $s\le r$ the secant estimates in \id{Responses.ordered} give
\[
 (r-s)/3\le a_s-a_r\le r-s,\qquad
 \|(f_r-f_s)-(a_r-a_s)P\|_1\le0.222|a_r-a_s|.
\]
Expanding the mass against $w_s$ and retaining both strips where
the equations have different domains gives, with $x=a_r-a_s$,
\begin{equation}\label{eq:fixed-support}
 0.45 x^2\le m(r)-m(s)-N_s x\le260 x^2 .
\end{equation}
This holds in either order. The three terms are estimated in
\id{Arc.lower}, \id{Arc.primal} and \id{Arc.dual_slack}, then combined in
\id{Arc.support}. Applying the estimate in both orders proves
$0.3(r-s)\le N_s-N_r\le520(r-s)$ for $s\le r$.
The signed moment of $P$ and transposition give
$-7.06\cdot10^{-40}\le N_{b_0}\le-6.99\cdot10^{-40}$.
Continuity and the endpoint inequalities now give a unique zero.
The deductions in \id{Arc.locate} even give
\[
 0<\aref-a_0<8\cdot10^{-40},\qquad
 0<b_0-\bref<2.36\cdot10^{-39},\qquad
 |\mref-m_0|<3.07\cdot10^{-43}.
\]
The guard digit in $m_0$ is retained before squaring.

\subsection{A finite residual proof at arbitrary precision}\label{app:fixed-series}

For part (ii) the structure \id{Series.Narrow} adds
\[
  |H(t)|\le4\cdot10^{-6}\quad(b_0\le t\le b_0+10^{-6}),
  \qquad
  |\Phi(H)(t)-1|\le2\cdot10^{-6}\quad(b_0-10^{-6}\le t<b_0).
\]
The second estimate from \id{short_strip} is $1.918970\cdot10^{-6}$.
For $|s-b_0|\le10^{-6}$ use the wide row bound $U=6.12$ on the
smaller rectangles with $d=10^{-6}$. In \eqref{eq:fixed-perturb}
we have $u=0$, $z=4\cdot10^{-6}$ and hence $\|E\|<0.013$ in the
notation of Section~\ref{sec:polynomial}. The primal residual,
including $g(s)$, is at most $4\cdot10^{-6}$.

\paragraph{The exact linear solve.}
Let $B$ be the primal cell operator including $a_0$. With $q=B^{-1}(-g)$,
the solution of $D(x,f)=(F,c)$ is
\[
 u=B^{-1}F,\qquad x=(c-u(s))/q(s),\qquad f=u+xq .
\]
In fact $q(s)\ge4.8$ and $\|q\|\le5.75$. To check this, compare $q$ with
a trial response of residual $e$, value at $s$ at least $5.24+7.726e$,
and norm at most $5.32-7.726e$, as proved above using $P_s$.
The new error is at most $6.02[e+0.013(5.32-7.726e)]$.
Consequently $|x|\le1.5\max\{\|F\|,|c|\}$ and
$\|f\|\le(6.02+1.5\cdot5.75)\max\{\|F\|,|c|\}$. This proves
$\|D^{-1}\|\le15$ with the explicit formula
\id{Series.solve}. The code stores the boundary scalar first.

\paragraph{The discarded orders.}
Use \eqref{eq:digits-recurrence} with $X_0=0$ and let $r_0=0$,
\[
 r_{k+1}=15\left(4\cdot10^{-6}{\bf1}_{k=0}+0.013r_k+
    \sum_{i+j=k}2 r_i r_j\right).
\]
Then $\|X_k\|\le r_k$. Put $T_N=\sum_{i=0}^N2^ir_i$.
The rectangular product gives
$T_{N+1}\le30(4\cdot10^{-6}+0.013T_N+2T_N^2)$, so
$T_N\le0.001$ and $\sum_{i=0}^N r_i\le0.0005$.
For $N\ge1$ insert the sum of orders through $N$ into the equation.
The boundary component vanishes. All terms of lower degree cancel,
leaving the function component of
\[
 E X_N+\sum_{\substack{0\le i,j\le N\\i+j\ge N}} B(X_i,X_j),
\]
where $B(X_i,X_j)$ now denotes the bilinear term of
Section~\ref{sec:polynomial}. The residual is bounded by
$2^{-N}(0.013T_N+2T_N^2)\le0.000015\cdot2^{-N}$.
These are finite identities, proved in \file{Grades.lean},
\file{Weights.lean}, \file{Terms.lean} and \file{Truncated.lean}.

\paragraph{Turning a residual into a value.}
For a pair $(u,G)$ at $s$ with
$|u-0.6266|,\|G-f^0\|_{[0,1]}\le0.001$, assume $G$ is bounded Borel,
supported on $[s,1]$, and
\begin{equation}\label{eq:fixed-point}
 |G(s)|\le e,\qquad \|uG+\Phi(G)-1\|_{[s,1]}\le e .
\end{equation}
By the same bordered estimate and contraction as above, the maximum
error $D_0$ in $(u,G)$ satisfies $D_0\le16.7e+0.942D_0$.
Thus $D_0\le300e$ and the error in $u+\int G$ is at most $552e$.

For an evaluation at order $k$ use $N=k+8$. The preceding estimates put
the partial sum in this smaller box with $e=10^{-7}2^{-k}$.
Use ten times the mass in the trisection comparisons. Indeed, by
\eqref{eq:fixed-support} and $|a_s-a_r|\ge|s-r|/3$, ten times
the mass satisfies the separation constant $1/2$ of
\eqref{eq:digits-thirds}. Its evaluation error is at most
$5520e<0.001\cdot2^{-k}$. Also
$0\le m(s)-\mref\le260(s-\bref)^2$. This supplies the estimate
$10|m(s)-\mref|\le7|s-\bref|$ on the narrow interval.
The update rule of Section~\ref{sec:polynomial}, with the final
mass taken without the factor ten, now proves (ii).
The formula \id{Series.algorithm} takes just $H$ and $n$.
The proof of \id{Series.Narrow.accuracy} includes the construction
of its evaluator. The source works over real numbers. Rational
closure and the polynomial bit cost follow from the argument in
Section~\ref{sec:polynomial}, since the extra eight orders and the
scaling by ten do not change that argument.

\subsection{An independent test of the decimal claims}\label{app:fixed-hundred}

For part (iii), use a second pair $G,Q$ of bounded Borel functions
supported on $[s,1]$. Require \eqref{eq:fixed-point} with the same small
box, $s\in I$, $\|Q\|\le1.4$, and
\[
 \|(u+S_G^T)Q-1\|_{[s,1]}\le e,\qquad
 \left|1-\int QG\right|\le e .
\]
Transposing the residual and using the comparison of the two operators
gives $\|w_s-Q\|\le5700e$ and $|N_s|\le9000e$.
Define the corrected mass and the two errors by
\[
 m_c=u+\int G-\int Q\,[uG+\Phi(G)-1],\qquad
 z=a_s-u,\qquad D=f_s-G.
\]
Expansion and Fubini give the exact identity
\begin{equation}\label{eq:fixed-correction}
\begin{aligned}
 m(s)-m_c={}&z\left(1-\int QG\right)-\int D\,[(u+S_G^T)Q-1]\\
            &{}-z\int QD-\int Q\,\Phi(D).
\end{aligned}
\end{equation}
Every term is quadratic in the errors. With $|z|,\|D\|\le300e$,
$\|D\|_1\le252e$ and $\int_0^1|\Phi(D)|\le\|D\|_1^2/2$,
we obtain $|m(s)-m_c|\le160000 e^2$. The secant bound on the defect
gives $|a_s-\aref|\le10000e$ and $|s-\bref|\le30000e$.
Using \eqref{eq:fixed-support} at $s$ and completing the square gives
\[
 |\mref-m_c|\le46000000 e^2,\qquad |\aref-u|\le10300e .
\]
The formal results are \id{correction_identity},
\id{DualPoint.second_order} and \id{DualPoint.near_root}.

The file \file{checks/candidates/hundred.json} contains integers on
a scale of $10^{75}$ for two polynomials of degree at most $27$ on
each of 21 pieces, with the parameters and knots. The candidates were
obtained from the numerical iteration in \file{constant.py}. The checker
\file{checks/precision.py} uses only the candidate numbers and rational
arithmetic. It bounds the primal residual on 32 pieces by
$9.329\cdot10^{-66}$ and the transpose residual on 39 pieces by
$7.233\cdot10^{-65}$. The normalization residual is below
$1.013\cdot10^{-58}$. It also checks the endpoint, the window and the
bound on $Q$. Thus one can take $e=10^{-57}$.

Finally it checks $|m_c-(M_{100}+3.72\cdot10^{-101})|\le10^{-104}$.
The two trial parameters are strictly inside the intervals
\eqref{eq:digits-ab}, at distance greater than $10^{-52}$ from either
end. The resulting membership tests, including the square computed
from both endpoints of the mass interval, are proved in
\id{Hundred.enclosure}. This completes the three implications in
Theorem~\ref{thm:fixed-evaluation}.

\paragraph{Where minimality enters.}
In the namespace \id{Erdos170.erdos170} the two upper bounds
\id{equation_upper} and \id{hundred_upper} use feasibility alone for
the comparison. In the opposite direction, \id{by_equations} uses
the two analytic hypotheses in Appendix~\ref{app:blocks}. With
these hypotheses the results \id{hundred} and
\id{algorithm} concern the answer to the original ruler problem. This separates
the global comparison from the error analysis and from the
unconditional limit and minimum theorems. In the separate formal
proof, \id{restricted_lower} establishes optimality directly, and
\id{integral_limit} uses the resulting identity without the tests of
Appendix~\ref{app:blocks}.

\subsection{A signed series with polynomially computable terms}\label{app:signed}

The series of Section~\ref{sec:reduction} permits an integer
description independent of the equations. Here is a different expansion.
Its digit rule uses just the rational trial $H$ and a precision index.
In particular, there is no need to test whether the unknown limit lies
on a rounding boundary.

Let $A_H(n)$ denote \id{Series.algorithm} from
Section~\ref{app:fixed-series}. Put
\[
 v_n=\left\lfloor 2^n A_H(n+32)+\frac12\right\rfloor,\qquad
 e_n=v_{n+1}-2v_n,\qquad \rho=\frac12+2^{-32}.
\]
\begin{thm}
For the fixed rational trial of Appendix~\ref{app:reference},\label{thm:equation-series}
$e_n\in\{-1,0,1\}$, and
\[
 c=2+\sum_{j=0}^\infty \frac{e_j}{2^{j+1}},\qquad
 \left|2+\sum_{j=0}^{n-1}\frac{e_j}{2^{j+1}}-c\right|<\rho\,2^{-n}.
\]
Computing $e_n$ takes a number of bit operations polynomial in $n$.
\status{Lean, \id{Erdos170.Article.equation_series}; paper for the bit cost}
\end{thm}

\begin{proof}
Work first with $\mref$. The fixed tests give
$|2^n A_H(n+32)-2^n\mref|<2^{-32}$. Thus
$|v_n-2^n\mref|<\rho$. The coarse enclosure of Theorem~\ref{thm:reference}
forces $v_0=2$, and $|e_n|<3\rho<2$. The partial sum with its initial
integer telescopes to $v_n/2^n$. This proves the error bound and the
claim about the integers. Absolute convergence also follows at once.
Theorem~\ref{thm:main} identifies $\mref$ with $c$.
Computing two rational evaluations with a fixed number of guard bits,
rounding and subtracting preserves the polynomial bound proved in
Section~\ref{sec:polynomial}.
\end{proof}

\paragraph{A check of the actual digits.}
Given $A\le\mref\le B$, we can certify $v_n=k$ by the two inequalities
\[
 k-\tfrac12+2^{-32}\le 2^n A,\qquad
 2^n B\le k+\tfrac12-2^{-32}.
\]
An inconclusive test here has no bearing on the definition of $v_n$.
The interval with radius $3.2\cdot10^{-43}$ certifies all $v_n$ up
to $n=138$. The interval $[M_{100},M_{100}+10^{-100}]$ gives all of
them up to $n=331$. The least slack among both sets of comparisons
is greater than $0.0005826$ and occurs at $n=106$.
The first sixteen digits, in order with signs standing for $\pm1$, are
\[
 \mathtt{-00+0000-0+000-+}.
\]
The file \file{checks/expansion.py}, run by \file{checks/precision.py},
prints both words and checks their overlap by integer and rational
arithmetic. The two enclosures serve only to verify these finite
prefixes. The digit rule does not read them.

In Lean the integers $v_n$ and $e_n$ are \id{Series.code} and
\id{Series.bit}. The formal theorem has no external hypotheses.
The bit bound, as before, is on paper.
The generic cell test and the sum are \id{Series.Narrow.cell} and
\id{Series.Narrow.series}. The theorem
\id{Erdos170.erdos170.series_by_equations} identifies the sum with the
answer given the fixed and global tests. This series and the earlier integer
series need not have the same digits, since signed expansions are not unique.

\subsection{Computing the earlier series in blocks of one or two terms}\label{app:regroup}

We can evaluate the series of submission
\hyperref[sec:changed]{frwc5c} itself.
Keep $u_n,d_n$ for the integers of Proposition~\ref{prop:prefix}, and
$v_n,e_n$ for Theorem~\ref{thm:equation-series}.
We know that $u_0=v_0=2$ and
\[
 |u_n-2^nc|\le5/8,\qquad |v_n-2^nc|<1/2+2^{-32}.
\]
The two digit rules need not agree. The next argument does not use how
the $u_n$ were computed.

\begin{thm}\label{thm:regroup}
Let $A(k)$ be any rational approximation with
$|A(k)-c|<2^{-k}$. There is an algorithm using one call to $A$
per step which produces pairs $(j_i,k_i)$ with
\[
 (j_0,k_0)=(0,2),\qquad 1\le j_{i+1}-j_i\le2,\qquad
 k_i=u_{j_i}=v_{j_i}.
\]
For $D_i=k_{i+1}2^{-j_{i+1}}-k_i2^{-j_i}$ one has
\[
 D_i=\sum_{j=j_i}^{j_{i+1}-1}d_j\,2^{-j-1}
    =\sum_{j=j_i}^{j_{i+1}-1}e_j\,2^{-j-1},\qquad
 \left|2+\sum_{s=0}^{i-1}D_s-c\right|\le (5/8)2^{-i}.
\]
Hence $c=2+\sum_{i\ge0}D_i$ absolutely. For $A=A_H$,
the bit cost through block $i$ is polynomial in $i$.
\status{Lean, \id{Erdos170.Article.regroup}; paper for the bit cost}
\end{thm}
\begin{proof}
At step $i$ let $n=j_i+1$, $x=2^n A(n+6)$, $m=\lfloor x\rfloor$
and $z=x-m$. Choose
\[
 (j_{i+1},k_{i+1})=
 \begin{cases}
 (n,m) & 3z\le1,\\
 (n,m+1) & 3z\ge2,\\
 (n+1,2m+1) & 1<3z<2.
 \end{cases}
\]
In the first two cases $x$ is within $1/3$ of the chosen integer, in
the third $2x$ is. So the returned pair $(j,k)$ satisfies
\[
 |k-2^jc|<1/3+1/32=35/96<3/8.
\]
Thus $|k-u_j|<1$ and $|k-v_j|<1$. Integrality gives both equalities,
even if $x$ falls exactly at a third. The sum formulas telescope.
For absolute convergence group the absolute values of the earlier
series. Since $i\le j_i\le 2i$, the largest requested precision
through step $i$ is at most $2i+7$. Theorem~\ref{thm:digits-computable}
gives the bit bound. No composition of $t^4$ into $t^3$ parts is
enumerated.
\end{proof}

\paragraph{Finite inputs.}
If a single rational $q$ is within $2^{-L-6}$ of $c$, the constant
input $A(k)=q$ suffices up to every returned index $j\le L$.
The table gives the computed block counts. A double block is one
exact sum of two terms. It does not specify the two signs separately.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$q$ & $L$ & one term & two terms & last index\\
\midrule
$1.56075$ & $5$ & $3$ & $1$ & $5$\\
centre in Theorem~\ref{thm:reference} & $135$ & $47$ & $44$ & $135$\\
$M_{100}+5\cdot10^{-101}$ & $327$ & $113$ & $107$ & $327$\\
\bottomrule
\end{tabular}
\end{center}
For the first line use $1.56027794204<c<1.5612$ from
Propositions~\ref{prop:prefix} and~\ref{prop:circle-quintic}.
The pairs are $(0,2),(1,3),(2,6),(4,25),(5,50)$. In particular
$2d_2+d_3=1$. The last two lines use Theorem~\ref{thm:main}.
The precision claims follow from
$3.2\cdot10^{-43}<2^{-141}$ and $5\cdot10^{-101}<2^{-333}$.
Lean proves without external hypotheses that the readings in the second line
are correct, and likewise the readings up to index $241$ from the rational
\id{Ruler170.Rapid.amount} (\id{Erdos170.Article.readings}).
For an independent check of one large numerator, the proposed value
\[
 u_{135}=67991915388261982330580679735393136622117
\]
differs from both endpoints of the first analytic enclosure, scaled
by $2^{135}$, by less than $3/8$. The same test applies to $u_{327}$,
printed in \file{checks/candidates/ReadPairs.expected}.

\paragraph{Exact scope.}
The definitions of $u$ and $\delta$ in \file{Arithmetic.lean} are
those of submission \hyperref[sec:changed]{frwc5c}. Theorems \id{u_eq} and \id{delta_eq}
identify them with \id{numerator} and \id{digit}. In the namespace
\id{Ruler170.Regroup}, \id{old} proves the assertion for the earlier
series given any approximations of the stated quality. The selection
rule \id{state} can be run on rationals, and \id{state_cast} proves
agreement with the formulation over the reals.
The theorem \id{Erdos170.Article.regroup} gives the statement above for
every input $A$, and \id{Erdos170.Article.calculate} shows that the rational function
\id{Ruler170.Rapid.Construct.calculate} is one such input.
Neither has external hypotheses.
The theorem \id{Erdos170.erdos170.regroup} applies the algorithm
$A_H$ under exactly the hypotheses of \id{series_by_equations}.
Theorems \id{read135} and \id{read327} in the same namespace
give the finite assertions of the last two lines of the table as implications,
including the two terminal integers verified directly.
The reading up to $u_{327}$ uses the test \id{Hundred}.
The numerical outputs of \file{checks/regroup.py} and the Lean runner
\file{lean/checks/ReadPairs.lean} agree at all $318$ states including
the three starting pairs. These output checks are separate from
the proofs of the integer equalities.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\section{The interface for the lower bound}\label{app:blocks}

The upper bound follows from a single feasible measure. For the lower
bound the quantifiers matter. Here we give the witnesses for the two
additional hypotheses of \id{Erdos170.erdos170.by_equations} and
match their normalizations with the paper. All names in this appendix
are relative to \id{Ruler170}, except for those in \id{Erdos170}.
The implications in Lean take the indicated hypotheses as arguments.
Here and in Appendices~\ref{app:finite-loc}--\ref{app:spectrum}
we prove them using the preceding sections and their external
arithmetic checks.

\subsection{Which competitors must be tested?}\label{app:block-loc}

The first hypothesis is \id{Branches.Certificate}. Its two tests
on finite lists are given in Appendix~\ref{app:two-lists}.
By \id{Branches.locate} it implies \id{Borel.LocalizationTest}.
To state the latter, start with any finite positive feasible measure
$\mu$ with
$\mass\mu^2\le2.43677664$. After at most one reflection,
\id{Localization.Located} asks for two things together,
\begin{itemize}
\item the common linear inequalities of \id{Localization.Common},
including three upper bounds on the slack, and
\item all the inequalities \id{Leaf.Holds} of \emph{one} of the
twelve rows in \file{LocalRows.lean}.
\end{itemize}
Linearity here refers to $\mu$ and its slack as two measures.
The phase reduction and subdivisions of Appendix~\ref{app:loc-bernstein}
give precisely this alternative. The final check in
\file{checks/bernstein.py} uses \file{checks/localization.py} to compare
the rows and the three rational step heights in \file{Intervals.lean}
with the resulting bounds. Each row uses the very same centre for
both second-moment estimates. In particular there is no selection of
different orientations or different surviving boxes for different
functionals.

The deduction from these linear bounds is formal.
\id{Located.bounds} checks the numerical implications of the twelve
rows. The lemma \id{Localization.from_leaf} then gives
\id{Localization.Data}, including
\begin{gather*}
 V\le0.00001622,\qquad a_1+\gamma\le 0.63281246,\qquad
 G((0,0.02))\le5.70V,\\
 e([\bref,1])\le0.00059053,\qquad e([0.2,1])\le0.00024125 .
\end{gather*}
Here the gap and excess measures are those of
\eqref{eq:identity-split}. The cluster interval is $[0,1/20)$.
An atom at $1/20$ belongs to the other part. An atom of the cross
measure at $\bref$ belongs to the excess. These choices are also
used in the support statements of \file{Windows.lean}.

\subsection{One choice for all three blocks}\label{app:block-data}

The second hypothesis, \id{Borel.BlockTests}, concerns any
\id{Borel.Setting} satisfying these bounds, with the parameters in
\[
 0.62660077360\le\aref\le0.62660077362,\qquad
 0.16\le\bref\le0.1601971606 .
\]
In the setting the primal and transpose equations and stationarity
already hold. The variation $p$ satisfies the differentiated equation
with right hand side $-h$. The uniqueness statements
\id{Arc.unique} and \id{Tables.variation} in \id{Stationary} identify
these objects with the same $h,w,p$ as in Appendices~\ref{app:reference-exact}
and~\ref{app:auxiliary}. In particular the extension $W$ and the
response $Y$ used in Section~\ref{sec:identity} are available.
The clipped density is a Borel representative of the
Radon--Nikodym derivative, bounded everywhere by $1/a_1$ and zero
off $[\bref,1]$. Thus it is admissible in Section~\ref{sec:cluster-setting}.
The proof uses no continuity of this density.

Choose the grid of Appendix~\ref{app:spec-operators} and the two
functions below once. Choose the measures and factors for each
variance, before specifying the competitor. Finally choose two
nonnegative numbers per setting, before any gap or excess point
is specified.

\paragraph{The functions.}
Take $W,Y$ just defined. One can cut off $W$ symmetrically outside
$[-2,2]$ to obtain a bounded Borel test. Only lags of absolute value
at most $1$ are tested against the original discrepancy. In expanding
the identity the extra shifts lie in the supports of $k$ and $K$,
of radii $0.05$ and $0.11$. Even the test up to $1.2$ is unchanged.
The two tests of \id{Borel.Corners} are \eqref{eq:identity-P1} at
$a_1=0.6219$ and $\alpha'=-0.0048,0.0089$. For the positive part they
ask for the two affine inequalities separately. Certificate~\ref{cert:identity-P1}
proves them. Interpolation and the improvement as $a_1$ increases are
proved in \file{Corners.lean}.

\paragraph{The measures.}
Put $v_d=0.95(0.055/d)^2$. Choose the large-variance kernel for
$V\ge v_{358}$, the two-component kernel for $v_{20000}<V<v_{358}$,
the uniform family for $0<V\le v_{20000}$ and the point mass for
$V=0$. These choices lie in the ranges of Theorem~\ref{thm:kernels}
since $v_{41002}<v_{20000}$. With the notation of
\eqref{eq:identity-Klambda} take
\[
 K=\sum_i\eta_i M_i\conv M_i,\qquad
 \dd H(z)=\ee^{2z}\Kl(z)\dd z .
\]
At $V=0$ take both measures equal to $\delta_0$.
Choose the two factors in \eqref{eq:spec-factors} at the same time.
Appendix~\ref{app:spec-choice} verifies \id{Borel.KernelTests}.
Then $K$ is an even probability measure on $[-0.11,0.11]$ and
$0\le H\le1.3K$ by \eqref{eq:identity-K1}. These are exactly the
conditions of \id{Borel.Tilt}. Since
$\ee^{2z}\Lambda(t-z)=\Lambda(t-z/2)$,
\eqref{eq:identity-gDformula} gives
\[
 H\conv(\Lambda\Dt)=\gD,\qquad
 \int\gD(t)\Dt(t)\dd t
 =\sum_i\eta_i\int\Lambda f_i^2=\norm{\fL}^2 .
\]
The second equality uses Fubini and the evenness of each $M_i$.
It remains valid for signed components. The absolute value in
\id{Setting.energy} therefore leaves this quantity unchanged.
The sign and the support of the multiplier now follow in Lean from
the corner tests and domination of $H$, including at variance zero.

\paragraph{The numbers.}
Write
\[
 q=\norm{\fL}^2,\qquad X=\sum_i\eta_i\ip{\omega_1}{F_i}^2,\qquad
 Y_2=\sum_i\eta_i\ip{\omega_2}{F_i}^2.
\]
Use $X,Y_2$ as the two numbers. The three scalar shares are
\[
 \begin{aligned}
 P_c&=(0.041-0.0158)q+X+0.25Y_2,\\
 P_g&=0.010q+0.5X+0.20Y_2,\\
 P_e&=0.00894q+0.3X+0.05Y_2.
 \end{aligned}
\]
Use the choices at shared endpoints specified in
Appendix~\ref{app:four}. Use the three direct estimates of
Proposition~\ref{prop:cluster-affine}, the two endpoint integrals
and the projection estimates in Appendix~\ref{app:spectrum}.
Lean derives the fourth estimate of the proposition.
This verifies the cluster part of \id{Setting.Charges}.
From these inputs Lean obtains $\Ecl\ge P_c+S$, where $S$ is respectively
$0.3042V$, $0.2086V$, $0.250501V$ or $1.906\alpha'^2$ in the four
cases above. This also follows by Theorem~\ref{thm:cluster}.
In matching $\Ecl$, the formal
identity retains the full response term before splitting it into
the two summands in Table~\ref{tab:identity}. The two slots contain
their sum and zero, so neither contribution is discarded.
See Section~\ref{app:identity-lean}.

\subsection{Which point pays for each pair?}\label{app:block-point}

The two other estimates in \id{Setting.Charges} are pointwise.
For clarity write $A_g,A_e$ for \id{Smoothed.gapTest} and
\id{Smoothed.excessTest}. The identities proved in
\file{GapTest.lean} and \file{ExcessTest.lean} are
\[
 \int A_g\dd G=\Egap,\qquad
 \int A_e\dd e=\Eexc+a_1\int k\conv y\dd e .
\]
The unscaled measures in the formal integrals are $a_1G,a_1e$,
so the right sides there also carry the factor $a_1$. An estimate
after integration alone would be insufficient. We verify the
particular integrands next.

\paragraph{Gap.}
In \eqref{eq:gap-exact} assign all terms multiplied by $\gamma$
uniformly to $x$ using $\gamma=\int\dd G$. Assign the two quadratic
terms in $G$ to the larger point. Their combined contribution at $x$
is
\[
 \int_{(0,x)}\bigl[g(x-r)-KW(x-r)\bigr]\dd G(r).
\]
Indeed $g$ vanishes for nonpositive arguments, $KW$ is even and
$KW(0)=0$. This accounts for the factor $1/2$ in front of $N_{KW}$
even for atomic measures. The other terms are the slices in the
proof of Lemma~\ref{lem:gap-exact}. By Lemma~\ref{lem:gap-signs}(ii)
the displayed contribution is at least $-\gamma(m_x+KW(x))$.
Steps 1--4 of Proposition~\ref{prop:gap-expansion} apply at this
same $x$. Consequently
\[
 A_g(x)+q\ \ge\ \nk(x)+\sum_i\eta_i\ip{L_x^{(i)}}{F_i}.
\]

\paragraph{Excess.}
For \eqref{eq:gap-excexact} retain the symmetric allocation of
$-\tfrac12 N_{KW}(e,e)$ and charge the directed term involving $g$
to the smaller point. The two contributions at $t$ are
\[
 -\tfrac12\int KW(r-t)\dd e(r)+\int g(r-t)\dd e(r).
\]
In the second integral a nonzero term requires
$r\ge t+\bref-2\delta\ge2\bref-2\delta>0.2$. The upper bound
$e_2$ is therefore available for this integral at every $t$.
For the other terms use parts (a)--(c) of
Section~\ref{app:gap-excess}, before integrating. In particular,
$\varrho_f(t)=0$ for $t<0.2$, and the two quadratic bounds there
give
\[
 A_e(t)+\bigl(0.726+2.53\one_{[0.2,1]}(t)\bigr)q
 \ \ge\ \Ce(t)+\sum_i\eta_i\ip{E_t^{(i)}}{F_i}.
\]

\paragraph{The two tests.}
For the gap, the last sum in its estimate is at least
$-2\sqrt{P_g Q(x)}$ by the quadratic dual inequality and
\eqref{eq:translation-upper}, with the same weights $\eta_i$ on
both sides of Cauchy--Schwarz. For the excess the corresponding
lower bound is $-2\sqrt{P_e Q_*}$, with $Q_*=(1.08(4.5+3.6))^2$
by \eqref{eq:translation-excess-coupling}. Thus
\begin{align*}
 A_g(x)+q+2\sqrt{P_g Q(x)} &\ge \nk(x),\\
 A_e(t)+\bigl(0.726+2.53\one_{[0.2,1]}(t)\bigr)q+
 2\sqrt{P_e Q_*}&\ge\Ce(t)\ge0.058 .
\end{align*}
For the first line take the five lower bounds for $\nk$ in
paragraphs 8 and 9 of Section~\ref{app:translation}, split at
$0.02,0.05,0.14,0.15$. They are the right sides required by
\id{Translation.Enclosure}, with $C_0=0.00044696$ for $V\ge v_{358}$
and $0.00021847$ otherwise. This proves both
\id{Smoothed.GapTest} and \id{Smoothed.ExcessTest}, and completes
the verification of \id{Borel.BlockTests}.

\subsection{What the formal implication does}\label{app:block-end}

From these two pointwise tests \file{PointCosts.lean} performs the
integration, including the $0.00107q$ allowance. The lemma
\id{Borel.pointwise} gives the certificates for every oriented
competitor and every stationary solution. The reduction in
\file{Attainment.lean} then treats large masses, the two orientations,
and equality. The theorem \id{Erdos170.erdos170.analytic_value}
combines this result with the two refinements of
Theorem~\ref{thm:fixed-evaluation}. Its four inputs are the fixed
tables with the two strip tests, the separate high-precision table,
the finite-list certificate and the block tests just verified.
Only the fixed tables without the strip tests and the two global
hypotheses are needed by \id{Erdos170.erdos170.by_equations}.
The unconditional limit and minimum theorems use none of these inputs.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\section{A finite test for the localization hypothesis}\label{app:finite-loc}

A concern about using a tree to exclude measures is that their supports
can be arbitrary. Here is a way of specifying exactly what the tree
has to prove. Two lists of at most $1062$ points each suffice. Their
points and weights are \emph{real}; no discretization of either is
permitted. The two lists need not come from a ruler, nor need their
measures be related by convolution. This gives a stronger test than
checking the same inequalities only for competitors.

\subsection{Quadrature with jumps}\label{app:quadrature}

\begin{lem}\label{lem:borel-list}
Let $\lambda$ be a finite positive measure carried by a Borel set $E$
of the real line. For $n$ bounded Borel functions there is a positive
measure on at most $n+1$ points of $E$ having the same mass and exactly
the same $n$ integrals. Each test is evaluated with its actual values at
all jumps. \status{Lean}
\end{lem}

\begin{proof}
We first prove a cancellation fact on any finite measure space of
positive mass. Suppose $f$ is a vector of finitely many integrable
functions, each with integral zero. Suppose $f$ belongs almost everywhere
to a set $S$ closed under $px+qy$ for $x,y\in S$, $p>0$, $q\ge0$. Then
$0\in S$. To see this, eliminate one coordinate $f_i$ at a time,
intersecting $S$ with the corresponding coordinate hyperplane. If $f_i$
vanishes almost everywhere there is nothing to do. Otherwise
$A=\{f_i>0\}$ and $B=\{f_i\le0\}$ both have positive measure. On the
product of the restrictions to $A$ and $B$ use
\[
        f_i(x)f(y)-f_i(y)f(x).
\]
Its $i$th component vanishes. It belongs almost everywhere to the
required intersection. Its integral is zero by Fubini, since
$\int_B f=-\int_A f$, also in coordinate $i$. Keeping the zero set in
$B$ is essential for this last equality. The argument preserves all
previous zero coordinates. At the end, positive mass gives the claim.

The zero measure has the empty representation. Otherwise normalize
and let $m$ be the vector of means of the tests $T$. In the preceding
argument take $f=T-m$ and let $S$ consist of \emph{positive} multiples
of elements of $\operatorname{conv} T(E)-m$. The conclusion is
$m\in\operatorname{conv} T(E)$, without a closure. Carath\'eodory's
theorem and rescaling finish the proof. In the namespace
\id{Ruler170.Quadrature} the four steps are \id{eliminate}, \id{hull},
\id{finite} and \id{atoms}.
\end{proof}

\subsection{What the two lists must satisfy}\label{app:two-lists}

Use the namespace \id{Ruler170.Branches}. A \id{Schedule} $p$
specifies frequencies, end widths, cones $(t,u,v,\chi,B)$ and
arches $(\omega,g,d,z,A)$. Include $\xi_0/2$ among the frequencies.
For two finite positive measures $\mu,\nu$ on $[0,1]$ set
$m=\mass\mu$, $S=\mass\nu$. The conditions \id{Frame} are the following.
\begin{enumerate}
\item $m\ge m_0$, $m^2\le\Mbound$, $m^2=2+S$.
\item At the listed frequencies use \eqref{eq:loc-F}, and at the
positive ones also \eqref{eq:loc-size}, with $\nu$ in place of
$\waste$ throughout.
\item Use the product bound of Lemma~\ref{lem:loc-ends} for the listed
widths in $(0,1]$. For each listed cone use the conclusions of
Lemma~\ref{lem:loc-cones} whenever its numerical conditions hold
and $\nu([1-t-v,1])\le B$.
\item For each listed arch use \eqref{eq:loc-arch} with $\nu$ whenever
the geometric conditions hold and $0\le A\le\mu([0,d))$. In this
form $A_\omega$ is the square root of the positive part of the stated
radicand, so a nonpositive radicand gives the trivial inequality.
\end{enumerate}
For actual competitors these follow in Lean by \id{frame}. In
particular, $\nu$ is then the image of the slack under absolute value,
with the mass at zero counted once. The replacement of $[0,d]$ by
$[0,d)$ only strengthens the premise for applying an arch.

For arbitrary lists satisfying these conditions the required output,
\id{Outputs}, consists of two implications.
\begin{enumerate}
\item If $\fmu(\xi_0/2)$ has an argument in $[-\pi,0]$, then
$\mu([0,0.1))\ge1/2$ or $\mu((0.9,1])\ge1/2$.
\item If $\mu([0,0.1))\ge1/2$, the common bounds and one whole row
in Appendix~\ref{app:block-loc} hold with $\nu$ in place of $\waste$.
\end{enumerate}
In particular the second implication has \emph{no phase restriction}.
This avoids assuming that an intervening reflection preserves the
half-circle chosen at the first step.

\begin{prop}\label{prop:lists-to-loc}
Suppose some schedule uses at most $1061$ scalar probes as defined
below, and the two implications hold for lists of length at most
$1062$ with nonnegative weights. Then the oriented localization
input of Appendix~\ref{app:block-loc} holds for every competitor.
\status{Lean}
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:borel-list} independently to each measure.
Use the union of the following probes for both lists. The readout
consists of the indicators of the two end windows of width $0.1$,
the indicator of the cluster $[0,1/20)$, its first moment test,
the $21$ closed windows in \file{Probes.lean}, and the twelve
quadratic tests on the cluster centred at the tabulated positions.
For each frequency use the real and imaginary parts of the centred
exponential and the uncentred cosine. Add the two end windows
for each end width, the five windows of each cone and the three
tests of each arch (left window, shifted arch and envelope).
The mass is preserved separately.

Thus \id{carry} transports all the input conditions to the two lists.
The phase condition and all the conclusions transport back, by
\id{extend}. Apply this result both to $\mu$ and to its reflection,
each with its own folded slack. Conjugation of the coefficient at
$\xi_0/2$ allows one use of the first implication, even for a zero
coefficient. The resulting heavy end selects the orientation to
which we apply the second implication. The theorem is \id{locate}.
\end{proof}

\subsection{Witness for the schedule}\label{app:loc-witness}

\begin{prop}\label{prop:loc-witness}
The hypotheses of Proposition~\ref{prop:lists-to-loc} hold. This is
the assertion called \id{Branches.Certificate} in \id{Ruler170}.
\status{paper + Certificate~\ref{cert:loc-bernstein}}
\end{prop}

\begin{proof}
Take the union of the tests used in the verification of
Appendix~\ref{app:loc-bernstein}. This is a fixed finite set before
either list is specified. To print it, append
{\footnotesize\texttt{-{}-\detokenize{schedule schedule.json}}} to the command of
Certificate~\ref{cert:loc-bernstein}, choosing a fresh output name.
The file uses exact fractions, with $\omega/\pi$ in the field
\id{w_over_pi}. Widths and window ends are multiples of $1/4000$.
Frequencies and the parameters $\chi,A$ are exact dyadic rationals.
For a used cone with $\chi>0$ take
\[
            B=2\bigl(t/\chi-(t+v-u)\bigr).
\]
The preceding window check gives a bound no larger than this $B$.
For $\chi=0$ the two rows follow from positivity. The frequency at
the start of stage~0 is checked to be exactly $\xi_0/2$.

There are $110$ frequencies, $25$ end widths, $2740$ cones and
$1201$ arches. The functions ignore the budgets and multipliers.
Counting each set of arguments just once gives the following upper
bounds on the number of probes in \id{Schedule.tests}.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Source & Probes\\
\midrule
Readout & $4+21+12=37$\\
Fourier tests & $3\cdot110=330$\\
Both ends at all widths, including those of cones and arches & $2\cdot27=54$\\
Closed windows of cones, including all reflected windows & $442$\\
Shifted arches $(g,z)$ & $34$\\
Envelopes $(g,z,d)$ & $164$\\
\midrule
Total & $1061$\\
\bottomrule
\end{tabular}
\end{center}
For example, the closed windows for a cone are $[u,v]$,
$[1-v,1-u]$ and $[1-t-v,1]$. The representations of these endpoints
are rational. Membership and equality in this count require no
decisions about real trigonometric values.

Now consider \emph{any} two lists satisfying \id{Frame}. The first
three rows of Appendix~\ref{app:loc-inequalities} follow from the
three mass conditions by \id{Frame.mass}. The disk and the three
angular cuts use only the Fourier identities and the current modulus
and angle intervals, by \id{Tone.disk} and \id{Tone.cuts}. The end
row follows by \id{End.weighted}. The cone and arch rows are precisely
the last two conditions above, using previously certified window
bounds as premises. The last row is a previous window bound itself.

For clarity, if the rows have right sides $b_i$ and coefficients
$(F_i,G_i)$, subtracted with nonnegative weights $w_i$ from a target
$(f,g)$, the bound in \id{Frame.dual} is
\[
 \sum_i w_i b_i+\sqrt{\Mbound}\,l+(\Mbound-2)r
 \ \le\ \int f\dd\mu+\int g\dd\nu ,
\]
where $l,r\le0$ bound the residuals below on the open cells. The
condition \id{Trace} is simultaneous within each measure. Choose an
inward side at the two ends and the required side for the target at
each interior jump. Every premise has value at most its limit from
\emph{either} available side, since each discontinuous term in a
premise is a positive multiple of a half-open end window or a negative
multiple of a closed window. The target takes the selected one-sided
value. For example, take $f=\one_{[0,x]}-c\one_{[0,0.16]}$ with
$x=0.18$, $0.20$ or $0.22$. The left traces of the sum at $0.16$
and $x$ are $1-c$ and $1$, respectively, exactly the values of
$f$ there. Use these same sides for $-f$. An atom at $0.16$ is thus
charged $1-c$ in the lower test and $c-1$ in the upper test, even
if several premises also jump there.
The lemmas \id{project_bound} and \id{project_arc} give the two
sign cases and the translates used to contract an angle.

Consequently the calculation of Appendix~\ref{app:loc-bernstein}
applies with precisely these inputs. At stage~0 it proves the first
implication. Starting afresh with just the left window, stages~1
onwards prove the second. All $236$ final tests in a surviving box
apply to the same pair of lists. The rational comparisons of
Appendix~\ref{app:block-loc} conclude the proof.
\end{proof}

The finite calculation, its coverage and the probe count are external
to Lean. No finiteness hypothesis is imposed on the support of a
competitor in the resulting lower bound.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\section{An affine estimate for the cluster}\label{app:cluster-affine}

We give a second way to pass from the estimates on the individual
terms in Appendix~\ref{app:cluster} to the required cluster payment.
It avoids a minimum over the two signs, and also the evaluation of
the function $\bcl$ on a continuum. The last two square completions
and the treatment of every variance, including zero, are formalized in
Lean. This is the route used in Appendix~\ref{app:blocks}.

\subsection{The four quantities}\label{app:four}

Write $a=\abs{\alpha'}$, $q=\norm{\fL}^2$, $X,Y_2$ as in
Appendix~\ref{app:block-data}, and $u=\sqrt V$ in this appendix
only. We have $a\le 0.006212$ and $0\le V\le0.0000163$ by
\textup{(D1), (D2), (D7)}. In the notation of
\eqref{eq:cluster-regrouped} put
\begin{align*}
 B_*={}&\mathrm{Main}+\grp{KK}+\grp{LS}
      +\mathrm{Pos}+\alpha'\ip{\gD}{\omega}
      +\alpha'(\mathcal A+\Psi_B)\\
     &+\alpha'(\Psi_A+\ip{\gD}{\rho_r})
       +\alpha'^2\mathcal B+\alpha'^3\mathcal C,\\
 Q_*={}&\grp Q+\frac1{2\mref}\biggl(\int\Dt\biggr)^2 .
\end{align*}
Thus $\Ecl=B_*+\grp{ell}+\alpha'^2\mathcal D+Q_*$. In
\file{ClusterSplit.lean}, \id{Smoothed.core} is $B_*$ before
the substitutions in Proposition~\ref{prop:cluster-regrouping}.
It contains all of the response and the first-order term of
\grp{Lrho}. The second-order term of \grp{Lrho} and \grp{KYD}
give $\alpha'^2\mathcal D$ without dividing by $\alpha'^2$.
The formal sum uses the original measures.

The first three estimates in \id{Smoothed.Direct} are inputs.
The fourth follows in Lean from the spectral tests in
Appendix~\ref{app:spectrum}. For $V>0$ the four inequalities
used in the intermediate statement \id{Cluster.Inputs} are
\begin{equation}\label{eq:cluster-four}
\begin{aligned}
 B_* &\ge m(V)V-59aV+2.21a^2-3.7au\sqrt q,\\
 \abs{\grp{ell}} &\le \sqrt{0.063032\,j(V)}\,u\sqrt q,\qquad
 \abs{\mathcal D} \le 24.5\sqrt q,\\
 Q_* &\ge 0.040958q+X+0.25Y_2-h(V).
\end{aligned}
\end{equation}
Use $m(V)=m_0-m_1V$, $j(V)=j_0+j_1V$, $h(V)=h_0+h_1V$
with the local notation of Table~\ref{tab:cluster-affine}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
row & $m_0$ & $m_1$ & $j_0$ & $j_1$ & $h_0$ & $h_1$\\
\midrule
1 & $0.47561$ & $780$ & $0.00889$ & $4485$ & $0.000001051$ & $0$\\
2 & $0.4482$ & $958$ & $0.00705$ & $4761$ & $0.000000468$ & $0$\\
3 & $0.4327$ & $1224$ & $0.00493$ & $5107$ & $0.000000147$ & $0$\\
4 & $0.3714$ & $0$ & $0.0112$ & $0$ & $0$ & $0.02512$\\
5 & $0.2586$ & $0$ & $0.00046$ & $0$ & $0$ & $0.04438$\\
6 & $0.2466$ & $0$ & $0.00036$ & $0$ & $0$ & $0.02249$\\
7 & $0.2505123$ & $0$ & $0.00000326$ & $0$ & $0$ & $0.00000746$\\
\bottomrule
\end{tabular}
\caption{Seven bounds for the four parts. Rows 1--3 correspond to
A, B and C, row 4 to both G profiles, row 5 to the mixture with
$\Delta=358$, row 6 to the other fixed mixtures, row 7 to the
uniform family.}\label{tab:cluster-affine}
\end{table}

The successive lower endpoints, in descending order, are
\[
 1.122\cdot10^{-5},\quad 6.51\cdot10^{-6},\quad
 1.5\cdot10^{-6},\quad v_{358},\quad v_{430},\quad v_{20000},\quad 0 ,
 \qquad v_d=0.95(0.055/d)^2 .
\]
At a shared endpoint use the earlier row, except that $v_{20000}$
uses row 7. Inside a row with several kernels use the subdivision of
Table~\ref{tab:kernels} and Table~\ref{tab:kernels-two}. The bounds
in the following proof hold on the closed interval of each kernel.
The uniform bounds are asserted only at positive variance.

\begin{prop}\label{prop:cluster-affine}
The four estimates \eqref{eq:cluster-four} hold. At zero variance the
corresponding estimates are
\[
 B_*\ge2.22255a^2,\quad \grp{ell}=0,\quad
 \abs{\mathcal D}\le22.747\sqrt q,\quad Q_*\ge0.041q+X+0.25Y_2.
\]
\status{paper + Certificate~\ref{cert:cluster-affine}}
\end{prop}
\begin{proof}
At zero use Section~\ref{app:cluster-zero}, observing that
$2.301765-0.006212\cdot12.750071>2.22255$. Assume $V>0$. Use the
bounds on the functionals specified after
Lemma~\ref{lem:cluster-monotone}, with $V$ replaced by the upper end
$T$ of the kernel interval when a uniform upper bound is needed.
All moments used this way have upper bounds that are constant or
nondecreasing in $V$. Treat leakage separately. By
Proposition~\ref{prop:cluster-form}, $2.533769V\le0.000042$ and
$0.556406\,\Leak\le h(V)$ suffice for the last estimate. For rows
1--3 use the absolute caps on $\Leak$, for row 4 divide each cap
by the lower endpoint of its own interval, and for rows 5--7 use the
bounds for $\Leak/V$.

By the individual estimates in the proof of
Proposition~\ref{prop:cluster-couplings} and Cauchy--Schwarz over the
mixture, it suffices to check
\begin{equation}\label{eq:cluster-three}
 \Meff n_A\le3.7,\qquad \Meff n_{\mathcal D}\le24.5,\qquad
 (\Meff n_\ell)^2\le0.063032\,j(V).
\end{equation}
The first estimate pays for $\alpha'(\Psi_A+\ip{\gD}{\rho_r})$ in
$B_*$. The other two give the two absolute bounds.

For the remaining terms of $B_*$ use
Propositions~\ref{prop:cluster-main}, \ref{prop:cluster-KKLS},
\ref{prop:cluster-A}--\ref{prop:cluster-C},
\ref{prop:cluster-PsiB} and \ref{prop:cluster-Pos}. Collect as in
Table~\ref{tab:cluster-coefficients}, \emph{before} charging the
three couplings. Thus no $d_i$ is used. The required upper bounds
for the coefficient of $-aV$ for the two signs are respectively
\begin{align*}
 &25.663279+2.283874t_2+0.024668t_3+2.337008s_3+6.398829s_4
      +2.342193\tailK,\\
 &-10.353323+0.661556t_3+3.681019s_2+0.161071s_3+0.441020s_4\\
 &\hspace{12em}{}+2.342193\tailK+6.200548\tailE .
\end{align*}
In the second line we have dropped $-0.741141t_2$. Both bounds are
at most $59$. The upper bound for $\mathcal C$ in
Proposition~\ref{prop:cluster-C} is negative, so for a negative shift
the cubic is favourable. In both signs the remaining coefficient of
$a^2$ is at least
\[
 2.301765-(58.839909s_2+1.646292s_3)V
        -0.006212(12.750071+12.853570s_2V)\ge2.21 .
\]
It remains to bound below, by $m(V)$, the part independent of $a$
after division by $V$. This is
\begin{align*}
 &2.1528-22.6(s_2V+0.05^2/6)-0.155368001(s_2+2.7s_4)\\
 &\hspace{5em}{}-0.035017t_3-0.095877t_4-0.112552\tailK .
\end{align*}

For rows 4--7 use the endpoint bounds directly. For rows 1--3 write
$t=V/T$ and use $\sqrt t\le(1+t)/2$ on the terms involving $s_1,s_3$
in this last expression. This gives an affine lower bound by
\eqref{eq:cluster-legendre}. In the last inequality of
\eqref{eq:cluster-three}, write the upper bound on $\Meff n_\ell$
as $x\sqrt t+y\,t^{1/4}$, taking $x,y$ from the two summands at $T$.
Then
\[
 (x\sqrt t+y\,t^{1/4})^2\le
 x^2t+2xy(1+3t)/4+y^2(1+t)/2 .
\]
Both power bounds follow from the arithmetic-geometric mean inequality.
These comparisons are now coefficientwise rational inequalities with
upper bounds for square roots obtained by integer squaring. They give
the first three rows as recorded below.
\end{proof}

\begin{certificate}{checks/cluster\_split.py}{Seven rows for the four estimates}
\label{cert:cluster-affine}
\certfield{Command} {\footnotesize\texttt{\detokenize{python3 -IB checks/cluster_split.py }-{}-\detokenize{controls}}}.
\certfield{Inputs} Tables~\ref{tab:cluster-legendre},
\ref{tab:kernels-two}, \ref{tab:cluster-two}, the five caps of
Certificate~\ref{cert:kernels-legendre-leakage} as checked in
\file{cluster.py}, and the uniform bounds in Appendix~\ref{app:kernels}.
\certfield{Arithmetic} Integer quotients, square roots bounded above by
multiples of $2^{-80}$, and rational comparisons. The input bounds
are applied to all $32$ profiles or families.
\certfield{Success} All seven rows in \file{ClusterRows.lean} work and
agree with Table~\ref{tab:cluster-affine}. Six negative controls are
rejected for the stated reasons.
\end{certificate}

\subsection{The cost of the couplings}

\begin{prop}\label{prop:cluster-squares}
The four estimates imply the cluster payment of
Appendix~\ref{app:block-data} for all the stated variances.
\status{Lean}
\end{prop}
\begin{proof}
First suppose $V>0$. Put $r=0.015758$ so $4r=0.063032$, and
$L=\sqrt{4rj(V)}$. In each row $L\le0.072$ and
\begin{equation}\label{eq:strip-check}
       (m(V)-j(V)-740V-d)V-h(V)\ge0,
\end{equation}
where $d=0.3042$ in rows 1--4, $0.2086$ in rows 5--6 and $0.250501$
in row 7. Indeed $j$ is nonnegative and nondecreasing there, and
the polynomial on the left of \eqref{eq:strip-check} is concave.
The rational endpoint tests and the passage to the intervals are
proved in \id{Ruler170.Cluster.checked}.

Set $R=Lu+3.7au+24.5a^2$. Since $u\le0.004038$, we have
\[
 (3.7u+24.5a)^2+49Lu\le4r(2.21-1.54),\qquad
 7.4L\le4r(67.5-59).
\]
Using $R\sqrt q-rq\le R^2/(4r)$ gives
\[
 59aV-2.21a^2+R\sqrt q-rq
 \le j(V)V+67.5aV-1.54a^2\le j(V)V+740V^2 .
\]
This and \eqref{eq:strip-check} suffice, since
$0.040958-r=0.041-0.0158$. For $V=0$ the only completion needed is
\[
 2.22255a^2+0.0158q-22.747a^2\sqrt q\ge1.906a^2,
\]
by $a\le0.006212$. The proofs are \id{Cluster.square},
\id{Cluster.zero_square} and \id{Cluster.payout}. In
\id{Borel.Smoothed.cluster_bound} the upper bound on the shift is
derived from $a_1+\gamma\le0.63281246$ and the reference interval.
\end{proof}

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\section{From five matrices to the quadratic estimate}\label{app:spectrum}

This appendix verifies the remaining interface for $Q_*$ in
Appendix~\ref{app:cluster-affine}. The distinction between constructing
a spectral measure and checking a matrix is useful here. The first
step is now a theorem in Lean for any two bounded integrable real
signals. The second takes only the fixed data of the reference problem.
We identify the estimates between the two steps that require
analysis on paper.

\subsection{Choice of data}\label{app:spec-choice}

In \id{Ruler170.Borel.BlockTests} choose first the grid of
Section~\ref{app:coercivity-integer} and the two functions $W,Y$
of Appendix~\ref{app:block-data}. These choices are common to all
competitors. Next, for each $V\in[0,0.0000163]$ choose the two
measures $K,H$ of that appendix and, for $i=1,2$, take the finite
signed measure
\begin{equation}\label{eq:spec-factors}
 \dd T_i(u)=\sqrt{\eta_i}\,\ee^{2u}\dd M_i(u).
\end{equation}
Use zero for the missing second component. At $V=0$ take
$T_1=\delta_0$, $T_2=0$. Each $T_i$ is represented by a difference
of two finite positive measures. Only after these choices does the
formal statement quantify over competitors with the given $V$.
The parameters and the solution in any such setting are identified
by the uniqueness results of Appendix~\ref{app:evaluation}.

The two conditions on the factors in \id{Borel.KernelTests} are
\begin{align}
 \int\ee^{-2y}g(y)\dd H(y)
   &=\sum_i\iint g(u-v)\dd T_i(v)\dd T_i(u), \label{eq:spec-match}\\
 0.556406\,\Delta_V(\xi)\sum_i|\widehat T_i(\xi)|^2
   &\le h(V). \label{eq:spec-cap}
\end{align}
Here $g$ ranges over continuous real functions, $\xi\in\R$,
$h$ is the leakage allowance in Table~\ref{tab:cluster-affine},
with $h(0)=0$, and
\[
 \chi_V(\xi)=\cos^2\!\min(\sqrt V|\xi|,\sqrt{0.95}),\qquad
 \Delta_V(\xi)=\chi_V(\xi)-\cos^2\!\min(\sqrt V|\xi|,\pi/2).
\]
The integrals in \eqref{eq:spec-match} exist by compact support.
For $V>0$ set $y=u-v$, $s=(u+v)/2$. The Jacobian has absolute
value one. Evenness of $M_i$ and averaging the two signs of $s$
replace $\ee^{4s}$ by $\cosh(4s)$, giving exactly $\Kl(y)$ in
\eqref{eq:identity-Klambda}. This proves \eqref{eq:spec-match}.
The deficit vanishes for $|\xi|\le\sqrt{0.95/V}$. Elsewhere the
left hand side of \eqref{eq:spec-cap} is at most
$0.556406\,\Leak$, by \eqref{eq:spec-factors} and
\eqref{eq:coercivity-leak}. The comparison with $h(V)$ was checked in
Proposition~\ref{prop:cluster-affine}. At zero variance the two
identities of measures are immediate and the deficit vanishes.
These checks, including $H=\delta_0$ when $V=0$, constitute the
kernel input. They use no property of the residual.

\subsection{Power and translations}\label{app:spec-power}

For the competitor now chosen put
\[
 U=\sqrt\Lambda\,\Dt,\qquad
 G_i=T_i\conv U=\sqrt{\eta_i}\,F_i,\qquad
 A(z)=\sum_i\int G_i(t)G_i(t+z)\dd t .
\]
The second equality in the definition of $G_i$ follows from
$\sqrt{\Lambda(t-u)}=\ee^{-2u}\sqrt{\Lambda(t)}$. The following
identity includes the case of one component and all atoms.
\begin{equation}\label{eq:spec-wave}
 \int\Dt(t)\gD(t-z)\dd t=\ee^{-2z} A(z).
\end{equation}
Indeed, by $\gD=H\conv(\Lambda\Dt)$ the integral on the left equals
\[
 \ee^{-2z}\int\ee^{-2y}(U\ac U)(z+y)\dd H(y).
\]
The autocorrelation is continuous. Apply \eqref{eq:spec-match}
and use Fubini twice to get \eqref{eq:spec-wave}. This argument
is formalized in \file{Filtering.lean}, \file{Factorization.lean}
and \file{WeightedShift.lean}. In particular the left side at zero
is nonnegative. It equals the quantity denoted by $q$.

The canonical positive measure is
\[
 \dd\nu_*(\xi)=\sum_i|\widehat G_i(\xi)|^2\,\frac{\dd\xi}{2\pi}.
\]
It has mass $q$ and satisfies $A(z)=\int\cos(z\xi)\dd\nu_*(\xi)$.
In \file{Plancherel.lean}, the integral and $L^2$ Fourier transforms
are proved to agree almost everywhere on $L^1\cap L^2$. The proof
tests their difference on compactly supported smooth functions,
using the $L^2$ transform of Mathlib as a tempered distribution.
In \file{InnerTransform.lean} and \file{SignalSpectrum.lean}, take
the real part of Plancherel applied to $G_i$ and its translate.
Mathlib uses frequency $t$ in cycles per unit. The pushforward by
$t\mapsto 2\pi t$ in \file{ActualSpectrum.lean} gives precisely the
normalization above. In particular no pointwise Fourier inversion
assumption is needed. The proof of the product formula for the
signed filters is in \file{FrequencyProduct.lean}.

\paragraph{Only two integrals for the energy bound.}
Write $x_r=h+rp$ on $[\bref,1]$ in this paragraph.
Since $0\le u\le 1/a_1\le 1/0.621922$, we have
\[
 (u-x_r)^2\le\max\{x_r^2,(1/0.621922-x_r)^2\}.
\]
Use this at $r=-0.004679,0.006212$. Convexity of the square in
$r$ gives the bound at $\alpha'$ by linear interpolation with
weight $(\alpha'+0.004679)/0.010891$. Thus
$\norm U^2\le0.8827797$ follows from just the first two integrals
of Certificate~\ref{cert:coercivity-I2}. This is
\id{Borel.Setting.signal_energy}. The two integrals enter as
\id{Borel.ResidualTests}. By the product formula and
\eqref{eq:spec-cap},
\begin{equation}\label{eq:spec-leak}
 a_1\int\Delta_V\dd\nu_*
 \le\frac{a_1}{0.556406}h(V)\norm U^2\le h(V),
\end{equation}
since $0.630288\cdot0.8827797=0.5564054515536$.
This last implication is \id{Borel.Setting.leakage_bound}.
\subsection{Which operator estimates are inputs?}\label{app:spec-operators}

Set $R=0.150900$ and write $J(z)=\ee^{-2z}A(z)$. Use
\[
 P_0=\int_{\bref}^1J(z)\dd z,\qquad
 L_0=\int\chi_{\Vo}\dd\nu_*,\qquad
 C_0=0.041q+X+0.25Y_2.
\]
Let $B$ and $D_1$ be \id{Smoothed.fixedForm} and
\id{Smoothed.slopeForm}. In the notation of the identity they are
\begin{align*}
 B&=-\tfrac12\ip{KW}{\Dt\ac\Dt}
   +\frac1{2\mref}\Bigl(\int\Dt\Bigr)^2
   +\ip{\gD}{\Dt\ac h},\\
 D_1&=\ip{\gD}{\Dt\ac p}+\ip{KY}{\Dt\ac\Dt}.
\end{align*}
The convention is $(f\ac g)(z)=\int f(t)g(t+z)\dd t$.
For $(a,r)\in\{0.6219,0.6303\}\times\{-0.0048,0.0071\}$ write
\[
 Z(a,r)=B+rD_1+aL_0+(P_0-Rq)/(2a).
\]
The following two identities are the link to
Appendix~\ref{app:coercivity}:
\begin{align}
 \ip{|G_i|}{\Ep |G_i|}
  &=\int_{\bref}^1\ee^{-2z}(|G_i|\ac|G_i|)(z)\dd z ,
    \label{eq:spec-pair}\\
 \sum_i\ip{G_i}{T_{a,r}G_i}&=Z(a,r)-C_0 . \label{eq:spec-operator}
\end{align}
For the first identity split at $x=y$ and use symmetry.
For the second, apply the explicit-kernel calculation of
Section~\ref{app:coercivity-reduction} to each component. The
contribution of the constant in $v=1-\mref W$ is
$(\int\Dt)^2/(2\mref)$ after summation, since $\int M_i=1$.
The sum-line term uses $h+rp$ and the response term uses $rY$.
The floor term here has the fixed multiplier $\chi_{\Vo}$.
The pair term gives $P_0/(2a)$, and the scalar and two direction
subtractions in \eqref{eq:coercivity-T} give $-Rq/(2a)-C_0$.
This also explains why $r$ in the vertex calculation is allowed
to vary independently of the shift used to form $\Dt$.

Use the $1416$ cells of width $t=(1-\tilde b)/1252$ starting at
$l=\tilde b-82t$. For a signal $G$ supported on this mesh set
\[
 x_j=t^{-1/2}\int_{l+jt}^{l+(j+1)t}G,\quad 0\le j<1416,\qquad
 n=x^{\mathsf T}x,\qquad w=\norm G^2-n.
\]
The proof of $w\ge0$ in \file{CellProjection.lean} integrates the
tangent inequality for the square on each open cell. Endpoints
have zero Lebesgue measure. Let $E$ and $M_{a,r}$ be the matrices
of $P\widetilde{\Ep}P$ and $P\widetilde T_{a,r}P$ in these
coordinates. Use $D$ and $g=g(a)$ from
Section~\ref{app:coercivity-integer}. The same $D$ works at all
vertices and is positive semidefinite by its derivative norm formula.
Set
\begin{align*}
 S_a(x)&=5a^2 x^{\mathsf T}Dx+\tfrac54(0.00243+0.00120)^2 n,\\
 U_E(G)&=x^{\mathsf T}Ex+2(0.00043)\sqrt{nw}
                   +0.00043w+10^{-10}\norm G^2,\\
 L_{a,r}(G)&=x^{\mathsf T}M_{a,r}x-2\sqrt{wS_a(x)}
                +(g+0.00594)w-10^{-10}\norm G^2 .
\end{align*}
The two projection estimates in \id{Borel.Setting.Estimates} are
\begin{equation}\label{eq:spec-comparisons}
 \ip{|G_i|}{\Ep |G_i|}\le U_E(|G_i|),\qquad
 \sum_i L_{a,r}(G_i)\le Z(a,r)-C_0 ,
\end{equation}
using the expression on the right of \eqref{eq:spec-pair} for
its left side. Here is their verification before any matrix sign
test. For $\widetilde{\Ep}$, use
$\norm{(1-P)\widetilde{\Ep}}\le0.00043$ for the mixed and high
terms separately. For $\widetilde T_{a,r}$,
\eqref{eq:integer-conditions} gives the lower bound
$(g+0.00594)w$ on the complement, and the squared norm of the
coupling is at most $S_a(x)$ by the calculation before
\eqref{eq:integer-schur}. Apply Cauchy--Schwarz to its product
with the high part. The errors between the two operators and
their approximations are below $10^{-10}$. This proves
\eqref{eq:spec-comparisons} by \eqref{eq:spec-operator}. In applying
these estimates $I'\subset\Is$ by the choice of padding.

\subsection{The implications checked by Lean}\label{app:spec-conclusion}

The grid input \id{Spectral.Grid.Valid} also requires $g>0$,
one instance of \eqref{eq:integer-pair} and four of
\eqref{eq:integer-schur}, the last five supplied in the form of
the integer test. In \id{Gram.Test} the real matrix must be
symmetric. It must admit integer arrays $H,L$ and an entry
allowance $b_0$ as in Section~\ref{app:coercivity-integer}, with a
non-strict inequality sufficient in \eqref{eq:integer-test}.
The actual data are checked by Certificate~\ref{cert:integer-coercivity}.
The implication from entries and rows to positivity is proved for
every finite size by \id{Gram.positive}. The proofs include the
product rounding allowance and the intermediate dot-product bound.
In particular the diagonal part of the row estimate also pays
its own entry error.

By \id{Spectral.Grid.Valid.form_bound}, the Schur comparison and
completion of the square in $\sqrt w$ give
$L_{a,r}(G)\ge0.00593\norm G^2$. Likewise the pair comparison gives
$U_E(G)\le R\norm G^2$. Hence
\begin{equation}\label{eq:spec-vertices}
 Z(a,r)\ge C_0+0.00593q,\qquad
 \int_{\bref}^1|J(z)|\dd z\le Rq.
\end{equation}
The first inequality is \id{Smoothed.Approx.margin}, the second
uses \id{Spectral.Samples.price}, which takes absolute values
before summation. The coefficient $P_0-Rq$ is therefore nonpositive.
The expression $Z$ is concave in $a>0$ and affine in $r$. The
corner bounds imply $Z(a_1,\alpha')\ge C_0$. We leave the
extra $0.00593q$ unused.

For completeness the remaining exact identity, from
\file{FrequencyForm.lean} and \file{SingleWave.lean}, is
\[
 Q_*=B+\alpha'D_1+
     a_1\int\cosh(2z)A(z)\dd k(z)
     +\int_{\bref}^1 u(z)J(z)\dd z .
\]
Use \eqref{eq:spec-wave} and evenness of $k$ for the first integral.
For the second, $0\le u\le1/a_1$ and \eqref{eq:spec-vertices}
give the lower bound $(P_0-Rq)/(2a_1)$.
On $|z|\le1/20$,
\[
 \cosh(2z)-1=2\sinh^2z\le 2z^2(1+\sinh^2 z)
             \le (800/399)z^2 .
\]
Here the last bound follows by first solving for $\sinh^2 z$.
Use $|A(z)|\le q$ and $\int z^2\dd k=2V$. Fubini, the cosine
bound in Lemma~\ref{lem:coercivity-cosine} and
$\chi_V\ge\chi_{\Vo}$ then give
\[
 \int\cosh(2z)A(z)\dd k(z)
 \ \ge\ L_0-\int\Delta_V\dd\nu_*-(1600/399)Vq .
\]
Since $0.630288(1600/399)\Vo<0.000042$, this proves the fourth
inequality of \eqref{eq:cluster-four} by \eqref{eq:spec-leak}.
At $V=0$ both losses vanish. This argument uses the actual front
law and the clipped density, including when the front law has atoms.
The formal deduction is \id{Smoothed.quadratic_bound}.

Thus the external steps in this appendix are the choices and
estimates in Section~\ref{app:spec-choice}, two fixed integrals,
the operator estimates \eqref{eq:spec-comparisons} just proved,
the positivity of $D$ and the fixed matrix data. The passage to
the quadratic estimate uses no additional numerical hypothesis.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\section{From a measure to every large span}\label{app:all-spans}

This appendix completes Steps 1 and 3 of Section~\ref{sec:reduction-outline}
on paper. We follow the transfer argument of the anonymous author
\cite{anon}, also presented in the
\href{https://github.com/jrusakie/erdos-170/tree/c15fa7e7dda2da1ad4c680d6236b9d93a62da6ac/Ruler170/manuscript}{earlier supplementary study}.
We give a short averaging argument for carries and keep the last
integer scale free. This gives a direct bound for \emph{all} large
spans in Proposition~\ref{prop:all-repair}. The Lean proof works
instead with the two bounds \eqref{eq:reduction-seed} and
\eqref{eq:reduction-transfer}.

Write $[n]=\{0,\ldots,n-1\}$. For a finite abelian group $G$ and
$S\subset[n]\times G$, $n\ge1$, put
\[
 m(S)=\frac{\abs S}{\sqrt{n\abs G}},\qquad
 e(S)=\frac{\abs{([n]\times G)\setminus(S-S)}}{n\abs G}.
\]
Differences are taken in $\Z\times G$. In particular, row zero
requires every label in $G$. For the trivial group write just
$S\subset[n]$.

\subsection{Integer periods}\label{app:periods}

A cyclic basis of order $b$ is a set $P\subset[b]$ realizing every
residue by a difference modulo $b$. Its cost is $\abs P/\sqrt b$.

\begin{lem}\label{lem:all-period}
For every sufficiently large integer $X$ one can choose $b\le X$
and a cyclic basis of order $b$ with $b/X\to1$ and cost tending
to one as $X\to\infty$.
\status{paper}
\end{lem}
\begin{proof}
For a prime $p$ use the Chinese remainder identification of the
group of order $p(p-1)$ with $\Z/(p-1)\Z\times\mathbb F_p$.
The points $(i,g^i)$ with $g$ a generator of $\mathbb F_p^\times$
give every difference $(h,y)$ with both coordinates nonzero.
Indeed $g^i(g^h-1)=y$ is soluble. This is the construction of
Ruzsa~\cite{ruzsa}. On each axis add $[l]$ and $l,2l,\ldots,l^2$
modulo its order, with $l=\lfloor\sqrt p\rfloor+1$. Every
representative below $p$ is a multiple of $l$ minus a remainder
in $[l]$. The cost is $1+O(p^{-1/2})$. The prime number theorem
now suffices by taking the largest prime up to $\sqrt X$.

Here is also the elementary choice used in \id{CyclicBasis.dense_periods}.
For arbitrarily large $j$ the interval $[j^8,(j+1)^8)$ contains
primes $p<q$ with $q-p\ge j^6$. Otherwise the sum of prime
reciprocals in each such interval would eventually be at most
$j^{-2}$, contradicting divergence. Fix one such $j$. For
$u=p(p-1)$ and $v=q(q-1)$ we have
\[
 1+(2j^2)^{-1}\le v/u\le (1+1/j)^{16}/(1-j^{-8}).
\]
With $a=16j^2$, the ratio $(v/u)^a$ exceeds $8$. For $X$ large
in terms of $j$, let $k=\lfloor\sqrt{X/u^a}/2\rfloor$ and take
a prime $k<r\le2k$ by Bertrand's postulate. Then $r\ge j^8$ and
$r(r-1)\le X/u^a<8r(r-1)$. Choose the largest member of
$r(r-1)u^{a-i}v^i$, $0\le i\le a$, below or equal to $X$.
It is at least $Xu/v$. Bases of orders $b,d$ give a basis of
order $bd$ by $P+bQ$, since after solving modulo $b$ one can
divide the remaining difference by $b$ and solve modulo $d$.
Thus the cost is at most $(1+O(j^{-4}))^{a+1}=1+O(j^{-2})$.
First choose $j$ for the desired accuracy, then take $X$ large.
Every cost is at least one by counting pairs.
\end{proof}

\subsection{The cost of filling missing rows}\label{app:repair}

\begin{lem}\label{lem:all-scalar}
For fixed $S\subset[n]$ let $J$ count those $d\in[n]$ for which
$d$ or $d+1$ is absent from $S-S$. Then
\[
 \limsup_N\frac{F(N)}{\sqrt N}\le
 \frac{\abs S+2\sqrt J}{\sqrt n},\qquad 1\le J\le 2n e(S)+1.
\]
\status{paper}
\end{lem}
\begin{proof}
The last row is counted and each missing height spoils at most
two rows. For $X=\lfloor(N+1)/n\rfloor$ choose $v,P$ by
Lemma~\ref{lem:all-period}. Take $vS+P\subset[nv]$. In a row
not counted by $J$ each $vd+r$ with $r\in[v]$ is a difference.
Indeed, the ordinary digit difference is $r$ or $r-v$ and we
can request height difference $d$ or $d+1$ accordingly.

Put $l=\lfloor\sqrt{Jv}\rfloor+1\le v$ for sufficiently large $v$.
Add $[l]$ once. For each of the $J$ other rows add
\[
      vd+v-1-il,\qquad 0\le i\le\lfloor(v-1)/l\rfloor .
\]
Dividing $v-1-r$ by $l$ gives the required index and the mark
to subtract. These additions cost at most
$l+J(v/l+1)\le2\sqrt{Jv}+J+1$. All marks lie in $[nv]$.

There remain $U=N+1-nv=o(N)$ distances. If $U>0$, set
$h=\lfloor\sqrt U\rfloor+1$ and add $[h]$ and
$N-ih$ for $0\le i\le\lfloor(U-1)/h\rfloor$.
For $d\ge nv$ divide $N-d$ by $h$. This costs at most
$2\sqrt U+2$ marks, all in $[N+1]$. Divide the total by $\sqrt N$
and use $nv/(N+1)\to1$ with $n,J$ fixed.
\end{proof}

In particular a ruler $A$ of span $s\ge1$ has $J=1$ at $n=s+1$.
Thus the limit superior is at most
$(\abs A+2)/\sqrt{s+1}<(\abs A+7)/\sqrt s$. This proves
\eqref{eq:reduction-seed}. It even gives
$c=\inf_{s\ge1}(F(s)+2)/\sqrt{s+1}$, since these upper bounds
themselves tend to $c$.

\begin{lem}[Choosing the carry first]\label{lem:all-carry}
Given $\eta>0$ there are arbitrarily large $v$ and sets
$P\subset[v]$ of cost at most $1+\eta$ such that, outside at most
$\eta v$ exceptions $r\in[v]$, one bit $c'=c'(r)$ works for
\emph{both} $a=0,1$ in
\[
                    r+a-vc'\in P-P .
\]
\status{paper}
\end{lem}
\begin{proof}
Begin with an even order $b=p(p-1)$ and its cyclic basis.
For each $r<b/2$ fix cyclic witnesses for $r$ and $r+1$.
Translate the basis by a uniformly chosen residue. For a witness
of $w$ the probability of wrapping is exactly $w/b$, since its
starting point is uniform. At least
\[
       \sum_{0\le r<b/2}\left(1-\frac{2r+1}{b}\right)=b/4
\]
digits work in expectation for both inputs with output bit zero.
Take one such translate. For each other digit and input, cyclic
coverage still gives some output bit, including bit one for $r+a=b$.
Fix the choices deterministically.

Use all strings of $k$ translated digits in base $b$, so $v=b^k$.
Process a target from the low end, passing the output bit to the
next digit. The weighted differences telescope to $r+a-vc'$.
At the first digit working for both inputs the two carries agree,
hence so do all subsequent carries. The exceptional fraction is at
most $(3/4)^k$. Fix $k$ to make this at most $\eta$, then take $p$
large enough that the $k$-th power of the one-digit cost is at most
$1+\eta$.
\end{proof}

It pays to count both signs of a difference. Put
\[
  \Gamma(S)=1-\frac{\abs{S-S}}{2n\abs G},\qquad
  e(S)\le\Gamma(S)=e(S)+\frac{\abs{(S-S)\cap(\{0\}\times G)}}{2n\abs G}
  \le e(S)+\frac1{2n}.
\]
In fact $S-S$ contains equally many positive and negative heights,
counting their labels. The row at height zero is counted only once.

\begin{prop}[Repair at arbitrary spans]\label{prop:all-repair}
For a product $G$ of finitely many cyclic groups and any $S$ as above,
\[
       \limsup_N\frac{F(N)}{\sqrt N}
             \le m(S)+2\sqrt{\Gamma(S)}.
\]
\status{paper}
\end{prop}
\begin{proof}
Write $G=G'\times\Z/h\Z$ and use the least nonnegative representative
$z$ of the last coordinate. Replace $(i,g,z)$ by
\[
             \bigl(h(vi+p)+z,g\bigr),\qquad p\in P,
\]
with $v,P$ from Lemma~\ref{lem:all-carry}, $0<\eta<1$. The new
set $S'$ lies in $[nvh]\times G'$, with cost at most $(1+\eta)m(S)$.

For each signed difference $(j,g,b\bmod h)\in S-S$, $b\in[h]$,
and each good $r\in[v]$, claim the difference
\[
           \bigl(h(v(j-c'(r))+r)+b,g\bigr)\ \in\ S'-S'.
\]
Indeed, for a realizing pair the last ordinary difference is $b-ha$
for some bit $a$. Choose the digit difference $r+a-vc'(r)$.
This gives the claim even for $j=1-n$ or $n-1$, since the witnesses
themselves are in $S'$. To recover the inputs, read first $b$ modulo
$h$, then $r$ modulo $v$ after removing $b$ and dividing by $h$.
Now $c'(r)$ is known and so is $j$. Thus the claims are distinct.
We obtain
\[
    \abs{S'-S'}\ge (1-\eta)v\abs{S-S},\qquad
    \Gamma(S')\le\Gamma(S)+\eta .
\]
This is where choosing the output bit before the witnesses matters.
In particular we have paid no separate cost for the last row.

Repeat for the finitely many coordinates, reaching a scalar set
$A\subset[L]$. To pay for two consecutive differences at once, use
one more digit set and take $T=vA+P\subset[Lv]$. For every $j\in A-A$
and every good $r$ the two integers $d=v(j-c'(r))+r$ and $d+1$
belong to $T-T$, by the two input bits. Again the $d$ are distinct.
The set of \emph{all} integers $d$ satisfying the two inclusions has
the fixed-point-free involution $d\mapsto-1-d$. Exactly half are
nonnegative, necessarily in $[Lv]$. Therefore the count $J$ in
Lemma~\ref{lem:all-scalar} for $T$ satisfies
\[
             Lv-J\ \ge\ (1-\eta)v\abs{A-A}/2,\qquad
             J/(Lv)\le\Gamma(A)+\eta .
\]
If there were $k$ cyclic coordinates, that lemma now bounds the
limit superior by
$(1+\eta)^{k+1}m(S)+2\sqrt{\Gamma(S)+(k+1)\eta}$.
All digit sets were fixed before sending the span to infinity.
Let $\eta\downarrow0$.
\end{proof}

\subsection{One realization for all rows}\label{app:all-transfer}

We now prove the estimates on $B,J$ in Step~3 and the assertion
about labels. We use the notation of that step, including $D,q,t,k,n$,
$P=DM/q$, $\Delta=q/(2D^2)$ and $I$. Here $P$ denotes a probability
bound. For a point $x$ put $b_x=\lfloor kx\rfloor$. For $d\in I$
the number of times a pair $(x,y)$ occurs in $W_i\times W_{i+d}$ is
\[
        (t-\abs{b_y-b_x-d})_+
           =\sum_{r=0}^{t-1}\one_{\{\abs{b_y-b_x-d}\le r\}} .
\]
The two floors make a combined error strictly less than one.
Thus $\abs{k(y-x)-d}\le r$ suffices for the $r$-th indicator, by
integrality. Each of these lag intervals lies in $[-1,1]$.
Integrating against $\mu\otimes\mu$ and using feasibility gives
at least $\sum_{r=0}^{t-1}2r/k=t(t-1)/k$. Multiplication by
$(D/q)^2$ gives the promised surplus, since $q^3\ge2D^2$.

Let $Z_d$ count pairs of kept sites at distance $d$, and $C_d$
count kept triples $(i,i+d,i+2d)$. Delete the first edge of every
such triple. The remaining $Z_d-C_d$ edges form a matching.
Each edge meets at most three edges including itself. Disjoint
edges have independent indicators, and each covariance is at
most the mean of the first indicator. Thus
\[
 \operatorname{Var}Z_d\le3\mathbb E Z_d\le3nP^2,\qquad
 \mathbb E C_d\le nP^3 .
\]
Chebyshev's inequality for $Z_d$ and Markov's inequality for $C_d$,
both at deviation or threshold $\Delta/2$, give
\[
 \Pr(Z_d-C_d\le q)\le 12nP^2/\Delta^2+2nP^3/\Delta .
\]
Taking $J$ to be the successful rows and using
$\mathbb E\abs B=\sum_i p_i=Dq^2 M$, the bound on the combined
cost in Step~3 follows by averaging. This uses no independence
between different rows.

\paragraph{Projection.}
Fix one such outcome. Keep $q+1$ disjoint edges per row in $J$.
Put $h=\abs J+1$. Make a direct sum over $\mathbb F_q$ with one
block per row in $J$ and two extra blocks. In the block for $d$,
give the edges the $q+1$ different lines of a plane $E_d$, one
line to both endpoints of an edge. Assign each unmatched vertex
a fresh coordinate axis outside the plane. In each extra block
give all vertices distinct axes. At vertex $b\in B$ take the sum
$U_b$ of the assigned lines, of dimension $h+1$.

For an edge $(b,b')$ assigned the line $L$ one has
$U_b\cap U_{b'}=L$. Indeed a second common line would require the
same pair in another row, impossible by its distance. Thus
$\dim(U_b+U_{b'})=2h+1$. Choose a uniform linear map $T$ of the
whole direct sum to $V=\mathbb F_q^{2h+1}$ and put $G=V^*$.
At vertex $b$ take all labels in the annihilator of $TU_b$ when
$T$ is injective on $U_b$, and no labels otherwise. The resulting
set $S$ has $m(S)\le \abs B/\sqrt{nq}$ for every map, since each
vertex contributes at most $q^h$ labels.

An edge is regular if $T$ is injective on $U_b+U_{b'}$. On a
regular edge the difference of the two label sets is the
annihilator of $TL$, by the sum formula for annihilators.
Every $g\in G$ kills the image of some line of $E_d$, since $gT$
restricted to the plane has nontrivial kernel. So any missing
label in row $d$ belongs to the annihilator of $TL$ for at least
one irregular edge.

For a fixed edge choose $0\ne w\in L$. A union bound over the
$(q^{2h+1}-1)/(q-1)$ lines of the sum space gives probability at
most $1/(q-1)$ of irregularity. Each fixed nonzero vector maps
uniformly into $V$, as is seen by extending it to a basis. For a
realized map the fraction of labels charged to the edge is at most
\[
 \frac1q\one_{\{\text{irregular}\}}+\one_{\{Tw=0\}} .
\]
The second term allows for a collapsed line. This estimate avoids
assuming that collapse and irregularity are independent. Averaging
over maps, summing over the $q+1$ edges and treating rows outside
$J$ as wholly missing gives a map with
\[
 e(S)\le1-\frac{\abs J}n+\frac{q+1}{q(q-1)}+\frac{q+1}{q^3}
 \le3s .
\]
Now $m(S)\le M+s$ and $5/n\le s$, so $\Gamma(S)\le4s$.
Proposition~\ref{prop:all-repair} gives
\[
 \limsup_N\frac{F(N)}{\sqrt N}\le M+s+4\sqrt{s}.
\]
Letting $s$ decrease to zero proves the desired upper bound for
every feasible measure. Step~2 gives the reverse inequality for
the limit inferior. In particular the minimum in
Proposition~\ref{prop:reduction} follows also by this route and
the compactness argument of Step~4.

\par\smallskip
\begingroup\raggedright
\textit{Lean correspondence.} The two probabilistic steps are
\id{MatchingSample.select_rows} and \id{Projection.project_matchings}
in \id{SparseRulers}. The formal elimination of the group uses
\id{CarryDigits.arbitrarily_large} and \id{Cylinder.fold}. For the
last repair \id{rulers_of_matchings} uses the factor $6$ with a
strict margin and supplies arbitrarily large spans.
\id{Reference.eventually_product} supplies the passage to all spans.
The proof of Proposition~\ref{prop:all-repair} above gives factor
$2$ with the symmetric deficit $\Gamma$ directly in the limit superior.\par\endgroup

\subsection{An independent calculation of the repair cost}\label{app:all-check}

We give a second proof of the bound, using the variational identity
\emph{after} its proof above. It explains the normalization and also
works for nonintegral weights. For a finite measure $\nu$ supported
on $[0,1]$ let $\rho$ be the density of the absolutely continuous
part of $\nu\ac\nu$. Put $d(t)=(1-\rho(t))_+$ for $0<t<1$ and
$D=\int_0^1d(t)\dd t$. If $a=\nu(\{0\})$, then
\begin{equation}\label{eq:all-deficit}
 c\le \mass\nu+
 \begin{cases}
     0 & D=0,\\
     D/a & 0<D\le a^2,\\
     2\sqrt D-a & D>a^2 .
 \end{cases}
\end{equation}
Indeed, $D=0$ suffices for feasibility since all singular parts
are positive. Otherwise set $A=\max(a,\sqrt D)$ and add
$(A-a)\delta_0+A^{-1}d(t)\dd t$ to $\nu$, with $d$ extended by zero.
Among the additional products at positive lags is the product of
the atom of mass $A$ with the new density. It contributes exactly
$d(t)\dd t$. All other additional terms are positive measures. The
mass increment is $A-a+D/A$. This also proves that the infimum of
the right side of \eqref{eq:all-deficit} over unrestricted positive
measures on $[0,1]$ equals $c$, since any feasible measure has $D=0$.

For $S\subset[n]\times G$ take $w_i=\abs{\{g:(i,g)\in S\}}/\sqrt{\abs G}$,
extended by zero outside $[n]$. Let $\nu$ have density $\sqrt n\,w_i$
on the $i$-th cell of width $1/n$. Its mass is $m(S)$, and
\[
  \rho(t)=\sum_{j\in\Z} u_j\Lambda(nt-j),\qquad
  u_j=\sum_i w_iw_{i+j},\qquad \Lambda(x)=(1-\abs x)_+ .
\]
Here $u_j$ counts ordered pairs at height $j$, divided by $\abs G$.
It is at least the fraction of labels represented at that height.
Keep only this latter coefficient at each $j$. The resulting function
lies between zero and one by the partition of unity, is even and is
supported on $[-1,1]$. Its integral is $\abs{S-S}/(n\abs G)$.
Consequently $D\le\Gamma(S)$, as required.

In particular, for a nonempty set $A\subseteq\{0,\ldots,N\}$
missing $k$ of the $N$ positive distances, the bound reads
\[
        c\sqrt{N+1}\le\abs A+2\sqrt{k+1/2}.
\]
For $k=0$, Proposition~\ref{prop:rulers-correction} improves the
constant. For $k=o(N)$ this proves that omitting a vanishing fraction
of distances does not decrease the asymptotic minimum. More precisely,
for any sequence $0\le k_N\le N$ with $k_N/N\to0$, minimizing over
sets that miss \emph{at most} $k_N$ distances still gives the limit $c$
after division by $\sqrt N$. The other inequality uses ordinary rulers.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\section{Reading individual terms of the earlier series}\label{app:rounding}

The rule of thirds in Theorem~\ref{thm:regroup} gives exact sums of
consecutive terms. Here we ask which signs can also be determined
individually. We prove a uniform estimate for the original finite
optimization. It gives the first seven signs without using the
identification in Theorem~\ref{thm:main}. Given approximations with
a specified accuracy, it also determines at least two of every four
consecutive signs, at arbitrary positions.

\subsection{Rounding cumulative masses}\label{app:cumulative}

For $t\ge2$ an integer put $m=t^3$, $s=m-t$ and $l=m-2t+1$.
Following the integer formula of \cite{anon}, Section~6.2, let
\[
 A_t=t^{-5}\max_{\substack{r_i\in\mathbb Z_{\ge0}\\
                    \sum_{i=0}^{m-1}r_i=t^4}}
       \min_{0\le d\le l}\ \sum_{i=0}^{m-d-1}r_i r_{i+d}.
\]
All indices in the sums and extrema are integers. The lag zero is
allowed. It cannot lower the minimum by Cauchy--Schwarz.
These are exactly the coefficients of Section~\ref{sec:prefix}.

\begin{thm}\label{thm:quadratic}
For every feasible measure $\mu$ of mass $M$,
\begin{equation}\label{eq:quadratic}
 1-\frac1{t^2}\le\frac{t^2-3/2}{t^2-1}
 \le \left(A_t+\frac3{t^2}\right)M^2 .
\end{equation}
In particular the inequalities hold with $M=c$.
\status{Lean, \id{Ruler170.Balanced.projection}, \id{lower} and \id{quadratic}}
\end{thm}

The previous lower estimate was $A_t c^2\ge(1-1/t)^2/(1+1/t)$.
The error on this side is now quadratic in $1/t$. Our proof uses
two choices in passing from a measure to an integer vector.
A point is divided between adjacent translates of a window, and
the real vector is rounded using its cumulative sums.

\begin{proof}
For $0\le x\le1$ let $a=\min(\lfloor sx\rfloor,s-1)$ and $p=sx-a$,
so $0\le p\le1$, including $p=1$ at $x=1$.
With $J_a(i)=\mathbf 1_{[a,a+t)}(i)$ put
\[
 W_i(x)=(1-p)J_a(i)+pJ_{a+1}(i),\qquad
 w_i=\int W_i(x)\dd\mu(x)\qquad(0\le i<m).
\]
The bounded Borel weights sum to $t$, whence $\sum_i w_i=tM$.

\paragraph{The four overlaps.}
For a second point $y$ use $b,q$ in place of $a,p$. For any
$0\le d\le l$,
\begin{equation}\label{eq:tent}
 \sum_{i=0}^{m-d-1} W_i(x) W_{i+d}(y)
 \ge \big(t-\max(1,|s(y-x)-d|)\big)_+ .
\end{equation}
Indeed, for $e,f\in\{0,1\}$ the overlap of $J_{a+e}(i)$ and
$J_{b+f}(i+d)$ is $(t-|b+f-a-e-d|)_+$. The index range loses
nothing since both untranslated windows lie in $[0,m)$.
Average with $e,f$ independent Bernoulli variables of means $p,q$.
If the integer $b-a-d$ is nonzero, the four offsets have a common
weak sign. The average absolute offset is then $|s(y-x)-d|$.
Otherwise all four absolute offsets are at most one. These two
cases give \eqref{eq:tent}.

By feasibility the integral of the right side against
$\dd\mu(x)\dd\mu(y)$ is bounded below by the integral of the same
nonnegative test against length in the lag variable $y-x$ on $[-1,1]$.
With $u=s(y-x)-d$ the available interval contains $[-t,t-1]$
because $s\ge t$ and $d+t\le s+1$. The triangle $(t-|u|)_+$
has area $t^2$. Capping it at $t-1$ removes one unit. The missing
rightmost interval removes another half unit. Hence
\begin{equation}\label{eq:tent-area}
 \sum_{i=0}^{m-d-1} w_i w_{i+d}\ge (t^2-3/2)/s .
\end{equation}

\paragraph{The single integer vector.}
Put $z_i=t^3 w_i/M$, $Z_i=\sum_{j<i}z_j$ and
$r_i=\lfloor Z_{i+1}\rfloor-\lfloor Z_i\rfloor$. These are
nonnegative integers of total $t^4$, since $Z_m=t^4$.
For $\epsilon_i=r_i-z_i$ the sum on any interval of indices
has absolute value at most one, being a difference of two fractional
parts. For each fixed $x$, summing $\epsilon_i$ against $W_{i+d}(x)$
over $0\le i<m-d$ gives a convex combination of two such interval
sums. This also applies with the shift on the errors. Integrating gives
\[
 \left|\sum_i\epsilon_i z_{i+d}\right|\le t^3,\qquad
 \left|\sum_i z_i\epsilon_{i+d}\right|\le t^3 .
\]
Finally $\sum_i\epsilon_i\epsilon_{i+d}\ge-m$ since each error is at
most one in absolute value. The same vector therefore satisfies
\[
 \sum_i r_i r_{i+d}
     \ge \frac{t^6}{M^2}\frac{t^2-3/2}{s}-3t^3
     \qquad(0\le d\le l).
\]
Division by $t^5$ yields \eqref{eq:quadratic}. The first inequality
is equivalent to $t^2\ge2$. The last assertion follows by taking
the infimum, or from attainment in Proposition~\ref{prop:reduction}.
\end{proof}

\subsection{The cost of deciding one numerator}\label{app:spacing}

\begin{prop}\label{prop:asymmetric}
For the original integer numerators,
\begin{equation}\label{eq:asymmetric}
 -161/288 < u_n-2^n c < 389/768\qquad(n\ge0).
\end{equation}
Consequently $(u_0,\ldots,u_7)=(2,3,6,12,25,50,100,200)$ and
$(d_0,\ldots,d_6)=(-1,0,0,1,0,0,0)$.
\status{Lean, \id{Ruler170.Balanced.asymmetric} and \id{seven}}
\end{prop}
\begin{proof}
Write $t=48\cdot2^n$. We claim
\begin{equation}\label{eq:asym-cut}
 tc-17/6 < t/\sqrt{A_t} < tc+15/t .
\end{equation}
For the left inequality the end correction in
\id{IntegerSeries.coefficient_bounds} gives
$tc-t/\sqrt{A_t}\le2\sqrt{2-1/t}<17/6$.
For the right one use Proposition~\ref{prop:circle-quintic},
so $c^2<2.4373$ and $c<1.5612$. By Theorem~\ref{thm:quadratic},
$A_tc^2\ge1-9/t^2$. For $x=9/t^2\le1/4$ we have
$(1+x)^2(1-x)=1+x(1-x-x^2)\ge1$. Thus
$t/\sqrt{A_t}\le tc+9c/t<tc+15/t$.

The upper cap $3t$ is inactive. Since $24$ and $48$ are integers,
\[
 u_n=\left\lfloor \frac{t/\sqrt{A_t}+24}{48}\right\rfloor .
\]
Using \eqref{eq:asym-cut} and $t\ge48$ gives \eqref{eq:asymmetric}.
Together with $1.56027794204<c<1.5612$, these inequalities determine
$u_1,\ldots,u_7$ by integrality. In particular $u_3<8(1.5612)+389/768<13$
and $u_3>11$. The special check of $u_0$ is in Proposition~\ref{prop:prefix}.
\end{proof}

\begin{thm}\label{thm:spacing}
With $A$ as in Theorem~\ref{thm:regroup}, one call to $A(n+12)$
suffices to report $u_n$ or an omission. At most one of any four
consecutive numerators is omitted. At most two of any four consecutive
signed digits are omitted when we report $d_n$ whenever both of its
numerators are known.
\status{Lean, \id{Erdos170.Article.spacing}}
\end{thm}
\begin{proof}
Put $x=2^n A(n+12)$, $k=\lfloor x\rfloor$. Report $k$ when
$x-k\le0.492$ and $k+1$ when $x-k\ge0.560$. In both cases
\eqref{eq:asymmetric} and $|x-2^n c|<1/4096$ exclude all other
integers. When neither test succeeds we have
$0.491<2^n c-k<0.561$. Two omissions at distance $j=1,2$ or $3$
would therefore put an integer in the open interval
\[
 \big(2^j\cdot0.491-0.561,\ 2^j\cdot0.561-0.491\big).
\]
For the three values of $j$ the intervals lie respectively in
$(0,1)$, $(1,2)$ and $(3,4)$. This proves the first assertion.
A missing digit requires an omission in its own position or in the
next one. Each of the two runs of four numerator positions has at
most one omission.
\end{proof}

\paragraph{What can be executed.}
At any precision the rational comparisons \id{inspect} and
\id{readAt} in \file{Thirds.lean} implement this rule.
The results about the finite grid and the seven signs require no
table or analytic test. The rational function
\id{Ruler170.Rapid.Construct.calculate} supplies inputs of arbitrary precision
(\id{Erdos170.Article.calculate}), so the rule can be applied at every index
without external hypotheses.
Two fixed rational trials of Theorem~\ref{thm:regroup} allow a direct
shorter calculation. With the middle trial to index $129$ we obtain
$120$ of $130$ numerators and $109$ of $129$ signs, and
\id{Erdos170.Article.readings} proves them correct. With the fine
trial to index $321$ we obtain $299$ of $322$ numerators and
$275$ of $321$ signs. This calculation uses the identification
in Theorem~\ref{thm:main} through the two enclosures for $c$.
The formal implication for the fine trial is \id{Erdos170.erdos170.individuals}.
The two programs at the end of Appendix~\ref{app:evaluation}
produce identical outputs for the $452$ individual readings.
A question mark denotes an omission, and a dot means the next
input is beyond the requested precision.



\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{References}
\small\setlength{\itemsep}{5pt}\setlength{\parsep}{0pt}\raggedright
\bibitem{anon} Anonymous, \emph{A transfer theorem and an effective series for the restricted sparse-ruler constant},
submission \href{https://erdosproblemaday.com/submission/v2dery}{v2dery}, 27 November 2026; working paper
\href{https://airr.science/papers/ARR-2026-3Y19VD63TP8SHBP5/}{ARR-2026-3Y19VD63TP8SHBP5}, version~1, 3 December 2026.


\bibitem{bs} R. C. Barnard and S. Steinerberger, \emph{Three convolution inequalities on the real line with connections to additive
combinatorics}, J. Number Theory \textbf{207} (2020), 42--55,
\href{https://doi.org/10.1016/j.jnt.2019.07.001}{doi:10.1016/j.jnt.2019.07.001}.

\bibitem{berg} H. R. Berg, \emph{A piecewise-linear Volterra lower bound for the minimum-autocorrelation constant}, preprint, 29 November
2026, \href{https://doi.org/10.5281/zenodo.24658396}{doi:10.5281/zenodo.24658396}.

\bibitem{bt} A. Bernshteyn and M. Tait, \emph{Improved lower bound for difference bases}, J. Number Theory \textbf{205} (2019), 50--58,
\href{https://doi.org/10.1016/j.jnt.2019.05.002}{doi:10.1016/j.jnt.2019.05.002};
\href{https://arxiv.org/abs/1901.09411v2}{arXiv:1901.09411v2}.

\bibitem{castro} A. Castro Puertas, \emph{Fourier zeros and the restricted sparse ruler constant}, preprint
\href{https://hexagonmath.org/2612.03517}{hexagon:2612.03517}, version~1, 17 December 2026; version~2, 20 December 2026.

\bibitem{chengu} S. Chen and E. Gu, \emph{An improved lower bound for the minimum-autocorrelation constant},
\href{https://arxiv.org/abs/2610.18888v1}{arXiv:2610.18888v1}, 8 October 2026.

\bibitem{demmel} J. Demmel, \emph{On floating point errors in Cholesky}, LAPACK Working Note 14, Report CS-89-87, University of Tennessee,
October 1989, \href{https://www.netlib.org/lapack/lawnspdf/lawn14.pdf}{netlib.org/lapack/lawnspdf/lawn14.pdf}.

\bibitem{du} G. Du, \emph{A lower bound for the Barnard--Steinerberger constant $C_{1c}$}, Lean~4 development, 23 December 2026,
\href{https://github.com/math-optimization-problems/c1c-barnard-steinerberger-constant}{github.com/math-optimization-problems/c1c-barnard-steinerberger-constant},
revision \file{29089e095ad5}.

\bibitem{eg} P. Erd\H os and I. S. G\'al, \emph{On the representation of $1,2,\dots,N$ by differences}, Nederl. Akad. Wetensch., Proc.
\textbf{51} (1948), 1155--1158, \href{https://users.renyi.hu/~p_erdos/1948-09.pdf}{users.renyi.hu/\~{}p\_erdos/1948-09.pdf}.

\bibitem{erik} L. Eriksson, \emph{Continuous autocorrelation reduction for Erd\H os Problem \#170: formally verified sparse rulers with
$16|A|^2\le39N$}, preprint \href{https://airr.science/papers/ARR-2026-10K61V251K9NX9NG/}{ARR-2026-10K61V251K9NX9NG}, version~1,
30 November 2026, \href{https://doi.org/10.5281/zenodo.24731489}{doi:10.5281/zenodo.24731489}.

\bibitem{fc} The Formal Conjectures Authors, \emph{Erd\H os Problem 170}, Lean source, Google DeepMind, revision
\file{5f2098d5aa4410777edbbc2d49b5b8671eec7835},
\href{https://github.com/google-deepmind/formal-conjectures/blob/5f2098d5aa4410777edbbc2d49b5b8671eec7835/FormalConjectures/ErdosProblems/170.lean}{FormalConjectures/ErdosProblems/170.lean}.

\bibitem{garman} D. Garman, \emph{Two-sided exact-arithmetic bounds for the Erd\H os \#170 continuous autocorrelation variational constant},
30 November 2026, \href{https://doi.org/10.5281/zenodo.24693372}{doi:10.5281/zenodo.24693372};
\href{https://github.com/BeaconLight-Research/erdos-170-19-610-certified-proofs}{github.com/BeaconLight-Research/erdos-170-19-610-certified-proofs},
revision \file{51321c5781b3}.


\bibitem{higham} N. J. Higham, \emph{Accuracy and Stability of Numerical Algorithms}, 2nd ed., SIAM, Philadelphia, 2002,
\href{https://doi.org/10.1137/1.9780898718027}{doi:10.1137/1.9780898718027}.

\bibitem{iansen} L. Iansen, \emph{Rational autocorrelation certificates for restricted sparse rulers}, preprint, 17 December 2026,
\href{https://doi.org/10.5281/zenodo.25358315}{doi:10.5281/zenodo.25358315}.

\bibitem{iansen2} L. Iansen, \emph{Complex zeros and an improved lower bound for restricted difference bases}, preprint, 18 December 2026,
\href{https://doi.org/10.5281/zenodo.25395960}{doi:10.5281/zenodo.25395960}.

\bibitem{jartox} \file{jartox11}, \emph{Erd\H os \#170: the limit of averaging arguments for sparse rulers}, write-up, 24 December 2026,
submission \href{https://erdosproblemaday.com/submission/c4ndx9}{c4ndx9}.
See \href{https://github.com/jartox11/erdos-mining/blob/2b2881c8dcc89e4c88441c77bbfa65be91ea5c0f/problems/170/WRITEUP.md}{\file{problems/170/WRITEUP.md}}.

\bibitem{jgabel} \file{jgabel27} (with Codex), \emph{A finite-array series for the sparse ruler constant}, pull request
\href{https://github.com/lefttosolve2/open-math-agents/pull/275340}{275340 of lefttosolve2/open-math-agents}, merged 24 December 2026.
See \href{https://github.com/lefttosolve2/open-math-agents/blob/b53502fada92950b4d4c569b907864366d2627b4/proofs/Erdos170.erdos170.lean}{\file{OMA.solution}}.

\bibitem{flint} F. Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans. Comput.
\textbf{66} (2017), no.~8, 1281--1292, \href{https://doi.org/10.1109/TC.2017.2690633}{doi:10.1109/TC.2017.2690633}; used through
\href{https://github.com/flintlib/python-flint}{python-flint} 0.9.0.

\bibitem{leech} J. Leech, \emph{On the representation of $1,2,\dots,n$ by differences}, J. London Math. Soc. \textbf{31} (1956), 160--169,
\href{https://doi.org/10.1112/jlms/s1-31.2.160}{doi:10.1112/jlms/s1-31.2.160}.

\bibitem{mart} N. F. Martini, \emph{Erd\H os Problem \#170: end-to-end Lean~4 kernel-verified upper bounds for restricted sparse rulers}, submission
\href{https://erdosproblemaday.com/submission/9yx3u8}{9yx3u8}, 20 December 2026,
\href{https://github.com/rolottr/erdos-170-sparse-rulers}{github.com/rolottr/erdos-170-sparse-rulers}, revision \file{46529002aa9e}.

\bibitem{mathlib} The mathlib Community, \emph{The Lean mathematical library}, Certified Programs and Proofs (CPP 2020), ACM, 2020,
367--381, \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{lean} L. de Moura and S. Ullrich, \emph{The Lean~4 theorem prover and programming language}, Automated Deduction (CADE~28),
Lecture Notes in Comput. Sci. \textbf{12699}, Springer, 2021, 625--635,
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{nanoda} \emph{Nanoda}, an external type checker for Lean~4,
\href{https://github.com/ammkrn/nanoda_lib}{github.com/ammkrn/nanoda\_lib}, revision \file{7aa17cf6d5ac}, 30 November 2026.

\bibitem{nussbaum} R. D. Nussbaum, \emph{A quadratic integral equation}, Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{7} (1980),
\href{https://www.numdam.org/item/ASNSP_1980_4_7_3_375_0.pdf}{375--480}. \emph{A quadratic integral equation II}, Indiana Univ. Math. J. \textbf{30} (1981), 871--906,
\href{https://doi.org/10.1512/iumj.1981.30.30065}{doi:10.1512/iumj.1981.30.30065}.

\bibitem{patel} R. Patel, \emph{An outer-window estimate for restricted difference bases}, version 1.0.0, 13 December 2026,
\href{https://doi.org/10.5281/zenodo.25162109}{doi:10.5281/zenodo.25162109}.

\bibitem{redeirenyi} L. R\'edei and A. R\'enyi, \emph{On the representation of the numbers $1,2,\dots,N$ by means of differences} (in Russian),
Mat. Sb. \textbf{24}(66) (1949), 385--389.

\bibitem{ruzsa} I. Z. Ruzsa, \emph{Solving a linear equation in a set of integers I}, Acta Arith. \textbf{65} (1993), 259--282,
\href{https://doi.org/10.4064/aa-65-3-259-282}{doi:10.4064/aa-65-3-259-282}.

\bibitem{sagait} SeanSagait, \emph{Lower bound $C_{1c}\ge0.410378195$}, 12--13 November 2026,
\href{https://github.com/SeanSagait/c1c-autocorrelation-certificate}{github.com/SeanSagait/c1c-autocorrelation-certificate}, revision
\file{308005a40a6d}.

\bibitem{schulzee} \file{schulzee}, \emph{Sparse rulers: an upper bound $c^2\le2.6488$ by an iterated parity step}, version 1.1, 30 November 2026,
\href{https://github.com/schulzee/sparse-rulers-170}{github.com/schulzee/sparse-rulers-170}, revision \file{58beaeb91ed9}.

\bibitem{seelman} P. Seelman, \emph{Degree-28 one-spike piecewise polynomial lower bound for $C_{1c}$}, 18 December 2026,
\href{https://github.com/Aspect5/teorth-certificates}{github.com/Aspect5/teorth-certificates}, revision \file{d8a4994157da}.

\bibitem{uyar} A. Uyar, \emph{Improved lower bounds for difference bases, restricted rulers, and the first autocorrelation constant: a
machine-checked proof in Lean~4}, preprint, 5 December 2026, \href{https://doi.org/10.5281/zenodo.24852178}{doi:10.5281/zenodo.24852178}.

\bibitem{wichmann} B. A. Wichmann, \emph{A note on restricted difference bases}, J. London Math. Soc. \textbf{38} (1963), 465--466,
\href{https://doi.org/10.1112/jlms/s1-38.1.465}{doi:10.1112/jlms/s1-38.1.465}.

\bibitem{yl} S. Yang and Q. Liao, \emph{The lower bound for difference bases} (in Chinese), Sci. Sin. Math. \textbf{52} (2022), 1237--1254,
\href{https://doi.org/10.1360/SSM-2020-0323}{doi:10.1360/SSM-2020-0323}.
\end{thebibliography}
\end{document}